\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\newcommand{\Pre}{Gibbs-Papers-}
\newcommand{\HeadName}{Gibbs}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[ngerman,french,polutonikogreek,english]{babel}
\usepackage{amsmath,amssymb,mathtools,array,multirow,dcolumn,longtable,booktabs,graphicx,adjustbox,etoolbox,needspace,multicol,float}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage,lastpage,perpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}\definecolor{Faint}{HTML}{8A9AA3}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\Pre#1,level=#2]{#3}}
\newcommand{\EqT}[1]{\ifmeasuring@\else\raisebox{1.6ex}[0pt][0pt]{\hypertarget{#1}{}}\fi}
\newcommand{\PLink}[2]{\Go{#1}{#2\enspace p.~\PageFor{#1}}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\PlaceMarks\newmarks\ArtMarks\newmarks\NewArts      
\newcommand{\HeadLine}[2]{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries\HeadName}\quad #1\hfil #2}\kern4pt\Rule}}
\newcommand{\Wd@A}{Art.}\newcommand{\Wd@N}{No.}\newcommand{\Wd@S}{\textsection}
\newcommand{\H@key}[3]{#1}\newcommand{\H@no}[3]{#2}\newcommand{\H@wd}[3]{\csname Wd@#3\endcsname}
\newcommand{\HeadArts}{\edef\A@a{\topmarks\ArtMarks}\edef\A@b{\botmarks\ArtMarks}\ifx\A@a\@empty\edef\A@a{\firstmarks\ArtMarks}\ifx\A@a\@empty\ifx\A@b\@empty\else\edef\A@a{\firstmarks\NewArts}\fi\fi\fi\ifx\A@a\@empty\else\ifx\A@b\@empty\edef\A@b{\botmarks\NewArts}\fi\edef\A@k{\expandafter\H@key\A@a}\Go{\A@k}{\expandafter\H@wd\A@a~\expandafter\H@no\A@a}\ifx\A@a\A@b\else--\edef\A@k{\expandafter\H@key\A@b}\Go{\A@k}{\expandafter\H@no\A@b}\fi\quad\textcolor{Hairline}{\textbar}\quad\fi}
\newcommand{\Foot}{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}
\newcommand{\GuideLinks}{}
\def\ps@text{\def\@oddhead{\HeadLine{\firstmarks\PlaceMarks}{\HeadArts\Go{contents}{Contents}\GuideLinks}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\HeadLine{}{\Go{contents}{Contents}\GuideLinks}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\makeatother

\newcommand{\SideR}[1]{\vbox to 0pt{\vss\hbox to\hsize{\hfil\rlap{\hskip 4.5mm\normalfont\sffamily\footnotesize #1}}\kern\dp\strutbox}}
\newcommand{\Pg}[2]{\ifmmode\else\leavevmode\strut\fi\AtKey{#1}\vadjust{\SideR{\textcolor{Faint}{#2}\ifcsname Er@#1\endcsname\hskip 1.6mm\csname Er@#1\endcsname\fi}}}
\newcommand{\PgD}[2]{\ifhmode\nobreak\else\nointerlineskip\noindent\fi\hbox{}\AtKey{#1}\vadjust{\SideR{\textcolor{Faint}{#2}\ifcsname Er@#1\endcsname\hskip 1.6mm\csname Er@#1\endcsname\fi}}\ignorespaces}      

\makeatletter
\newdimen\Bal@w\newdimen\Bal@h\newdimen\Bal@m\newif\ifBal@
\def\Bal@try#1{\setbox\z@\vbox{\hsize\Bal@w\@parboxrestore\centering\hyphenpenalty\@M #1\par}}
\def\Bal@peel{\unskip\unskip\unskip\unpenalty\unskip\unskip\setbox\tw@\lastbox\ifvoid\tw@\else\setbox\tw@\hbox{\unhbox\tw@}\ifdim\wd\tw@>\Bal@m\global\Bal@m\wd\tw@\fi\expandafter\Bal@peel\fi}
\def\Bal@longest#1{\global\Bal@m\z@\setbox\z@\vbox{\hsize\z@\@parboxrestore\centering\hyphenpenalty\@M\hfuzz\maxdimen #1\par\Bal@peel}}
\newcommand{\Bal}[1]{\begingroup\let\footnote\@gobble\let\Pg\@gobbletwo\let\AtKey\@gobble\Bal@longest{#1}\Bal@w\linewidth\Bal@try{#1}\Bal@h\dimexpr\ht\z@+\dp\z@+.55\baselineskip\relax\Bal@true
  \loop\advance\Bal@w-1.5mm\relax\ifdim\Bal@w<\Bal@m\Bal@false\else\Bal@try{#1}\ifdim\dimexpr\ht\z@+\dp\z@\relax>\Bal@h\Bal@false\fi\fi\ifBal@\repeat
  \advance\Bal@w3.5mm\ifdim\Bal@w>\linewidth\Bal@w\linewidth\fi\xdef\Bal@s{\the\dimexpr(\linewidth-\Bal@w)/2\relax}\endgroup\advance\leftskip\Bal@s\advance\rightskip\Bal@s\hyphenpenalty\@M\let\Bal@cr\\\def\\{\Bal@cr*}#1\par}
\makeatother
\newcommand{\NewPage}{\ifhmode\par\fi\marks\ArtMarks{}\clearpage}      
\newcommand{\VolH}[3]{\NewPage\marks\PlaceMarks{#2}\noindent\Drop{#1}{0}{#3}}

\newcommand{\MatterH}[2]{\par\Needspace{.3\textheight}\marks\ArtMarks{}\marks\PlaceMarks{\HdTitle{#1}}\noindent\Drop{#1}{1}{\BkTitle{#1}}{\centering\Large\color{Ink}\Bal{#2}}\nobreak\vskip 11pt\nobreak}
\newcommand{\SubH}[1]{\par\addvspace{15pt plus 4pt minus 3pt}\Needspace{4\baselineskip}{\centering\interlinepenalty=10000 \Bal{#1}}\nobreak\vskip 6pt plus 1pt\nobreak}
\newcommand{\BkTitle}[1]{\csname Bk@#1\endcsname}\newcommand{\HdTitle}[1]{\csname Hd@#1\endcsname}
\makeatletter
\newcommand{\Art}[1]{\par\leavevmode\AtKey{art-#1}\bookmark[dest=\Pre art-#1,level=3]{\csname Bk@art-#1\endcsname}\marks\ArtMarks{{art-#1}{#1}{A}}\marks\NewArts{{art-#1}{#1}{A}}\textbf{#1.]}\enspace\ignorespaces}
\newcommand{\PaperH}[4]{\NewPage\marks\PlaceMarks{\HdTitle{#1}}\noindent\Drop{#1}{1}{\BkTitle{#1}}{\centering{\large\color{Ink}#2\par}\nobreak\vskip 7pt{\LARGE\color{Ink}\interlinepenalty=10000 \Bal{#3}}\nobreak\vskip 7pt{\small #4\par}}\nobreak\vskip 15pt\nobreak}
\newcommand{\SecH}[2]{\par\addvspace{25pt plus 8pt minus 6pt}\Needspace{7\baselineskip}\noindent\Drop{#1}{2}{\BkTitle{#1}}{\centering\large\bfseries\color{Ink}\interlinepenalty=10000 \Bal{#2}}\nobreak\vskip 8pt\nobreak}
\newcommand{\HSc}[1]{{\small\MakeUppercase{#1}}}
\newcommand{\SubsH}[2]{\par\addvspace{16pt plus 4pt minus 3pt}\Needspace{5\baselineskip}\noindent\Drop{#1}{3}{\BkTitle{#1}}{\centering\interlinepenalty=10000 \Bal{#2}}\nobreak\vskip 6pt plus 1pt\nobreak}
\newcommand{\Num}[3]{\par\leavevmode\AtKey{#1}\marks\ArtMarks{{#1}{#2}{#3}}\marks\NewArts{{#1}{#2}{#3}}#2.\enspace\ignorespaces}
\newcommand{\NumT}[3]{\ifmeasuring@\else\raisebox{1.6ex}[0pt][0pt]{\hypertarget{#1}{}}\fi#2.}
\newcommand{\FootFig}[3]{\par\vskip 4pt{\centering\AtKey{fig-#1}\includegraphics[width=#2\linewidth]{figures/#1.png}\par\vskip 3pt #3\par}\vskip 4pt}
\newcommand{\SynHead}[1]{\par\addvspace{9pt plus 3pt}\Needspace{4\baselineskip}{\centering \Bal{#1}}\nobreak\vskip 3pt\nobreak}
\newcommand{\SynLine}[3]{\par\vskip-2pt\noindent\hbox to\linewidth{\hskip #1\relax\vtop{\advance\hsize-#1\relax\advance\hsize-15mm\parindent=0pt\hangindent=1.2em\hangafter=1\strut#2\strut}\hfil#3}\par}
\makeatother
\newcommand{\Pic}[2]{\adjustbox{max width=#2\linewidth,max totalheight=.7\textheight}{\includegraphics{figures/#1.png}}}
\newcommand{\FigOne}[3]{\begin{figure}[!htbp]\centering\AtKey{fig-#1}\Pic{#1}{#2}\par\vskip 5pt{\small #3\par}\end{figure}}
\newcommand{\FigRow}[1]{\begin{figure}[!htbp]\centering\hbox to\linewidth{\hfil#1}\end{figure}}
\newcommand{\FigIn}[3]{\vtop{\hsize=#2\linewidth\centering\AtKey{fig-#1}\vskip 0pt\includegraphics[width=\hsize]{figures/#1.png}\par\vskip 5pt{\small #3\par}}\hfil}
\newcommand{\Plate}[4]{\NewPage\marks\PlaceMarks{\HdTitle{fig-#1}}\noindent\AtKey{fig-#1}\bookmark[dest=\Pre fig-#1,level=2]{\csname Bk@fig-#1\endcsname}\vbox to\textheight{\vfil{\centering{\small #3\par}\vskip 10pt\adjustbox{max width=#2\linewidth,max totalheight=.84\textheight}{\includegraphics{figures/#1.png}}\par\vskip 9pt{\small\itshape #4\par}}\vfil}}
\newcommand{\Centre}[1]{\par\addvspace{8pt plus 2pt}\Needspace{4\baselineskip}{\centering\interlinepenalty=10000 #1\par}\nobreak\vskip 8pt plus 2pt\nobreak}
\newcommand{\Right}[1]{\par\nobreak{\raggedleft #1\par}}

\newcommand{\Orn}[1]{\par\addvspace{12pt}{\centering\textcolor{Hairline}{\rule{25mm}{.5pt}}\par}\addvspace{12pt}}
\newcommand{\SymHead}[1]{\par\noindent\hskip.08\linewidth\hbox to.84\linewidth{\hfil\hbox to 12mm{\hss\small#1\hss}}\par\nobreak}
\newcommand{\SymLine}[2]{\par\noindent\hskip.08\linewidth\hbox to.84\linewidth{#1\ \dotfill\ \hbox to 12mm{\hfil#2\hfil}}\par}

\makeatletter
\newcommand{\OnePiece}{\interlinepenalty=10000 \let\Bal@cr\\\def\\{\Bal@cr*}}      
\makeatother
\newcommand{\TableOf}[2]{\par\addvspace{9pt plus 3pt}{\centering\small{\OnePiece #1\par}\nobreak\vskip 4pt #2\par}\addvspace{9pt plus 3pt}}
\newcommand{\TableFl}[2]{\begin{table}[!htbp]\centering\small{\OnePiece #1\par}\nobreak\vskip 4pt #2\par\end{table}}      

\newcommand{\Dit}[1]{\leavevmode\setbox0=\hbox{#1}\hbox to\wd0{\hfil\quotedblbase\hfil}}
\newcommand{\Fac}[1]{\mathord{\vrule width.4pt height1.7ex depth.55ex\kern.08em\underline{\kern.08em#1\kern.04em}}}
\newcolumntype{d}[1]{D{.}{.}{#1}}
\newcolumntype{L}{>{\displaystyle}l}\newcolumntype{C}{>{\displaystyle}c}\newcolumntype{R}{>{\displaystyle}r}\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1\linewidth}}
\newcommand{\Th}[1]{{\extrarowheight0pt\begin{tabular}{@{}c@{}}#1\end{tabular}}}\newcommand{\Zero}[1]{\smash{#1}}
\newcommand{\TwoBrace}{\smash{\raisebox{-.5\normalbaselineskip}{$\left.\rule[-7pt]{0pt}{16pt}\right\}$}}}
\newcommand{\Between}[1]{\smash{\raisebox{.5\normalbaselineskip}{#1}}}
\newcommand{\FourRows}[1]{\smash{\raisebox{-1.5\normalbaselineskip}{#1$\left\{\rule[-14pt]{0pt}{30pt}\right.$}}}
\makeatletter\renewcommand*\env@matrix{\hskip-\arraycolsep\let\@ifnextchar\new@ifnextchar\array{*\c@MaxMatrixCols C}}
\long\def\@makefntext#1{\lineskiplimit=1.2pt\lineskip=2pt\everypar{\hangindent=1.7em\hangafter=0 }\parindent=1.2em\noindent\hangindent=1.7em\hangafter=1 \hb@xt@1.7em{\hss\@makefnmark\kern.35em}#1}
\makeatother
\zmakeperpage{footnote}\renewcommand{\thefootnote}{\ifnum\value{footnote}>9 \ensuremath{\ifcase\numexpr\value{footnote}-10\relax\mathsection\mathsection\or\mathparagraph\mathparagraph\or\|\|\or{*}{*}{*}\or\dagger\dagger\dagger\or\ddagger\ddagger\ddagger\fi}\else\fnsymbol{footnote}\fi}
\AtBeginDocument{\abovedisplayshortskip=3pt plus 3pt}\allowdisplaybreaks[2]
\newcommand{\Cell}[2]{\vtop{\hsize=#1\parindent=0pt\raggedright\strut#2\strut}}
\newcommand{\PartName}[1]{\par\vskip 9pt\noindent\Series{#1}\par\vskip 4pt\Rule}
\newcommand{\Choice}[3]{\par\vskip 3pt\noindent\hbox to\linewidth{\vtop{\hsize=112mm\parindent=0pt\raggedright\leavevmode{\large\strut\textcolor{Ink}{#1}}\par\vskip 1pt{\small\strut#2\strut\par}}\hfil\vtop{\hsize=40mm\parindent=0pt\raggedleft\sffamily\small\leavevmode\strut#3}}\par\vskip 2pt\Rule}
\newcommand{\SRow}[2]{\par\noindent\hbox to\linewidth{\Cell{44mm}{#1}\hskip5mm\vtop{\hsize=107mm\parindent=0pt\strut#2\strut}\hfil}\par\nobreak\vskip 2pt\Rule\vskip 2pt}
\newcommand{\MRow}[4]{\par\noindent\hbox to\linewidth{\Cell{12mm}{#1}\hskip2mm\Cell{41mm}{#2}\hskip2mm\Cell{47mm}{#3}\hskip2mm\Cell{49mm}{#4}\hfil}\par\nobreak\vskip 1pt\Rule\vskip 1pt}

\newcommand{\KRow}[3]{\par\noindent\hbox to\linewidth{\hbox to 27mm{\small #1\hfil}\vtop{\hsize=\dimexpr\linewidth-39mm\relax\parindent=0pt\raggedright\hangindent=1em\hangafter=1\strut#2\strut}\hfil\Go{#3}{\PageFor{#3}}}\par}
\newcommand{\TocArt}[3]{\par\noindent\hbox to\linewidth{\hbox to 13mm{\hfil#1\hskip 3mm}\vtop{\hsize=\dimexpr\linewidth-25mm\relax\parindent=0pt\raggedright\hangindent=1em\hangafter=1\strut#2\strut}\hfil\Go{#3}{\PageFor{#3}}}\par}
\newcommand{\TocHd}[3]{\par\addvspace{11pt plus 3pt}\Needspace{5\baselineskip}\noindent{\small\color{Ochre}\sffamily\bfseries #1}\par\nobreak\noindent\hbox to\linewidth{\vtop{\hsize=\dimexpr\linewidth-14mm\relax\parindent=0pt\raggedright\leavevmode{\large\color{Ink}\strut#2\strut}}\hfil\Go{#3}{\PageFor{#3}}}\par\nobreak\vskip 2pt\Rule\nobreak\vskip 3pt}

\newcommand{\PRow}[4]{\par\vskip 3pt\noindent\hbox to\linewidth{\hbox to 15mm{\hfil#1\hskip 3mm}\vtop{\hsize=\dimexpr\linewidth-29mm\relax\parindent=0pt\raggedright\strut#2\strut\par\if\relax\detokenize{#3}\relax\else{\footnotesize\textcolor{Faint}{\strut#3\strut}\par}\fi}\hfil\Go{#4}{\PageFor{#4}}}\par}
\newcommand{\TocSec}[3]{\par\noindent\hbox to\linewidth{\hskip #1\relax\vtop{\advance\hsize-#1\relax\advance\hsize-13mm\parindent=0pt\raggedright\hangindent=1em\hangafter=1\strut#2\strut}\hfil\Go{#3}{\PageFor{#3}}}\par}

\makeatletter
\newcommand{\PicAt}[3]{\@namedef{Pic@#1}{{#2}{#3}}}
\let\Pic@graphics\includegraphics
\newcommand{\Pic@use}[3]{\Pic@graphics[#3,page=#2]{#1}}
\renewcommand{\includegraphics}[2][]{\expandafter\expandafter\expandafter\Pic@use\csname Pic@#2\endcsname{#1}}
\makeatother
\PicAt{figures/g1-i-fig01.png}{gibbs-figures.pdf}{1}
\PicAt{figures/g1-i-fig02.png}{gibbs-figures.pdf}{2}
\PicAt{figures/g1-i-fig03.png}{gibbs-figures.pdf}{3}
\PicAt{figures/g1-i-fig04.png}{gibbs-figures.pdf}{4}
\PicAt{figures/g1-i-fig05.png}{gibbs-figures.pdf}{5}
\PicAt{figures/g1-i-fig06.png}{gibbs-figures.pdf}{6}
\PicAt{figures/g1-i-fig07.png}{gibbs-figures.pdf}{7}
\PicAt{figures/g1-i-fig08.png}{gibbs-figures.pdf}{8}
\PicAt{figures/g1-i-fig09.png}{gibbs-figures.pdf}{9}
\PicAt{figures/g1-i-fig10.png}{gibbs-figures.pdf}{10}
\PicAt{figures/g1-i-fig11.png}{gibbs-figures.pdf}{11}
\PicAt{figures/g1-i-fig12.png}{gibbs-figures.pdf}{12}
\PicAt{figures/g1-i-fig13.png}{gibbs-figures.pdf}{13}
\PicAt{figures/g1-i-fig14.png}{gibbs-figures.pdf}{14}
\PicAt{figures/g1-ii-fig01.png}{gibbs-figures.pdf}{15}
\PicAt{figures/g1-ii-fig02.png}{gibbs-figures.pdf}{16}
\PicAt{figures/g1-ii-fig03.png}{gibbs-figures.pdf}{17}
\PicAt{figures/g1-iii-fig01.png}{gibbs-figures.pdf}{18}
\PicAt{figures/g1-iii-fig02.png}{gibbs-figures.pdf}{19}
\PicAt{figures/g1-iii-fig03.png}{gibbs-figures.pdf}{20}
\PicAt{figures/g1-iii-fig04.png}{gibbs-figures.pdf}{21}
\PicAt{figures/g1-iii-fig05.png}{gibbs-figures.pdf}{22}
\PicAt{figures/g1-iii-fig06.png}{gibbs-figures.pdf}{23}
\PicAt{figures/g1-iii-fig07.png}{gibbs-figures.pdf}{24}
\PicAt{figures/g1-iii-fig08.png}{gibbs-figures.pdf}{25}
\PicAt{figures/g1-iii-fig09.png}{gibbs-figures.pdf}{26}
\PicAt{figures/g1-iii-fig10.png}{gibbs-figures.pdf}{27}
\PicAt{figures/g1-iii-fig11.png}{gibbs-figures.pdf}{28}
\PicAt{figures/g1-iii-fig12.png}{gibbs-figures.pdf}{29}
\PicAt{figures/g1-iii-fig13.png}{gibbs-figures.pdf}{30}
\PicAt{figures/g1-iii-fig14.png}{gibbs-figures.pdf}{31}
\PicAt{figures/g1-iii-fig15.png}{gibbs-figures.pdf}{32}
\PicAt{figures/g1-iii-fig16.png}{gibbs-figures.pdf}{33}
\PicAt{figures/portrait.jpg}{gibbs-figures.pdf}{34}

\hypersetup{pdftitle={The Scientific Papers of J. Willard Gibbs},pdfauthor={Josiah Willard Gibbs},pdfsubject={Reading edition of the two volumes of 1906}}
\renewcommand{\GuideLinks}{\quad\Go{notation}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}
\input{titles}
\usepackage{onepass}
\begin{document}
\Drop{cover}{0}{Cover}
\thispagestyle{empty}\noindent\Series{READING EDITION OF THE TWO VOLUMES OF 1906}\par
\vspace*{3mm}
\noindent{\fontsize{27}{33}\selectfont\color{Ink}Josiah Willard Gibbs\par}
\vskip 3mm
\noindent{\fontsize{21}{26}\selectfont\color{Ink}\raggedright The Scientific Papers\par}
\vskip 4mm\Rule\vskip 4mm
\noindent Gibbs taught mathematical physics at Yale until his death in 1903. His papers had appeared in journals that were hard to come by, the largest of them in the \emph{Transactions of the Connecticut Academy}. In 1906 Henry Andrews Bumstead and Ralph Gibbs Van Name brought them together in two volumes. Both are here in one book. Volunteers of \href{https://en.wikisource.org/wiki/Scientific_Papers_of_Josiah_Willard_Gibbs,_Volume_1}{Wikisource} typed them; the \Go{edition}{credits} name them.\par
\PartName{VOLUME I}
\Choice{Thermodynamics}{The diagrams and surfaces of thermodynamics, and \emph{On the Equilibrium of Heterogeneous Substances}: chemical potentials, the phase rule, capillarity, the electrochemical cell}{\PLink{g1-paper-1}{I--IX}}
\PartName{VOLUME II}
\Choice{Dynamics}{A new form of the fundamental formula, and the first note on statistical mechanics}{\PLink{g2-paper-1}{I, II}}
\Choice{Vector Analysis and Multiple Algebra}{The pamphlet that gave us the dot and the cross product, the orbits of planets and comets, and the letters on quaternions}{\PLink{g2-paper-3}{III--X}}
\Choice{The Electromagnetic Theory of Light}{Double refraction, dispersion, and the comparison with the elastic theories}{\PLink{g2-paper-11}{XI--XV}}
\Choice{Miscellaneous Papers}{Reviews, Fourier's series, and the lives of Clausius and H.\,A.~Newton}{\PLink{g2-paper-16}{XVI--XXI}}
\vskip 5mm
\noindent\begin{minipage}[t]{.47\linewidth}\Series{CONTENTS}\par\vskip 5pt\raggedright
\Go{contents}{The thirty papers}\par\Go{sections}{The sections of the longer papers}\par\Go{g1-biography}{Biographical sketch}\par\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\Series{APPENDIX}\par\vskip 5pt\raggedright
\Go{notation}{Notation}\par\Go{misprints}{Misprints of the edition of 1906}\par\Go{edition}{Text, sources and credits}\par\end{minipage}\par
\vfill
\noindent{\small The numbers in the margins are the pages of the edition of 1906. Where the text names a page, an equation, a figure or a numbered paragraph, the number leads there. An M beside a page number leads to the list of misprints. The line at the head of a page leads to the contents and the appendix.\par}
\vskip 3mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{guide}
\Drop{contents}{0}{Contents}
\Banner{CONTENTS}{The papers}
\PartName{VOLUME I}\vskip 3pt
\PRow{}{In place of the preface}{}{g1-preface}
\PRow{}{Biographical sketch, by H. A. Bumstead}{}{g1-biography}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\hskip 15mm{\small\itshape\color{Ink}Thermodynamics}\par\nobreak
\PRow{I.}{Graphical Methods in the Thermodynamics of Fluids}{\textit{Trans. Conn. Acad.}, vol. \textsc{ii}, pp. 309--342, 1873.}{g1-paper-1}
\PRow{II.}{A Method of Geometrical Representation of the Thermodynamic Properties of Substances by means of Surfaces}{\textit{Trans. Conn. Acad.}, vol. \textsc{ii}, pp. 382--404, 1873.}{g1-paper-2}
\PRow{III.}{On the Equilibrium of Heterogeneous Substances}{\textit{Trans. Conn. Acad.}, vol. \textsc{iii}, pp. 108--248, 1876; pp. 343--524, 1878.}{g1-paper-3}
\PRow{IV.}{Abstract of the ``Equilibrium of Heterogeneous Substances''}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xvi}, pp. 441--458, 1878.}{g1-paper-4}
\PRow{V.}{On the Vapor-Densities of Peroxide of Nitrogen, Formic Acid, Acetic Acid, and Perchloride of Phosphorus}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xviii}, pp. 277--293 and 371--387, 1879.}{g1-paper-5}
\PRow{VI.}{On an Alleged Exception to the Second Law of Thermodynamics}{\textit{Science}, vol. \textsc{i}, p. 160, 1883.}{g1-paper-6}
\PRow{VII.}{Electrochemical Thermodynamics. Two Letters to the Secretary of the Electrolysis Committee of the British Association for the Advancement of Science}{\textit{British Association Report}, 1886, pp. 388, 389; 1888, pp. 343--346.}{g1-paper-7}
\PRow{VIII.}{Semi-permeable Films and Osmotic Pressure}{\textit{Nature}, vol. \textsc{lv}, pp. 461, 462, 1897.}{g1-paper-8}
\PRow{IX.}{Unpublished Fragments of a Supplement to the ``Equilibrium of Heterogeneous Substances''}{}{g1-paper-9}
\clearpage
\PartName{VOLUME II}\vskip 3pt
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\hskip 15mm{\small\itshape\color{Ink}Dynamics}\par\nobreak
\PRow{I.}{On the Fundamental Formulae of Dynamics}{\textit{Amer. Jour. Math.}, vol. \textsc{ii}, pp. 49--64, 1879.}{g2-paper-1}
\PRow{II.}{On the Fundamental Formula of Statistical Mechanics with Applications to Astronomy and Thermodynamics. (Abstract)}{\textit{Proc. Amer. Assoc.}, vol. \textsc{xxxiii}, pp. 57, 58, 1884.}{g2-paper-2}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\hskip 15mm{\small\itshape\color{Ink}Vector analysis and multiple algebra}\par\nobreak
\PRow{III.}{Elements of Vector Analysis, Arranged for the Use of Students in Physics}{Not published. Printed, New Haven, pp. 1--36, 1881; pp. 37--83, 1884.}{g2-paper-3}
\PRow{IV.}{On Multiple Algebra. Vice-President's Address before the American Association for the Advancement of Science}{\textit{Proc. Amer. Assoc.}, vol. \textsc{xxxv}, pp. 37--66, 1886.}{g2-paper-4}
\PRow{V.}{On the Determination of Elliptic Orbits from Three Complete Observations}{\textit{Mem. Nat. Acad. Sci.}, vol. \textsc{iv}, part 2, pp. 79--104, 1889.}{g2-paper-5}
\PRow{VI.}{On the Use of the Vector Method in the Determination of Orbits. Letter to the Editor of Klinkerfues' ``Theoretische Astronomie''}{Hitherto unpublished.}{g2-paper-6}
\PRow{VII.}{On the Rôle of Quaternions in the Algebra of Vectors}{\textit{Nature}, vol. \textsc{xliii}, pp. 511--513, 1891.}{g2-paper-7}
\PRow{VIII.}{Quaternions and the ``Ausdehnungslehre''}{\textit{Nature}, vol. \textsc{xliv}, pp. 79--82, 1891.}{g2-paper-8}
\PRow{IX.}{Quaternions and the Algebra of Vectors}{\textit{Nature}, vol. \textsc{xlvii}, pp. 463, 464, 1893.}{g2-paper-9}
\PRow{X.}{Quaternions and Vector Analysis}{\textit{Nature}, vol. \textsc{xlviii}, pp. 364--367, 1893.}{g2-paper-10}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\hskip 15mm{\small\itshape\color{Ink}The electromagnetic theory of light}\par\nobreak
\PRow{XI.}{On Double Refraction and the Dispersion of Colors in Perfectly Transparent Media}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxiii}, pp. 262--275, 1882.}{g2-paper-11}
\PRow{XII.}{On Double Refraction in Perfectly Transparent Media which Exhibit the Phenomena of Circular Polarization}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxiii}, pp. 460--476, 1882.}{g2-paper-12}
\PRow{XIII.}{On the General Equations of Monochromatic Light in Media of Every Degree of Transparency}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxv}, pp. 107--118, 1883.}{g2-paper-13}
\PRow{XIV.}{A Comparison of the Elastic and the Electrical Theories of Light with Respect to the Law of Double Refraction and the Dispersion of Colors}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxxv}, pp. 467--475, 1888.}{g2-paper-14}
\PRow{XV.}{A Comparison of the Electric Theory of Light and Sir William Thomson's Theory of a Quasi-labile Ether}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxxvii}, pp. 129--144, 1889.}{g2-paper-15}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\hskip 15mm{\small\itshape\color{Ink}Miscellaneous papers}\par\nobreak
\PRow{XVI.}{Reviews of Newcomb and Michelson's ``Velocity of Light in Air and Refracting Media'' and of Ketteler's ``Theoretische Optik''}{\textit{Amer. Jour. Sci.}, ser. 3, vol. \textsc{xxxi}, pp. 62--67, 1886.}{g2-paper-16}
\PRow{XVII.}{On the Velocity of Light as Determined by Foucault's Revolving Mirror}{\textit{Nature}, vol. \textsc{xxxiii}, p. 582, 1886.}{g2-paper-17}
\PRow{XVIII.}{Velocity of Propagation of Electrostatic Force}{\textit{Nature}, vol. \textsc{liii}, p. 509, 1896.}{g2-paper-18}
\PRow{XIX.}{Fourier's Series}{\textit{Nature}, vol. \textsc{lix}, pp. 200 and 606, 1898--99.}{g2-paper-19}
\PRow{XX.}{Rudolf Julius Emanuel Clausius}{\textit{Proc. Amer. Acad.}, new series, vol. \textsc{xvi}, pp. 458--465, 1889.}{g2-paper-20}
\PRow{XXI.}{Hubert Anson Newton}{\textit{Amer. Jour. Sci.}, ser. 4, vol. \textsc{iii}, pp. 359--376, 1897.}{g2-paper-21}
\PartName{APPENDIX}\vskip 3pt
\PRow{}{Notation}{}{notation}
\PRow{}{Misprints of the edition of 1906}{}{misprints}
\PRow{}{Text, sources and credits}{}{edition}
\clearpage
\Drop{sections}{1}{The sections}
\Banner{CONTENTS}{The sections of the longer papers}
\begingroup\small\parskip=.6pt plus .4pt
\PartName{VOLUME I}
\TocHd{I.}{Graphical Methods in the Thermodynamics of Fluids}{g1-paper-1}
\TocSec{0mm}{Quantities and Relations which are to be represented by the Diagram}{g1-1-s1}
\TocSec{0mm}{Fundamental Idea and General Properties of the Diagram}{g1-1-s2}
\TocSec{0mm}{The Entropy-temperature Diagram compared with that in ordinary use}{g1-1-s3}
\TocSec{6mm}{Considerations independent of the nature of the body in question}{g1-1-s4}
\TocSec{6mm}{Case of a perfect gas}{g1-1-s5}
\TocSec{6mm}{Case of condensable vapors}{g1-1-s6}
\TocSec{0mm}{Diagrams in which the Isometrics, Isopiestics, Isothermals, Isodynamics and Isentropics of a Perfect Gas are all Straight Lines}{g1-1-s7}
\TocSec{0mm}{The Volume-entropy Diagram}{g1-1-s8}
\TocSec{0mm}{Arrangement of the Isometric, Isopiestic, Isothermal and Isentropic about a Point}{g1-1-s9}
\TocHd{II.}{A Method of Geometrical Representation of the Thermodynamic Properties of Substances by means of Surfaces}{g1-paper-2}
\TocSec{6mm}{Representation of Volume, Entropy, Energy, Pressure, and Temperature}{g1-2-s1}
\TocSec{6mm}{Nature of that Part of the Surface which represents States which are not Homogeneous}{g1-2-s2}
\TocSec{6mm}{Properties of the Surface relating to Stability of Thermodynamic Equilibrium}{g1-2-s3}
\TocSec{6mm}{Leading Features of the Thermodynamic Surface for Substances which take the forms of Solid, Liquid, and Vapor}{g1-2-s4}
\TocSec{6mm}{Problems relating to the Surface of Dissipated Energy}{g1-2-s5}
\TocHd{III.}{On the Equilibrium of Heterogeneous Substances}{g1-paper-3}
\TocSec{0mm}{Criteria of Equilibrium and Stability}{g1-3-s1}
\TocSec{0mm}{The Conditions of Equilibrium for Heterogeneous Masses in Contact when Uninfluenced by Gravity, Electricity, Distortion of the Solid Masses, or Capillary Tensions}{g1-3-s2}
\TocSec{6mm}{Conditions relating to the Equilibrium between the initially existing Homogeneous Parts of the given Mass}{g1-3-s3}
\TocSec{6mm}{Conditions relating to the possible Formation of Masses Unlike any Previously Existing}{g1-3-s4}
\TocSec{6mm}{Effect of Solidity of any Part of the given Mass}{g1-3-s5}
\TocSec{6mm}{Effect of Additional Equations of Condition}{g1-3-s6}
\TocSec{6mm}{Effect of a Diaphragm (Equilibrium of Osmotic Forces)}{g1-3-s7}
\TocSec{0mm}{Definition and Properties of Fundamental Equations}{g1-3-s8}
\TocSec{6mm}{On the quantities $\psi$, $\chi$, $\zeta$}{g1-3-s9}
\TocSec{0mm}{Potentials}{g1-3-s10}
\TocSec{0mm}{On Coexistent Phases of Matter}{g1-3-s11}
\TocSec{6mm}{Concerning $n + 1$ Coexistent Phases}{g1-3-s12}
\TocSec{6mm}{Concerning Cases in which the Number of Coexistent Phases is less than $n$ + 1}{g1-3-s13}
\TocSec{0mm}{Internal Stability of Homogeneous Fluids as indicated by Fundamental Equations}{g1-3-s14}
\TocSec{6mm}{Stability in respect to Continuous Changes of Phase}{g1-3-s15}
\TocSec{0mm}{Geometrical Illustrations}{g1-3-s16}
\TocSec{6mm}{Surfaces in which the Composition of the Body represented is Constant}{g1-3-s17}
\TocSec{6mm}{Surfaces and Curves in which the Composition of the Body represented is Variable and its Temperature and Pressure are Constant}{g1-3-s18}
\TocSec{0mm}{Critical Phases}{g1-3-s19}
\TocSec{0mm}{On the Values of the Potentials when the Quantity of one of the Components is very small}{g1-3-s20}
\TocSec{0mm}{On Certain Points relating to the Molecular Constitution of Bodies}{g1-3-s21}
\TocSec{0mm}{The Conditions of Equilibrium for Heterogeneous Masses under the Influence of Gravity}{g1-3-s22}
\TocSec{6mm}{Method of treating the preceding problem, in which the elements of volume are regarded as fixed}{g1-3-s23}
\TocSec{0mm}{Fundamental Equations of Ideal Gases and Gas-Mixtures}{g1-3-s24}
\TocSec{6mm}{Inferences in regard to Potentials in Liquids and Solids}{g1-3-s25}
\TocSec{6mm}{Considerations relating to the Increase of Entropy due to the Mixture of Gases by Diffusion}{g1-3-s26}
\TocSec{6mm}{The Phases of Dissipated Energy of an Ideal Gas-mixture with Components which are Chemically Related}{g1-3-s27}
\TocSec{6mm}{Gas-mixtures with Convertible Components}{g1-3-s28}
\TocSec{0mm}{The Conditions of Internal and External Equilibrium for Solids in contact with Fluids with regard to all possible States of Strain of the Solids}{g1-3-s29}
\TocSec{6mm}{Fundamental Equations for Solids}{g1-3-s30}
\TocSec{6mm}{Concerning Solids which absorb Fluids}{g1-3-s31}
\TocSec{0mm}{Influence of Surfaces of Discontinuity upon the Equilibrium of Heterogeneous Masses.---Theory of Capillarity}{g1-3-s32}
\TocSec{6mm}{Fundamental Equations for Surfaces of Discontinuity between Fluid Masses}{g1-3-s33}
\TocSec{6mm}{On the Experimental Determination of Fundamental Equations for Surfaces of Discontinuity between Fluid Masses}{g1-3-s34}
\TocSec{6mm}{Fundamental Equations for Plane Surfaces of Discontinuity between Fluid Masses}{g1-3-s35}
\TocSec{6mm}{Concerning the Stability of Surfaces of Discontinuity between Fluid Masses}{g1-3-s36}
\TocSec{6mm}{On the Possibility of the Formation of a Fluid of different Phase within any Homogeneous Fluid}{g1-3-s37}
\TocSec{6mm}{On the Possible Formation at the Surface where two different Homogeneous Fluids meet of a Fluid of different Phase from either}{g1-3-s38}
\TocSec{6mm}{Substitution of Pressures for Potentials in Fundamental Equations for Surfaces}{g1-3-s39}
\TocSec{6mm}{Thermal and Mechanical Relations pertaining to the Extension of a Surface of Discontinuity}{g1-3-s40}
\TocSec{6mm}{Impermeable Films}{g1-3-s41}
\TocSec{6mm}{The Conditions of Internal Equilibrium for a System of Heterogeneous Fluid Masses without neglect of the Influence of the Surfaces of Discontinuity or of Gravity}{g1-3-s42}
\TocSec{6mm}{On the Possibility of the Formation of a New Surface of Discontinuity where several Surfaces of Discontinuity meet}{g1-3-s43}
\TocSec{6mm}{The Conditions of Stability for Fluids relating to the Formation of a New Phase at a Line in which Three Surfaces of Discontinuity meet}{g1-3-s44}
\TocSec{6mm}{The Condition of Stability for Fluids relating to the Formation of a New Phase at a Point where the Vertices of Four Different Masses meet}{g1-3-s45}
\TocSec{6mm}{Liquid Films}{g1-3-s46}
\TocSec{6mm}{Surfaces of Discontinuity between Solids and Fluids}{g1-3-s47}
\TocSec{0mm}{Modification of the Conditions of Equilibrium by Electromotive Force.---Theory of a Perfect Electro-Chemical Apparatus}{g1-3-s48}
\TocSec{6mm}{General Properties of a Perfect Electro-chemical Apparatus}{g1-3-s49}
\TocSec{0mm}{Synopsis of subjects treated}{g1-3-s50}
\TocHd{IX.}{Unpublished Fragments of a Supplement to the ``Equilibrium of Heterogeneous Substances''}{g1-paper-9}
\TocSec{0mm}{On the Values of Potentials in Liquids for Substances which form but a Small Part of the whole Mass}{g1-9-s1}
\TocSec{0mm}{[On the Equations of Electric Motion.]}{g1-9-s2}
\par\Needspace{12\baselineskip}
\PartName{VOLUME II}
\TocHd{I.}{On the Fundamental Formulae of Dynamics}{g2-paper-1}
\TocSec{6mm}{Comparison of the New Formula with the Statical Principle of Virtual Velocities.---Case of Discontinuous Changes of Velocity}{g2-1-s1}
\TocSec{6mm}{Transformation of the New Formula}{g2-1-s2}
\TocSec{6mm}{Deduction of other Properties of Motion}{g2-1-s3}
\TocSec{6mm}{Particular Equations of Motion}{g2-1-s4}
\TocHd{III.}{Elements of Vector Analysis, Arranged for the Use of Students in Physics}{g2-paper-3}
\TocSec{0mm}{Chapter I. Concerning the algebra of vectors}{g2-3-s1}
\TocSec{6mm}{Fundamental Notions}{g2-3-s2}
\TocSec{6mm}{Reversal of Direction, Scalar Multiplication and Division}{g2-3-s3}
\TocSec{6mm}{Addition and Subtraction of Vectors}{g2-3-s4}
\TocSec{6mm}{Direct and Skew Products of Vectors}{g2-3-s5}
\TocSec{0mm}{Chapter II. Concerning the differential and integral calculus of vectors}{g2-3-s6}
\TocSec{6mm}{Functions of Position in Space}{g2-3-s7}
\TocSec{6mm}{$\nabla$, $\nabla.,$ and $\nabla \times$ applied to Functions of Functions of Position}{g2-3-s8}
\TocSec{6mm}{Combinations of the Operators $\nabla$, $\nabla.,$ and $\nabla \times .$}{g2-3-s9}
\TocSec{6mm}{Transformation of Definite Integrals}{g2-3-s10}
\TocSec{6mm}{Integration of Differential Equations}{g2-3-s11}
\TocSec{6mm}{Minimum Values of the Volume-integral $\iiint u \omega . \omega dv.$ (Thomson's Theorems.)}{g2-3-s12}
\TocSec{6mm}{Potentials, Newtonians, Laplacians}{g2-3-s13}
\TocSec{0mm}{Chapter III. Concerning linear vector functions}{g2-3-s14}
\TocSec{0mm}{Rotations and Strains}{g2-3-s15}
\TocSec{0mm}{Chapter IV. (Supplementary to Chapter II.) Concerning the differential and integral calculus of vectors}{g2-3-s16}
\TocSec{0mm}{Chapter V. Concerning transcendental functions of dyadics}{g2-3-s17}
\TocSec{0mm}{Note on bivector analysis}{g2-3-s18}
\TocHd{V.}{On the Determination of Elliptic Orbits from Three Complete Observations}{g2-paper-5}
\TocSec{0mm}{Derivation of the Fundamental Equation}{g2-5-s1}
\TocSec{0mm}{Solution of the Fundamental Equation}{g2-5-s2}
\TocSec{0mm}{Correction of the Fundamental Equation}{g2-5-s3}
\TocSec{0mm}{Determination of the Orbit from the Three Positions and the Intervals of Time}{g2-5-s4}
\TocSec{0mm}{Summary of formulæ, with directions for use}{g2-5-s5}
\TocSec{6mm}{I. Preliminary computations relating to the intervals of time}{g2-5-rI}
\TocSec{6mm}{II. Preliminary computations relating to the first observation}{g2-5-rII}
\TocSec{6mm}{Preliminary computations relating to the second and third observations}{g2-5-s8}
\TocSec{6mm}{III. Equations of the first hypothesis}{g2-5-rIII}
\TocSec{6mm}{IV. Calculations relating to differential coefficients}{g2-5-rIV}
\TocSec{6mm}{V. Corrections of the geocentric distances}{g2-5-rV}
\TocSec{6mm}{VI. Successive corrections}{g2-5-rVI}
\TocSec{6mm}{VII. Test of the first hypothesis}{g2-5-rVII}
\TocSec{6mm}{VIII. For the second hypothesis}{g2-5-rVIII}
\TocSec{6mm}{Third hypothesis}{g2-5-s15}
\TocSec{6mm}{IX. Determination of the ellipse}{g2-5-rIX}
\TocSec{6mm}{X. Time of perihelion passage}{g2-5-rX}
\TocSec{6mm}{XI. For an ephemeris}{g2-5-rXI}
\TocSec{6mm}{XII. When an approximate orbit is known in advance}{g2-5-rXII}
\TocSec{0mm}{Numerical Example}{g2-5-s20}
\TocHd{XVI.}{Reviews of Newcomb and Michelson's ``Velocity of Light in Air and Refracting Media'' and of Ketteler's ``Theoretische Optik''}{g2-paper-16}
\TocSec{0mm}{Theoretische Optik, gegründet auf das Bessel-Sellmeier'sche Princip, zugleich mit den experimentellen Belegen}{g2-16-s1}
\par\endgroup\clearpage

\pagestyle{text}
\VolH{g1}{Volume I}{Volume I. Thermodynamics}
\begin{center}\color{Ink}\vspace*{13mm}{\LARGE THE}\par\vskip 5mm{\Huge SCIENTIFIC PAPERS}\par\vskip 9mm{\small OF}\par\vskip 9mm{\LARGE J. WILLARD GIBBS, \textsc{Ph.D., LL.D.}}\par\vskip 3mm
{\footnotesize FORMERLY PROFESSOR OF MATHEMATICAL PHYSICS IN YALE UNIVERSITY\par}\vskip 17mm{\large\itshape IN TWO VOLUMES}\par\vskip 15mm{\large VOL. I.\\[4pt]THERMODYNAMICS}\par\vskip 12mm{\small\itshape WITH PORTRAIT}\par\vskip 17mm LONGMANS, GREEN, AND CO.\\[2pt]{\small 39 PATERNOSTER ROW, LONDON\\NEW YORK AND BOMBAY\\1906}\end{center}
\clearpage
\noindent\vbox to\textheight{\vfil\centering\AtKey{portrait}\adjustbox{max width=.74\linewidth}{\includegraphics{figures/portrait.jpg}}\par\vfil\vfil}
\clearpage
\MatterH{g1-preface}{IN PLACE OF THE PREFACE.}

\noindent Henry Andrews Bumstead and Ralph Gibbs Van~Name edited these two volumes in 1906. They hold every printed paper of Gibbs that the two knew of and some pages from his manuscripts, but not his \textit{Elementary Principles in Statistical Mechanics} (1902), nor the \textit{Vector Analysis} (1901) that E.~B.~Wilson made from his lectures. A few corrections from Gibbs's own copies stand in the text without a mark. The editors' preface and their notes are left out here, and the words in square brackets are ours.\par
\clearpage
\MatterH{g1-biography}{\Pg{g1-xiii}{xiii}JOSIAH WILLARD GIBBS.}

\Centre{First printed in the \textit{American Journal of Science}, fourth series, vol.~16 (September 1903). Bumstead added to it for the edition of 1906.}

\textsc{Josiah Willard Gibbs} was born in New Haven, Connecticut, February 11, 1839, and died in the same city, April 28, 1903. He was descended from Robert Gibbs, the fourth son of Sir Henry Gibbs of Honington, Warwickshire, who came to Boston about 1658. One of Robert Gibbs's grandsons, Henry Gibbs, in 1747 married Katherine, daughter of the Hon. Josiah Willard, Secretary of the Province of Massachusetts, and of the descendants of this couple, in various parts of the country, no fewer than six have borne the name Josiah Willard Gibbs.

The subject of this memorial was the fourth child and only son of Josiah Willard Gibbs, Professor of Sacred Literature in the Yale Divinity School from 1824 to 1861, and of his wife, Mary Anna, daughter of Dr. John Van Cleve of Princeton, N.J. The elder Professor Gibbs was remarkable among his contemporaries for profound scholarship, for unusual modesty, and for the conscientious and painstaking accuracy which characterized all of his published work. The following brief extracts from a discourse commemorative of his life, by Professor George P. Fisher, can hardly fail to be of interest to those who are familiar with the work of his distinguished son: ``One who should look simply at the writings of Mr. Gibbs, where we meet only with naked, laboriously classified, skeleton-like statements of scientific truth, might judge him to be devoid of zeal even in his favorite pursuit. But there was a deep fountain of feeling that did not appear in these curiously elaborated essays.\,.\,.\,. Of the science of comparative grammar, as I am informed by those most competent to judge, he is to be considered in relation to the scholars of this country as the leader.'' Again, in speaking of his unfinished translation of Gesenius's \textit{Hebrew Lexicon}: ``But with his wonted thoroughness, he could not leave a word until he had made the article upon it perfect, sifting what the author had written by independent investigations of his own.''

The ancestry of the son presents other points of interest. On his
\Pg{g1-xiv}{xiv}father's side we find an unbroken line of six college graduates. Five of these were graduates of Harvard,---President Samuel Willard, his son Josiah Willard, the great grandfather, grandfather and father of the elder Professor Gibbs, who was himself a graduate of Yale. Among his mother's ancestors were two more Yale graduates, one of whom, Rev. Jonathan Dickinson, was the first President of the College of New Jersey.

Josiah Willard Gibbs, the younger, entered Yale College in 1854 and was graduated in 1858, receiving during his college course several prizes for excellence in Latin and Mathematics; during the next five years he continued his studies in New Haven, and in 1863 received the degree of doctor of philosophy and was appointed a tutor in the college for a term of three years. During the first two years of his tutorship he taught Latin and in the third year Natural Philosophy, in both of which subjects he had gained marked distinction as an undergraduate. At the end of his term as tutor he went abroad with his sisters, spending the winter of 1866--67 in Paris and the following year in Berlin, where he heard the lectures of Magnus and other teachers of physics and mathematics. In 1868 he went to Heidelberg, where Kirchhoff and Helmholtz were then stationed, returning to New Haven in June, 1869. Two years later he was appointed Professor of Mathematical Physics in Yale College, a position which he held until the time of his death.

It was not until 1873, when he was thirty-four years old, that he gave to the world, by publication, evidence of his extraordinary powers as an investigator in mathematical physics. In that year two papers appeared in the \textit{Transactions of the Connecticut Academy}, the first being entitled ``Graphical Methods in the Thermodynamics of Fluids,'' and the second ``A Method of Geometrical Representation of the Thermodynamic Properties of Substances by Means of Surfaces.'' These were followed in 1876 and 1878 by the two parts of the great paper ``On the Equilibrium of Heterogeneous Substances,'' which is generally, and probably rightly, considered his most important contribution to physical science, and which is unquestionably among the greatest and most enduring monuments of the wonderful scientific activity of the nineteenth century. The first two papers of this series, although somewhat overshadowed by the third, are themselves very remarkable and valuable contributions to the theory of thermodynamics; they have proved useful and fertile in many direct ways, and, in addition, it is difficult to see how, without them, the third could have been written. In logical development the three are very closely connected, and methods first brought forward in the earlier papers are used continually in the third.

Professor Gibbs was much inclined to the use of geometrical
\Pg{g1-xv}{xv}illustrations, which he employed as symbols and aids to the imagination, rather than the mechanical models which have served so many great investigators; such models are seldom in complete correspondence with the phenomena they represent, and Professor Gibbs's tendency toward rigorous logic was such that the discrepancies apparently destroyed for him the usefulness of the model. Accordingly he usually had recourse to the geometrical representation of his equations, and this method he used with great ease and power. With this inclination, it is probable that he made much use, in his study of thermodynamics, of the volume-pressure diagram, the only one which, up to that time, had been used extensively. To those who are acquainted with the completeness of his investigation of any subject which interested him, it is not surprising that his first published paper should have been a careful study of all the different diagrams which seemed to have any chance of being useful. Of the new diagrams which he first described in this paper, the simplest, in some respects, is that in which entropy and temperature are taken as coordinates; in this, as in the familiar volume-pressure diagram, the work or heat of any cycle is proportional to its area in any part of the plane; for many purposes it is far more perspicuous than the older diagram, and it has found most important practical applications in the study of the steam engine. The diagram, however, to which Professor Gibbs gave most attention was the volume-entropy diagram, which presents many advantages when the properties of bodies are to be studied, rather than the work they do or the heat they give out. The chief reason for this superiority is that volume and entropy are both proportional to the quantity of substance, while pressure and temperature are not; the representation of coexistent states is thus especially clear, and for many purposes the gain in this direction more than counter-balances the loss due to the variability of the scale of work and heat. No diagram of constant scale can, for example, adequately represent the triple state where solid, liquid and vapor are all present; nor, without confusion, can it represent the states of a substance which, like water, has a maximum density; in these and in many other cases the volume-entropy diagram is superior in distinctness and convenience.

In the second paper the consideration of graphical methods in thermodynamics was extended to diagrams in three dimensions. James Thomson had already made this extension to the volume-pressure diagram by erecting the temperature as the third coordinate, these three immediately cognizable quantities giving a surface whose interpretation is most simple from elementary considerations, but which, for several reasons, is far less convenient and fertile of results than one in which the coordinates are thermodynamic quantities less directly known. In fact, if the general relation between the volume, entropy
\Pg{g1-xvi}{xvi}and energy of any body is known, the relation between the volume, pressure and temperature may be immediately deduced by differentiation; but the converse is not true, and thus a knowledge of the former relation gives more complete information of the properties of a substance than a knowledge of the latter. Accordingly Gibbs chooses as the three coordinates the volume, entropy and energy and, in a masterly manner, proceeds to develop the properties of the resulting surface, the geometrical conditions for equilibrium, the criteria for its stability or instability, the conditions for coexistent states and for the critical state; and he points out, in several examples, the great power of this method for the solution of thermodynamic problems. The exceptional importance and beauty of this work by a hitherto unknown writer was immediately recognized by Maxwell, who, in the last years of his life, spent considerable time in carefully constructing, with his own hands, a model of this surface, a cast of which, very shortly before his death, he sent to Professor Gibbs.

One property of this three dimensional diagram (analogous to that mentioned in the case of the plane volume-entropy diagram) proved to be of capital importance in the development of Gibbs's future work in thermodynamics; the volume, entropy and energy of a mixture of portions of a substance in different states (whether in equilibrium or not), are the sums of the volumes, entropies and energies of the separate parts, and, in the diagram, the mixture is represented by a single point which may be found from the separate points, representing the different portions, by a process like that of finding centers of gravity. In general this point is not in the surface representing the stable states of the substance, but within the solid bounded by this surface, and its distance from the surface, taken parallel to the axis of energy, represents the available energy of the mixture. This possibility of representing the properties of mixtures of different states of the same substance immediately suggested that mixtures of substances differing in chemical composition, as well as in physical state, might be treated in a similar manner; in a note at the end of the second paper the author clearly indicates the possibility of doing so, and there can be little doubt that this was the path by which he approached the task of investigating the conditions of chemical equilibrium, a task which he was destined to achieve in such a magnificent manner and with such advantage to physical science.

In the discussion of chemically homogeneous substances in the first two papers, frequent use had been made of the principle that such a substance will be in equilibrium if, when its energy is kept constant, its entropy cannot increase; at the head of the third paper the author puts the famous statement of Clausius: ``Die Energie der Welt ist constant. Die Entropie der Welt strebt einem Maximum zu.'' He
\Pg{g1-xvii}{xvii}proceeds to show that the above condition for equilibrium, derived from the two laws of thermodynamics, is of universal application, carefully removing one restriction after another, the first to go being that the substance shall be chemically homogeneous. The important analytical step is taken of introducing as variables in the fundamental differential equation, the masses of the constituents of the heterogeneous body; the differential coefficients of the energy with respect to these masses are shown to enter the conditions of equilibrium in a manner entirely analogous to the ``intensities,'' pressure and temperature, and these coefficients are called potentials. Constant use is made of the analogies with the equations for homogeneous substances, and the analytical processes are like those which a geometer would use in extending to $n$ dimensions the geometry of three.

It is quite out of the question to give, in brief compass, anything approaching an adequate outline of this remarkable work. It is universally recognized that its publication was an event of the first importance in the history of chemistry, that in fact it founded a new department of chemical science which, in the words of M. Le Chatelier, is becoming comparable in importance with that created by Lavoisier. Nevertheless it was a number of years before its value was generally known; this delay was due largely to the fact that its mathematical form and rigorous deductive processes make it difficult reading for any one, and especially so for students of experimental chemistry whom it most concerns; twenty-five years ago there was relatively only a small number of chemists who possessed sufficient mathematical knowledge to read easily even the simpler portions of the paper. Thus it came about that a number of natural laws of great importance which were, for the first time, clearly stated in this paper were subsequently, during its period of neglect, discovered by others, sometimes from theoretical considerations, but more often by experiment. At the present time, however, the great value of its methods and results are fully recognized by all students of physical chemistry. It was translated into German in 1891 by Professor Ostwald and into French in 1899 by Professor Le Chatelier; and, although so many years had passed since its original publication, in both cases the distinguished translators give, as their principal reason for undertaking the task, not the historical interest of the memoir, but the many important questions which it discusses and which have not even yet been worked out experimentally. Many of its theorems have already served as starting points or guides for experimental researches of fundamental consequence; others, such as that which goes under the name of the ``Phase Rule,'' have served to classify and explain, in a simple and logical manner, experimental facts of much apparent complexity; while still others, such as the theories of catalysis, of solid solutions,
\Pg{g1-xviii}{xviii}and of the action of semi-permeable diaphragms and osmotic pressure, showed that many facts, which had previously seemed mysterious and scarcely capable of explanation, are in fact simple, direct and necessary consequences of the fundamental laws of thermodynamics. In the discussion of mixtures in which some of the components are present only in very small quantity (of which the most interesting cases at present are dilute solutions) the theory is carried as far as is possible from \textit{à priori} considerations; at the time the paper was written the lack of experimental facts did not permit the statement, in all its generality, of the celebrated law which was afterward discovered by van't Hoff; but the law is distinctly stated for solutions of gases as a direct consequence of Henry's law and, while the facts at the author's disposal did not permit a further extension, he remarks that there are many indications ``that the law expressed by these equations has a very general application.''

It is not surprising that a work containing results of such consequence should have excited the profoundest admiration among students of the physical sciences; but even more remarkable than the results, and perhaps of even greater service to science, are the methods by which they were attained; these do not depend upon special hypotheses as to the constitution of matter or any similar assumption, but the whole system rests directly upon the truth of certain experiential laws which possess a very high degree of probability. To have obtained the results embodied in these papers in any manner would have been a great achievement; that they were reached by a method of such logical austerity is a still greater cause for wonder and admiration. And it gives to the work a degree of certainty and an assurance of permanence, in form and matter, which is not often found in investigations so original in character.

In lecturing to students upon mathematical physics, especially in the theory of electricity and magnetism, Professor Gibbs felt, as so many other physicists in recent years have done, the desirability of a vector algebra by which the more or less complicated space relations, dealt with in many departments of physics, could be conveniently and perspicuously expressed; and this desire was especially active in him on account of his natural tendency toward elegance and conciseness of mathematical method. He did not, however, find in Hamilton's system of quaternions an instrument altogether suited to his needs, in this respect sharing the experience of other investigators who have, of late years, seemed more and more inclined, for practical purposes, to reject the quaternionic analysis, notwithstanding its beauty and logical completeness, in favor of a simpler and more direct treatment of the subject. For the use of his students, Professor Gibbs privately
\Pg{g1-xix}{xix}printed in 1881 and 1884 a very concise account of the vector analysis which he had developed, and this pamphlet was to some extent circulated among those especially interested in the subject. In the development of this system the author had been led to study deeply the \textit{Ausdehnungslehre} of Grassmann, and the subject of multiple algebra in general; these investigations interested him greatly up to the time of his death, and he has often remarked that he had more pleasure in the study of multiple algebra than in any other of his intellectual activities. His rejection of quaternions, and his championship of Grassmann's claim to be considered the founder of modern algebra, led to some papers of a somewhat controversial character, most of which appeared in the columns of \textit{Nature}. When the utility of his system as an instrument for physical research had been proved by twenty years' experience of himself and of his pupils, Professor Gibbs consented, though somewhat reluctantly, to its formal publication in much more extended form than in the original pamphlet. As he was at that time wholly occupied with another work, the task of preparing this treatise for publication was entrusted to one of his students, Dr. E. B. Wilson, whose very successful accomplishment of the work entitles him to the gratitude of all who are interested in the subject.

The reluctance of Professor Gibbs to publish his system of vector analysis certainly did not arise from any doubt in his own mind as to its utility, or the desirability of its being more widely employed; it seemed rather to be due to the feeling that it was not an original contribution to mathematics, but was rather an adaptation, for special purposes, of the work of others. Of many portions of the work this is of course necessarily true, and it is rather by the selection of methods and by systematization of the presentation that the author has served the cause of vector analysis. But in the treatment of the linear vector function and the theory of dyadics to which this leads, a distinct advance was made which was of consequence not only in the more restricted field of vector analysis, but also in the broader theory of multiple algebra in general.

\Pg{g1-xx}{xx}[The print has here three paragraphs on the theory of dyadics by Professor Percey F. Smith, from the \textit{Bulletin of the American Mathematical Society,} vol.~\textsc{x}, p.~34 (October, 1903). They are left out in this copy.]

\Pg{g1-xxi}{xxi}Professor Gibbs was much interested in the application of vector analysis to some of the problems of astronomy, and gave examples of such application in a paper, ``On the Determination of Elliptic Orbits from Three Complete Observations'' (\textit{Mem. Nat. Acad. Sci.,} vol.~iv, pt. 2, pp.~79--104). The methods developed in this paper were afterwards applied by Professors W. Beebe and A. W. Phillips\footnote{\textit{Astronomical Journal}, vol.~ix, pp.~114--117, 121--124, 1889.} to the computation of the orbit of Swift's comet (1880 V) from three observations, which gave a very critical test of the method. They found that Gibbs's method possessed distinct advantages over those of Gauss and Oppolzer; the convergence of the successive approximations was more rapid and the labor of preparing the fundamental equations for solution much less. These two papers were translated by Buchholz and incorporated in the second edition of Klinkerfues' \textit{Theoretische Astronomie}.

Between the years 1882 and 1889, five papers appeared in \textit{The American Journal of Science} upon certain points in the electromagnetic theory of light and its relations to the various elastic theories. These are remarkable for the entire absence of special hypotheses as to the connection between ether and matter, the only supposition made as to the constitution of matter being that it is fine-grained with reference to the wave-length of light, but not infinitely fine-grained, and that it does disturb in some manner the electrical fluxes in the ether. By methods whose simplicity and directness recall his thermodynamic investigations, the author shows in the first of these articles that, in the case of perfectly transparent media, the theory not only accounts for the dispersion of colors (including the ``dispersion of the optic axes'' in doubly refracting media), but also leads to Fresnel's laws of double refraction for any particular wave-length without neglect of the small quantities which determine the dispersion of colors. He proceeds in the second paper to show that circular and elliptical polarization are explained by taking into account quantities of a still higher order, and that these in turn do not disturb the explanation of any of the other known phenomena; and in the third paper he deduces, in a very rigorous manner, the general equations of monochromatic light in media of every degree of transparency, arriving
\Pg{g1-xxii}{xxii}at equations somewhat different from those of Maxwell in that they do not contain explicitly the dielectric constant and conductivity as measured electrically, thus avoiding certain difficulties (especially in regard to metallic reflection) which the theory as originally stated had encountered; and it is made clear that ``a point of view more in accordance with what we know of the molecular constitution of bodies will give that part of the ordinary theory which is verified by experiment, without including that part which is in opposition to observed facts.'' Some experiments of Professor C. S. Hastings in 1888 (which showed that the double refraction in Iceland spar conformed to Huyghens's law to a degree of precision far exceeding that of any previous verification) again led Professor Gibbs to take up the subject of optical theories in a paper which shows, in a remarkably simple manner, from elementary considerations, that this result and also the general character of the facts of dispersion are in strict accord with the electrical theory, while no one of the elastic theories which had, at that time, been proposed could be reconciled with these experimental results. A few months later upon the publication of Sir William Thomson's theory of an infinitely compressible ether, it became necessary to supplement the comparison by taking account of this theory also. It is not subject to the insuperable difficulties which beset the other elastic theories, since its equations and surface conditions for perfectly homogeneous and transparent media are identical in form with those of the electrical theory, and lead in an equally direct manner to Fresnel's construction for doubly-refracting media, and to the proper values for the intensities of the reflected and refracted light. But Gibbs shows that, in the case of a fine-grained medium, Thomson's theory does not lead to the known facts of dispersion without unnatural and forced hypotheses, and that in the case of metallic reflection it is subject to similar difficulties; while, on the other hand, ``it may be said for the electrical theory that it is not obliged to invent hypotheses, but only to apply the laws furnished by the science of electricity, and that it is difficult to account for the coincidences between the electrical and optical properties of media unless we regard the motions of light as electrical.''
Of all the arguments (from theoretical grounds alone) for excluding all other theories of light except the electrical, these papers furnish the simplest, most philosophical, and most conclusive with which the present writer is acquainted; and it seems likely that the considerations advanced in them would have sufficed to firmly establish this theory even if the experimental discoveries of Hertz had not supplied a more direct proof of its validity.

In his last work, \textit{Elementary Principles in Statistical Mechanics,}
\Pg{g1-xxiii}{xxiii}Professor Gibbs returned to a theme closely connected with the subjects of his earliest publications. In these he had been concerned with the development of the consequences of the laws of thermodynamics which are accepted as given by experience; in this empirical form of the science, heat and mechanical energy are regarded as two distinct entities, mutually convertible of course with certain limitations, but essentially different in many important ways. In accordance with the strong tendency toward unification of causes, there have been many attempts to bring these two things under the same category; to show, in fact, that heat is nothing more than the purely mechanical energy of the minute particles of which all sensible matter is supposed to be made up, and that the extra-dynamical laws of heat are consequences of the immense number of independent mechanical systems in any body,---a number so great that, to human observation, only certain averages and most probable effects are perceptible. Yet in spite of dogmatic assertions, in many elementary books and popular expositions, that ``heat is a mode of molecular motion,'' these attempts have not been entirely successful, and the failure has been signalized by Lord Kelvin as one of the clouds upon the history of science in the nineteenth century. Such investigations must deal with the mechanics of systems of an immense number of degrees of freedom and (since we are quite unable in our experiments to identify or follow individual particles), in order to compare the results of the dynamical reasoning with observation, the processes must be statistical in character. The difficulties of such processes have been pointed out more than once by Maxwell, who, in a passage which Professor Gibbs often quoted, says that serious errors have been made in such inquiries by men whose competency in other branches of mathematics was unquestioned.

On account, then, of the difficulties of the subject and of the profound importance of results which can be reached by no other known method, it is of the utmost consequence that the principles and processes of statistical mechanics should be put upon a firm and certain foundation. That this has now been accomplished there can be no doubt, and there will be little excuse in the future for a repetition of the errors of which Maxwell speaks; moreover, theorems have been discovered and processes devised which will render easier the task of every future student of this subject, as the work of Lagrange did in the case of ordinary mechanics.

The greater part of the book is taken up with this general development of the subject without special reference to the problems of rational thermodynamics. At the end of the twelfth chapter the author has in his hands a far more perfect weapon for attacking such problems than any previous investigator has possessed, and its
\Pg{g1-xxiv}{xxiv}triumphant use in the last three chapters shows that such purely mechanical systems as he has been considering will exhibit, to human perception, properties in all respects analogous to those which we actually meet with in thermodynamics. No one can understandingly read the thirteenth chapter without the keenest delight, as one after another of the familar formulæ of thermodynamics appear almost spontaneously, as it seems, from the consideration of purely mechanical systems. But it is characteristic of the author that he should be more impressed with the limitations and imperfections of his work than with its successes; and he is careful to say (p.~166): ``But it should be distinctly stated, that if the results obtained when the numbers of degrees of freedom are enormous coincide sensibly with the general laws of thermodynamics, however interesting and significant this coincidence may be, we are still far from having explained the phenomena of nature with respect to these laws. For, as compared with the case of nature, the systems which we have considered are of an ideal simplicity. Although our only assumption is that we are considering conservative systems of a finite number of degrees of freedom, it would seem that this is assuming far too much, so far as the bodies of nature are concerned. The phenomena of radiant heat, which certainly should not be neglected in any complete system of thermodynamics, and the electrical phenomena associated with the combination of atoms, seem to show that the hypothesis of a finite number of degrees of freedom is inadequate for the explanation of the properties of bodies.'' While this is undoubtedly true, it should also be remembered that, in no department of physics have the phenomena of nature been explained with the completeness that is here indicated as desirable. In the theories of electricity, of light, even in mechanics itself, only certain phenomena are considered which really never occur alone. In the present state of knowledge, such partial explanations are the best that can be got, and, in addition, the problem of rational thermodynamics has, historically, always been regarded in this way. In a matter of such difficulty no positive statement should be made, but it is the belief of the present writer that the problem, as it has always been understood, has been successfully solved in this work; and if this belief is correct, one of the great deficiencies in the scientific record of the nineteenth century has been supplied in the first year of the twentieth.

In methods and results, this part of the work is more general than any preceding treatment of the subject; it is in no sense a treatise on the kinetic theory of gases, and the results obtained are not the properties of any one form of matter, but the general equations of thermodynamics which belong to all forms alike. This corresponds to the generality of the hypothesis in which nothing is assumed as to
\Pg{g1-xxv}{xxv}the mechanical nature of the systems considered, except that they are mechanical and obey Lagrange's or Hamilton's equations. In this respect it may be considered to have done for thermodynamics what Maxwell's treatise did for electromagnetism, and we may say (as Poincaré has said of Maxwell) that Gibbs has not sought to give a mechanical explanation of heat, but has limited his task to demonstrating that such an explanation is possible. And this achievement forms a fitting culmination of his life's work.

The value to science of Professor Gibbs's work has been formally recognized by many learned societies and universities both in this country and abroad. The list of societies and academies of which he was a member or correspondent includes the Connecticut Academy of Arts and Sciences, the National Academy of Sciences, the American Academy of Arts and Sciences, the American Philosophical Society, the Dutch Society of Sciences, Haarlem, the Royal Society of Sciences, Göttingen, the Royal Institution of Great Britain, the Cambridge Philosophical Society, the London Mathematical Society, the Manchester Literary and Philosophical Society, the Royal Academy of Amsterdam, the Royal Society of London, the Royal Prussian Academy of Berlin, the French Institute, the Physical Society of London, and the Bavarian Academy of Sciences. He was the recipient of honorary degrees from Williams College, and from the universities of Erlangen, Princeton, and Christiania. In 1881 he received the Rumford Medal from the American Academy of Boston, and in 1901 the Copley Medal from the Royal Society of London.

Outside of his scientific activities, Professor Gibbs's life was uneventful; he made but one visit to Europe, and with the exception of those three years, and of summer vacations in the mountains, his whole life was spent in New Haven, and all but his earlier years in the same house, which his father had built only a few rods from the school where he prepared for college and from the university in the service of which his life was spent. His constitution was never robust---the consequence apparently of an attack of scarlet fever in early childhood---but with careful attention to health and a regular mode of life his work suffered from this cause no long or serious interruption until the end, which came suddenly after an illness of only a few days. He never married, but made his home with his sister and her family. Of a retiring disposition, he went little into general society and was known to few outside the university; but by those who were honoured by his friendship, and by his students, he was greatly beloved. His modesty with regard to his work was proverbial among all who knew him, and was entirely real and unaffected. There was never any doubt in his mind, however, as
\Pg{g1-xxvi}{xxvi}to the accuracy of anything which he published, nor indeed did he underestimate its importance; but he seemed to regard it in an entirely impersonal way and never doubted, apparently, that what he had accomplished could have been done equally well by almost anyone who might have happened to give his attention to the same problems. Those nearest him for many years are constrained to believe that he never realized that he was endowed with most unusual powers of mind; there was never any tendency to make the importance of his work an excuse for neglecting even the most trivial of his duties as an officer of the college, and he was never too busy to devote, at once, as much time and energy as might be necessary to any of his students who privately sought his assistance.

Although long intervals sometimes elapsed between his publications his habits of work were steady and systematic; but he worked alone and, apparently, without need of the stimulus of personal conversation upon the subject, or of criticism from others, which is often helpful even when the critic is intellectually an inferior. So far from publishing partial results, he seldom, if ever, spoke of what he was doing until it was practically in its final and complete form. This was his chief limitation as a teacher of advanced students; he did not take them into his confidence with regard to his current work, and even when he lectured upon a subject in advance of its publication (as was the case for a number of years before the appearance of the \textit{Statistical Mechanics}) the work was really complete except for a few finishing touches. Thus his students were deprived of the advantage of seeing his great structures in process of building, of helping him in the details, and of being in such ways encouraged to make for themselves attempts similar in character, however small their scale. But on the other hand, they owe to him a debt of gratitude for an introduction into the profounder regions of natural philosophy such as they could have obtained from few other living teachers. Always carefully prepared, his lectures were marked by the same great qualities as his published papers and were, in addition, enriched by many apt and simple illustrations which can never be forgotten by those who heard them. No necessary qualification to a statement was ever omitted, and, on the other hand, it seldom failed to receive the most general application of which it was capable; his students had ample opportunity to learn what may be regarded as known, what is guessed at, what a proof is, and how far it goes. Although he disregarded many of the shibboleths of the mathematical rigorists, his logical processes were really of the most severe type; in power of deduction, of generalization, in insight into hidden relations, in critical acumen, utter lack of prejudice, and in the philosophical breadth of his view of the object and aim of physics, he has had few superiors in the
\Pg{g1-xxvii}{xxvii}history of the science; and no student could come in contact with this serene and impartial mind without feeling profoundly its influence in all his future studies of nature.

In his personal character the same great qualities were apparent. Unassuming in manner, genial and kindly in his intercourse with his fellow-men, never showing impatience or irritation, devoid of personal ambition of the baser sort or of the slightest desire to exalt himself, he went far toward realizing the ideal of the unselfish, Christian gentleman. In the minds of those who knew him, the greatness of his intellectual achievements will never overshadow the beauty and dignity of his life.

\Right{\textsc{H. A. Bumstead.}}

\SecH{g1-bibliography}{\textit{Bibliography.}}

\TableOf{}{\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lP{0.74}}
1873. & Graphical methods in the thermodynamics of fluids. \textit{Trans. Conn. Acad.,} vol.~ii, pp.~309--342. \\
 & A method of geometrical representation of the thermodynamic properties of substances by means of surfaces. \textit{Ibid.}, pp.~382--404. \\
1875--1878. & On the equilibrium of heterogeneous substances. \textit{Ibid.}, vol.~iii, pp.~108--248; pp.~343--524. Abstract, \textit{Amer. Jour. Sci.} (3), vol.~xvi, pp.~441--458. \\
 & \quad{}(A German translation of the three preceding papers by W. Ostwald has been published under the title, ``Thermodynamische Studien,'' Leipzig, 1892; also a French translation of the first two papers by G. Roy, with an introduction by B. Brunhes, under the title ``Diagrammes et surfaces thermodynamiques,'' Paris, 1903, and of the first part of the \textit{Equilibrium of Heterogeneous Substances} by H. Le Chatelier under the title ``Équilibre des Systèmes Chimiques,'' Paris, 1899.) \\
1879. & On the fundamental formulae of dynamics. \textit{Amer. Jour. Math.}, vol.~ii, pp.~49--64. \\
 & On the vapor-densities of peroxide of nitrogen, formic acid, acetic acid, and perchloride of phosphorus. \textit{Amer. Jour. Sci.} (3), vol.~xviii, pp.~277--293; pp.~371--387. \\
1881 and 1884. & Elements of vector analysis arranged for the use of students in physics. New Haven, 8$^\circ$, pp.~1--36 in 1881, and pp.~37--83 in 1884. (Not published.) \\
1882--1883. & Notes on the electromagnetic theory of light. I. On double refraction and the dispersion of colors in perfectly transparent media. \textit{Amer. Jour. Sci.} (3), vol.~xxiii, pp.~262--275. II. On double refraction in perfectly transparent media which exhibit the phenomena of circular polarization. \textit{Ibid.}, pp.~460--476. III. On the general equations of monochromatic light in media of every degree of transparency. \textit{Ibid.}, vol.~xxv, pp.~107--118. \\
1883. & On an alleged exception to the second law of thermodynamics. \textit{Science,} vol.~i, p.~160. \\
1884. & On the fundamental formula of statistical mechanics, with applications to astronomy and thermodynamics. (Abstract.) \textit{Proc. Amer. Assoc. Adv. Sci.,} vol.~xxxiii, pp.~57, 58. \\
1886. & Notices of Newcomb and Michelson's ``Velocity of light in air and refracting media'' and of Ketteler's ``Theoretische Optik.'' \textit{Amer. Jour. Sci.} (3), vol.~xxxi, pp.~62--67. \\
 & On the velocity of light as determined by Foucault's revolving mirror. \textit{Nature,} vol.~xxxiii, p.~582. \\
 & On multiple algebra. (Vice-president's address before the section of mathematics and astronomy of the American Association for the Advancement of Science.) \textit{Proc. Amer. Assoc. Adv. Sci.,} vol.~xxxv, pp.~37--66. \\
\end{tabular}}

\PgD{g1-xxviii}{xxviii}\TableOf{}{\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lP{0.73}}
1887 and 1889. & Electro-chemical thermodynamics. (Two letters to the secretary of the electrolysis committee of the British Association.) \textit{Rep. Brit. Assoc. Adv. Sci.} for 1886, pp.~388--389, and for 1888, pp.~343--346. \\
1888. & A comparison of the elastic and electrical theories of light, with respect to the law of double refraction and the dispersion of colors. \textit{Amer. Jour. Sci.} (3), vol.~xxxv, pp.~467--475. \\
1889. & A comparison of the electric theory of light and Sir William Thomson's theory of a quasi-labile ether. \textit{Amer. Jour. Sci.,} vol.~xxxvii, pp.~129--144. \\
 & \quad{} Reprint, \textit{Phil. Mag.} (5), vol.~xxvii, pp.~238--253. \\
 & On the determination of elliptic orbits from three complete observations. \textit{Mem. Nat. Acad. Sci.,} vol.~iv, pt. 2, pp.~79--104. \\
 & Rudolf Julius Emanuel Clausius. \textit{Proc. Amer. Acad.,} new series, vol.~xvi, pp.~458--465. \\
1891. & On the rôle of quaternions in the algebra of vectors. \textit{Nature,} vol.~xliii, pp.~511--513. \\
 & Quaternions and the \textit{Ausdehnungslehre}. \textit{Nature,} vol.~xliv, pp.~79--82. \\
1893. & Quaternions and the algebra of vectors. \textit{Nature,} vol.~xlvii, pp.~463, 464. \\
1893. & Quaternions and vector analysis. \textit{Nature,} vol.~xlviii, pp.~364--367. \\
1896. & Velocity of propagation of electrostatic force. \textit{Nature,} vol.~liii, p.~509. \\
1897. & Semi-permeable films and osmotic pressure. \textit{Nature,} vol.~lv, pp.~461, 462. \\
 & Hubert Anson Newton. \textit{Amer. Jour. Sci.} (4), vol.~iii, pp.~359--376. \\
1898--99. & Fourier's series. \textit{Nature,} vol.~lix, pp.~200, 606. \\
1901. & Vector analysis, a text book for the use of students of mathematics and physics, founded upon the lectures of J. Willard Gibbs, by E. B. Wilson. Pp. xviii+436. Yale Bicentennial Publications. C. Scribner's Sons. \\
1902. & Elementary principles in statistical mechanics developed with especial reference to the rational foundation of thermodynamics. Pp. xviii+207. Yale Bicentennial Publications. C. Scribner's Sons. \\
1906. & Unpublished fragments of a supplement to the ``Equilibrium of Heterogeneous Substances.'' \textit{Scientific Papers,} vol.~i, pp.~418--434. \\
 & On the use of the vector method in the determination of orbits. Letter to Dr. Hugo Buchholz, editor of Klinkerfues' \textit{Theoretische Astronomie. Scientific Papers,} vol.~ii, pp.~149--154. \\
\end{tabular}}

\PaperH{g1-paper-1}{\Pg{g1-1}{1}I.}{GRAPHICAL METHODS IN THE THERMODYNAMICS OF FLUIDS.}{First printed in the \textit{Transactions of the Connecticut Academy}, vol.~2, pp.~309--342 (April and May 1873).}

\textsc{Although} geometrical representations of propositions in the thermodynamics of fluids are in general use, and have done good service in disseminating clear notions in this science, yet they have by no means received the extension in respect to variety and generality of which they are capable. So far as regards a general graphical method, which can exhibit at once all the thermodynamic properties of a fluid concerned in reversible processes, and serve alike for the demonstration of general theorems and the numerical solution of particular problems, it is the general if not the universal practice to use diagrams in which the rectilinear co-ordinates represent volume and pressure. The object of this article is to call attention to certain diagrams of different construction, which afford graphical methods co-extensive in their applications with that in ordinary use, and preferable to it in many cases in respect of distinctness or of convenience.

\SecH{g1-1-s1}{Quantities and Relations which are to be represented by the Diagram.}

We have to consider the following quantities:---
\[\begin{array}{@{}L@{}}\left.\begin{array}{@{}L@{\quad}L@{\quad}L@{}}\phantom{\text{also}} & v, & \text{the volume,} \\ & p, & \text{the pressure,} \\ & t, & \text{the (absolute) temperature,} \\ & \epsilon, & \text{the energy,} \\ & \eta, & \text{the entropy,}\end{array}\right\}\ \text{of a given body in any state,} \\\noalign{\vskip 6pt} \left.\begin{array}{@{}L@{\quad}L@{\quad}L@{}}\text{also} & W, & \text{the work done,} \\ \text{and} & H, & \text{the heat received,}\footnotemark\end{array}\right\}\ \begin{array}{@{}L@{}}\text{by the body in passing from one state} \\ \quad\text{to another.}\end{array}\end{array}\footnotetext{Work spent upon the body is as usual to be considered as a negative quantity of work done by the body, and heat given out by the body as a negative quantity of heat received by it.\par It is taken for granted that the body has a uniform temperature throughout, and that the pressure (or expansive force) has a uniform value both for all points in the body and for all directions. This, it will be observed, will exclude irreversible processes, but will not entirely exclude solids, although the condition of equal pressure in all directions renders the case very limited, in which they come within the scope of the discussion.}\]
\Pg{g1-2}{2}These are subject to the relations expressed by the following differential equations:---
\[dW = \alpha p dv, \tag*{\EqT{g1-e-1-a}(a)}\]
\[d\epsilon = \beta dH - dW, \tag*{\EqT{g1-e-1-b}(b)}\]
\[d\eta = \frac{dH}{t},\footnotemark \tag*{\EqT{g1-e-1-c}(c)}\footnotetext{Equation (a) may be derived from simple mechanical considerations. Equations (b) and (c) may be considered as defining the energy and entropy of any state of the body, or more strictly as defining the differentials $d\epsilon$ and $d\eta$. That functions of the state of the body exist, the differentials of which satisfy these equations, may easily be deduced from the first and second laws of thermodynamics. The term \textit{entropy}, it will be observed, is here used in accordance with the original suggestion of Clausius, and not in the sense in which it has been employed by Professor Tait and others after his suggestion. The same quantity has been called by Professor Rankine the \textit{Thermodynamic function}. See Clausius, \textit{Mechanische Wärmetheorie}, Abhnd. ix. § 14; or \textit{Pogg. Ann.}, Bd. cxxv. (1865), p. 390; and Rankine, \textit{Phil. Trans.}, vol. 144, p. 126.}\]
where $\alpha$ and $\beta$ are constants depending upon the units by which $v$, $p$, $W$ and $H$ are measured. We may suppose our units so chosen that $\alpha = 1$ and $\beta = 1$,\footnote{For example, we may choose as the unit of volume, the cube of the unit of length,---as the unit of pressure the unit of force acting upon the square of the unit of length,---as the unit of work the unit of force acting through the unit of length,---and as the unit of heat the thermal equivalent of the unit of work. The units of length and of force would still be arbitrary as well as the unit of temperature.} and write our equations in the simpler form,
\[d\epsilon = dH - dW, \tag*{\EqT{g1-e-1-1}(1)}\]
\[dW = pdv, \tag*{\EqT{g1-e-1-2}(2)}\]
\[dH = td\eta. \tag*{\EqT{g1-e-1-3}(3)}\]
Eliminating $dW$ and $dH$, we have
\[d\epsilon = td\eta - pdv. \tag*{\EqT{g1-e-1-4}(4)}\]

The quantities $v$, $p$, $t$, $\epsilon$ and $\eta$ are determined when the state of the body is given, and it may be permitted to call them \textit{functions of the state of the body.} The state of a body, in the sense in which the term is used in the thermodynamics of fluids, is capable of two independent variations, so that between the five quantities $v$, $p$, $t$, $\epsilon$ and $\eta$ there exist relations expressible by three finite equations, different in general for different substances, but always such as to be in harmony with the differential equation (\Go{g1-e-1-4}{4}). This equation evidently signifies that if $\epsilon$ be expressed as function of $v$ and $\eta$, the partial differential co-efficients of this function taken with respect to $v$ and to $\eta$ will be equal to $-p$ and to $t$ respectively.\footnote{An equation giving $\epsilon$ in terms of $\eta$ and $v$, or more generally any finite equation between $\epsilon$, $\eta$ and $v$ for a definite quantity of any fluid, may be considered as the fundamental thermodynamic equation of that fluid, as from it by aid of equations (\Go{g1-e-1-2}{2}), (\Go{g1-e-1-3}{3}) and (\Go{g1-e-1-4}{4}) may be derived all the thermodynamic properties of the fluid (so far as reversible processes are concerned), viz.: the fundamental equation with equation (\Go{g1-e-1-4}{4}) gives the three relations existing between $v$, $p$, $t$, $\epsilon$ and $\eta$, and these relations being known, equations (\Go{g1-e-1-2}{2}) and (\Go{g1-e-1-3}{3}) give the work $W$ and heat $H$ for any change of state of the fluid.}

\Pg{g1-3}{3}On the other hand $W$ and $H$ are not functions of the state of the body (or functions of any of the quantities $v$, $p$, $t$, $\epsilon$ and $\eta$), but are determined by the whole series of states through which the body is supposed to pass.

\SecH{g1-1-s2}{Fundamental Idea and General Properties of the Diagram.}

Now if we associate a particular point in a plane with every separate state, of which the body is capable, in any continuous manner, so that states differing infinitely little are associated with points which are infinitely near to each other,\footnote{The method usually employed in treatises on thermodynamics, in which the rectangular co-ordinates of the point are made proportional to the volume and pressure of the body, is a single example of such an association.} the points associated with states of equal volume will form lines, which may be called \textit{lines of equal volume}, the different lines being distinguished by the numerical value of the volume (as lines of volume 10, 20, 30, etc.). In the same way we may conceive of \textit{lines of equal pressure, of equal temperature, of equal energy, and of equal entropy.} These lines we may also call \textit{isometric, isopiestic, isothermal, isodynamic, isentropic},\footnote{These lines are usually known by the name given them by Rankine, \textit{adiabatic.} If, however, we follow the suggestion of Clausius and call that quantity \textit{entropy,} which Rankine called the \textit{thermodynamic function,} it seems natural to go one step farther, and call the lines in which this quantity has a constant value \textit{isentropic}.} and if necessary use these words as substantives.

Suppose the body to change its state, the points associated with the states through which the body passes will form a line, which we may call the \textit{path} of the body. The conception of a path must include the idea of direction, to express the order in which the body passes through the series of states. With every such change of state there is connected in general a certain amount of work done, $W$, and of heat received, $H$, which we may call the \textit{work} and the \textit{heat} of the \textit{path}.\footnote{For the sake of brevity, it will be convenient to use language which attributes to the diagram properties which belong to the associated states of the body. Thus it can give rise to no ambiguity, if we speak of the volume or the temperature of a point in the diagram, or of the work or heat of a line, instead of the volume or temperature of the body in the state associated with the point, or the work done or the heat received by the body in passing through the states associated with the points of the line. In like manner also we may speak of the body moving along a line in the diagram, instead of passing through the series of states represented by the line.} The value of these quantities may be calculated from equations (\Go{g1-e-1-2}{2}) and (\Go{g1-e-1-3}{3}),
\[dW = pdv,\]
\[dH = td\eta,\]
\begin{flalign*}&\text{i.e.,}&& W = \int pdv, &&\tag*{\EqT{g1-e-1-5}(5)}\end{flalign*}
\[H = \int td\eta, \tag*{\EqT{g1-e-1-6}(6)}\]
\Pg{g1-4}{4}the integration being carried on from the beginning to the end of the path. If the direction of the path is reversed, $W$ and $H$ change their signs, remaining the same in absolute value.

If the changes of state of the body form a cycle, i.e., if the final state is the same as the initial, the path becomes a \textit{circuit}, and the work done and heat received are equal, as may be seen from equation (\Go{g1-e-1-1}{1}), which when integrated for this case becomes $0 = H - W$.

The circuit will enclose a certain area, which we may consider as positive or negative according to the direction of the circuit which circumscribes it. The direction in which areas must be circumscribed in order that their value may be positive, is of course arbitrary. In other words, if $x$ and $y$ are the rectangular co-ordinates, we may define an area either as $\int ydx$, or as $\int xdy$.

If an area be divided into any number of parts, the work done in the circuit bounding the whole area is equal to the sum of the work done in all the circuits bounding the partial areas. This is evident from the consideration, that the work done in each of the lines which separate the partial areas appears twice and with contrary signs in the sum of the work done in the circuits bounding the partial areas. Also the heat received in the circuit bounding the whole area is equal to the sum of the heat received in all the circuits bounding the partial areas.\footnote{The conception of areas as positive or negative renders it unnecessary in propositions of this kind to state explicitly the direction in which the circuits are to be described. For the directions of the circuits are determined by the signs of the areas, and the signs of the partial areas must be the same as that of the area out of which they were formed.}

\FigOne{g1-i-fig01}{0.466}{Fig. 1.}

If all the dimensions of a circuit are infinitely small, the ratio of the included area to the work or heat of the circuit is independent of the shape of the circuit and the direction in which it is described, and varies only with its position in the diagram. That this ratio is independent of the direction in which the circuit is described, is evident from the consideration that a reversal of this direction simply changes the sign of both terms of the ratio. To prove that the ratio is independent of the shape of the circuit, let us suppose the area ABCDE (fig.~\Go{fig-g1-i-fig01}{1}) divided up by an infinite number of isometrics $v_{1}v_{1}$, $v_{2}v_{2}$, etc., with equal differences of volume $dv$, and an infinite number of isopiestics $p_{1}p_{1}$, $p_{2}p_{2}$, etc., with equal differences of pressure $dp$. Now from the
\Pg{g1-5}{5}principle of continuity, as the whole figure is infinitely small, the ratio of the area of one of the small quadrilaterals into which the figure is divided to the work done in passing around it is approximately the same for all the different quadrilaterals. Therefore the area of the figure composed of all the complete quadrilaterals which fall within the given circuit has to the work done in circumscribing this figure the same ratio, which we will call $\gamma$. But the area of this figure is approximately the same as that of the given circuit, and the work done in describing this figure is approximately the same as that done in describing the given circuit (eq. \Go{g1-e-1-5}{5}). Therefore the area of the given circuit has to the work done or heat received in that circuit this ratio $\gamma$, which is independent of the shape of the circuit.

Now if we imagine the systems of equidifferent isometrics and isopiestics, which have just been spoken of, extended over the whole diagram, the work done in circumscribing one of the small quadrilaterals, so that the increase of pressure directly precedes the increase of volume, will have in every part of the diagram a constant value, viz., the product of the differences of volume and pressure $(dv \times dp)$, as may easily be proved by applying equation (\Go{g1-e-1-2}{2}) successively to its four sides. But the area of one of these quadrilaterals, which we could consider as constant within the limits of the infinitely small circuit, may vary for different parts of the diagram, and will indicate proportionally the value of $\gamma$, which is equal to the area divided by $dv \times dp$.

In like manner, if we imagine systems of isentropics and isothermals drawn throughout the diagram for equal differences $d\eta$ and $dt$, the heat received in passing around one of the small quadrilaterals, so that the increase of $t$ shall directly precede that of $\eta$, will be the constant product $d\eta \times dt$, as may be proved by equation (\Go{g1-e-1-3}{3}), and the value of $\gamma$, which is equal to the area divided by the heat, will be indicated proportionally by the areas.\footnote{The indication of the value of $\gamma$ by systems of equidifferent isometrics and isopiestics, or isentropics and isothermals, is explained above, because it seems in accordance with the spirit of the graphical method, and because it avoids the extraneous consideration of the co-ordinates. If, however, it is desired to have analytical expressions for the value of $\gamma$ based upon the relations between the co-ordinates of the point and the state of the body, it is easy to deduce such expressions as the following, in which $x$ and $y$ are the rectangular co-ordinates, and it is supposed that the sign of an area is determined in accordance with the equation $A = \int ydx$:--- \[\frac{1}{\gamma} = \frac{dv}{dx} \cdot \frac{dp}{dy} - \frac{dp}{dx} \cdot \frac{dv}{dy} = \frac{d\eta}{dx} \cdot \frac{dt}{dy} - \frac{dt}{dx} \cdot \frac{d\eta}{dy},\] where $x$ and $y$ are regarded as the independent variables;---or \[\gamma = \frac{dx}{dv} \cdot \frac{dy}{dp} - \frac{dy}{dv} \cdot \frac{dx}{dp},\] where $v$ and $p$ are the independent variables;--- or \[\gamma = \frac{dx}{d\eta} \cdot \frac{dy}{dt} - \frac{dy}{d\eta} \cdot \frac{dx}{dt},\] where $\eta$ and $t$ are the independent variables;--- or \[\frac{1}{\gamma} = \frac{- \frac{d^2\epsilon}{dv d\eta}}{\frac{dx}{dv} \cdot \frac{dy}{d\eta} - \frac{dy}{dv} \cdot \frac{dx}{d\eta}},\] where $v$ and $\eta$ are the independent variables. These and similar expressions for $\tfrac{1}{\gamma}$ may be found by dividing the value of the work or heat for an infinitely small circuit by the area included. This operation can be most conveniently performed upon a circuit consisting of four lines, in each of which one of the independent variables is constant. E.g., the last formula can be most easily found from an infinitely small circuit formed of two isometrics and two isentropics.}

\Pg{g1-6}{6}This quantity $\gamma$, which is the ratio of the area of an infinitely small circuit to the work done or heat received in that circuit, and which we may call the scale on which work and heat are represented by areas, or more briefly, the \textit{scale of work and heat}, may have a constant value throughout the diagram or it may have a varying value. The diagram in ordinary use affords an example of the first case, as the area of a circuit is everywhere proportional to the work or heat. There are other diagrams which have the same property, and we may call all such \textit{diagrams of constant scale.}

In any case we may consider the scale of work and heat as known for every point of the diagram, so far as we are able to draw the isometrics and isopiestics or the isentropics and isothermals. If we write $\delta W$ and $\delta H$ for the work and heat of an infinitesimal circuit, and $\delta A$ for the area included, the relations of these quantities are thus expressed:---\footnote{To avoid confusion, as $dW$ and $dH$ are generally used and are used elsewhere in this article to denote the work and heat of an infinite short path, a slightly different notation, $\delta W$ and $\delta H$, is here used to denote the work and heat of an infinitely small circuit. So $\delta A$ is used to denote an element of area which is infinitely small in all directions, as the letter $d$ would only imply that the element was infinitely small in one direction. So also below, the integration or summation which extends to all the elements written with $\delta$ is denoted by the character $\sum$, as the character $\int$ naturally refers to elements written with $d$.}
\[\delta W = \delta H = \frac{1}{\gamma} \delta A. \tag*{\EqT{g1-e-1-7}(7)}\]
We may find the value of $W$ and $H$ for a circuit of finite dimensions by supposing the included area $A$ divided into areas $\delta A$ infinitely small in all directions, for which therefore the above equation will hold, and taking the sum of the values of $\delta H$ or $\delta W$ for the various areas $\delta A$. Writing $W^C$ and $H^C$ for the work and heat of the circuit $C$, and \textbf{$\sum$}\textsuperscript{$^C$} for a summation or integration performed within the limits of this circuit, we have\Pg{g1-7}{7}
\[W^C = H^C = \Sigma^C \frac{1}{\gamma} \delta A. \tag*{\EqT{g1-e-1-8}(8)}\]
We have thus an expression for the value of the work and heat of a circuit involving an integration extending over an area instead of one extending over a line, as in equations (\Go{g1-e-1-5}{5}) and (\Go{g1-e-1-6}{6}).

Similar expressions may be found for the work and the heat of a path which is not a circuit. For this case may be reduced to the preceding by the consideration that $W = 0$ for a path on an isometric or on the line of no pressure (eq. \Go{g1-e-1-2}{2}), and $H = 0$ for a path on an isentropic or on the line of absolute cold. Hence the work of any path $S$ is equal to that of the circuit formed of $S$, the isometric of the final state, the line of no pressure and the isometric of the initial state, which circuit may be represented by the notation $[S, v'', p^0, v'].$ And the heat of the same path is the same as that of the circuit $[S, \eta '', t^0, \eta '].$ Therefore using $W^S$ and $H^S$ to denote the work and heat of any path $S$, we have
\[W^S = \Sigma^{[S,\, v'',\, p^0,\, v']} \frac{1}{\gamma} \delta A, \tag*{\EqT{g1-e-1-9}(9)}\]
\[H^S = \Sigma^{[S,\, \eta'',\, t^0,\, \eta']} \frac{1}{\gamma} \delta A, \tag*{\EqT{g1-e-1-10}(10)}\]
where as before the limits of the integration are denoted by the expression occupying the place of an index to the sign $\Sigma$.\footnote{A word should be said in regard to the sense in which the above propositions should be understood. If beyond the limits, within which the relations of $v$, $p$, $t$, $\epsilon$ and $\eta$ are known and which we may call the limits of the known field, we continue the isometrics, isopiestics, \&c., in any way we please, only subject to the condition that the relations of $v$, $p$, $t$, $\epsilon$ and $\eta$ shall be consistent with the equation $d \epsilon = td\eta - pdv$, then in calculating the values of quantities $W$ and $H$ determined by the equations $dW = pdv$ and $dH = td\eta$ for paths or circuits in any part of the diagram thus extended, we may use any of the propositions or processes given above, as these three equations have formed the only basis of the reasoning. We will thus obtain values of $W$ and $H$, which will be identical with those which would be obtained by the immediate application of the equations $dW = pdv$ and $dH = td\eta$ to the path in question, and which in the case of any path which is entirely contained in the known field will be the true values of the work and heat for the change of state of the body which the path represents. We may thus use lines outside of the known field without attributing to them any physical signification whatever, without considering the points in the lines as representing any states of the body. If however, to fix our ideas, we choose to conceive of this part of the diagram as having the same physical interpretation as the known field, and to enunciate our propositions in language based upon such a conception, the unreality or even the impossibility of the states represented by the lines outside of the known field cannot lead to any incorrect results in regard to paths in the known field.} These equations evidently include equation (\Go{g1-e-1-8}{8}) as a particular case.

It is easy to form a material conception of these relations. If we imagine, for example, mass inherent in the plane of the diagram with a varying (superficial) density represented by $\tfrac {1}{\gamma},$ then \textbf{$\sum$}$\tfrac {1}{\gamma} \delta A$ will
\Pg{g1-8}{8}evidently denote the mass of the part of the plane included within the limits of integration, this mass being taken positively or negatively according to the direction of the circuit.

Thus far we have made no supposition in regard to the nature of the law, by which we associate the points of a plane with the states of the body, except a certain condition of continuity. Whatever law we may adopt, we obtain a method of representation of the thermodynamic properties of the body, in which the relations existing between the functions of the state of the body are indicated by a net-work of lines, while the work done and the heat received by the body when it changes its state are represented by integrals extending over the elements of a line, and also by an integral extending over the elements of certain areas in the diagram, or, if we choose to introduce such a consideration, by the mass belonging to these areas.

The different diagrams which we obtain by different laws of association are all such as may be obtained from one another by a process of \textit{deformation}, and this consideration is sufficient to demonstrate their properties from the well-known properties of the diagram in which the volume and pressure are represented by rectangular co-ordinates. For the relations indicated by the net-work of isometrics, isopiestics etc., are evidently not altered by deformation of the surface upon which they are drawn, and if we conceive of mass as belonging to the surface, the mass included within given lines will also not be affected by the process of deformation. If, then, the surface upon which the ordinary diagram is drawn has the uniform superficial density 1, so that the work and heat of a circuit, which are represented in this diagram by the included area, shall also be represented by the mass included, this latter relation will hold for any diagram formed from this by deformation of the surface on which it is drawn.

The choice of the method of representation is of course to be determined by considerations of simplicity and convenience, especially in regard to the drawing of the lines of equal volume, pressure, temperature, energy and entropy, and the estimation of work and heat. There is an obvious advantage in the use of diagrams of constant scale, in which the work and heat are represented simply by areas. Such diagrams may of course be produced by an infinity of different methods, as there is no limit to the ways of deforming a plane figure without altering the magnitude of its elements. Among these methods, two are especially important,---the ordinary method in which the volume and pressure are represented by rectilinear co-ordinates, and that in which the entropy and temperature are so represented. A diagram formed by the former method may be called, for the sake of distinction, a \textit{volume-pressure} diagram,---one formed by the latter, an \textit{entropy-temperature} diagram. That the latter as well as the former satisfies
\Pg{g1-9}{9}the condition that $\gamma = 1$ throughout the whole diagram, may be seen by reference to page~\Go{g1-5}{5}.

\SecH{g1-1-s3}{The Entropy-temperature Diagram compared with that in ordinary use.}

\SubsH{g1-1-s4}{\textit{Considerations independent of the nature of the body in question.}}

As the general equations (\Go{g1-e-1-1}{1}), (\Go{g1-e-1-2}{2}), (\Go{g1-e-1-3}{3}) are not altered by interchanging $v$, $-p$ and $-W$ with $\eta$, $t$ and $H$ respectively, it is evident that, so far as these equations are concerned, there is nothing to choose between a volume-pressure and an entropy-temperature diagram. In the former, the work is represented by an area bounded by the path which represents the change of state of the body, two ordinates and the axis of abscissas. The same is true of the heat received in the latter diagram. Again, in the former diagram, the heat received is represented by an area bounded by the path and certain lines, the character of which depends upon the nature of the body under consideration. Except in the case of an ideal body, the properties of which are determined by assumption, these lines are more or less unknown in a part of their course, and in any case the area will generally extend to an infinite distance. Very much the same inconveniences attach themselves to the areas representing work in the entropy-temperature diagram.\footnote{In neither diagram do these circumstances create any serious difficulty in the estimation of areas representing work or heat. It is always possible to divide these areas into two parts, of which one is of finite dimensions, and the other can be calculated in the simplest manner. Thus in the entropy-temperature diagram the work done in a path $AB$ (fig.~\Go{fig-g1-i-fig02}{2}) is represented by the area included by the path $AB$, the isometric $BC$, the line of no pressure and the isometric $DA$. The line of no pressure and the adjacent parts of the isometrics in the case of an actual gas or vapor are more or less undetermined in the present state of our knowledge, and are likely to remain so; for an ideal gas the line of no pressure coincides with the axis of abscissas, and is an asymptote to the isometrics. But, be this as it may, it is not necessary to examine the form of the remoter parts of the diagram. If we draw an isopiestic $MN$, cutting $AD$ and $BC$, the area $MNCD$, which represents the work done in $MN$, will be equal to $p (v'' - v')$, where $p$ denotes the pressure in $MN$, and $v''$ and $v'$ denote the volumes at $B$ and $A$ respectively (eq. \Go{g1-e-1-5}{5}). Hence the work done in $AB$ will be represented by $ABNM + p(v'' - v')$. In the volume-pressure diagram, the areas representing heat may be divided by an isothermal, and treated in a manner entirely analogous.\FootFig{g1-i-fig02}{.3}{Fig.~\Go{fig-g1-i-fig02}{2}.}Or we may make use of the principle that, for a path which begins and ends on the same isodynamic, the work and heat are equal, as appears by integration of equation (\Go{g1-e-1-1}{1}). Hence, in the entropy-temperature diagram, to find the work of any path, we may extend it by an isometric (which will not alter its work), so that it shall begin and end on the same isodynamic, and then take the heat (instead of the work) of the path thus extended. This method was suggested by that employed by Cazin, \textit{Théorie élémentaire des machines à air chaud,} p.~\Go{g1-11}{11}, and Zeuner, \textit{Mechanische Wärmetheorie,} p.~\Go{g1-80}{80}, in the reverse case, viz: to find the heat of a path in the volume-pressure diagram.} There is, however, a consideration of a
\Pg{g1-10}{10}general character, which shows an important advantage on the side of the entropy-temperature diagram. In thermodynamic problems, heat received at one temperature is by no means the equivalent of the same amount of heat received at another temperature. For example, a supply of a million calories at $150^{c}$ is a very different thing from a supply of a million calories at $50^{c}$. But no such distinction exists in regard to work. This is a result of the general law, that heat can only pass from a hotter to a colder body, while work can be transferred by mechanical means from one fluid to any other, whatever may be the pressures. Hence, in thermodynamic problems, it is generally necessary to distinguish between the quantities of heat received or given out by the body at different temperatures, while as far as work is concerned, it is generally sufficient to ascertain the total amount performed. If, then, several heat-areas and one work-area enter into the problem, it is evidently more important that the former should be simple in form, than that the latter should be so. Moreover, in the very common case of a circuit, the work-area is bounded entirely by the path, and the form of the isometrics and the line of no pressure are of no especial consequence.

\FigOne{g1-i-fig03}{0.399}{Fig. 3.}

It is worthy of notice that the simplest form of a perfect thermodynamic engine, so often described in treatises on thermodynamics, is represented in the entropy-temperature diagram by a figure of extreme simplicity, viz: a rectangle of which the sides are parallel to the co-ordinate axes. Thus in figure~\Go{fig-g1-i-fig03}{3}, the circuit $ABCD$ may represent the series of states through which the fluid is made to pass in such an engine, the included area representing the work done, while the area $ABFE$ represents the heat received from the heater at the highest temperature $AE$, and the area $CDEF$ represents the heat transmitted to the cooler at the lowest temperature $DE$.

There is another form of the perfect thermodynamic engine, viz: one with a perfect regenerator as defined by Rankine, \textit{Phil. Trans.} vol.~144, p.~140, the representation of which becomes peculiarly simple in the entropy-temperature diagram. The circuit consists of two equal straight lines $AB$ and $CD$ (fig.~\Go{fig-g1-i-fig04}{4}) parallel to the axis of abscissas, and two precisely similar curves of any form $BC$ and $AD$.
\Pg{g1-11}{11}The included area $ABCD$ represents the work done, and the areas $ABba$ and $CDdc$ represent respectively the heat received from the heater and that transmitted to the cooler. The heat imparted by the fluid to the regenerator in passing from $B$ to $C$, and afterward restored to the fluid in its passage from $D$ to $A$, is represented by the areas $BCcb$ and $DAad$.

\FigOne{g1-i-fig04}{0.388}{Fig. 4.}

It is often a matter of the first importance in the study of any thermodynamic engine, to compare it with a perfect engine. Such a comparison will obviously be much facilitated by the use of a method in which the perfect engine is represented by such simple forms.

The method in which the co-ordinates represent volume and pressure has a certain advantage in the simple and elementary character of the notions upon which it is based, and its analogy with Watt's indicator has doubtless contributed to render it popular. On the other hand, a method involving the notion of \textit{entropy}, the very existence of which depends upon the second law of thermodynamics, will doubtless seem to many far-fetched, and may repel beginners as obscure and difficult of comprehension. This inconvenience is perhaps more than counterbalanced by the advantages of a method which makes the second law of thermodynamics so prominent, and gives it so clear and elementary an expression. The fact, that the different states of a fluid can be represented by the positions of a point in a plane, so that the ordinates shall represent the temperatures, and the heat received or given out by the fluid shall be represented by the area bounded by the line representing the states through which the body passes, the ordinates drawn through the extreme points of this line, and the axis of abscissas,---this fact, clumsy as its expression in words may be, is one which presents a clear image to the eye, and which the mind can readily grasp and retain. It is, however, nothing more nor less than a geometrical expression of the second law of thermodynamics in its application to fluids, in a form exceedingly convenient for use, and from which the analytical expression of the same law can, if desired, be at once obtained. If, then, it is more important for purposes of instruction and the like to familiarize the learner with the second law, than to defer its statement as long as possible, the use of the entropy-temperature diagram may serve a useful purpose in the popularizing of this science.

The foregoing considerations are in the main of a general character, and independent of the nature of the substance to which the graphical
\Pg{g1-12}{12}method is applied. On this, however, depend the forms of the isometrics, isopiestics and isodynamics in the entropy-temperature diagram, and of the isentropics, isothermals and isodynamics in the volume-pressure diagram. As the convenience of a method depends largely upon the ease with which these lines can be drawn, and upon the peculiarities of the fluid which has its properties represented in the diagram, it is desirable to compare the methods under consideration in some of their most important applications. We will commence with the case of a perfect gas.

\SubsH{g1-1-s5}{\textit{Case of a perfect gas.}}

A perfect or ideal gas may be defined as such a gas, that for any constant quantity of it the product of the volume and the pressure varies as the temperature, and the energy varies as the temperature, i.e.,
\[pv = at, \tag*{\EqT{g1-e-1-a-2}(\textsc{a})}\footnotetext{In this article, all equations which are designated by arabic numerals subsist for any body whatever (subject to the condition of uniform pressure and temperature), and those which are designated by small capitals subsist for any quantity of a perfect gas as defined above (subject of course to the same conditions).}\]
\[\epsilon = ct. \tag*{\EqT{g1-e-1-b-2}(\textsc{b})}\]
The significance of the constant $a$ is sufficiently indicated by equation (\Go{g1-e-1-a-2}{\textsc{a}}). The significance of $c$ may be rendered more evident by differentiating equation (\Go{g1-e-1-b-2}{\textsc{b}}) and comparing the result
\[d\epsilon = cdt\]
with the general equations (\Go{g1-e-1-1}{1}) and (\Go{g1-e-1-2}{2}), viz:
\[d\epsilon = dH - dW,\quad dW = pdv.\]
If $dv = 0$, $dW = 0$, and $dH = cdt$, i.e.,
\[\left(\frac{dH}{dt}\right)_v = c,\footnotemark \tag*{\EqT{g1-e-1-c-2}(\textsc{c})}\footnotetext{A subscript letter after a differential co-efficient is used in this article to indicate the quantity which is made constant in the differentiation.}\]
i.e., $c$ is the quantity of heat necessary to raise the temperature of the body one degree under the condition of constant volume. It will be observed, that when different quantities of the same gas are considered, $a$ and $c$ both vary as the quantity, and $c \div a$ is constant; also, that the value of $c \div a$ for different gases varies as their specific heat determined for equal volumes and for constant volume.

With the aid of equations (\Go{g1-e-1-a-2}{\textsc{a}}) and (\Go{g1-e-1-b-2}{\textsc{b}}) we may eliminate $p$ and $t$ from the general equation (\Go{g1-e-1-4}{4}), viz:
\[d \epsilon = td\eta - pdv,\]
\Pg{g1-13}{13}which is then reduced to $\frac{d\epsilon}{\epsilon} = \frac{1}{c} d\eta - \frac{a}{c} \frac{dv}{v}$,
\[\text{and by integration to}\ log \epsilon = \frac{\eta}{c} - \frac{a}{c}\,log v.\footnotemark \tag*{\EqT{g1-e-1-d}(\textsc{d})}\footnotetext{If we use the letter $e$ to denote the base of the Naperian system of logarithms, equation (\textsc{d}) may also be written in the form \[\epsilon = e^{\frac{\eta}{c}} v^{-\frac{a}{c}}.\] This may be regarded as the fundamental thermodynamic equation of an ideal gas. See the last note on page~\Go{g1-2}{2}. It will be observed, that there would be no real loss of generality if we should choose, as the body to which the letters refer, such a quantity of the gas that one of the constants $a$ and $c$ should be equal to unity.}\]
The constant of integration becomes 0, if we call the entropy 0 for the state of which the volume and energy are both unity.

Any other equations which subsist between $v$, $p$, $t$, $\epsilon$ and $\eta$ may be derived from the three independent equations (\Go{g1-e-1-a-2}{\textsc{a}}), (\Go{g1-e-1-b-2}{\textsc{b}}) and (\Go{g1-e-1-d}{\textsc{d}}). If we eliminate $\epsilon$ from (\Go{g1-e-1-b-2}{\textsc{b}}) and (\Go{g1-e-1-d}{\textsc{d}}), we have
\[\eta = a\,log\, v + c\,log\, t + c\,log\, c. \tag*{\EqT{g1-e-1-e}(\textsc{e})}\]
Eliminating $v$ from (\Go{g1-e-1-a-2}{\textsc{a}}) and (\Go{g1-e-1-e}{\textsc{e}}), we have
\[\eta = (a+c) log\, t - a\,log\, p + c\,log\, c + a\,log\, a. \tag*{\EqT{g1-e-1-f}(\textsc{f})}\]
Eliminating $t$ from (\Go{g1-e-1-a-2}{\textsc{a}}) and (\Go{g1-e-1-e}{\textsc{e}}), we have
\[\eta = (a+c) log\, v + c\,log\, p + c\,log\, \frac{c}{a}. \tag*{\EqT{g1-e-1-g}(\textsc{g})}\]

If $v$ is constant, equation (\Go{g1-e-1-e}{\textsc{e}}) becomes
\[\eta = c\,log\, t + Const.,\]
i.e., the isometrics in the entropy-temperature diagram are logarithmic curves identical with one another in form,---a change in the value of $v$ having only the effect of moving the curve parallel to the axis of $\eta$. If $p$ is constant, equation (\Go{g1-e-1-f}{\textsc{f}}) becomes
\[\eta = (a+c) log\, t + Const.,\]
so that the isopiestics in this diagram have similar properties. This identity in form diminishes greatly the labour of drawing any considerable number of these curves. For if a card or thin board be cut in the form of one of them, it may be used as a pattern or ruler to draw all of the same system.

The isodynamics are straight in this diagram (eq. \textsc{b}).

To find the form of the isothermals and isentropics in the volume-pressure diagram, we may make $t$ and $\eta$ constant in equations (\Go{g1-e-1-a-2}{\textsc{a}}) and (\Go{g1-e-1-g}{\textsc{g}}) respectively, which will then reduce to the well-known equations of these curves:---
\[pv = Const.,\]
\begin{flalign*}&\text{and}&& p^cv^{a+c} = Const. &&\end{flalign*}
\Pg{g1-14}{14}The equation of the isodynamics is of course the same as that of the isothermals. None of these systems of lines have that property of identity of form, which makes the systems of isometrics and isopiestics so easy to draw in the entropy-temperature diagram.

\SubsH{g1-1-s6}{\textit{Case of condensable vapors.}}

The case of bodies which pass from the liquid to the gaseous condition is next to be considered. It is usual to assume of such a body, that when sufficiently superheated it approaches the condition of a perfect gas. If, then, in the entropy-temperature diagram of such a body we draw systems of isometrics, isopiestics and isodynamics, as if for a perfect gas, for proper values of the constants $a$ and $c$, these will be asymptotes to the true isometrics, etc., of the vapor, and in many cases will not vary from them greatly in the part of the diagram which represents vapor unmixed with liquid, except in the vicinity of the line of saturation. In the volume-pressure diagram of the same body, the isothermals, isentropics and isodynamics, drawn for a perfect gas for the same values of $a$ and $c$, will have the same relations to the true isothermals, etc.

In that part of any diagram which represents a mixture of vapor and liquid, the isopiestics and isothermals will be identical, as the pressure is determined by the temperature alone. In both the diagrams which we are now comparing, they will be straight and parallel to the axis of abscissas. The form of the isometrics and isodynamics in the entropy-temperature diagram, or that of the isentropics and isodynamics in the volume-pressure diagram, will depend upon the nature of the fluid, and probably cannot be expressed by any simple equations. The following property, however, renders it easy to construct equidifferent systems of these lines, viz: any such system will divide any isothermal (isopiestic) into equal segments.

It remains to consider that part of the diagram which represents the body when entirely in the condition of liquid. The fundamental characteristic of this condition of matter is that the volume is very nearly constant, so that variations of volume are generally entirely inappreciable when represented graphically on the same scale on which the volume of the body in the state of vapor is represented, and both the variations of volume and the connected variations of the connected quantities may be, and generally are, neglected by the side of the variations of the same quantities which occur when the body passes to the state of vapor.

Let us make, then, the usual assumption that $v$ is constant, and see how the general equations (\Go{g1-e-1-1}{1}), (\Go{g1-e-1-2}{2}), (\Go{g1-e-1-3}{3}) and (\Go{g1-e-1-4}{4}) are thereby affected.
\Pg{g1-15}{15}We have first,
\[dv = 0,\]
\begin{flalign*}&\text{then}&& dW = 0, &&\end{flalign*}
\begin{flalign*}&\text{and}&& d\epsilon = td\eta. &&\end{flalign*}
If we add $dH = td\eta$, these four equations will evidently be equivalent to the three independent equations (\Go{g1-e-1-1}{1}), (\Go{g1-e-1-2}{2}) and (\Go{g1-e-1-3}{3}), combined with the assumption which we have just made. For a liquid, then, $\epsilon$, instead of being a function of two quantities $v$ and $\eta$, is a function of $\eta$ alone,---$t$ is also a function of $\eta$ alone, being equal to the differential co-efficient of the function $\epsilon$; that is, the value of one of the three quantities $t$, $\epsilon$ and $\eta$, is sufficient to determine the other two. The value of $v$, moreover, is fixed without reference to the values of $t$, $\epsilon$ and $\eta$ (so long as these do not pass the limits of values possible for liquidity); while $p$ does not enter into the equations, i.e., $p$ may have any value (within certain limits) without affecting the values of $t$, $\epsilon$, $\eta$ or $v$. If the body change its state, continuing always liquid, the value of $W$ for such a change is 0, and that of $H$ is determined by the values of any one of the three quantities $t$, $\epsilon$ and $\eta$. It is, therefore, the relations between $t$, $\epsilon$, $\eta$ and $H$, for which a graphical expression is to be sought; a method, therefore, in which the co-ordinates of the diagram are made equal to the volume and pressure, is totally inapplicable to this particular case; $v$ and $p$ are indeed the only two of the five functions of the state of the body, $v$, $p$, $t$, $\epsilon$ and $\eta$, which have no relations either to each other, or to the other three, or to the quantities $W$ and $H$, to be expressed.\footnote{That is, $v$ and $p$ have no such relations to the other quantities, as are expressible by equations; $p$, however, cannot be \textit{less} than a certain function of $t$.} The values of $v$ and $p$ do not really determine the state of an incompressible fluid,---the values of $t$, $\epsilon$ and $\eta$ are still left undetermined, so that through every point in the volume-pressure diagram which represents the liquid there must pass (in general) an infinite number of isothermals, isodynamics and isentropics. The character of this part of the diagram is as follows:---the states of liquidity are represented by the points of a line parallel to the axis of pressures, and the isothermals, isodynamics and isentropics, which cross the field of partial vaporization and meet this line, turn upward and follow its course.\footnote{All these difficulties are of course removed when the differences of volume of the liquid at different temperatures are rendered appreciable on the volume-pressure diagram. This can be done in various ways,---among others, by choosing as the body to which $v$, etc., refer, a sufficiently large quantity of the fluid. But, however we do it, we must evidently give up the possibility of representing the body in the state of vapor in the same diagram without making its dimensions enormous.}

In the entropy-temperature diagram the relations of $t$, $\epsilon$ and $\eta$ are
\Pg{g1-16}{16}distinctly visible. The line of liquidity is a curve $AB$ (fig.~\Go{fig-g1-i-fig05}{5}) determined by the relation between $t$ and $\eta$. This curve is also an isometric. Every point of it has a definite volume, temperature, entropy and energy. The latter is indicated by the isodynamics $E_{1}E_{1}$, $E_{2}E_{2}$, etc., which cross the region of partial vaporization and terminate in the line of liquidity. (They do not in this diagram turn and follow the line.) If the body pass from one state to another, remaining liquid, as from $M$ to $N$ in the figure, the heat received is represented as usual by the area $MNnm$. That the work done is nothing, is indicated by the fact that the line $AB$ is an isometric. Only the isopiestics in this diagram are superposed in the line of fluidity, turning downward where they meet this line and following its course, so that for any point in this line the pressure is undetermined. This is, however, no inconvenience in the diagram, as it simply expresses the fact of the case, that when all the quantities $v$, $t$, $\epsilon$ and $\eta$ are fixed, the pressure is still undetermined.

\FigOne{g1-i-fig05}{0.402}{Fig. 5.}

\SecH{g1-1-s7}{Diagrams in which the Isometrics, Isopiestics, Isothermals, Isodynamics and Isentropics of a Perfect Gas are all Straight Lines.}

There are many cases in which it is of more importance that it should be easy to draw the lines of equal volume, pressure, temperature, energy and entropy, than that work and heat should be represented in the simplest manner. In such cases it may be expedient to give up the condition that the scale ($\gamma$) of work and heat shall be constant, when by that means it is possible to gain greater simplicity in the form of the lines just mentioned.

In the case of a perfect gas, the three relations between the quantities $v$, $p$, $t$, $\epsilon$ and $\eta$ are given on pages~\Go{g1-12}{12}, \Go{g1-13}{13}, equations (\Go{g1-e-1-a-2}{\textsc{a}}), (\Go{g1-e-1-b-2}{\textsc{b}}) and (\Go{g1-e-1-d}{\textsc{d}}). These equations may be easily transformed into the three
\[\log p + \log v - \log t = \log a, \tag*{\EqT{g1-e-1-h}(\textsc{h})}\]
\[\log \epsilon - \log t = \log c, \tag*{\EqT{g1-e-1-i}(\textsc{i})}\]
\[\eta - c \log \epsilon - a \log v = 0; \tag*{\EqT{g1-e-1-j}(\textsc{j})}\]
so that the three relations between the quantities $\log v$, $\log p$, $\log t$, $\log \epsilon$ and $\eta$ are expressed by linear equations, and it will be possible to make the five systems of lines all rectilinear in the same diagram,
\Pg{g1-17}{17}the distances of the isometrics being proportional to the differences of the logarithms of the volumes, the distances of the isopiestics being proportional to the differences of the logarithms of the pressures, and so with the isothermals and the isodynamics,---the distances of the isentropics, however, being proportional to the differences of entropy simply.

The scale of work and heat in such a diagram will vary inversely as the temperature. For if we imagine systems of isentropics and isothermals drawn throughout the diagram for equal small differences of entropy and temperature, the isentropics will be equidistant, but the distances of the isothermals will vary inversely as the temperature, and the small quadrilaterals into which the diagram is divided will vary in the same ratio: $\therefore \gamma \backsim 1 \div t.$ (See p.~\Go{g1-5}{5}.)

So far, however, the form of the diagram has not been completely defined. This may be done in various ways: e.g., if $x$ and $y$ be the rectangular co-ordinates, we may make
\[\begin{cases}x = \log v, \\ y = \log p; \end{cases}\quad\text{or}\quad \begin{cases}x = \eta, \\ y = \log t; \end{cases}\quad\text{or}\quad \begin{cases}x = \log v, \\ y = \eta; \end{cases}\ \text{etc.}\]

\FigOne{g1-i-fig06}{0.321}{Fig. 6.}

\noindent Or we may set the condition that the logarithms of volume, of pressure and of temperature, shall be represented in the diagram on the same scale. (The logarithms of energy are necessarily represented on the same scale as those of temperature.) This will require that the isometrics, isopiestics and isothermals cut one another at angles of 60$^\circ$.

The general character of all these diagrams, which may be derived from one another by projection by parallel lines, may be illustrated by the case in which $x = \log v,$ and $y = \log p.$

Through any point $A$ (fig.~\Go{fig-g1-i-fig06}{6}) of such a diagram let there be drawn the isometric $vv'$, the isopiestic $pp'$, the isothermal $tt'$ and the isentropic $\eta\eta^\prime$. The lines $pp'$ and $vv'$ are of course parallel to the axes. Also by equation (\Go{g1-e-1-h}{\textsc{h}})
\[\tan tAp = \left(\frac{dy}{dx}\right)_{t} = \left(\frac{d \log p}{d \log v}\right)_{t} = -1,\]
and by (\Go{g1-e-1-g}{\textsc{g}}) $\tan \eta Ap = \left(\frac{dy}{dx}\right)_{\eta} = \left(\frac{d \log p}{d \log v}\right)_{\eta} = -\frac{c+a}{c}.$ Therefore, if we draw another isometric, cutting $\eta\eta^\prime$, $tt'$, and $pp'$ in $B$, $C$ and $D$,
\[\frac{BD}{CD} = \frac{c+a}{c},\quad \frac{BC}{CD} = \frac{a}{c},\quad \frac{CD}{BC} = \frac{c}{a}.\]
\Pg{g1-18}{18}Hence, in the diagrams of different gases, $CD \div BC$ will be proportional to the specific heat determined for equal volumes and for constant volume.

As the specific heat, thus determined, has probably the same value for most simple gases, the isentropics will have the same inclination in diagrams of this kind for most simple gases. This inclination may easily be found by a method which is independent of any units of measurement, for
\[BD : CD :: \left(\frac{d \log p}{d \log v}\right)_{\eta} : \left(\frac{d \log p}{d \log v}\right)_{t} :: \left(\frac{dp}{dv}\right)_{\eta} : \left(\frac{dp}{dv}\right)_{t},\]
i.e., $BD \div CD$ is equal to the quotient of the co-efficient of elasticity under the condition of no transmission of heat, divided by the co-efficient of elasticity at constant temperature. This quotient for a simple gas is generally given as 1.408 or 1.421. As
\[CA \div CD = \sqrt{2} = 1.414,\]
$BD$ is very nearly equal to $CA$ (for simple gases), which relation it may be convenient to use in the construction of the diagram.

In regard to compound gases the rule seems to be, that the specific heat (determined for equal volumes and for constant volume) is to the specific heat of a simple gas inversely as the volume of the compound is to the volume of its constituents (in the condition of gas); that is, the value of $BC \div CD$ for a compound gas is to the value of $BC \div CD$ for a simple gas, as the volume of the compound is to the volume of its constituents. Therefore, if we compare the diagrams (formed by this method) for a simple and a compound gas, the distance $DA$ and therefore $CD$ being the same in each, $BC$ in the diagram of the compound gas will be to $BC$ in the diagram of the simple gas as the volume of the compound is to the volume of its constituents.

Although the inclination of the isentropics is independent of the quantity of gas under consideration, the rate of increase of $\eta$ will vary with this quantity. In regard to the rate of increase of $t$, it is evident that if the whole diagram be divided into squares by isopiestics and isometrics drawn at equal distances, and isothermals be drawn as diagonals to these squares, the volumes of the isometrics, the pressures of the isopiestics and the temperatures of the isothermals will each form a geometrical series, and in all these series the ratio of two contiguous terms will be the same.

The properties of the diagrams obtained by the other methods mentioned on page~\Go{g1-17}{17} do not differ essentially from those just described. For example, in any such diagram, if through any point we draw an isentropic, an isothermal and an isopiestic, which cut any isometric not passing through the same point, the ratio of the segments of the isometric will have the value which has been found for $BC:CD$.

In treating the case of vapors also, it may be convenient to use
\Pg{g1-19}{19}diagrams in which $x = \log v$ and $y= \log p$, or in which $x = \eta$ and $y = \log t$; but the diagrams formed by these methods will evidently be radically different from one another. It is to be observed that each of these methods is what may be called a \textit{method of definite scale} for work and heat; that is, the value of $\gamma$ in any part of the diagram is independent of the properties of the fluid considered. In the first method $\gamma = \frac{1}{e^{x+y}},$ in the second $\gamma = \frac{1}{e^y}.$ In this respect these methods have an advantage over many others. For example, if we should make $x = \log v$, $y = \eta$, the value of $\gamma$ in any part of the diagram would depend upon the properties of the fluid, and would probably not vary in any case, except that of a perfect gas, according to any simple law.

\FigOne{g1-i-fig07}{0.266}{Fig. 7.}

The conveniences of the entropy-temperature method will be found to belong in nearly the same degree to the method in which the co-ordinates are equal to the entropy and the logarithm of the temperature. No serious difficulty attaches to the estimation of heat and work in a diagram formed on the latter method on account of the variation of the scale on which they are represented, as this variation follows so simple a law. It may often be of use to remember that such a diagram may be reduced to an entropy-temperature diagram by a vertical compression or extension, such that the distances of the isothermals shall be made proportional to their differences of temperature. Thus if we wish to estimate the work or heat of the circuit $ABCD$ (fig.~\Go{fig-g1-i-fig07}{7}), we may draw a number of equidistant ordinates (isentropics) as if to estimate the included area, and for each of the ordinates take the differences of temperature of the points where it cuts the circuit; these differences of temperature will be equal to the lengths of the segments made by the corresponding circuit in the entropy-temperature diagram upon a corresponding system of equidistant ordinates, and may be used to calculate the area of the circuit in the entropy-temperature diagram, i.e., to find the work or heat required. We may find the work of any path by applying the same process to the circuit formed by the path, the isometric of the final state, the line of no pressure (or any isopiestic; see note on page~\Go{g1-9}{9}), and the isometric of the initial state. And we may find the heat of any path by applying the same process to a circuit formed by the path, the ordinates of the extreme points and the line of absolute cold. That this line is at an infinite distance occasions no difficulty. The lengths of the ordinates in the entropy-temperature diagram which we desire are given by the temperature of points in the path determined (in either diagram) by equidistant ordinates.

\Pg{g1-20}{20}The properties of the part of the entropy-temperature diagram representing a mixture of vapor and liquid, which are given on page~\Go{g1-14}{14}, will evidently not be altered if the ordinates are made proportional to the logarithms of the temperatures instead of the temperatures simply.

The representation of specific heat in the diagram under discussion is peculiarly simple. The specific heat of any substance at constant volume or under constant pressure may be defined as the value of
\[\left(\frac{dH}{dt}\right)_{v}\,\,or\,\,\left(\frac{dH}{dt}\right)_{p},\,\,i.e.,\,\,\left(\frac{d\eta}{d \log t}\right)_{v}\,\,or\,\,\left(\frac{d\eta}{d \log t}\right)_{p},\]
for a certain quantity of the substance. Therefore, if we draw a diagram, in which $x = \eta$ and $y = \log t$, for that quantity of the substance which is used for the determination of the specific heat, the tangents of the angles made by the isometrics and the isopiestics with the ordinates in the diagram will be equal to the specific heat of the substance determined for constant volume and for constant pressure respectively. Sometimes, instead of the condition of constant volume or constant pressure, some other condition is used in the determination of specific heat. In all cases, the condition will be represented by a line in the diagram, and the tangent of the angle made by this line with an ordinate will be equal to the specific heat as thus defined. If the diagram be drawn for any other quantity of the substance, the specific heat for constant volume or constant pressure, or for any other condition, will be equal to the tangent of the proper angle in the diagram, multiplied by the ratio of the quantity of the substance for which the specific heat is determined to the quantity for which the diagram is drawn.\footnote{From this general property of the diagram, its character in the case of a perfect gas might be immediately deduced.}

\SecH{g1-1-s8}{The Volume-entropy Diagram.}

The method of representation, in which the co-ordinates of the point in the diagram are made equal to the volume and entropy of the body, presents certain characteristics which entitle it to a somewhat detailed consideration, and for some purposes give it substantial advantages over any other method. We might anticipate some of these advantages from the simple and symmetrical form of the general equations of thermodynamics, when volume and entropy are chosen as independent variables, viz:---\footnote{See page~\Go{g1-2}{2}, equations (\Go{g1-e-1-2}{2}), (\Go{g1-e-1-3}{3}) and (\Go{g1-e-1-4}{4}).\par In general, in this article, where differential coefficients are used, the quantity which is constant in the differentiation is indicated by a subscript letter. In this discussion of the volume-entropy diagram, however, $v$ and $\eta$ are uniformly regarded as the independent variables, and the subscript letter is omitted.}\Pg{g1-21}{21}
\[p = -\frac{d\epsilon}{dv}, \tag*{\EqT{g1-e-1-11}(11)}\]
\[t = \frac{d\epsilon}{d\eta}, \tag*{\EqT{g1-e-1-12}(12)}\]
\[dW = pdv,\]
\[dH = t d\eta.\]

Eliminating $p$ and $t$ we have also
\[dW = -\frac{d\epsilon}{dv}dv, \tag*{\EqT{g1-e-1-13}(13)}\]
\[dH = \frac{d\epsilon}{d\eta}d\eta. \tag*{\EqT{g1-e-1-14}(14)}\]

The geometrical relations corresponding to these equations are in the volume-entropy diagram extremely simple. To fix our ideas, let the axes of volume and entropy be horizontal and vertical respectively, volume increasing toward the right and entropy upward. Then the pressure taken negatively will equal the ratio of the difference of energy to the difference of volume of two adjacent points in the same horizontal line, and the temperature will equal the ratio of the difference of energy to the difference of entropy of two adjacent points in the same vertical line. Or, if a series of isodynamics be drawn for equal infinitesimal differences of energy, any series of horizontal lines will be divided into segments inversely proportional to the pressure, and any series of vertical lines into segments inversely proportional to the temperature. We see by equations (\Go{g1-e-1-13}{13}) and (\Go{g1-e-1-14}{14}), that for a motion parallel to the axis of volume, the heat received is 0, and the work done is equal to the decrease of the energy, while for a motion parallel to the axis of entropy, the work done is 0, and the heat received is equal to the increase of the energy. These two propositions are true either for elementary paths or for those of finite length. In general, the work for any element of a path is equal to the product of the pressure in that part of the diagram into the horizontal projection of the element of the path, and the heat received is equal to the product of the temperature into the vertical projection of the element of the path.

If we wish to estimate the value of the integrals $\int pdv$ and $\int td\eta$, which represent the work and heat of any path, by means of measurements upon the diagram, or if we wish to appreciate readily by the eye the approximate value of these expressions, or if we merely wish to illustrate their meaning by means of the diagram; for any of these purposes the diagram which we are now considering will have the advantage that it represents the differentials $dv$ and $d\eta$ more simply and clearly than any other.

\Pg{g1-22}{22}But we may also estimate the work and heat of any path by means of an integration extending over the elements of an area, viz: by the formulæ of page~\Go{g1-7}{7},
\[W^C = H^C = \Sigma^C \frac{1}{\gamma} \delta A,\]
\[W^S = \Sigma^{[S,\, v'',\, p^0,\, v']} \frac{1}{\gamma} \delta A,\]
\[H^S = \Sigma^{[S,\, \eta'',\, t^0,\, \eta']} \frac{1}{\gamma} \delta A.\]
In regard to the limits of integration in these formulæ, we see that for the work of any path which is not a circuit, the bounding line is composed of the path, the line of no pressure and two vertical lines, and for the heat of the path, the bounding line is composed of the path, the line of absolute cold and two horizontal lines.

\FigOne{g1-i-fig08}{0.372}{Fig. 8.}

As the sign of $\gamma$, as well as that of $\delta A$, will be indeterminate until we decide in which direction an area must be circumscribed in order to be considered positive, we will call an area positive which is circumscribed in the direction in which the hands of a watch move. This choice, with the positions of the axes of volume and entropy which we have supposed, will make the value of $\gamma$ in most cases positive, as we shall see hereafter.

The value of $\gamma$, in a diagram drawn according to this method, will depend upon the properties of the body for which the diagram is drawn. In this respect, this method differs from all the others which have been discussed in detail in this article. It is easy to find an expression for $\gamma$ depending simply upon the variations of the energy, by comparing the area and the work or heat of an infinitely small circuit in the form of a rectangle having its sides parallel to the two axes.

Let $N_{1}N_{2}N_{3}N_{4}$ (fig.~\Go{fig-g1-i-fig08}{8}) be such a circuit, and let it be described in the order of the numerals, so that the area is positive. Also let $\epsilon_{1},\,\epsilon_{2},\,\epsilon_{3},\,\epsilon_{4}$ represent the energy at the four corners. The work done in the four sides in order commencing at $N_{1}$, will be $\epsilon_{1}-\epsilon_{2},\,0,\,\epsilon_{3}-\epsilon_{4},\,0.$ The total work, therefore, for the rectangular circuit is
\[\epsilon_{1} - \epsilon_{2} + \epsilon_{3} - \epsilon_{4}.\]
Now as the rectangle is infinitely small, if we call its sides $dv$ and $d\eta$, the above expression will be equivalent to
\[-\frac{d^2\epsilon}{dv d\eta}dv d\eta.\]
\Pg{g1-23}{23}Dividing by the area $dv\,d\eta$, and writing $\gamma_{v,\eta}$ for the scale of work and heat in a diagram of this kind, we have
\[\frac{1}{\gamma_{v,\eta}} = -\frac{d^2\epsilon}{dv\,d\eta} = \frac{dp}{d\eta} = -\frac{dt}{dv}. \tag*{\EqT{g1-e-1-15}(15)}\]

The two last expressions for the value of $1 \div \gamma_{v, \eta}$ indicate that the value of $\gamma_{v, \eta}$ in different parts of the diagram will be indicated proportionally by the segments into which vertical lines are divided by a system of equidifferent isopiestics, and also by the segments into which horizontal lines are divided by a system of equidifferent isothermals. These results might also be derived directly from the propositions on page~\Go{g1-5}{5}.

As, in almost all cases, the pressure of a body is increased when it receives heat without change of volume, $\frac{dp}{d\eta}$ is in general positive, and the same will be true of $\gamma_{v, \eta}$ under the assumptions which we have made in regard to the directions of the axes (page~\Go{g1-21}{21}) and the definition of a positive area (page~\Go{g1-22}{22}).

In the estimation of work and heat it may often be of use to consider the deformation necessary to reduce the diagram to one of constant scale for work and heat. Now if the diagram be so deformed that each point remains in the same vertical line, but moves in this line so that all isopiestics become straight and horizontal lines at distances proportional to their differences of pressure, it will evidently become a volume-pressure diagram. Again, if the diagram be so deformed that each point remains in the same horizontal line, but moves in it so that isothermals become straight and vertical lines at distances proportional to their differences of temperature, it will become an entropy-temperature diagram. These considerations will enable us to compute numerically the work or heat of any path which is given in a volume-entropy diagram, when the pressure and temperature are known for all points of the path, in a manner analogous to that explained on page~\Go{g1-19}{19}.

The ratio of any element of area in the volume-pressure or the entropy-temperature diagram, or in any other in which the scale of work and heat is unity, to the corresponding element in the volume-entropy diagram is represented by $\frac{1}{\gamma_{v, \eta}}$ or $-\frac{d^2 \epsilon}{dv\,d\eta}.$ The cases in which this ratio is 0, or changes its sign, demand especial attention, as in such cases the diagrams of constant scale fail to give a satisfactory representation of the properties of the body, while no difficulty or inconvenience arises in the use of the volume-entropy diagram.

As $- \frac{d^2 \epsilon}{dv\,d\eta} = \frac{dp}{d\eta}$, its value is evidently zero in that part of the diagram which represents the body when in part solid, in part liquid,
\Pg{g1-24}{24}and in part vapor. The properties of such a mixture are very simply and clearly exhibited in the volume-entropy diagram.

\FigOne{g1-i-fig09}{0.355}{Fig. 9.}

Let the temperature and the pressure of the mixture, which are independent of the proportions of vapor, solid and liquid, be denoted by $t'$ and $p'$. Also let $V$, $L$ and $S$ (fig.~\Go{fig-g1-i-fig09}{9}) be points of the diagram which indicate the volume and entropy of the body in three perfectly defined states, viz: that of a vapor of temperature $t'$ and pressure $p'$, that of a liquid of the same temperature and pressure, and that of a solid of the same temperature and pressure. And let $v_{V}$, $\eta_{V}$, $v_{L}$, $\eta_{L}$, $v_{S}$, $\eta_{S}$ denote the volume and entropy of these states. The position of the point which represents the body, when part is vapor, part liquid, and part solid, these parts being as $\mu$, $\nu$, and $1 - \mu - \nu$, is determined by the equations
\[v = \mu v_{V} + \nu v_{L} + (1 - \mu - \nu)v_{S},\]
\[\eta = \mu \eta_{V} + \nu \eta_{L} + (1 - \mu - \nu)\eta_{S},\]
where $v$ and $\eta$ are the volume and entropy of the mixture. The truth of the first equation is evident. The second may be written
\[\eta - \eta_{S} = \mu(\eta_{V} - \eta_{S}) + \nu (\eta_{L} - \eta_{S}),\]
or multiplying by $t'$,
\[t'(\eta - \eta_{S}) = \mu t'(\eta_{V} - \eta_{S}) + \nu t'(\eta_{L} - \eta_{S}).\]
The first member of this equation denotes the heat necessary to bring the body from the state $S$ to the state of the mixture in question under the constant temperature $t'$, while the terms of the second member denote separately the heat necessary to vaporize the part $\mu$, and to liquefy the part $\nu$ of the body.

The values of $v$ and $\eta$ are such as would give the center of gravity of masses $\mu$, $\nu$ and $1 - \mu - \nu$ placed at the points $V$, $L$ and $S$.\footnote{These points will not be in the same straight line unless \[t'(\eta_{V} - \eta_{S}) : t'(\eta_{L} - \eta_{S}) :: v_{V} - v_{S} : v_{L} - v_{S},\] a condition very unlikely to be fulfilled by any substance. The first and second terms of this proportion denote the heat of vaporization (from the solid state) and that of liquefaction.} Hence the part of the diagram which represents a mixture of vapor, liquid and solid, is the triangle $VLS$. The pressure and temperature are constant for this triangle, i.e., an isopiestic and also an isothermal here expand to cover a space. The isodynamics are straight and equidistant for equal differences of energy. For $\frac{d\epsilon}{dv} = -p'$ and $\frac{d\epsilon}{d\eta} = t'$, both of which are constant throughout the triangle.

\Pg{g1-25}{25}This case can be but very imperfectly represented in the volume-pressure, or in the entropy-temperature diagram. For all points in the same vertical line in the triangle $VLS$ will, in the volume-pressure diagram, be represented by a single point, as having the same volume and pressure. And all the points in the same horizontal line will be represented in the entropy-temperature diagram by a single point, as having the same entropy and temperature. In either diagram, the whole triangle reduces to a straight line. It must reduce to a line in any diagram whatever of constant scale, as its area must become 0 in such a diagram. This must be regarded as a defect in these diagrams, as essentially different states are represented by the same point. In consequence, any circuit within the triangle $VLS$ will be represented in any diagram of constant scale by two paths of opposite directions superposed, the appearance being as if a body should change its state and then return to its original state by inverse processes, so as to repass through the same series of states. It is true that the circuit in question is like this combination of processes in one important particular, viz: that $W = H = 0$, i.e., there is no transformation of heat into work. But this very fact, that a circuit without transformation of heat into work is possible, is worthy of distinct representation.

\FigOne{g1-i-fig10}{0.439}{Fig. 10.}

A body may have such properties that in one part of the volume-entropy diagram $\frac{1}{\gamma_{v, \eta}}$, i.e., $\frac{dp}{d\eta}$ is positive and in another negative. These parts of the diagram may be separated by a line, in which $\frac{dp}{d\eta} = 0$, or by one in which $\frac{dp}{d\eta}$ changes abruptly from a positive to a negative value.\footnote{The line which represents the various states of water at its maximum density for various constant pressures is an example of the first case. A substance which as a liquid has no proper maximum density for constant pressure, but which expands in solidifying, affords an example of the second case.} (In part, also, they may be separated by an area in which $\frac{dp}{d\eta} = 0$.) In the representation of such cases in any diagram of constant scale, we meet with a difficulty of the following nature.

Let us suppose that on the right of the line $LL$ (fig.~\Go{fig-g1-i-fig10}{10}) in a volume-entropy diagram, $\frac{dp}{d\eta}$ is positive, and on the left negative. Then, if we draw any circuit $ABCD$ on the right side of $LL$, the direction
\Pg{g1-26}{26}being that of the hands of a watch, the work and heat of the circuit will be positive. But if we draw any circuit $EFGH$ in the same direction on the other side of the line $LL$, the work and heat will be negative. For
\[W = H = \sum \frac{1}{\gamma_{v,\eta}}\delta A = \sum \frac{dp}{d\eta}\delta A,\]
and the direction of the circuits makes the areas positive in both cases. Now if we should change this diagram into any diagram of constant scale, the areas of the circuits, as representing proportionally the work done in each case, must necessarily have opposite signs, i.e., the direction of the circuits must be opposite. We will suppose that the work done is positive in the diagram of constant scale, when the direction of the circuit is that of the hands of a watch.

\FigOne{g1-i-fig11}{0.307}{Fig. 11.}

Then, in that diagram, the circuit $ABCD$ would have that direction, and the circuit $EFGH$ the contrary direction, as in figure~\Go{fig-g1-i-fig11}{11}. Now if we imagine an indefinite number of circuits on each side of $LL$ in the volume-entropy diagram, it will be evident that to transform such a diagram into one of constant scale, so as to change the direction of all the circuits on one side of $LL$, and of none on the other the diagram must be \textit{folded over} along that line; so that the points on one side of $LL$ in a diagram of constant scale do not represent any states of the body, while on the other side of this line, each point, for a certain distance at least, represents two different states of the body, which in the volume-entropy diagram are represented by points on opposite sides of the line $LL$. We have thus in a part of the field two diagrams superposed, which must be carefully distinguished. If this be done, as by the help of different colors, or of continuous and dotted lines, or otherwise, and it is remembered that there is no continuity between these superposed diagrams, except along the bounding line $LL$, all the general theorems which have been developed in this article can be readily applied to the diagram. But to the eye or to the imagination, the figure will necessarily be much more confusing than a volume-entropy diagram.

If $\frac{dp}{d\eta} = 0$ for the line $LL$, there will be another inconvenience in the use of any diagram of constant scale, viz: in the vicinity of the line $LL$, $\frac{dp}{d\eta}$, i.e., $1\div \gamma_{v, \eta}$ will have a very small value, so that areas will be very greatly reduced in the diagram of constant scale, as compared\Pg{g1-27}{27} with the corresponding areas in the volume-entropy diagram. Therefore, in the former diagram, either the isometrics, or the isentropics, or both, will be crowded together in the vicinity of the line $LL$, so that this part of the diagram will be necessarily indistinct.

\FigOne{g1-i-fig12}{0.276}{Fig. 12.}

It may occur, however, in the volume-entropy diagram, that the same point must represent two different states of the body. This occurs in the case of liquids which can be vaporized. Let $MM$ (fig.~\Go{fig-g1-i-fig12}{12}) be the line representing the states of the liquid bordering upon vaporization. This line will be near to the axis of entropy, and nearly parallel to it. If the body is in a state represented by a point of the line $MM$, and is compressed without addition or subtraction of heat, it will remain of course liquid. Hence, the points of the space immediately on the left of $MM$ represent simple liquid. On the other hand, the body being in the original state, if its volume should be increased without addition or subtraction of heat, and if the conditions necessary for vaporization are present (conditions relative to the body enclosing the liquid in question, etc.), the liquid will become partially vaporized, but if these conditions are not present, it will continue liquid. Hence, every point on the right of $MM$ and sufficiently near to it represents two different states of the body, in one of which it is partially vaporized, and in the other it is entirely liquid. If we take the points as representing the mixture of vapor and liquid, they form one diagram, and if we take them as representing simple liquid, they form a totally different diagram superposed on the first. There is evidently no continuity between these diagrams except at the line $MM$; we may regard them as upon separate sheets united only along $MM$. For the body cannot pass from the state of partial vaporization to the state of liquid except at this line. The reverse process is indeed possible; the body can pass from the state of superheated liquid to that of partial vaporization, if the conditions of vaporization alluded to above are supplied, or if the increase of volume is carried beyond a certain limit, but not by gradual changes or reversible processes. After such a change, the point representing the state of the body will be found in a different position from that which it occupied before, but the change of state cannot be properly represented by any path, as during the change the body does not satisfy that condition of uniform temperature and pressure which has been assumed throughout this article, and which is necessary for the graphical methods under discussion. (See note on page~\Go{g1-1}{1}.)

\Pg{g1-28}{28}Of the two superposed diagrams, that which represents simple liquid is a continuation of the diagram on the left of $MM$. The isopiestics, isothermals and isodynamics pass from one to the other without abrupt change of direction or curvature. But that which represents a mixture of vapor and liquid will be different in its character, and its isopiestics and isothermals will make angles in general with the corresponding lines in the diagram of simple liquid. The isodynamics of the diagram of the mixture, and those of the diagram of simple liquid, will differ in general in curvature at the line $MM$, but not in direction, for $\frac{d\epsilon}{dv} = -p$ and $\frac{d\epsilon}{d\eta} = t.$

The case is essentially the same with some substances, as water, for example, about the line which separates the simple liquid from a mixture of liquid and solid.

In these cases the inconvenience of having one diagram superposed upon another cannot be obviated by any change of the principle on which the diagram is based. For no distortion can bring the three sheets, which are united along the line $MM$ (one on the left and two on the right), into a single plane surface without superposition. Such cases, therefore, are radically distinguished from those in which the superposition is caused by an unsuitable method of representation.

To find the character of a volume-entropy diagram of a perfect gas, we may make $\epsilon$ constant in equation (\Go{g1-e-1-d}{\textsc{d}}) on page~\Go{g1-13}{13}, which will give for the equation of an isodynamic and isothermal
\[\eta = a \log v + Const.,\]
and we may make $p$ constant in equation (\Go{g1-e-1-g}{\textsc{g}}), which will give for the equation of an isopiestic
\[\eta = (a + c) \log v + Const.\]
It will be observed that all the isodynamics and isothermals can be drawn by a single pattern and so also with the isopiestics.

The case will be nearly the same with vapors in a part of the diagram. In that part of the diagram which represents a mixture of liquid and vapor, the isothermals, which of course are identical with the isopiestics, are straight lines. For when a body is vaporized under constant pressure and temperature, the quantities of heat received are proportional to the increments of volume; therefore, the increments of entropy are proportional to the increments of volume. As $\frac{d\epsilon}{dv} = -p$ and $\frac{d\epsilon}{d\eta} = t$, any isothermal is cut at the same angle by all the isodynamics, and is divided into equal segments by equidifferent isodynamics. The latter property is useful in drawing systems of equidifferent isodynamics.

\SecH{g1-1-s9}{\Pg{g1-29}{29}Arrangement of the Isometric, Isopiestic, Isothermal and Isentropic about a Point.}

The arrangement of the isometric, the isopiestic, the isothermal and the isentropic drawn through any same point, in respect to the order in which they succeed one another around that point, and in respect to the sides of these lines toward which the volume, pressure, temperature and entropy increase, is not altered by any deformation of the surface on which the diagram is drawn, and is therefore independent of the method by which the diagram is formed.\footnote{It is here assumed that, in the vicinity of the point in question, each point in the diagram represents only one state of the body. The propositions developed in the following pages cannot be applied to points of the line where two superposed diagrams are united (see pages~\Go{g1-25}{25}--\Go{g1-28}{28}) without certain modifications.} This arrangement is determined by certain of the most characteristic thermodynamic properties of the body in the state in question, and serves in turn to indicate these properties. It is determined, namely, by the value of $\left(\frac{dp}{d\eta}\right)_{v}$ as positive, negative, or zero, i.e., by the effect of heat as increasing or diminishing the pressure when the volume is maintained constant, and by the nature of the internal thermodynamic equilibrium of the body as stable or neutral,---an unstable equilibrium, except as a matter of speculation, is of course out of the question.

Let us first examine the case in which $\left(\frac{dp}{d\eta}\right)_{v}$ is positive and the equilibrium is stable. As $\left(\frac{dp}{d\eta}\right)_{v}$ does not vanish at the point in question, there is a definite isopiestic passing through that point, on one side of which the pressures are greater, and on the other less, than on the line itself. As $\left(\frac{dt}{dv}\right)_{\eta} = - \left(\frac{dp}{d\eta}\right)_{v}$, the case is the same with the isothermal. It will be convenient to distinguish the sides of the isometric, isopiestic, etc., on which the volume, pressure, etc., increase, as the \textit{positive} sides of these lines. The condition of stability requires that, when the pressure is constant, the temperature shall increase with the heat received,---therefore with the entropy. This may be written $[dt:d\eta]_{p}>0.$\footnote{As the notation $\frac{dt}{d\eta}$ is used to denote the limit of the ratio of $dt$ to $d\eta$, it would not be quite accurate to say that the condition of stability requires that $\left(\frac{dt}{d\eta}\right)_{p}>0$. This condition requires that the ratio of the differences of temperature and entropy between the point in question and any other infinitely near to it and upon the same isopiestic should be positive. It is not necessary that the limit of this ratio should be positive.} It also requires that, when there is no transmission of heat, the pressure should increase as the volume diminishes, i.e., that $[dp:dv]_{\eta}<0$. Through the point in question,
\Pg{g1-30}{30}$A$ (fig.~\Go{fig-g1-i-fig13}{13}), let there be drawn the isometric $vv'$ and the isentropic $\eta \eta^\prime$, and let the positive sides of these lines be indicated as in the figure. The conditions $\left( \frac{dp}{d\eta}\right)_{v}>0$ and $[dp:dv]_{\eta}<0$ require that the pressure at $v$ and at $\eta$ shall be greater than at $A$, and hence, that the isopiestic shall fall as $pp'$ in the figure, and have its positive side turned as indicated. Again, the conditions $\left( \frac{dt}{dv}\right)_{\eta}<0$ and $[dt:d\eta]_{p}>0$ require that the temperature at $\eta$ and at $p$ shall be greater than at $A$, and hence, that the isothermal shall fall as $tt'$ and have its positive side turned as indicated. As it is not necessary that $\left( \frac{dt}{d\eta}\right)_{p}>0$, the lines $pp'$ and $tt'$ may be tangent to one another at $A$, provided that they cross one another, so as to have the same order about the point $A$ as is represented in the figure; i.e., they may have a contact of the second (or any even) order.\footnote{An example of this is doubtless to be found at the critical point of a fluid. See Dr. Andrews ``On the continuity of the gaseous and liquid states of matter.'' \textit{Phil. Trans.,} vol.~159, p.~575. If the isothermal and isopiestic have a simple tangency at $A$, on one side of that point they will have such directions as will express an unstable equilibrium. A line drawn through all such points in the diagram will form a boundary to the \textit{possible} part of the diagram. It may be that the part of the diagram of a fluid, which represents the superheated liquid state, is bounded on one side by such a line.} But the condition that $\left( \frac{dp}{d\eta}\right)_{v}>0$, and hence $\left( \frac{dt}{dv}\right)_{\eta}<0$, does not allow $pp'$ to be tangent to $vv'$, nor $tt'$ to $\eta \eta^\prime$.

\FigOne{g1-i-fig13}{0.407}{Fig. 13.}

If $\left( \frac{dp}{d\eta}\right)_{v}$ be still positive, but the equilibrium be neutral, it will be possible for the body to change its state without change either of temperature or of pressure; i.e., the isothermal and isopiestic will be identical. The lines will fall as in figure~\Go{fig-g1-i-fig13}{13}, except that the isothermal and isopiestic will be superposed.

In like manner, if $\left( \frac{dp}{d\eta}\right)_{v}<0$, it may be proved that the lines will fall as in figure~\Go{fig-g1-i-fig14}{14} for stable equilibrium, and in the same way for neutral equilibrium, except that $pp'$ and $tt'$ will be superposed.\footnote{When it is said that the arrangement of the lines in the diagram must be like that in figure~\Go{fig-g1-i-fig13}{13} or in figure~\Go{fig-g1-i-fig14}{14}, it is not meant to exclude the case in which the figure~(\Go{fig-g1-i-fig13}{13} or 14) must be turned over, in order to correspond with the diagram. In the case, however, of diagrams formed by any of the methods mentioned in this article, if the directions of the axes be such as we have assumed, the agreement with figure~\Go{fig-g1-i-fig13}{13} will be \textit{without inversion,} and the agreement with fig.~\Go{fig-g1-i-fig14}{14} will also be \textit{without inversion} for volume-entropy diagrams, but \textit{with inversion} for volume-pressure or entropy-temperature diagrams, or those in which $x = \log v$ and $y = \log p$, or $x = \eta$ and $y = \log t$.}

\Pg{g1-31}{31}The case that $\left(\frac{dp}{d\eta}\right)_{v}=0$ includes a considerable number of conceivable cases, which would require to be distinguished. It will be sufficient to mention those most likely to occur.

In a field of stable equilibrium it may occur that $\left(\frac{dp}{d\eta}\right)_{v}=0$ along a line, on one side of which $\left(\frac{dp}{d\eta}\right)_{v}>0$, and on the other side $\left(\frac{dp}{d\eta}\right)_{v}<0$. At any point in such a line the isopiestics will be tangent to the isometrics and the isothermals to the isentropics. (See, however, note on page~\Go{g1-29}{29}.)

\FigOne{g1-i-fig14}{0.352}{Fig. 14.}

In a field of neutral equilibrium representing a mixture of two different states of the substance, where the isothermals and isopiestics are identical, a line may occur which has the threefold character of an isometric, an isothermal and an isopiestic. For such a line $\left(\frac{dp}{d\eta}\right)_{v}=0$. If $\left(\frac{dp}{d\eta}\right)_{v}$ has opposite signs on opposite sides of this line, it will be an isothermal of maximum or minimum temperature.\footnote{As some liquids expand and others contract in solidifying, it is possible that there are some which will solidify either with expansion, or without change of volume, or with contraction, according to the pressure. If any such there are, they afford examples of the case mentioned above.}

The case in which the body is partly solid, partly liquid and partly vapor has already been sufficiently discussed. (See pages~\Go{g1-23}{23}, \Go{g1-24}{24}.)

The arrangement of the isometric, isopiestic, etc., as given in figure~\Go{fig-g1-i-fig13}{13}, will indicate directly the sign of any differential co-efficient of the form $\left(\frac{du}{dw}\right)_{z}$, where $u$, $w$ and $z$ may be any of the quantities $v$, $p$, $t$, $\eta$ (and $\epsilon$, if the isodynamic be added in the figure). The value of such a differential co-efficient will be indicated, when the rates of increase of $v$, $p$, etc., are indicated, as by isometrics, etc., drawn both for the values of $v$, etc., at the point $A$, and for values differing from these by a small quantity. For example, the value of $\left(\frac{dp}{dv}\right)_{\eta}$ will be indicated by the ratio of the segments intercepted upon an isentropic by a pair of isometrics and a pair of isopiestics, of which the differences of volume and pressure have the same numerical value. The case in which $W$ or $H$ appears in the numerator or denominator instead of a
\Pg{g1-32}{32}function of the state of the body, can be reduced to the preceding by the substitution of $pdv$ for $dW$, or that of $td\eta$ for $dH$.

In the foregoing discussion, the equations which express the fundamental principles of thermodynamics in an analytical form have been assumed, and the aim has only been to show how the same relations may be expressed geometrically. It would, however, be easy, starting from the first and second laws of thermodynamics as usually enunciated, to arrive at the same results without the aid of analytical formulæ,---to arrive, for example, at the conception of energy, of entropy, of absolute temperature, in the construction of the diagram without the analytical definitions of these quantities, and to obtain the various properties of the diagram without the analytical expression of the thermodynamic properties which they involve. Such a course would have been better fitted to show the independence and sufficiency of a graphical method, but perhaps less suitable for an examination of the comparative advantages or disadvantages of different graphical methods.

The possibility of treating the thermodynamics of fluids by such graphical methods as have been described evidently arises from the fact that the state of the body considered, like the position of a point in a plane, is capable of two and only two independent variations. It is, perhaps, worthy of notice, that when the diagram is only used to demonstrate or illustrate general theorems, it is not necessary, although it may be convenient, to assume any particular method of forming the diagram; it is enough to suppose the different states of the body to be represented continuously by points upon a sheet.
\PaperH{g1-paper-2}{\Pg{g1-33}{33}II.}{A METHOD OF GEOMETRICAL REPRESENTATION OF THE THERMODYNAMIC PROPERTIES OF SUBSTANCES BY MEANS OF SURFACES.}{First printed in the \textit{Transactions of the Connecticut Academy}, vol.~2, pp.~382--404 (December 1873).}

\textsc{The} leading thermodynamic properties of a fluid are determined by the relations which exist between the volume, pressure, temperature, energy, and entropy of a given mass of the fluid in a state of thermodynamic equilibrium. The same is true of a solid in regard to those properties which it exhibits in processes in which the pressure is the same in every direction about any point of the solid. But all the relations existing between these five quantities for any substance (three independent relations) may be deduced from the single relation existing for that substance between the volume, energy, and entropy. This may be done by means of the general equation,
\[d\epsilon = td\eta - pdv, \tag*{\EqT{g1-e-2-1}(1)}\footnotetext{For the demonstration of this equation, and in regard to the units used in the measurement of the quantities, the reader is referred to page 2.}\]
\begin{flalign*}&\text{that is,}&& p = - \left(\frac{d \epsilon}{dv}\right)_{\eta}, &&\tag*{\EqT{g1-e-2-2}(2)}\end{flalign*}
\[t =  \left(\frac{d \epsilon}{d \eta}\right)_{v}, \tag*{\EqT{g1-e-2-3}(3)}\]
where $v$, $p$, $t$, $\epsilon,$ and $\eta$ denote severally the volume, pressure, absolute temperature, energy, and entropy of the body considered. The subscript letter after the differential coefficient indicates the quantity which is supposed constant in the differentiation.

\SubsH{g1-2-s1}{\textit{Representation of Volume, Entropy, Energy, Pressure, and Temperature.}}

Now the relation between the volume, entropy, and energy may be represented by a surface, most simply if the rectangular co-ordinates of the various points of the surface are made equal to the volume, entropy, and energy of the body in its various states. It may be interesting to examine the properties of such a surface, which
\Pg{g1-34}{34}we will call the thermodynamic surface of the body for which it is formed.\footnote{Professor J. Thomson has proposed and used a surface in which the co-ordinates are proportional to the volume, pressure, and temperature of the body. (\textit{Proc. Roy. Soc.,} Nov. 16, 1871, vol.~xx, p.~1; and \textit{Phil. Mag.,} vol.~xliii, p.~227.) It is evident, however, that the relation between the volume, pressure, and temperature affords a less complete knowledge of the properties of the body than the relation between the volume, entropy, and energy. For, while the former relation is entirely determined by the latter, and can be derived from it by differentiation, the latter relation is by no means determined by the former.}

To fix our ideas, let the axes of $v$, $\eta$, and $\epsilon$ have the directions usually given to the axes of $X$, $Y$, and $Z$ ($v$ increasing to the right, $\eta$ forward, and $\epsilon$ upward). Then the pressure and temperature of the state represented by any point of the surface are equal to the tangents of the inclinations of the surface to the horizon at that point, as measured in planes perpendicular to the axes of $\eta$ and of $v$ respectively. (Eqs. 2 and 3.) It must be observed, however, that in the first case the angle of inclination is measured upward from the direction of \textit{decreasing} $v$, and in the second, upward from the direction of \textit{increasing} $\eta$. Hence, the tangent plane at any point indicates the temperature and pressure of the state represented. It will be convenient to speak of a plane as representing a certain pressure and temperature, when the tangents of its inclinations to the horizon, measured as above, are equal to that pressure and temperature.

Before proceeding farther, it may be worth while to distinguish between what is essential and what is arbitrary in a surface thus formed. The position of the plane $v = 0$ in the surface is evidently fixed, but the position of the planes $\eta = 0$, $\epsilon = 0$ is arbitrary, provided the direction of the axes of $\eta$ and $\epsilon$ be not altered. This results from the nature of the definitions of entropy and energy, which involve each an arbitrary constant. As we may make $\eta = 0$ and $\epsilon = 0$ for any state of the body which we may choose, we may place the origin of co-ordinates at any point in the plane $v = 0$. Again, it is evident from the form of equation (\Go{g1-e-2-1}{1}) that whatever changes we may make in the units in which volume, entropy, and energy are measured, it will always be possible to make such changes in the units of temperature and pressure, that the equation will hold true in its present form, without the introduction of constants. It is easy to see how a change of the units of volume, entropy, and energy would affect the surface. The projections parallel to any one of the axes of distances between points of the surface would be changed in the ratio inverse to that in which the corresponding unit had been changed. These considerations enable us to foresee to a certain extent the nature of the general properties of the surface which we are to investigate. They
\Pg{g1-35}{35}must be such, namely, as shall not be affected by any of the changes mentioned above. For example, we may find properties which concern the plane $v = 0$ (as that the whole surface must necessarily fall on the positive side of this plane), but we must not expect to find properties which concern the planes $\eta = 0$, or $\epsilon = 0$, in distinction from others parallel to them. It may be added that, as the volume, entropy, and energy of a body are equal to the sums of the volumes, entropies, and energies of its parts, if the surface should be constructed for bodies differing in quantity but not in kind of matter, the different surfaces thus formed would be similar to one another, their linear dimensions being proportional to the quantities of matter.

\SubsH{g1-2-s2}{\textit{Nature of that Part of the Surface which represents States which are not Homogeneous.}}

This mode of representation of the volume, entropy, energy, pressure, and temperature of a body will apply as well to the case in which different portions of the body are in different states (supposing always that the whole is in a state of thermodynamic equilibrium), as to that in which the body is uniform in state throughout. For the body taken as a whole has a definite volume, entropy, and energy, as well as pressure and temperature, and the validity of the general equation (\Go{g1-e-2-1}{1}) is independent of the uniformity or diversity in respect to state of the different portions of the body.\footnote{It is, however, supposed in this equation that the variations in the state of the body, to which $dv$, $d\eta$, and $d\epsilon$ refer, are such as may be produced \textit{reversibly} by expansion and compression or by addition and subtraction of heat. Hence, when the body consists of parts in different states, it is necessary that these states should be such as can pass either into the other without sensible change of pressure or temperature. Otherwise, it would be necessary to suppose in the differential equation (\Go{g1-e-2-1}{1}) that the proportion in which the body is divided into the different states remains constant. But such a limitation would render the equation as applied to a compound of different states valueless for our present purpose. If, however, we leave out of account the cases in which we regard the states as chemically different from one another, which lie beyond the scope of this paper, experience justifies us in assuming the above condition (that either of the two states existing in contact can pass into the other without sensible change of the pressure or temperature), as at least approximately true, when one of the states is fluid. But if both are solid, the necessary mobility of the parts is wanting. It must therefore be understood, that the following discussion of the compound states is not intended to apply without limitation to the exceptional cases, where we have two different solid states of the same substance at the same pressure and temperature. It may be added that the thermodynamic equilibrium which subsists between two such solid states of the same substance differs from that which subsists when one of the states is fluid, very much as in statics an equilibrium which is maintained by friction differs from that of a frictionless machine in which the active forces are so balanced, that the slightest change of force will produce motion in either direction. Another limitation is rendered necessary by the fact that in the following discussion the magnitude and form of the bounding and dividing surfaces are left out of account; so that the results are in general strictly valid only in cases in which the influence of these particulars may be neglected. When, therefore, two states of the substance are spoken of as in contact, it must be understood that the surface dividing them is plane. To consider the subject in a more general form, it would be necessary to introduce considerations which belong to the theories of capillarity and crystallization.} It is evident, therefore, that
\Pg{g1-36}{36}the thermodynamic surface, for many substances at least, can be divided into two parts, of which one represents the homogeneous states, the other those which are not so. We shall see that, when the former part of the surface is given, the latter can readily be formed, as indeed we might expect. We may therefore call the former part the primitive surface, and the latter the derived surface.

To ascertain the nature of the derived surface and its relations to the primitive surface sufficiently to construct it when the latter is given, it is only necessary to use the principle that the volume, entropy, and energy of the whole body are equal to the sums of the volumes, entropies, and energies respectively of the parts, while the pressure and temperature of the whole are the same as those of each of the parts. Let us commence with the case in which the body is in part solid, in part liquid, and in part vapor. The position of the point determined by the volume, entropy, and energy of such a compound will be that of the center of gravity of masses proportioned to the masses of solid, liquid, and vapor placed at the three points of the primitive surface which represent respectively the states of complete solidity, complete liquidity, and complete vaporization, each at the temperature and pressure of the compound. Hence, the part of the surface which represents a compound of solid, liquid, and vapor is a plane triangle, having its vertices at the points mentioned. The fact that the surface is here plane indicates that the pressure and temperature are here constant, the inclination of the plane indicating the value of these quantities. Moreover, as these values are the same for the compound as for the three different homogeneous states corresponding to its different portions, the plane of the triangle is tangent at each of its vertices to the primitive surface, viz: at one vertex to that part of the primitive surface which represents solid, at another to the part representing liquid, and at the third to the part representing vapor.

When the body consists of a compound of two different homogeneous states, the point which represents the compound state will be at the center of gravity of masses proportioned to the masses of the parts of the body in the two different states and placed at the points of the primitive surface which represent these two states (i.e., which represent the volume, entropy, and energy of the body, if its whole mass were supposed successively in the two homogeneous states which occur in its parts). It will therefore be found upon the straight line
\Pg{g1-37}{37}which unites these two points. As the pressure and temperature are evidently constant for this line, a single plane can be tangent to the derived surface throughout this line and at each end of the line tangent to the primitive surface.\footnote{It is here shown that, if two different states of the substance are such that they can exist permanently in contact with each other, the points representing these states in the thermodynamic surface have a common tangent plane. We shall see hereafter that the converse of this is true,---that, if two points in the thermodynamic surface have a common tangent plane, the states represented are such as can permanently exist in contact; and we shall also see what determines the direction of the discontinuous change which occurs when two different states of the same pressure and temperature, for which the condition of a common tangent plane is not satisfied, are brought into contact. It is easy to express this condition analytically. Resolving it into the conditions, that the tangent planes shall be parallel, and that they shall cut the axis of $\epsilon$ at the same point, we have the equations \[p' = p'', \tag*{\EqT{g1-e-2-xalpha}($\alpha$)}\]
\[t' = t'', \tag*{\EqT{g1-e-2-xbeta}($\beta$)}\]
\[\epsilon^\prime -t'\eta^\prime + p'v' = \epsilon^{\prime \prime} - t''\eta^{\prime \prime} + p''v'', \tag*{\EqT{g1-e-2-xgamma}($\gamma$)}\] where the letters which refer to the different states are distinguished by accents. If there are three states which can exist in contact, we must have for these states, \[p' = p'' = p''',\]
\[t' = t'' = t''',\]
\[\epsilon^\prime -t'\eta^\prime + p'v' = \epsilon^{\prime \prime} - t''\eta^{\prime \prime} + p''v'' = \epsilon^{\prime \prime \prime} - t'''\eta^{\prime \prime \prime} + p'''v'''.\] These results are interesting, as they show us how we might foresee whether two given states of a substance of the same pressure and temperature, can or cannot exist in contact. It is indeed true, that the values of $\epsilon$ and $\eta$ cannot like those of $v$, $p$, and $t$ be ascertained by mere measurements upon the substance while in the two states in question. It is necessary, in order to find the value of $\epsilon^{\prime \prime} - \epsilon^\prime$ or $\eta^{\prime \prime} - \eta^\prime$, to carry out measurements upon a process by which the substance is brought from one state to the other, \textit{but this need not be by a process in which the two given states shall be found in contact,} and in some cases at least it may be done by processes in which the body remains always homogeneous in state. For we know by the experiments of Dr. Andrews, \textit{Phil. Trans.}, vol.~159, p.~575, that carbonic acid may be carried from any of the states which we usually call liquid to any of those which we usually call gas, without losing its homogeneity. Now, if we had so carried it from a state of liquidity to a state of gas of the same pressure and temperature, making the proper measurements in the process, we should be able to foretell what would occur if these two states of the substance should be brought together,---whether evaporation would take place, or condensation, or whether they would remain unchanged in contact,---although we had never seen the phenomenon of the coexistence of these two states, or of any other two states of this substance. Equation ($\gamma$) may be put in a form in which its validity is at once manifest for two states which can pass either into the other at a constant pressure and temperature. If we put $p'$ and $t'$ for the equivalent $p''$ and $t''$, the equation may be written \[\epsilon^{\prime \prime} - \epsilon^\prime = t' (\eta^{\prime \prime} - \eta^\prime)- p' (v'' - v').\] Here the left hand member of the equation represents the difference of energy in the two states, and the two terms on the right represent severally the heat received and the work done when the body passes from one state to the other. The equation may also be derived at once from the general equation (\Go{g1-e-2-1}{1}) by integration. It is well known that when the two states being both fluid meet in a curved surface, instead of ($\alpha$) we have $p'' - p' = T \left(\frac{1}{r} + \frac{1}{r'}\right),$ where $r$ and $r'$ are the radii of the principal curvatures of the surface of contact at any point (positive, if the concavity is toward the mass to which $p''$ refers), and $T$ is what is called the \textit{superficial tension}. Equation ($\beta$), however, holds good for such cases, and it might easily be proved that the same is true of equation ($\gamma$). In other words, the tangent planes for the points in the thermodynamic surface representing the two states cut the plane $v = 0$ in the same line.} If we now imagine the temperature and pressure of the compound to vary, the two points of the primitive surface, the line in the derived surface uniting them, and the tangent
\Pg{g1-38}{38}plane will change their positions, maintaining the aforesaid relations. We may conceive of the motion of the tangent plane as produced by rolling upon the primitive surface, while tangent to it in two points, and as it is also tangent to the derived surface in the lines joining these points, it is evident that the latter is a developable surface and forms a part of the envelop of the successive positions of the rolling plane. We shall see hereafter that the form of the primitive surface is such that the double tangent plane does not cut it, so that this rolling is physically possible.

\FigOne{g1-ii-fig01}{0.251}{Fig. 1.}

From these relations may be deduced by simple geometrical considerations one of the principal propositions in regard to such compounds. Let the tangent plane touch the primitive surface at the two points $L$ and $V$ (fig.~\Go{fig-g1-ii-fig01}{1}), which, to fix our ideas, we may suppose to represent liquid and vapor; let planes pass through these points perpendicular to the axes of $v$ and $\eta$ respectively, intersecting in the line $AB$, which will be parallel to the axis of $\epsilon$. Let the tangent plane cut this line at $A$, and let $LB$ and $VC$ be drawn at right angles to $AB$ and parallel to the axes of $\eta$ and $v$. Now the pressure and temperature represented by the tangent plane are evidently $\frac{AC}{CV}$ and $\frac{AB}{BL}$ respectively, and if we suppose the tangent plane in rolling upon the primitive surface to turn about its instantaneous axis $LV$ an infinitely small angle, so as to meet $AB$ in $A'$, $dp$ and $dt$ will be equal to $\frac{AA'}{CV}$ and $\frac{AA'}{BL}$ respectively. Therefore,
\[\frac{dp}{dt} = \frac{BL}{CV} = \frac{\eta^{\prime \prime} - \eta^\prime}{v'' - v'},\]
where $v'$ and $\eta^\prime$ denote the volume and entropy for the point $L$, and $v''$ and $\eta^{\prime \prime}$ those for the point $V$. If we substitute for $\eta^{\prime \prime} - \eta^\prime$ its equivalent $\frac{r}{t}$ ($r$ denoting the heat of vaporization), we have the equation in its usual form, $\frac{dp}{dt} = \frac{r}{t (v'' - v')}.$

\SubsH{g1-2-s3}{\Pg{g1-39}{39}\textit{Properties of the Surface relating to Stability of Thermodynamic Equilibrium.}}

We will now turn our attention to the geometrical properties of the surface, which indicate whether the thermodynamic equilibrium of the body is stable, unstable, or neutral. This will involve the consideration, to a certain extent, of the nature of the processes which take place when equilibrium does not subsist. We will suppose the body placed in a medium of constant pressure and temperature; but as, when the pressure or temperature of the body at its surface differs from that of the medium, the immediate contact of the two is hardly consistent with the continuance of the initial pressure and temperature of the medium, both of which we desire to suppose constant, we will suppose the body separated from the medium by an envelop which will yield to the smallest differences of pressure between the two, but which can only yield very gradually, and which is also a very poor conductor of heat. It will be convenient and allowable for the purposes of reasoning to limit its properties to those mentioned, and to suppose that it does not occupy any space, or absorb any heat except what it transmits, i.e., to make its volume and its specific heat 0. By the intervention of such an envelop, we may suppose the action of the body upon the medium to be so retarded as not sensibly to disturb the uniformity of pressure and temperature in the latter.

When the body is not in a state of thermodynamic equilibrium, its state is not one of those which are represented by our surface. The body, however, as a whole has a certain volume, entropy, and energy, which are equal to the sums of the volumes, etc., of its parts.\footnote{As the discussion is to apply to cases in which the parts of the body are in (sensible) motion, it is necessary to define the sense in which the word \textit{energy} is to be used. We will use the word as \textit{including the vis viva of sensible motions.}} If, then, we suppose points endowed with mass proportional to the masses of the various parts of the body, which are in different thermodynamic states, placed in the positions determined by the states and motions of these parts, (i.e., so placed that their co-ordinates are equal to the volume, entropy, and energy of the whole body supposed successively in the same states and endowed with the same velocities as the different parts), the center of gravity of such points thus placed will evidently represent by its co-ordinates the volume, entropy, and energy of the whole body. If all parts of the body are at rest, the point representing its volume, entropy, and energy will be the center of gravity of a number of points upon the primitive surface. The effect of motion in the parts of the body will be to move the corresponding points parallel to the axis of $\epsilon$, a distance equal in each case to the \textit{vis viva} of the whole body, if endowed with the
\Pg{g1-40}{40}velocity of the part represented;---the center of gravity of points thus determined will give the volume, entropy, and energy of the whole body.

Now let us suppose that the body having the initial volume, entropy, and energy, $v'$, $\eta^\prime$, and $\epsilon^\prime$, is placed (enclosed in an envelop as aforesaid) in a medium having the constant pressure $P$ and temperature $T$, and by the action of the medium and the interaction of its own parts comes to a final state of rest in which its volume, etc., are $v''$, $\eta^{\prime \prime}$, $\epsilon^{\prime \prime}$;---we wish to find a relation between these quantities. If we regard, as we may, the medium as a very large body, so that imparting heat to it or compressing it within moderate limits will have no appreciable effect upon its pressure and temperature, and write $V$, $H$, and $E$, for its volume, entropy, and energy, equation (\Go{g1-e-2-1}{1}) becomes
\[dE = TdH - PdV,\]
which we may integrate regarding $P$ and $T$ as constants, obtaining
\[E'' - E' = TH'' - TH' - PV'' + PV', \tag*{\EqT{g1-e-2-a}(a)}\]
where $E'$, $E''$, etc., refer to the initial and final states of the medium. Again, as the sum of the energies of the body and the surrounding medium may become less, but cannot become greater (this arises from the nature of the envelop supposed), we have
\[\epsilon^{\prime \prime} + E'' \leqq \epsilon^\prime + E'. \tag*{\EqT{g1-e-2-b}(b)}\]
Again as the sum of the entropies may increase but cannot diminish
\[\eta^{\prime \prime} + H'' \geqq \eta^\prime + H'. \tag*{\EqT{g1-e-2-c}(c)}\]
Lastly, it is evident that
\[v'' + V'' = v' + V'. \tag*{\EqT{g1-e-2-d}(d)}\]
These four equations may be arranged with slight changes as follows:
\[-E'' + TH'' - PV'' = -E' + TH' - PV'\]
\[\epsilon^{\prime \prime} + E'' \leqq \epsilon^\prime + E'\]
\[-T \eta^{\prime \prime} - TH'' \leqq -T \eta^\prime -TH'\]
\[Pv'' + PV'' = Pv' + PV'.\]
By addition we have
\[\epsilon^{\prime \prime} - T \eta^{\prime \prime} + Pv'' \leqq \epsilon^\prime - T \eta^\prime + Pv'. \tag*{\EqT{g1-e-2-e}(e)}\]
Now the two members of this equation evidently denote the vertical distances of the points $(v'', \eta^{\prime \prime}, \epsilon^{\prime \prime})$ and $(v', \eta^\prime, \epsilon^\prime)$ above the plane passing through the origin and representing the pressure $P$ and temperature $T$. And the equation expresses that the ultimate distance is less or at most equal to the initial. It is evidently immaterial whether the distances be measured vertically or normally, or that the fixed plane representing $P$ and $T$ should pass through the origin; but distances must be considered negative when measured from a point below the plane.

\Pg{g1-41}{41}It is evident that the sign of inequality holds in (\textit{e}) if it holds in either (\textit{b}) or (\textit{c}), therefore, it holds in (\textit{e}) if there are any differences of pressure or temperature between the different parts of the body or between the body and the medium, or if any part of the body has sensible motion. (In the latter case, there would be an increase of entropy due to the conversion of this motion into heat.) But even if the body is initially without sensible motion and has throughout the same pressure and temperature as the medium, the sign $<$ will still hold if different parts of the body are in states represented by points in the thermodynamic surface at different distances from the fixed plane representing $P$ and $T$. For it certainly holds if such initial circumstances are followed by differences of pressure or temperature, or by sensible velocities. Again, the sign of inequality would necessarily hold if one part of the body should pass, without producing changes of pressure or temperature or sensible velocities, into the state of another part represented by a point not at the same distance from the fixed plane representing $P$ and $T$. But these are the only suppositions possible in the case, unless we suppose that equilibrium subsists, which would require that the points in question should have a common tangent plane (page~\Go{g1-37}{37}), whereas by supposition the planes tangent at the different points are parallel but not identical.

The results of the preceding paragraph may be summed up as follows:---Unless the body is initially without sensible motion, and its state, if homogeneous, is such as is represented by a point in the primitive surface where the tangent plane is parallel to the fixed plane representing $P$ and $T$, or, if the body is not homogeneous in state, unless the points in the primitive surface representing the states of its parts have a common tangent plane parallel to the fixed plane representing $P$ and $T$, such changes will ensue that the distance of the point representing the volume, entropy, and energy of the body from that fixed plane will be diminished (distances being considered negative if measured from points beneath the plane). Let us apply this result to the question of the stability of the body when surrounded, as supposed, by a medium of constant temperature and pressure.

The state of the body in equilibrium will be represented by a point in the thermodynamic surface, and as the pressure and temperature of the body are the same as those of the surrounding medium, we may take the tangent plane at that point as the fixed plane representing $P$ and $T$. If the body is not homogeneous in state, although in equilibrium, we may, for the purposes of this discussion of stability, either take a point in the derived surface as representing its state, or we may take the points in the primitive surface which represent the states of the different parts of the body. These points, as we have
\Pg{g1-42}{42}seen (page~\Go{g1-37}{37}), have a common tangent plane, which is identical with the tangent plane for the point in the derived surface.

Now, if the form of the surface be such that it falls above the tangent plane except at the single point of contact, the equilibrium is necessarily stable; for if the condition of the body be slightly altered, either by imparting sensible motion to any part of the body, or by slightly changing the state of any part, or by bringing any small part into any other thermodynamic state whatever, or in all of these ways, the point representing the volume, entropy, and energy of the whole body will then occupy a position \textit{above} the original tangent plane, and the proposition above enunciated shows that processes will ensue which will diminish the distance of this point from that plane, and that such processes cannot cease until the body is brought back into its original condition, when they will necessarily cease on account of the form supposed of the surface.

On the other hand, if the surface have such a form that any part of it falls below the fixed tangent plane, the equilibrium will be unstable. For it will evidently be possible by a slight change in the original condition of the body (that of equilibrium with the surrounding medium and represented by the point or points of contact) to bring the point representing the volume, entropy, and energy of the body into a position \textit{below} the fixed tangent plane, in which case we see by the above proposition that processes will occur which will carry the point still farther from the plane, and that such processes cannot cease until all the body has passed into some state entirely different from its original state.

It remains to consider the case in which the surface, although it does not anywhere fall below the fixed tangent plane, nevertheless meets the plane in more than one point. The equilibrium in this case, as we might anticipate from its intermediate character between the cases already considered, is neutral. For if any part of the body be changed from its original state into that represented by another point in the thermodynamic surface lying in the same tangent plane, equilibrium will still subsist. For the supposition in regard to the form of the surface implies that uniformity in temperature and pressure still subsists, nor can the body have any necessary tendency to pass entirely into the second state or to return into the original state, for a change of the values of $T$ and $P$ less than any assignable quantity would evidently be sufficient to reverse such a tendency if any such existed, as either point at will could by such an infinitesimal variation of $T$ and $P$ be made the nearer to the plane representing $T$ and $P$.

It must be observed that in the case where the thermodynamic surface at a certain point is concave upward in both its principal
\Pg{g1-43}{43}curvatures, but somewhere falls below the tangent plane drawn through that point, the equilibrium although unstable in regard to \textit{discontinuous} changes of state is stable in regard to \textit{continuous} changes, as appears on restricting the test of stability to the vicinity of the point in question; that is, if we suppose a body to be in a state represented by such a point, although the equilibrium would show itself unstable if we should introduce into the body a small portion of the same substance in one of the states represented by points below the tangent plane, yet if the conditions necessary for such a discontinuous change are not present, the equilibrium would be stable. A familiar example of this is afforded by liquid water when heated at any pressure above the temperature of boiling water at that pressure.\footnote{If we wish to express in a single equation the necessary and sufficient condition of thermodynamic equilibrium for a substance when surrounded by a medium of constant pressure $P$ and temperature $T$, this equation may be written \[\delta (\epsilon - T\eta + Pv) = 0,\] when $\delta$ refers to the variation produced by any variations in the state of the parts of the body, and (when different parts of the body are in different states) in the proportion in which the body is divided between the different states. The condition of stable equilibrium is that the value of the expression in the parenthesis shall be a minimum.}

\SubsH{g1-2-s4}{\textit{Leading Features of the Thermodynamic Surface for Substances which take the forms of Solid, Liquid, and Vapor.}}

We are now prepared to form an idea of the general character of the primitive and derived surfaces and their mutual relations for a substance which takes the forms of solid, liquid, and vapor. The primitive surface will have a triple tangent plane touching it at the three points which represent the three states which can exist in contact. Except at these three points, the primitive surface falls entirely above the tangent plane. That part of the plane which forms a triangle having its vertices at the three points of contact, is the derived surface which represents a compound of the three states of the substance. We may now suppose the plane to roll on the under side of the surface, continuing to touch it in two points without cutting it. This it may do in three ways, viz: it may commence by turning about any one of the sides of the triangle aforesaid. Any pair of points which the plane touches at once represent states which can exist permanently in contact. In this way six lines are traced upon the surface. These lines have in general a common property, that a tangent plane at any point in them will also touch the surface in another point. We must say \textit{in general}, for, as we shall see hereafter, this statement does not hold good for the critical point. A tangent plane at any point of the surface \textit{outside} of these lines has the surface
\Pg{g1-44}{44}entirely above it, except the single point of contact. A tangent plane at any point of the primitive surface \textit{within} these lines will cut the surface. These lines, therefore, taken together may be called the \textit{limit of absolute stability,} and the surface outside of them, the \textit{surface of absolute stability}. That part of the envelop of the rolling plane, which lies between the pair of lines which the plane traces on the surface, is a part of the derived surface, and represents a mixture of two states of the substance.

The relations of these lines and surfaces are roughly represented in horizontal projection\footnote{A horizontal projection of the thermodynamic surface is identical with the diagram described on pages~\Go{g1-20}{20}--\Go{g1-28}{28} of this volume, under the name of the volume-entropy diagram.} in figure~\Go{fig-g1-ii-fig02}{2}, in which the full lines represent lines on the primitive surface, and the dotted lines those on the derived surface. $S$, $L$, and $V$ are the points which have a common tangent plane and represent the states of solid, liquid, and vapor which can exist in contact. The plane triangle $SLV$ is the derived surface representing compounds of these states. $LL'$ and $VV'$ are the pair of lines traced by the rolling double tangent plane, between which lies the derived surface representing compounds of liquid and vapor. $VV''$ and $SS''$ are another such pair, between which lies the derived surface representing compounds of vapor and solid. $SS'''$ and $LL'''$ are the third pair, between which lies the derived surface representing a compound of solid and liquid. $L'''LL'$, $V'VV''$ and $S''SS'''$ are the boundaries of the surfaces which represent respectively the absolutely stable states of liquid, vapor, and solid.

\FigOne{g1-ii-fig02}{0.638}{Fig. 2.}

The geometrical expression of the results which Dr. Andrews,
\Pg{g1-45}{45}\textit{Phil. Trans.,} vol.~159, p.~575, has obtained by his experiments with carbonic acid is that, in the case of this substance at least, the derived surface which represents a compound of liquid and vapor is terminated as follows: as the tangent plane rolls upon the primitive surface, the two points of contact approach one another and finally fall together. The rolling of the double tangent plane necessarily comes to an end. The point where the two points of contact fall together is the \textit{critical point}. Before considering farther the geometrical characteristics of this point and their physical significance, it will be convenient to investigate the nature of the primitive surface which lies between the lines which form the limit of absolute stability.

Between two points of the primitive surface which have a common tangent plane, as those represented by $L'$ and $V'$ in figure~\Go{fig-g1-ii-fig02}{2}, if there is no gap in the primitive surface, there must evidently be a region where the surface is concave toward the tangent plane in one of its principal curvatures at least, and therefore represents states of unstable equilibrium in respect to continuous as well as discontinuous changes (see pages~\Go{g1-42}{42}, \Go{g1-43}{43}).\footnote{This is the same result as that obtained by Professor J. Thomson in connection with the surface referred to in the note on page~\Go{g1-34}{34}.} If we draw a line upon the primitive surface, dividing it into parts which represent respectively stable and unstable equilibrium, in respect to continuous changes, i.e., dividing the surface which is concave upward in both its principal curvatures from that which is concave downward in one or both, this line, which may be called the \textit{limit of essential instability}, must have a form somewhat like that represented by $ll'Cvv'ss'$ in figure~\Go{fig-g1-ii-fig02}{2}. It touches the limit of absolute stability at the critical point $C$. For we may take a pair of points in $LC$ and $VC$ having a common tangent plane as near to $C$ as we choose, and the line joining them upon the primitive surface made by a plane section perpendicular to the tangent plane, will pass through an area of instability.

The geometrical properties of the critical point in our surface may be made more clear by supposing the lines of curvature drawn upon the surface for one of the principal curvatures, that one, namely, which has different signs upon different sides of the limit of essential instability. The lines of curvature which meet this line will in general cross it. At any point where they do so, as the sign of their curvature changes, they evidently cut a plane tangent to the surface, and therefore the surface itself cuts the tangent plane. But where one of these lines of curvature touches the limit of essential instability without crossing it, so that its curvature remains always positive (curvatures being considered positive when the concavity is on the upper side of the surface), the surface evidently does not cut the
\Pg{g1-46}{46}tangent plane, but has a contact of the third order with it in the section of least curvature. The critical point, therefore, must be a point where the line of that principal curvature which changes its sign is tangent to the line which separates positive from negative curvatures.

From the last paragraphs we may derive the following physical property of the critical state:---Although this is a limiting state between those of stability and those of instability in respect to continuous changes, and although such limiting states are in general unstable in respect to such changes, yet the critical state is stable in regard to them. A similar proposition is true in regard to absolute stability, i.e., if we disregard the distinction between continuous and discontinuous changes, viz: that although the critical state is a limiting state between those of stability and instability, and although the equilibrium of such limiting states is in general neutral (when we suppose the substance surrounded by a medium of constant pressure and temperature), yet the critical point is stable.

From what has been said of the curvature of the primitive surface at the critical point, it is evident, that if we take a point in this surface infinitely near to the critical point, and such that the tangent planes for these two points shall intersect in a line perpendicular to the section of least curvature at the critical point, the angle made by the two tangent planes will be an infinitesimal of the same order as the cube of the distance of these points. Hence, at the critical point
\[\left(\frac{dp}{dv}\right)_{t} = 0,\quad \left(\frac{dp}{d \eta}\right)_{t} = 0,\quad \left(\frac{dt}{dv}\right)_{p} = 0,\quad \left(\frac{dt}{d \eta}\right)_{p} = 0,\]
\[\left(\frac{d^2p}{dv^2}\right)_{t} = 0,\quad \left(\frac{d^2p}{d \eta^2}\right)_{t} = 0,\quad \left(\frac{d^2t}{dv^2}\right)_{p} = 0,\quad \left(\frac{d^2t}{d \eta^2}\right)_{p} = 0,\]
and if we imagine the isothermal and isopiestic (line of constant pressure) drawn for the critical point upon the primitive surface, these lines will have a contact of the second order.

Now the elasticity of the substance at constant temperature and its specific heat at constant pressure may be defined by the equations,
\[e = -v \left(\frac{dp}{dv} \right)_{t},\quad s = t \left(\frac{d \eta}{dt} \right)_{p};\]
therefore at the critical point
\[e = 0,\quad \tfrac{1}{s} = 0,\]
\[\left(\frac{de}{dv}\right)_{t} = 0,\quad \left(\frac{de}{d \eta}\right)_{t} = 0,\quad \left(\frac{d \tfrac{1}{s}}{dv}\right)_{p} = 0,\quad \left(\frac{d \tfrac{1}{s}}{d \eta}\right)_{p} = 0.\]
The last four equations would also hold good if $p$ were substituted for $t$, and \textit{vice versa}.

\Pg{g1-47}{47}We have seen that in the case of such substances as can pass continuously from the state of liquid to that of vapor, unless the primitive surface is abruptly terminated, and that in a line which passes through the critical point, a part of it must represent states which are essentially unstable (i.e., unstable in regard to continuous changes), and therefore cannot exist permanently unless in very limited spaces. It does not necessarily follow that such states cannot be realized at all. It appears quite probable, that a substance initially in the critical state may be allowed to expand so rapidly that, the time being too short for appreciable conduction of heat, it will pass into some of these states of essential instability. No other result is possible on the supposition of no transmission of heat, which requires that the points representing the states of all the parts of the body shall be confined to the isentropic (adiabatic) line of the critical point upon the primitive surface. It will be observed that there is no instability in regard to changes of state thus limited, for this line (the plane section of the primitive surface perpendicular to the axis of $\eta$) is concave upward, as is evident from the fact that the primitive surface lies entirely above the tangent plane for the critical point.

We may suppose waves of compression and expansion to be propagated in a substance initially in the critical state. The velocity of propagation will depend upon the value of $\left(\frac{dp}{dv}\right)_{\eta}$, i.e., of $- \left(\frac{d^2 \epsilon}{d^2v}\right)_{\eta}.$ Now for a wave of compression the value of these expressions is determined by the form of the isentropic on the primitive surface. If a wave of expansion has the same velocity approximately as one of compression, it follows that the substance when expanded under the circumstances remains in a state represented by the primitive surface, which involves the realization of states of essential instability. The value of $\left(\frac{d^2 \epsilon}{dv^2}\right)_{\eta}$ in the derived surface is, it will be observed, totally different from its value in the primitive surface, as the curvature of these surfaces at the critical point is different.

The case is different in regard to the part of the surface between the limit of absolute stability and the limit of essential instability. Here, we have experimental knowledge of some of the states represented. In water, for example, it is well known that liquid states can be realized beyond the limit of absolute stability,---both beyond the part of the limit where vaporization usually commences ($LL'$ in figure~\Go{fig-g1-ii-fig02}{2}), and beyond the part where congelation usually commences ($LL'''$). That vapor may also exist beyond the limit of absolute stability, i.e., that it may exist at a given temperature at pressures greater than that of equilibrium between the vapor and its liquid meeting in a plane surface at that temperature, the considerations adduced by Sir
\Pg{g1-48}{48}W. Thomson in his paper ``On the equilibrium of a vapor at the curved surface of a liquid'' (\textit{Proc. Roy. Soc. Edinb.,} Session 1869--1870, and \textit{Phil. Mag.,} vol.~xlii, p.~448), leave no room for doubt. By experiments like that suggested by Professor J. Thomson in his paper already referred to, we may be able to carry vapors farther beyond the limit of absolute stability.\footnote{If we experiment with a fluid which does not wet the vessel which contains it, we may avoid the necessity of keeping the vessel hotter than the vapor, in order to prevent condensation. If a glass bulb with a stem of sufficient length be placed vertically with the open end of the stem in a cup of mercury, the stem containing nothing but mercury and its vapor, and the bulb nothing but the vapor, the height at which the mercury rests in the stem, affords a ready and accurate means of determining the pressure of the vapor. If the stem at the top of the column of liquid should be made hotter than the bulb, condensation would take place in the latter, if the liquid were one which would wet the bulb. But as this is not the case, it appears probable, that if the experiment were conducted with proper precautions, there would be no condensation within certain limits in regard to the temperatures. If condensation should take place, it would be easily observed, especially if the bulb were bent over, so that the mercury condensed could not run back into the stem. So long as condensation does not occur, it will be easy to give any desired (different) temperatures to the bulb and the top of the column of mercury in the stem. The temperature of the latter will determine the pressure of the vapor in the bulb. In this way, it would appear, we may obtain in the bulb vapor of mercury having pressures greater for the temperatures than those of saturated vapor.} As the resistance to deformation characteristic of solids evidently tends to prevent a discontinuous change of state from commencing within them, substances can doubtless exist in solid states very far beyond the limit of absolute stability.

The surface of absolute stability, together with the triangle representing a compound of three states, and the three developable surfaces which have been described representing compounds of two states, forms a continuous sheet, which is everywhere concave upward except where it is plane, and has only one value of $\epsilon$ for any given values of $v$ and $\eta$. Hence, as $t$ is necessarily positive, it has only one value of $\eta$ for any given values of $v$ and $\epsilon$. If vaporization can take place at every temperature except $0$, $p$ is everywhere positive, and the surface has only one value of $v$ for any given values of $\eta$ and $\epsilon$. It forms the \textit{surface of dissipated energy}. If we consider all the points representing the volume, entropy, and energy of the body in every possible state, whether of equilibrium or not, these points will form a solid figure unbounded in some directions, but bounded in others by this surface.\footnote{This description of the surface of dissipated energy is intended to apply to a substance capable of existing as solid, liquid, and vapor, and which presents no anomalies in its thermodynamic properties. But, whatever the form of the primitive surface may be, if we take the parts of it for every point of which the tangent plane does not cut the primitive surface, together with all the plane and developable derived surfaces which can be formed in a manner analogous to those described in the preceding pages, by fixed and rolling tangent planes which do not cut the primitive surface,--- such surfaces taken together will form a continuous sheet, which, if we reject the part, if any, for which $p<0$, forms the surface of dissipated energy and has the geometrical properties mentioned above. There will, however, be no such part in which $p<0$, if there is any assignable temperature $t'$ at which the substance has the properties of a perfect gas except when its volume is less than a certain quantity $v'$. For the equations of an isothermal line in the thermodynamic surface of a perfect gas are (see equations (\Go{g1-e-2-b}{\textsc{b}}) and (\Go{g1-e-1-e}{\textsc{e}}) on pages~\Go{g1-12}{12}--\Go{g1-13}{13}) \[\epsilon = C\]
\[\eta = a \log{v} + C'.\] The isothermal of $t'$ in the thermodynamic surface of the substance in question must therefore have the same equations in the part in which $v$ exceeds the constant $v'$. Now if at any point in this surface $p<0$ and $t>0$ the equation of the tangent plane for that point will be \[\epsilon = m \eta + nv + C'',\] where $m$ denotes the temperature and $-n$ the pressure for the point of contact, so that $m$ and $n$ are both positive. Now it is evidently possible to give so large a value to $v$ in the equations of the isothermal that the point thus determined shall fall below the tangent plane. Therefore, the tangent plane cuts the primitive surface, and the point of the thermodynamic surface for which $p<0$ cannot belong to the surfaces mentioned in the last paragraph as forming a continuous sheet.}

\Pg{g1-49}{49}The lines traced upon the primitive surface by the rolling double tangent plane, which have been called the limit of absolute stability, do not end at the vertices of the triangle which represents a mixture of those states. For when the plane is tangent to the primitive surface in these three points, it can commence to roll upon the surface as a double tangent plane not only by leaving the surface at one of these points, but also by a rotation in the opposite direction. In the latter case, however, the lines traced upon the primitive surface by the points of contact, although a continuation of the lines previously described, do not form any part of the limit of absolute stability. And the parts of the envelops of the rolling plane between these lines, although a continuation of the developable surfaces which have been described, and representing states of the body, of which some at least may be realized, are of minor interest, as they form no part of the surface of dissipated energy on the one hand, nor have the theoretical interest of the primitive surface on the other.

\SubsH{g1-2-s5}{\textit{Problems relating to the Surface of Dissipated Energy.}}

The surface of dissipated energy has an important application to a certain class of problems which refer to the results which are theoretically possible with a given body or system of bodies in a given initial condition.

For example, let it be required to find the greatest amount of mechanical work which can be obtained from a given quantity of a certain substance in a given initial state, without increasing its total volume or allowing heat to pass to or from external bodies, except
\Pg{g1-50}{50}such as at the close of the processes are left in their initial condition. This has been called the \textit{available energy} of the body. The initial state of the body is supposed to be such that the body can be made to pass from it to states of dissipated energy by reversible processes.

If the body is in a state represented by any point of the surface of dissipated energy, of course no work can be obtained from it under the given conditions. But even if the body is in a state of thermodynamic equilibrium, and therefore in one represented by a point in the thermodynamic surface, if this point is not in the surface of dissipated energy, because the equilibrium of the body is unstable in regard to discontinuous changes, a certain amount of energy will be available under the conditions for the production of work. Or, if the body is solid, even if it is uniform in state throughout, its pressure (or tension) may have different values in different directions, and in this way it may have a certain available energy. Or, if different parts of the body are in different states, this will in general be a source of available energy. Lastly, we need not exclude the case in which the body has sensible motion and its \textit{vis viva} constitutes available energy. In any case, we must find the initial volume, entropy, and energy of the body, which will be equal to the sums of the initial volumes, entropies, and energies of its parts. (`Energy' is here used to include the \textit{vis viva} of sensible motions.) These values of $v$, $\eta$, and $\epsilon$ will determine the position of a certain point which we will speak of as representing the initial state.

Now the condition that no heat shall be allowed to pass, to external bodies, requires that the final entropy of the body shall not be less than the initial, for it could only be made less by violating this condition. The problem, therefore, may be reduced to this,---to find the amount by which the energy of the body may be diminished without increasing its volume or diminishing its entropy. This quantity will be represented geometrically by the distance of the point representing the initial state from the surface of dissipated energy measured parallel to the axis of $\epsilon$.

Let us consider a different problem. A certain initial state of the body is given as before. No work is allowed to be done upon or by external bodies. Heat is allowed to pass to and from them only on condition that the algebraic sum of all heat which thus passes shall be 0. From both these conditions any bodies may be excepted, which shall be left at the close of the processes in their initial state. Moreover, it is not allowed to increase the volume of the body. It is required to find the greatest amount by which it is possible under these conditions to diminish the entropy of an external system. This will be, evidently, the amount by which the entropy of the
\Pg{g1-51}{51}body can be increased without changing the energy of the body or increasing its volume, which is represented geometrically by the distance of the point representing the initial state from the surface of dissipated energy, measured parallel to the axis of $\eta$. This might be called the capacity for entropy of the body in the given state.\footnote{It may be worth while to call attention to the analogy and the difference between this problem and the preceding. In the first case, the question is virtually, how great a weight does the state of the given body enable us to raise a given distance, no other permanent change being produced in external bodies? In the second case, the question is virtually, what amount of heat does the state of the given body enable us to take from an external body at a fixed temperature, and impart to another at a higher fixed temperature? In order that the numerical values of the available energy and of the capacity for entropy should be identical with the answers to these questions, it would be necessary in the first case, if the weight is measured in units of force, that the given distance, measured vertically, should be the unit of length, and in the second case, that the difference of the reciprocals of the fixed temperatures should be unity. If we prefer to take the freezing and boiling points as the fixed temperatures, as $\tfrac{1}{273} - \tfrac{1}{373} = 0.00098$, the capacity for entropy of the body in any given condition would be 0.00098 times the amount of heat which it would enable us to raise from the freezing to the boiling point (i.e., to take from the body of which the temperature remains fixed at the freezing point, and impart to another of which the temperature remains fixed at the boiling point). The relations of these quantities to one another and to the surface of dissipated energy are illustrated by figure~\Go{fig-g1-ii-fig03}{3}, which represents a plane perpendicular to the axis of $v$ and passing through the point $A$, which represents the initial state of the body. $MN$ is the section of the surface of dissipated energy. $Q\epsilon$ and $Q\eta$ are sections of the planes $\eta = 0$ and $\epsilon = 0$, and therefore parallel to the axes of $\epsilon$ and $\eta$ respectively. $AD$ and $AE$ are the energy and entropy of the body in its initial state, $AB$ and $AC$ its available energy and its capacity for entropy respectively. It will be observed that when either the available energy or the capacity for entropy of the body is 0, the other has the same value. Except in this case, either quantity may be varied without affecting the other. For, on account of the curvature of the surface of dissipated energy, it is evidently possible to change the position of the point representing the initial state of the body so as to vary its distance from the surface measured parallel to one axis without varying that measured parallel to the other.\par As the different sense in which the word \textit{entropy} has been used by different writers is liable to cause misunderstanding, it may not be out of place to add a few words on the terminology of this subject. If Professor Clausius had defined \textit{entropy} so that its value should be determined by the equation \[dS = - \frac{dQ}{T},\] instead of his equation (\textit{Mechanische Wärmetheorie,} Abhand. ix. §~14; \textit{Pogg. Ann.} July, 1865) \[dS = \frac{dQ}{T},\] where $S$ denotes the entropy and $T$ the temperature of a body and $dQ$ the element of heat imparted to it, that which is here called \textit{capacity for entropy} would naturally be called \textit{available entropy,} a term the more convenient on account of its analogy with the term \textit{available energy}. Such a difference in the definition of \textit{entropy} would involve no difference in the form of the thermodynamic surface, nor in any of our geometrical constructions, if only we suppose the direction in which entropy is measured to be reversed. It would only make it necessary to substitute $- \eta$ for $\eta$ in our equations, and to make the corresponding change in the verbal enunciation of propositions. Professor Tait has proposed to use the word entropy ``in the opposite sense to that in which Clausius has employed it'' (\textit{Thermodynamics,} §~48. See also §~178), which appears to mean that he would determine its value by the first of the above equations. He nevertheless appears subsequently to use the word to denote available energy (§~182, 2d theorem). Professor Maxwell uses the word entropy as synonymous with available energy, with the erroneous statement that Clausius uses the word to denote the part of the energy which is not available (\textit{Theory of Heat}, pp.~\Go{g1-186}{186} and \Go{g1-188}{188}). The term entropy, however, as used by Clausius does not denote a quantity of the same kind (i.e., one which can be measured by the same unit) as energy, as is evident from his equation, cited above, in which $Q$ (heat) denotes a quantity measured by the unit of energy, and as the unit in which $T$ (temperature) is measured is arbitrary, $S$ and $Q$ are evidently measured by different units. It may be added that entropy as defined by Clausius is synonymous with the thermodynamic function as defined by Rankine.}

\FigOne{g1-ii-fig03}{0.355}{Fig. 3.}

\Pg{g1-52}{52}Thirdly. A certain initial condition of the body is given as before. No work is allowed to be done upon or by external bodies, nor any heat to pass to or from them; from which conditions bodies may be excepted, as before, in which no permanent changes are produced. It is required to find the amount by which the volume of the body can be diminished, using for that purpose, according to the conditions, only the force derived from the body itself. The conditions require that the energy of the body shall not be altered nor its entropy diminished. Hence the quantity sought is represented by the distance of the point representing the initial state from the surface of dissipated energy, measured parallel to the axis of volume.

Fourthly. An initial condition of the body is given as before. Its volume is not allowed to be increased. No work is allowed to be done upon or by external bodies, nor any heat to pass to or from them, except a certain body of given constant temperature $t'$. From the latter conditions may be excepted as before bodies in which no permanent changes are produced. It is required to find the greatest amount of heat which can be imparted to the body of constant temperature, and also the greatest amount of heat which can be taken from it, under the supposed conditions. If through the point of the
\Pg{g1-53}{53}initial state a straight line be drawn in the plane perpendicular to the axis of $v$, so that the tangent of the angle which it makes with the direction of the axis of $\eta$ shall be equal to the given temperature $t'$, it may easily be shown that the vertical projections of the two segments of this line made by the point of the initial state and the surface of dissipated energy represent the two quantities required.\footnote{Thus, in figure~\Go{fig-g1-ii-fig03}{3}, if the straight line $MAN$ be drawn so that $\tan{NAC} = t'$, $MR$ will be the greatest amount of heat which can be given to the body of constant temperature and $NS$ will be the greatest amount which can be taken from it.}

These problems may be modified so as to make them approach more nearly the economical problems which actually present themselves, if we suppose the body to be surrounded by a medium of constant pressure and temperature, and let the body and the medium together take the place of the body in the preceding problems. The results would be as follows:

If we suppose a plane representing the constant pressure and temperature of the medium to be tangent to the surface of dissipated energy of the body, the distance of the point representing the initial state of the body from this plane measured parallel to the axis of $\epsilon$ will represent the available energy of the body and medium, the distance of the point to the plane measured parallel to the axis of $\eta$ will represent the capacity for entropy of the body and medium, the distance of the point to the plane measured parallel to the axis of $v$ will represent the magnitude of the greatest vacuum which can be produced in the body or medium (all the power used being derived from the body and medium); if a line be drawn through the point in a plane perpendicular to the axis of $v$, the vertical projection of the segment of this line made by the point and the tangent plane will represent the greatest amount of heat which can be given to or taken from another body at a constant temperature equal to the tangent of the inclination of the line to the horizon. (It represents the greatest amount which can be given to the body of constant temperature, if this temperature is greater than that of the medium; in the reverse case, it represents the greatest amount which can be withdrawn from that body.) In all these cases, the point of contact between the plane and the surface of dissipated energy represents the final state of the given body.

If a plane representing the pressure and temperature of the medium be drawn through the point representing any given initial state of the body, the part of this plane which falls within the surface of dissipated energy will represent in respect to volume, entropy, and energy all the states into which the body can be brought by reversible processes, without producing permanent changes in external bodies (except in the medium), and the solid figure included between
\Pg{g1-54}{54}this plane figure and the surface of dissipated energy will represent all the states into which the body can be brought by any kind of processes, without producing permanent changes in external bodies (except in the medium).\footnote{The body under discussion has been supposed throughout this paper to be homogeneous in substance. But if we imagine any material system whatever, and suppose the position of a point to be determined for every possible state of the system, by making the co-ordinates of the point equal to the total volume, entropy, and energy of the system, the points thus determined will evidently form a solid figure bounded in certain directions by the surface representing the states of dissipated energy. In these states, the temperature is necessarily uniform throughout the system; the pressure may vary (e.g., in the case of a very large mass like a planet), but it will always be possible to maintain the equilibrium of the system (in a state of dissipated energy) by a uniform normal pressure applied to its surface. This pressure and the uniform temperature of the system will be represented by the inclination of the surface of dissipated energy according to the rule on page~\Go{g1-34}{34}. And in regard to such problems as have been discussed in the last five pages, this surface will possess, relatively to the system which it represents, properties entirely similar to those of the surface of dissipated energy of a homogeneous body.}
\PaperH{g1-paper-3}{\Pg{g1-55}{55}III.}{ON THE EQUILIBRIUM OF HETEROGENEOUS SUBSTANCES.}{First printed in the \textit{Transactions of the Connecticut Academy}, vol.~3, pp.~108--248 (October 1875 to May 1876) and pp.~343--524 (May 1877 to July 1878).}

\Centre{''Die Energie der Welt ist constant.\\ Die Entropie der Welt strebt einem Maximum zu.''

\Right{\textsc{Clausius.}\footnote{\textit{Pogg. Ann.} Bd.~cxxv. (1865), S. 400; or \textit{Mechanische Wärmetheorie}, Abhand. ix. S. 44.}}

}

\textsc{The} comprehension of the laws which govern any material system is greatly facilitated by considering the energy and entropy of the system in the various states of which it is capable. As the difference of the values of the energy for any two states represents the combined amount of work and heat received or yielded by the system when it is brought from one state to the other, and the difference of entropy is the limit of all the possible values of the integral $\int{\frac{dQ}{t}}$, ($dQ$ denoting the element of the heat received from external sources, and $t$ the temperature of the part of the system receiving it,) the varying values of the energy and entropy characterize in all that is essential the effects producible by the system in passing from one state to another. For by mechanical and thermodynamic contrivances, supposed theoretically perfect, any supply of work and heat may be transformed into any other which does not differ from it either in the amount of work and heat taken together or in the value of the integral $\int{\frac{dQ}{t}}$. But it is not only in respect to the external relations of a system that its energy and entropy are of predominant importance. As in the case of simply mechanical systems, (such as are discussed in theoretical mechanics,) which are capable of only one kind of action upon external systems, viz., the performance of mechanical work, the function which expresses the capability of the system for this kind of action also plays the leading part in the theory of equilibrium, the condition of equilibrium being that the variation of this function shall vanish, so in a thermodynamic system, (such as all material systems actually are,) which is capable of
\Pg{g1-56}{56}two different kinds of action upon external systems, the two functions which express the twofold capabilities of the system afford an almost equally simple criterion of equilibrium.

\SecH{g1-3-s1}{Criteria of Equilibrium and Stability.}

The criterion of equilibrium for a material system which is isolated from all external influences may be expressed in either of the following entirely equivalent forms:---

I. \textit{For the equilibrium of any isolated system it is necessary and sufficient that in all possible variations of the state of the system which do not alter its energy, the variation of its entropy shall either vanish or be negative.} If $\epsilon$ denote the energy, and $\eta$ the entropy of the system, and we use a subscript letter after a variation to indicate a quantity of which the value is not to be varied, the condition of equilibrium may be written
\[(\delta \eta)_{\epsilon} \leqq 0. \tag*{\EqT{g1-e-3-1}(1)}\]

II. \textit{For the equilibrium of any isolated system it is necessary and sufficient that in all possible variations in the state of the system which do not alter its entropy, the variation of its energy shall either vanish or be positive.} This condition may be written
\[(\delta \epsilon)_{\eta} \geqq 0. \tag*{\EqT{g1-e-3-2}(2)}\]

That these two theorems are equivalent will appear from the consideration that it is always possible to increase both the energy and the entropy of the system, or to decrease both together, viz., by imparting heat to any part of the system or by taking it away. For, if condition (\Go{g1-e-3-1}{1}) is not satisfied, there must be some variation in the state of the system for which
\[\delta \eta > 0\quad\text{and}\quad \delta \epsilon = 0;\]
therefore, by diminishing both the energy and the entropy of the system \textit{in its varied state,} we shall obtain a state for which (considered as a variation from the original state)
\[\delta \eta = 0\quad\text{and}\quad \delta \epsilon < 0;\]
therefore condition (\Go{g1-e-3-2}{2}) is not satisfied. Conversely, if condition (\Go{g1-e-3-2}{2}) is not satisfied, there must be a variation in the state of the system for which
\[\delta \epsilon < 0\quad\text{and}\quad \delta \eta = 0;\]
hence there must also be one for which
\[\delta \epsilon = 0\quad\text{and}\quad \delta \eta > 0;\]
therefore condition (\Go{g1-e-3-1}{1}) is not satisfied.

The equations which express the condition of equilibrium, as also its statement in words, are to be interpreted in accordance with the
\Pg{g1-57}{57}general usage in respect to differential equations, that is, infinitesimals of higher orders than the first relatively to those which express the amount of change of the system are to be neglected. But to distinguish the different kinds of equilibrium in respect to stability, we must have regard to the absolute values of the variations. We will use $\Delta$ as the sign of variation in those equations which are to be construed \textit{strictly,} i.e., in which infinitesimals of the higher orders are not to be neglected. With this understanding, we may express the necessary and sufficient conditions of the different kinds of equilibrium as follows;---for stable equilibrium
\[(\Delta \eta)_{\epsilon} < 0,\ \text{i.e.,}\ (\Delta \epsilon)_{\eta} > 0; \tag*{\EqT{g1-e-3-3}(3)}\]
for neutral equilibrium there must be some variations in the state of the system for which
\[(\Delta \eta)_{\epsilon} = 0,\ \text{i.e.,}\ (\Delta \epsilon)_{\eta} = 0; \tag*{\EqT{g1-e-3-4}(4)}\]
while in general
\[(\Delta \eta)_{\epsilon} \leqq 0,\ \text{i.e.,}\ (\Delta \epsilon)_{\eta} \geqq 0; \tag*{\EqT{g1-e-3-5}(5)}\]
and for unstable equilibrium there must be some variations for which
\[(\Delta \eta)_{\epsilon} > 0, \tag*{\EqT{g1-e-3-6}(6)}\]
i.e., there must be some for which
\[(\Delta \epsilon)_{\eta} < 0, \tag*{\EqT{g1-e-3-7}(7)}\]
while in general
\[(\delta \eta)_{\epsilon} \leqq 0,\ \text{i.e.,}\ (\delta \epsilon)_{\eta} \geqq 0. \tag*{\EqT{g1-e-3-8}(8)}\]

In these criteria of equilibrium and stability, account is taken only of \textit{possible} variations. It is necessary to explain in what sense this is to be understood. In the first place, all variations in the state of the system which involve the transportation of any matter through any finite distance are of course to be excluded from consideration, although they may be capable of expression by infinitesimal variations of quantities which perfectly determine the state of the system. For example, if the system contains two masses of the same substance, not in contact, nor connected by other masses consisting of or containing the same substance or its components, an infinitesimal increase of the one mass with an equal decrease of the other is not to be considered as a possible variation in the state of the system. In addition to such cases of essential impossibility, if heat can pass by conduction or radiation from every part of the system to every other, only those variations are to be rejected as impossible, which involve changes which are prevented by passive forces or analogous resistances to change. But, if the system consist of parts between which there is supposed to be no thermal communication, it will be necessary to regard as impossible any diminution of the entropy of any of these parts, as such a change can not take place without the passage of heat. This limitation may most conveniently be applied to the
\Pg{g1-58}{58}second of the above forms of the condition of equilibrium, which will then become
\[(\delta \epsilon)_{\eta ', \eta^{\prime \prime},\text{etc.}} \geqq 0, \tag*{\EqT{g1-e-3-9}(9)}\]
$\eta '$, $\eta^{\prime \prime}$, etc., denoting the entropies of the various parts between which there is no communication of heat. When the condition of equilibrium is thus expressed, the limitation in respect to the conduction of heat will need no farther consideration.

In order to apply to any system the criteria of equilibrium which have been given, a knowledge is requisite of its passive forces or resistances to change, in so far, at least, as they are capable of \textit{preventing} change. (Those passive forces which only retard change, like viscosity, need not be considered.) Such properties of a system are in general easily recognized upon the most superficial knowledge of its nature. As examples, we may instance the passive force of friction which prevents sliding when two surfaces of solids are pressed together,---that which prevents the different components of a solid, and sometimes of a fluid, from having different motions one from another,---that resistance to change which sometimes prevents either of two forms of the same substance (simple or compound), which are capable of existing, from passing into the other,---that which prevents the changes in solids which imply plasticity, (in other words, changes of the form to which the solid tends to return,) when the deformation does not exceed certain limits.

It is a characteristic of all these passive resistances that they prevent a certain kind of motion or change, however the initial state of the system may be modified, and to whatever external agencies of force and heat it may be subjected, within limits, it may be, but yet within limits which allow finite variations in the values of all the quantities which express the initial state of the system or the mechanical or thermal influences acting on it, without producing the change in question. The equilibrium which is due to such passive properties is thus widely distinguished from that caused by the balance of the active tendencies of the system, where an external influence, or a change in the initial state, infinitesimal in amount, is sufficient to produce change either in the positive or negative direction. Hence the ease with which these passive resistances are recognized. Only in the case that the state of the system lies so near the limit at which the resistances cease to be operative to prevent change, as to create a doubt whether the case falls within or without the limit, will a more accurate knowledge of these resistances be necessary.

To establish the validity of the criterion of equilibrium, we will consider first the sufficiency, and afterwards the necessity, of the condition as expressed in either of the two equivalent forms.

In the first place, if the system is in a state in which its entropy is
\Pg{g1-59}{59}greater than in any other state of the same energy, it is evidently in equilibrium, as any change of state must involve either a decrease of entropy or an increase of energy, which are alike impossible for an isolated system. We may add that this is a case of \textit{stable} equilibrium, as no infinitely small cause (whether relating to a variation of the initial state or to the action of any external bodies) can produce a finite change of state, as this would involve a finite decrease of entropy or increase of energy.

We will next suppose that the system has the greatest entropy consistent with its energy, and therefore the least energy consistent with its entropy, but that there are other states of the same energy and entropy as its actual state. In this case, it is impossible that any motion of masses should take place; for if any of the energy of the system should come to consist of \textit{vis viva} (of sensible motions), a state of the system identical in other respects but without the motion would have less energy and not less entropy, which would be contrary to the supposition. (But we cannot apply this reasoning to the motion within any mass of its different components in different directions, as in diffusion, when the momenta of the components balance one another.) Nor, in the case supposed, can any conduction of heat take place, for this involves an increase of entropy, as heat is only conducted from bodies of higher to those of lower temperature. It is equally impossible that any changes should be produced by the transfer of heat by radiation. The condition which we have supposed is therefore sufficient for equilibrium, so far as the motion of masses and the transfer of heat are concerned, but to show that the same is true in regard to the motions of diffusion and chemical or molecular changes, when these can occur without being accompanied or followed by the motions of masses or the transfer of heat, we must have recourse to considerations of a more general nature. The following considerations seem to justify the belief that the condition is sufficient for equilibrium in every respect.

Let us suppose, in order to test the tenability of such a hypothesis, that a system may have the greatest entropy consistent with its energy without being in equilibrium. In such a case, changes in the state of the system must take place, but these will necessarily be such that the energy and the entropy will remain unchanged and the system will continue to satisfy the same condition, as initially, of having the greatest entropy consistent with its energy. Let us consider the change which takes place in any time so short that the change may be regarded as uniform in nature throughout that time. This time must be so chosen that the change does not take place in it infinitely slowly, which is always easy, as the change which we suppose to take place cannot be infinitely slow except at particular
\Pg{g1-60}{60}moments. Now no change whatever in the state of the system, which does not alter the value of the energy, and which commences with the same state in which the system was supposed at the commencement of the short time considered, will cause an increase of entropy. Hence, it will generally be possible by some slight variation in the circumstances of the case to make all changes in the state of the system like or nearly like that which is supposed actually to occur, and not involving a change of energy, to involve a necessary decrease of entropy, which would render any such change impossible. This variation may be in the values of the variables which determine the state of the system, or in the values of the constants which determine the nature of the system, or in the form of the functions which express its laws,---only there must be nothing in the system as modified which is thermodynamically impossible. For example, we might suppose temperature or pressure to be varied, or the composition of the different bodies in the system, or, if no small variations which could be actually realized would produce the required result, we might suppose the properties themselves of the substances to undergo variation, subject to the general laws of matter. If, then, there is any tendency toward change in the system as first supposed, it is a tendency which can be entirely checked by an infinitesimal variation in the circumstances of the case. As this supposition cannot be allowed, we must believe that a system is always in equilibrium when it has the greatest entropy consistent with its energy, or, in other words, when it has the least energy consistent with its entropy.

The same considerations will evidently apply to any case in which a system is in such a state that $\Delta \eta \leqq 0$ for any possible infinitesimal variation of the state for which $\Delta \epsilon = 0$, even if the entropy is not the greatest of which the system is capable with the same energy. (The term \textit{possible} has here the meaning previously defined, and the character $\Delta$ is used, as before, to denote that the equations are to be construed strictly, i.e., without neglect of the infinitesimals of the higher orders.)

The only case in which the sufficiency of the condition of equilibrium which has been given remains to be proved is that in which in our notation $\delta \eta \leqq 0$ for all possible variations not affecting the energy, but for some of these variations $\Delta \eta > 0$, that is, when the entropy has in some respects the characteristics of a minimum. In this case the considerations adduced in the last paragraph will not apply without modification, as the change of state may be infinitely slow at first, and it is only in the initial state that the condition $\delta \eta_{\epsilon} \leqq 0$ holds true. But the differential coefficients of all orders of the quantities which determine the state of the system, taken with respect of the time, must be functions of these same quantities. None
\Pg{g1-61}{61}of these differential coefficients can have any value other than 0, for the state of the system for which $\delta \eta_{\epsilon} \leqq 0$. For otherwise, as it would generally be possible, as before, by some infinitely small modification of the case, to render impossible any change like or nearly like that which might be supposed to occur, this infinitely small modification of the case would make a finite difference in the value of the differential coefficients which had before the finite values, or in some of lower orders, which is contrary to that continuity which we have reason to expect. Such considerations seem to justify us in regarding such a state as we are discussing as one of theoretical equilibrium; although as the equilibrium is evidently unstable, it cannot be realized.

We have still to prove that the condition enunciated is in every case necessary for equilibrium. It is evidently so in all cases in which the active tendencies of the system are so balanced that changes of every kind, except those excluded in the statement of the condition of equilibrium, can take place \textit{reversibly}, (i.e., both in the positive and the negative direction,) in states of the system differing infinitely little from the state in question. In this case, we may omit the sign of inequality and write as the condition of such a state of equilibrium
\[(\delta \eta)_{\epsilon} = 0,\text{i.e.,}\ (\delta \epsilon)_{\eta} = 0. \tag*{\EqT{g1-e-3-10}(10)}\]
But to prove that the condition previously enunciated is in every case necessary, it must be shown that whenever an isolated system remains without change, if there is any infinitesimal variation in its state, not involving a finite change of position of any (even an infinitesimal part) of its matter, which would diminish its energy by a quantity which is not infinitely small relatively to the variations of the quantities which determine the state of the system, without altering its entropy,---or, if the system has thermally isolated parts, without altering the entropy of any such part,---this variation involves changes in the system which are prevented by its passive forces or analogous resistances to change. Now, as the described variation in the state of the system diminishes its energy without altering its entropy, it must be regarded as theoretically possible to produce that variation by some process, perhaps a very indirect one, so as to gain a certain amount of work (above all expended on the system). Hence we may conclude that the active forces or tendencies of the system favor the variation in question, and that equilibrium cannot subsist unless the variation is prevented by passive forces.

The preceding considerations will suffice, it is believed, to establish the validity of the criterion of equilibrium which has been given. The criteria of stability may readily be deduced from that of equilibrium. We will now proceed to apply these principles to systems consisting of heterogeneous substances and deduce the special laws
\Pg{g1-62}{62}which apply to different classes of phenomena. For this purpose we shall use the second form of the criterion of equilibrium, both because it admits more readily the introduction of the condition that there shall be no thermal communication between the different parts of the system, and because it is more convenient, as respects the form of the general equations relating to equilibrium, to make the entropy one of the independent variables which determine the state of the system, than to make the energy one of these variables.

\SecH{g1-3-s2}{The Conditions of Equilibrium for Heterogeneous Masses in Contact when Uninfluenced by Gravity, Electricity, Distortion of the Solid Masses, or Capillary Tensions.}

In order to arrive as directly as possible at the most characteristic and essential laws of chemical equilibrium, we will first give our attention to a case of the simplest kind. We will examine the conditions of equilibrium of a mass of matter of various kinds enclosed in a rigid and fixed envelop, which is impermeable to and unalterable by any of the substances enclosed, and perfectly non-conducting to heat. We will suppose that the case is not complicated by the action of gravity, or by any electrical influences, and that in the solid portions of the mass the pressure is the same in every direction. We will farther simplify the problem by supposing that the variations of the parts of the energy and entropy which depend upon the surfaces separating heterogeneous masses are so small in comparison with the variations of the parts of the energy and entropy which depend upon the quantities of these masses, that the former may be neglected by the side of the latter; in other words, we will exclude the considerations which belong to the theory of capillarity.

It will be observed that the supposition of a rigid and non-conducting envelop enclosing the mass under discussion involves no real loss of generality, for if any mass of matter is in equilibrium, it would also be so, if the whole or any part of it were enclosed in an envelop as supposed; therefore the conditions of equilibrium for a mass thus enclosed are the general conditions which must always be satisfied in case of equilibrium. As for the other suppositions which have been made, all the circumstances and considerations which are here excluded will afterward be made the subject of special discussion.

\SubsH{g1-3-s3}{\textit{Conditions relating to the Equilibrium between the initially existing Homogeneous Parts of the given Mass.}}

Let us first consider the energy of any homogeneous part of the given mass, and its variation for any possible variation in the composition\Pg{g1-63}{63} and state of this part. (By \textit{homogeneous} is meant that the part in question is uniform throughout, not only in chemical composition, but also in physical state.) If we consider the amount and kind of matter in this homogeneous mass as fixed, its energy $\epsilon$ is a function of its entropy $\eta$, and its volume $v$, and the differentials of these quantities are subject to the relation
\[d\epsilon = td\eta - pdv, \tag*{\EqT{g1-e-3-11}(11)}\]
$t$ denoting the (absolute) temperature of the mass, and $p$ its pressure. For $td\eta$ is the heat received, and $pdv$ the work done, by the mass during its change of state. But if we consider the matter in the mass as variable, and write $m_{1}$, $m_{2}$, $\ldots m_{n}$ for the quantities of the various substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ of which the mass is composed, $\epsilon$ will evidently be a function of $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, and we shall have for the complete value of the differential of $\epsilon$
\[d\epsilon = td\eta - pdv + \mu_{1}dm_{1} + \mu_{2}dm_{2} + \ldots + \mu_{n}dm_{n}, \tag*{\EqT{g1-e-3-12}(12)}\]
$\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$ denoting the differential coefficients of $\epsilon$ taken with respect to $m_{1}$, $m_{2}$, $\ldots m_{n}$.

The substances $S_{1}$, $S_{2}$, $\ldots S_{n}$, of which we consider the mass composed, must of course be such that the values of the differentials $dm_{1}$, $dm_{2}$, $\ldots dm_{n}$ shall be independent, and shall express every possible variation in the composition of the homogeneous mass considered, including those produced by the absorption of substances different from any initially present. It may therefore be necessary to have terms in the equation relating to component substances which do not initially occur in the homogeneous mass considered, provided, of course, that these substances, or their components, are to be found in some part of the whole given mass.

If the conditions mentioned are satisfied, the choice of the substances which we are to regard as the components of the mass considered, may be determined entirely by convenience, and independently of any theory in regard to the internal constitution of the mass. The number of components will sometimes be greater, and sometimes less, than the number of chemical elements present. For example, in considering the equilibrium in a vessel containing water and free hydrogen and oxygen, we should be obliged to recognize three components in the gaseous part. But in considering the equilibrium of dilute sulphuric acid with the vapor which it yields, we should have only two components to consider in the liquid mass, sulphuric acid (anhydrous, or of any particular degree of concentration) and (additional) water. If, however, we are considering sulphuric acid in a state of maximum concentration in connection with substances which might possibly afford water to the acid, it must be noticed that the condition of the independence of the differentials will require that we
\Pg{g1-64}{64}consider the acid in the state of maximum concentration as one of the components. The quantity of this component will then be capable of variation both in the positive and in the negative sense, while the quantity of the other component can increase but cannot decrease below the value 0.

For brevity's sake, we may call a substance $S_{a}$ an \textit{actual component} of any homogeneous mass, to denote that the quantity $m_{a}$ of that substance in the given mass may be either increased or diminished (although we may have so chosen the other component substances that $m_{a} = 0$); and we may call a substance $S_{b}$ a \textit{possible component} to denote that it may be combined with, but cannot be subtracted from the homogeneous mass in question. In this case, as we have seen in the above example, we must so choose the component substances that $m_{b} = 0$.

The units by which we measure the substances of which we regard the given mass as composed may each be chosen independently. To fix our ideas for the purpose of a general discussion, we may suppose all substances measured by weight or mass. Yet in special cases, it may be more convenient to adopt chemical equivalents as the units of the component substances.

It may be observed that it is not necessary for the validity of equation (\Go{g1-e-3-12}{12}) that the variations of nature and state of the mass to which the equation refers should be such as do not disturb its homogeneity, provided that in all parts of the mass the variations of nature and state are infinitely small. For, if this last condition be not violated, an equation like (\Go{g1-e-3-12}{12}) is certainly valid for all the infinitesimal parts of the (initially) homogeneous mass ; i.e., if we write $D\epsilon$, $D\eta,$ etc., for the energy, entropy, etc., of any infinitesimal part,
\[dD\epsilon = tdD\eta - pdDv + \mu_{1}dDm_{1} + \mu_{2}dDm_{2} \ldots + \mu_{n}dDm_{n}, \tag*{\EqT{g1-e-3-13}(13)}\]
whence we may derive equation (\Go{g1-e-3-12}{12}) by integrating for the whole initially homogeneous mass.

We will now suppose that the whole mass is divided into parts so that each part is homogeneous, and consider such variations in the energy of the system as are due to variations in the composition and state of the several parts remaining (at least approximately) homogeneous, and together occupying the whole space within the envelop. We will at first suppose the case to be such that the component substances are the same for each of the parts, each of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ being an actual component of each part. If we distinguish the letters referring to the different parts by accents, the variation in the energy of the system may be expressed by $\delta \epsilon ' + \delta \epsilon '' + \text{etc.}$, and the general condition of equilibrium requires that
\[\delta \epsilon ' + \delta \epsilon '' + \text{etc.} \geqq 0 \tag*{\EqT{g1-e-3-14}(14)}\]
\Pg{g1-65}{65}for all variations which do not conflict with the \textit{equations of condition}. These equations must express that the entropy of the whole given mass does not vary, nor its volume, nor the total quantities of any of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$. We will suppose that there are no other equations of condition. It will then be necessary for equilibrium that
\[\begin{array}{@{}RL@{}}t' \delta \eta ' & {} - p' \delta v' + \mu_{1}' \delta m_{1}' + \mu_{2}' \delta m_{2}' \ldots + \mu_{n}' \delta m_{n}' \\ {} + t'' \delta \eta '' & {} - p'' \delta v'' + \mu_{1}'' \delta m_{1}'' + \mu_{2}'' \delta m_{2}'' \ldots + \mu_{n}'' \delta m_{n}'' \\ {} + \text{etc.} & {} \geqq 0\end{array} \tag*{\EqT{g1-e-3-15}(15)}\]
for any values of the variations for which
\[\delta \eta ' + \delta \eta '' + \delta \eta ''' + \text{etc.} = 0, \tag*{\EqT{g1-e-3-16}(16)}\]
\[\delta v' + \delta v'' + \delta v''' + \text{etc.} = 0, \tag*{\EqT{g1-e-3-17}(17)}\]
\[\left.\begin{array}{@{}L@{}}\delta m'_{1} + \delta m''_{1} + \delta m'''_{1} + \text{etc.} = 0, \\\noalign{\vskip 2pt} \delta m'_{2} + \delta m''_{2} + \delta m'''_{2} + \text{etc.} = 0, \\\noalign{\vskip 2pt} \ldots \\\noalign{\vskip 2pt} \delta m'_{n} + \delta m''_{n} + \delta m'''_{n} + \text{etc.} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-18}(18)}\]

For this it is evidently necessary and sufficient that
\[t' = t'' = t''' = \text{etc.} \tag*{\EqT{g1-e-3-19}(19)}\]
\[p' = p'' = p''' = \text{etc.} \tag*{\EqT{g1-e-3-20}(20)}\]
\[\left.\begin{array}{@{}L@{}}\mu_{1}' = \mu_{1}'' = \mu_{1} ''' = \text{etc.} \\\noalign{\vskip 2pt} \mu_{2}' = \mu_{2}'' = \mu_{2} ''' = \text{etc.} \\\noalign{\vskip 2pt} \ldots \\\noalign{\vskip 2pt} \mu_{n}' = \mu_{n}'' = \mu_{n} ''' = \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-21}(21)}\]

Equations (\Go{g1-e-3-19}{19}) and (\Go{g1-e-3-20}{20}) express the conditions of thermal and mechanical equilibrium, viz., that the temperature and the pressure must be constant throughout the whole mass. In equations (\Go{g1-e-3-21}{21}) we have the conditions characteristic of chemical equilibrium. If we call a quantity $\mu_{x}$, as defined by such an equation as (\Go{g1-e-3-12}{12}), the \textit{potential} for the substance $S_{x}$ in the homogeneous mass considered, these conditions may be expressed as follows:---

\textit{The potential for each component substance must be constant throughout the whole mass.}

It will be remembered that we have supposed that there is no restriction upon the freedom of motion or combination of the component substances, and that each is an actual component of all parts of the given mass.

The state of the whole mass will be completely determined (if we regard as immaterial the position and form of the various homogeneous parts of which it is composed), when the values are determined of the quantities of which the variations occur in (\Go{g1-e-3-15}{15}). The number
\Pg{g1-66}{66}of these quantities, which we may call the independent variables, is evidently $(n+2)\nu$, $\nu$ denoting the number of homogeneous parts into which the whole mass is divided. All the quantities which occur in (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-21}{21}), are functions of these variables, and may be regarded as known functions, if the energy of each part is known as a function of its entropy, volume, and the quantities of its components. (See eq. (\Go{g1-e-3-12}{12}).) Therefore, equations (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-21}{21}), may be regarded as $(\nu - 1) (n + 2)$ independent equations between the independent variables. The volume of the whole mass and the total quantities of the various substances being known afford $n+1$ additional equations. If we also know the total energy of the given mass, or its total entropy, we will have as many equations as there are independent variables.

But if any of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ are only possible components of some parts of the given mass, the variation $\delta m$ of the quantity of such a substance in such a part cannot have a negative value, so that the general condition of equilibrium (\Go{g1-e-3-15}{15}) does not require that the potential for that substance in that part should be equal to the potential for the same substance in the parts of which it is an actual component, but only that it shall not be less. In this case instead of (\Go{g1-e-3-21}{21}) we may write
\[\left.\begin{array}{@{}L@{}}\mu_{1} = M_{1} \\\noalign{\vskip 2pt} \text{for all parts of which}\ S_{1}\ \text{is an actual component, and} \\\noalign{\vskip 2pt} \mu_{1} \geqq M_{1} \\\noalign{\vskip 2pt} \text{for all parts of which}\ S_{1}\ \text{is a possible (but not actual) component,} \\\noalign{\vskip 2pt} \mu_{2} = M_{2} \\\noalign{\vskip 2pt} \text{for all parts of which}\ S_{2}\ \text{is an actual component, and} \\\noalign{\vskip 2pt} \mu_{2} \geqq M_{2} \\\noalign{\vskip 2pt} \text{for all parts of which}\ S_{2}\ \text{is a possible (but not actual) component,} \\\noalign{\vskip 2pt} \ \text{etc.,}\end{array}\right\} \tag*{\EqT{g1-e-3-22}(22)}\]
$M_{1}$, $M_{2}$, etc., denoting constants of which the value is only determined by these equations.

If we now suppose that the components (actual or possible) of the various homogeneous parts of the given mass are not the same, the result will be of the same character as before, provided that all the different components are \textit{independent} (i.e., that no one can be made out of the others), so that the total quantity of each component is fixed. The general condition of equilibrium (\Go{g1-e-3-15}{15}) and the equations of condition (\Go{g1-e-3-16}{16}), (\Go{g1-e-3-17}{17}), (\Go{g1-e-3-18}{18}) will require no change, except that, if any of the substances $S_{1}$, $S_{2},\ldots S_{n}$ is not a component (actual or possible) of any part, the term $\mu \delta m$ for that substance and part will be wanting in the former, and the $\delta m$ in the latter. This will require no change in
\Pg{g1-67}{67}the form of the particular conditions of equilibrium as expressed by (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-22}{22}); but the number of single conditions contained in (\Go{g1-e-3-22}{22}) is of course less than if all the component substances were components of all the parts. Whenever, therefore, each of the different homogeneous parts of the given mass may be regarded as composed of some or of all of the same set of substances, no one of which can be formed out of the others, the condition which (with equality of temperature and pressure) is necessary and sufficient for equilibrium between the different parts of the given mass may be expressed as follows:---

\textit{The potential for each of the component substances must have a constant value in all parts of the given mass of which that substance is an actual component, and have a value not less than this in all parts of which it is a possible component.}

The number of \textit{equations} afforded by these conditions, after elimination of $M_{1}$, $M_{2}$, $\ldots M_{n}$, will be less than $(n+2)(\nu - 1)$ by the number of terms in (\Go{g1-e-3-15}{15}) in which the variation of the form $\delta m$ is either necessarily nothing or incapable of a negative value. The number of variables to be determined is diminished by the same number, or, if we choose, we may write an equation of the form $m = 0$ for each of these terms. But when the substance is a possible component of the part concerned, there will also be a condition (expressed by $\geqq$) to show whether the supposition that the substance is not an actual component is consistent with equilibrium.

We will now suppose that the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ are not all independent of each other, i.e., that some of them can be formed out of others. We will first consider a very simple case. Let $S_{3}$ be composed of $S_{1}$ and $S_{2}$ combined in the ratio of $a$ to $b$, $S_{1}$ and $S_{2}$ occurring as actual components in some parts of the given mass, and $S_{3}$ in other parts, which do not contain $S_{1}$ and $S_{2}$ as separately variable components. The general condition of equilibrium will still have the form of (\Go{g1-e-3-15}{15}) with certain of the terms of the form $\mu \delta m$ omitted. It may be written more briefly
\[\sum (t\delta \eta) - \sum (p \delta v) + \sum (\mu_{1} \delta m_{1}) + \sum (\mu_{2} \delta m_{2}) \ldots + \sum (\mu_{n} \delta m_{n}) \geqq 0, \tag*{\EqT{g1-e-3-23}(23)}\]
the sign $\sum$ denoting summation in regard to the different parts of the given mass. But instead of the three equations of condition,
\[\sum \delta m_{1} = 0,\quad \sum \delta m_{2} = 0,\quad \sum \delta m_{3} = 0, \tag*{\EqT{g1-e-3-24}(24)}\]
we shall have the two,
\[\left.\begin{array}{@{}L@{}}\sum \delta m_{1} + \frac{a}{a+b} \sum \delta m_{3} = 0, \\\noalign{\vskip 6pt} \sum \delta m_{2} + \frac{b}{a+b} \sum \delta m_{3} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-25}(25)}\]
The other equations of condition,
\[\sum \delta \eta = 0,\quad \sum \delta v = 0,\quad \sum \delta m_{4} = 0,\text{etc.,} \tag*{\EqT{g1-e-3-26}(26)}\]
\Pg{g1-68}{68}will remain unchanged. Now as all values of the variations which satisfy equations (\Go{g1-e-3-24}{24}) will also satisfy equations (\Go{g1-e-3-25}{25}), it is evident that all the particular conditions of equilibrium which we have already deduced, (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-22}{22}), are necessary in this case also. When these are satisfied, the general condition (\Go{g1-e-3-23}{23}) reduces to
\[M_{1} \sum \delta m_{1} + M_{2} \sum \delta m_{2} + M_{3} \sum \delta m_{3} \geqq 0. \tag*{\EqT{g1-e-3-27}(27)}\]
For, although it may be that $\mu_{1}'$, for example, is greater than $M_{1}$, yet it can only be so when the following $\delta m'_{1}$ is incapable of a negative value. Hence, if (\Go{g1-e-3-27}{27}) is satisfied, (\Go{g1-e-3-23}{23}) must also be. Again, if (\Go{g1-e-3-23}{23}) is satisfied, (\Go{g1-e-3-27}{27}) must also be satisfied, so long as the variation of the quantity of every substance has the value 0 in all the parts of which it is not an actual component. But as this limitation does not affect the range of the possible values of $\sum \delta m_{1}$, $\sum \delta m_{2}$, and $\sum \delta m_{3}$, it may be disregarded. Therefore the conditions (\Go{g1-e-3-23}{23}) and (\Go{g1-e-3-27}{27}) are entirely equivalent, when (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-22}{22}) are satisfied. Now, by means of the equations of condition (\Go{g1-e-3-25}{25}), we may eliminate $\sum \delta m_{1}$ and $\sum \delta m_{2}$ from (\Go{g1-e-3-27}{27}), which becomes
\[-a M_{1} \sum \delta m_{3} - b M_{2} \sum \delta m_{3} + (a+b) M_{3} \sum \delta m_{3} \geqq 0, \tag*{\EqT{g1-e-3-28}(28)}\]
i.e., as the value of $\sum \delta m_{3}$ may be either positive or negative,
\[a M_{1} + b M_{2} = (a+b) M_{3}, \tag*{\EqT{g1-e-3-29}(29)}\]
which is the additional condition of equilibrium which is necessary in this case.

The relations between the component substances may be less simple than in this case, but in any case they will only affect the equations of condition, and these may always be found without difficulty, and will enable us to eliminate from the general condition of equilibrium as many variations as there are equations of condition, after which the coefficients of the remaining variations may be set equal to zero, except the coefficients of variations which are incapable of negative values, which coefficients must be equal to or greater than zero. It will be easy to perform these operations in each particular case, but it may be interesting to see the form of the resultant equations in general.

We will suppose that the various homogeneous parts are considered as having in all $n$ components, $S_{1}$, $S_{2}$, $\ldots S_{n}$, and that there is no restriction upon their freedom of motion and combination. But we will so far limit the generality of the problem as to suppose that each of these components is an actual component of some part of the given mass.\footnote{When we come to seek the conditions of equilibrium relating to the formation of masses unlike any previously existing, we shall take up \textit{de novo} the whole problem of the equilibrium of heterogeneous masses enclosed in a non-conducting envelop, and give it a more general treatment, which will be free from this limitation.} If some of these components can be formed out
\Pg{g1-69}{69}of others, all such relations can be expressed by equations such as
\[\alpha \mathfrak{S}_{a} + \beta \mathfrak{S}_{b} + \text{etc.} = \kappa \mathfrak{S}_{k} + \lambda \mathfrak{S}_{l} + \text{etc.} \tag*{\EqT{g1-e-3-30}(30)}\]
where $\mathfrak{S}_{a}$, $\mathfrak{S}_{b}$, $\mathfrak{S}_{k}$, etc. denote the units of the substances $S_{a}$, $S_{b}$, $S_{k}$, etc., (that is, of certain of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$,) and $\alpha$, $\beta$, $\kappa$, etc. denote numbers. These are not, it will be observed, equations between abstract quantities, but the sign $=$ denotes qualitative as well as quantitative equivalence. We will suppose that there are $r$ independent equations of this character. The equations of condition relating to the component substances may easily be derived from these equations, but it will not be necessary to consider them particularly. It is evident that they will be satisfied by any values of the variations which satisfy equations (\Go{g1-e-3-18}{18}); hence, the particular conditions of equilibrium (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), (\Go{g1-e-3-22}{22}) must be necessary in this case, and, if these are satisfied, the general equation of equilibrium (\Go{g1-e-3-15}{15}) or (\Go{g1-e-3-23}{23}) will reduce to
\[M_{1} \sum \delta m_{1} + M_{2} \sum \delta m_{2} \ldots + M_{n} \sum \delta m_{n} \geqq 0. \tag*{\EqT{g1-e-3-31}(31)}\]
This will appear from the same considerations which were used in regard to equations (\Go{g1-e-3-23}{23}) and (\Go{g1-e-3-27}{27}). Now it is evidently possible to give to $\sum \delta m_{a}$, $\sum \delta m_{b}$, $\sum \delta m_{k}$, etc. values proportional to $\alpha$, $\beta$, $-\kappa$, etc. in equation (\Go{g1-e-3-30}{30}), and also the same values taken negatively, making $\sum \delta m = 0$ in each of the other terms; therefore
\[\alpha M_{a} + \beta M_{b} + \text{etc.} \ldots - \kappa M_{k} - \lambda M_{l} - \text{etc.} = 0, \tag*{\EqT{g1-e-3-32}(32)}\]
\begin{flalign*}&\text{or}&& \alpha M_{a} + \beta M_{b} + \text{etc.} = \kappa M_{k} + \lambda M_{l} + \text{etc.} &&\tag*{\EqT{g1-e-3-33}(33)}\end{flalign*}
It will be observed that this equation has the same form and coefficients as equation (\Go{g1-e-3-30}{30}), $M$ taking the place of $\mathfrak{S}$. It is evident that there must be a similar condition of equilibrium for every one of the $r$ equations of which (\Go{g1-e-3-30}{30}) is an example, which may be obtained simply by changing $\mathfrak{S}$ in these equations into $M$. When these conditions are satisfied, (\Go{g1-e-3-31}{31}) will be satisfied with any possible values of $\sum \delta m_{1}$, $\sum \delta m_{2}$, $\ldots \sum \delta m_{n}$. For no values of these quantities are possible, except such that the equation
\[\left(\sum \delta m_{1}\right) \mathfrak{S}_{1} + \left(\sum \delta m_{2}\right) \mathfrak{S}_{2} \ldots + \left(\sum \delta m_{n}\right) \mathfrak{S}_{n} = 0 \tag*{\EqT{g1-e-3-34}(34)}\]
after the substitution of these values, can be derived from the $r$ equations like (\Go{g1-e-3-30}{30}), by the ordinary processes of the reduction of linear equations. Therefore, on account of the correspondence between (\Go{g1-e-3-31}{31}) and (\Go{g1-e-3-34}{34}), and between the $r$ equations like (\Go{g1-e-3-33}{33}) and the $r$ equations like (\Go{g1-e-3-30}{30}), the conditions obtained by giving any possible values to the variations in (\Go{g1-e-3-31}{31}) may also be derived from the $r$ equations like (\Go{g1-e-3-33}{33}); that is, the condition (\Go{g1-e-3-31}{31}) is satisfied if the $r$ equations like (\Go{g1-e-3-33}{33}) are satisfied. Therefore the $r$ equations like (\Go{g1-e-3-33}{33}) are with (\Go{g1-e-3-19}{19}), (\Go{g1-e-3-20}{20}), and (\Go{g1-e-3-22}{22}) the equivalent of the general condition (\Go{g1-e-3-15}{15}) or (\Go{g1-e-3-23}{23}).

\Pg{g1-70}{70}For determining the state of a given mass when in equilibrium and having a given volume and given energy or entropy, the condition of equilibrium affords an additional equation corresponding to each of the $r$ independent relations between the $n$ component substances. But the equations which express our knowledge of the matter in the given mass will be correspondingly diminished, being $n - r$ in number, like the equations of condition relating to the quantities of the component substances, which may be derived from the former by differentiation.

\SubsH{g1-3-s4}{\textit{Conditions relating to the possible Formation of Masses Unlike any Previously Existing}.}

The variations which we have hitherto considered do not embrace every possible infinitesimal variation in the state of the given mass, so that the particular conditions already formed, although always necessary for equilibrium (when there are no other equations of condition than such as we have supposed), are not always sufficient. For, besides the infinitesimal variations in the state and composition of different parts of the given mass, infinitesimal masses may be formed entirely different in state and composition from any initially existing. Such parts of the whole mass in its varied state as cannot be regarded as parts of the initially existing mass which have been infinitesimally varied in state and composition, we will call new parts. These will necessarily be infinitely small. As it is more convenient to regard a vacuum as a limiting case of extreme rarefaction than to give a special consideration to the possible formation of empty spaces within the given mass, the term new parts will be used to include any empty spaces which may be formed, when such have not existed initially. We will use $D\epsilon$, $D\eta$, $Dv$, $Dm_{1}$, $Dm_{2}$, $\ldots Dm_{n}$ to denote the infinitesimal energy, entropy, and volume of any one of these new parts, and the infinitesimal quantities of its components. The component substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ must now be taken to include not only the independently variable components (actual or possible) of all parts of the given mass as initially existing, but also the components of all the new parts, the possible formation of which we have to consider. The character $\delta$ will be used as before to express the infinitesimal variations of the quantities relating to those parts which are only infinitesimally varied in state and composition, and which for distinction we will call original parts, including under this term the empty spaces, if such exist initially, within the envelop bounding the system. As we may divide the given mass into as many parts as we choose, and as not only the initial boundaries, but also the movements of these boundaries during
\Pg{g1-71}{71}any variation in the state of the system are arbitrary, we may so define the parts which we have called original, that we may consider them as initially homogeneous and remaining so, and as initially constituting the whole system.

The most general value of the variation of the energy of the whole system is evidently
\[\sum \delta \epsilon + \sum D \epsilon, \tag*{\EqT{g1-e-3-35}(35)}\]
the first summation relating to all the original parts, and the second to all the new parts. (Throughout the discussion of this problem, the letter $\delta$ or $D$ following $\sum$ will sufficiently indicate whether the summation relates to the original or to the new parts.) Therefore the general condition of equilibrium is
\[\sum \delta \epsilon + \sum D \epsilon \geqq 0, \tag*{\EqT{g1-e-3-36}(36)}\]
or, if we substitute the value of $\delta \epsilon$ taken from equation (\Go{g1-e-3-12}{12}),
\[\sum D \epsilon + \sum(t \delta \eta) - \sum (p \delta v) + \sum (\mu_{1} \delta m_{1}) + \sum (\mu_{2} \delta m_{2}) \ldots + \sum (\mu_{n} \delta m_{n}) \geqq 0. \tag*{\EqT{g1-e-3-37}(37)}\]
If any of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ can be formed out of others, we will suppose, as before (see page~\Go{g1-69}{69}), that such relations are expressed by equations between the units of the different substances.
Let these be
\[\left.\begin{array}{@{}L@{}}a_{1} \mathfrak{S}_{1} + a_{2} \mathfrak{S}_{2} \ldots + a_{n} \mathfrak{S}_{n} = 0 \\\noalign{\vskip 2pt} b_{1} \mathfrak{S}_{1} + b_{2} \mathfrak{S}_{2} \ldots + b_{n} \mathfrak{S}_{n} = 0 \\\noalign{\vskip 2pt} \text{etc.}\end{array}\right\} r\ \text{equations.} \tag*{\EqT{g1-e-3-38}(38)}\]
The equations of condition will be (if there is no restriction upon the freedom of motion and composition of the components)
\[\sum \delta \eta + \sum D \eta = 0, \tag*{\EqT{g1-e-3-39}(39)}\]
\[\sum \delta v + \sum Dv = 0, \tag*{\EqT{g1-e-3-40}(40)}\]
and $n-r$ equations of the form
\[\left.\begin{array}{@{}L@{}}h_{1} (\sum \delta m_{1} + \sum Dm_{1}) + h_{2} (\sum \delta m_{2} + \sum Dm_{2}) \ldots + h_{n} (\sum \delta m_{n} + \sum Dm_{n}) = 0 \\\noalign{\vskip 6pt} i_{1} (\sum \delta m_{1} + \sum Dm_{1}) + i_{2} (\sum \delta m_{2} + \sum Dm_{2}) \ldots + i_{n} (\sum \delta m_{n} + \sum Dm_{n}) = 0 \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-41}(41)}\footnotetext{In regard to the relation between the coefficients in (41) and those in (38), the reader will easily convince himself that the coefficients of any one of equations (41) are such as would satisfy all the equations (38) if substituted for $S_{1}$, $S_{2}$, $\ldots S_{n}$; and that this is the only condition which these coefficients must satisfy, except that the $n-r$ sets of coefficients shall be independent, i.e., shall be such as to form independent equations; and that this relation between the coefficients of the two sets of equations is a reciprocal one.}\]

Now, using Lagrange's ``method of multipliers,''\footnote{On account of the sign $\geqq$ in (\Go{g1-e-3-37}{37}), and because some of the variations are incapable of negative values, the successive steps in the reasoning will be developed at greater length than would be otherwise necessary.} we will subtract
\Pg{g1-72}{72}$T (\sum \delta \eta + \sum D \eta) - P(\sum \delta v + \sum Dv)$ from the first member of the general condition of equilibrium (\Go{g1-e-3-37}{37}), $T$ and $P$ being constants of which the value is as yet arbitrary. We might proceed in the same way with the remaining equations of condition, but we may obtain the same result more simply in another way. We will first observe that
\[(\sum \delta m_{1} + \sum Dm_{1})\mathfrak{S}_{1} + (\sum \delta m_{2} + \sum Dm_{2})\mathfrak{S}_{2} \ldots + (\sum \delta m_{n} + \sum Dm_{n})\mathfrak{S}_{n} = 0, \tag*{\EqT{g1-e-3-42}(42)}\]
which equation would hold identically for any possible values of the quantities in the parentheses, if for $r$ of the letters $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$ were substituted their values in terms of the others as derived from equations (\Go{g1-e-3-38}{38}). (Although $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$ do not represent abstract quantities, yet the operations necessary for the reduction of linear equations are evidently applicable to equations (\Go{g1-e-3-38}{38}).) Therefore, equation (\Go{g1-e-3-42}{42}) will hold true if for $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$ we substitute $n$ numbers which satisfy equations (\Go{g1-e-3-38}{38}). Let $M_{1}$, $M_{2}$, $\ldots M_{n}$ be such numbers, i.e., let
\[\left.\begin{array}{@{}L@{}}a_{1} M_{1} + a_{2} M_{2} \ldots + a_{n} M_{n} = 0, \\\noalign{\vskip 2pt} b_{1} M_{1} + b_{2} M_{2} \ldots + b_{n} M_{n} = 0, \\\noalign{\vskip 2pt} \text{etc.}\end{array}\right\} r\ \text{equations,} \tag*{\EqT{g1-e-3-43}(43)}\]
then
\[M_{1}(\sum \delta m_{1} + \sum Dm_{1}) + M_{2}(\sum \delta m_{2} + \sum Dm_{2}) \ldots + M_{n}(\sum \delta m_{n} + \sum Dm_{n}) = 0. \tag*{\EqT{g1-e-3-44}(44)}\]
This expression, in which the values of $n - r$ of the constants $M_{1}$, $M_{2}$, $\ldots M_{n}$ are still arbitrary, we will also subtract from the first member of the general condition of equilibrium (\Go{g1-e-3-37}{37}), which will then become
\[\begin{aligned}[b] & \sum D\epsilon + \sum (t\,\delta\eta) - \sum (p\,\delta v) + \sum (\mu_{1}\,\delta m_{1}) \ldots + \sum (\mu_{n}\,\delta m_{n}) \\ & \quad - T\sum\delta\eta + P\sum\delta v - M_{1}\sum\delta m_{1} \ldots - M_{n}\sum\delta m_{n} \\ & \quad - T\sum D\eta + P\sum Dv - M_{1}\sum Dm_{1} \ldots - M_{n}\sum Dm_{n} \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-45}(45)}\]
That is, having assigned to $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$ any values consistent with (\Go{g1-e-3-43}{43}), we may assert that it is necessary and sufficient for equilibrium that (\Go{g1-e-3-45}{45}) shall hold true for any variations in the state of the system consistent with the equations of condition (\Go{g1-e-3-39}{39}), (\Go{g1-e-3-40}{40}), (\Go{g1-e-3-41}{41}). But it will always be possible, in case of equilibrium, to assign such values to $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$, without violating equations (\Go{g1-e-3-43}{43}), that (\Go{g1-e-3-45}{45}) shall hold true for all variations in the state of the system and in the quantities of the various substances composing it, even though these variations are not consistent with the equations of condition (\Go{g1-e-3-39}{39}), (\Go{g1-e-3-40}{40}), (\Go{g1-e-3-41}{41}). For, when it is not possible to do this, it must be possible by applying (\Go{g1-e-3-45}{45}) to variations in the system not necessarily restricted by the equations of condition (\Go{g1-e-3-39}{39}), (\Go{g1-e-3-40}{40}), (\Go{g1-e-3-41}{41}) to
\Pg{g1-73}{73}obtain conditions in regard to $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$, some of which will be inconsistent with others or with equations (\Go{g1-e-3-43}{43}). These conditions we will represent by
\[A \geqq 0,\quad B \geqq 0,\,\,\text{etc.,} \tag*{\EqT{g1-e-3-46}(46)}\]
$A$, $B$, etc. being linear functions of $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$. Then it will be possible to deduce from these conditions a single condition of the form
\[\alpha A + \beta B + \text{etc.} \geqq 0, \tag*{\EqT{g1-e-3-47}(47)}\]
$\alpha$, $\beta$, etc. being positive constants, which cannot hold true consistently with equations (\Go{g1-e-3-43}{43}). But it is evident from the form of (\Go{g1-e-3-47}{47}) that, like any of the conditions (\Go{g1-e-3-46}{46}), it could have been obtained directly from (\Go{g1-e-3-45}{45}) by applying this formula to a certain change in the system (perhaps not restricted by the equations of condition (\Go{g1-e-3-39}{39}), (\Go{g1-e-3-40}{40}), (\Go{g1-e-3-41}{41})). Now as (\Go{g1-e-3-47}{47}) cannot hold true consistently with eqs. (\Go{g1-e-3-43}{43}), it is evident, in the first place, that it cannot contain $T$ or $P$, therefore in the change in the system just mentioned (for which (\Go{g1-e-3-45}{45}) reduces to (\Go{g1-e-3-47}{47}))
\[\sum \delta \eta + \sum D \eta = 0,\quad\text{and}\quad \sum \delta v + \sum Dv = 0,\]
so that the equations of condition (\Go{g1-e-3-39}{39}) and (\Go{g1-e-3-40}{40}) are satisfied. Again, for the same reason, the homogeneous function of the first degree of $M_{1}$, $M_{2}$, $\ldots M_{n}$ in (\Go{g1-e-3-47}{47}) must be one of which the value is fixed by eqs. (\Go{g1-e-3-43}{43}). But the value thus fixed can only be zero, as is evident from the form of these equations. Therefore
\[(\sum \delta m_{1} + \sum Dm_{1})M_{1} + (\sum \delta m_{2} + \sum Dm_{2})M_{2} \ldots + (\sum \delta m_{n} + \sum Dm_{n})M_{n} = 0 \tag*{\EqT{g1-e-3-48}(48)}\]
for any values of $M_{1}$, $M_{2}$, $\ldots M_{n}$ which satisfy eqs. (\Go{g1-e-3-43}{43}), and therefore
\[(\sum \delta m_{1} + \sum Dm_{1})\mathfrak{S}_{1} + (\sum \delta m_{2} + \sum Dm_{2})\mathfrak{S}_{2} \ldots + (\sum \delta m_{n} + \sum Dm_{n})\mathfrak{S}_{n} = 0 \tag*{\EqT{g1-e-3-49}(49)}\]
for any numerical values of $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$ which satisfy eqs. (\Go{g1-e-3-38}{38}). This equation (\Go{g1-e-3-49}{49}) will therefore hold true, if for $r$ of the letters $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$ we substitute their values in terms of the others taken from eqs. (\Go{g1-e-3-38}{38}), and therefore it will hold true when we use $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\ldots \mathfrak{S}_{n}$, as before, to denote the units of the various components. Thus understood, the equation expresses that the values of the quantities in the parentheses are such as are consistent with the equations of condition (\Go{g1-e-3-41}{41}). The change in the system, therefore, which we are considering, is not one which violates any of the equations of condition, and as (\Go{g1-e-3-45}{45}) does not hold true for this change, and for all values of $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$ which are consistent with eqs. (\Go{g1-e-3-43}{43}), the state of the system cannot be one of equilibrium. Therefore it is necessary, and it is evidently sufficient for equilibrium, that it shall be possible to assign to $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$ such values,
\Pg{g1-74}{74}consistent with eqs. (\Go{g1-e-3-43}{43}), that the condition (\Go{g1-e-3-45}{45}) shall hold true for any change in the system irrespective of the equations of condition (\Go{g1-e-3-39}{39}), (\Go{g1-e-3-40}{40}), (\Go{g1-e-3-41}{41}).

For this it is necessary and sufficient that
\[t = T,\quad p = P, \tag*{\EqT{g1-e-3-50}(50)}\]
\[\mu_{1} \delta m_{1} \geqq M_{1} \delta m_{1},\quad \mu_{2} \delta m_{2} \geqq M_{2} \delta m_{2},\quad \ldots \,\, \mu_{n} \delta m_{n} \geqq M_{n} \delta m_{n} \tag*{\EqT{g1-e-3-51}(51)}\]
for each of the \textit{original parts} as previously defined, and that
\[D \epsilon - T D \eta + P Dv - M_{1} Dm_{1} - M_{2} Dm_{2} \ldots - M_{n}Dm_{n} \geqq 0, \tag*{\EqT{g1-e-3-52}(52)}\]
for each of the \textit{new parts} as previously defined. If to these conditions we add equations (\Go{g1-e-3-43}{43}), we may treat $T$, $P$, $M_{1}$, $M_{2},\ldots M_{n}$ simply as unknown quantities to be eliminated.

In regard to conditions (\Go{g1-e-3-51}{51}), it will be observed that if a substance $S_{1}$, is an actual component of the part of the given mass distinguished by a single accent, $\delta m'_{1}$ may be either positive or negative, and we shall have $\mu_{1}' = M_{1}$; but if $S_{1}$ is only a possible component of that part, $\delta m'_{1}$ will be incapable of a negative value, and we will have $\mu_{1}' \geqq M_{1}$.

The formulæ (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}) express the same particular conditions of equilibrium which we have before obtained by a less general process. It remains to discuss (\Go{g1-e-3-52}{52}). This formula must hold true of any infinitesimal mass in the system in its varied state which is not approximately homogeneous with any of the surrounding masses, the expressions $D \epsilon$, $D \eta$, $Dv$, $Dm_{1}$, $Dm_{2},\ldots Dm_{n}$ denoting the energy, entropy, and volume of this infinitesimal mass, and the quantities of the substances $S_{1}$, $S_{2},\ldots S_{n}$ which we regard as composing it (not necessarily as \textit{independently} variable components). If there is more than one way in which this mass may be considered as composed of these substances, we may choose whichever is most convenient. Indeed it follows directly from the relations existing between $M_{1}$, $M_{2},\ldots$ and $M_{n}$ that the result would be the same in any case. Now, if we assume that the values of $D \epsilon$, $D \eta$, $Dv$, $Dm_{1}$, $Dm_{2},\ldots Dm_{n}$ are proportional to the values of $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$ for any large homogeneous mass of similar composition, and of the same temperature and pressure, the condition is equivalent to this, that
\[\epsilon - T \eta + Pv - M_{1} m_{1} - M_{2} m_{2} \ldots - M_{n}m_{n} \geqq 0 \tag*{\EqT{g1-e-3-53}(53)}\]
for any large homogeneous body which can be formed out of the substances $S_{1}$, $S_{2},\ldots S_{n}$.

But the validity of this last transformation cannot be admitted without considerable limitation. It is assumed that the relation between the energy, entropy, volume, and the quantities of the different components of a very small mass surrounded by substances of different composition and state is the same as if the mass in
\Pg{g1-75}{75}question formed a part of a large homogeneous body. We started, indeed, with the assumption that we might neglect the part of the energy, etc., depending upon the surfaces separating heterogeneous masses. Now, in many cases, and for many purposes, as, in general, when the masses are large, such an assumption is quite legitimate, but in the case of these masses which are formed within or among substances of different nature or state, and which at their first formation must be infinitely small, the same assumption is evidently entirely inadmissible, as the surfaces must be regarded as infinitely large in proportion to the masses. We shall see hereafter what modifications are necessary in our formulæ in order to include the parts of the energy, etc., which are due to the surfaces, but this will be on the assumption, which is usual in the theory of capillarity, that the radius of curvature of the surfaces is large in proportion to the radius of sensible molecular action, and also to the thickness of the lamina of matter at the surface which is not (sensibly) homogeneous in all respects with either of the masses which it separates. But although the formulæ thus modified will apply with sensible
accuracy to masses (occurring within masses of a different nature) much smaller than if the terms relating to the surfaces were omitted, yet their failure when applied to masses infinitely small in all their dimensions is not less absolute.

Considerations like the foregoing might render doubtful the validity even of (\Go{g1-e-3-52}{52}) as the necessary and sufficient condition of equilibrium in regard to the formation of masses not approximately homogeneous with those previously existing, when the conditions of equilibrium between the latter are satisfied, unless it is shown that in establishing this formula there have been no quantities neglected relating to the mutual action of the new and the original parts, which can affect the result. It will be easy to give such a meaning to the expressions $D \epsilon$, $D\eta$, $Dv$, $Dm_{1}$, $Dm_{2}$, $\ldots Dm_{n}$ that this shall be evidently the case. It will be observed that the quantities represented by these expressions have not been perfectly defined. In the first place, we have no right to assume the existence of any surface of absolute discontinuity to divide the new parts from the original, so that the position given to the dividing surface is to a certain extent arbitrary. Even if the surface separating the masses were determined, the energy to be attributed to the masses separated would be partly arbitrary, since a part of the total energy depends upon the mutual action of the two masses. We ought perhaps to consider the case the same in regard to the entropy, although the entropy of a system never depends upon the mutual relations of parts at sensible distances from one another. Now the condition (\Go{g1-e-3-52}{52}) will be valid if the quantities $D \epsilon$, $D\eta$, $Dv$, $Dm_{1}$, $Dm_{2}$, $\ldots Dm_{n}$ are so defined that
\Pg{g1-76}{76}none of the assumptions which have been made, tacitly or otherwise, relating to the formation of these new parts, shall be violated. These assumptions are the following:---that the relation between the variations of the energy, entropy, volume, etc., of any of the original parts is not affected by the vicinity of the new parts; and that the energy, entropy, volume, etc., of the system in its varied state are correctly represented by the sums of the energies, entropies, volumes, etc., of the various parts (original and new), so far at least as any of these quantities are determined or affected by the formation of the new parts. We will suppose $D \epsilon$, $D \eta$, $Dv$, $Dm_{1}$, $Dm_{2}$, $\ldots Dm_{n}$ to be so defined that these conditions shall not be violated. This may be done in various ways. We may suppose that the position of the surfaces separating the new and the original parts has been fixed in any suitable way. This will determine the space and the matter belonging to the parts separated. If this does not determine the division of the entropy, we may suppose this determined in any suitable arbitrary way. Thus we may suppose the total energy in and about any new part to be so distributed that equation (\Go{g1-e-3-12}{12}) as applied to the original parts shall not be violated by the formation of the new parts. Or, it may seem more simple to suppose that the imaginary surface which divides any new part from the original is so placed as to include all the matter which is affected by the vicinity of the new formation, so that the part or parts which we regard as original may be left homogeneous in the strictest sense, including uniform \textit{densities of energy and entropy}, up to the very bounding surface. The homogeneity of the new parts is of no consequence, as we have made no assumption in that respect. It may be doubtful whether we can consider the new parts, \textit{as thus bounded,} to be infinitely small even in their earliest stages of development. But if they are not infinitely small, the only way in which this can affect the validity of our formulæ will be that in virtue of the equations of condition, i.e., in virtue of the evident necessities of the case, finite variations of the energy, entropy, volume, etc., of the original parts will be caused, to which it might seem that equation (\Go{g1-e-3-12}{12}) would not apply. But if the nature and state of the mass be not varied, equation (\Go{g1-e-3-12}{12}) will hold true of finite differences. (This appears at once, if we integrate the equation under the above limitation.) Hence, the equation will hold true for finite differences, provided that the nature and state of the mass be infinitely little varied. For the differences may be considered as made up of two parts, of which the first are for a constant nature and state of the mass, and the second are infinitely small. We may therefore regard the new parts to be bounded as supposed without prejudice to the validity of any of our results.

\Pg{g1-77}{77}The condition (\Go{g1-e-3-52}{52}) understood in either of these ways (or in others which will suggest themselves to the reader) will have a perfectly definite meaning, and will be valid as the necessary and sufficient condition of equilibrium in regard to the formation of new parts, when the conditions of equilibrium in regard to the original parts, (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}), are satisfied.

In regard to the condition (\Go{g1-e-3-53}{53}), it may be shown that with (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}) it is always sufficient for equilibrium. To prove this, it is only necessary to show that when (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}) are satisfied, and (\Go{g1-e-3-52}{52}) is not, (\Go{g1-e-3-53}{53}) will also not be satisfied.

We will first observe that an expression of the form
\[- \epsilon + T \eta - Pv + M_{1}m_{1} + M_{2}m_{2} \ldots + M_{n}m_{n} \tag*{\EqT{g1-e-3-54}(54)}\]
denotes the work obtainable by the formation (by a reversible process) of a body of which $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$ are the energy, entropy, volume, and the quantities of the components, within a medium having the pressure $P$, the temperature $T$, and the potentials $M_{1}$, $M_{2}$, $\ldots M_{n}$. (The medium is supposed so large that its properties are not sensibly altered in any part by the formation of the body.) For $\epsilon$ is the energy of the body formed, and the remaining terms represent (as may be seen by applying equation (\Go{g1-e-3-12}{12}) to the medium) the decrease of the energy of the medium, if, after the formation of the body, the joint entropy of the medium and the body, their joint volumes and joint quantities of matter, were the same as the entropy, etc., of the medium before the formation of the body. This consideration may convince us that for any given finite values of $v$ and of $T$, $P$, $M_{1}$, etc., this expression cannot be infinite when $\epsilon$, $\eta$, $m_{1}$, etc., are determined by any real body, whether homogeneous or not (but of the given volume), even when $T$, $P$, $M_{1}$, etc., do not represent the values of the temperature, pressure, and potentials of any real substance. (If the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ are all actual components of any homogeneous part of the system of which the equilibrium is discussed, that part will afford an example of a body having the temperature, pressure, and potentials of the medium supposed.)

Now by integrating equation (\Go{g1-e-3-12}{12}) on the supposition that the nature and state of the mass considered remain unchanged, we obtain the equation
\[\epsilon = t \eta - pv + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-3-55}(55)}\]
which will hold true of any homogeneous mass whatever. Therefore for any one of the original parts, by (\Go{g1-e-3-50}{50}) and (\Go{g1-e-3-51}{51}),
\[\epsilon - T \eta + Pv - M_{1}m_{1} - M_{2}m_{2} \ldots - M_{n}m_{n} = 0. \tag*{\EqT{g1-e-3-56}(56)}\]
If the condition (\Go{g1-e-3-52}{52}) is not satisfied in regard to all possible new parts, let $N$ be a new part occurring in an original part $O$, for which
\Pg{g1-78}{78}the condition is not satisfied. It is evident that the value of the expression
\[\epsilon - T \eta + Pv - M_{1}m_{1} - M_{2}m_{2} \ldots - M_{n}m_{n} \tag*{\EqT{g1-e-3-57}(57)}\]
applied to a mass like $O$ including some very small masses like $N$, will be negative, and will decrease if the number of these masses like $N$ is increased, until there remains within the whole mass no portion of any sensible size without these masses like $N$, which, it will be remembered, have no sensible size. But it cannot decrease without limit, as the value of (\Go{g1-e-3-54}{54}) cannot become infinite. Now we need not inquire whether the least value of (\Go{g1-e-3-57}{57}) (for constant values of $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$) would be obtained by excluding entirely the mass like $O$, and filling the whole space considered with masses like $N$, or whether a certain mixture would give a smaller value,---it is certain that the least possible value of (\Go{g1-e-3-57}{57}) per unit of volume, and that a negative value, will be realized by a mass having a certain homogeneity. If the new part $N$ for which the condition (\Go{g1-e-3-52}{52}) is not satisfied occurs between two different original parts $O'$ and $O''$, the argument need not be essentially varied. We may consider the value of (\Go{g1-e-3-57}{57}) for a body consisting of masses like $O'$ and $O''$ separated by a lamina $N$. This value may be decreased by increasing the extent of this lamina, which may be done within a given volume by giving it a convoluted form; and it will be evident, as before, that the least possible value of (\Go{g1-e-3-57}{57}) will be for a homogeneous mass, and that the value will be negative. And such a mass will be not merely an ideal combination, but a body capable of existing, for as the expression (\Go{g1-e-3-57}{57}) has for this mass in the state considered its least possible value per unit of volume, the energy of the mass included in a unit of volume is the least possible for the same matter with the same entropy and volume,---hence, if confined in a non-conducting vessel, it will be in a state of not unstable equilibrium. Therefore when (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}) are satisfied, if the condition (\Go{g1-e-3-52}{52}) is not satisfied in regard to all possible new parts, there will be some homogeneous body which can be formed out of the substances $S_{1}$, $S_{2}$, $\ldots S_{n}$ which will not satisfy condition (\Go{g1-e-3-53}{53}).

Therefore, if the initially existing masses satisfy the conditions (\Go{g1-e-3-50}{50}), (\Go{g1-e-3-51}{51}), and (\Go{g1-e-3-43}{43}), and condition (\Go{g1-e-3-53}{53}) is satisfied by every homogeneous body which can be formed out of the given matter, there will be equilibrium.

On the other hand, (\Go{g1-e-3-53}{53}) is not a necessary condition of equilibrium. For we may easily conceive that the condition (\Go{g1-e-3-52}{52}) shall hold true (for any very small formations within or between any of the given masses), while the condition (\Go{g1-e-3-53}{53}) is not satisfied (for all large masses formed of the given matter), and experience shows that this is very often the case. Supersaturated solutions, superheated water, etc.,
\Pg{g1-79}{79}are familiar examples. Such an equilibrium will, however, be \textit{practically} unstable. By this is meant that, although, strictly speaking, an infinitely small disturbance or change may not be sufficient to destroy the equilibrium, yet a very small change in the initial state, perhaps a circumstance which entirely escapes our powers of perception, will be sufficient to do so. The presence of a small portion of the substance for which the condition (\Go{g1-e-3-53}{53}) does not hold true, is sufficient to produce this result, when this substance forms a variable component of the original homogeneous masses. In other cases, when, if the new substances are formed at all, different kinds must be formed simultaneously, the initial presence of the different kinds, and that in immediate proximity, may be necessary.

It will be observed, that from (\Go{g1-e-3-56}{56}) and (\Go{g1-e-3-53}{53}) we can at once obtain (\Go{g1-e-3-50}{50}) and (\Go{g1-e-3-51}{51}), viz., by applying (\Go{g1-e-3-53}{53}) to bodies differing infinitely little from the various homogeneous parts of the given mass. Therefore, the condition (\Go{g1-e-3-56}{56}) (relating to the various homogeneous parts of the given mass) and (\Go{g1-e-3-53}{53}) (relating to any bodies which can be formed of the given matter) with (\Go{g1-e-3-43}{43}) are always sufficient for equilibrium, and always necessary for an equilibrium which shall be practically stable. And, if we choose, we may get rid of limitation in regard to equations (\Go{g1-e-3-43}{43}). For, if we compare these equations with (\Go{g1-e-3-38}{38}), it is easy to see that it is always immaterial, in applying the tests (\Go{g1-e-3-56}{56}) and (\Go{g1-e-3-53}{53}) to any body, how we consider it to be composed. Hence, in applying these tests, we may consider all bodies to be composed of the \textit{ultimate} components of the given mass. Then the terms in (\Go{g1-e-3-56}{56}) and (\Go{g1-e-3-53}{53}) which relate to other components than these will vanish, and we need not regard the equations (\Go{g1-e-3-43}{43}). Such of the constants $M_{1}$, $M_{2}$, $\ldots M_{n}$ as relate to the ultimate components, may be regarded, like $T$ and $P$, as unknown quantities subject only to the conditions (\Go{g1-e-3-56}{56}) and (\Go{g1-e-3-53}{53}).

These two conditions, which are sufficient for equilibrium and necessary for a practically stable equilibrium, may be united in one, viz. (if we choose the ultimate components of the given mass for the component substances to which $m_{1}$, $m_{2}$, $\ldots m_{n}$ relate), that it shall be possible to give such values to the constants $T$, $P$, $M_{1}$, $M_{2}$, $\ldots M_{n}$ in the expression (\Go{g1-e-3-57}{57}) that the value of the expression for each of the homogeneous parts of the mass in question shall be as small as for any body whatever made of the same components.

\SubsH{g1-3-s5}{\textit{Effect of Solidity of any Part of the given Mass.}}

If any of the homogeneous masses of which the equilibrium is in question are solid, it will evidently be proper to treat the proportion of their components as invariable in the application of the criterion
\Pg{g1-80}{80}of equilibrium, even in the case of \textit{compounds of variable proportions}, i.e., even when bodies can exist which are compounded in proportions infinitesimally varied from those of the solids considered. (Those solids which are capable of absorbing fluids form of course an exception, so far as their fluid components are concerned.) It is true that a solid may be increased by the formation of new solid matter on the surface where it meets a fluid, which is not homogeneous with the previously existing solid, but such a deposit will properly be treated as a distinct part of the system (viz., as one of the parts which we have called \textit{new}). Yet it is worthy of notice that if a homogeneous solid which is a compound of variable proportions is in contact and equilibrium with a fluid, and the actual components of the solid (considered as of variable composition) are also actual components of the fluid, and the condition (\Go{g1-e-3-53}{53}) is satisfied in regard to all bodies which can be formed out of the actual components of the fluid (which will always be the case unless the fluid is practically unstable), all the conditions will hold true of the solid, which would be necessary for equilibrium if it were fluid.

This follows directly from the principles stated on the preceding pages. For in this case the value of (\Go{g1-e-3-57}{57}) will be zero as determined either for the solid or for the fluid considered with reference to their ultimate components, and will not be negative for any body whatever which can be formed of these components; and these conditions are sufficient for equilibrium independently of the solidity of one of the masses. Yet the point is perhaps of sufficient importance to demand a more detailed consideration.

Let $S_{a}$, $\ldots S_{g}$ be the actual components of the solid, and $S_{h}$, $\ldots S_{k}$ its possible components (which occur as actual components in the fluid); then, considering the proportion of the components of the solid as variable, we shall have for this body by equation (\Go{g1-e-3-12}{12})
\[d\epsilon ' = t' d\eta ' - p' dv' + \mu_{a}' dm'_{a} \ldots + \mu_{g}' dm'_{g} + \mu_{h}' dm'_{h} \ldots + \mu_{k}' dm'_{k}. \tag*{\EqT{g1-e-3-58}(58)}\]
By this equation the potentials $\mu_{a}',\ldots \mu_{k}'$ are perfectly defined. But the differentials $dm'_{a},\ldots dm'_{k}$, considered as independent, evidently express variations which are not \textit{possible} in the sense required in the criterion of equilibrium. We might, however, introduce them into the general condition of equilibrium, if we should express the dependence between them by the proper equations of condition. But it will be more in accordance with our method hitherto, if we consider the solid to have only a single independently variable component $S_{x}$, of which the nature is represented by the solid itself. We may then write
\[\delta \epsilon ' = t' \delta \eta ' - p' \delta v' + \mu ' \delta m'_{x}. \tag*{\EqT{g1-e-3-59}(59)}\]
\Pg{g1-81}{81}In regard to the relation of the potential $\mu_{x}'$ to the potentials occurring in equation (\Go{g1-e-3-58}{58}) it will be observed, that as we have by integration of (\Go{g1-e-3-58}{58}) and (\Go{g1-e-3-59}{59})
\[\epsilon ' = t' \eta ' - p' v' + \mu_{a}' m'_{a} \ldots + \mu_{g}' m'_{g}, \tag*{\EqT{g1-e-3-60}(60)}\]
\begin{flalign*}&\text{and}&& \epsilon ' = t' \eta ' - p' v' + \mu_{x}' m'_{x}; &&\tag*{\EqT{g1-e-3-61}(61)}\end{flalign*}
\begin{flalign*}&\text{therefore}&& \mu_{x}' m'_{x} = \mu_{a}' m'_{a} \ldots + \mu_{g}' m'_{g}. &&\tag*{\EqT{g1-e-3-62}(62)}\end{flalign*}

Now, if the fluid has besides $S_{a},\ldots S_{g}$ and $S_{h},\ldots S_{k}$ the actual components $S_{l},\ldots S_{n}$, we may write for the fluid
\[\delta \epsilon '' = t'' \delta \eta '' - p'' \delta v'' + \mu_{a}'' \delta m''_{a} \ldots + \mu_{g}'' \delta m''_{g} + \mu_{h}'' \delta m''_{h} \ldots + \mu_{k}'' \delta m''_{k} + \mu_{l}'' \delta m''_{l} \ldots + \mu_{n}'' \delta m''_{n}, \tag*{\EqT{g1-e-3-63}(63)}\]
and as by supposition
\[m'_{x} \mathfrak{S}_{x} = m'_{a} \mathfrak{S}_{a} \ldots + m'_{g} \mathfrak{S}_{g} \tag*{\EqT{g1-e-3-64}(64)}\]
equations (\Go{g1-e-3-43}{43}), (\Go{g1-e-3-50}{50}), and (\Go{g1-e-3-51}{51}) will give in this case on elimination of the constants $T$, $P$, etc.,
\[t' = t'',\quad p' = p'', \tag*{\EqT{g1-e-3-65}(65)}\]
\begin{flalign*}&\text{and}&& m'_{x} \mu_{x}' = m'_{a} \mu_{a}'' \ldots + m'_{g} \mu_{g}''. &&\tag*{\EqT{g1-e-3-66}(66)}\end{flalign*}
Equations (\Go{g1-e-3-65}{65}) and (\Go{g1-e-3-66}{66}) may be regarded as expressing the conditions of equilibrium between the solid and the fluid. The last condition may also, in virtue of (\Go{g1-e-3-62}{62}), be expressed by the equation
\[m'_{a} \mu_{a}' \ldots + m'_{g} \mu_{g}' = m'_{a} \mu_{a}'' \ldots + m'_{g} \mu_{g}''. \tag*{\EqT{g1-e-3-67}(67)}\]

But if condition (\Go{g1-e-3-53}{53}) holds true of all bodies which can be formed of $S_{a}$, $\ldots S_{g}$, $S_{h},\ldots S_{k}$, $S_{l},\ldots S_{n}$, we may write for all such bodies
\[\begin{aligned}[b] \epsilon - t''\eta + p''v - \mu_{a}''m_{a} \ldots - \mu_{g}''m_{g} - \mu_{h}''m_{h} \qquad & \\ \ldots - \mu_{k}''m_{k} - \mu_{l}''m_{l} \ldots - \mu_{n}''m_{n} & \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-68}(68)}\]
(In applying this formula to various bodies, it is to be observed that only the values of the unaccented letters are to be determined by the different bodies to which it is applied, the values of the accented letters being already determined by the given fluid.) Now, by (\Go{g1-e-3-60}{60}), (\Go{g1-e-3-65}{65}), and (\Go{g1-e-3-67}{67}), the value of the first member of this condition is zero when applied to the solid in its given state. As the condition must hold true of a body differing infinitesimally from the solid, we shall have
\[d \epsilon ' - t'' d \eta ' + p'' dv' - \mu_{a}'' dm'_{a} \ldots - \mu_{g}'' dm'_{g} - \mu_{h}'' dm'_{h} \ldots - \mu_{k}'' dm'_{k} \geqq 0, \tag*{\EqT{g1-e-3-69}(69)}\]
or, by equations (\Go{g1-e-3-58}{58}) and (\Go{g1-e-3-65}{65}),
\[(\mu_{a}' - \mu_{a}'') dm'_{a} \ldots + (\mu_{g}' - \mu_{g}'') dm'_{g} + (\mu_{h}' - \mu_{h}'') dm'_{h} \ldots + (\mu_{k}' - \mu_{k}'') dm'_{k} \geqq 0. \tag*{\EqT{g1-e-3-70}(70)}\]
Therefore, as these differentials are all independent,
\[\mu_{a}' = \mu_{a}'',\quad \ldots \mu_{g}' = \mu_{g}'',\quad \mu_{h}' \geqq \mu_{h}'',\quad \ldots \mu_{k}' \geqq \mu_{k}''; \tag*{\EqT{g1-e-3-71}(71)}\]
\Pg{g1-82}{82}which with (\Go{g1-e-3-65}{65}) are evidently the same conditions which we would have obtained if we had neglected the fact of the solidity of one of the masses.

We have supposed the solid to be homogeneous. But it is evident that in any case the above conditions must hold for every separate point where the solid meets the fluid. Hence, the temperature and pressure and the potentials for all the actual components of the solid must have a constant value in the solid at the surface where it meets the fluid. Now, these quantities are determined by the nature and state of the solid, and exceed in number the independent variations of which its nature and state are capable. Hence, if we reject as improbable the supposition that the nature or state of a body can vary without affecting the value of any of these quantities, we may conclude that a solid which varies (continuously) in nature or state at its surface cannot be in equilibrium with a stable fluid which contains, as independently variable components, the variable components of the solid. (There may be, however, in equilibrium with the same stable fluid, a \textit{finite} number of different solid bodies, composed of the variable components of the fluid, and having their nature and state completely determined by the fluid.)\footnote{The solid has been considered as subject only to isotropic stresses. The effect of other stresses will be considered hereafter.}

\SubsH{g1-3-s6}{\textit{Effect of Additional Equations of Condition.}}

As the equations of condition, of which we have made use, are such as always apply to matter enclosed in a rigid, impermeable, and non-conducting envelop, the particular conditions of equilibrium which we have found will always be sufficient for equilibrium. But the number of conditions necessary for equilibrium, will be diminished, in a case otherwise the same, as the number of equations of condition is increased. Yet the problem of equilibrium which has been treated will sufficiently indicate the method to be pursued in all cases and the general nature of the results.

It will be observed that the position of the various homogeneous parts of the given mass, which is otherwise immaterial, may determine the existence of certain equations of condition. Thus, when different parts of the system in which a certain substance is a variable component are entirely separated from one another by parts of which this substance is not a component, the quantity of this substance will be invariable for each of the parts of the system which are thus separated, which will be easily expressed by equations of condition. Other equations of condition may arise from the passive forces (or resistances to change) inherent in the given masses. In the problem
\Pg{g1-83}{83}which we are next to consider there are equations of condition due to a cause of a different nature.

\SubsH{g1-3-s7}{\textit{Effect of a Diaphragm (Equilibrium of Osmotic Forces).}}

If the given mass, enclosed as before, is divided into two parts, each of which is homogeneous and fluid, by a diaphragm which is capable of supporting an excess of pressure on either side, and is permeable to some of the components and impermeable to others, we shall have the equations of condition
\[\delta \eta ' + \delta \eta '' = 0, \tag*{\EqT{g1-e-3-72}(72)}\]
\[\delta v' = 0,\quad \delta v'' = 0, \tag*{\EqT{g1-e-3-73}(73)}\]
and for the components which cannot pass the diaphragm
\[\delta m'_{a} = 0,\quad \delta m''_{a} = 0,\quad \delta m'_{b} = 0,\quad \delta m''_{b} = 0,\,\, \text{etc.}, \tag*{\EqT{g1-e-3-74}(74)}\]
and for those which can
\[\delta m'_{h} + \delta m''_{h} = 0,\quad \delta m'_{i} + \delta m''_{i} = 0,\,\, \text{etc.} \tag*{\EqT{g1-e-3-75}(75)}\]
With these equations of condition, the general condition of equilibrium (see (\Go{g1-e-3-15}{15})) will give the following particular conditions:---
\[t' = t'', \tag*{\EqT{g1-e-3-76}(76)}\]
and for the components which can pass the diaphragm, if actual components of both masses,
\[\mu_{h}' = \mu_{h}'',\quad \mu_{i}' = \mu_{i}'', \,\,\, \text{etc.}, \tag*{\EqT{g1-e-3-77}(77)}\]
\begin{flalign*}&\text{but not}&& p' = p'' &&\end{flalign*}
\begin{flalign*}&\text{nor}&& \mu_{a}' = \mu_{a}'', \,\,\, \mu_{b}' = \mu_{b}'',\,\, \text{etc.} &&\end{flalign*}

Again, if the diaphragm is permeable to the components in certain proportions only, or in proportions not entirely determined yet subject to certain conditions, these conditions may be expressed by equations of condition, which will be linear equations between $\delta m'_{1}$, $\delta m'_{2}$, etc., and if these be known the deduction of the particular conditions of equilibrium will present no difficulties. We will however observe that if the components $S_{1}$, $S_{2}$, etc. (being actual components on each side) can pass the diaphragm simultaneously in the proportions $a_{1}$, $a_{2}$, etc. (without other resistances than such as vanish with the velocity of the current), values proportional to $a_{1}$, $a_{2}$, etc. are possible for $\delta m'_{1}$, $\delta m'_{2}$, etc. in the general condition of equilibrium, $\delta m''_{1}$, $\delta m''_{2}$, etc.,
having the same values taken negatively, so that we shall have for one particular condition of equilibrium
\[a_{1} \mu_{1}' + a_{2}\mu_{2}' + \text{etc.} = a_{1} \mu_{1}'' + a_{2}\mu_{2}'' + \text{etc.} \tag*{\EqT{g1-e-3-78}(78)}\]
There will evidently be as many independent equations of this form as there are independent combinations of the elements which can pass the diaphragm.

\Pg{g1-84}{84}These conditions of equilibrium do not of course depend in any way upon the supposition that the volume of each fluid mass is kept constant, if the diaphragm is in any case supposed immovable. In fact, we may easily obtain the same conditions of equilibrium, if we suppose the volumes variable. In this case, as the equilibrium must be preserved by forces acting upon the external surfaces of the fluids, the variation of the energy of the sources of these forces must appear in the general condition of equilibrium, which will be
\[\delta \epsilon ' + \delta \epsilon '' + P' \delta v' + P'' \delta v'' \geqq 0, \tag*{\EqT{g1-e-3-79}(79)}\]
$P'$ and $P''$ denoting the external forces per unit of area. (Compare (\Go{g1-e-3-14}{14}).) From this condition we may evidently derive the same internal conditions of equilibrium as before, and in addition the external conditions
\[p' = P',\quad p'' = P''. \tag*{\EqT{g1-e-3-80}(80)}\]

In the preceding paragraphs it is assumed that the permeability of the diaphragm is perfect, and its impermeability absolute, i.e., that it offers no resistance to the passage of the components of the fluids in certain proportions, except such as vanishes with the velocity, and that in other proportions the components cannot pass at all. How far these conditions are satisfied in any particular case is of course to be determined by experiment.

If the diaphragm is permeable to all the $n$ components without restriction, the temperature and the potentials for all the components must be the same on both sides. Now, as one may easily convince himself, a mass having $n$ components is capable of only $n+1$ independent variations in nature and state. Hence, if the fluid on one side of the diaphragm remains without change, that on the other side cannot (in general) vary in nature or state. Yet the pressure will not necessarily be the same on both sides. For, although the pressure is a function of the temperature and the $n$ potentials, it may be a many-valued function (or any one of several functions) of these variables. But when the pressures are different on the two sides, the fluid which has the less pressure will be practically unstable, in the sense in which the term has been used on page~\Go{g1-79}{79}. For
\[\epsilon '' - t'' \eta '' + p'' v'' - \mu_{1}'' m''_{1} - \mu_{2}'' m''_{2}\ldots - \mu_{n}'' m''_{n} = 0, \tag*{\EqT{g1-e-3-81}(81)}\]
as appears from equation (\Go{g1-e-3-12}{12}) if integrated on the supposition that the nature and state of the mass remain unchanged. Therefore, if $p'< p''$ while $t' = t'',\, \mu_{1}' = \mu_{1}''$, etc.,
\[\epsilon '' - t' \eta '' + p' v'' - \mu_{1}' m''_{1} - \mu_{2}' m''_{2}\ldots - \mu_{n}' m''_{n} < 0. \tag*{\EqT{g1-e-3-82}(82)}\]
This relation indicates the instability of the fluid to which the single accents refer. (See page~\Go{g1-79}{79}.)

\Pg{g1-85}{85}But independently of any assumption in regard to the permeability of the diaphragm, the following relation will hold true in any case in which each of the two fluid masses may be regarded as uniform throughout in nature and state. Let the character ${\scriptstyle\text{D}}$ be used with the variables which express the nature, state, and quantity of the fluids to denote the increments of the values of these quantities actually occurring in a time either finite or infinitesimal. Then, as the heat received by the two masses cannot exceed $t' {\scriptstyle\text{D}}\eta ' + t'' {\scriptstyle\text{D}}\eta ''$, and as the increase of their energy is equal to the difference of the heat they receive and the work they do,
\[{\scriptstyle\text{D}}\epsilon ' + {\scriptstyle\text{D}} \epsilon '' \leqq t' {\scriptstyle\text{D}} \eta ' + t'' {\scriptstyle\text{D}} \eta '' - p' {\scriptstyle\text{D}}v' - p'' {\scriptstyle\text{D}}v'', \tag*{\EqT{g1-e-3-83}(83)}\]
i.e., by (\Go{g1-e-3-12}{12}),
\[\mu_{1}' {\scriptstyle\text{D}}m'_{1} + \mu_{1}'' {\scriptstyle\text{D}}m''_{1} + \mu_{2}' {\scriptstyle\text{D}}m'_{2} + \mu_{2}'' {\scriptstyle\text{D}}m''_{2} + \,\text{etc.}\, \leqq 0, \tag*{\EqT{g1-e-3-84}(84)}\]
or
\[(\mu_{1}'' - \mu_{1}') {\scriptstyle\text{D}}m''_{1} + (\mu_{2}'' - \mu_{2}') {\scriptstyle\text{D}}m''_{2} + \,\text{etc.}\, \leqq 0. \tag*{\EqT{g1-e-3-85}(85)}\]
It is evident that the sign $=$ holds true only in the limiting case in which no motion takes place.

\SecH{g1-3-s8}{Definition and Properties of Fundamental Equations.}

The solution of the problems of equilibrium which we have been considering has been made to depend upon the equations which express the relations between the energy, entropy, volume, and the quantities of the various components, for homogeneous combinations of the substances which are found in the given mass. The nature of such equations must be determined by experiment. As, however, it is only \textit{differences} of energy and of entropy that can be measured, or indeed, that have a physical meaning, the values of these quantities are so far arbitrary, that we may choose independently for each simple substance the state in which its energy and its entropy are both zero. The values of the energy and the entropy of any compound body in any particular state will then be fixed. Its energy will be the sum of the work and heat expended in bringing its components from the states in which their energies and their entropies are zero into combination and to the state in question; and its entropy is the value of the integral $\int{\frac{dQ}{t}}$ for any \textit{reversible} process by which that change is effected ($dQ$ denoting an element of the heat communicated to the matter thus treated, and $t$ the temperature of the matter receiving it). In the determination both of the energy and of the entropy, it is understood that at the close of the process, all bodies which have been used, other than those to which the determinations relate, have been restored to their original state, with the
\Pg{g1-86}{86}exception of the sources of the work and heat expended, which must be used only as such sources.

We know, however, \textit{a priori}, that if the quantity of any homogeneous mass containing $n$ independently variable components varies and not its nature or state, the quantities $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$ will all vary in the same proportion; therefore it is sufficient if we learn from experiment the relation between all but any one of these quantities for a given constant value of that one. Or, we may consider that we have to learn from experiment the relation subsisting between the $n+2$ ratios of the $n+3$ quantities $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$. To fix our ideas we may take for these ratios $\frac{\epsilon}{v}$, $\frac{\eta}{v}$, $\frac{m_{1}}{v}$, $\frac{m_{2}}{v}$, etc., that is, the separate densities of the components, and the ratios $\frac{\epsilon}{v}$ and $\frac{\eta}{v}$, which may be called the \textit{densities of energy and entropy}. But when there is but one component, it may be more convenient to choose $\frac{\epsilon}{m}$, $\frac{\eta}{m}$, $\frac{v}{m}$ as the three variables. In any case, it is only a function of $n+1$ independent variables, of which the form is to be determined by experiment.

Now if $\epsilon$ is a known function of $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, as by equation (\Go{g1-e-3-12}{12})
\[d \epsilon = t d \eta - pdv + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}, \tag*{\EqT{g1-e-3-86}(86)}\]
$t$, $p$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$ are functions of the same variables, which may be derived from the original function by differentiation, and may therefore be considered as known functions. This will make $n+3$ independent known relations between the $2n+5$ variables, $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, $t$, $p$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$. These are all that exist, for of these variables, $n+2$ are evidently independent. Now upon these relations depend a very large class of the properties of the compound considered,---we may say in general, all its thermal, mechanical, and chemical properties, so far as \textit{active tendencies} are concerned, in cases in which the form of the mass does not require consideration. A single equation from which all these relations may be deduced we will call a \textit{fundamental equation} for the substance in question. We shall hereafter consider a more general form of the fundamental equation for solids, in which the pressure at any point is not supposed to be the same in all directions. But for masses subject only to isotropic stresses an equation between $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$ is a fundamental equation. There are other equations which possess this same property.\footnote{M. Massieu (\textit{Comptes Rendus}, T. lxix, 1869, p.~858 and p. 1057) has shown how all the properties of a fluid ``which are considered in thermodynamics'' may be deduced from a single function, which he calls a characteristic function of the fluid considered. In the papers cited, he introduces two different functions of this kind, viz., a function of the temperature and volume, which he denotes by $\psi$, the value of which in our notation would be $\frac{- \epsilon + t \eta}{t}$ or $\frac{- \psi}{t}$; and a function of the temperature and pressure, which he denotes by $\psi '$, the value of which in our notation would be $\frac{- \epsilon + t \eta - pv}{t}$ or $\frac{- \zeta}{t}.$ In both cases he considers a constant quantity (one kilogram) of the fluid, which is regarded as invariable in composition.}\Pg{g1-87}{87}
\begin{flalign*}&\text{Let}&& \psi = \epsilon - t \eta, &&\tag*{\EqT{g1-e-3-87}(87)}\end{flalign*}
then by differentiation and comparision with (\Go{g1-e-3-86}{86}) we obtain
\[d \psi = - \eta dt - pdv + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-3-88}(88)}\]
If, then, $\psi$ is known as a function of $t$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, we can find $\eta$, $p$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$ in terms of the same variables. If we then substitute for $\psi$ in our original equation its value taken from eq. (\Go{g1-e-3-87}{87}), we shall have again $n+3$ independent relations between the same $2n+5$ variables as before.
\begin{flalign*}&\text{Let}&& \chi = \epsilon + pv, &&\tag*{\EqT{g1-e-3-89}(89)}\end{flalign*}
then by (\Go{g1-e-3-86}{86}),
\[d \chi = t d \eta + vdp + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-3-90}(90)}\]
If, then, $\chi$ be known as a function of $\eta$, $p$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, we can find $t$, $v$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$ in terms of the same variables. By eliminating $\chi$, we may obtain again $n+3$ independent relations between the same $2n+5$ variables as at first.
\begin{flalign*}&\text{Let}&& \zeta = \epsilon - t \eta + pv, &&\tag*{\EqT{g1-e-3-91}(91)}\end{flalign*}
then, by (\Go{g1-e-3-86}{86}),
\[d \zeta = - \eta dt + vdp + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-3-92}(92)}\]
If, then, $\zeta$ is known as a function of $t$, $p$, $m_{1}$, $m_{2}$, $\ldots m_{n}$, we can find $\eta$, $v$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$ in terms of the same variables. By eliminating $\zeta$, we may obtain again $n+3$ independent relations between the same $2n+5$ variables as at first.

If we integrate (\Go{g1-e-3-86}{86}), supposing the quantity of the compound substance considered to vary from zero to any finite value, its nature and state remaining unchanged, we obtain
\[\epsilon = t \eta - pv + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-3-93}(93)}\]
and by (\Go{g1-e-3-87}{87}), (\Go{g1-e-3-89}{89}), (\Go{g1-e-3-91}{91})
\[\psi = - pv + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-3-94}(94)}\]
\[\chi = t \eta + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-3-95}(95)}\]
\[\zeta = \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}. \tag*{\EqT{g1-e-3-96}(96)}\]
The last three equations may also be obtained directly by integrating
(\Go{g1-e-3-88}{88}), (\Go{g1-e-3-90}{90}), and (\Go{g1-e-3-92}{92}).

\Pg{g1-88}{88}If we differentiate (\Go{g1-e-3-93}{93}) in the most general manner, and compare the result with (\Go{g1-e-3-86}{86}), we obtain
\[-vdp + \eta dt + m_{1} d \mu_{1} + m_{2} d \mu_{2} \ldots + m_{n} d \mu_{n} = 0, \tag*{\EqT{g1-e-3-97}(97)}\]
\begin{flalign*}&\text{or}&& dp = \frac{\eta}{v} dt + \frac{m_{1}}{v} d \mu_{1} + \frac{m_{2}}{v} d \mu_{2}\ldots + \frac{m_{n}}{v} d \mu_{n}. &&\tag*{\EqT{g1-e-3-98}(98)}\end{flalign*}

Hence, there is a relation between the $n+2$ quantities $t$, $p$, $\mu_{1}$, $\mu_{2}$, $\ldots \mu_{n}$, which, if known, will enable us to find in terms of these quantities all the ratios of the $n+2$ quantities $\eta$, $v$, $m_{1}$, $m_{2}$, $\ldots m_{n}$. With (\Go{g1-e-3-93}{93}), this will make $n+3$ independent relations between the same $2n+5$ variables as at first.

Any equation, therefore, between the quantities
\[\quad \epsilon,\quad \eta,\quad v,\quad m_{1},\quad m_{2},\ldots m_{n}, \tag*{\EqT{g1-e-3-99}(99)}\]
\begin{flalign*}&\text{or}&& \psi,\quad t,\quad v,\quad m_{1},\quad m_{2},\ldots m_{n}, &&\tag*{\EqT{g1-e-3-100}(100)}\end{flalign*}
\begin{flalign*}&\text{or}&& \chi,\quad \eta,\quad p,\quad m_{1},\quad m_{2},\ldots m_{n}, &&\tag*{\EqT{g1-e-3-101}(101)}\end{flalign*}
\begin{flalign*}&\text{or}&& \zeta,\quad t,\quad p,\quad m_{1},\quad m_{2},\ldots m_{n}, &&\tag*{\EqT{g1-e-3-102}(102)}\end{flalign*}
\begin{flalign*}&\text{or}&& t,\quad p,\quad \mu_{1},\quad \mu_{2},\ldots \mu_{n}, &&\tag*{\EqT{g1-e-3-103}(103)}\end{flalign*}
is a fundamental equation, and any such is entirely equivalent to any other.\footnote{The distinction between equations which are, and which are not, fundamental, in the sense in which the word is here used, may be illustrated by comparing an equation \begin{flalign*}&\text{between}&& \epsilon, \eta, v, m_{1}, m_{2},\ldots m_{n} &&\end{flalign*}
\begin{flalign*}&\text{with one between}&& \epsilon, t, v, m_{1}, m_{2},\ldots m_{n}. &&\end{flalign*}
\begin{flalign*}&\text{As, by (86),}&& t = \left(\frac{d \epsilon}{d \eta}\right)_{vm} &&\end{flalign*} the second equation may evidently be derived from the first. But the first equation cannot be derived from the second; for an equation between \[\epsilon,\,\,\left(\frac{d \epsilon}{d \eta} \right)_{vm}, v, m_{1}, m_{2}, \ldots m_{n}\]
\begin{flalign*}&\text{is equivalent to one between}&& \left(\frac{d \eta}{d \epsilon}\right)_{vm}, \epsilon, v, m_{1}, m_{2},\ldots m_{n}, &&\end{flalign*} which is evidently not sufficient to determine the value of $\eta$ in terms of the other variables.} For any homogeneous mass whatever, considered (in general) as variable in composition, in quantity, and in thermodynamic state, and having $n$ independently variable components, to which the subscript numerals refer (but not excluding the case in which $n=1$ and the composition of the body is invariable), there is a relation between the quantities enumerated in any one of the above sets, from which, if known, with the aid only of general principles and relations, we may deduce all the relations subsisting for such a mass between the quantities $\epsilon$, $\psi$, $\chi$, $\zeta$, $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$. It will be observed that, besides the equations which define $\psi$, $\chi$, and $\zeta$, there is one finite equation, (\Go{g1-e-3-93}{93}), which subsists between these quantities independently of the form of the fundamental equation.

\Pg{g1-89}{89}Other sets of quantities might of course be added which possess the same property. The sets (\Go{g1-e-3-100}{100}), (\Go{g1-e-3-101}{101}), (\Go{g1-e-3-102}{102}) are mentioned on account of the important properties of the quanties $\psi$, $\chi$, $\zeta$, and because the equations (\Go{g1-e-3-88}{88}), (\Go{g1-e-3-90}{90}), (\Go{g1-e-3-92}{92}), like (\Go{g1-e-3-86}{86}), afford convenient definitions of the potentials, viz.,
\[\mu_{1} = \left(\frac{d \epsilon}{dm_{1}}\right)_{\eta, v, m} = \left(\frac{d \psi}{dm_{1}}\right)_{t, v, m} = \left(\frac{d \chi}{dm_{1}}\right)_{\eta, p, m} = \left(\frac{d \zeta}{dm_{1}}\right)_{t, p, m} \tag*{\EqT{g1-e-3-104}(104)}\]
etc., where the subscript letters denote the quantities which remain constant in the differentiation, $m$ being written for brevity for all the letters $m_{1}$, $m_{2}$, $\ldots m_{n}$ except the one occurring in the denominator. It will be observed that the quantities in (\Go{g1-e-3-103}{103}) are all independent of the quantity of the mass considered, and are those which must, in general, have the same value in contiguous masses in equilibrium.

\SubsH{g1-3-s9}{\textit{On the quantities $\psi$, $\chi$, $\zeta$}.}

The quantity $\psi$ has been defined for any homogeneous mass by the equation
\[\psi = \epsilon - t \eta. \tag*{\EqT{g1-e-3-105}(105)}\]
We may extend this definition to any material system whatever which has a uniform temperature throughout.

If we compare two states of the system of the same temperature, we have
\[\psi ' - \psi '' = \epsilon ' - \epsilon '' -t(\eta ' - \eta ''). \tag*{\EqT{g1-e-3-106}(106)}\]
If we suppose the system brought from the first to the second of these states without change of temperature and by a reversible process in which $W$ is the work done and $Q$ the heat received by the system, then
\[\epsilon ' - \epsilon '' = W - Q, \tag*{\EqT{g1-e-3-107}(107)}\]
\begin{flalign*}&\text{and}&& t(\eta '' - \eta ') = Q. &&\tag*{\EqT{g1-e-3-108}(108)}\end{flalign*}
\begin{flalign*}\text{Hence}&& \psi ' - \psi '' = W; &&\tag*{\EqT{g1-e-3-109}(109)}\end{flalign*}
and for an infinitely small reversible change in the state of the system, in which the temperature remains constant, we may write
\[-d \psi = dW. \tag*{\EqT{g1-e-3-110}(110)}\]

Therefore, $- \psi$ is the force function of the system for constant temperature, just as $- \epsilon$ is the force function for constant entropy. That is, if we consider $\psi$ as a function of the temperature and the variables which express the distribution of the matter in space, for every different value of the temperature $- \psi$ is the different force function required by the system if maintained at that special temperature.

\Pg{g1-90}{90}From this we may conclude that when a system has a uniform temperature throughout, the additional conditions which are necessary and sufficient for equilibrium may be expressed by
\[(\delta \psi)_{t} \geqq 0.\footnotemark \tag*{\EqT{g1-e-3-111}(111)}\footnotetext{This general condition of equilibrium might be used instead of (2) in such problems of equilibrium as we have considered and others which we shall consider hereafter with evident advantage in respect to the brevity of the formulæ, as the limitation expressed by the subscript $t$ in (111) applies to every part of the system taken separately, and diminishes by one the number of independent variations in the state of these parts which we have to consider. The more cumbersome course adopted in this paper has been chosen, among other reasons, for the sake of deducing \textit{all} the particular conditions of equilibrium from one general condition, and of having the quantities mentioned in this general condition such as are most generally used and most simply defined; and because in the longer formulæ as given, the reader will easily see in each case the form which they would take if we should adopt (111) as the general condition of equilibrium, which would be in effect to take the thermal condition of equilibrium for granted, and to seek only the remaining conditions. For example, in the problem treated on pages 63 ff., we would obtain from (111) by (88) a condition precisely like (15), except that the terms $t \delta \eta '$, $t \delta \eta ''$, etc., would be wanting.}\]

When it is not possible to bring the system from one to the other of the states to which $\psi '$ and $\psi ''$ relate by a reversible process without altering the temperature, it will be observed that it is not necessary for the validity of (\Go{g1-e-3-107}{107})--(\Go{g1-e-3-109}{109}) that the temperature of the system should remain constant during the reversible process to which $W$ and $Q$ relate, provided that the only source of heat or cold used has the same temperature as the system in its initial or final state. Any external bodies may be used in the process in any way not affecting the condition of reversibility, if restored to their original condition at the close of the process; nor does the limitation in regard to the use of heat apply to such heat as may be restored to the source from which it has been taken.

It may be interesting to show directly the equivalence of the conditions (\Go{g1-e-3-111}{111}) and (\Go{g1-e-3-2}{2}) when applied to a system of which the temperature in the given state is uniform throughout.

If there are any variations in the state of such a system which do not satisfy (\Go{g1-e-3-2}{2}), then for these variations
\begin{flalign*}&\text{$\delta \epsilon < 0\ \text{and}\ \delta \eta = 0.$}&&  &&\end{flalign*}
If the temperature of the system in its varied state is not uniform, we may evidently increase its entropy without altering its energy by supposing heat to pass from the warmer to the cooler parts. And the state having the greatest entropy for the energy $\epsilon + \delta \epsilon$ will necessarily be a state of uniform temperature. For this state (regarded as a variation from the original state)
\[\delta \epsilon < 0\quad\text{and}\quad \delta \eta > 0.\]
Hence, as we may diminish both the energy and the entropy by
\Pg{g1-91}{91}cooling the system, there must be a state of uniform temperature for which (regarded as a variation of the original state)
\[\delta \epsilon <0\quad\text{and}\quad \delta \eta = 0.\]
From this we may conclude that for systems of initially uniform temperature condition (\Go{g1-e-3-2}{2}) will not be altered if we limit the variations to such as do not disturb the uniformity of temperature.

Confining our attention, then, to states of uniform temperature, we have by differentiation of (\Go{g1-e-3-105}{105})
\[\delta \epsilon - t \delta \eta = \delta \psi + \eta \delta t. \tag*{\EqT{g1-e-3-112}(112)}\]
Now there are evidently changes in the system (produced by heating or cooling) for which
\[\delta \epsilon - t \delta \eta = 0 \,\, \text{and therefore} \,\, \delta \psi + \eta \delta t = 0, \tag*{\EqT{g1-e-3-113}(113)}\]
neither $\delta \eta$ nor $\delta t$ having the value zero. This consideration is sufficient to show that the condition (\Go{g1-e-3-2}{2}) is equivalent to
\[\delta \epsilon - t \delta \eta \geqq 0, \tag*{\EqT{g1-e-3-114}(114)}\]
and that the condition (\Go{g1-e-3-111}{111}) is equivalent to
\[\delta \psi + \eta \delta t \geqq 0, \tag*{\EqT{g1-e-3-115}(115)}\]
and by (\Go{g1-e-3-112}{112}) the two last conditions are equivalent.

In such cases as we have considered on pages~\Go{g1-62}{62}--\Go{g1-82}{82}, in which the form and position of the masses of which the system is composed are immaterial, uniformity of temperature and pressure are always necessary for equilibrium, and the remaining conditions, when these are satisfied, may be conveniently expressed by means of the function $\zeta$, which has been defined for a homogeneous mass on page~\Go{g1-87}{87}, and which we will here define for any mass of uniform temperature and pressure by the same equation
\[\zeta = \epsilon - t \eta + pv. \tag*{\EqT{g1-e-3-116}(116)}\]
For such a mass, the condition of (internal) equilibrium is
\[(\delta \zeta)_{t, p} \geqq 0. \tag*{\EqT{g1-e-3-117}(117)}\]
That this condition is equivalent to (\Go{g1-e-3-2}{2}) will easily appear from considerations like those used in respect to (\Go{g1-e-3-111}{111}).

Hence, it is necessary for the equilibrium of two contiguous masses identical in composition that the values of $\zeta$ as determined for equal quantities of the two masses should be equal. Or, when one of three contiguous masses can be formed out of the other two, it is necessary for equilibrium that the value of $\zeta$ for any quantity of the first mass should be equal to the sum of the values of $\zeta$ for such quantities of the second and third masses as together contain the same matter. Thus, for the equilibrium of a solution composed of $a$ parts of water
\Pg{g1-92}{92}and $b$ parts of a salt which is in contact with vapor of water and crystals of the salt, it is necessary that the value of $\zeta$ for the quantity $a+b$ of the solution should be equal to the sum of the values of $\zeta$ for the quantities $a$ of the vapor and $b$ of the salt. Similar propositions will hold true in more complicated cases. The reader will easily deduce these conditions from the particular conditions of equilibrium given on page~\Go{g1-74}{74}.

In like manner we may extend the definition of $\chi$ to any mass or combination of masses in which the pressure is everywhere the same, using $\epsilon$ for the energy and $v$ for the volume of the whole and setting as before
\[\chi = \epsilon + pv. \tag*{\EqT{g1-e-3-118}(118)}\]
If we denote by $Q$ the heat received by the combined masses from external sources in any process in which the pressure is not varied, and distinguish the initial and final states of the system by accents we have
\[\chi '' - \chi ' = \epsilon '' - \epsilon ' + p(v'' - v') = Q. \tag*{\EqT{g1-e-3-119}(119)}\]
This function may therefore be called the \textit{heat function for constant pressure} (just as the energy might be called the heat function for constant volume), the diminution of the function representing in all cases in which the pressure is not varied the heat given out by the system. In all cases of chemical action in which no heat is allowed to escape the value of $\chi$ remains unchanged.

\SecH{g1-3-s10}{Potentials.}

In the definition of the potentials $\mu_{1}$, $\mu_{2},$ etc., the energy of a homogeneous mass was considered as a function of its entropy, its volume, and the quantities of the various substances composing it. Then the potential for one of these substances was defined as the differential coefficient of the energy taken with respect to the variable expressing the quantity of that substance. Now, as the manner in which we consider the given mass as composed of various substances is in some degree arbitrary, so that the energy may be considered as a function of various different sets of variables expressing quantities of component substances, it might seem that the above definition does not fix the value of the potential of any substance in the given mass, until we have fixed the manner in which the mass is to be considered as composed. For example, if we have a solution obtained by dissolving in water a certain salt containing water of crystallization, we may consider the liquid as composed of $m_{S}$ weight-units of the hydrate and $m_{W}$ of water, or as composed of $m_{s}$ of the anhydrous salt and $m_{w}$ of water. It will be observed that the values of $m_{S}$ and
\Pg{g1-93}{93}$m_{s}$ are not the same, nor those of $m_{W}$ and $m_{w}$, and hence it might seem that the potential for water in the given liquid considered as composed of the hydrate and water, viz.,
\[\left(\frac{d \epsilon}{dm_{W}}\right)_{\eta, v, m_{S}},\]
would be different from the potential for water in the same liquid considered as composed of anhydrous salt and water, viz.,
\[\left(\frac{d \epsilon}{dm_{w}}\right)_{\eta\, v, m_{s}}.\]
The value of the two expressions is, however, the same, for, although $m_{W}$ is not equal to $m_{w}$, we may of course suppose $dm_{W}$ to be equal to $dm_{w}$, and then the numerators in the two fractions will also be equal, as they each denote the increase of energy of the liquid, when the quantity $dm_{W}$ or $dm_{w}$ of water is added without altering the entropy and volume of the liquid. Precisely the same considerations will apply to any other case.

In fact, we may give a definition of a potential which shall not presuppose any choice of a particular set of substances as the components of the homogeneous mass considered.

\textit{Definition.}---If to any homogeneous mass we suppose an infinitesimal quantity of any substance to be added, the mass remaining homogeneous and its entropy and volume remaining unchanged, the increase of the energy of the mass divided by the quantity of the substance added is the potential for that substance in the mass considered. (For the purposes of this definition, any chemical element or combination of elements in given proportions may be considered a substance, whether capable or not of existing by itself as a homogeneous body.)

In the above definition we may evidently substitute for entropy, volume, and energy, respectively, either temperature, volume, and the function $\psi$; or entropy, pressure, and the function $\chi$; or temperature, pressure, and the function $\zeta$. (Compare equation (\Go{g1-e-3-104}{104}).)

In the same homogeneous mass, therefore, we may distinguish the potentials for an indefinite number of substances, each of which has a perfectly determined value.

Between the potentials for different substances in the same homogeneous mass the same equations will subsist as between the units of these substances. That is, if the substances, $S_{a}$, $S_{b}$, etc., $S_{k}$, $S_{l}$, etc., are components of any given homogeneous mass, and are such that
\[\alpha \mathfrak{S}_{a} + \beta \mathfrak{S}_{b} + \text{etc.} = \kappa \mathfrak{S}_{k} + \lambda \mathfrak{S}_{l} + \text{etc.,} \tag*{\EqT{g1-e-3-120}(120)}\]
$\mathfrak{S}_{a}$, $\mathfrak{S}_{b}$, etc., $\mathfrak{S}_{k}$, $\mathfrak{S}_{l}$, etc., denoting the units of the several substances, and $\alpha$, $\beta$, etc., $\kappa$, $\lambda$, etc., denoting numbers, then if $\mu_{a}$, $\mu_{b}$, etc., $\mu_{k}$, $\mu_{l}$,
\Pg{g1-94}{94}etc., denote the potentials for these substances in the homogeneous mass,
\[\alpha \mu_{a} + \beta \mu_{b} + \text{etc.} = \kappa \mu_{k} + \lambda \mu_{l} + \text{etc.} \tag*{\EqT{g1-e-3-121}(121)}\]
To show this, we will suppose the mass considered to be very large. Then, the first member of (\Go{g1-e-3-121}{121}) denotes the increase of the energy of the mass produced by the addition of the matter represented by the first member of (\Go{g1-e-3-120}{120}), and the second member of (\Go{g1-e-3-121}{121}) denotes the increase of energy of the same mass produced by the addition of the matter represented by the second member of (\Go{g1-e-3-120}{120}), the entropy and volume of the mass remaining in each case unchanged. Therefore, as the two members of (\Go{g1-e-3-120}{120}) represent the same matter in kind and quantity, the two members of (\Go{g1-e-3-121}{121}) must be equal.

But it must be understood that equation (\Go{g1-e-3-120}{120}) is intended to denote equivalence of the substances represented \textit{in the mass considered}, and not merely chemical identity; in other words, it is supposed that there are no passive resistances to change in the mass considered which prevent the substances represented by one member of (\Go{g1-e-3-120}{120}) from passing into those represented by the other. For example, in respect to a mixture of vapor of water and free hydrogen and oxygen (at ordinary temperatures), we may not write
\[9 \mathfrak{S}_{Aq} = 1 \mathfrak{S}_{H} + 8 \mathfrak{S}_{O},\]
but water is to be treated as an independent substance, and no necessary relation will subsist between the potential for water and the potentials for hydrogen and oxygen.

The reader will observe that the relations expressed by equations (\Go{g1-e-3-43}{43}) and (\Go{g1-e-3-51}{51}) (which are essentially relations between the potentials for actual components in different parts of a mass in a state of equilibrium) are simply those which by (\Go{g1-e-3-121}{121}) would necessarily subsist between the same potentials in any homogeneous mass containing as variable components all the substances to which the potentials relate.

In the case of a body of invariable composition, the potential for the single component is equal to the value of $\zeta$ for one unit of the body, as appears from the equation
\[\zeta = \mu m, \tag*{\EqT{g1-e-3-122}(122)}\]
to which (\Go{g1-e-3-96}{96}) reduces in this case. Therefore, when $n = 1$, the fundamental equation between the quantities in the set (\Go{g1-e-3-102}{102}) (see page~\Go{g1-88}{88}) and that between the quantities in (\Go{g1-e-3-103}{103}) may be derived either from the other by simple substitution. But, with this single exception, an equation between the quantities in one of the sets (\Go{g1-e-3-99}{99})--(\Go{g1-e-3-103}{103}) cannot be derived from the equation between the quantities in another of these sets without differentiation.

\Pg{g1-95}{95}Also in the case of a body of variable composition, when all the quantities of the components except one vanish, the potential for that one will be equal to the value of $\zeta$ for one unit of the body. We may make this occur for any given composition of the body by choosing as one of the components the matter constituting the body itself, so that the value of $\zeta$ for one unit of a body may always be considered as a potential. Hence the relations between the values of $\zeta$ for contiguous masses given on page~\Go{g1-91}{91} may be regarded as relations between potentials.

The two following propositions afford definitions of a potential which may sometimes be convenient.

The potential for any substance in any homogeneous mass is equal to the amount of mechanical work required to bring a unit of the substance by a reversible process from the state in which its energy and entropy are both zero into combination with the homogeneous mass, which at the close of the process must have its original volume, and which is supposed so large as not to be sensibly altered in any part. All other bodies used in the process must by its close be restored to their original state, except those used to supply the work, which must be used only as the source of the work. For, in a reversible process, when the entropies of other bodies are not altered, the entropy of the substance and mass taken together will not be altered. But the original entropy of the substance is zero; therefore the entropy of the mass is not altered by the addition of the substance. Again, the work expended will be equal to the increment of the energy of the mass and substance taken together, and therefore equal, as the original energy of the substance is zero, to the increment of energy of the mass due to the addition of the substance, which by the definition on page~\Go{g1-93}{93} is equal to the potential in question.

The potential for any substance in any homogeneous mass is equal to the work required to bring a unit of the substance by a reversible process from a state in which $\psi = 0$ and the temperature is the same as that of the given mass into combination with this mass, which at the close of the process must have the same volume and temperature as at first, and which is supposed so large as not to be sensibly altered in any part. A source of heat or cold of the temperature of the given mass is allowed, with this exception other bodies are to be used only on the same conditions as before. This may be shown by applying equation (\Go{g1-e-3-109}{109}) to the mass and substance taken together.

The last proposition enables us to see very easily how the value of the potential is affected by the arbitrary constants involved in the definition of the energy and the entropy of each elementary
\Pg{g1-96}{96}substance. For we may imagine the substance brought from the state in which $\psi = 0$ and the temperature is the same as that of the given mass, first to any specified state of the same temperature, and then into combination with the given mass. In the first part of the process the work expended is evidently represented by the value of $\psi$ for the unit of the substance in the state specified. Let this be denoted by $\psi '$, and let $\mu$ denote the potential in question, and $W$ the work expended in bringing a unit of the substance from the specified state into combination with the given mass as aforesaid; then
\[\mu = \psi ' + W. \tag*{\EqT{g1-e-3-123}(123)}\]
Now as the state of the substance for which $\epsilon = 0$ and $\eta = 0$ is arbitrary, we may simultaneously increase the energies of the unit of the substance in all possible states by any constant $C$, and the entropies of the substance in all possible states by any constant $K$. The value of $\psi$, or $\epsilon - t \eta$, for any state would then be increased by $C - tK$, $t$ denoting the temperature of the state. Applying this to $\psi '$ in (\Go{g1-e-3-123}{123}) and observing that the last term in this equation is independent of the values of these constants, we see that the potential would be increased by the same quantity $C - tK$, $t$ being the temperature of the mass in which the potential is to be determined.

\SecH{g1-3-s11}{On Coexistent Phases of Matter.}

In considering the different homogeneous bodies which can be formed out of any set of component substances, it will be convenient to have a term which shall refer solely to the composition and thermodynamic state of any such body without regard to its quantity or form. We may call such bodies as differ in composition or state different \textit{phases} of the matter considered, regarding all bodies which differ only in quantity and form as different examples of the same phase. Phases which can exist together, the dividing surfaces being plane, in an equilibrium which does not depend upon passive resistances to change, we shall call \textit{coexistent}.

If a homogeneous body has $n$ independently variable components, the phase of the body is evidently capable of $n+1$ independent variations. A system of $r$ coexistent phases, each of which has the same $n$ independently variable components is capable of $n+2-r$ variations of phase. For the temperature, the pressure, and the potentials for the actual components have the same values in the different phases, and the variations of these quantities are by (\Go{g1-e-3-97}{97}) subject to as many conditions as there are different phases. Therefore, the number of independent variations in the values of these quantities, i.e., the number of independent variations of phase of the system, will be $n+2-r.$

\Pg{g1-97}{97}Or, when the $r$ bodies considered have not the same independently variable components, if we still denote by $n$ the number of independently variable components of the $r$ bodies taken as a whole, the number of independent variations of phase of which the system is capable will still be $n+2-r$. In this case, it will be necessary to consider the potentials for more than $n$ component substances. Let the number of these potentials be $n+h$. We shall have by (\Go{g1-e-3-97}{97}), as before, $r$ relations between the variations of the temperature, of the pressure, and of these $n+h$ potentials, and we shall also have by (\Go{g1-e-3-43}{43}) and (\Go{g1-e-3-51}{51}) $h$ relations between these potentials, of the same form as the relations which subsist between the units of the different component substances.

Hence, if $r = n+2$, no variation in the phases (remaining coexistent) is possible. It does not seem probable that $r$ can ever exceed $n+2$. An example of $n=1$ and $r=3$ is seen in the coexistent solid, liquid, and gaseous forms of any substance of invariable composition. It seems not improbable that in the case of sulphur and some other simple substances there is more than one triad of coexistent phases; but it is entirely improbable that there are four coexistent phases of any simple substance. An example of $n=2$ and $r=4$ is seen in a solution of a salt in water in contact with vapor of water and two different kinds of crystals of the salt.

\SubsH{g1-3-s12}{\textit{Concerning $n + 1$ Coexistent Phases.}}

We will now seek the differential equation which expresses the relation between the variations of the temperature and the pressure in a system of $n+1$ coexistent phases ($n$ denoting, as before, the number of independently variable components in the system taken as a whole).\par In this case we have $n+1$ equations of the general form of (\Go{g1-e-3-97}{97}) (one for each of the coexistent phases), in which we may distinguish the quantities $\eta$, $v$, $m_{1}$, $m_{2},$ etc., relating to the different phases by accents. But $t$ and $p$ will each have the same value throughout, and the same is true of $\mu_{1}$, $\mu_{2}$, etc., so far as each of these occurs in the different equations. If the total number of these potentials is $n+h$, there will be $h$ independent relations between them, corresponding to the $h$ independent relations between the units of the component substances to which the potentials relate, by means of which we may eliminate the variations of $h$ of the potentials from the equations of the form of (\Go{g1-e-3-97}{97}) in which they occur.

Let one of these equations be
\[v'dp = \eta ' dt + m'_{a} d\mu_{a} + m'_{b} d\mu_{b} + \text{ \text{etc.},} \tag*{\EqT{g1-e-3-124}(124)}\]
and by the proposed elimination let it become
\[v'dp = \eta ' dt + A'_{1} d\mu_{1} + A'_{2} d\mu_{2} \ldots + A'_{n}d\mu_{n}. \tag*{\EqT{g1-e-3-125}(125)}\]
\Pg{g1-98}{98}It will be observed that $\mu_{a}$, for example, in (\Go{g1-e-3-124}{124}) denotes the potential in the mass considered for a substance $S_{a}$ which may or may not be identical with any of the substances $S_{1}$, $S_{2}$, etc., to which the potentials in (\Go{g1-e-3-125}{125}) relate. Now as the equations between the potentials by means of which the elimination is performed are similar to those which subsist between the units of the corresponding substances (compare equations (\Go{g1-e-3-38}{38}), (\Go{g1-e-3-43}{43}), and (\Go{g1-e-3-51}{51})), if we denote these units by $\mathfrak{S}_{a}$, $\mathfrak{S}_{b}$, etc., $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, etc., we must also have
\[m'_{a} \mathfrak{S}_{a} + m'_{b} \mathfrak{S}_{b} + \text{ \text{etc.}} = A'_{1} \mathfrak{S}_{1} + A'_{2} \mathfrak{S}_{2} \ldots + A'_{n}\mathfrak{S}_{n}. \tag*{\EqT{g1-e-3-126}(126)}\]
But the first member of this equation denotes (in kind and quantity) the matter in the body to which equations (\Go{g1-e-3-124}{124}) and (\Go{g1-e-3-125}{125}) relate. As the same must be true of the second member, we may regard this same body as composed of the quantity $A'_{1}$ of the substance $S_{1}$, with the quantity $A'_{2}$ of the substance $S_{2}$, etc. We will therefore, in accordance with our general usage, write $m'_{1}$, $m'_{2}$, etc., for $A'_{1}$, $A'_{2}$, etc., in (\Go{g1-e-3-125}{125}), which will then become
\[v' dp = \eta ' dt + m'_{1} d \mu_{1} + m'_{2} d \mu_{2} \ldots + m'_{n} d \mu_{n}. \tag*{\EqT{g1-e-3-127}(127)}\]
But we must remember that the components to which the $m'_{1}$, $m'_{2}$, etc., of this equation relate are not necessarily independently variable, as are the components to which the similar expressions in (\Go{g1-e-3-97}{97}) and (\Go{g1-e-3-124}{124}) relate. The rest of the $n+1$ equations may be reduced to a similar form, viz.,
\[v'' dp = \eta '' dt + m''_{1} d \mu_{1} + m''_{2} d \mu_{2} \ldots + m''_{n} d \mu_{n}, \,\,\text{etc.} \tag*{\EqT{g1-e-3-128}(128)}\]

By elimination of $d \mu_{1}$, $d \mu_{2}$, $\ldots d \mu_{n}$ from these equations we obtain
\[\begin{vmatrix} v' & m'_{1} & m'_{2} & \ldots & m'_{n} \\\noalign{\vskip 3pt}v'' & m''_{1} & m''_{2} & \ldots & m''_{n} \\\noalign{\vskip 3pt}v''' & m'''_{1} & m'''_{2} & \ldots & m'''_{n} \\\noalign{\vskip 3pt}. & . & . & \ldots & . \\\noalign{\vskip 3pt}. & . & . & \ldots & . \end{vmatrix} dp = \begin{vmatrix} \eta' & m'_{1} & m'_{2} & \ldots & m'_{n} \\\noalign{\vskip 3pt}\eta'' & m''_{1} & m''_{2} & \ldots & m''_{n} \\\noalign{\vskip 3pt}\eta''' & m'''_{1} & m'''_{2} & \ldots & m'''_{n} \\\noalign{\vskip 3pt}. & . & . & \ldots & . \\\noalign{\vskip 3pt}. & . & . & \ldots & . \end{vmatrix}dt. \tag*{\EqT{g1-e-3-129}(129)}\]
In this equation we may make $v'$, $v''$, etc., equal to unity. Then $m'_{1}$, $m'_{2}$, $m''_{1}$, etc., will denote the separate densities of the components
in the different phases, and $\eta'$, $\eta''$, etc., the densities of entropy.

When $n=1$,
\[(m''v' - m'v'')dp = (m'' \eta ' - m' \eta '')dt, \tag*{\EqT{g1-e-3-130}(130)}\]
or, if we make $m' = 1$ and $m'' = 1$, we have the usual formula
\[\frac{dp}{dt} = \frac{\eta ' - \eta ''}{v' - v''} = \frac{Q}{t(v'' - v')}, \tag*{\EqT{g1-e-3-131}(131)}\]
in which $Q$ denotes the heat absorbed by a unit of the substance in passing from one state to the other without change of temperature or pressure.

\SubsH{g1-3-s13}{\Pg{g1-99}{99}\textit{Concerning Cases in which the Number of Coexistent Phases is less than $n$ + 1.}}

When $n>1$, if the quantities of all the components $S_{1}$, $S_{2}$, $\ldots S_{n}$ are proportional in two coexistent phases, the two equations of the form of (\Go{g1-e-3-127}{127}) and (\Go{g1-e-3-128}{128}) relating to these phases will be sufficient for the elimination of the variations of all the potentials. In fact, the condition of the coexistence of the two phases together with the condition of the equality of the $n-1$ ratios of $m'_{1}$, $m'_{2}$, $\ldots m'_{n}$ with the $n-1$ ratios of $m''_{1}$, $m''_{2},\ldots m''_{n}$ is sufficient to determine $p$ as a function of $t$ if the fundamental equation is known for each of the phases. The differential equation in this case may be expressed in the form of (\Go{g1-e-3-130}{130}), $m'$ and $m''$ denoting either the quantities of any one of the components or the total quantities of matter in the bodies to which they relate. Equation (\Go{g1-e-3-131}{131}) will also hold true in this case if the total quantity of matter in each of the bodies is unity. But this case differs from the preceding in that the matter which absorbs the heat $Q$ in passing from one state to another, and to which the other letters in the formula relate, although the same in quantity, is not in general the same in kind at different temperatures and pressures. Yet the case will often occur that one of the phases is essentially invariable in composition, especially when it is a crystalline body, and in this case the matter to which the letters in (\Go{g1-e-3-131}{131}) relate will not vary with the temperature and pressure.

When $n = 2$, two coexistent phases are capable, when the temperature is constant, of a single variation in phase. But as (\Go{g1-e-3-130}{130}) will hold true in this case when $m'_{1}:m'_{2}::m''_{1}:m''_{2}$, it follows that for constant temperature the pressure is in general a maximum or a minimum when the composition of the two phases is identical. In like manner, the temperature of the two coexistent phases is in general a maximum or a minimum, for constant pressure, when the composition of the two phases is identical. Hence, the series of simultaneous values of $t$ and $p$ for which the composition of two coexistent phases is identical separates those simultaneous values of $t$ and $p$ for which no coexistent phases are possible from those for which there are two pair of coexistent phases. This may be applied to a liquid having two independently variable components in connection with the vapor which it yields, or in connection with any solid which may be formed in it.

When $n = 3$, we have for three coexistent phases three equations of the form of (\Go{g1-e-3-127}{127}), from which we may obtain the following,
\[\begin{vmatrix} v' & m'_{1} & m'_{2} \\\noalign{\vskip 3pt}v'' & m''_{1} & m''_{2} \\\noalign{\vskip 3pt}v''' & m'''_{1} & m'''_{2} \end{vmatrix} dp = \begin{vmatrix} \eta' & m'_{1} & m'_{2} \\\noalign{\vskip 3pt}\eta'' & m''_{1} & m''_{2} \\\noalign{\vskip 3pt}\eta''' & m'''_{1} & m'''_{2} \end{vmatrix}dt + \begin{vmatrix} m'_{1} & m'_{2} & m'_{3} \\\noalign{\vskip 3pt}m''_{1} & m''_{2} & m''_{3} \\\noalign{\vskip 3pt}m'''_{1} & m'''_{2} & m'''_{3} \end{vmatrix}d \mu_{3}. \tag*{\EqT{g1-e-3-132}(132)}\]
\Pg{g1-100}{100}Now the value of the last of these determinants will be zero, when the composition of one of the three phases is such as can be produced by combining the other two. Hence, the pressure of three coexistent phases will in general be a maximum or minimum for constant temperature, and the temperature a maximum or minimum for constant pressure, when the above condition in regard to the composition of the coexistent phases is satisfied. The series of simultaneous values of $t$ and $p$ for which the condition is satisfied separates those simultaneous values of $t$ and $p$ for which three coexistent phases are not possible, from those for which there are two triads of coexistent phases. These propositions may be extended to higher values of $n$, and illustrated by the boiling temperatures and pressures of saturated solutions of $n-2$ different solids in solvents having two independently variable components.

\SecH{g1-3-s14}{Internal Stability of Homogeneous Fluids as indicated by Fundamental Equations.}

We will now consider the stability of a fluid enclosed in a rigid envelop which is non-conducting to heat and impermeable to all the components of the fluid. The fluid is supposed initially homogeneous in the sense in which we have before used the word, i.e., uniform in every respect throughout its whole extent. Let $S_{1},~S_{2},~\ldots~S_{n}$ be the \textit{ultimate} components of the fluid; we may then consider every body which can be formed out of the fluid to be composed of $S_{1},~S_{2},~\ldots~S_{n}$, and that in only one way. Let $m_{1},~m_{2},~\ldots~m_{n}$ denote the quantities of these substances in any such body, and let $\epsilon,~\eta,~v$, denote its energy, entropy, and volume. The fundamental equation for compounds of $S_{1},~S_{2},~\ldots~S_{n}$, if completely determined, will give us all possible sets of simultaneous values of these variables for homogeneous bodies.

Now, if it is possible to assign such values to the constants $T,~P,~M_{1},~M_{2},~\ldots~M_{n}$ that the value of the expression
\[\epsilon - T \eta + Pv - M_{1}m_{1} - M_{2}m_{2}\ldots - M_{n}m_{n} \tag*{\EqT{g1-e-3-133}(133)}\]
shall be zero for the given fluid, and shall be positive for every other phase of the same components, i.e., for every homogeneous body\footnote{A vacuum is throughout this discussion to be regarded as a limiting case of an extremely rarified body. We may thus avoid the necessity of the specific mention of a vacuum in propositions of this kind.} not identical in nature and state with the given fluid (but composed entirely of $S_{1},~S_{2},~\ldots~S_{n}$), the condition of the given fluid will be stable.

For, in any condition whatever of the given mass, whether or not homogeneous, or fluid, if the value of the expression (\Go{g1-e-3-133}{133}) is not
\Pg{g1-101}{101}negative for any homogeneous part of the mass, its value for the whole mass cannot be negative; and if its value cannot be zero for any homogeneous part which is not identical in phase with the mass in its given condition, its value cannot be zero for the whole except when the whole is in the given condition. Therefore, in the case supposed, the value of this expression for any other than the given condition of the mass is positive. (That this conclusion cannot be invalidated by the fact that it is not entirely correct to regard a composite mass as made up of homogeneous parts having the same properties in respect to energy, entropy, etc., as if they were parts of larger homogeneous masses, will easily appear from considerations similar to those adduced on pages~\Go{g1-77}{77}--\Go{g1-78}{78}.) If, then, the value of the expression (\Go{g1-e-3-133}{133}) for the mass considered is less when it is in the given condition than when it is in any other, the energy of the mass in its given condition must be less than in any other condition in which it has the same entropy and volume. The given condition is therefore stable. (See page~\Go{g1-57}{57}.)

Again, if it is possible to assign such values to the constants in (\Go{g1-e-3-133}{133}) that the value of the expression shall be zero for the given fluid mass, and shall not be negative for any phase of the same components, the given condition will be evidently not unstable. (See page~\Go{g1-57}{57}.) It will be stable unless it is possible for the given matter in the given volume and with the given entropy to consist of homogeneous parts for all of which the value of the expression (\Go{g1-e-3-133}{133}) is zero, but which are not all identical in phase with the mass in its given condition. (A mass consisting of such parts would be in equilibrium, as we have already seen on pages~\Go{g1-78}{78}, \Go{g1-79}{79}.) In this case, if we disregard the quantities connected with the surfaces which divide the homogeneous parts, we must regard the given condition as one of neutral equilibrium. But in regard to these homogeneous parts, which we may evidently consider to be all different phases, the following conditions must be satisfied. (The accents distinguish the letters referring to the different parts, and the unaccented letters refer to the whole mass.)
\[\left.\begin{array}{@{}L@{}}\eta ' + \eta '' + \text{etc.} = \eta, \\\noalign{\vskip 2pt} v' + v'' + \text{etc.} = v, \\\noalign{\vskip 2pt} m'_{1} + m''_{1} + \text{etc.} = m_{1}, \\\noalign{\vskip 2pt} m'_{2} + m''_{2} + \text{etc.} = m_{2}, \\\noalign{\vskip 2pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-134}(134)}\]
Now the values of $\eta$, $v$, $m_{1}$, $m_{2},$ etc., are determined by the whole fluid mass in its given state, and the values of $\frac{\eta '}{v'}$, $\frac{\eta ''}{v''},$ etc., $\frac{m'_{1}}{v'}$, $\frac{m''_{1}}{v''},$ etc., $\frac{m'_{2}}{v'}$, $\frac{m''_{2}}{v''},$ etc., etc., are determined by the phases of the various
\Pg{g1-102}{102}parts. But the phases of these parts are evidently determined by the phase of the fluid as given. They form, in fact, the whole set of coexistent phases of which the latter is one. Hence, we may regard (\Go{g1-e-3-134}{134}) as $n+2$ linear equations between $v'$, $v'',$ etc. (The values of $v'$, $v'',$ etc., are also subject to the condition that none of them can be negative.) Now one solution of these equations must give us the given condition of the fluid; and it is not to be expected that they will be capable of any other solution, unless the number of different homogeneous parts, that is, the number of different coexistent phases, is greater than $n+2$. We have already seen (page~\Go{g1-97}{97}) that it is not probable that this is ever the case.

We may, however, remark that in a certain sense an infinitely large fluid mass will be in neutral equilibrium in regard to the formation of the substances, if such there are, other than the given fluid, for which the value of (\Go{g1-e-3-133}{133}) is zero (when the constants are so determined that the value of the expression is zero for the given fluid, and not negative for any substance); for the tendency of such a formation to be reabsorbed will diminish indefinitely as the mass out of which it is formed increases.

When the substances $S_{1}$, $S_{2},\ldots S_{n}$ are all independently variable components of the given mass, it is evident from (\Go{g1-e-3-86}{86}) that the conditions that the value of (\Go{g1-e-3-133}{133}) shall be zero for the mass as given, and shall not be negative for any phase of the same components, can only be fulfilled when the constants $T$, $P$, $M_{1}$, $M_{2},\ldots M_{n}$ are equal to the temperature, the pressure, and the several potentials in the given mass. If we give these values to the constants, the expression (\Go{g1-e-3-133}{133}) will necessarily have the value zero for the given mass, and we shall only have to inquire whether its value is positive for all other phases. But when $S_{1}$, $S_{2},\ldots S_{n}$ are not all independently variable components of the given mass, the values which it will be necessary to give to the constants in (\Go{g1-e-3-133}{133}) cannot be determined entirely from the properties of the given mass; but $T$ and $P$ must be equal to its temperature and pressure, and it will be easy to obtain as many equations connecting $M_{1}$, $M_{2},\ldots M_{n}$ with the potentials in the given mass as it contains independently variable components.

When it is not possible to assign such values to the constants in (\Go{g1-e-3-133}{133}) that the value of the expression shall be zero for the given fluid, and either zero or positive for any phase of the same components, we have already seen (pages~\Go{g1-75}{75}--\Go{g1-79}{79}) that if equilibrium subsists without passive resistances to change, it must be in virtue of properties which are peculiar to small masses surrounded by masses of different nature, and which are not indicated by fundamental equations. In this case, the fluid will necessarily be unstable, if we extend this term to embrace all cases in which an initial disturbance
\Pg{g1-103}{103}confined to a small part of an indefinitely large fluid mass will cause an ultimate change of state not indefinitely small in degree throughout the whole mass. In the discussion of stability as indicated by fundamental equations it will be convenient to use the term in this sense.\footnote{If we wish to know the stability of the given fluid when exposed to a constant temperature, or to a constant pressure, or to both, we have only to suppose that there is enclosed in the same envelop with the given fluid another body (which cannot combine with the fluid) of which the fundamental equation is $\epsilon = T \eta$, or $\epsilon = - Pv$, or $\epsilon = T \eta - Pv$, as the case may be ($T$ and $P$ denoting the constant temperature and pressure, which of course must be those of the given fluid), and to apply the criteria of page~\Go{g1-57}{57} to the whole system. When it is possible to assign such values to the constants in (\Go{g1-e-3-133}{133}) that the value of the expression shall be zero for the given fluid and positive for every other phase of the same components, the value of (\Go{g1-e-3-133}{133}) for the whole system will be less when the system is in its given condition than when it is in any other. (Changes of form and position of the given fluid are of course regarded as immaterial. ) Hence the fluid is stable. When it is not possible to assign such values to the constants that the value of (\Go{g1-e-3-133}{133}) shall be zero for the given fluid and zero or positive for any other phase, the fluid is of course unstable. In the remaining case, when it is possible to assign such values to the constants that the value of (\Go{g1-e-3-133}{133}) shall be zero for the given fluid and zero or positive for every other phase, but not without the value zero for some other phase, the state of equilibrium of the fluid as stable or neutral will be determined by the possibility of satisfying, for any other than the given condition of the fluid, equations like (\Go{g1-e-3-134}{134}), in which, however, the first or the second or both are to be stricken out, according as we are considering the stability of the fluid for constant temperature, or for constant pressure, or for both. The number of coexistent phases will sometimes exceed by one or two the number of the remaining equations, and then the equilibrium of the fluid will be neutral in respect to one or two independent changes.}

In determining for any given positive values of $T$ and $P$ and any given values whatever of $M_{1}$, $M_{2},\ldots M_{n}$ whether the expression (\Go{g1-e-3-133}{133}) is capable of a negative value for any phase of the components $S_{1}$, $S_{2},\ldots S_{n}$, and if not, whether it is capable of the value zero for any other phase than that of which the stability is in question, it is only necessary to consider phases having the temperature $T$ and pressure $P$. For we may assume that a mass of matter represented by any values of $m_{1}$, $m_{2},\ldots m_{n}$ is capable of at least one state of not unstable equilibrium (which may or may not be a homogeneous state) at this temperature and pressure. It may easily be shown that for such a state the value of $\epsilon - T \eta + Pv$ must be as small as for any other state of the same matter. The same will therefore be true of the value of (\Go{g1-e-3-133}{133}). Therefore if this expression is capable of a negative value for any mass whatever, it will have a negative value for that mass at the temperature $T$ and pressure $P$. And if this mass is not homogeneous, the value of (\Go{g1-e-3-133}{133}) must be negative for at least one of its homogeneous parts. So also, if the expression (\Go{g1-e-3-133}{133}) is not capable of a negative value for any phase of the components, any phase for which it has the value zero must have the temperature $T$ and the pressure $P$.

\Pg{g1-104}{104}It may easily be shown that the same must be true in the limiting cases in which $T=0$ and $P=0$. For negative values of $P$, (\Go{g1-e-3-133}{133}) is always capable of negative values, as its value for a vacuum is $Pv$.

For any body of the temperature $T$ and pressure $P$, the expression (\Go{g1-e-3-133}{133}) may by (\Go{g1-e-3-91}{91}) be reduced to the form
\[\zeta - M_{1}m_{1} - M_{2}m_{2} \ldots - M_{n}m_{n}. \tag*{\EqT{g1-e-3-135}(135)}\]

We have already seen (page~\Go{g1-77}{77}) that an expression like (\Go{g1-e-3-133}{133}), when $T$, $P$, $M_{1}$, $M_{2},\ldots M_{n}$ and $v$ have any given finite values, cannot have an infinite negative value as applied to any real body. Hence, in determining whether (\Go{g1-e-3-133}{133}) is capable of a negative value for any phase of the components $S_{1}$, $S_{2},\ldots S_{n}$, and if not, whether it is capable of the value zero for any other phase than that of which the stability is in question, we have only to consider the least value of which it is capable for a constant value of $v$. Any body giving this value must satisfy the condition that for constant volume
\[d\epsilon - T d \eta - M_{1}dm_{1} - M_{2}dm_{2}\ldots - M_{n}dm_{n} \geqq 0, \tag*{\EqT{g1-e-3-136}(136)}\]
or, if we substitute the value of $d\epsilon$ taken from equation (\Go{g1-e-3-86}{86}), using subscript $a\ldots g$ for the quantities relating to the actual components of the body, and subscript $h\ldots k$ for those relating to the possible,
\[t d \eta + \mu_{a} dm_{a} \ldots + \mu_{g} dm_{g} + \mu_{h} dm_{h} \ldots + \mu_{k} dm_{k} - T d \eta - M_{1}dm_{1} - M_{2}dm_{2} \ldots - M_{n}dm_{n} \geqq 0. \tag*{\EqT{g1-e-3-137}(137)}\]
That is, the temperature of the body must be equal to $T$, and the potentials of its components must satisfy the same conditions as if it were in contact and in equilibrium with a body having potentials $M_{1}$, $M_{2},\ldots M_{n}$. Therefore the same relations must subsist between $\mu_{a}\ldots \mu_{g},$ and $M_{1}\ldots M_{n}$ as between the units of the corresponding substances, so that
\[m_{a}\mu_{a} \ldots + m_{g}\mu_{g} = m_{1}M_{1} \ldots + m_{n}M_{n}; \tag*{\EqT{g1-e-3-138}(138)}\]
and as we have by (\Go{g1-e-3-93}{93})
\[\epsilon = t \eta - pv + \mu_{a}m_{a} \ldots + \mu_{g}m_{g}, \tag*{\EqT{g1-e-3-139}(139)}\]
the expression (\Go{g1-e-3-133}{133}) will reduce (for the body or bodies for which it has the least value per unit of volume) to
\[(P - p)v, \tag*{\EqT{g1-e-3-140}(140)}\]
the value of which will be positive, null, or negative, according as the value of
\[P - p \tag*{\EqT{g1-e-3-141}(141)}\]
is positive, null, or negative.

Hence, the conditions in regard to the stability of a fluid of which all the ultimate components are independently variable admit a very simple expression. If the pressure of the fluid is greater than that
\Pg{g1-105}{105}of any other phase of the same components which has the same temperature and the same values of the potentials for its actual components, the fluid is stable without coexistent phases; if its pressure is not as great as that of some other such phase, it will be unstable; if its pressure is as great as that of any other such phase, but not greater than that of every other, the fluid will certainly not be unstable, and in all probability it will be stable (when enclosed in a rigid envelop which is impermeable to heat and to all kinds of matter), but it will be one of a set of coexistent phases of which the others are the phases which have the same pressure.

The considerations of the last two pages, by which the tests relating to the stability of a fluid are simplified, apply to such bodies as actually exist. But if we should form arbitrarily any equation as a fundamental equation, and ask whether a fluid of which the properties were given by that equation would be stable, the tests of stability last given would be insufficient, as some of our assumptions might not be fulfilled by the equation. The test, however, as first given (pages~\Go{g1-100}{100}--\Go{g1-102}{102}) would in all cases be sufficient.

\SubsH{g1-3-s15}{\textit{Stability in respect to Continuous Changes of Phase.}}

In considering the changes which may take place in any mass, we have already had occasion to distinguish between infinitesimal changes in existing phases, and the formation of entirely new phases. A phase of a fluid may be stable in regard to the former kind of change, and unstable in regard to the latter. In this case it may be capable of continued existence in virtue of properties which prevent the commencement of discontinuous changes. But a phase which is unstable in regard to continuous changes is evidently incapable of permanent existence on a large scale except in consequence of passive resistances to change. We will now consider the conditions of stability in respect to continuous changes of phase, or, as it may also be called, stability in respect to adjacent phases. We may use the same general test as before, except that the expression (\Go{g1-e-3-133}{133}) is to be applied only to phases which differ infinitely little from the phase of which the stability is in question. In this case the component substances to be considered will be limited to the independently variable components of the fluid, and the constants $M_{1}$, $M_{2},$ etc., must have the values of the potentials for these components in the given fluid. The constants in (\Go{g1-e-3-133}{133}) are thus entirely determined and the value of the expression for the given phase is necessarily zero. If for any infinitely small variation of the phase the value of (\Go{g1-e-3-133}{133}) can become negative, the fluid will be unstable; but if for every infinitely small variation of the phase the value of (\Go{g1-e-3-133}{133}) becomes positive, the fluid will be stable. The only
\Pg{g1-106}{106}remaining case, in which the phase can be varied without altering the value of (\Go{g1-e-3-133}{133}) can hardly be expected to occur. The phase concerned would in such a case have coexistent adjacent phases. It will be sufficient to discuss the condition of stability (in respect to continuous changes) without coexistent adjacent phases.

This condition, which for brevity's sake we will call the condition of stability, may be written in the form
\[\epsilon '' - t' \eta '' + p'v'' - \mu_{1}' m''_{1} \ldots - \mu_{n}' m''_{n} > 0, \tag*{\EqT{g1-e-3-142}(142)}\]
in which the quantities relating to the phase of which the stability is in question are distinguished by single accents, and those relating to the other phase by double accents. This condition is by (\Go{g1-e-3-93}{93}) equivalent to
\[\epsilon '' - t' \eta '' + p'v'' - \mu_{1}' m''_{1} \ldots - \mu_{n}' m''_{n} - \epsilon ' + t' \eta ' - p'v' + \mu_{1}' m'_{1} \ldots + \mu_{n}' m'_{n} > 0, \tag*{\EqT{g1-e-3-143}(143)}\]
and to
\[- t' \eta '' + p'v'' - \mu_{1}' m''_{1} \ldots - \mu_{n}' m''_{n} + t'' \eta '' - p''v'' + \mu_{1}'' m''_{1} \ldots + \mu_{n}'' m''_{n} > 0. \tag*{\EqT{g1-e-3-144}(144)}\]

The condition (\Go{g1-e-3-143}{143}) may be expressed more briefly in the form
\[\Delta \epsilon > t \Delta \eta - p \Delta v + \mu_{1} \Delta m_{1} \ldots + \mu_{n} \Delta m_{n}, \tag*{\EqT{g1-e-3-145}(145)}\]
if we use the character $\Delta$ to signify that the condition, although relating to infinitesimal differences, is not to be interpreted in accordance with the usual convention in respect to differential equations with neglect of infinitesimals of higher orders than the first, but is to be interpreted \textit{strictly}, like an equation between finite differences. In fact, when a condition like (\Go{g1-e-3-145}{145}) (interpreted strictly) is satisfied for infinitesimal differences, it must be possible to assign limits within which it shall hold true of finite differences. But it is to be remembered that the condition is not to be applied to any arbitrary values of $\Delta \eta$, $\Delta v$, $\Delta m_{1},\ldots \Delta m_{n}$, but only to such as are determined by a change of phase. (If only the quantity of the body which determines the value of the variables should vary and not its phase, the value of the first member of (\Go{g1-e-3-145}{145}) would evidently be zero.) We may free ourselves from this limitation by making $v$ constant, which will cause the term $-p \Delta v$ to disappear. If we then divide by the constant $v$, the condition will become
\[\Delta \frac{\epsilon}{v} > t \Delta \frac{\eta}{v} + \mu_{1} \Delta \frac{m_{1}}{v} \ldots + \mu_{n} \Delta \frac{m_{n}}{v}, \tag*{\EqT{g1-e-3-146}(146)}\]
in which form it will not be necessary to regard $v$ as constant. As we may obtain from (\Go{g1-e-3-86}{86})
\[d \frac{\epsilon}{v} = td \frac{\eta}{v} + \mu_{1} d \frac{m_{1}}{v} \ldots + \mu_{n} d \frac{m_{n}}{v}, \tag*{\EqT{g1-e-3-147}(147)}\]
\Pg{g1-107}{107}we see that \textit{the stability of any phase in regard to continuous changes depends upon the same conditions in regard to the second and higher differential coefficients of the density of energy regarded as a function of the density of entropy and the densities of the several components, which would make the density of energy a minimum, if the necessary conditions in regard to the first differential coefficients were fulfilled.} When $n=1$, it may be more convenient to regard $m$ as constant in (\Go{g1-e-3-145}{145}) than $v$. Regarding $m$ a constant, it appears that the stability of a phase depends upon the same conditions in regard to the second and higher differential coefficients of the energy of a unit of mass regarded as a function of its entropy and volume, which would make the energy a minimum, if the necessary conditions in regard to the first differential coefficients were fulfilled.

The formula (\Go{g1-e-3-144}{144}) expresses the condition of stability for the phase to which $t'$, $p',$ etc., relate. But it is evidently the necessary and sufficient condition of the stability of all phases of certain kinds of matter, or of all phases within given limits, that (\Go{g1-e-3-144}{144}) shall hold true of any two infinitesimally differing phases within the same limits, or, as the case may be, in general. For the purpose, therefore, of such \textit{collective} determinations of stability, we may neglect the distinction between the two states compared, and write the condition in the form
\[- \eta \Delta t + v \Delta p - m_{1}\Delta \mu_{1} \ldots - m_{n}\Delta \mu_{n} > 0, \tag*{\EqT{g1-e-3-148}(148)}\]
\begin{flalign*}&\text{or}&& \Delta p > \frac{\eta}{v} \Delta t + \frac{m_{1}}{v} \Delta \mu_{1} \ldots + \frac{m_{n}}{v} \Delta \mu_{n}. &&\tag*{\EqT{g1-e-3-149}(149)}\end{flalign*}
Comparing (\Go{g1-e-3-98}{98}), we see that it is necessary and sufficient for the stability in regard to continuous changes of all the phases within any given limits, that within those limits the same conditions should be fulfilled in respect to the second and higher differential coefficients of the pressure regarded as a function of the temperature and the several potentials, which would make the pressure a minimum, if the necessary conditions with respect to the first differential coefficients were fulfilled.

By equations (\Go{g1-e-3-87}{87}) and (\Go{g1-e-3-94}{94}), the condition (\Go{g1-e-3-142}{142}) may be brought to the form
\[\psi '' + t'' \eta '' + p'v'' - \mu_{1}' m''_{1} \ldots - \mu_{n}' m''_{n} - \psi ' - t' \eta '' - p'v' + \mu_{1}' m'_{1} \ldots + \mu_{n}' m'_{n} > 0. \tag*{\EqT{g1-e-3-150}(150)}\]
For the stability of all phases within any given limits it is necessary and sufficient that within the same limits this condition shall hold true of any two phases which differ infinitely little. This evidently requires that when $v' = v''$, $m_{1}' = m_{1}'',\ldots m_{n}' = m''_{n},$
\[\psi '' - \psi ' + (t'' - t') \eta '' > 0; \tag*{\EqT{g1-e-3-151}(151)}\]
\Pg{g1-108}{108}and that when $t' = t''$
\[\psi '' + p'v'' - \mu_{1}' m_{1}'' \ldots + \mu_{n}' m_{n}'' - \psi ' - p'v' + \mu_{1}' m'_{1} \ldots + \mu_{n}'m'_{n} > 0. \tag*{\EqT{g1-e-3-152}(152)}\]
These conditions may be written in the form
\[[\Delta \psi + \eta \Delta t]_{v, m} < 0, \tag*{\EqT{g1-e-3-153}(153)}\]
\[[\Delta \psi + p \Delta v - \mu_{1} \Delta m_{1} \ldots - \mu_{n} \Delta m_{n}]_{t} > 0, \tag*{\EqT{g1-e-3-154}(154)}\]
in which the subscript letters indicate the quantities which are to be regarded as constant, $m$ standing for all the quantities $m_{1} \ldots m_{n}$. If these conditions hold true within any given limits, (\Go{g1-e-3-150}{150}) will also hold true of any two infinitesimally differing phases within the same limits. To prove this, we will consider a third phase, determined by the equations
\[t''' = t', \tag*{\EqT{g1-e-3-155}(155)}\]
\begin{flalign*}&\text{and}&& v''' = v'',\,\, m'''_{1} = m''_{1}, \ldots m'''_{n} = m''_{n}. &&\tag*{\EqT{g1-e-3-156}(156)}\end{flalign*}
\begin{flalign*}&\text{Now by (153),}&& \psi ''' - \psi '' + (t''' - t'') \eta '' <0; &&\tag*{\EqT{g1-e-3-157}(157)}\end{flalign*}
\begin{flalign*}&\text{and by (154),}&& \psi ''' + p'v''' - \mu_{1}' m'''_{1} \ldots - \mu_{n}' m'''_{n} - \psi ' - p'v' + \mu_{1}' m'_{1} \ldots + \mu_{n}' m'_{n} >0. &&\tag*{\EqT{g1-e-3-158}(158)}\end{flalign*}
\begin{flalign*}&\text{Hence,}&& \psi '' + t'' \eta '' + p'v''' - \mu_{1}' m'''_{1} \ldots - \mu_{n}' m'''_{n} \qquad\qquad && \\ &&& \qquad - \psi ' -t''' \eta '' - p'v' + \mu_{1}' m'_{1} \ldots + \mu_{n}' m'_{n} >0, &&\tag*{\EqT{g1-e-3-159}(159)}\end{flalign*}
which by (\Go{g1-e-3-155}{155}) and (\Go{g1-e-3-156}{156}) is equivalent to (\Go{g1-e-3-150}{150}). Therefore, the conditions (\Go{g1-e-3-153}{153}) and (\Go{g1-e-3-154}{154}) in respect to the phases within any given limits are necessary and sufficient for the stability of all the phases within those limits. It will be observed that in (\Go{g1-e-3-153}{153}) we have the condition of thermal stability of a body considered as unchangeable in composition and in volume, and in (\Go{g1-e-3-154}{154}), the condition of mechanical and chemical stability of the body considered as maintained at a constant temperature. Comparing equation (\Go{g1-e-3-88}{88}), we see that the condition (\Go{g1-e-3-153}{153}) will be satisfied, if $\frac{d^2 \psi}{dt^2}<0$, i.e., if $\frac{d \eta}{dt}$ or $t \frac{d \eta}{dt}$ (the specific heat for constant volume) is positive. When $n=1,$ i.e.,
when the composition of the body is invariable, the condition (\Go{g1-e-3-154}{154}) will evidently not be altered, if we regard $m$ as constant, by which the condition will be reduced to
\[[\Delta \psi + p \Delta v]_{t, m} > 0. \tag*{\EqT{g1-e-3-160}(160)}\]
This condition will evidently be satisfied if $\frac{d^2 \psi}{dv^2}>0$, i.e., if $- \frac{dp}{dv}$ or $-v \frac{dp}{dv}$ (the elasticity for constant temperature) is positive. But when $n>1$, (\Go{g1-e-3-154}{154}) may be abbreviated more symmetrically by making $v$ constant.

\Pg{g1-109}{109}Again, by (\Go{g1-e-3-91}{91}) and (\Go{g1-e-3-96}{96}), the condition (\Go{g1-e-3-142}{142}) may be brought to the form
\[\zeta '' + t'' \eta '' - p'' v'' - \mu_{1}' m''_{1} \ldots - \mu_{n}' m''_{n} - \zeta ' - t' \eta '' + p' v'' + \mu_{1}' m'_{1} \ldots + \mu_{n}' m'_{n} > 0. \tag*{\EqT{g1-e-3-161}(161)}\]
Therefore, for the stability of all phases within any given limits it is necessary and sufficient that within the same limits
\[[\Delta \zeta + \eta \Delta t - v \Delta p]_{m} < 0, \tag*{\EqT{g1-e-3-162}(162)}\]
\begin{flalign*}&\text{and}&& [\Delta \zeta - \mu_{1} \Delta m_{1} \ldots - \mu_{n} \Delta m_{n}]_{t, p} > 0, &&\tag*{\EqT{g1-e-3-163}(163)}\end{flalign*}
as may easily be proved by the method used with (\Go{g1-e-3-153}{153}) and (\Go{g1-e-3-154}{154}). The first of these formulæ expresses the thermal and mechanical conditions of stability for a body considered as unchangeable in composition, and the second the conditions of chemical stability for a body considered as maintained at a constant temperature and pressure. If $n=1$, the second condition falls away, and as in this case $\zeta = m \mu$, condition (\Go{g1-e-3-162}{162}) becomes identical with (\Go{g1-e-3-148}{148}).

The foregoing discussion will serve to illustrate the relation of the general condition of stability in regard to continuous changes to some of the principal forms of fundamental equations. It is evident that each of the conditions (\Go{g1-e-3-146}{146}), (\Go{g1-e-3-149}{149}), (\Go{g1-e-3-154}{154}), (\Go{g1-e-3-162}{162}), (\Go{g1-e-3-163}{163}) involves in general several particular conditions of stability. We will now give our attention to the latter. Let
\[\Phi = \epsilon - t' \eta + p'v - \mu_{1}' m_{1} \ldots - \mu_{n}' m_{n}, \tag*{\EqT{g1-e-3-164}(164)}\]
the accented letters referring to one phase and the unaccented to another. It is by (\Go{g1-e-3-142}{142}) the necessary and sufficient condition of the stability of the first phase that, for constant values of the quantities relating to that phase and of $v$, the value of $\Phi$ shall be a minimum when the second phase is identical with the first. Differentiating (\Go{g1-e-3-164}{164}), we have by (\Go{g1-e-3-86}{86})
\[d \Phi = (t - t') d \eta - (p - p') dv + (\mu_{1} - \mu_{1}')dm_{1} \ldots + (\mu_{n} - \mu_{n}')dm_{n}. \tag*{\EqT{g1-e-3-165}(165)}\]
Therefore, the above condition requires that if we regard $v$, $m_{1},\ldots m_{n}$ as having the constant values indicated by accenting these letters, $t$ shall be an increasing function of $\eta$, when the variable phase differs sufficiently little from the fixed. But as the fixed phase may be any one within the limits of stability, $t$ must be an increasing function of $\eta$ (within these limits) for any constant values of $v$, $m_{1},\ldots m_{n}$. This condition may be written
\[\left(\frac{\Delta t}{\Delta \eta}\right)_{v, m_{1},\ldots m_{n}} > 0. \tag*{\EqT{g1-e-3-166}(166)}\]
When this condition is satisfied, the value of $\Phi$, for any given values of $v$, $m_{1},\ldots m_{n}$, will be a minimum when $t = t'$. And therefore, in applying the general condition of stability relating to the value of $\Phi$, we need only consider the phases for which $t = t'$.

\Pg{g1-110}{110}We see again by (\Go{g1-e-3-165}{165}) that the general condition requires that if we regard $t$, $v$, $m_{2},\ldots m_{n}$ as having the constant values indicated by accenting these letters, $\mu_{1}$ shall be an increasing function of $m_{1}$, when the variable phase differs sufficiently little from the fixed. But as the fixed phase may be any one within the limits of stability, $\mu_{1}$ must be an increasing function of $m_{1}$ (within these limits) for any constant values of $t$, $v$, $m_{2},\ldots m_{n}$. That is,
\[\left(\frac{\Delta \mu_{1}}{\Delta m_{1}} \right)_{t, v, m_{2},\ldots m_{n}} > 0. \tag*{\EqT{g1-e-3-167}(167)}\]
When this condition is satisfied, as well as (\Go{g1-e-3-166}{166}), $\Phi$ will have a minimum value, for any constant values of $v$, $m_{2},\ldots m_{n}$, when $t = t'$ and $\mu_{1} = \mu_{1}'$; so that in applying the general condition of stability we need only consider the phases for which $t = t'$ and $\mu_{1} = \mu_{1}'$.

In this way we may also obtain the following particular conditions of stability:
\[\left(\frac{\Delta \mu_{2}}{\Delta m_{2}} \right)_{t, v, \mu_{1}, m_{3},\ldots m_{n}} > 0, \tag*{\EqT{g1-e-3-168}(168)}\]
\[\left(\frac{\Delta \mu_{n}}{\Delta m_{n}} \right)_{t, v, \mu_{1},\ldots \mu_{n-1}} > 0. \tag*{\EqT{g1-e-3-169}(169)}\]

When the $n + 1$ conditions (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}) are all satisfied, the value of $\Phi$, for any constant value of $v$, will be a minimum when the temperature and the potentials of the variable phase are equal to those of the fixed. The pressures will then also be equal and the phases will be entirely identical. Hence, the general condition of stability will be completely satisfied, when the above particular conditions are satisfied.

From the manner in which these particular conditions have been derived, it is evident that we may interchange in them $\eta$, $m_{1},\ldots m_{n}$ in any way, provided that we also interchange in the same way $t$, $\mu_{1},\ldots \mu_{n}$. In this way we may obtain different sets of $n+1$ conditions which are necessary and sufficient for stability. The quantity $v$ might be included in the first of these lists, and $-p$ in the second, except in cases when, in some of the phases considered, the entropy or the quantity of one of the components has the value zero. Then the condition that that quantity shall be constant would create a restriction upon the variations of the phase, and cannot be substituted for the condition that the volume shall be constant in the statement of the general condition of stability relative to the minimum value of $\Phi$.

To indicate more distinctly all these particular conditions at once, we observe that the condition (\Go{g1-e-3-144}{144}), and therefore also the condition obtained by interchanging the single and double accents, must hold
\Pg{g1-111}{111}true of any two infinitesimally differing phases within the limits of stability. Combining these two conditions we have
\[(t'' - t') (\eta '' - \eta ') - (p'' - p')(v'' - v') + (\mu_{1}'' - \mu_{1}')(m_{1}'' - m_{1}')\ldots (\mu_{n}'' - \mu_{n}')(m_{n}'' - m_{n}') > 0, \tag*{\EqT{g1-e-3-170}(170)}\]
which may be written more briefly
\[\Delta t \Delta \eta - \Delta p \Delta v + \Delta \mu_{1} \Delta m_{1}\ldots + \Delta \mu_{n} \Delta m_{n} > 0. \tag*{\EqT{g1-e-3-171}(171)}\]
This must hold true of any two infinitesimally differing phases within the limits of stability. If, then, we give the value zero to one of the differences in every term except one, but not so as to make the phases completely identical, the values of the two differences in the remaining term will have the same sign, except in the case of $\Delta p$ and $\Delta v$, which will have opposite signs. (If both states are stable this will hold true even on the limits of stability.) Therefore, within the limits of stability, either of the two quantities occurring (after the sign $\Delta$) in any term of (\Go{g1-e-3-171}{171}) is an increasing function of the other,---except $p$ and $v$, of which the opposite is true,---when we regard as constant one of the quantities occurring in each of the other terms, but not such as to make the phases identical.

If we write $d$ for $\Delta$ in (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}), we obtain conditions which are always sufficient for stability. If we also substitute $\geqq$ for $>$, we obtain conditions which are necessary for stability. Let us consider the form which these conditions will take when $\eta$, $v$, $m_{1},\ldots m_{n}$ are regarded as independent variables. When $dv = 0$, we shall have
\[\left.\begin{array}{@{}L@{}}dt = \frac{dt}{d \eta}d \eta + \frac{dt}{dm_{1}}dm_{1}\ldots + \frac{dt}{dm_{n}}dm_{n} \\\noalign{\vskip 6pt} d \mu_{1} = \frac{d \mu_{1}}{d \eta}d \eta + \frac{d \mu_{1}}{dm_{1}}dm_{1}\ldots + \frac{d \mu_{n}}{dm_{n}}dm_{n} \\\noalign{\vskip 6pt} . . . . . .\quad  \\\noalign{\vskip 6pt} d \mu_{n} = \frac{d \mu_{n}}{d \eta}d \eta + \frac{d \mu_{n}}{dm_{1}}dm_{1}\ldots + \frac{d \mu_{n}}{dm_{n}}dm_{n}\end{array}\right\}. \tag*{\EqT{g1-e-3-172}(172)}\]
Let us write $R_{n+1}$ for the determinant of the order $n+1$:
\[\begin{vmatrix}\frac{d^2 \epsilon}{d \eta^2} & \frac{d^2 \epsilon}{dm_{1} d \eta} & \ldots & \frac{d^2 \epsilon}{dm_{n} d \eta } \\\noalign{\vskip 5pt}\frac{d^2 \epsilon}{d \eta dm_{1}} & \frac{d^2 \epsilon}{dm_{1}^2} & \ldots & \frac{d^2 \epsilon}{dm_{n} dm_{1}} \\\noalign{\vskip 5pt}. & . & \ldots & . \\\noalign{\vskip 5pt}\frac{d^2 \epsilon}{d \eta dm_{n}} & \frac{d^2 \epsilon}{dm_{1} dm_{n}} & \ldots & \frac{d^2 \epsilon}{dm_{n}^2}\end{vmatrix}, \tag*{\EqT{g1-e-3-173}(173)}\]
of which the constituents are by (\Go{g1-e-3-86}{86}) the same as the coefficients in equations (\Go{g1-e-3-172}{172}), and $R_{n}$, $R_{n-1},$ etc., for the minors obtained by erasing the last column and row in the original determinant and in the
\Pg{g1-112}{112}minors successively obtained, and $R_{1}$ for the last remaining constituent. Then if $dt$, $d \mu_{1},\ldots d \mu_{n-1}$, and $dv$ all have the value zero, we have by (\Go{g1-e-3-172}{172})
\[R_{n} d \mu_{n} = R_{n+1} d m_{n}, \tag*{\EqT{g1-e-3-174}(174)}\]
that is,
\[\left(\frac{d \mu_{n}}{dm_{n}}\right)_{t, v, \mu_{1},\ldots \mu_{n-1}} = \frac{R_{n+1}}{R_{n}}. \tag*{\EqT{g1-e-3-175}(175)}\]
In like manner we obtain
\[\left.\begin{array}{@{}L@{}}\left(\frac{d \mu_{n-1}}{dm_{n-1}}\right)_{t, v, \mu_{1},\ldots \mu_{n-2}, m_{n}} = \frac{R_{n}}{R_{n-1}}, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-176}(176)}\]
Therefore, the conditions obtained by writing $d$ for $\Delta$ in (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}) are equivalent to this, that the determinant given above with the $n$ minors obtained from it as above mentioned and the last remaining constituent $\frac{d^2 \epsilon}{d \eta^2}$ shall all be positive. Any phase for which this condition is satisfied will be stable, and no phase will be stable for which any of these quantities has a negative value. But the conditions (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}) will remain valid, if we interchange in any way $\eta$, $m_{1},\ldots m_{n}$ (with corresponding interchange of $t$, $\mu_{1},\ldots \mu_{n}$). Hence the order in which we erase successive columns with the corresponding rows in the determinant is immaterial. Therefore none of the minors of the determinant (\Go{g1-e-3-173}{173}) which are formed by erasing corresponding rows and columns, and none of the constituents of the principal diagonal, can be negative for a stable phase.

We will now consider the conditions which characterize the \textit{limits of stability} (i.e., the limits which divide stable from unstable phases) with respect to continuous changes.\footnote{The limits of stability with respect to discontinuous changes are formed by phases which are coexistent with other phases. Some of the properties of such phases have already been considered. See pages~\Go{g1-96}{96}--\Go{g1-100}{100}.} Here, evidently, one of the conditions (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}) must cease to hold true. Therefore, one of the differential coefficients formed by changing $\Delta$ into $d$ in the first members of these conditions must have the value zero. (That it is the numerator and not the denominator in the differential coefficient which vanishes at the limit appears from the consideration that the denominator is in each case the differential of a quantity which is necessarily capable of progressive variation, so long at least as the phase is capable of variation at all under the conditions expressed by the subscript letters.) The same will hold true of the set of differential coefficients obtained from these by interchanging in any way $\eta$, $m_{1},\ldots m_{n}$, and simultaneously interchanging $t$, $\mu_{1},\ldots \mu_{n}$ in the same way. But we may obtain a more definite result than this.

\Pg{g1-113}{113}Let us give to $\eta$ or $t$, to $m_{1}$ or $\mu_{1},\ldots$ to $m_{n-1}$ or $\mu_{n-1},$ and to $v$, the constant values indicated by these letters when accented. Then by (\Go{g1-e-3-165}{165})
\[d \Phi = (\mu_{n} - \mu_{n}') dm_{n}. \tag*{\EqT{g1-e-3-177}(177)}\]
\begin{flalign*}&\text{Now}&& \mu_{n} - \mu_{n}' = \left(\frac{d \mu_{n}}{dm_{n}} \right)' (m_{n} - m'_{n}) &&\tag*{\EqT{g1-e-3-178}(178)}\end{flalign*}
approximately, the differential coefficient being interpreted in accordance with the above assignment of constant values to certain variables, and its value being determined for the phase to which the accented
letters refer. Therefore,
\[d \Phi = \left(\frac{d \mu_{n}}{dm_{n}} \right)' (m_{n} - m'_{n})dm_{n}, \tag*{\EqT{g1-e-3-179}(179)}\]
\begin{flalign*}&\text{and}&& \Phi = \tfrac{1}{2} \left(\frac{d \mu_{n}}{dm_{n}} \right)' (m_{n} - m'_{n})^2. &&\tag*{\EqT{g1-e-3-180}(180)}\end{flalign*}
The quantities neglected in the last equation are evidently of the same order as $(m_{n} - m'_{n})^3$. Now this value of $\Phi$ will of course be different (the differential coefficient having a different meaning) according as we have made $\eta$ or $t$ constant, and according as we have made $m_{1}$ or $\mu_{1}$ constant, etc.; but since, within the limits of stability, the value of $\Phi$, for any constant values of $m_{n}$ and $v$, will be the least when $t$, $p$, $\mu_{1},\ldots \mu_{n-1}$ have the values indicated by accenting these letters, the value of the differential coefficient will be at least as small when we give these variables these constant values, as when we adopt any other of the suppositions mentioned above in regard to the quantities remaining constant. And in all these relations we may interchange in any way $\eta$, $m_{1},\ldots m_{n}$ if we interchange in the same way $t$, $\mu_{1},\ldots \mu_{n}$. It follows that, within the limits of stability, when we choose for any one of the differential coefficients
\[\frac{dt}{d \eta},\,\, \frac{d \mu_{1}}{dm_{1}},\ldots \frac{d \mu_{n}}{dm_{n}} \tag*{\EqT{g1-e-3-181}(181)}\]
the quantities following the sign $d$ in the numerators of the others together with $v$ as those which are to remain constant in differentiation, the value of the differential coefficient as thus determined will be at least as small as when one or more of the constants in differentiation are taken from the denominators, one being still taken from each fraction, and $v$ as before being constant.

Now we have seen that none of these differential coefficients, as determined in any of these ways, can have a negative value within the limit of stability, and that some of them must have the value zero at that limit. Therefore in virtue of the relations just established, one at least of these differential coefficients determined by considering
\Pg{g1-114}{114}constant the quantities occurring in the numerators of the others together with $v$, will have the value zero. But if one such has the value zero, all such will in general have the same value. For if
\[\left( \frac{d \mu_{n}}{dm_{n}} \right)_{t, v, \mu_{1},\ldots \mu_{n-1}}, \tag*{\EqT{g1-e-3-182}(182)}\]
for example, has the value zero, we may change the density of the component $S_{n}$ without altering (if we disregard infinitesimals of higher orders than the first) the temperature or the potentials, and therefore, by (\Go{g1-e-3-98}{98}), without altering the pressure. That is, we may change the phase without altering any of the quantities $t$, $p$, $\mu_{1},\ldots \mu_{n}$. (In other words, the phases adjacent to the limits of stability exhibit
\textit{approximately} the relations characteristic of neutral equilibrium.) Now this change of phase, which changes the density of one of the components, will in general change the density of the others and the density of entropy. Therefore, all the other differential coefficients formed after the analogy of (\Go{g1-e-3-182}{182}), i.e., formed from the fractions in (\Go{g1-e-3-181}{181}) by taking as constants for each the quantities in the numerators of the others together with $v$, will in general have the value zero at the limit of stability. And the relation which characterizes the limit of stability may be expressed, in general, by setting any one of these differential coefficients equal to zero. Such an equation, when the fundamental equation is known, may be reduced to the form of an equation between the independent variables of the fundamental equation.

Again, as the determinant (\Go{g1-e-3-173}{173}) is equal to the product of the differential coefficients obtained by writing $d$ for $\Delta$ in the first members of (\Go{g1-e-3-166}{166})--(\Go{g1-e-3-169}{169}), the equation of the limit of stability may be expressed by setting this determinant equal to zero. The form of the differential equation as thus expressed will not be altered by the interchange of the expressions $\eta$, $m_{1},\ldots m_{n},$ but it will be altered by the substitution of $v$ for any one of these expressions, which will be allowable whenever the quantity for which it is substituted has not the value zero in any of the phases to which the formula is to be applied.

The condition formed by setting the expression (\Go{g1-e-3-182}{182}) equal to zero is evidently equivalent to this, that
\[\left[ \frac{d \mu_{n}}{ d \tfrac{m_{n}}{v} } \right]_{t, \mu_{1},\ldots \mu_{n-1}} = 0, \tag*{\EqT{g1-e-3-183}(183)}\]
that is, that
\[\left[\frac{d \tfrac{m_{n}}{v}}{d \mu_{n}}\right]_{t, \mu_{1},\ldots \mu_{n-1}} = \infty, \tag*{\EqT{g1-e-3-184}(184)}\]
\Pg{g1-115}{115}or by (\Go{g1-e-3-98}{98}), if we regard $t$, $\mu_{1},\ldots \mu_{n}$ as the independent variables,
\[\left(\frac{d^2p}{d \mu_{n}^2} \right) = \infty . \tag*{\EqT{g1-e-3-185}(185)}\]
In like manner we may obtain
\[\frac{d^2 p}{dt^2} = \infty,\quad \frac{d^2p}{d \mu^2_{1}} = \infty ,\quad \ldots \frac{d^2p}{d \mu^2_{n-1}} = \infty. \tag*{\EqT{g1-e-3-186}(186)}\]
Any one of these equations, (\Go{g1-e-3-185}{185}), (\Go{g1-e-3-186}{186}), may be regarded, in general, as the equation of the limit of stability. We may be certain that at every phase at that limit one at least of these equations will hold true.

\SecH{g1-3-s16}{Geometrical Illustrations.}

\SubsH{g1-3-s17}{\textit{Surfaces in which the Composition of the Body represented is Constant.}}

In the second paper of this volume (pp.~\Go{g1-33}{33}--\Go{g1-54}{54}) a method is described of representing the thermodynamic properties of substances of invariable composition by means of surfaces. The volume, entropy, and energy of a constant quantity of a substance are represented by rectangular co-ordinates. This method corresponds to the first kind of fundamental equation described on pages~\Go{g1-85}{85}-\Go{g1-89}{89}. Any other kind of fundamental equation for a substance of invariable composition will suggest an analogous geometrical method. Thus, if we make $m$ constant, the variables in any one of the sets (\Go{g1-e-3-99}{99})--(\Go{g1-e-3-103}{103}) are reduced to three, which may be represented by rectangular co-ordinates. This will, however, afford but four different methods, for, as has already (page~\Go{g1-94}{94}) been observed, the two last sets are essentially equivalent when $n=1$.

The first of the above mentioned methods has certain advantages, especially for the purposes of theoretical discussion, but it may often be more advantageous to select a method in which the properties represented by two of the co-ordinates shall be such as best serve to identify and describe the different states of the substance. This condition is satisfied by temperature and pressure as well, perhaps, as by any other properties. We may represent these by two of the co-ordinates and the potential by the third. (See page~\Go{g1-88}{88}.) It will not be overlooked that there is the closest analogy between these three quantities in respect to their parts in the general theory of equilibrium. (A similar analogy exists between volume, entropy, and energy.) If we give $m$ the constant value unity, the third co-ordinate will also represent $\zeta$, which then becomes equal to $\mu$.

\Pg{g1-116}{116}Comparing the two methods, we observe that in one
\[v=x,\quad \eta = y,\quad \epsilon = z, \tag*{\EqT{g1-e-3-187}(187)}\]
\[p = - \frac{dz}{dx},\quad t = \frac{dz}{dy},\quad \mu = \zeta = z - \frac{dz}{dx}x - \frac{dz}{dy}y; \tag*{\EqT{g1-e-3-188}(188)}\]
and in the other
\[t = x,\quad p = y,\quad \mu = \zeta = z, \tag*{\EqT{g1-e-3-189}(189)}\]
\[\eta = - \frac{dz}{dx},\quad v = \frac{dz}{dy},\quad \epsilon = z - \frac{dz}{dx}x - \frac{dz}{dy}y. \tag*{\EqT{g1-e-3-190}(190)}\]
Now $\frac{dz}{dx}$ and $\frac{dz}{dy}$ are evidently determined by the inclination of the tangent plane, and $z - \frac{dz}{dx}x - \frac{dz}{dy}y$ is the segment which it cuts off on the axis of $Z$. The two methods, therefore, have this reciprocal relation, that the quantities represented in one by the position of a point in a surface are represented in the other by the position of a tangent plane.

The surfaces defined by equations (\Go{g1-e-3-187}{187}) and (\Go{g1-e-3-189}{189}) may be distinguished as the $v\text{-}\eta\text{-}\epsilon$ surface, and the $t\text{-}p\text{-}\zeta$ surface, of the substance to which they relate.

In the $t\text{-}p\text{-}\zeta$ surface a line in which one part of the surface cuts another represents a series of pairs of coexistent states. A point through which pass three different parts of the surface represents a triad of coexistent states. Through such a point will evidently pass the three lines formed by the intersection of these sheets taken two by two. The perpendicular projection of these lines upon the $p\text{-}t$ plane will give the curves which have recently been discussed by Professor J. Thomson.\footnote{See the \textit{Reports of the British Association} for 1871 and 1872; and \textit{Philosophical Magazine}, vol.~xlvii. (1874), p.~447.} These curves divide the space about the projection of the triple point into six parts which may be distinguished as follows: Let $\zeta^{(V)}$, $\zeta^{(L)}$, $\zeta^{(S)}$ denote the three ordinates determined for the same values of $p$ and $t$ by the three sheets passing through the triple point, then in one of the six spaces
\[\zeta^{(V)} < \zeta^{(L)} < \zeta^{(S)}, \tag*{\EqT{g1-e-3-191}(191)}\]
in the next space, separated from the former by the line for which $\zeta^{(L)} = \zeta^{(S)},$
\[\zeta^{(V)} < \zeta^{(S)} < \zeta^{(L)}, \tag*{\EqT{g1-e-3-192}(192)}\]
in the third space, separated from the last by the line for which $\zeta^{(V)} = \zeta^{(S)},$
\[\zeta^{(S)} < \zeta^{(V)} < \zeta^{(L)}, \tag*{\EqT{g1-e-3-193}(193)}\]
\begin{flalign*}&\text{in the fourth}&& \zeta^{(S)} < \zeta^{(L)} < \zeta^{(V)}, &&\tag*{\EqT{g1-e-3-194}(194)}\end{flalign*}
\begin{flalign*}&\text{in the fifth}&& \zeta^{(L)} < \zeta^{(S)} < \zeta^{(V)}, &&\tag*{\EqT{g1-e-3-195}(195)}\end{flalign*}
\begin{flalign*}&\text{in the sixth}&& \zeta^{(L)} < \zeta^{(V)} < \zeta^{(S)}. &&\tag*{\EqT{g1-e-3-196}(196)}\end{flalign*}
\Pg{g1-117}{117}The sheet which gives the least values of $\zeta$ is in each case that which represents the stable states of the substance. From this it is evident that in passing around the projection of the triple point we pass through lines representing alternately coexistent stable and coexistent unstable states. But the states represented by the intermediate values of $\zeta$ may be called stable \textit{relatively} to the states represented by the highest. The differences $\zeta^{(L)} - \zeta^{(V)},$ etc. represent the amount
of work obtained in bringing the substance by a reversible process from one to the other of the states to which these quantities relate, in a medium having the temperature and pressure common to the two states. To illustrate such a process, we may suppose a plane perpendicular to the axis of temperature to pass through the points representing the two states. This will in general cut the double line formed by the two sheets to which the symbols $(L)$ and $(V)$ refer. The intersections of the plane with the two sheets will connect the double point thus determined with the points representing the initial and final states of the process, and thus form a \textit{reversible path} for the body between those states.

The geometrical relations which indicate the stability of any state may be easily obtained by applying the principles stated on pp.~\Go{g1-100}{100} ff. to the case in which there is but a single component. The expression (\Go{g1-e-3-133}{133}) as a test of stability will reduce to
\[\epsilon - t' \eta + p'v - \mu ' m, \tag*{\EqT{g1-e-3-197}(197)}\]
the accented letters referring to the state of which the stability is in question, and the unaccented letters to any other state. If we consider the quantity of matter in each state to be unity, this expression may be reduced by equations (\Go{g1-e-3-91}{91}) and (\Go{g1-e-3-96}{96}) to the form
\[\zeta - \zeta ' + (t - t')\eta - (p-p')v, \tag*{\EqT{g1-e-3-198}(198)}\]
which evidently denotes the distance of the point $(t', p', \zeta ')$ below the tangent plane for the point $(t, p, \zeta)$, measured parallel to the axis of $\zeta$. Hence if the tangent plane for every other state passes above the point representing any given state, the latter will be stable. If any of the tangent planes pass below the point representing the given state, that state will be unstable. Yet it is not always necessary to consider these tangent planes. For, as has been observed on page~\Go{g1-103}{103}, we may assume that (in the case of any real substance) there will be at least one not unstable state for any given temperature and pressure, except when the latter is negative. Therefore the state represented by a point in the surface on the positive side of the plane $p = 0$ will be unstable only when there is a point in the surface for which $t$ and $p$ have the same values and $\zeta$ a less value. It follows from what has been stated, that where the surface is doubly convex
\Pg{g1-118}{118}upwards (in the direction in which $\zeta$ is measured) the states represented will be stable in respect to adjacent states. This also appears directly from (\Go{g1-e-3-162}{162}). But where the surface is concave upwards in either of its principal curvatures the states represented will be unstable in respect to adjacent states.

When the number of component substances is greater than unity, it is not possible to represent the fundamental equation by a single surface. We have therefore to consider how it may be represented by an infinite number of surfaces. A natural extension of either of the methods already described will give us a series of surfaces in which every one is the $v\text{-}\eta\text{-}\epsilon$ surface, or every one the $t\text{-}p\text{-}\zeta$ surface for a body of constant composition, the proportion of the components varying as we pass from one surface to another. But for a simultaneous view of the properties which are exhibited by compounds of two or three components without change of temperature or pressure, we may more advantageously make one or both of the quantities $t$ or $p$ constant in each surface.

\SubsH{g1-3-s18}{\textit{Surfaces and Curves in which the Composition of the Body represented is Variable and its Temperature and Pressure are Constant.}}

When there are three components, the position of a point in the $X\text{-}Y$ plane may indicate the composition of a body most simply, perhaps, as follows. The body is supposed to be composed of the quantities $m_{1}$, $m_{2}$, $m_{3}$ of the substances $S_{1}$, $S_{2}$, $S_{3}$, the value of $m_{1} + m_{2} + m_{3}$ being unity. Let $P_{1}$, $P_{2}$, $P_{3}$ be any three points in the plane, which are not in the same straight line. If we suppose masses equal to $m_{1}$, $m_{2}$, $m_{3}$ to be placed at these three points, the center of gravity of these masses will determine a point which will indicate the value of these quantities. If the triangle is equiangular and has the height unity, the distances of the point from the three sides will be equal numerically to $m_{1}$, $m_{2}$, $m_{3}$. Now if for every possible phase of the components, of a given temperature and pressure, we lay off from the point in the $X\text{-}Y$ plane which represents the composition of the phase a distance measured parallel to the axis of $Z$ and representing the value of $\zeta$ (when $m_{1} + m_{2} + m_{3} =1$), the points thus
determined will form a surface, which may be designated us the $m_{1}\text{-}m_{2}\text{-}m_{3}\text{-}\zeta$ surface of the substances considered, or simply as their $m\text{-}\zeta$ surface, for the given temperature and pressure. In like manner, when there are but two component substances, we may obtain a curve, which we will suppose in the $X\text{-}Z$ plane. The coordinate $y$ may then represent temperature or pressure. But we will limit ourselves to the consideration of the properties of the $m\text{-} \zeta$ surface
\Pg{g1-119}{119}for $n=3,$ or the $m\text{-}\zeta$ curve for $n=2$, regarded as a surface, or curve, which varies with the temperature and pressure.

As by (\Go{g1-e-3-96}{96}) and (\Go{g1-e-3-92}{92})
\[\zeta = \mu_{1}m_{1} + \mu_{2}m_{2} + \mu_{3}m_{3},\]
and (for constant temperature and pressure)
\[d \zeta = \mu_{1}dm_{1} + \mu_{2}dm_{2} + \mu_{3}dm_{3},\]
if we imagine a tangent plane for the point to which these letters relate, and denote by $\zeta'$ the ordinate for any point in the plane, and by $m'_{1}$, $m'_{2}$, $m'_{3}$, the distances of the foot of this ordinate from the three sides of the triangle $P_{1}P_{2}P_{3}$, we may easily obtain
\[\zeta '= \mu_{1}m'_{1} + \mu_{2}m'_{2} + \mu_{3}m'_{3}, \tag*{\EqT{g1-e-3-199}(199)}\]
which we may regard as the equation of the tangent plane. Therefore the ordinates for this plane at $P_{1}$, $P_{2},$ and $P_{3}$ are equal respectively to the potentials $\mu_{1}$, $\mu_{2}$, $\mu_{3}$. And in general, the ordinate for any point in the tangent plane is equal to the potential (in the phase represented by the point of contact) for a substance of which the composition is indicated by the position of the ordinate. (See page~\Go{g1-93}{93}.) Among the bodies which may be formed of $S_{1}$, $S_{2},$ and $S_{3},$ there may be some which are incapable of variation in composition, or which are capable only of a single kind of variation. These will be represented by single points and curves in vertical planes. Of the tangent plane to one of these curves only a single line will be fixed, which will determine a series of potentials of which only two will be independent. The phase represented by a separate point will determine only a single potential, viz., the potential for the substance of the body itself, which will be equal to $\zeta$.

The points representing a set of coexistent phases have in general a common tangent plane. But when one of these points is situated on the edge where a sheet of the surface terminates, it is sufficient if the plane is tangent to the edge and passes below the surface. Or, when the point is at the end of a separate line belonging to the surface, or at an angle in the edge of a sheet, it is sufficient if the plane pass through the point and below the line or sheet. If no part of the surface lies below the tangent plane, the points where it meets the plane will represent a stable (or at least not unstable) set of coexistent phases.

The surface which we have considered represents the relation between $\zeta$ and $m_{1}$, $m_{2}$, $m_{3}$ for homogeneous bodies when $t$ and $p$ have any constant values and $m_{1} + m_{2} + m_{3} = 1$. It will often be useful to consider the surface which represents the relation between the same variables for bodies which consist of parts in different but coexistent phases. We may suppose that these are stable, at least in
\Pg{g1-120}{120}regard to adjacent phases, as otherwise the case would be devoid of interest. The point which represents the state of the composite body will evidently be at the center of gravity of masses equal to the parts of the body placed at the points representing the phases of these parts. Hence from the surface representing the properties of homogeneous bodies, which may be called the primitive surface, we may easily construct the surface representing the properties of bodies which are in equilibrium but not homogeneous. This may be called the secondary or derived surface. It will consist, in general, of various portions or sheets. The sheets which represent a combination of two phases may be formed by rolling a double tangent plane upon the primitive surface; the part of the envelop of its successive positions which lies between the curves traced by the points of contact will belong to the derived surface. When the primitive surface has a triple tangent plane or one of higher order, the triangle in the tangent plane formed by joining the points of contact, or the smallest polygon without re-entrant angles which includes all the points of contact, will belong to the derived surface, and will represent masses consisting in general of three or more phases.

Of the whole thermodynamic surface as thus constructed for any temperature and any positive pressure, that part is especially important which gives the least value of $\zeta$ for any given values of $m_{1}$, $m_{2}$, $m_{3}$. The state of a mass represented by a point in this part of the surface is one in which no dissipation of energy would be possible if the mass were enclosed in a rigid envelop impermeable both to matter and to heat; and the state of any mass composed of $S_{1}$, $S_{2}$, $S_{3}$ in any proportions, in which the dissipation of energy has been completed, so far as internal processes are concerned (i.e., under the limitations imposed by such an envelop as above supposed), would be represented by a point in the part which we are considering of the $m\text{-}\zeta$ surface for the temperature and pressure of the mass. We may therefore briefly distinguish this part of the surface as the \textit{surface of dissipated energy}. It is evident that it forms a continuous sheet, the projection of which upon the $X\text{-} Y$ plane coincides with the triangle $P_{1}P_{2}P_{3}$, (except when the pressure for which the $m\! -\!\zeta$ surface is constructed is negative, in which case there is no surface of dissipated energy), that it nowhere has any convexity upward, and that the states which it represents are in no case unstable.

The general properties of the $m\! -\!\zeta$ lines for two component substances are so similar as not to require separate consideration.
We now proceed to illustrate the use of both the surfaces and the lines by the discussion of several particular cases.

Three coexistent phases of two component substances may be represented by the points $A$, $B,$ and $C$, in figure~\Go{fig-g1-iii-fig01}{1}, in which $\zeta$ is
\Pg{g1-121}{121}measured toward the top of the page from $P_{1}P_{2}$, $m_{1}$ toward the left from $P_{2}Q_{2},$ and $m_{2}$ toward the right from $P_{1}Q_{1}.$ It is supposed that $P_{1}P_{2} = 1.$ Portions of the curves to which these points belong are seen in the figure, and will be denoted by the symbols $(A)$, $(B)$, $(C).$ We may, for convenience, speak of these as separate curves, without implying anything in regard to their possible continuity in parts of the diagram remote from their common tangent $AC$. The \textit{line of dissipated energy} includes the straight line $AC$ and portions of the primitive curves $(A)$ and $(C)$. Let us first consider how the diagram will be altered, if the temperature is varied while the pressure remains constant. If the temperature receives the increment $dt$, an ordinate of which the position is fixed will receive the increment $\left(\frac{d \zeta}{dt} \right)_{p, m} dt,$ or $-\eta dt.$ (The reader will easily convince himself that this is true of the ordinates for the secondary line $AC$, as well as of the ordinates for the primitive curves.) Now if we denote by $\eta '$ the entropy of the phase represented by the point $B$ considered as belonging to the curve $(B)$, and by $\eta ''$ the entropy of the composite state of the same matter represented by the point $B$ considered as belonging to the tangent to the curves $(A)$ and $(C)$, $t(\eta ' - \eta '')$ will denote the heat yielded by a unit of matter in passing from the first to the second of these states. If this quantity is positive, an elevation of temperature will evidently cause a part of the curve $(B)$ to protrude below the tangent to $(A)$ and $(C)$, which will no longer form a part of the line of dissipated energy. This line will then include portions of the three curves $(A)$, $(B),$ and $(C),$ and of the tangents to $(A)$ and $(B)$ and to $(B)$ and $(C)$. On the other hand, a lowering of the temperature will cause the curve $(B)$ to lie entirely above the tangent to $(A)$ and $(C)$, so that all the phases of the sort represented by $(B)$ will be unstable. If $t(\eta ' - \eta '')$ is negative, these effects will be produced by the opposite changes of temperature.

\FigOne{g1-iii-fig01}{0.383}{Fig. 1.}

The effect of a change of pressure while the temperature remains constant may be found in a manner entirely analogous. The variation of any ordinate will be $\left(\frac{d \zeta}{dp} \right)_{t, m} dp$ or $vdp$. Therefore, if the volume of the homogeneous phase represented by the point $B$ is greater than the volume of the same matter divided between the phases represented by $A$ and $C$, an increase of pressure will give a diagram indicating that all phases of the sort represented by curve
\Pg{g1-122}{122}$(B)$ are unstable, and a decrease of pressure will give a diagram indicating two stable pairs of coexistent phases, in each of which one of the phases is of the sort represented by the curve $(B)$. When the relation of the volumes is the reverse of that supposed, these results will be produced by the opposite changes of pressure.

When we have four coexistent phases of three component substances, there are two cases which must be distinguished. In the first, one of the points of contact of the primitive surface with the quadruple tangent plane lies within the triangle formed by joining the other three; in the second, the four points may be joined so as to form a quadrilateral without re-entrant angles. Figure~\Go{fig-g1-iii-fig02}{2} represents the projection upon the $X\text{-} Y$ plane (in which $m_{1}$, $m_{2}$, $m_{3}$ are measured) of a part of the surface of dissipated energy, when one of the points of contact $D$ falls within the triangle formed by the other three $A$, $B$, $C.$ This surface includes the triangle $ABC$ in the quadruple tangent plane, portions of the three sheets of the primitive surface which touch the triangle at its vertices, $EAF$, $GBH$, $ICK,$ and portions of the three developable surfaces formed by a tangent plane rolling upon each pair of these sheets. These developable surfaces are represented in the figure by ruled surfaces, the lines indicating the direction of their rectilinear elements. A point within the triangle $ABC$ represents a mass of which the matter is divided, in general, between three or four different phases, in a manner not entirely determined by the position of a point. (The quantities of matter in these phases are such that if placed at the corresponding points, $A$, $B$, $C$, $D,$ their center of gravity would be at the point representing the total mass.) Such a mass, if exposed to constant temperature and pressure, would be in neutral equilibrium. A point in the developable surfaces represents a mass of which the matter is divided between two coexisting phases, which are represented by the extremities of the line in the figure passing through that point. A point in the primitive surface represents of course a homogeneous mass.

To determine the effect of a change of temperature without change of pressure upon the general features of the surface of dissipated energy, we must know whether heat is absorbed or yielded by a mass in passing from the phase represented by the point $D$ \textit{in the primitive surface} to the composite state consisting of the phases $A$, $B,$ and $C$ which is represented by the same point. If the first is the case, an increase of temperature will cause the sheet $(D)$ (i.e., the sheet of the primitive surface to which the point $D$ belongs) to separate from the plane tangent to the three other sheets, so as to be situated entirely above it, and a decrease of temperature, will cause a part of the sheet $(D)$ to protrude through the plane tangent to
\Pg{g1-123}{123}the other sheets. These effects will be produced by the opposite changes of temperature, when heat is yielded by a mass passing from the homogeneous to the composite state above mentioned.

In like manner, to determine the effect of a variation of pressure without change of temperature, we must know whether the volume for the homogeneous phase represented by $D$ is greater or less than the volume of the same matter divided between the phases $A$, $B,$ and $C$. If the homogeneous phase has the greater volume, an increase of pressure will cause the sheet $(D)$ to separate from the plane tangent to the other sheets, and a diminution of pressure will cause a part of the sheet $(D)$ to protrude below that tangent plane. And these effects will be produced by the opposite changes of pressure, if the homogeneous phase has the less volume. All this appears from precisely the same considerations which were used in the analogous case for two component substances.

\FigRow{\FigIn{g1-iii-fig02}{0.399}{Fig.~\Go{fig-g1-iii-fig02}{2}.}\FigIn{g1-iii-fig03}{0.433}{Fig.~\Go{fig-g1-iii-fig03}{3}.}}

Now when the sheet $(D)$ rises above the plane tangent to the other sheets, the general features of the surface of dissipated energy are not altered, except by the disappearance of the point $D$. But when the sheet $(D)$ protrudes below the plane tangent to the other sheets, the surface of dissipated energy will take the form indicated in figure~\Go{fig-g1-iii-fig03}{3}. It will include portions of the four sheets of the primitive surface, portions of the six developable surfaces formed by a double tangent plane rolling upon these sheets taken two by two, and portions of three triple tangent planes for these sheets taken by threes, the sheet $(D)$ being always one of the three.

But when the points of contact with the quadruple tangent plane which represent the four coexistent phases can be joined so as to
\Pg{g1-124}{124}form a quadrilateral $ABCD$ (fig.~\Go{fig-g1-iii-fig04}{4}) without re-entrant angles, the surface of dissipated energy will include this plane quadrilateral, portions of the four sheets of the primitive surface which are tangent to it, and portions of the four developable surfaces formed by double tangent planes rolling upon the four pairs of these sheets which correspond to the four sides of the quadrilateral. To determine the general effect of a variation of temperature upon the surface of dissipated energy, let us consider the composite states represented by the point $I$ at the intersection of the diagonals of the quadrilateral. Among these states (which all relate to the same kind and quantity of matter) there is one which is composed of the phases $A$ and $C,$ and another which is composed of the phases $B$ and $D.$ Now if the entropy of the first of these states is greater than that of the second (i.e., if heat is given out by a body in passing from the first to the second state at constant temperature and pressure), which we may suppose without loss of generality, an elevation of temperature while the pressure remains constant will cause the triple tangent planes to $(B)$, $(D),$ and $(A),$ and to $(B)$, $(D),$ and $(C),$ to rise above the triple tangent planes to $(A)$, $(C),$ and $(B),$ and to $(A)$, $(C),$ and $(D),$ in the vicinity of the point $I$. The surface of dissipated energy will therefore take the form indicated in figure~\Go{fig-g1-iii-fig05}{5}, in which there are two plane triangles and five developable surfaces besides portions of the four primitive sheets. A diminution of temperature will give a different but entirely analogous form to the surface of dissipated energy. The quadrilateral $ABCD$ will in this case break into two triangles along the diameter BD. The effects produced by variation of the pressure while the temperature remains constant will of course be similar to those described. By considering the difference of volume instead of the difference of entropy of the two states represented by the point $I$ in the quadruple tangent plane, we may distinguish between the effects of increase and diminution of pressure.

\FigRow{\FigIn{g1-iii-fig04}{0.39}{Fig.~\Go{fig-g1-iii-fig04}{4}.}\FigIn{g1-iii-fig05}{0.403}{Fig.~\Go{fig-g1-iii-fig05}{5}.}}

It should be observed that the points of contact of the quadruple
\Pg{g1-125}{125}tangent plane with the primitive surface may be at isolated points or curves belonging to the latter. So also, in the case of two component substances, the points of contact of the triple tangent line may be at isolated points belonging to the primitive curve. Such cases need not be separately treated, as the necessary modifications in the preceding statements, when applied to such cases, are quite evident. And in the remaining discussion of this geometrical method, it will generally be left to the reader to make the necessary limitations or modifications in analogous cases.

The necessary condition in regard to simultaneous variations of temperature and pressure, in order that four coexistent phases of three components, or three coexistent phases of two components, shall remain possible, has already been deduced by purely analytical processes. (See equation (\Go{g1-e-3-129}{129}).)

\FigOne{g1-iii-fig06}{0.259}{Fig. 6.}

We will next consider the case of two coexistent phases of identical composition, and first, when the number of components is two. The coexistent phases, if each is variable in composition, will be represented by the point of contact of two curves. One of the curves will in general lie above the other except at the point of contact; therefore, when the temperature and pressure remain constant, one phase cannot be varied in composition without becoming unstable, while the other phase will be stable if the proportion of either component is increased. By varying the temperature or pressure, we may cause the upper curve to protrude below the other, or to rise (relatively) entirely above it. (By comparing the volumes or the entropies of the two coexistent phases, we may easily determine which result would be produced by an increase of temperature or of pressure.) Hence, the temperatures and pressures for which two coexistent phases have the same composition form the limit to the temperatures and pressures for which such coexistent phases are possible. It will be observed that as we pass
this limit of temperature and pressure, the pair of coexistent phases does not simply become unstable, like pairs and triads of coexistent phases which we have considered before, but there ceases to be any such pair of coexistent phases. The same result has already been obtained analytically on page~\Go{g1-99}{99}. But on that side of the limit on which the coexistent phases are possible, there will be two pairs of coexistent phases for the same values of $t$ and $p$, as seen in figure~\Go{fig-g1-iii-fig06}{6}. If the curve $AA'$ represents vapor, and the curve $BB'$ liquid, a liquid (represented by) $B$ may exist in contact with a vapor $A$, and (at the same temperature and pressure) a liquid $B'$ in contact with a vapor $A'$. If we compare
\Pg{g1-126}{126}these phases in respect to their composition, we see that in one case the vapor is richer than the liquid in a certain component, and in the other case poorer. Therefore, if these liquids are made to boil, the effect on their composition will be opposite. If the boiling is continued under constant pressure, the temperature will rise as the liquids approach each other in composition, and the curve $BB'$ will rise \textit{relatively} to the curve $AA'$, until the curves are tangent to each other, when the two liquids become identical in nature, as also the vapors which they yield. In composition, and in the value of $\zeta$ per unit of mass, the vapor will then agree with the liquid. But if the curve $BB'$ (which has the greater curvature) represents vapor, and $AA'$ represents liquid, the effect of boiling will make the liquids $A$ and $A'$ differ more in composition. In this case, the relations indicated in the figure will hold for a temperature higher than that for which (with the same pressure) the curves are tangent to one another.

When two coexistent phases of three component substances have the same composition, they are represented by the point of contact of two sheets of the primitive surface. If these sheets do not intersect at the point of contact, the case is very similar to that which we have just considered. The upper sheet except at the point of contact represents unstable phases. If the temperature or pressure are so varied that a part of the upper sheet protrudes through the lower, the points of contact of a double tangent plane rolling upon the two sheets will describe a closed curve on each, and the surface of dissipated energy will include a portion of each sheet of the primitive surface united by a ring-shaped developable surface.

If the sheet having the greater curvatures represents liquid, and the other sheet vapor, the boiling temperature for any given pressure will be a maximum, and the pressure of saturated vapor for any given temperature will be a minimum, when the coexistent liquid and vapor have the same composition.

\FigOne{g1-iii-fig07}{0.302}{Fig. 7.}

But if the two sheets, constructed for the temperature and pressure of the coexistent phases which have the same composition, intersect at the point of contact, the whole primitive surface as seen from below will in general present four re-entrant furrows, radiating from the point of contact, for each of which a developable surface may be formed by a rolling double tangent plane. The different parts of the surface of dissipated energy in the vicinity of the point of contact are represented in figure~\Go{fig-g1-iii-fig07}{7}. $ATB$, $ETF$ are parts of one sheet of the primitive surface, and $CTD$, $GTH$ are parts of the other. These are united by the developable surfaces $BTC,$
\Pg{g1-127}{127}$DTE$, $FTG$, $HTA.$ Now we may make either sheet of the primitive surface sink relatively to the other by the proper variation of temperature or pressure. If the sheet to which $ATB$, $ETF$ belong is that which sinks relatively, these parts of the surface of dissipated energy will be merged in one, as well as the developable surfaces $BTC$, $DTE,$ and also $FTG$, $HTA.$ (The lines $CTD$, $BTE$, $ATF$, $HTG$ will separate from one another at $T$, each forming a continuous curve.) But if the sheet of the primitive surface which sinks relatively is that to which $CTD$ and $GTH$ belong, then these parts will be merged in one in the surface of dissipated energy, as will be the developable surfaces $BTC$, $ATH,$ and also $DTE$, $FTG.$

It is evident that this is not a case of maximum or minimum temperature for coexistent phases under constant pressure, or of maximum or minimum pressure for coexistent phases at constant temperature.

\FigOne{g1-iii-fig08}{0.444}{Fig. 8.}

Another case of interest is when the composition of one of three coexistent phases is such as can be produced by combining the other two. In this case, the primitive surface must touch the same plane in three points in the same straight line. Let us distinguish the parts of the primitive surface to which these points belong as the sheets $(A)$, $(B),$ and $(C)$, $(C)$ denoting that which is intermediate in position. The sheet $(C)$ is evidently tangent to the developable surface formed upon $(A)$ and $(B).$ It may or it may not intersect it at the point of contact. If it does not, it must lie above the developable surface (unless it represents states which are unstable in regard to continuous changes), and the surface of dissipated energy will include parts of the primitive sheets $(A)$ and $(B),$ the developable surface joining them, and the single point of the sheet $(C)$ in which it meets this developable surface. Now, if the temperature or pressure is varied so as to make the sheet $(C)$ rise above the developable surface formed on the sheets $(A)$ and $(B),$ the surface of dissipated energy will be altered in its general features only by the removal of the single point of the sheet $(C).$ But if the temperature or pressure is altered so as to make a part of the sheet $(C)$ protrude through the developable surface formed on $(A)$ and $(B),$ the surface of dissipated energy will have the form indicated in figure~\Go{fig-g1-iii-fig08}{8}. It will include two plane triangles $ABC$ and $A'B'C',$ a part of each of the sheets $(A)$ and $(B),$ represented in the figure by the spaces on the left of the line $aAA'a'$ and on the right of the line $bBB'b',$ a small part $CC'$ of the sheet $(C)$, and developable surfaces formed upon these sheets taken by pairs $ACC'A'$, $BCC'B',$
\Pg{g1-128}{128}$aABb$, $a'A'B'b',$ the last two being different portions of the same developable surface.

\FigOne{g1-iii-fig09}{0.454}{Fig. 9.}

But if, when the primitive surface is constructed for such a temperature and pressure that it has three points of contact with the same plane in the same straight line, the sheet $(C)$ (which has the middle position) at its point of contact with the triple tangent plane intersects the developable surface formed upon the other sheets $(A)$ and $(B)$, the surface of dissipated energy will not include this developable surface, but will consist of portions of the three primitive sheets with two developable surfaces formed on $(A)$ and $(C)$ and on $(B)$ and $(C).$ These developable surfaces meet one another at the point of contact of $(C)$ with the triple tangent plane, dividing the portion of this sheet which belongs to the surface of dissipated energy into two parts. If now the temperature or pressure are varied so as to make the sheet $(C)$ sink relatively to the developable surface formed on $(A)$ and $(B),$ the only alteration in the general features of the surface of dissipated energy will be that the developable surfaces formed on $(A)$ and $(C)$ and on $(B)$ and $(C)$ will separate from one another, and the two parts of the sheet $(C)$ will be merged in one. But a contrary variation of temperature or pressure will give a surface of dissipated energy such as is represented in figure~(\Go{fig-g1-iii-fig09}{9}), containing two plane triangles $ABC$, $A'B'C'$ belonging to triple tangent planes, a portion of the sheet $(A)$ on the left of the line $aAA'a'$, a portion of the sheet $(B)$ on the right of the line $bBB'b'$, two separate portions $cC\gamma$ and $c'C'\gamma'$ of the sheet $(C)$, two separate portions $aACc$ and $a'A'C'c'$ of the developable surface formed on $(A)$ and $(C)$, two separate portions $bBC \gamma$ and $b'B'C' \gamma '$ of the developable surface formed on $(B)$ and $(C)$, and the portion $A'ABB'$ of the developable surface formed on $(A)$ and $(B)$.

From these geometrical relations it appears that (in general) the temperature of three coexistent phases is a maximum or minimum for constant pressure, and the pressure of three coexistent phases a maximum or minimum for constant temperature, when the composition of the three coexistent phases is such that one can be formed by combining the other two. This result has been obtained analytically on page~\Go{g1-99}{99}.

The preceding examples are amply sufficient to illustrate the use of the $m\text{-} \zeta$ surfaces and curves. The physical properties indicated by the nature of the surface of dissipated energy have been only occasionally mentioned, as they are often far more distinctly indicated by the
\Pg{g1-129}{129}diagrams than they could be in words. It will be observed that a knowledge of the lines which divide the various different portions of the surface of dissipated energy and of the direction of the rectilinear elements of the developable surfaces, as \textit{projected upon the $X-Y$ plane}, without a knowledge of the form of the $m- \zeta$ surface in space, is sufficient for the determination (in respect to the quantity and composition of the resulting masses) of the combinations and separations of the substances, and of the changes in their states of aggregation, which take place when the substances are exposed to the temperature and pressure to which the projected lines relate, except so far as such transformations are prevented by passive resistances to change.

\SecH{g1-3-s19}{Critical Phases.}

It has been ascertained by experiment that the variations of two coexistent states of the same substance are in some cases limited in one direction by a terminal state at which the distinction of the coexistent states vanishes.\footnote{See Dr. Andrews ``On the continuity of the gaseous and liquid states of matter.'' \textit{Phil. Trans.,} vol.~159, p.~575.} This state has been called the \textit{critical state}. Analogous properties may doubtless be exhibited by compounds of variable composition without change of temperature or pressure. For if, at any given temperature and pressure, two liquids are capable of forming a stable mixture in any ratio $m_{1}:m_{2}$ less than $a$, and in any greater than $b$, $a$ and $b$ being the values of that ratio for two coexistent phases, while either can form a stable mixture with a third liquid in all proportions, and any small quantities of the first and second can unite at once with a great quantity of the third to form a stable mixture, it may easily be seen that two coexistent mixtures of the three liquids may be varied in composition, the temperature and pressure remaining the same, from initial phases in each of which the quantity of the third liquid is nothing, to a terminal phase in which the distinction of the two phases vanishes.

In general, we may define a \textit{critical phase} as one at which the distinction between coexistent phases vanishes. We may suppose the coexistent phases to be stable in respect to continuous changes, for although relations in some respects analogous might be imagined to hold true in regard to phases which are unstable in respect to continuous changes, the discussion of such cases would be devoid of interest. But if the coexistent phases and the critical phase are unstable only in respect to the possible formation of phases entirely different from the critical and adjacent phases, the liability to such changes will in no respect affect the relations between the critical and adjacent phases, and need not be considered in a theoretical discussion
\Pg{g1-130}{130}of these relations, although it may prevent an experimental realization of the phases considered. For the sake of brevity, in the following discussion, phases in the vicinity of the critical phase will generally be called stable, if they are unstable only in respect to the formation of phases entirely different from any in the vicinity of the critical phase.

Let us first consider the number of independent variations of which a critical phase (while remaining such) is capable. If we denote by $n$ the number of independently variable components, a pair of coexistent phases will be capable of $n$ independent variations, which may be expressed by the variations of $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}.$ If we limit these variations by giving to $n-1$ of the quantities the constant values which they have for a certain critical phase, we obtain a linear\footnote{This term is used to characterize a series having a \textit{single} degree of extension.} series of pairs of coexistent phases terminated by the critical phase. If we now vary infinitesimally the values of these $n-1$ quantities, we shall have for the new set of values considered constant a new linear series of pairs of coexistent phases. Now for every pair of phases in the first series, there must be pairs of phases in the second series differing infinitely little from the pair in the first, and \textit{vice versa}, therefore the second series of coexistent phases must be terminated by a critical phase which differs, but differs infinitely little, from the first. We see, therefore, that if we vary arbitrarily the values of any $n-1$ of the quantities, $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n},$ as determined by a critical phase, we obtain one and only one critical phase for each set of varied values; i.e., a critical phase is capable of $n-1$ independent variations.

The quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ have the same values in two coexistent phases, but the ratios of the quantities $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$ are in general different in the two phases. Or, if for convenience we compare equal volumes of the two phases (which involves no loss of generality), the quantities $\eta$, $m_{1}$, $m_{2},\ldots m_{n}$ will in general have different values in two coexistent phases. Applying this to coexistent phases indefinitely near to a critical phase, we see that in the immediate vicinity of a critical phase, if the values of $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ are regarded as constant (as well as $v$), the variations of either of the others will be infinitely small compared with the variations of the quantities $\eta$, $m_{1}$, $m_{2},\ldots m_{n}.$ This condition, which we may write in the form
\[\left(\frac{d \mu_{n}}{dm_{n}} \right)_{t, v, \mu_{1},\ldots \mu_{n-1}} = 0, \tag*{\EqT{g1-e-3-200}(200)}\]
characterizes, as we have seen on page~\Go{g1-114}{114}, the limits which divide stable from unstable phases in respect to continuous changes.

In fact, if we give to the quantities $t$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n-1}$ constant values
\Pg{g1-131}{131}determined by a pair of coexistent phases, and to $\frac{m_{n}}{v}$ a series of values increasing from the less to the greater of the values which it has in these coexistent phases, we determine a linear series of phases connecting the coexistent phases, in some part of which $\mu_{n}$---since it has the same value in the two coexistent phases, but not a uniform value throughout the series (for if it had, which is theoretically improbable, all these phases would be coexistent)---must be a decreasing function of $\frac{m_{n}}{v},$ or of $m_{n},$ if $v$ also is supposed constant. Therefore, the series must contain phases which are unstable in respect to continuous changes. (See page~\Go{g1-111}{111}.) And as such a pair of coexistent phases may be taken indefinitely near to any critical phase, the unstable phases (with respect to continuous changes) must approach indefinitely near to this phase.

Critical phases have similar properties with reference to stability as determined with regard to discontinuous changes. For as every stable phase which has a coexistent phase lies upon the limit which separates stable from unstable phases, the same must be true of any stable critical phase. (The same may be said of critical phases which are unstable in regard to discontinuous changes, if we leave out of account the liability to the particular kind of discontinuous change in respect to which the critical phase is unstable.)

The linear series of phases determined by giving to $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ the constant values which they have in any pair of coexistent phases consists of unstable phases in the part between the coexistent phases, but in the part beyond these phases in either direction it consists of stable phases. Hence, if a critical phase is varied in such a manner that $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ remain constant, it will remain stable in respect both to continuous and to discontinuous changes. Therefore $\mu_{n}$ is an increasing function of $m_{n}$ when $t$, $v$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n-1}$ have constant values determined by any critical phase. But as equation (\Go{g1-e-3-200}{200}) holds true at the critical phase, the following conditions must also hold true at that phase:---
\[\left(\frac{d^2 \mu_{n}}{dm^2_{n}} \right)_{t, v, \mu_{1},\ldots \mu_{n-1}} = 0, \tag*{\EqT{g1-e-3-201}(201)}\]
\[\left(\frac{d^3 \mu_{n}}{dm^3_{n}} \right)_{t, v, \mu_{1},\ldots \mu_{n-1}} \geqq 0. \tag*{\EqT{g1-e-3-202}(202)}\]
If the sign of equality holds in the last condition, additional conditions, concerning the differential coefficients of higher orders, must be satisfied.

Equations (\Go{g1-e-3-200}{200}) and (\Go{g1-e-3-201}{201}) may in general be called the equations of critical phases. It is evident that there are only two independent equations of this character, as a critical phase is capable of $n-1$ independent variations.

\Pg{g1-132}{132}We are not, however, absolutely certain that equation (\Go{g1-e-3-200}{200}) will always be satisfied by a critical phase. For it is possible that the denominator in the fraction may vanish as well as the numerator for an infinitesimal change of phase in which the quantities indicated are constant. In such a case, we may suppose the subscript $n$ to refer to some different component substance, or use another differential coefficient of the same general form (such as are described on page~\Go{g1-114}{114} as characterizing the limits of stability in respect to continuous changes), making the corresponding changes in (\Go{g1-e-3-201}{201}) and (\Go{g1-e-3-202}{202}). We may be certain that some of the formul\ae{} thus formed will not fail. But for a perfectly rigorous method there is an advantage in the use of $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$ as independent variables. The condition that the phase may be varied without altering any of the quantities $t$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ will then be expressed by the equation
\[R_{n+1} = 0, \tag*{\EqT{g1-e-3-203}(203)}\]
in which $R_{n+1}$ denotes the same determinant as on page~\Go{g1-111}{111}. To obtain the second equation characteristic of critical phases, we observe that as a phase which is critical cannot become unstable when varied so that $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ remain constant, the differential of $R_{n+1}$ for constant volume, viz.,
\[\frac{dR_{n+1}}{d \eta}d \eta + \frac{dR_{n+1}}{dm_{1}}dm_{1}\ldots + \frac{dR_{n+1}}{dm_{n}}dm_{n}, \tag*{\EqT{g1-e-3-204}(204)}\]
cannot become negative when $n$ of the equations (\Go{g1-e-3-172}{172}) are satisfied. Neither can it have a positive value, for then its value might become negative by a change of sign of $d \eta$, $dm_{1},$ etc. Therefore the expression (\Go{g1-e-3-204}{204}) has the value zero, if $n$ of the equations (\Go{g1-e-3-172}{172}) are satisfied.
This may be expressed by an equation
\[S = 0, \tag*{\EqT{g1-e-3-205}(205)}\]
in which $S$ denotes a determinant in which the constituents are the same as in $R_{n+1},$ except in a single horizontal line, in which the differential coefficients in (\Go{g1-e-3-204}{204}) are to be substituted. In whatever line this substitution is made, the equation (\Go{g1-e-3-205}{205}), as well as (\Go{g1-e-3-203}{203}), will hold true of every critical phase without exception.

If we choose $t$, $p$, $m_{1}$, $m_{2},\ldots m_{n}$ as independent variables, and write $U$ for the determinant
\[\begin{vmatrix}\frac{d^2 \zeta}{dm^2_{1}} & \frac{d^2 \zeta}{dm_{2}dm_{1}} & \ldots & \frac{d^2 \zeta}{dm_{n-1}dm_{1}} \\\noalign{\vskip 5pt}\frac{d^2 \zeta}{dm_{1}dm_{2}} & \frac{d^2 \zeta}{dm^2_{2}} & \ldots & \frac{d^2 \zeta}{dm_{n-1}dm_{2}} \\\noalign{\vskip 5pt}\ldots & \ldots & \ldots & \ldots \\\noalign{\vskip 5pt}\frac{d^2 \zeta}{dm_{1}dm_{n-1}} & \frac{d^2 \zeta}{dm_{2}dm_{n-1}} & \ldots & \frac{d^2 \zeta}{dm^2_{n-1}}\end{vmatrix}, \tag*{\EqT{g1-e-3-206}(206)}\]
\Pg{g1-133}{133}and $V$ for the determinant formed from this by substituting for the constituents in any horizontal line the expressions
\[\frac{dU}{dm_{1}},\,\,\, \frac{dU}{dm^{2}},\,\,\,\ldots \,\,\,\frac{dU}{dm_{n-1}}, \tag*{\EqT{g1-e-3-207}(207)}\]
the equations of critical phases will be
\[U = 0,\quad V = 0. \tag*{\EqT{g1-e-3-208}(208)}\]

It results immediately from the definition of a critical phase, that an infinitesimal change in the condition of a mass in such a phase may cause the mass, if it remains in a state of dissipated energy (i.e., in a state in which the dissipation of energy by internal processes is complete), to cease to be homogeneous. In this respect a critical phase resembles any phase which has a coexistent phase, but differs from such phases in that the two parts into which the mass divides when it ceases to be homogeneous differ infinitely little from each other and from the original phase, and that neither of these parts is in general infinitely small. If we consider a change in the mass to be determined by the values of $d \eta$, $dv$, $dm_{1}$, $dm_{2},\ldots dm_{n},$ it is evident that the change in question will cause the mass to cease to be homogeneous whenever the expression
\[\frac{dR_{n+1}}{d \eta}d \eta + \frac{dR_{n+1}}{dv}dv + \frac{dR_{n+1}}{dm_{1}}dm_{1}, \ldots + \frac{dR_{n+1}}{dm_{n}}dm_{n} \tag*{\EqT{g1-e-3-209}(209)}\]
has a negative value. For if the mass should remain homogeneous, it would become unstable, as $R_{n+1}$ would become negative. Hence, in general, any change thus determined, or its reverse (determined by giving to $d \eta$, $dv$, $dm_{1}$, $dm_{2},\ldots dm_{n}$ the same values taken negatively), will cause the mass to cease to be homogeneous. The condition which must be satisfied with reference to $d \eta$, $dv$, $dm_{1}$, $dm_{2},\ldots dm_{n},$ in order that neither the change indicated, nor the reverse, shall destroy the homogeneity of the mass, is expressed by equating the above expression to zero.

But if we consider the change in the state of the mass (supposed to remain in a state of dissipated energy) to be determined by arbitrary values of $n+1$ of the differentials $dt$, $dp$, $d \mu_{1}$, $d \mu_{2},\ldots d \mu_{n}$ the case will be entirely different. For, if the mass ceases to be homogeneous, it will consist of two coexistent phases, and as applied to these, only $n$ of the quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ will be independent. Therefore, for arbitrary variations of $n+1$ of these quantities, the mass must in general remain homogeneous.

But if, instead of supposing the mass to remain in a state of dissipated energy, we suppose that it remains homogeneous, it may easily be shown that to certain values of $n+1$ of the above differentials
\Pg{g1-134}{134}there will correspond three different phases, of which one is stable with respect both to continuous and to discontinuous changes, another is stable with respect to the former and unstable with respect to the latter, and the third is unstable with respect to both.

In general, however, if $n$ of the quantities $p$, $t$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n},$ or $n$ arbitrary functions of these quantities, have the same constant values as at a critical phase, the linear series of phases thus determined will be stable, in the vicinity of the critical phase. But if less than $n$ of these quantities or functions of the same together with certain of the quantities $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n},$ or arbitrary functions of the latter quantities, have the same values as at a critical phase, so as to determine a linear series of phases, the differential of $R_{n+1}$ in such a series of phases will not in general vanish at the critical phase, so that in general a part of the series will be unstable.

We may illustrate these relations by considering separately the cases in which $n = 1$ and $n = 2.$ If a mass of invariable composition is in a critical state, we may keep its volume constant, and destroy its homogeneity by changing its entropy (i.e., by adding or subtracting heat---probably the latter), or we may keep its entropy constant and destroy its homogeneity by changing its volume; but if we keep its pressure constant we cannot destroy its homogeneity by any thermal action, nor if we keep its temperature constant can we destroy its homogeneity by any mechanical action.

When a mass having two independently variable components is in a critical phase, and either its volume or its pressure is maintained constant, its homogeneity may be destroyed by a change of entropy or temperature. Or, if either its entropy or its temperature is maintained constant, its homogeneity may be destroyed by a change of volume or pressure. In both these cases it is supposed that the quantities of the components remain unchanged. But if we suppose both the temperature and the pressure to be maintained constant, the mass will remain homogeneous, however the proportion of the components be changed. Or, if a mass consists of two coexistent phases, one of which is a critical phase having two independently variable components, and either the temperature or the pressure of the mass is maintained constant, it will not be possible by mechanical or thermal means, or by changing the quantities of the components, to cause the critical phase to change into a pair of coexistent phases, so as to give three coexistent phases in the whole mass. The statements of this paragraph and of the preceding have reference only to infinitesimal changes.\footnote{A brief abstract (which came to the author's notice after the above was in type) of a memoir by M. Duclaux, ``Sur la s\'{e}paration des liquides m\'{e}lang\'{e}s, etc.'' will be found in \textit{Comptes Rendus,} vol.~lxxxi. (1875), p.~815.}

\SecH{g1-3-s20}{\Pg{g1-135}{135}On the Values of the Potentials when the Quantity of one of the Components is very small.}

If we apply equation (\Go{g1-e-3-97}{97}) to a homogeneous mass having two independently variable components $S_{1}$ and $S_{2},$ and make $t$, $p,$ and $m_{1}$ constant, we obtain
\[m_{1}\left(\frac{d \mu_{1}}{dm_{2}} \right)_{t, p, m_{1}} + m_{2}\left(\frac{d \mu_{2}}{dm_{2}} \right)_{t, p, m_{1}} = 0. \tag*{\EqT{g1-e-3-210}(210)}\]
Therefore, for $m_{2} = 0,$ either
\[\left(\frac{d \mu_{1}}{dm_{2}} \right)_{t, p, m_{1}} = 0, \tag*{\EqT{g1-e-3-211}(211)}\]
\begin{flalign*}&\text{or}&& \left(\frac{d \mu_{2}}{dm_{2}} \right)_{t, p, m_{1}} = \infty . &&\tag*{\EqT{g1-e-3-212}(212)}\end{flalign*}

Now, whatever may be the composition of the mass considered, we may always so choose the substance $S_{1}$ that the mass shall consist solely of that substance, and in respect to any other variable component $S_{2},$ we shall have $m_{2} = 0.$ But equation (\Go{g1-e-3-212}{212}) cannot hold true \textit{in general} as thus applied. For it may easily be shown (as has been done with regard to the potential on pages~\Go{g1-92}{92}, \Go{g1-93}{93}) that the value of a differential coefficient like that in (\Go{g1-e-3-212}{212}) for any given mass, when the substance $S_{2}$ (to which $m_{2}$ and $\mu_{2}$ relate) is determined, is independent of the particular substance which we may regard as the other component of the mass; so that, if equation (\Go{g1-e-3-212}{212}) holds true when the substance denoted by $S_{1}$ has been so chosen that $m_{2} = 0,$ it must hold true without such a restriction, which cannot generally be the case.

In fact, it is easy to prove directly that equation (\Go{g1-e-3-211}{211}) will hold true of any phase which is stable in regard to continuous changes and in which $m_{2} = 0,$ \textit{if $m_{2}$ is capable of negative as well as positive values.} For by (\Go{g1-e-3-171}{171}), in any phase having that kind of stability, $\mu_{1}$ is an increasing function of $m_{1}$ when $t$, $p,$ and $m_{2}$ are regarded as constant. Hence, $\mu_{1}$ will have its greatest value when the mass consists wholly of $S_{1},$ i.e., when $m_{2} = 0.$ Therefore, if $m_{2}$ is capable of negative as well as positive values, equation (\Go{g1-e-3-211}{211}) must hold true for $m_{2} = 0.$ (This appears also from the geometrical representation of potentials in the $m$--$\zeta$ curve. See page~\Go{g1-119}{119}.)

But if $m_{2}$ is capable only of positive values, we can only conclude from the preceding considerations that the value of the differential coefficient in (\Go{g1-e-3-211}{211}) cannot be positive. Nor, if we consider the physical significance of this case, viz., that an increase of $m_{2}$ denotes an addition to the mass in question of a substance not before contained in it, does any reason appear for supposing that this differential coefficient has generally the value zero. To fix our
\Pg{g1-136}{136}ideas, let us suppose that $S_{1}$ denotes water, and $S_{2}$ a salt (either anhydrous or any particular hydrate). The addition of the salt to water, previously in a state capable of equilibrium with vapor or with ice, will destroy the possibility of such equilibrium at the same temperature and pressure. The liquid will dissolve the ice, or condense the vapor, which is brought in contact with it under such circumstances, which shows that $\mu_{1}$ (the potential for water in the liquid mass) is diminished by the addition of the salt, when the temperature and pressure are maintained constant. Now there seems to be no \textit{a priori} reason for supposing that the ratio of this diminution of the potential for water to the quantity of the salt which is added vanishes with this quantity. We should rather expect that, for small quantities of the salt, an effect of this kind would be proportional to its cause, i.e., that the differential coefficient in (\Go{g1-e-3-211}{211}) would have a finite negative value for an infinitesimal value of $m_{2}.$ That this is the case with respect to numerous watery solutions of salts is distinctly indicated by the experiments of Wüllner\footnote{\textit{Pogg. Ann.,} vol.~ciii. (1858), p.~529; vol.~cv. (1858), p.~85; vol.~cx. (1860), p.~564.} on the tension of the vapor yielded by such solutions, and of Rüdorff\footnote{\textit{Pogg. Ann.,} vol.~cxiv. (1861), p.~63.} on the temperature at which ice is formed in them; and unless we have experimental evidence that cases are numerous in which the contrary is true, it seems not unreasonable to assume, as a \textit{general} law, that when $m_{2}$ has the value zero and is incapable of negative values, the differential coefficient in (\Go{g1-e-3-211}{211}) will have a finite negative value, and that equation (\Go{g1-e-3-212}{212}) will therefore hold true. But this case must be carefully distinguished from that in which $m_{2}$ is capable of negative values, which also may be illustrated by a solution of a salt in water. For this purpose let $S_{1}$ denote a hydrate of the salt which can be crystallized, and let $S_{2}$ denote water, and let us consider a liquid consisting entirely of $S_{1}$ and of such temperature and pressure as to be in equilibrium with crystals of $S_{1}.$ In such a liquid, an increase or a diminution of the quantity of water would alike cause crystals of $S_{1}$ to dissolve, which requires that the differential coefficient in (\Go{g1-e-3-211}{211}) shall vanish at the particular phase of the liquid for which $m_{2} = 0.$

Let us return to the case in which $m_{2}$ is incapable of negative values, and examine, without other restriction in regard to the substances denoted by $S_{1}$ and $S_{2},$ the relation between $\mu_{2}$ and $\frac{m_{2}}{m_{1}}$ for any constant temperature and pressure and for such small values of $\frac{m_{2}}{m_{1}}$ that the differential coefficient in (\Go{g1-e-3-211}{211}) may be regarded as having the same constant value as when $m_{2} = 0,$ the values of $t$, $p,$ and $m_{1}$ being unchanged. If we denote this value of the differential coefficient by
\Pg{g1-137}{137}$- \frac{A}{m_{1}},$ the value of $A$ will be positive, and will be independent of $m_{1}.$ Then for small values of $\frac{m_{2}}{m_{1}}$ we have by (\Go{g1-e-3-210}{210}), approximately,
\[m_{2}\left(\frac{d \mu_{2}}{dm_{2}}\right)_{t, p, m_{1}} = A, \tag*{\EqT{g1-e-3-213}(213)}\]
\begin{flalign*}&\text{i.e.,}&& \left(\frac{d \mu_{2}}{d \log{m_{2}}}\right)_{t, p, m_{1}} = A. &&\tag*{\EqT{g1-e-3-214}(214)}\end{flalign*}
If we write the integral of this equation in the form
\[\mu_{2} = A \log{\frac{Bm_{2}}{m_{1}}}, \tag*{\EqT{g1-e-3-215}(215)}\]
$B$ like $A$ will have a positive value depending only upon the temperature and pressure. As this equation is to be applied only to cases in which the value of $m_{2}$ is very small compared with $m_{1},$ we may regard $\frac{m_{1}}{v}$ as constant, when temperature and pressure are constant, and write
\[\mu_{2} = A \log{\frac{Cm_{2}}{v}}, \tag*{\EqT{g1-e-3-216}(216)}\]
$C$ denoting a positive quantity, dependent only upon the temperature and pressure.

We have so far considered the composition of the body as varying only in regard to the proportion of two components. But the argument will be in no respect invalidated, if we suppose the composition of the body to be capable of other variations. In this case, the quantities $A$ and $C$ will be functions not only of the temperature and pressure but also of the quantities which express the composition of the substance of which together with $S_{2}$ the body is composed. If the quantities of any of the components besides $S_{2}$ are very small (relatively to the quantities of others), it seems reasonable to assume that the value of $\mu_{2},$ and therefore the values of $A$ and $C,$ will be nearly the same as if these components were absent.

Hence, if the independently variable components of any body are $S_{a},\ldots S_{g},$ and $S_{h},\ldots S_{k},$ the quantities of the latter being very small as compared with the quantities of the former, and are incapable of negative values, we may express approximately the values of the potentials for $S_{h},\ldots S_{k}$ by equations (subject of course to the uncertainties of the assumptions which have been made) of the form
\[\mu_{h} = A_{h} \log{\frac{C_{h}m_{h}}{v}}, \tag*{\EqT{g1-e-3-217}(217)}\]
\[\ldots\]
\[\mu_{k} = A_{k} \log{\frac{C_{k}m_{k}}{v}}, \tag*{\EqT{g1-e-3-218}(218)}\]
in which $A_{h}$, $C_{h}$, $\ldots A_{k}$, $C_{k}$ denote functions of the temperature, the pressure, and the ratios of the quantities $m_{a},\ldots m_{g}.$

\Pg{g1-138}{138}We shall see hereafter, when we come to consider the properties of gases, that these equations may be verified experimentally in a very large class of cases, so that we have considerable reason for believing that they express a general law in regard to the limiting values of potentials.\footnote{The reader will not fail to remark that, if we could assume the universality of this law, the statement of the conditions necessary for equilibrium between different masses in contact would be much simplified. For, as the potential for a substance which is only a \textit{possible} component (see page~\Go{g1-64}{64}) would always have the value $- \infty,$ the case could not occur that the potential for any substance would have a greater value in a mass in which that substance is only a possible component, than in another mass in which it is an actual component; and the conditions (\Go{g1-e-3-22}{22}) and (\Go{g1-e-3-51}{51}) might be expressed with the sign of equality without exception for the case of possible components.}

\SecH{g1-3-s21}{On Certain Points relating to the Molecular Constitution of Bodies.}

It not unfrequently occurs that the number of proximate components which it is necessary to recognize as independently variable in a body exceeds the number of components which would be sufficient to express its ultimate composition. Such is the case, for example, as has been remarked on page~\Go{g1-63}{63}, in regard to a mixture at ordinary temperatures of vapor of water and free hydrogen and oxygen. This case is explained by the existence of three sorts of molecules in the gaseous mass, viz., molecules of hydrogen, of oxygen, and of hydrogen and oxygen combined. In other cases, which are essentially the same in principle, we suppose a greater number of different sorts of molecules, which differ in composition, and the relations between these may be more complicated. Other cases are explained by molecules which differ in the quantity of matter which they contain, but not in the kind of matter, nor in the proportion of the different kinds. In still other cases, there appear to be different sorts of molecules, which differ neither in the kind nor in the quantity of matter which they contain, but only in the manner in which they are constituted. What is essential in the cases referred to is that a certain number of some sort or sorts of molecules shall be equivalent to a certain number of some other sort or sorts in respect to the kinds and quantities of matter which they collectively contain, and yet the former shall never be transformed into the latter within the body considered, nor the latter into the former, however the proportion of the numbers of the different sorts of molecules may be varied, or the composition of the body in other respects, or its thermodynamic state as represented by temperature and pressure or any other two suitable variables, provided, it may be, that these variations do not exceed certain limits. Thus, in the
\Pg{g1-139}{139}example given above, the temperature must not be raised beyond a certain limit, or molecules of hydrogen and of oxygen may be transformed into molecules of water.

The differences in bodies resulting from such differences in the constitution of their molecules are capable of continuous variation, in bodies containing the same matter and in the same thermodynamic state as determined, for example, by pressure and temperature, as the numbers of the molecules of the different sorts are varied. These differences are thus distinguished from those which depend upon the manner in which the molecules are combined to form sensible masses. The latter do not cause an increase in the number of variables in the fundamental equation; but they may be the cause of different values of which the function is sometimes capable for one set of values of the independent variables, as, for example, when we have several different values of $\zeta$ for the same values of $t$, $p$, $m_{1}$, $m_{2},\ldots m_{n},$ one perhaps being for a gaseous body, one for a liquid, one for an amorphous solid, and others for different kinds of crystals, and all being invariable for constant values of the above mentioned independent variables.

But it must be observed that when the differences in the constitution of the molecules are entirely determined by the quantities of the different kinds of matter in a body with the two variables which express its thermodynamic state, these differences will not involve any increase in the number of variables in the fundamental equation. For example, if we should raise the temperature of the mixture of vapor of water and free hydrogen and oxygen, which we have just considered, to a point at which the numbers of the different sorts of molecules are entirely determined by the temperature and pressure and the total quantities of hydrogen and of oxygen which are present, the fundamental equation of such a mass would involve but four independent variables, which might be the four quantities just mentioned. The fact of a certain part of the matter present existing in the form of vapor of water would, of course, be one of the facts which determine the nature of the relation between $\zeta$ and the independent variables, which is expressed by the fundamental equation.

But in the case first considered, in which the quantities of the different sorts of molecules are \textit{not} determined by the temperature and pressure and the quantities of the different kinds of matter in the body as determined by its ultimate analysis, the components of which the quantities or the potentials appear in the fundamental equation must be those which are determined by the proximate analysis of the body, so that the variations in their quantities, with two variations relating to the thermodynamic state of the body, shall include all
\Pg{g1-140}{140}the variations of which the body is capable.\footnote{The terms proximate or ultimate are not necessarily to be understood in an absolute sense. All that is said here and in the following paragraphs will apply to many cases in which components may conveniently be regarded as proximate or ultimate, which are such only in a relative sense.} Such cases present no especial difficulty; there is indeed nothing in the physical and chemical properties of such bodies, so far as a certain range of experiments is concerned, which is different from what might be, if the proximate components were incapable of farther reduction or transformation. Yet among the various phases of the kinds of matter concerned, represented by the different sets of values of the variables which satisfy the fundamental equation, there is a certain class which merits especial attention. These are the phases for which the entropy has a maximum value for the same matter, as determined by the ultimate analysis of the body, with the same energy and volume. To fix our ideas let us call the proximate components $S_{1},\ldots S_{n},$ and the ultimate components $S_{a},\ldots S_{h}$; and let $m_{1},\ldots m_{n}$ denote the quantities of the former, and $m_{a},\ldots m_{h},$ the quantities of the latter. It is evident that $m_{a},\ldots m_{h}$ are homogeneous functions of the first degree of $m_{1},\ldots m_{n}$; and that the relations between the substances $S_{1},\ldots S_{n}$ might be expressed by homogeneous equations of the first degree between the units of these substances, equal in number to the difference of the numbers of the proximate and of the ultimate components. The phases in question are those for which $\eta$ is a maximum for constant values of $\epsilon$, $v$, $m_{a},\ldots m_{h}$; or, as they may also be described, those for which $\epsilon$ is a minimum for constant values of $\eta$, $v$, $m_{a},\ldots m_{h}$; or for which $\zeta$ is a minimum for constant values of $t$, $p$, $m_{a},\ldots m_{h}.$ The phases which satisfy this condition may be readily determined when the fundamental equation (which will contain the quantities $m_{1},\ldots m_{n}$ or $\mu_{1},\ldots \mu_{n},$) is known. Indeed it is easy to see that we may express the conditions which determine these phases by substituting $\mu_{1},\ldots \mu_{n}$ for the letters denoting the units of the corresponding substances in the equations which express the equivalence in ultimate analysis between these units.

These phases may be called, with reference to the kind of change which we are considering, phases of dissipated energy. That we have used a similar term before, with reference to a different kind of changes, yet in a sense entirely analogous, need not create confusion.

It is characteristic of these phases that we cannot alter the values of $m_{1},\ldots m_{n}$ in any real mass in such a phase, while the volume of the mass as well as its matter remain unchanged, without diminishing the energy or increasing the entropy of some other system. Hence, if the mass is large, its equilibrium can be but slightly disturbed
\Pg{g1-141}{141}by the action of any small body, or by a single electric spark, or by any cause which is not in some way proportioned to the effect to be produced. But when the proportion of the proximate components of a mass taken in connection with its temperature and pressure is not such as to constitute a phase of dissipated energy, it may be possible to cause great changes in the mass by the contact of a very small body. Indeed it is possible that the changes produced by such contact may only be limited by the attainment of a phase of dissipated energy. Such a result will probably be produced in a fluid mass by contact with another fluid which contains molecules of all the kinds which occur in the first fluid (or at least all those which contain the same kinds of matter which also occur in other sorts of molecules), but which differs from the first fluid in that the quantities of the various kinds of molecules are entirely determined by the ultimate composition of the fluid and its temperature and pressure. Or, to speak without reference to the molecular state of the fluid, the result considered would doubtless be brought about by contact with another fluid, which absorbs all the proximate components of the first, $S_{1},\ldots S_{n}$ (or all those between which there exist relations of equivalence in respect to their ultimate analysis), independently, and without passive resistances, but for which the phase is completely determined by its temperature and pressure and its ultimate composition (in respect at least to the particular substances just mentioned). By the absorption of the substances $S_{1},\ldots S_{n}$ independently and without passive resistances, it is meant that when the absorbing body is in equilibrium with another containing these substances, it shall be possible by \textit{infinitesimal} changes in these bodies to produce the exchange of all these substances in either direction and independently. An exception to the preceding statement may of course be made for cases in which the result in question is prevented by the occurrence of some other kinds of change; in other words, it is assumed that the two bodies can remain in contact preserving the properties which have been mentioned.

The term \textit{catalysis} has been applied to such action as we are considering. When a body has the property of reducing another, without limitation with respect to the proportion of the two bodies, to a phase of dissipated energy, in regard to a certain kind of molecular change, it may be called a \textit{perfect catalytic agent} with respect to the second body and the kind of molecular change considered.

It seems not improbable that in some cases in which molecular changes take place slowly in homogeneous bodies, a mass of which the temperature and pressure are maintained constant will be finally brought to a state of equilibrium which is entirely determined by
\Pg{g1-142}{142}its temperature and pressure and the quantities of its ultimate components, while the various transitory states through which the mass passes (which are evidently not completely defined by the quantities just mentioned) may be completely defined by the quantities of certain proximate components with the temperature and pressure, and the matter of the mass may be brought by processes approximately reversible from permanent states to these various transitory states. In such cases, we may form a fundamental equation with reference to all possible phases, whether transitory or permanent; and we may also form a fundamental equation of different import and containing a smaller number of independent variables, which has reference solely to the final phases of equilibrium. The latter are the phases of dissipated energy (with reference to molecular changes), and when the more general form of the fundamental equation is known, it will be easy to derive from it the fundamental equation for these permanent phases alone.

Now, as these relations, theoretically considered, are independent of the rapidity of the molecular changes, the question naturally arises, whether in cases in which we are not able to distinguish such transitory phases, they may not still have a theoretical significance. If so, the consideration of the subject from this point of view, may assist us, in such cases, in discovering the form of the fundamental equation with reference to the ultimate components, which is the only equation required to express all the properties of the bodies which are capable of experimental demonstration. Thus, when the phase of a body is completely determined by the quantities of $n$ independently variable components, with the temperature and pressure, and we have reason to suppose that the body is composed of a greater number $n'$ of proximate components, which are therefore not independently variable (while the temperature and pressure remain constant), it seems quite possible that the fundamental equation of the body may be of the same form as the equation for the phases of dissipated energy of analogous compounds of $n'$ proximate and $n$ ultimate components, in which the proximate components are capable of independent variation (without variation of temperature or pressure). And if such is found to be the case, the fact will be of interest as affording an indication concerning the proximate constitution of the body.

Such considerations seem to be especially applicable to the very common case in which at certain temperatures and pressures, regarded as constant, the quantities of certain proximate components of a mass are capable of independent variations, and all the phases produced by these variations are permanent in their nature, while at other temperatures and pressures, likewise regarded as constant, the
\Pg{g1-143}{143}quantities of these proximate components are not capable of independent variation, and the phase may be completely defined by the quantities of the ultimate components with the temperature and pressure. There may be, at certain intermediate temperatures and pressures, a condition with respect to the independence of the proximate components intermediate in character, in which the quantities of the proximate components are independently variable when we consider all phases, the essentially transitory as well as the permanent, but in which these quantities are not independently variable when we consider the permanent phases alone. Now we have no reason to believe that the passing of a body in a state of dissipated energy from one to another of the three conditions mentioned has any necessary connection with any discontinuous change of state. Passing the limit which separates one of these states from another will not therefore involve any discontinuous change in the values of any of the quantities enumerated in (\Go{g1-e-3-99}{99})--(\Go{g1-e-3-103}{103}) on page~\Go{g1-88}{88}, if $m_{1}$, $m_{2},\ldots m_{n}$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ are understood as always relating to the ultimate components of the body. Therefore, if we regard masses in the different conditions mentioned above as having different fundamental equations (which we may suppose to be of any one of the five kinds described on page~\Go{g1-88}{88}), these equations will agree at the limits dividing these conditions not only in the values of all the variables which appear in the equations, but also in all the differential coefficients of the first order involving these variables. We may illustrate these relations by supposing the values of $t$, $p,$ and $\zeta$ for a mass in which the quantities of the ultimate components are constant to be represented by rectilinear coordinates. Where the proximate composition of such a mass is not determined by $t$ and $p$, the value of $\zeta$ will not be determined by these variables, and the points representing connected values of $t$, $p,$ and $\zeta$ will form a solid. This solid will be bounded in the direction opposite to that in which $\zeta$ is measured, by a surface which represents the phases of dissipated energy. In a part of the figure, all the phases thus represented may be permanent, in another part only the phases in the bounding surface, and in a third part there may be no such solid figure (for any phases of which the existence is experimentally demonstrable), but only a surface. This surface together with the bounding surfaces representing phases of dissipated energy in the parts of the figure mentioned above forms a continuous sheet, without discontinuity in regard to the direction of its normal at the limits dividing the different parts of the figure which have been mentioned. (There may, indeed, be different sheets representing liquid and gaseous states, etc., but if we limit our consideration to states of one of these sorts, the case will be as has been stated.)

\Pg{g1-144}{144}We shall hereafter, in the discussion of the fundamental equations of gases, have an example of the derivation of the fundamental equation for phases of dissipated energy (with respect to the molecular changes on which the proximate composition of the body depends) from the more general form of the fundamental equation.

\SecH{g1-3-s22}{The Conditions of Equilibrium for Heterogeneous Masses under the Influence of Gravity.}

Let us now seek the conditions of equilibrium for a mass of various kinds of matter subject to the influence of gravity. It will be convenient to suppose the mass enclosed in an immovable envelop which is impermeable to matter and to heat, and in other respects, except in regard to gravity, to make the same suppositions as on page~\Go{g1-62}{62}. The energy of the mass will now consist of two parts, one of which depends upon its intrinsic nature and state, and the other upon its position in space. Let $Dm$ denote an element of the mass, $D \epsilon$ the intrinsic energy of this element, $h$ its height above a fixed horizontal plane, and $g$ the force of gravity; then the total energy of the mass (when without sensible motions) will be expressed by the formula
\[\int{D \epsilon} + \int{ghDm}, \tag*{\EqT{g1-e-3-219}(219)}\]
in which the integrations include all the elements of the mass; and the general condition of equilibrium will be
\[\delta \int{D \epsilon} + \delta \int{gh Dm} \geqq 0, \tag*{\EqT{g1-e-3-220}(220)}\]
the variations being subject to certain equations of condition. These must express that the entropy of the whole mass is constant, that the surface bounding the whole mass is fixed, and that the total quantity of each of the component substances is constant. We shall suppose that there are no other equations of condition, and that the independently variable components are the same throughout the whole mass; and we shall at first limit ourselves to the consideration of the conditions of equilibrium with respect to the changes which may be expressed by infinitesimal variations of the quantities which define the initial state of the mass, without regarding the possibility of the formation at any place of infinitesimal masses entirely different from any initially existing in the same vicinity.

Let $D\eta$, $Dv$, $Dm_{1},\ldots Dm_{n}$ denote the entropy of the element $Dm$, its volume, and the quantities which it contains of the various components. Then
\[Dm = Dm_{1} \ldots + Dm_{n}, \tag*{\EqT{g1-e-3-221}(221)}\]
\begin{flalign*}&\text{and}&& \delta Dm = \delta Dm_{1} \ldots + \delta Dm_{n}. &&\tag*{\EqT{g1-e-3-222}(222)}\end{flalign*}
Also, by equation (\Go{g1-e-3-12}{12}),
\[\delta D\epsilon = t \delta D\eta - p \delta Dv + \mu_{1} \delta Dm_{1}\ldots + \mu_{n} \delta Dm_{n}. \tag*{\EqT{g1-e-3-223}(223)}\]
\Pg{g1-145}{145}By these equations the general condition of equilibrium may be reduced to the form
\[\begin{aligned}[b] & \int t\,\delta D\eta - \int p\,\delta Dv + \int \mu_{1}\,\delta Dm_{1} \ldots + \int \mu_{n}\,\delta Dm_{n} \\ & \qquad + \int g\,\delta h\,Dm + \int gh\,\delta Dm_{1} \ldots + \int gh\,\delta Dm_{n} \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-224}(224)}\]
Now it will be observed that the different equations of condition affect different parts of this condition, so that we must have, separately,
\[\int t \delta D \eta \geqq 0,\,\,\text{if}\,\,\int \delta D \eta = 0; \tag*{\EqT{g1-e-3-225}(225)}\]
\[- \int p \delta Dv + \int g \delta h Dm \geqq 0, \tag*{\EqT{g1-e-3-226}(226)}\]
if the bounding surface is unvaried;
\[\left.\begin{array}{@{}L@{}}\int \mu_{1} \delta Dm_{1} + \int gh \delta Dm_{1} \geqq 0,\,\, \text{ if }\,\,\int \delta Dm_{1} = 0; \\\noalign{\vskip 6pt} \ldots \\\noalign{\vskip 6pt} \int \mu_{n} \delta Dm_{n} + \int gh \delta Dm_{n} \geqq 0,\,\, \text{ if }\,\,\int \delta Dm_{n} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-227}(227)}\]

From (\Go{g1-e-3-225}{225}) we may derive the condition of thermal equilibrium,
\[t = \text{const.} \tag*{\EqT{g1-e-3-228}(228)}\]

Condition (\Go{g1-e-3-226}{226}) is evidently the ordinary mechanical condition of equilibrium, and may be transformed by any of the usual methods. We may, for example, apply the formula to such motions as might take place longitudinally within an infinitely narrow tube, terminated at both ends by the external surface of the mass, but otherwise of indeterminate form. If we denote by $m$ the mass, and by $v$ the volume, included in the part of the tube between one end and a transverse section of variable position, the condition will take the form
\[- \int p \delta dv + \int g \delta h dm \geqq 0, \tag*{\EqT{g1-e-3-229}(229)}\]
in which the integrations include the whole contents of the tube. Since no motion is possible at the ends of the tube,
\[\int p \delta dv + \int \delta v dp = \int d(p \delta v) = 0. \tag*{\EqT{g1-e-3-230}(230)}\]
Again, if we denote by $\gamma$ the density of the fluid,
\[\int g \delta h dm = \int g \frac{dh}{dv}\delta v \gamma dv = \int g \gamma \delta v dh. \tag*{\EqT{g1-e-3-231}(231)}\]
By these equations condition (\Go{g1-e-3-229}{229}) may be reduced to the form
\[\int \delta v (dp + g \gamma dh) \geqq 0. \tag*{\EqT{g1-e-3-232}(232)}\]
Therefore, since $\delta v$ is arbitrary in value,
\[dp = -g \gamma dh, \tag*{\EqT{g1-e-3-233}(233)}\]
which will hold true at any point in the tube, the differentials being taken with respect to the direction of the tube at that point. Therefore, as the form of the tube is indeterminate, this equation must hold true, without restriction, throughout the whole mass. It evidently
\Pg{g1-146}{146}requires that the pressure shall be a function of the height alone, and that the density shall be equal to the first derivative of this function, divided by $-g$.

Conditions (\Go{g1-e-3-227}{227}) contain all that is characteristic of chemical equilibrium. To satisfy these conditions it is necessary and sufficient that
\[\left.\begin{array}{@{}L@{}}\mu_{1} + gh = \text{const.} \\\noalign{\vskip 2pt} \ldots \\\noalign{\vskip 2pt} \mu_{n} + gh = \text{const.}\end{array}\right\} \tag*{\EqT{g1-e-3-234}(234)}\]
The expressions $\mu_{1},\ldots \mu_{n}$ denote quantities which we have called the potentials for the several components, and which are entirely determined at any point in a mass by the nature and state of the mass about that point. We may avoid all confusion between these quantities and the potential of the force of gravity, if we distinguish the former, when necessary, as \textit{intrinsic} potentials. The relations indicated by equations (\Go{g1-e-3-234}{234}) may then be expressed as follows:---

\textit{When a fluid mass is in equilibrium under the influence of gravity, and has the same independently variable components throughout, the intrinsic potentials for the several components are constant in any given level, and diminish uniformly as the height increases, the difference of the values of the intrinsic potential for any component at two different levels being equal to the work done by the force of gravity when a unit of matter falls from the higher to the lower level.}

The conditions expressed by equations (\Go{g1-e-3-228}{228}), (\Go{g1-e-3-233}{233}), (\Go{g1-e-3-234}{234}) are necessary and sufficient for equilibrium, except with respect to the possible formation of masses which are not approximately identical in phase with any previously existing about the points where they may be formed. The possibility of such formations at any point is evidently independent of the action of gravity, and is determined entirely by the phase or phases of the matter about that point. The conditions of equilibrium in this respect have been discussed on pages~\Go{g1-74}{74}--\Go{g1-79}{79}.

But equations (\Go{g1-e-3-228}{228}), (\Go{g1-e-3-233}{233}), and (\Go{g1-e-3-234}{234}) are not entirely independent. For with respect to any mass in which there are no surfaces of discontinuity (i.e., surfaces where adjacent elements of mass have finite differences of phase), one of these equations will be a consequence of the others. Thus by (\Go{g1-e-3-228}{228}) and (\Go{g1-e-3-234}{234}), we may obtain from (\Go{g1-e-3-97}{97}), which will hold true of any continuous variations of phase, the equation
\[vdp = -g(m_{1} \ldots + m_{n})dh; \tag*{\EqT{g1-e-3-235}(235)}\]
\begin{flalign*}\text{or}&& dp = -g \gamma\, dh; &&\tag*{\EqT{g1-e-3-236}(236)}\end{flalign*}
which will therefore hold true in any mass in which equations (\Go{g1-e-3-228}{228}) and (\Go{g1-e-3-234}{234}) are satisfied, and in which there are no surfaces of discontinuity. But the condition of equilibrium expressed by equation
\Pg{g1-147}{147}(\Go{g1-e-3-233}{233}) has no exception with respect to surfaces of discontinuity; therefore in any mass in which such surfaces occur, it will be necessary for equilibrium, in addition to the relations expressed by equations (\Go{g1-e-3-228}{228}) and (\Go{g1-e-3-234}{234}), that there shall be no discontinuous change of pressure at these surfaces.

This superfluity in the particular conditions of equilibrium which we have found, as applied to a mass which is everywhere continuous in phase, is due to the fact that we have made the elements of volume variable in position and size, while the matter initially contained in these elements is not supposed to be confined to them. Now, as the different components may move in different directions when the state of the system varies, it is evidently impossible to define the elements of volume so as always to include the same matter; we must, therefore, suppose the matter contained in the elements of volume to vary; and therefore it would be allowable to make these elements fixed in space. If the given mass has no surfaces of discontinuity, this would be much the simplest plan. But if there are any surfaces of discontinuity, it will be possible for the state of the given mass to vary, not only by infinitesimal changes of phase in the fixed elements of volume, but also by movements of the surfaces of discontinuity. It would therefore be necessary to add to our general condition of equilibrium terms relating to discontinuous changes in the elements of volume about these surfaces,---a necessity which is avoided if we consider these elements movable, as we can then suppose that each element remains always on the same side of the surface of discontinuity.

\SubsH{g1-3-s23}{\textit{Method of treating the preceding problem, in which the elements of volume are regarded as fixed.}}

It may be interesting to see in detail how the particular conditions of equilibrium may be obtained if we regard the elements of volume as fixed in position and size, and consider the possibility of finite as well as infinitesimal changes of phase in each element of volume. If we use the character $\Delta$ to denote the differences determined by such finite differences of phase, we may express the variation of the intrinsic energy of the whole mass in the form
\[\int \delta D \epsilon + \int \Delta D \epsilon, \tag*{\EqT{g1-e-3-237}(237)}\]
in which the first integral extends over all the elements which are infinitesimally varied, and the second over all those which experience a finite variation. We \textit{may} regard both integrals as extending throughout the whole mass, but their values will be zero except for the parts mentioned.

If we do not wish to limit ourselves to the consideration of masses
\Pg{g1-148}{148}so small that the force of gravity can be regarded as constant in direction and in intensity, we may use $\Upsilon$ to denote the potential of the force of gravity, and express the variation of the part of the energy which is due to gravity in the form
\[- \int \Upsilon \delta Dm - \int \Upsilon \Delta Dm. \tag*{\EqT{g1-e-3-238}(238)}\]

We shall then have, for the general condition of equilibrium,
\[\int \delta D \epsilon + \int \Delta D \epsilon - \int \Upsilon \delta Dm - \int \Upsilon \Delta Dm \geqq 0; \tag*{\EqT{g1-e-3-239}(239)}\]
and the equations of condition will be
\[\int \delta D \eta + \int \Delta D \eta = 0, \tag*{\EqT{g1-e-3-240}(240)}\]
\[\left.\begin{array}{@{}L@{}}\int \delta Dm_{1} + \int \Delta Dm_{1} = 0, \\\noalign{\vskip 6pt} \ldots \\\noalign{\vskip 6pt} \int \delta Dm_{n} + \int \Delta Dm_{n} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-241}(241)}\]
We may obtain a condition of equilibrium independent of these equations of condition, by subtracting these equations, multiplied each by an indeterminate constant, from condition (\Go{g1-e-3-239}{239}). If we denote these indeterminate constants by $T$, $M_{1},\ldots M_{n}$, we shall obtain after arranging the terms
\[\begin{aligned}[b] & \int \overline{\delta D\epsilon - \Upsilon\,\delta Dm - T\,\delta D\eta - M_{1}\,\delta Dm_{1} \ldots - M_{n}\,\delta Dm_{n}} \\ {}+{} & \int \overline{\Delta D\epsilon - \Upsilon\,\Delta Dm - T\,\Delta D\eta - M_{1}\,\Delta Dm_{1} \ldots - M_{n}\,\delta Dm_{n}} \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-242}(242)}\]
The variations, both infinitesimal and finite, in this condition are independent of the equations of condition (\Go{g1-e-3-240}{240}) and (\Go{g1-e-3-241}{241}), and are only subject to the condition that the varied values of $D\epsilon$, $D\eta$, $Dm_{1},\ldots Dm_{n}$ for each element are determined by a certain change of phase. But as we do not suppose the same element to experience both a finite and an infinitesimal change of phase, we must have
\[\delta D\epsilon - \Upsilon \delta Dm - T \delta D \eta - M_{1} \delta Dm_{1} \ldots - M_{n} \delta Dm_{n} \geqq 0, \tag*{\EqT{g1-e-3-243}(243)}\]
\begin{flalign*}&\text{and}&& \Delta D\epsilon - \Upsilon \Delta Dm - T \Delta D \eta - M_{1} \Delta Dm_{1} \ldots - M_{n} \Delta Dm_{n} \geqq 0. &&\tag*{\EqT{g1-e-3-244}(244)}\end{flalign*}

By equation (\Go{g1-e-3-12}{12}), and in virtue of the necessary relation (\Go{g1-e-3-222}{222}), the first of these conditions reduces to
\[(t - T)\delta D\eta + (\mu_{1} - \Upsilon - M_{1}) \delta Dm_{1} \ldots + (\mu_{n} - \Upsilon - M_{n}) \delta Dm_{n} \geqq 0; \tag*{\EqT{g1-e-3-245}(245)}\]
for which it is necessary and sufficient that
\[t = T, \tag*{\EqT{g1-e-3-246}(246)}\]
\[\left.\begin{array}{@{}L@{}}\mu_{1} - \Upsilon = M_{1}, \\\noalign{\vskip 2pt} \ldots \\\noalign{\vskip 2pt} \mu_{n} - \Upsilon = M_{n}.\end{array}\right\} \tag*{\EqT{g1-e-3-247}(247)}\footnotetext{The gravitation potential is here supposed to be defined in the usual way. But if it were defined so as to \textit{decrease} when a body falls, we should have the sign $+$ instead of $-$ in these equations; i.e., for each component, the sum of the gravitation and intrinsic potentials would be constant throughout the whole mass.}\]

\Pg{g1-149}{149}Condition (\Go{g1-e-3-244}{244}) may be reduced to the form
\[\Delta D \epsilon - T \Delta D\eta - (\Upsilon + M_{1})\Delta Dm_{1} \ldots - (\Upsilon + M_{n})\Delta Dm_{n} \geqq 0; \tag*{\EqT{g1-e-3-248}(248)}\]
and by (\Go{g1-e-3-246}{246}) and (\Go{g1-e-3-247}{247}) to
\[\Delta D \epsilon - t \Delta D\eta - \mu_{1} \Delta Dm_{1} \ldots - \mu_{n} \Delta Dm_{n} \geqq 0. \tag*{\EqT{g1-e-3-249}(249)}\]
If values determined subsequently to the change of phase are distinguished by accents, this condition may be written
\[D \epsilon ' - t D\eta ' - \mu_{1}Dm'_{1} \ldots - \mu_{n}Dm'_{n} - D\epsilon + t D\eta + \mu_{1}Dm_{1} \ldots + \mu_{n}Dm_{n} \geqq 0, \tag*{\EqT{g1-e-3-250}(250)}\]
which may be reduced by (\Go{g1-e-3-93}{93}) to
\[D\epsilon ' - tD\eta ' - \mu_{1}Dm'_{1} \ldots - \mu_{n}Dm'_{n} + pDv \geqq 0. \tag*{\EqT{g1-e-3-251}(251)}\]

Now if the element of volume $Dv$ is adjacent to a surface of discontinuity, let us suppose $D\epsilon '$, $D\eta '$, $Dm'_{1}$, $\ldots Dm'_{n}$ to be determined (for the same element of volume) by the phase existing on the other side of the surface of discontinuity. As $t$, $\mu_{1}$, $\ldots \mu_{n}$ have the same values on both sides of this surface, the condition may be reduced by (\Go{g1-e-3-93}{93}) to
\[-p'Dv + pDv \geqq 0. \tag*{\EqT{g1-e-3-252}(252)}\]
That is, the pressure must not be greater on one side of a surface of
discontinuity than on the other.

Applied more generally, (\Go{g1-e-3-251}{251}) expresses the condition of equilibrium with respect to the possibility of discontinuous changes of phases at any point. As $Dv' = Dv$, the condition may also be written
\[D\epsilon ' - tD\eta ' + pDv' - \mu_{1}Dm'_{1} \ldots - \mu_{n}Dm'_{n} \geqq 0, \tag*{\EqT{g1-e-3-253}(253)}\]
which must hold true when $t$, $p$, $\mu_{1}$, $\ldots \mu_{n}$ have values determined by any point in the mass, and $D\epsilon '$, $D\eta '$, $Dv'$, $Dm'_{1}$, $\ldots Dm'_{n}$ have values determined by any possible phase of the substances of which the mass is composed. The application of the condition is, however, subject to the limitations considered on pages~\Go{g1-74}{74}--\Go{g1-79}{79}. It may easily be shown (see page~\Go{g1-104}{104}) that for constant values of $t$, $\mu_{1}$, $\ldots \mu_{n}$, and of $Dv'$, the first member of (\Go{g1-e-3-253}{253}) will have the least possible value when $D\epsilon '$, $D\eta '$, $Dm'_{1}$, $\ldots Dm'_{n}$ are determined by a phase for which the temperature has the value $t$, and the potentials the values $\mu_{1}$, $\ldots \mu_{n}$. It will be sufficient, therefore, to consider the condition as applied to such phases, in which case it may be reduced by (\Go{g1-e-3-93}{93}) to
\[p - p' \geqq 0. \tag*{\EqT{g1-e-3-254}(254)}\]
That is, the pressure at any point must be as great as that of any phase of the same components, for which the temperature and the potentials have the same values as at that point. We may also express this condition by saying that the pressure must be as great as is consistent with equations (\Go{g1-e-3-246}{246}), (\Go{g1-e-3-247}{247}). This condition with the equations mentioned will always be sufficient for equilibrium; when
\Pg{g1-150}{150}the condition is not satisfied, if equilibrium subsists, it will be at least practically unstable.

Hence, the phase at any point of a fluid mass, which is in stable equilibrium under the influence of gravity (whether this force is due to external bodies or to the mass itself), and which has throughout the same independently variable components, is completely determined by the phase at any other point and the difference of the values of the gravitational potential for the two points.

\SecH{g1-3-s24}{Fundamental Equations of Ideal Gases and Gas-Mixtures.}

For a constant quantity of a perfect or ideal gas, the product of the volume and pressure is proportional to the temperature, and the variations of energy are proportional to the variations of temperature. For a unit of such a gas we may write
\[\begin{array}{@{}L@{}}pv = at, \\\noalign{\vskip 2pt} d\epsilon = cdt,\end{array}\]
$a$ and $c$ denoting constants. By integration, we obtain the equation
\[\epsilon = ct + E,\]
in which $E$ also denotes a constant. If by these equations we eliminate $t$ and $p$ from (\Go{g1-e-3-11}{11}) we obtain
\[d\epsilon = \frac{\epsilon - E}{c}d\eta - \frac{a}{v}\frac{\epsilon - E}{c}dv,\]
\begin{flalign*}&\text{or}&& c \frac{d\epsilon}{\epsilon - E} = d\eta - a\frac{dv}{v}. &&\end{flalign*}
The integral of this equation may be written in the form
\[c \log{\frac{\epsilon - E}{c}} = \eta - a \log{v} - H,\]
where $H$ denotes a fourth constant. We may regard $E$ as denoting the energy of a unit of the gas for $t = 0$; $H$ its entropy for $t = 1$ and $v = 1$; $a$ its pressure in the latter state, or its volume for $t = 1$ and $p = 1$; $c$ its specific heat at constant volume. We may extend the application of the equation to any quantity of the gas, without altering the values of the constants, if we substitute $\frac{\epsilon}{m}$, $\frac{\eta}{m}$, $\frac{v}{m}$ for $\epsilon$, $\eta$, $v$, respectively. This will give
\[c \log{\frac{\epsilon - Em}{cm}} = \frac{\eta}{m} - H + a \log{\frac{m}{v}}. \tag*{\EqT{g1-e-3-255}(255)}\]
This is a fundamental equation (see pages~\Go{g1-85}{85}--\Go{g1-89}{89}) for an ideal gas of invariable composition. It will be observed that if we do not have to consider the properties of the matter which forms the gas as
\Pg{g1-151}{151}appearing in any other form or combination, but solely as constituting the gas in question (in a state of purity), we may without loss of generality give to $E$ and $H$ the value zero, or any other arbitrary values. But when the scope of our investigations is not thus limited we may have determined the states of the substance of the gas for which $\epsilon = 0$ and $\eta = 0$ with reference to some other form in which the substance appears, or, if the substance is compound, the states of its components for which $\epsilon = 0$ and $\eta = 0$ may be already determined; so that the constants $E$ and $H$ cannot in general be treated as arbitrary.

We obtain from (\Go{g1-e-3-255}{255}) by differentiation
\[\frac{c}{\epsilon - Em}d\epsilon = \frac{1}{m}d\eta - \frac{a}{v}dv + \left(\frac{cE}{\epsilon - Em} + \frac{c+a}{m} - \frac{\eta}{m^2}\right)dm, \tag*{\EqT{g1-e-3-256}(256)}\]
whence, in virtue of the general relation expressed by (\Go{g1-e-3-86}{86}),
\[t = \frac{\epsilon - Em}{cm}, \tag*{\EqT{g1-e-3-257}(257)}\]
\[p = a \frac{\epsilon - Em}{cv}, \tag*{\EqT{g1-e-3-258}(258)}\]
\[\mu = E + \frac{\epsilon - Em}{cm^2}(cm + am - \eta). \tag*{\EqT{g1-e-3-259}(259)}\]

We may obtain the fundamental equation between $\psi$, $t$, $v$, and $m$ from equations (\Go{g1-e-3-87}{87}), (\Go{g1-e-3-255}{255}), and (\Go{g1-e-3-257}{257}). Eliminating $\epsilon$ we have
\[\psi = Em + cmt - t\eta,\]
\begin{flalign*}&\text{and}&& c \log t = \frac{\eta}{m} - H + a \log \frac{m}{v}; &&\end{flalign*}
and eliminating $\eta$, we have the fundamental equation
\[\psi = Em + mt \left(c - H - c \log t + a \log \frac{m}{v} \right). \tag*{\EqT{g1-e-3-260}(260)}\]
Differentiating this equation, we obtain
\[\begin{aligned}[b]d\psi & = -m \left(H + c \log t + a \log \frac{v}{m} \right)dt - \frac{amt}{v}dv \\ & \qquad + \left( E + t \left(c + a - H - c \log t + a \log \frac{m}{v} \right) \right)dm;\end{aligned} \tag*{\EqT{g1-e-3-261}(261)}\]
whence, by the general equation (\Go{g1-e-3-88}{88}),
\[\eta = m \left( H + c \log t + a \log \frac{v}{m}\right), \tag*{\EqT{g1-e-3-262}(262)}\]
\[p = \frac{amt}{v}, \tag*{\EqT{g1-e-3-263}(263)}\]
\[\mu = E + t \left(c + a - H - c \log t + a \log \frac{m}{v} \right). \tag*{\EqT{g1-e-3-264}(264)}\]

\Pg{g1-152}{152}From (\Go{g1-e-3-260}{260}), by (\Go{g1-e-3-87}{87}) and (\Go{g1-e-3-91}{91}), we obtain
\[\zeta = Em + mt \left(c - H - c \log t + a \log \frac{m}{v} \right) + pv,\]
and eliminating $v$ by means of (\Go{g1-e-3-263}{263}), we obtain the fundamental equation
\[\zeta = Em + mt \left(c + a - H - (c + a) \log t + a \log \frac{p}{a} \right). \tag*{\EqT{g1-e-3-265}(265)}\]
From this, by differentiation and comparison with (\Go{g1-e-3-92}{92}), we may obtain the equations
\[\eta = m \left(H + (c+a) \log t - a \log \frac{p}{a} \right), \tag*{\EqT{g1-e-3-266}(266)}\]
\[v = \frac{amt}{p}, \tag*{\EqT{g1-e-3-267}(267)}\]
\[\mu = E + t \left(c+a - H - (c+a) \log t + a \log \frac{p}{a} \right). \tag*{\EqT{g1-e-3-268}(268)}\]

The last is also a fundamental equation. It may be written in the form
\[\log{\frac{p}{a}} = \frac{H - c - a}{a} + \frac{c + a}{a} \log t + \frac{\mu - E}{at}, \tag*{\EqT{g1-e-3-269}(269)}\]
or, if we denote by $e$ the base of the Naperian system of logarithms,
\[p = ae^{\frac{H - c - a}{a}} t^{\frac{c+a}{a}} e^{\frac{\mu - E}{at}}. \tag*{\EqT{g1-e-3-270}(270)}\]

The fundamental equation between $\chi$, $\eta$, $p$, and $m$ may also be easily obtained; it is
\[(c + a) \log{\frac{\chi - Em}{(c+a)m}} = \frac{\eta}{m} - H + a \log{\frac{p}{a}}, \tag*{\EqT{g1-e-3-271}(271)}\]
which can be solved with respect to $\chi$.

Any one of the fundamental equations (\Go{g1-e-3-255}{255}), (\Go{g1-e-3-260}{260}), (\Go{g1-e-3-265}{265}), (\Go{g1-e-3-270}{270}), and (\Go{g1-e-3-271}{271}), which are entirely equivalent to one another, may be regarded as defining an ideal gas. It will be observed that most of these equations might be abbreviated by the use of different constants. In (\Go{g1-e-3-270}{270}), for example, a single constant might be used for $ae^{\frac{H - c - a}{a}}$, and another for $\frac{c+a}{a}$. The equations have been given in the above form, in order that the relations between the constants occurring in the different equations might be most clearly exhibited. The sum $c+a$ is the specific heat for constant pressure, as appears if we differentiate (\Go{g1-e-3-266}{266}) regarding $p$ and $m$ as constant.\footnote{We may easily obtain the equation between the temperature and pressure of a saturated vapor, if we know the fundamental equations of the substance both in the gaseous, and in the liquid or solid state. If we suppose that the density and the specific heat at constant pressure of the liquid may be regarded as constant quantities (for such moderate pressures as the liquid experiences while in contact with the vapor), and denote this specific heat by $k$, and the volume of a unit of the liquid by $V$, we shall have for a unit of the liquid \[t d\eta = kdt,\]
\begin{flalign*}&\text{whence}&& \eta = k \log t + H', &&\end{flalign*} where $H'$ denotes a constant. Also, from this equation and (\Go{g1-e-3-97}{97}), \[d\mu = -(k \log t + H')dt + Vdp,\]
\begin{flalign*}&\text{whence}&& \mu = kt - kt \log t - H't + Vp + E', &&\tag*{\EqT{g1-e-3-a}(\textsc{a})}\end{flalign*} where $E'$ denotes another constant. This is a fundamental equation for the substance in the liquid state. If (\Go{g1-e-3-268}{268}) represents the fundamental equation for the same substance in the gaseous state, the two equations will both hold true of coexistent liquid and gas. Eliminating $\mu$ we obtain \[\log \frac{p}{a} = \frac{H - H' + k - c - a}{a} - \frac{k - c - a}{a} \log t - \frac{E - E'}{at} + \frac{V}{a} \frac{p}{t}.\] If we neglect the last term, which is evidently equal to the density of the vapor divided by the density of the liquid, we may write \[\log p = A - B \log t - \frac{C}{t},\] $A$, $B$, and $C$ denoting constants. If we make similar suppositions in regard to the substance in the solid state, the equation between the pressure and temperature of coexistent solid and gaseous phases will of course have the same form.\par A similar equation will also apply to the phases of an ideal gas which are coexistent with two different kinds of solids, one of which can be formed by the combination of the gas with the other, each being of invariable composition and of constant specific heat and density. In this case we may write for one solid \[\mu_{1} = k't - k't \log t - H't + V'p + E',\] and for the other $\mu_{2} = k''t - k''t \log t - H''t + V''p + E'',$ and for the gas $\mu_{3} = E + t \left(c + a - H - (c + a)\log t + a \log \frac{p}{a} \right).$ Now if a unit of the gas unites with the quantity $\lambda$ of the first solid to form the quantity $1 + \lambda$ of the second it will be necessary for equilibrium (see pages~\Go{g1-67}{67}, \Go{g1-68}{68}) that \[\mu_{3} + \lambda \mu_{1} = (1 + \lambda) \mu_{2}.\] Substituting the values of $\mu_{1}$, $\mu_{2}$, $\mu_{3}$, given above, we obtain after arranging the terms and dividing by $at$ \[\log{\frac{p}{a}} = A - B \log t - \frac{C}{t} + D \frac{p}{t},\]
\begin{flalign*}&\text{when}&& A = \frac{H + \lambda H' - (1 + \lambda)H'' - c - a - \lambda k' + (1 + \lambda)k''}{a}, &&\end{flalign*}
\[B = \frac{(1 + \lambda)k'' - \lambda k' - c - a}{a},\]
\[C = \frac{E + \lambda E' - (1 + \lambda) E''}{a},\quad D = \frac{(1 + \lambda)V'' - \lambda V'}{a}.\] We may conclude from this that an equation of the same form may be applied to an ideal gas in equilibrium with a liquid of which it forms an independently variable component, when the specific heat and density of the liquid are entirely determined by its composition, except that the letters $A$, $B$, $C,$ and $D$ must in this case be understood to denote quantities which vary with the composition of the liquid. But to consider the case more in detail, we have for the liquid by \textsc{(a)} \[\frac{\zeta}{m} = \mu = kt - kt \log t - H't + Vp + E',\] where $k$, $H'$, $V$, $E'$ denote quantities which depend only upon the composition of the liquid. Hence, we may write \[\zeta = \mathbf{k}t - \mathbf{k}t \log t - \mathbf{H}t + \mathbf{V}p + \mathbf{E},\] where $\mathbf{k}$, $\mathbf{H}$, $\mathbf{V}$, and $\mathbf{E}$ denote functions of $m_{1}$, $m_{2}$, etc. (the quantities of the several components of the liquid). Hence, by (\Go{g1-e-3-92}{92}), \[\mu_{1} = \frac{d\mathbf{k}}{dm_{1}}t - \frac{d\mathbf{k}}{dm_{1}}t \log t - \frac{d\mathbf{H}}{dm_{1}}t + \frac{d\mathbf{V}}{dm_{1}}p + \frac{d\mathbf{E}}{dm_{1}}.\] If the component to which this potential relates is that which also forms the gas, we shall have by (\Go{g1-e-3-269}{269}) \[\log \frac{p}{a} = \frac{H - c - a}{a} + \frac{c+a}{a} \log t + \frac{\mu_{1} - E}{at}.\] Eliminating $\mu_{1}$, we obtain the equation \[\log \frac{p}{a} = A - B \log t - \frac{C}{t} + D \frac{p}{t},\] in which $A$, $B$, $C$, and $D$ denote quantities which depend only upon the composition of the liquid, viz.: \[\begin{array}{@{}L@{}}A = \frac{1}{a} \left(H - \frac{d\mathbf{H}}{dm_{1}} - c - a + \frac{d\mathbf{k}}{dm_{1}} \right), \\\noalign{\vskip 6pt} B = \frac{1}{a} \left(\frac{d\mathbf{k}}{dm_{1}} - c - a \right), \\\noalign{\vskip 6pt} C = \frac{1}{a} \left(E - \frac{d\mathbf{E}}{dm_{1}}\right),\quad D = \frac{1}{a} \frac{d\mathbf{V}}{dm_{1}}.\end{array}\] With respect to some of the equations which have here been deduced, the reader may compare Professor Kirchhoff ``Ueber die Spannung des Dampfes von Mischungen aus Wasser und Schwefelsäure,'' \textit{Pogg. Ann.}, vol.~civ. (1858), p.~612; and Dr. Rankine ``On Saturated Vapors,'' \textit{Phil. Mag.}, vol.~xxxi. (1866), p.~199.}

\Pg{g1-153}{153}The preceding fundamental equations all apply to gases of \textit{constant composition}, for which the matter is entirely determined by a single variable $(m)$. We may obtain corresponding fundamental equations for a mixture of gases, in which the proportion of the components shall be variable, from the following considerations.

\Pg{g1-154}{154}It is a rule which admits of a very general and in many cases very exact experimental verification, that if several liquid or solid substances which yield different gases or vapors are simultaneously in equilibrium with a mixture of these gases (cases of chemical action between the gases being excluded), the pressure in the gas-mixture is equal to the sum of the pressures of the gases yielded at the same temperature by the various liquid or solid substances taken separately. Now the potential in any of the liquids or solids for the substance which it yields in the form of gas has very nearly the same value when the liquid or solid is in equilibrium with the gas-mixture as when it is in equilibrium with its own gas alone. The difference of the pressure in the two cases will cause a certain difference in the values of the potential, but that this difference will be small, we may infer from the equation
\[\left(\frac{d\mu_{1}}{dp} \right)_{t, m} = \left(\frac{dv}{dm_{1}} \right)_{t, p, m}, \tag*{\EqT{g1-e-3-272}(272)}\]
which may be derived from equation (\Go{g1-e-3-92}{92}). In most cases, there will be a certain absorption by each liquid of the gases yielded by the
\Pg{g1-155}{155}others, but as it is well known that the above rule does not apply to cases in which such absorption takes place to any great extent, we may conclude that the effect of this circumstance in the cases with which we have to do is of secondary importance. If we neglect the slight differences in the values of the potentials due to these circumstances, the rule may be expressed as follows:---

\textit{The pressure in a mixture of different gases is equal to the sum of the pressures of the different gases as existing each by itself at the same temperature and with the same value of its potential.}

To form a precise idea of the practical significance of the law as thus stated with reference to the equilibrium of two liquids with a mixture of the gases which they emit, when neither liquid absorbs the gas emitted by the other, we may imagine a long tube closed at each end and bent in the form of a W to contain in each of the descending loops one of the liquids, and above these liquids the gases which they emit, viz., the separate gases at the ends of the tube, and the mixed gases in the middle. We may suppose the whole to be in equilibrium, the difference of the pressures of the gases being balanced by the proper heights of the liquid columns. Now it is evident from the principles established on pages~\Go{g1-144}{144}--\Go{g1-150}{150} that the potential for either gas will have the same value in the mixed and in the separate gas \textit{at the same level}, and therefore according to the rule in the form which we have given, the pressure in the gas-mixture is equal to the sum of the pressures in the separate gases, \textit{all these pressures being measured at the same level}. Now the experiments by which the rule has been established relate rather to the gases in the vicinity of the surfaces of the liquids. Yet, although the differences of level in these surfaces may be considerable, the corresponding differences of pressure in the columns of gas will certainly be very small in all cases which can be regarded as falling under the laws of ideal gases, for which very great pressures are not admitted.

If we apply the above law to a mixture of ideal gases and distinguish by subscript numerals the quantities relating to the different gases, and denote by $\sum_{1}$ the sum of all similar terms obtained by changing the subscript numerals, we shall have by (\Go{g1-e-3-270}{270})
\[p = \sum_{1}\left(a_{1}e^{\frac{H_{1} - c_{1} - a_{1}}{a_{1}}} t^{\frac{c_{1} + a_{1}}{a_{1}}} e^{\frac{\mu_{1} - E_{1}}{a_{1}t}}\right). \tag*{\EqT{g1-e-3-273}(273)}\]

It will be legitimate to assume this equation provisionally as the fundamental equation defining an ideal gas-mixture, and afterwards to justify the suitableness of such a definition by the properties which may be deduced from it. In particular, it will be necessary to show that an ideal gas-mixture as thus defined, when the proportion of its components remains constant, has all the properties which have already been assumed for an ideal gas of invariable composition; it
\Pg{g1-156}{156}will also be desirable to consider more rigorously and more in detail the equilibrium of such a gas-mixture with solids and liquids, with respect to the above rule.

By differentiation and comparison with (\Go{g1-e-3-98}{98}) we obtain
\[\frac{\eta}{v} = \sum_{1}\left( \left(c_{1} + a_{1} - \frac{\mu_{1} - E_{1}}{t}\right)e^{\frac{H_{1} - c_{1} - a_{1}}{a_{1}}} t^{\frac{c_{1}}{a_{1}}} e^{\frac{\mu_{1} - E_{1}}{a_{1}t}}\right), \tag*{\EqT{g1-e-3-274}(274)}\]
\[\left.\begin{array}{@{}L@{}}\frac{m_{1}}{v} = e^{\frac{H_{1} - c_{1} - a_{1}}{a_{1}}} t^{\frac{c_{1}}{a_{1}}} e^{\frac{\mu_{1} - E_{1}}{a_{1}t}}, \\\noalign{\vskip 6pt} \frac{m_{2}}{v} = e^{\frac{H_{2} - c_{2} - a_{2}}{a_{2}}} t^{\frac{c_{2}}{a_{2}}} e^{\frac{\mu_{2} - E_{2}}{a_{2}t}}, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-275}(275)}\]
Equations (\Go{g1-e-3-275}{275}) indicate that the relation between the temperature, the density of any component, and the potential for that component, is not affected by the presence of the other components. They may also be written
\[\left.\begin{array}{@{}L@{}}\mu_{1} = E_{1} + t\left(c_{1} + a_{1} - H_{1} - c_{1} \log t + a_{1} \log \frac{m_{1}}{v} \right), \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-276}(276)}\]

Eliminating $\mu_{1}$, $\mu_{2},$ etc. from (\Go{g1-e-3-273}{273}) and (\Go{g1-e-3-274}{274}) by means of (\Go{g1-e-3-275}{275}) and (\Go{g1-e-3-276}{276}), we obtain
\[p = \sum_{1} \frac{a_{1}m_{1}t}{v}, \tag*{\EqT{g1-e-3-277}(277)}\]
\[\eta = \sum_{1} \left(m_{1}H_{1} + m_{1}c_{1} \log t + m_{1}a_{1} \log \frac{v}{m_{1}} \right). \tag*{\EqT{g1-e-3-278}(278)}\]
Equation (\Go{g1-e-3-277}{277}) expresses the familiar principle that the pressure in a gas-mixture is equal to the sum of the pressures which the component gases would possess if existing separately with the same volume at the same temperature. Equation (\Go{g1-e-3-278}{278}) expresses a similar principle in regard to the entropy of the gas-mixture.

From (\Go{g1-e-3-276}{276}) and (\Go{g1-e-3-277}{277}) we may easily obtain the fundamental equation between $\psi$, $t$, $v$, $m_{1}$, $m_{2},$ etc. For by substituting in (\Go{g1-e-3-94}{94}) the values of $p$, $\mu_{1}$, $\mu_{2},$ etc. taken from these equations, we obtain
\[\psi = \sum_{1}\left(E_{1}m_{1} + m_{1}t \left(c_{1} - H_{1} - c_{1}\log t + a_{1}\log \frac{m_{1}}{v}\right)\right). \tag*{\EqT{g1-e-3-279}(279)}\]

If we regard the proportion of the various components as constant, this equation may be simplified by writing

\Centre{$m$ for $\sum_{1}m_{1},$ \\[3pt] $cm$ for $\sum_{1}(c_{1}m_{1}),$ \\[3pt] $am$ for $\sum_{1}(a_{1}m_{1}),$ \\[3pt] $Em$ for $\sum_{1}(E_{1}m_{1}),$ \\[3pt] and $Hm - am \log m$ for $\sum_{1}(H_{1}m_{1} - a_{1}m_{1}\log m_{1}).$}
\Pg{g1-157}{157}The values of $c$, $a$, $E,$ and $H$ will then be constant and $m$ will denote the total quantity of gas. As the equation will thus be reduced to the form of (260), it is evident that an ideal gas-mixture, as defined by (273) or (279), when the proportion of its components remains unchanged, will have all the properties which we have assumed for an ideal gas of invariable composition. The relations between the specific heats of the gas mixture at constant volume and at constant pressure and the specific heats of its components are expressed by the equations
\[c = \sum_{1}\frac{m_{1}c_{1}}{m}, \tag*{\EqT{g1-e-3-280}(280)}\]
\begin{flalign*}&\text{and}&& c + a = \sum_{1}\frac{m_{1}(c_{1} + a_{1})}{m}. &&\tag*{\EqT{g1-e-3-281}(281)}\end{flalign*}

We have already seen that the values of $t$, $v$, $m_{1}$, $\mu_{1}$ in a gas-mixture are such as are possible for the component $G_{1}$ (to which $m_{1}$ and $\mu_{1}$ relate) existing separately. If we denote by $p_{1}$, $\eta_{1}$, $\psi_{1}$, $\epsilon_{1}$, $\chi_{1}$, $\zeta_{1}$ the connected values of the several quantities which the letters indicate determined for the gas $G_{1}$ as thus existing separately, and extend this notation to the other components, we shall have by (\Go{g1-e-3-273}{273}), (\Go{g1-e-3-274}{274}), and (\Go{g1-e-3-279}{279})
\[p = \sum_{1}p_{1},\quad \eta = \sum_{1}\eta_{1},\quad \psi = \sum_{1}\psi_{1}; \tag*{\EqT{g1-e-3-282}(282)}\]
whence by (\Go{g1-e-3-87}{87}), (\Go{g1-e-3-89}{89}), and (\Go{g1-e-3-91}{91})
\[\epsilon = \sum_{1}\epsilon_{1},\quad \chi = \sum_{1}\chi_{1},\quad \zeta = \sum_{1}\zeta_{1}. \tag*{\EqT{g1-e-3-283}(283)}\]

The quantities $p$, $\eta$, $\psi$, $\epsilon$, $\chi$, $\zeta$ relating to the gas-mixture may therefore be regarded as consisting of parts which may be attributed to the several components in such a manner that between the parts of these quantities which are assigned to any component, the quantity of that component, the potential for that component, the temperature, and the volume, the same relations shall subsist as if that component existed separately. It is in this sense that we should understand the law of Dalton, that every gas is as a vacuum to every other gas.

It is to be remarked that these relations are consistent and possible for a mixture of gases which are not ideal gases, and indeed without any limitation in regard to the thermodynamic properties of the individual gases. They are all consequences of the law that the pressure in a mixture of different gases is equal to the sum of the pressures of the different gases as existing each by itself at the same temperature and with the same value of its potential. For let $p_{1}$, $\eta_{1}$, $\epsilon_{1}$, $\psi_{1}$, $\chi_{1}$, $\zeta_{1}; p_{2},$ etc.; etc. be defined as relating to the different gases existing each by itself with the same volume, temperature, and potential as in the gas-mixture; if
\[p = \sum_{1}p_{1},\]
\begin{flalign*}&\text{then}&& \left(\frac{dp}{d\mu_{1}}\right)_{t, \mu_{2},\ldots \mu_{n}} = \left(\frac{dp_{1}}{d\mu_{1}}\right)_{t}; &&\end{flalign*}
\Pg{g1-158}{158}and therefore, by (\Go{g1-e-3-98}{98}), the quantity of any component gas $G_{1}$ in the gas-mixture, and in the separate gas to which $p_{1}$, $\eta_{1},$ etc. relate, is the same and may be denoted by the same symbol $m_{1}$. Also
\[\eta = v \left(\frac{dp}{dt}\right)_{\mu_{1},\ldots \mu_{n}} = v \sum_{1} \left(\frac{dp}{dt}\right)_{\mu_{1}} = \sum_{1}\eta_{1};\]
whence also, by (\Go{g1-e-3-93}{93})--(\Go{g1-e-3-96}{96}),
\[\epsilon = \sum_{1} \epsilon_{1},\quad \psi = \sum_{1} \psi_{1},\quad \chi = \sum_{1} \chi_{1},\quad \zeta = \sum_{1} \zeta_{1}.\]

All the same relations will also hold true whenever the value of $\psi$ for the gas-mixture is equal to the sum of the values of this function for the several component gases existing each by itself in the same quantity as in the gas-mixture and with the temperature and volume of the gas-mixture. For if $p_{1}$, $\eta_{1}$, $\epsilon_{1}$, $\psi_{1}$, $\chi_{1}$, $\zeta_{1}; p_{2},$ etc.; etc. are defined as relating to the components existing thus by themselves, we shall have
\[\psi = \sum_{1}\psi_{1},\]
\[\text{whence}\ \left(\frac{d \psi}{dm_{1}} \right)_{t, v, m} = \left(\frac{d \psi_{1}}{dm_{1}} \right)_{t, v}.\footnotemark\footnotetext{A subscript $m$ after a differential coefficient relating to a body having several independently variable components is used here and elsewhere in this paper to indicate that each of the quantities $m_{1}$, $m_{2},$ etc., unless its differential occurs in the expression to which the suffix is applied, is to be regarded as constant in the differentiation.}\]
Therefore, by (\Go{g1-e-3-88}{88}), the potential $\mu_{1}$ has the same value in the gas-mixture and in the gas $G_{1}$ existing separately as supposed. Moreover,
\[\eta = - \left(\frac{d \psi}{dt} \right)_{v, m} = - \sum_{1} \left(\frac{d \psi_{1}}{dt} \right)_{v, m} = \sum_{1}\eta_{1},\]
\begin{flalign*}&\text{and}&& p = - \left(\frac{d \psi}{dv} \right)_{t, m} = - \sum_{1} \left(\frac{d \psi_{1}}{dv} \right)_{t, m} = \sum_{1}p_{1}, &&\end{flalign*}
\begin{flalign*}&\text{whence}&& \epsilon = \sum_{1}\epsilon_{1},\quad \chi = \sum_{1}\chi_{1},\quad \zeta = \sum_{1}\zeta_{1}. &&\end{flalign*}

Whenever different bodies are combined without communication of work or heat between them and external bodies, the energy of the body formed by the combination is necessarily equal to the sum of the energies of the bodies combined. In the case of ideal gas-mixtures, when the initial temperatures of the gas-masses which are combined are the same (whether these gas-masses are entirely different gases, or gas-mixtures differing only in the proportion of their components), the condition just mentioned can only be satisfied when the temperature of the resultant gas-mixture is also the same. In such combinations, therefore, the final temperature will be the same as the initial.

If we consider a vertical column of an ideal gas-mixture which is
\Pg{g1-159}{159}in equilibrium, and denote the densities of one of its components at two different points by $\gamma_{1}$ and $\gamma_{1}',$ we shall have by (\Go{g1-e-3-275}{275}) and (\Go{g1-e-3-234}{234})
\[\frac{\gamma_{1}}{\gamma_{1}'} = e^{\frac{\mu_{1} - \mu_{1}'}{a_{1}t}} = e^{\frac{g(h' - h)}{a_{1}t}}. \tag*{\EqT{g1-e-3-284}(284)}\]
From this equation, in which we may regard the quantities distinguished by accents as constant, it appears that the relation between the density of any one of the components and the height is not affected by the presence of the other components.

The work obtained or expended in any reversible process of combination or separation of ideal gas-mixtures at constant temperature, or when the temperatures of the initial and final gas-masses and of the only external source of heat or cold which is used are all the same, will be found by taking the difference of the sums of the values of $\psi$ for the initial, and for the final gas-masses. (See pages~\Go{g1-89}{89}, \Go{g1-90}{90}.) It is evident from the form of equation (\Go{g1-e-3-279}{279}) that this work is equal to the sum of the quantities of work which would be obtained or expended in producing in each different component existing separately the same changes of density which that component experiences in the actual process for which the work is sought.\footnote{This result has been given by Lord Rayleigh (\textit{Phil. Mag.}, vol.~xlix., 1875, p.~311). It will be observed that equation (\Go{g1-e-3-279}{279}) might be deduced immediately from this principle in connection with equation (\Go{g1-e-3-260}{260}) which expresses the properties ordinarily assumed for perfect gases.}

We will now return to the consideration of the equilibrium of a liquid with the gas which it emits as affected by the presence of different gases, when the gaseous mass in contact with the liquid may be regarded as an ideal gas-mixture.

It may first be observed, that the density of the gas which is emitted by the liquid will not be affected by the presence of other gases which are not absorbed by the liquid, when the liquid is protected in any way from the pressure due to these additional gases. This may be accomplished by separating the liquid and gaseous masses by a diaphragm which is permeable to the liquid. It will then be easy to maintain the liquid at any constant pressure which is not greater than that in the gas. The potential in the liquid for the substance which it yields as gas will then remain constant, and therefore the potential for the same substance in the gas and the density of this substance in the gas and the part of the gaseous pressure due to it will not be affected by the other components of the gas.

But when the gas and liquid meet under ordinary circumstances, i.e., in a free plane surface, the pressure in both is necessarily the same, as also the value of the potential for any common component $S_{1}.$ Let us suppose the density of an insoluble component of the gas
\Pg{g1-160}{160}to vary, while the composition of the liquid and the temperature remain unchanged. If we denote the increments of pressure and of the potential for $S_{1}$ by $dp$ and $d\mu_{1}$, we shall have by (\Go{g1-e-3-272}{272})
\[d\mu_{1} = \left(\frac{d\mu_{1}}{dp}\right)_{t, m} ^{(L)} dp = \left(\frac{dv}{dm_{1}}\right)_{t, p, m} ^{(L)} dp,\]
the index (\textsc{L}) denoting that the expressions to which it is affixed refer to the liquid. (Expressions without such an index will refer to the gas alone or to the gas and liquid in common.) Again, since the gas is an ideal gas-mixture, the relation between $p_{1}$ and $\mu_{1}$ is the same as if the component $S_{1}$ existed by itself at the same temperature, and therefore by (\Go{g1-e-3-268}{268})
\[d\mu_{1} = a_{1}td\log{p_{1}}.\]
\begin{flalign*}&\text{Therefore}&& a_{1}td\log{p_{1}} = \left(\frac{dv}{dm_{1}}\right)_{t, p, m} ^{(L)} dp. &&\tag*{\EqT{g1-e-3-285}(285)}\end{flalign*}
This may be integrated at once if we regard the differential coefficient in the second member as constant, which will be a very close approximation. We may obtain a result more simple, but not quite so accurate, if we write the equation in the form
\[dp_{1} = \gamma_{1} \left(\frac{dv}{dm_{1}}\right)_{t, p, m} ^{(L)} dp, \tag*{\EqT{g1-e-3-286}(286)}\]
where $\gamma_{1}$ denotes the density of the component $S_{1}$ in the gas, and integrate regarding this quantity also as constant. This will give
\[p_{1} - p'_{1} = \gamma_{1} \left(\frac{dv}{dm_{1}}\right)_{t, p, m} ^{(L)} (p - p'), \tag*{\EqT{g1-e-3-287}(287)}\]
where $p'_{1}$ and $p'$ denote the values of $p_{1}$ and $p$ when the insoluble component of the gas is entirely wanting. It will be observed that $p - p'$ is nearly equal to the pressure of the insoluble component, in the phase of the gas-mixture to which $p_{1}$ relates. $S_{1}$ is not necessarily the only common component of the gas and liquid. If there are others, we may find the increase of the part of the pressure in the gas-mixture belonging to any one of them by equations differing from the last only in the subscript numerals.

Let us next consider the effect of a gas which is absorbed to some extent, and which must therefore in strictness be regarded as a component of the liquid. We may commence by considering in general the equilibrium of a gas-mixture of two components $S_{1}$ and $S_{2}$ with a liquid formed of the same components. Using a notation like the previous, we shall have by (\Go{g1-e-3-98}{98}) for constant temperature,
\[dp = \gamma_{1} d\mu_{1} + \gamma_{2} d\mu_{2},\]
\begin{flalign*}&\text{and}&& dp = \gamma_{1}^{(L)} d\mu_{1} + \gamma_{2}^{(L)} d\mu_{2}; &&\end{flalign*}
\begin{flalign*}&\text{whence}&& (\gamma_{1}^{(L)} - \gamma_{1}) d\mu_{1} = (\gamma_{2} - \gamma_{2}^{(L)}) d\mu_{2}. &&\end{flalign*}

\Pg{g1-161}{161}Now if the gas is an ideal gas-mixture,
\[d\mu_{1} = \frac{a_{1}t}{p_{1}}dp_{1} = \frac{dp_{1}}{\gamma_{1}},\quad\text{and}\quad d\mu_{2} = \frac{a_{2}t}{p_{2}}dp_{2} = \frac{dp_{2}}{\gamma_{2}},\]
\begin{flalign*}&\text{therefore}&& \left(\frac{\gamma_{1}^{(L)}}{\gamma_{1}} - 1 \right) dp_{1} = \left(1 - \frac{\gamma_{2}^{(L)}}{\gamma_{2}} \right) dp_{2}. &&\tag*{\EqT{g1-e-3-288}(288)}\end{flalign*}

We may now suppose that $S_{1}$ is the principal component of the liquid, and $S_{2}$ is a gas which is absorbed in the liquid to a slight extent. In such cases it is well known that the ratio of the densities of the substance $S_{2}$ in the liquid and in the gas is for a given temperature approximately constant. If we denote this constant by $A$, we shall have
\[\left(\frac{\gamma_{1}^{(L)}}{\gamma_{1}} - 1 \right) dp_{1} = (1 - A)dp_{2}. \tag*{\EqT{g1-e-3-289}(289)}\]
It would be easy to integrate this equation regarding $\gamma_{1}$ as variable, but as the variation in the value of $p_{1}$ is necessarily very small we shall obtain sufficient accuracy if we regard $\gamma_{1}$ as well as $\gamma_{1}^{(L)}$ as constant. We shall thus obtain
\[\left(\frac{\gamma_{1}^{(L)}}{\gamma_{1}} - 1 \right) (p_{1} - p'_{1}) = (1 - A)p_{2}, \tag*{\EqT{g1-e-3-290}(290)}\]
where $p'_{1}$ denotes the pressure of the saturated vapor of the pure liquid consisting of $S_{1}$. It will be observed that when $A = 1$, the presence of the gas $S_{2}$ will not affect the pressure or density of the gas $S_{1}$. When $A < 1$, the pressure and density of the gas $S_{1}$ are greater than if $S_{2}$ were absent, and when $A > 1$, the reverse is true.

The properties of an ideal gas-mixture (according to the definition which we have assumed) when in equilibrium with liquids or solids have been developed at length, because it is only in respect to these properties that there is any variation from the properties usually attributed to perfect gases. As the pressure of a gas saturated with vapor is usually given as a little less than the sum of the pressure of the gas calculated from its density and that of saturated vapor in a space otherwise empty, while our formulæ would make it a little more, when the gas is insoluble, it would appear that in this respect our formulæ are less accurate than the rule which would make the pressure of the gas saturated with vapor equal to the sum of the two pressures mentioned. Yet the reader will observe that the magnitude of the quantities concerned is not such that any stress can be laid upon this circumstance.

It will also be observed that the statement of Dalton's law which we have adopted, while it serves to complete the theory of gas-mixtures (with respect to a certain class of properties), asserts nothing
\Pg{g1-162}{162}with reference to any solid or liquid bodies. But the common rule that the density of a gas necessary for equilibrium with a solid or liquid is not altered by the presence of a different gas which is not absorbed by the solid or liquid, if construed \textit{strictly}, will involve consequences in regard to solids and liquids which are entirely inadmissible. To show this, we will assume the correctness of the rule mentioned. Let $S_{1}$ denote the common component of the gaseous and liquid or solid masses, and $S_{2}$ the insoluble gas, and let quantities relating to the gaseous mass be distinguished when necessary by the index (\textsc{g}), and those relating to the liquid or solid by the index (\textsc{l}). Now while the gas is in equilibrium with the liquid or solid, let the quantity which it contains of $S_{2}$ receive the increment $dm_{2}$, its volume and the quantity which it contains of the other component, as well as the temperature, remaining constant. The potential for $S_{1}$ in the gaseous mass will receive the increment
\[\left(\frac{d\mu_{1}}{dm_{2}} \right)_{t, v, m} ^{(G)} dm_{2}\]
and the pressure will receive the increment
\[\left(\frac{dp}{dm_{2}} \right)_{t, v, m} ^{(G)} dm_{2}.\]
Now the liquid or solid remaining in equilibrium with the gas must experience the same variations in the values of $\mu_{1}$ and $p$. But by (\Go{g1-e-3-272}{272})
\[\left(\frac{d\mu_{1}}{dp} \right)_{t, m} ^{(L)} = \left(\frac{dv}{dm_{1}} \right)_{t, p, m} ^{(L)}.\]
\begin{flalign*}&\text{Therefore,}&& \left(\frac{dv}{dm_{1}} \right)_{t, p, m} ^{(L)} = \frac{\left(\frac{d\mu_{1}}{dm_{2}} \right)_{t, v, m} ^{(G)}}{\left(\frac{dp}{dm_{2}} \right)_{t, v, m} ^{(G)}}. &&\end{flalign*}
It will be observed that the first member of this equation relates solely to the liquid or solid, and the second member solely to the gas. Now we may suppose the same gaseous mass to be capable of equilibrium with several different liquids or solids, and the first member of this equation must therefore have the same value for all such liquids or solids; which is quite inadmissible. In the simplest case, in which the liquid or solid is identical in substance with the vapor which it yields, it is evident that the expression in question denotes the reciprocal of the density of the solid or liquid. Hence, when the gas is in equilibrium with one of its components both in the solid and liquid states (as when a moist gas is in equilibrium with ice and water), it would be necessary that the solid and liquid should have the same density.

\Pg{g1-163}{163}The foregoing considerations appear sufficient to justify the definition of an ideal gas-mixture which we have chosen. It is of course immaterial whether we regard the definition as expressed by equation (\Go{g1-e-3-273}{273}), or by (\Go{g1-e-3-279}{279}), or by any other fundamental equation which can be derived from these.

The fundamental equations for an ideal gas-mixture corresponding to (\Go{g1-e-3-255}{255}), (\Go{g1-e-3-265}{265}), and (\Go{g1-e-3-271}{271}) may easily be derived from these equations by using inversely the substitutions given on page~\Go{g1-156}{156}. They are
\[\sum_{1}(c_{1}m_{1}) \log \frac{\epsilon - \sum_{1}(E_{1}m_{1})}{\sum_{1}(c_{1}m_{1})} = \eta + \sum_{1}\left(a_{1}m_{1} \log \frac{m_{1}}{v} - H_{1}m_{1}\right), \tag*{\EqT{g1-e-3-291}(291)}\]
\[\sum_{1}(c_{1}m_{1} + a_{1}m_{1}) \log \frac{\chi - \sum_{1}(E_{1}m_{1})}{\sum_{1}(c_{1}m_{1} + a_{1}m_{1})} = \eta + \sum_{1}\left(a_{1}m_{1} \log \frac{pm_{1}}{\sum_{1}(a_{1}m_{1})} - H_{1}m_{1}\right), \tag*{\EqT{g1-e-3-292}(292)}\]
\[\begin{aligned}[b]\zeta & = \sum_{1}\left(E_{1}m_{1} + m_{1}t(c_{1} + a_{1} - H_{1})\right) \\ & \qquad - \sum_{1}(c_{1}m_{1} + a_{1}m_{1}) t \log t + \sum_{1} \left(a_{1}m_{1}t \log \frac{pm_{1}}{\sum_{1}(a_{1}m_{1})} \right).\end{aligned} \tag*{\EqT{g1-e-3-293}(293)}\]

The components to which the fundamental equations (\Go{g1-e-3-273}{273}), (\Go{g1-e-3-279}{279}), (\Go{g1-e-3-291}{291}), (\Go{g1-e-3-292}{292}), (\Go{g1-e-3-293}{293}) refer, may themselves be gas-mixtures. We may for example apply the fundamental equations of a binary gas-mixture to a mixture of hydrogen and air, or to any ternary gas-mixture in which the proportion of two of the components is fixed. In fact, the form of equation (\Go{g1-e-3-279}{279}) which applies to a gas-mixture of any particular number of components may easily be reduced, when the proportions of some of these components are fixed, to the form which applies to a gas-mixture of a smaller number of components. The necessary substitutions will be analogous to those given on page~\Go{g1-156}{156}. But the components must be entirely different from one another with respect to the gases of which they are formed by mixture. We cannot, for example, apply equation (\Go{g1-e-3-279}{279}) to a gas-mixture in which the components are oxygen and air. It would indeed be easy to form a fundamental equation for such a gas-mixture with reference to the designated gases as components. Such an equation might be derived from (\Go{g1-e-3-279}{279}) by the proper substitutions. But the result would be an equation of more complexity than (\Go{g1-e-3-279}{279}). A \textit{chemical} compound, however, with respect to Dalton's law, and with respect to all the equations which have been given, is to be regarded as entirely different from its components. Thus, a mixture of hydrogen, oxygen, and vapor of water is to be regarded as a ternary gas-mixture, having the three components mentioned. This is certainly true when the quantities of the compound gas and of its components are all independently variable in the gas-mixture, without change of temperature
\Pg{g1-164}{164}or pressure. Cases in which these quantities are not thus independently variable will be considered hereafter.

\SubsH{g1-3-s25}{\textit{Inferences in regard to Potentials in Liquids and Solids.}}

Such equations as (\Go{g1-e-3-264}{264}), (\Go{g1-e-3-268}{268}), (\Go{g1-e-3-276}{276}), by which the values of potentials in pure or mixed gases may be derived from quantities capable of direct measurement, have an interest which is not confined to the theory of gases. For as the potentials of the independently variable components which are common to coexistent liquid and gaseous masses have the same values in each, these expressions will generally afford the means of determining for liquids, at least approximately, the potential for any independently variable component which is capable of existing in the gaseous state. For although every state of a liquid is not such as can exist in contact with a gaseous mass, it will always be possible, when any of the components of the liquid are volatile, to bring it by a change of pressure alone, its temperature and composition remaining unchanged, to a state for which there is a coexistent phase of vapor, in which the values of the potentials of the volatile components of the liquid may be estimated from the density of these substances in the vapor. The variations of the potentials in the liquid due to the change of pressure will in general be quite trifling as compared with the variations which are connected with changes of temperature or of composition, and may moreover be readily estimated by means of equation (\Go{g1-e-3-272}{272}). The same considerations will apply to volatile solids with respect to the determination of the potential for the substance of the solid.

As an application of this method of determining the potentials in liquids, let us make use of the law of Henry in regard to the absorption of gases by liquids to determine the relation between the quantity of the gas contained in any liquid mass and its potential. Let us consider the liquid as in equilibrium with the gas, and let $m_{1}^{(G)}$ denote the quantity of the gas existing as such, $m_{1}^{(L)}$ the quantity of the same substance contained in the liquid mass, $\mu_{1}$ the potential for this substance common to the gas and liquid, $v^{(G)}$ and $v^{(L)}$ the volumes of the gas and liquid. When the absorbed gas forms but a very small part of the liquid mass, we have by Henry's law
\[\frac{m_{1}^{(L)}}{v^{(L)}} = A \frac{m_{1}^{(G)}}{v^{(G)}}, \tag*{\EqT{g1-e-3-294}(294)}\]
where $A$ is a function of the temperature; and by (\Go{g1-e-3-276}{276})
\[\mu_{1} = B + C \log \frac{m_{1}^{(G)}}{v^{(G)}}, \tag*{\EqT{g1-e-3-295}(295)}\]
\Pg{g1-165}{165}$B$ and $C$ also denoting functions of the temperature. Therefore
\[\mu_{1} = B + C \log \frac{m_{1}^{(L)}}{Av^{(L)}}. \tag*{\EqT{g1-e-3-296}(296)}\]
It will be seen (if we disregard the difference of notation) that this equation is equivalent in form to (\Go{g1-e-3-216}{216}), which was deduced from \textit{a priori} considerations as a probable relation between the quantity and the potential of a small component. When a liquid absorbs several gases at once, there will be several equations of the form of (\Go{g1-e-3-296}{296}), which will hold true simultaneously, and which we may regard as equivalent to equations (\Go{g1-e-3-217}{217}), (\Go{g1-e-3-218}{218}). The quantities $A$ and $C$ in (\Go{g1-e-3-216}{216}), with the corresponding quantities in (\Go{g1-e-3-217}{217}), (\Go{g1-e-3-218}{218}), were regarded as functions of the temperature and pressure, but since the potentials in liquids are but little affected by the pressure, we might anticipate that these quantities in the case of liquids might be regarded as functions of the temperature alone.

In regard to equations (\Go{g1-e-3-216}{216}), (\Go{g1-e-3-217}{217}), (\Go{g1-e-3-218}{218}), we may now observe that by (\Go{g1-e-3-264}{264}) and (\Go{g1-e-3-276}{276}) they are shown to hold true in ideal gases or gas-mixtures, not only for components which form only a small part of the whole gas-mixture, but without any such limitation, and not only approximately but absolutely. It is noticeable that in this case quantities $A$ and $C$ are functions of the temperature alone, and do not even depend upon the nature of the gaseous mass, except upon the particular component to which they relate. As all gaseous bodies are generally supposed to approximate to the laws of ideal gases when sufficiently rarefied, we may regard these equations as approximately valid for gaseous bodies in general when the density is sufficiently small. When the density of the gaseous mass is very great, but the separate density of the component in question is small, the equations will probably hold true, but the values of $A$ and $C$ may not be entirely independent of the pressure, or of the composition of the mass in respect to its principal components. These equations will also apply, as we have just seen, to the potentials in liquid bodies for components of which the density in the liquid is very small, whenever these components exist also in the gaseous state, and conform to the law of Henry. This seems to indicate that the law expressed by these equations has a very general application.

\SubsH{g1-3-s26}{\textit{Considerations relating to the Increase of Entropy due to the Mixture of Gases by Diffusion.}}

From equations (\Go{g1-e-3-278}{278}) we may easily calculate the increase of entropy which takes place when two different gases are mixed by diffusion, at a constant temperature and pressure. Let us suppose
\Pg{g1-166}{166}that the quantities of the gases are such that each occupies initially one half of the total volume. If we denote this volume by $V$, the increase of entropy will be
\[m_{1}a_{1} \log V + m_{2}a_{2} \log V - m_{1}a_{1} \log \frac{V}{2} - m_{2}a_{2} \log \frac{V}{2},\]
\begin{flalign*}&\text{or}&& (m_{1}a_{1} + m_{2}a_{2}) \log 2. &&\end{flalign*}
\begin{flalign*}&\text{Now}&& m_{1}a_{1} = \frac{pV}{2t},\quad\text{and}\quad m_{2}a_{2} = \frac{pV}{2t}. &&\end{flalign*}
Therefore the increase of entropy may be represented by the expression
\[\frac{pV}{t} \log 2. \tag*{\EqT{g1-e-3-297}(297)}\]

It is noticeable that the value of this expression does not depend upon the kinds of gas which are concerned, if the quantities are such as has been supposed, except that the gases which are mixed must be of different kinds. If we should bring into contact two masses of the same kind of gas, they would also mix, but there would be no increase of entropy. But in regard to the relation which this case bears to the preceding, we must bear in mind the following considerations. When we say that when two different gases mix by diffusion, as we have supposed, the energy of the whole remains constant, and the entropy receives a certain increase, we mean that the gases could be separated and brought to the same volume and temperature which they had at first by means of certain changes in external bodies, for example, by the passage of a certain amount of heat from a warmer to a colder body. But when we say that when two gas-masses of the same kind are mixed under similar circumstances there is no change of energy or entropy, we do not mean that the gases which have been mixed can be separated without change to external bodies. On the contrary, the separation of the gases is entirely impossible. We call the energy and entropy of the gas-masses when mixed the same as when they were unmixed, because we do not recognize any difference in the substance of the two masses. So when gases of different kinds are mixed, if we ask what changes in external bodies are necessary to bring the system to its original state, we do not mean a state in which each particle shall occupy more or less exactly the same position as at some previous epoch, but only a state which shall be undistinguishable from the previous one in its sensible properties. It is to states of systems thus incompletely defined that the problems of thermodynamics relate.

But if such considerations explain why the mixture of gas-masses
\Pg{g1-167}{167}of the same kind stands on a different footing from the mixture of gas-masses of different kinds, the fact is not less significant that the increase of entropy due to the mixture of gases of different kinds, in such a case as we have supposed, is independent of the nature of the gases.

Now we may without violence to the general laws of gases which are embodied in our equations suppose other gases to exist than such as actually do exist, and there does not appear to be any limit to the resemblance which there might be between two such kinds of gas. But the increase of entropy due to the mixing of given volumes of the gases at a given temperature and pressure would be independent of the degree of similarity or dissimilarity between them. We might also imagine the case of two gases which should be absolutely identical in all the properties (sensible and molecular) which come into play while they exist as gases either pure or mixed with each other, but which should differ in respect to the attractions between their atoms and the atoms of some other substances, and therefore in their tendency to combine with such substances. In the mixture of such gases by diffusion an increase of entropy would take place, although the process of mixture, dynamically considered, might be absolutely identical in its minutest details (even with respect to the precise path of each atom) with processes which might take place without any increase of entropy. In such respects, entropy stands strongly contrasted with energy. Again, when such gases have been mixed, there is no more impossibility of the separation of the two kinds of molecules in virtue of their ordinary motions in the gaseous mass without any especial external influence, than there is of the separation of a homogeneous gas into the same two parts into which it has once been divided, after these have once been mixed. In other words, the impossibility of an uncompensated decrease of entropy seems to be reduced to improbability.

There is perhaps no fact in the molecular theory of gases so well established as that the number of molecules in a given volume at a given temperature and pressure is the same for every kind of gas when in a state to which the laws of ideal gases apply. Hence the quantity $\frac{pV}{t}$ in (\Go{g1-e-3-297}{297}) must be entirely determined by the number of molecules which are mixed. And the increase of entropy is therefore determined by the number of these molecules and is independent of their dynamical condition and of the degree of difference between them.

The result is of the same nature when the volumes of the gases which are mixed are not equal, and when more than two kinds of gas are mixed. If we denote by $v_{1}$, $v_{2}$, etc., the initial volumes of the
\Pg{g1-168}{168}different kinds of gas, and by $V$ as before the total volume, the increase of entropy may be written in the form
\[\sum_{1}(m_{1}a_{1}) \log V - \sum_{1}(m_{1}a_{1} \log v_{1}).\]
And if we denote by $r_{1}$, $r_{2}$, etc., the numbers of the molecules of the several different kinds of gas, we shall have
\[r_{1} = Cm_{1}a_{1},\quad r_{2} = Cm_{2}a_{2},\ \quad \text{etc.,}\]
where $C$ denotes a constant. Hence
\[v_{1} : V :: m_{1}a_{1} : \sum_{1}(m_{1}a_{1}) :: r_{1} : \sum_{1}r_{1};\]
and the increase of entropy may be written
\[\frac{\sum_{1}r_{1} \log \sum_{1}r_{1} - \sum_{1}(r_{1} \log r_{1})}{C}. \tag*{\EqT{g1-e-3-298}(298)}\]

\SubsH{g1-3-s27}{\textit{The Phases of Dissipated Energy of an Ideal Gas-mixture with Components which are Chemically Related.}}

We will now pass to the consideration of the phases of dissipated energy (see page~\Go{g1-140}{140}) of an ideal gas-mixture, in which the number of the proximate components exceeds that of the ultimate.

Let us first suppose that an ideal gas-mixture has for proximate components the gases $G_{1}$, $G_{2}$, and $G_{3}$, the units of which are denoted by $\mathfrak{G}_{1}$, $\mathfrak{G}_{2}$, $\mathfrak{G}_{3}$, and that in ultimate analysis
\[\mathfrak{G}_{3} = \lambda_{1}\mathfrak{G}_{1} + \lambda_{2}\mathfrak{G}_{2}, \tag*{\EqT{g1-e-3-299}(299)}\]
$\lambda_{1}$ and $\lambda_{2}$ denoting positive constants, such that $\lambda_{1} + \lambda_{2} = 1$. The
phases which we are to consider are those for which the energy of the gas-mixture is a minimum for constant entropy and volume and constant quantities of $G_{1}$ and $G_{2}$, as determined in ultimate analysis. For such phases, by (\Go{g1-e-3-86}{86}),
\[\mu_{1}\delta m_{1} + \mu_{2} \delta m_{2} + \mu_{3} \delta m_{3} \geqq 0 \tag*{\EqT{g1-e-3-300}(300)}\]
for such values of the variations as do not affect the quantities of $G_{1}$ and $G_{2}$ as determined in ultimate analysis. Values of $\delta m_{1}$, $\delta m_{2}$, $\delta m_{3}$ proportional to $\lambda_{1}$, $\lambda_{2}$, $-1$, and only such, are evidently consistent with this restriction: therefore
\[\lambda_{1}\mu_{1} + \lambda_{2}\mu_{2} = \mu_{3}. \tag*{\EqT{g1-e-3-301}(301)}\]

If we substitute in this equation values of $\mu_{1}$, $\mu_{2}$, $\mu_{3}$ taken from (\Go{g1-e-3-276}{276}), we obtain, after arranging the terms and dividing by $t$,
\[\lambda_{1} a_{1} \log \frac{m_{1}}{v} + \lambda_{2} a_{2} \log \frac{m_{2}}{v} - a_{3} \log \frac{m_{3}}{v} = A + B \log t - \frac{C}{t}, \tag*{\EqT{g1-e-3-302}(302)}\]
where
\[A = \lambda_{1}H_{1} + \lambda_{2}H_{2} - H_{3} - \lambda_{1}c_{1} - \lambda_{2}c_{2} + c_{3} - \lambda_{1}a_{1} - \lambda_{2}a_{2} + a_{3}, \tag*{\EqT{g1-e-3-303}(303)}\]
\[B = \lambda_{1}c_{1} + \lambda_{2}c_{2} - c_{3}, \tag*{\EqT{g1-e-3-304}(304)}\]
\[C = \lambda_{1}E_{1} + \lambda_{2}E_{2} - E_{3}. \tag*{\EqT{g1-e-3-305}(305)}\]

\Pg{g1-169}{169}If we denote by $\beta_{1}$ and $\beta_{2}$ the volumes (determined under standard conditions of temperature and pressure) of the quantities of the gases $G_{1}$ and $G_{2}$ which are contained in a unit of volume of the gas $G_{3}$, we shall have
\[\beta_{1} = \frac{\lambda_{1}a_{1}}{a_{3}},\quad\text{and}\quad \beta_{2} = \frac{\lambda_{2}a_{2}}{a_{3}}, \tag*{\EqT{g1-e-3-306}(306)}\]
and (\Go{g1-e-3-302}{302}) will reduce to the form
\[\log \frac{m_{1}^{\beta_{1}} m_{2}^{\beta_{2}}}{m_{3}v^{\beta_{1} + \beta_{2} - 1}} = \frac{A}{a_{3}} + \frac{B}{a_{3}} \log t - \frac{C}{a_{3}t}. \tag*{\EqT{g1-e-3-307}(307)}\]

Moreover, as by (\Go{g1-e-3-277}{277})
\[pv = (a_{1}m_{1} + a_{2}m_{2} + a_{3}m_{3})t, \tag*{\EqT{g1-e-3-308}(308)}\]
we have on eliminating $v$
\[\log \frac{m_{1}^{\beta_{1}} m_{2}^{\beta_{2}} p^{\beta_{1} + \beta_{2} - 1}}{m_{3}(a_{1}m_{1} + a_{2}m_{2} + a_{3}m_{3})^{\beta_{1} + \beta_{2} - 1}} = \frac{A}{a_{3}} + \frac{B'}{a_{3}} \log t - \frac{C}{a_{3}t}, \tag*{\EqT{g1-e-3-309}(309)}\]
\begin{flalign*}&\text{where}&& B' = \lambda_{1}c_{1} + \lambda_{2}c_{2} - c_{3} + \lambda_{1}a_{1} + \lambda_{2}a_{2} - a_{3}. &&\tag*{\EqT{g1-e-3-310}(310)}\end{flalign*}

It will be observed that the quantities $\beta_{1}$, $\beta_{2}$ will always be positive and have a simple relation to unity, and that the value of $\beta_{1} + \beta_{2} - 1$ will be positive or zero, according as gas $G_{3}$ is formed of $G_{1}$ and $G_{2}$ with or without condensation. If we should assume, according to the rule often given for the specific heat of compound gases, that the thermal capacity at constant volume of any quantity of the gas $G_{3}$ is equal to the sum of the thermal capacities of the quantities which it contains of the gases $G_{1}$ and $G_{2}$, the value of $B$ would be zero. The heat evolved in the formation of a unit of the gas $G_{3}$ out of the gases $G_{1}$ and $G_{2}$, without mechanical action, is by (\Go{g1-e-3-283}{283}) and (\Go{g1-e-3-257}{257})
\[\lambda_{1}(c_{1}t + E_{1}) + \lambda_{2}(c_{2}t + E_{2}) - (c_{3}t + E_{3}),\]
\begin{flalign*}&\text{or}&& Bt + C, &&\end{flalign*}
which will reduce to $C$ when the above relation in regard to the specific heats is satisfied. In any case the quantity of heat thus evolved divided by $a_{3}t^2$ will be equal to the differential coefficient of the second member of equation (\Go{g1-e-3-307}{307}) with respect to $t$. Moreover, the heat evolved in the formation of a unit of the gas $G_{3}$ out of the gases $G_{1}$ and $G_{2}$ under constant pressure is \[Bt + C + \lambda_{1}a_{1}t + \lambda_{2}a_{2}t - a_{3}t = B't + C,\] which is equal to the differential coefficient of the second member of (\Go{g1-e-3-309}{309}) with respect to $t$, multiplied by $a_{3}t^2$.

It appears by (\Go{g1-e-3-307}{307}) that, except in the case when $\beta_{1} + \beta_{2} = 1$, for any given finite values of $m_{1}$, $m_{2}$, $m_{3},$ and $t$ (infinitesimal values being excluded as well as infinite), it will always be possible to assign such a finite value to $v$ that the mixture shall be in a state
\Pg{g1-170}{170}of dissipated energy. Thus, if we regard a mixture of hydrogen oxygen, and vapor of water as an ideal gas-mixture, for a mixture containing any given quantities of these three gases at any given temperature there will be a certain volume at which the mixture will be in a state of dissipated energy. In such a state no such phenomenon as explosion will be possible, and no formation of water by the action of platinum. (If the mass should be expanded beyond this volume, the only possible action of a catalytic agent would be to resolve the water into its components.) It may indeed be true that at ordinary temperatures, except when the quantity either of hydrogen or of oxygen is very small compared with the quantity of water, the state of dissipated energy is one of such extreme rarefaction as to lie entirely beyond our power of experimental verification. It is also to be noticed that a state of great rarefaction is so unfavorable to any condensation of the gases, that it is quite probable that the catalytic action of platinum may cease entirely at a degree of rarefaction far short of what is necessary for a state of dissipated energy. But with respect to the theoretical demonstration, such states of great rarefaction are precisely those to which we should suppose that the laws of ideal gas-mixtures would apply most perfectly.

But when the compound gas $G_{3}$ is formed of $G_{1}$ and $G_{2}$ without condensation (i.e., when $\beta_{1} + \beta_{2} = 1$), it appears from equation (\Go{g1-e-3-307}{307}) that the relation between $m_{1}$, $m_{2}$, and $m_{3}$ which is necessary for a phase of dissipated energy is determined by the temperature alone.

In any case, if we regard the total quantities of the gases $G_{1}$ and $G_{2}$ (as determined by the ultimate analysis of the gas-mixture), and also the volume, as constant, the quantities of these gases which appear uncombined in a phase of dissipated energy will increase with the temperature, if the formation of the compound $G_{3}$ \textit{without change of volume} is attended with evolution of heat. Also, if we regard the total quantities of the gases $G_{1}$ and $G_{2}$, and also the pressure, as constant, the quantities of these gases which appear uncombined in a phase of dissipated energy, will increase with the temperature, if the formation of the compound $G_{3}$ \textit{under constant pressure} is attended with evolution of heat. If $B = 0$ (a case, as has been seen, of especial importance), the heat obtained by the formation of a unit of $G_{3}$ out of $G_{1}$ and $G_{2}$ without change of volume or of temperature will be equal to $C$. If this quantity is positive, and the total quantities of the gases $G_{1}$ and $G_{2}$ and also the volume have given finite values, for an infinitesimal value of $t$ we shall have (for a phase of dissipated energy) an infinitesimal value either of $m_{1}$ or of $m_{2}$, and for an infinite value of $t$ we shall have finite (neither infinitesimal nor infinite) values of $m_{1}$, $m_{2}$, and $m_{3}$. But if we suppose the pressure instead of the volume to have a given finite value (with
\Pg{g1-171}{171}suppositions otherwise the same), we shall have for infinitesimal values of $t$ an infinitesimal value either of $m_{1}$ or $m_{2}$, and for infinite values of $t$ finite or infinitesimal values of $m_{3}$ according as $\beta_{1} + \beta_{2}$ is equal to or greater than unity.

The case which we have considered is that of a ternary gas-mixture, but our results may easily be generalized in this respect. In fact, whatever the number of component gases in a gas-mixture, if there are relations of equivalence in ultimate analysis between these components, such relations may be expressed by one or more equations of the form
\[\lambda_{1} \mathfrak{G}_{1} + \lambda_{2} \mathfrak{G}_{2} + \lambda_{3} \mathfrak{G}_{3} + \text{ \text{etc.} } = 0, \tag*{\EqT{g1-e-3-311}(311)}\]
where $\mathfrak{G}_{1}$, $\mathfrak{G}_{2}$, etc. denote the units of the various component gases, and $\lambda_{1}$, $\lambda_{2}$, etc. denote positive or negative constants such that $\sum_{1}\lambda_{1} = 0$. From (\Go{g1-e-3-311}{311}) with (\Go{g1-e-3-86}{86}) we may derive for phases of dissipated energy,
\[\lambda_{1} \mu_{1} + \lambda_{2} \mu_{2} + \lambda_{3} \mu_{3} + \text{etc.} = 0,\]
\begin{flalign*}&\text{or}&& \sum_{1}(\lambda_{1} \mu_{1}) = 0. &&\tag*{\EqT{g1-e-3-312}(312)}\end{flalign*}
Hence, by (\Go{g1-e-3-276}{276}),
\[\sum_{1}\left(\lambda_{1}a_{1}\log \frac{m_{1}}{v} \right) = A + B \log t - \frac{C}{t}, \tag*{\EqT{g1-e-3-313}(313)}\]
where $A$, $B$ and $C$ are constants determined by the equations
\[A = \sum_{1}(\lambda_{1}H_{1} - \lambda_{1}c_{1} - \lambda_{1}a_{1}), \tag*{\EqT{g1-e-3-314}(314)}\]
\[B = \sum_{1}(\lambda_{1}c_{1}), \tag*{\EqT{g1-e-3-315}(315)}\]
\[C = \sum_{1}(\lambda_{1}E_{1}). \tag*{\EqT{g1-e-3-316}(316)}\]
\begin{flalign*}&\text{Also, since}&& pv = \sum_{1}(a_{1}m_{1})t, &&\end{flalign*}
\[\sum_{1}(\lambda_{1}a_{1} \log m_{1}) - \sum(\lambda_{1}a_{1}) \log \sum_{1}(a_{1}m_{1}) + \sum(\lambda_{1}a_{1}) \log p = A + B' \log t - \frac{C}{t}, \tag*{\EqT{g1-e-3-317}(317)}\]
\begin{flalign*}&\text{where}&& B' = \sum_{1}(\lambda_{1}c_{1} + \lambda_{1}a_{1}). &&\tag*{\EqT{g1-e-3-318}(318)}\end{flalign*}
If there is more than one equation of the form (\Go{g1-e-3-311}{311}), we shall have more than one of each of the forms (\Go{g1-e-3-313}{313}) and (\Go{g1-e-3-317}{317}), which will hold true simultaneously for phases of dissipated energy.

It will be observed that the relations necessary for a phase of dissipated energy between the volume and temperature of an ideal gas-mixture, and the quantities of the components which take part in the chemical processes, and the pressure due to these components, are not affected by the presence of neutral gases in the gas-mixture.

From equations (\Go{g1-e-3-312}{312}) and (\Go{g1-e-3-234}{234}) it follows that if there is a phase of dissipated energy at any point in an ideal gas-mixture in equilibrium under the influence of gravity, the whole gas-mixture must consist of such phases.

\Pg{g1-172}{172}The equations of the phases of dissipated energy of a binary gas-mixture, the components of which are identical in substance, are comparatively simple in form. In this case the two components have the same potential, and if we write $\beta$ for $\frac{a_{1}}{a_{2}}$ (the ratio of the volumes of equal quantities of the two components under the same conditions of temperature and pressure), we shall have
\[\log \frac{m_{1}^\beta}{m_{2}v^{\beta - 1}} = \frac{A}{a_{2}} + \frac{B}{a_{2}} \log t - \frac{C}{a_{2}t}, \tag*{\EqT{g1-e-3-319}(319)}\]
\[\log \frac{m_{1}^\beta p^{\beta - 1}}{m_{2}(a_{1}m_{1} + a_{2}m_{2})^{\beta - 1}} = \frac{A}{a_{2}} + \frac{B'}{a_{2}} \log t - \frac{C}{a_{2}t}; \tag*{\EqT{g1-e-3-320}(320)}\]
\begin{flalign*}&\text{where}&& A = H_{1} - H_{2} - c_{1} + c_{2} - a_{1} + a_{2}, &&\tag*{\EqT{g1-e-3-321}(321)}\end{flalign*}
\[B = c_{1} - c_{2},\quad B' = c_{1} - c_{2} + a_{1} - a_{2}, \tag*{\EqT{g1-e-3-322}(322)}\]
\[C = E_{1} - E_{2}. \tag*{\EqT{g1-e-3-323}(323)}\]

\SubsH{g1-3-s28}{\textit{Gas-mixtures with Convertible Components.}}

The equations of the phases of dissipated energy of ideal gas-mixtures which have components of which some are identical in ultimate analysis to others have an especial interest in relation to the theory of gas-mixtures in which the components are not only thus equivalent, but are actually transformed into each other within the gas-mixture on variations of temperature and pressure, so that quantities of these (proximate) components are entirely determined, at least in any permanent phase of the gas-mixture, by the quantities of a smaller number of ultimate components, with the temperature and pressure. Such gas-mixtures may be distinguished as having \textit{convertible components}. The very general considerations adduced on pages~\Go{g1-138}{138}--\Go{g1-144}{144}, which are not limited in their application to gaseous bodies, suggest the hypothesis that the equations of the phases of dissipated energy of ideal gas-mixtures may apply to such gas-mixtures as have been described. It will, however, be desirable to consider the matter more in detail.

In the first place, if we consider the case of a gas-mixture which only differs from an ordinary ideal gas-mixture for which some of the components are equivalent in that there is perfect freedom in regard to the transformation of these components, it follows at once from the general formula of equilibrium (\Go{g1-e-3-1}{1}) or (\Go{g1-e-3-2}{2}) that equilibrium is only possible for such phases as we have called phases of dissipated energy, for which some of the characteristic equations have been deduced in the preceding pages.

If it should be urged, that regarding a gas-mixture which has convertible components as an ideal gas-mixture of which, for some reason,
\Pg{g1-173}{173}only a part of the phases are actually capable of existing, we might still suppose the particular phases which alone can exist to be determined by some other principle than that of the free convertibility of the components (as if, perhaps, the case were analogous to one of \textit{constraint} in mechanics), it may easily be shown that such a hypothesis is entirely untenable, when the quantities of the proximate components may be varied independently by suitable variations of the temperature and pressure, and of the quantities of the ultimate components, and it is admitted that the relations between the energy, entropy, volume, temperature, pressure, and the quantities of the several proximate components in the gas-mixture are the same as for an ordinary ideal gas-mixture, in which the components are not convertible. Let us denote the quantities of the $n'$ proximate components of a gas-mixture $A$ by $m_{1}$, $m_{2}$, etc., and the quantities of its $n$ ultimate components by $\mathsf{m}_{1}$, $\mathsf{m}_{2}$, etc. ($n$ denoting a number less than $n'$), and let us suppose that for this gas-mixture the quantities $\epsilon$, $\eta$, $v$, $t$, $p$, $m_{1}$, $m_{2}$, etc. satisfy the relations characteristic of an ideal gas-mixture, while the phase of the gas-mixture is entirely determined by the values of $\mathsf{m}_{1}$, $\mathsf{m}_{2}$, etc., with two of the quantities $\epsilon$, $\eta$, $v$, $t$, $p$. We may evidently imagine such an ideal gas-mixture $B$ having $n'$ components (not convertible), that every phase of $A$ shall correspond with one of $B$ in the values of $\epsilon$, $\eta$, $v$, $t$, $p$, $m_{1}$, $m_{2}$, etc. Now let us give to the quantities $\mathsf{m}_{1}$, $\mathsf{m}_{2}$, etc. in the gas-mixture $A$ any fixed values, and for the body thus defined let us imagine the $v -\eta - \epsilon$ surface (see page~\Go{g1-116}{116}) constructed; likewise for the ideal gas-mixture $B$ let us imagine the $v -\eta - \epsilon$ surface constructed for every set of values of $m_{1}$, $m_{2}$, etc. which is consistent with the given values of $\mathsf{m}_{1}$, $\mathsf{m}_{2}$, etc., i.e., for every body of which the \textit{ultimate} composition would be expressed by the given values of $\mathsf{m}_{1}$, $\mathsf{m}_{2}$, etc. It follows immediately from our supposition, that every point in the $v -\eta - \epsilon$ surface relating to $A$ must coincide with some point of one of the $v -\eta - \epsilon$ surfaces relating to $B$ not only in respect to position but also in respect to its tangent plane (which represents temperature and pressure); therefore the $v -\eta - \epsilon$ surface relating to $A$ must be tangent to the various $v -\eta - \epsilon$ surfaces relating to $B$, and therefore must be an envelop of these surfaces. From this it follows that the points which represent phases common to both gas-mixtures must represent the phases of dissipated energy of the gas-mixture $B$.

The properties of an ideal gas-mixture which are assumed in regard to the gas-mixture of convertible components in the above demonstration are expressed by equations (\Go{g1-e-3-277}{277}) and (\Go{g1-e-3-278}{278}) with the equation
\[\epsilon = \sum_{1}(c_{1}m_{1}t + m_{1}E_{1}). \tag*{\EqT{g1-e-3-324}(324)}\]
It is usual to assume in regard to gas-mixtures having convertible components that the convertibility of the components does not affect
\Pg{g1-174}{174}the relations (\Go{g1-e-3-277}{277}) and (\Go{g1-e-3-324}{324}). The same cannot be said of the equation (\Go{g1-e-3-278}{278}). But in a very important class of cases it will be sufficient if the applicability of (\Go{g1-e-3-277}{277}) and (\Go{g1-e-3-324}{324}) is admitted. The cases referred to are those in which in certain phases of a gas-mixture the components are convertible, and in other phases of the same proximate composition the components are not convertible, and the equations of an ideal gas-mixture hold true.

If there is only a single degree of convertibility between the components (i.e., if only a single kind of conversion, with its reverse, can take place among the components), it will be sufficient to assume, in regard to the phases in which conversion takes place, the validity of equation (\Go{g1-e-3-277}{277}) and of the following, which can be derived from (\Go{g1-e-3-324}{324}) by differentiation, and comparison with equation (\Go{g1-e-3-11}{11}), which expresses a necessary relation,
\[[t d\eta - pdv - \sum_{1}(c_{1}m_{1})dt]_{m} = 0.\footnotemark \tag*{\EqT{g1-e-3-325}(325)}\footnotetext{This notation is intended to indicate that $m_{1}$, $m_{2}$, etc. are regarded as constant.}\]
We shall confine our demonstration to this case. It will be observed that the physical signification of (\Go{g1-e-3-325}{325}) is that if the gas-mixture is subjected to such changes of volume and temperature as do not alter its proximate composition, the heat absorbed or yielded may be calculated by the same formula as if the components were not convertible.

Let us suppose the thermodynamic state of a gaseous mass $M$, of such a kind as has just been described, to be varied while within the limits within which the components are not convertible. (The quantities of the proximate components, therefore, as well as of the ultimate, are supposed constant.) If we use the same method of geometrical representation as before, the point representing the volume, entropy, and energy of the mass will describe a line in the $v-\eta - \epsilon$ surface of an ideal gas-mixture of inconvertible components, the form and position of this surface being determined by the proximate composition of $M$. Let us now suppose the same mass to be carried beyond the limit of inconvertibility, the variations of state after passing the limit being such as not to alter its proximate composition. It is evident that this will in general be possible. Exceptions can only occur when the limit is formed by phases in which the proximate composition is uniform. The line traced in the region of convertibility must belong to the same $v-\eta - \epsilon$ surface of an ideal gas-mixture of inconvertible components as before, continued beyond the limit of inconvertibility for the components of $M$, since the variations of volume, entropy, and energy are the same as would be possible if the components were not convertible. But it must also belong to the $v-\eta - \epsilon$ surface of the body $M$, which is here a gas-mixture of convertible\Pg{g1-175}{175} components. Moreover, as the inclination of each of these surfaces must indicate the temperature and pressure of the phases through which the body passes, these two surfaces must be tangent to each other along the line which has been traced. As the $v - \eta - \epsilon$ surface of the body $M$ in the region of convertibility must thus be tangent to all the surfaces representing ideal gas-mixtures of every possible proximate composition consistent with the ultimate composition of $M$, continued beyond the region of inconvertibility, in which alone their form and position may be capable of experimental demonstration, the former surface must be an envelop of the latter surfaces, and therefore a continuation of the surface of the phases of dissipated energy in the region of inconvertibility.

The foregoing considerations may give a measure of \textit{a priori} probability to the results which are obtained by applying the ordinary laws of ideal gas-mixtures to cases in which the components are convertible. It is only by experiments upon gases in phases in which their components are convertible that the validity of any of these results can be established.

The very accurate determinations of density which have been made for the peroxide of nitrogen enable us to subject some of our equations to a very critical test. That this substance in the gaseous state is properly regarded as a mixture of different gases can hardly be doubted, as the proportion of the components derived from its density on the supposition that one component has the molecular formula NO\textsubscript{2} and the other the formula N\textsubscript{2}O\textsubscript{4} is the same as that derived from the depth of the color on the supposition that the absorption of light is due to one of the components alone, and is proportioned to the separate density of that component.\footnote{Salet, ``Sur la coloration du peroxyde d'azote,'' \textit{Comptes Rendus}, vol.~lxvii. p.~488.}

MM. Sainte-Claire Deville and Troost\footnote{\textit{Comptes Rendus}, vol.~lxiv. p.~237.} have given a series of determinations of what we shall call the \textit{relative densities} of peroxide of nitrogen at various temperatures under atmospheric pressure. We use the term \textit{relative density} to denote what it is usual in treatises on chemistry to denote by the term \textit{density}, viz., the actual density of a gas divided by the density of a standard perfect gas at the same pressure and temperature, the standard gas being air, or more strictly, an ideal gas which has the same density as air at the zero of the centigrade scale and the pressure of one atmosphere. In order to test our equations by these determinations, it will be convenient to transform equation (\Go{g1-e-3-320}{320}), so as to give directly the relation between the relative density, the pressure, and the temperature.

As the density of the standard gas at any given temperature and
\Pg{g1-176}{176}pressure may by (\Go{g1-e-3-263}{263}) be expressed by the formula $\frac{p}{a_{s}t}$, the relative density of a binary gas-mixture may be expressed by
\[D = (m_{1} + m_{2}) \frac{a_{s}t}{pv}. \tag*{\EqT{g1-e-3-326}(326)}\]
\begin{flalign*}&\text{Now by (263)}&& a_{1}m_{1} + a_{2}m_{2} = \frac{pv}{t}. &&\tag*{\EqT{g1-e-3-327}(327)}\end{flalign*}
By giving to $m_{2}$ and $m_{1}$ successively the value zero in these equations, we obtain
\[D_{1} = \frac{a_{s}}{a_{1}},\quad D_{2} = \frac{a_{s}}{a_{2}}, \tag*{\EqT{g1-e-3-328}(328)}\]
where $D_{1}$ and $D_{2}$ denote the values of $D$ when the gas consists wholly of one or of the other component. If we assume that
\[D_{2} = 2D_{1}, \tag*{\EqT{g1-e-3-329}(329)}\]
\begin{flalign*}&\text{we shall have}&& a_{1} = 2a_{2}. &&\tag*{\EqT{g1-e-3-330}(330)}\end{flalign*}
From (\Go{g1-e-3-326}{326}) we have
\[m_{1} + m_{2} = D \frac{pv}{a_{s}t},\]
and from (\Go{g1-e-3-327}{327}), by (\Go{g1-e-3-328}{328}) and (\Go{g1-e-3-330}{330}),
\[2m_{1} + m_{2} = D_{2}\frac{pv}{a_{s}t} = 2D_{1} \frac{pv}{a_{s}t},\]
\begin{flalign*}&\text{whence}&& m_{1} = (D_{2} - D) \frac{pv}{a_{s}t}, &&\tag*{\EqT{g1-e-3-331}(331)}\end{flalign*}
\[m_{2} = 2 (D - D_{1})\frac{pv}{a_{s}t}. \tag*{\EqT{g1-e-3-332}(332)}\]
By (\Go{g1-e-3-327}{327}), (\Go{g1-e-3-331}{331}), and (\Go{g1-e-3-332}{332}) we obtain from (\Go{g1-e-3-320}{320})
\[\log \frac{(D_{2} - D)^2 p}{2(D - D_{1})a_{s}} = \frac{A}{a_{2}} + \frac{B'}{a_{2}} \log t - \frac{C}{a_{2}t}. \tag*{\EqT{g1-e-3-333}(333)}\]
This formula will be more convenient for purposes of calculation if we introduce common logarithms (denoted by $\log_{10}$) instead of hyperbolic, the temperature of the ordinary centigrade scale $t_{c}$ instead of the absolute temperature $t$, and the pressure in atmospheres $p_{at}$ instead of $p$ the pressure in a rational system of units. If we also add the logarithm of $a_{s}$ to both sides of the equation, we obtain
\[\log_{10} \frac{(D_{2} - D)^2 p_{at}}{2(D - D_{1})} = \mathsf{A} + \frac{B'}{a_{2}} \log_{10} (t_{c} + 273) - \frac{\mathsf{C}}{t_{c} + 273}, \tag*{\EqT{g1-e-3-334}(334)}\]
where $\mathsf{A}$ and $\mathsf{C}$ denote constants, the values of which are closely connected with those of $A$ and $C$.

From the molecular formulæ of peroxide of nitrogen NO\textsubscript{2} and $\mathrm{N_{2}O_{4}}$, we may calculate the relative densities
\[D_{1} = \frac{14 + 32}{2} .0691 = 1.589,\quad\text{and}\quad D_{2} = \frac{28 + 64}{2} .0691 = 3.178. \tag*{\EqT{g1-e-3-335}(335)}\]

\Pg{g1-177}{177}The determinations of MM. Deville and Troost are satisfactorily represented by the equation
\[\log_{10} \frac{(3.178 - D)^2 p_{at}}{2(D - 1.589)} = 9.47056 - \frac{3118.6}{t_{c} + 273}, \tag*{\EqT{g1-e-3-336}(336)}\]
\begin{flalign*}&\text{which gives}&& D = 3.178 + \Theta - \sqrt{\Theta (3.178 + \Theta)}, &&\end{flalign*}
\begin{flalign*}&\text{where}&& \log_{10} \Theta = 9.47056 - \frac{3118.6}{t_{c} + 273} - \log_{10}p_{at}. &&\end{flalign*}

In the first part of the following table are given in successive columns the temperature and pressure of the gas in the several experiments of MM. Deville and Troost, the relative densities calculated from these numbers by equation (\Go{g1-e-3-336}{336}), the relative densities as observed, and the difference of the observed and calculated relative densities. It will be observed that these differences are quite small, in no case reaching .03, and on the average scarcely exceeding .01. The significance of such correspondence in favour of the hypothesis by means of which equation (\Go{g1-e-3-336}{336}) has been established is of course diminished, by the fact that two constants in the equation have been determined from these experiments. If the same equation can be shown to give correctly the relative densities at other pressures than that for which the constants have been determined, such correspondence will be much more decisive.

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{|d{3.1}|c|d{1.3}|d{1.3}|d{1.3}|c|}
\hline
\multicolumn{1}{|c|}{$t_{\mathrm{c}}$} & $p_{\mathrm{at}}$ & \multicolumn{1}{c|}{\Th{$D$\\calculated\\by eq.~(\Go{g1-e-3-336}{336}).}} & \multicolumn{1}{c|}{\Th{$D$\\observed.}} & \multicolumn{1}{c|}{diff.} & Observers. \\
\hline
26.7 & $1$ & 2.676 & 2.65 & -.026 & D. \& T. \\
35.4 & $1$ & 2.524 & 2.53 & +.006 & D. \& T. \\
39.8 & $1$ & 2.443 & 2.46 & +.017 & D. \& T. \\
49.6 & $1$ & 2.256 & 2.27 & +.014 & D. \& T. \\
60.2 & $1$ & 2.067 & 2.08 & +.013 & D. \& T. \\
70.0 & $1$ & 1.920 & 1.92 & .000 & D. \& T. \\
80.6 & $1$ & 1.801 & 1.80 & -.001 & D. \& T. \\
90.0 & $1$ & 1.728 & 1.72 & -.008 & D. \& T. \\
100.1 & $1$ & 1.676 & 1.68 & +.004 & D. \& T. \\
111.3 & $1$ & 1.641 & 1.65 & +.009 & D. \& T. \\
121.5 & $1$ & 1.622 & 1.62 & -.002 & D. \& T. \\
135.0 & $1$ & 1.607 & 1.60 & -.007 & D. \& T. \\
154.0 & $1$ & 1.597 & 1.58 & -.017 & D. \& T. \\
183.2 & $1$ & 1.592 & 1.57 & -.022 & D. \& T. \\
\hline
97.5 & $1$ & 1.687 &  &  & \\
97.5 & $\tfrac{10450}{26397}$ & 1.631 & 1.783 & +.152 & P. \& W. \\
24.5 & $1$ & 2.711 &  &  & \\
24.5 & $\tfrac{18090}{42529}$ & 2.524 & 2.52 & -.004 & P. \& W. \\
11.3 & $1$ & 2.891 &  &  & \\
11.3 & $\tfrac{9265}{44205}$ & 2.620 & 2.645 & +.025 & P. \& W. \\
4.2 & $1$ & 2.964 &  &  & \\
4.2 & $\tfrac{6023}{35438}$ & 2.708 & 2.588 & -.120 & P. \& W. \\
\hline
\end{tabular}}

Messrs. Playfair and Wanklyn have published\footnote{\textit{Transactions of the Royal Society of Edinburgh,} vol.~xxii. p.~441.} four determinations of the relative density of peroxide of nitrogen at various temperatures
\Pg{g1-178}{178}when diluted with nitrogen. Since the relations expressed by equations (\Go{g1-e-3-319}{319}) and (\Go{g1-e-3-320}{320}) are not affected by the presence of a third gas which is different from the gases $G_{1}$ and $G_{2}$ (to which $m_{1}$ and $m_{2}$ relate) and neutral to them (see the remark at the foot of page~\Go{g1-171}{171}),---provided that we take $p$ to denote the pressure which we attribute to the gases $G_{1}$ and $G_{2}$, i.e., the total pressure diminished by the pressure which the third gas would exert if occupying alone the same space at the same temperature,---it follows that the relations expressed for peroxide of nitrogen by (\Go{g1-e-3-333}{333}), (\Go{g1-e-3-334}{334}), and (\Go{g1-e-3-336}{336}) will not be affected by the presence of free nitrogen, if the pressure expressed by $p$ or $p_{at}$ and contained implicitly in the symbol $D$ (see equation (\Go{g1-e-3-326}{326}) by which $D$ is defined) is understood to denote the total pressure diminished by the pressure due to the free nitrogen. The determinations of Playfair and Wanklyn are given in the latter part of the above table. The pressures given are those obtained by subtracting the pressure due to the free nitrogen from the total pressure. We may suppose such reduced pressures to have been used in the reduction of the observations by which the numbers in the column of observed relative densities were obtained. Besides the relative densities calculated by equation (\Go{g1-e-3-336}{336}) for the temperatures and (reduced) pressures of the observations, the table contains the relative densities calculated for the same temperatures and the pressure of one atmosphere.

The reader will observe that in the second and third experiments of Playfair and Wanklyn there is a very close accordance between the calculated and observed values of $D$, while in the second and fourth experiments there is a considerable difference. Now the weight to be attributed to the several determinations is very different. The quantities of peroxide of nitrogen which were used in the several experiments were respectively .2410, .5893, .3166, and .2016 grammes. For a rough approximation, we may assume that the probable errors of the relative densities are inversely proportional to these numbers. This would make the probable error of the first and fourth observations two or three times as great as that of the second and considerably greater than that of the third. We must also observe that in the first of these experiments, the observed relative density 1.783 is greater than 1.687, the relative density calculated by equation (\Go{g1-e-3-336}{336}) for the temperature of the experiment and the pressure of one atmosphere. Now the number 1.687 we may regard as established directly by the experiments of Deville and Troost. For in seven successive experiments in this part of the series the calculated relative densities differ from the observed by less than .01. If then we accept the numbers given by experiment, the effect of diluting the gas with nitrogen is to increase its relative density. As this result is entirely
\Pg{g1-179}{179}at variance with the facts observed in the case of other gases, and in the case of this gas at lower temperatures, as appears from the three other determinations of Playfair and Wanklyn, it cannot possibly be admitted on the strength of a single observation. The first experiment of this series cannot therefore properly be used as a test of our equations. Similar considerations apply with somewhat less force to the last experiment. By comparing the temperatures and pressures of the three last experiments with the observed relative densities, the reader may easily convince himself that if we admit the substantial accuracy of the determinations in the two first of these experiments (the second and third of the series, which have the greatest weight) the last determination of relative density 2.588 must be too small. In fact, it should evidently be greater than the number in the preceding experiment 2.645.

If we confine our attention to the second and third experiments of the series, the agreement is as good as could be desired. Nor will the admission of errors of .152 and .120 (certainly not large in determinations of this kind) in the first and fourth experiments involve any serious doubt of the substantial accuracy of the second and third, when the difference of weight of the determinations is considered. Yet it is much to be desired that the relation expressed by (\Go{g1-e-3-336}{336}), or with more generality by (\Go{g1-e-3-334}{334}), should be tested by more numerous experiments.

It should be stated that the numbers in the column of pressures are not quite accurate. In the experiments of Deville and Troost the gas was subject to the actual atmospheric pressure at the time of the experiment. This varied from 747 to 764 millimeters of mercury. The precise pressure for each experiment is not given. In the experiments of Playfair and Wanklyn the mixture of nitrogen and peroxide of nitrogen was subject to the actual atmospheric pressure at the time of the experiment. The numbers in the column of pressures express the fraction of the whole pressure which remains after subtracting the part due to the free nitrogen. But no indication is given in the published account of the experiments in regard to the height of the barometer. Now it may easily be shown that a variation of $\tfrac{13}{760}$ in the value of $p$ can in no case cause a variation of more than .005 in the value of $D$ as calculated by equation (\Go{g1-e-3-336}{336}). In any of the experiments of Playfair and Wanklyn a variation of more than 30\textsuperscript{mm} in the height of the barometer would be necessary to produce a variation of .01 in the value of $D$. The errors due to this source cannot therefore be very serious. They might have been avoided altogether in the discussion of the experiments of Deville and Troost by using instead of (\Go{g1-e-3-336}{336}) a formula expressing the relation between the relative density, the temperature, and the actual density, as the
\Pg{g1-180}{180}reciprocal of the latter quantity is given for each experiment of this series. It seemed best, however, to make a trifling sacrifice of accuracy for the sake of simplicity.

It might be thought that the experiments under discussion would be better represented by a formula in which the term containing $\log t$ (see equation (\Go{g1-e-3-333}{333})) was retained. But an examination of the figures in the table will show that nothing important can be gained in this respect, and there is hardly sufficient motive for adding another term to the formula of calculation. Any attempt to determine the \textit{real} values of $A$, $B'$ and $C$ in equation (\Go{g1-e-3-333}{333}) (assuming the absolute validity of such an equation for peroxide of nitrogen), from the experiments under discussion would be entirely misleading, as the reader may easily convince himself.

From equation (\Go{g1-e-3-336}{336}), however, the following conclusions may be deduced. By comparison with (\Go{g1-e-3-334}{334}) we obtain
\[\mathsf{A} + \frac{B'}{a_{2}} \log_{10} t - \frac{\mathsf{C}}{t} = 9.47056 - \frac{3118.6}{t},\]
which must hold true approximately between the temperatures 11\textsuperscript{C} and 90\textsuperscript{C}. (At higher temperatures the relative densities vary too slowly with the temperatures to afford a critical test of the accuracy of this relation.) By differentiation we obtain
\[\frac{MB'}{a_{2}t} + \frac{\mathsf{C}}{t^2} = \frac{3118.6}{t^2},\]
where $M$ denotes the modulus of the common system of logarithms. Now by comparing equations (\Go{g1-e-3-333}{333}) and (\Go{g1-e-3-334}{334}) we see that
\[\mathsf{C} = \frac{MC}{a_{2}} = .43429 \frac{C}{a_{2}}.\]
\begin{flalign*}&\text{Hence}&& B't + C = 7181 a_{2} = 3590 a_{1}, &&\end{flalign*}
which may be regarded as a close approximation at 40\textsuperscript{C} or 50\textsuperscript{C}, and a tolerable approximation between the limits of temperature above mentioned. Now $B't + C$ represents the heat evolved by the conversion of a unit of NO\textsubscript{2} into N\textsubscript{2}O\textsubscript{4} under constant pressure. Such conversion cannot take place at constant pressure without change of temperature, which renders the experimental verification of the last equation less simple. But since by equations (\Go{g1-e-3-322}{322})
\[B' = B + a_{1} - a_{2} = B + \tfrac{1}{2}a_{1},\]
we shall have for the temperature of 40\textsuperscript{C}
\[Bt + C = 3434 a_{1}.\]
Now $Bt + C$ represents the decrease of energy when a unit of NO\textsubscript{2} is transformed into $\mathrm{N_{2}O_{4}}$ without change of temperature. It therefore
\Pg{g1-181}{181}represents the excess of the heat evolved over the work done by external forces when a mass of the gas is compressed at constant temperature until a unit of NO\textsubscript{2} has been converted into $\mathrm{N_{2}O_{4}}$. This quantity will be constant if $B = 0$, i.e., if the specific heats at constant volume of NO\textsubscript{2} and $\mathrm{N_{2}O_{4}}$ are the same. This assumption would be more simple from a theoretical stand-point and perhaps safer than the assumption that $B' = 0$. If $B = 0$, $B' = a_{2}$. If we wish to embody this assumption in the equation between $D$, $p$, and $t$, we may substitute
\[6.5228 + \log_{10}(t_{c} + 273) - \frac{2977.4}{t_{c} + 273}\]
for the second member of equation (\Go{g1-e-3-336}{336}). The relative densities calculated by the equation thus modified from the temperatures and pressures of the experiments under discussion will not differ from those calculated from the unmodified equation by more than .002 in any case, or by more than .001 in the first series of experiments.

It is to be noticed that if we admit the validity of the volumetrical relation expressed by equation (\Go{g1-e-3-333}{333}), which is evidently equivalent to an equation between $p$, $t$, $v$, and $m$ (this letter denoting the quantity of the gas without reference to its molecular condition), or if we admit the validity of the equation only between certain limits of temperature and for densities less than a certain limit of density, and also admit that between the given limits of temperature the specific heat of the gas at constant volume may be regarded as a constant quantity when the gas is sufficiently rarefied to be regarded as consisting wholly of NO\textsubscript{2},---or, to speak without reference to the molecular state of the gas, when it is rarefied until its relative density $D$ approximates to its limiting value $D_{1}$,---we must also admit the validity (within the same limits of temperature and density) of all the calorimetrical relations which belong to ideal gas-mixtures with convertible components. The premises are evidently equivalent to this,---that we may imagine an ideal gas with convertible components such that between certain limits of temperature and above a certain limit of density the relation between $p$, $t$, and $v$ shall be the same for a unit of this ideal gas as for a unit of peroxide of nitrogen, and for a very great value of $v$ (within the given limits of temperature) the thermal capacity at constant volume of the ideal and actual gases shall be the same. Let us regard $t$ and $v$ as independent variables; we may let these letters and $p$ refer alike to the ideal and real gases, but we must distinguish the entropy $\eta '$ of the ideal gas from the entropy $\eta$ of the real gas. Now by (\Go{g1-e-3-88}{88})
\[\frac{d\eta}{dv} = \frac{dp}{dt}, \tag*{\EqT{g1-e-3-337}(337)}\]
\begin{flalign*}&\text{therefore}&& \frac{d}{dv} \frac{d\eta}{dt} = \frac{d}{dt} \frac{d\eta}{dv} = \frac{d}{dt} \frac{dp}{dt} = \frac{d^2 p}{dt^2}. &&\tag*{\EqT{g1-e-3-338}(338)}\end{flalign*}
\Pg{g1-182}{182}Since a similar relation will hold true for $\eta '$, we obtain
\[\frac{d}{dv} \frac{d\eta}{dt} = \frac{d}{dv} \frac{d\eta '}{dt}, \tag*{\EqT{g1-e-3-339}(339)}\]
which must hold true within the given limits of temperature and density. Now it is granted that
\[\frac{d\eta}{dt} = \frac{d\eta '}{dt} \tag*{\EqT{g1-e-3-340}(340)}\]
for very great values of $v$ at any temperature within the given limits (for the two members of the equation represent the thermal capacities at constant volume of the real and ideal gases divided by $t$), hence, in virtue of (\Go{g1-e-3-339}{339}), this equation must hold true in general within the given limits of temperature and density. Again, as an equation like (\Go{g1-e-3-337}{337}) will hold true of $\eta '$, we shall have
\[\frac{d\eta}{dv} = \frac{d\eta '}{dv}. \tag*{\EqT{g1-e-3-341}(341)}\]
From the two last equations it is evident that in all calorimetrical relations the ideal and real gases are identical. Moreover the energy and entropy of the ideal gas are evidently so far arbitrary that we may suppose them to have the same values as in the real gas for any given values of $t$ and $v$. Hence the entropies of the two gases are the same within the given limits; and on account of the necessary relation
\[d\epsilon = t d\eta - pdv,\]
the energies of the two gases are in like manner identical. Hence the fundamental equation between the energy, entropy, volume, and quantity of matter must be the same for the ideal gas as for the actual.

We may easily form a fundamental equation for an ideal gas-mixture with convertible components, which shall relate only to the phases of equilibrium. For this purpose, we may use the equations of the form (\Go{g1-e-3-312}{312}) to eliminate from the equation of the form (\Go{g1-e-3-273}{273}), which expresses the relation between the pressure, the temperature, and the potentials for the proximate components, as many of the potentials as there are equations of the former kind, leaving the potentials for those components which it is convenient to regard as the ultimate components of the gas-mixture.

In the case of a binary gas-mixture with convertible components, the components will have the same potential, which may be denoted by $\mu$, and the fundamental equation will be
\[p = a_{1}L_{1}t^{\frac{c_{1} + a_{1}}{a_{1}}} e^{\frac{\mu - E_{1}}{a_{1}t}} + a_{2}L_{2}t^{\frac{c_{2} + a_{2}}{a_{2}}} e^{\frac{\mu - E_{2}}{a_{2}t}}, \tag*{\EqT{g1-e-3-342}(342)}\]
\begin{flalign*}&\text{where}&& L_{1} = e^{\frac{H_{1} - c_{1} - a_{1}}{a_{1}}},\quad L_{2} = e^{\frac{H_{2} - c_{2} - a_{2}}{a_{2}}}. &&\tag*{\EqT{g1-e-3-343}(343)}\end{flalign*}
\Pg{g1-183}{183}From this equation, by differentiation and comparison with (\Go{g1-e-3-98}{98}), we obtain
\[\frac{\eta}{v} = L_{1} \left(c_{1} + a_{1} - \frac{\mu - E_{1}}{t} \right)t^{\frac{c_{1}}{a_{1}}}e^{\frac{\mu - E_{1}}{a_{1}t}} + L_{2} \left(c_{2} + a_{2} - \frac{\mu - E_{2}}{t} \right)t^{\frac{c_{2}}{a_{2}}}e^{\frac{\mu - E_{2}}{a_{2}t}}, \tag*{\EqT{g1-e-3-344}(344)}\]
\[\frac{m}{v} = L_{1}t^{\frac{c_{1}}{a_{1}}} e^{\frac{\mu - E_{1}}{a_{1}t}} + L_{2}t^{\frac{c_{2}}{a_{2}}} e^{\frac{\mu - E_{2}}{a_{2}t}}. \tag*{\EqT{g1-e-3-345}(345)}\]
From the general equation (\Go{g1-e-3-93}{93}) with the preceding equations the following is easily obtained,---
\[\frac{\epsilon}{v} = L_{1}(c_{1}t + E_{1})t^{\frac{c_{1}}{a_{1}}}e^{\frac{\mu - E_{1}}{a_{1}t}} + L_{2}(c_{2}t + E_{2})t^{\frac{c_{2}}{a_{2}}}e^{\frac{\mu - E_{2}}{a_{2}t}}. \tag*{\EqT{g1-e-3-346}(346)}\]
We may obtain the relation between $p$, $t$, $v$, and $m$ by eliminating $\mu$ from (\Go{g1-e-3-342}{342}) and (\Go{g1-e-3-345}{345}). For this purpose we may proceed as follows. From (\Go{g1-e-3-342}{342}) and (\Go{g1-e-3-345}{345}) we obtain
\[p - a_{2}t \frac{m}{v} = (a_{1} - a_{2})L_{1}t^{\frac{c_{1} + a_{1}}{a_{1}}}e^{\frac{\mu - E_{1}}{a_{1}t}}, \tag*{\EqT{g1-e-3-347}(347)}\]
\[a_{1}t \frac{m}{v} - p = (a_{1} - a_{2}) L_{2}t^{\frac{c_{2} + a_{2}}{a_{2}}}e^{\frac{\mu - E_{2}}{a_{2}t}}; \tag*{\EqT{g1-e-3-348}(348)}\]
and from these equations we obtain
\[\begin{aligned}[b] & a_{1}\log\left(p - a_{2}t\frac{m}{v}\right) - a_{2}\log\left(a_{1}t\frac{m}{v} - p\right) = (a_{1} - a_{2})\log(a_{1} - a_{2}) \\ & \qquad + a_{1}\log L_{1} - a_{2}\log L_{2} + (c_{1} - c_{2} + a_{1} - a_{2})\log t - \frac{E_{1} - E_{2}}{t}.\end{aligned} \tag*{\EqT{g1-e-3-349}(349)}\]
(In the particular case when $a_{1} = 2a_{2}$ this equation will be equivalent to (\Go{g1-e-3-333}{333}).) By (\Go{g1-e-3-347}{347}) and (\Go{g1-e-3-348}{348}) we may easily eliminate $\mu$ from (\Go{g1-e-3-346}{346}).

The reader will observe that the relations thus deduced from the fundamental equation (\Go{g1-e-3-342}{342}) without any reference to the different components of the gaseous mass are equivalent to those which relate to the phases of dissipated energy of a binary gas-mixture with components which are equivalent in substance but not convertible, except that the equations derived from (\Go{g1-e-3-342}{342}) do not give the quantities of the proximate components, but relate solely to those properties which are capable of direct experimental verification without the aid of any theory of the constitution of the gaseous mass.

The practical application of these equations is rendered more simple by the fact that the ratio $a_{1} : a_{2}$ will always bear a simple relation to unity. When $a_{1}$ and $a_{2}$ are equal, if we write $a$ for their common value, we shall have by (\Go{g1-e-3-342}{342}) and (\Go{g1-e-3-345}{345})
\[pv = amt, \tag*{\EqT{g1-e-3-350}(350)}\]
\Pg{g1-184}{184}and by (\Go{g1-e-3-345}{345}) and (\Go{g1-e-3-346}{346})
\[\frac{\epsilon}{m} = \frac{L_{1}(c_{1}t + E_{1}) + L_{2}(c_{2}t + E_{2}) t^{\frac{c_{2} - c_{1}}{a}}e^{\frac{E_{1} - E_{2}}{at}}}{L_{1} + L_{2}t^{\frac{c_{2} - c_{1}}{a}} e^{\frac{E_{1} - E_{2}}{at}}}. \tag*{\EqT{g1-e-3-351}(351)}\]
By this equation we may calculate directly the amount of heat required to raise a given quantity of the gas from one given temperature to another at constant volume. The equation shows that the amount of heat will be independent of the volume of the gas. The heat necessary to produce a given change of temperature in the gas at constant pressure, may be found by taking the difference of the values of $\chi$, as defined by equation (\Go{g1-e-3-89}{89}), for the initial and final states of the gas. From (\Go{g1-e-3-89}{89}), (\Go{g1-e-3-350}{350}), and (\Go{g1-e-3-351}{351}) we obtain
\[\frac{\chi}{m} = \frac{L_{1}(c_{1}t + at + E_{1}) + L_{2}(c_{2}t + at + E_{2}) t^{\frac{c_{2} - c_{1}}{a}}e^{\frac{E_{1} - E_{2}}{at}}}{L_{1} + L_{2}t^{\frac{c_{2} - c_{1}}{a}} e^{\frac{E_{1} - E_{2}}{at}}}. \tag*{\EqT{g1-e-3-352}(352)}\]
By differentiation of the two last equations we may obtain directly the specific heats of the gas at constant volume and at constant pressure.

The fundamental equation of an ideal ternary gas-mixture with a single relation of convertibility between its components is
\[\begin{aligned}[b]p & = a_{1}e^{\frac{H_{1} - c_{1} - a_{1}}{a_{1}}} t^{\frac{c_{1} + a_{1}}{a_{1}}} e^{\frac{\mu_{1} - E_{1}}{a_{1}t}} + a_{2}e^{\frac{H_{2} - c_{2} - a_{2}}{a_{2}}} t^{\frac{c_{2} + a_{2}}{a_{2}}} e^{\frac{\mu_{2} - E_{2}}{a_{2}t}} \\ & \qquad + a_{3}e^{\frac{H_{3} - c_{3} - a_{3}}{a_{3}}} t^{\frac{c_{3} + a_{3}}{a_{3}}} e^{\frac{\lambda_{1} \mu_{1} + \lambda_{2} \mu_{2} - E_{3}}{a_{3}t}},\end{aligned} \tag*{\EqT{g1-e-3-353}(353)}\]
where $\lambda_{1}$ and $\lambda_{2}$ have the same meaning as on page~\Go{g1-168}{168}.

\SecH{g1-3-s29}{The Conditions of Internal and External Equilibrium for Solids in contact with Fluids with regard to all possible States of Strain of the Solids.\footnote{[Here ends what was printed of the paper in 1875 and 1876.]}}

In treating of the physical properties of a solid, it is necessary to consider its \textit{state of strain}. A body is said to be \textit{strained} when the relative position of its parts is altered, and by its \textit{state of strain} is meant its state in respect to the relative position of its parts. We have hitherto considered the equilibrium of solids only in the case in which their state of strain is determined by pressures having the same values in all directions about any point. Let us now consider the subject without this limitation.

If $x'$, $y'$, $z'$ are the rectangular co-ordinates of a point of a solid body in any completely determined state of strain, which we shall call
\Pg{g1-185}{185}the \textit{state of reference}, and $x$, $y$, $z$, the rectangular co-ordinates of the same point of the body in the state in which its properties are the subject of discussion, we may regard $x$, $y$, $z$ as functions of $x'$, $y'$, $z'$, the form of the functions determining the second state of strain. For brevity, we may sometimes distinguish the variable state, to which $x$, $y$, $z$ relate, and the constant state (state of reference) to which $x'$, $y'$, $z'$ relate, as the \textit{strained} and \textit{unstrained} states; but it must be remembered that these terms have reference merely to the change of form or \textit{strain} determined by the functions which express the relations of $x$, $y$, $z$ and $x'$, $y'$, $z'$, and do not imply any particular physical properties in either of the two states, nor prevent their possible coincidence. The axes to which the co-ordinates $x$, $y$, $z$ and $x'$, $y'$, $z'$ relate will be distinguished as the axes of $X$, $Y$, $Z$ and $X'$, $Y'$, $Z'$. It is not necessary, nor always convenient, to regard these systems of axes as identical, but they should be similar, i.e., capable of superposition.

The state of strain of any element of the body is determined by the values of the differential coefficients of $x$, $y,$ and $z$ with respect to $x'$, $y'$, and $z'$; for changes in the values of $x$, $y$, $z$, when the differential coefficients remain the same, only cause motions of translation of the body. When the differential coefficients of the first order do not vary sensibly except for distances greater than the radius of sensible molecular action, we may regard them as completely determining the state of strain of any element. There are nine of these differential coefficients, viz.,
\[\left.\begin{array}{@{}LLL@{}}\frac{dx}{dx'},\quad & \frac{dx}{dy'},\quad & \frac{dx}{dz'},\quad \\\noalign{\vskip 6pt} \frac{dy}{dx'},\quad & \frac{dy}{dy'},\quad & \frac{dy}{dz'},\quad \\\noalign{\vskip 6pt} \frac{dz}{dx'},\quad & \frac{dz}{dy'},\quad & \frac{dz}{dz'}.\quad\end{array}\right\} \tag*{\EqT{g1-e-3-354}(354)}\]
It will be observed that these quantities determine the orientation of the element as well as its strain, and both these particulars must be given in order to determine the nine differential coefficients. Therefore, since the orientation is capable of three independent variations, which do not affect the strain, the strain of the element, considered without regard to directions in space, must be capable of six independent variations.

The physical state of any given element of a solid in any unvarying state of strain is capable of one variation, which is produced by addition or subtraction of heat. If we write $\epsilon_{V'}$ and $\eta_{V'}$ for the energy and entropy of the element divided by its volume in the state of reference, we shall have for any constant state of strain
\[\delta \epsilon_{V'} = t \delta \eta_{V'}.\]
\Pg{g1-186}{186}But if the strain varies, we may consider $\epsilon_{V'}$ as a function of $\eta_{V'}$ and the nine quantities in (\Go{g1-e-3-354}{354}), and may write
\[\begin{aligned} \delta\epsilon_{V'} = t\,\delta\eta_{V'} & + X_{X'}\,\delta\frac{dx}{dx'} + X_{Y'}\,\delta\frac{dx}{dy'} + X_{Z'}\,\delta\frac{dx}{dz'} \\ & + Y_{X'}\,\delta\frac{dy}{dx'} + Y_{Y'}\,\delta\frac{dy}{dy'} + Y_{Z'}\,\delta\frac{dy}{dz'} \\ & + Z_{X'}\,\delta\frac{dz}{dx'} + Z_{Y'}\,\delta\frac{dz}{dy'} + Z_{Z'}\,\delta\frac{dz}{dz'},\end{aligned} \tag*{\EqT{g1-e-3-355}(355)}\]
where $X_{X'},\ldots Z_{Z'}$ denote the differential coefficients of $\epsilon_{V'}$ taken with respect to $\frac{dx}{dx'},\ldots \frac{dz}{dz'}.$ The physical signification of these quantities
will be apparent, if we apply the formula to an element which in the state of reference is a right parallelopiped having the edges $dx'$, $dy'$, $dz'$, and suppose that in the strained state the face in which $x'$ has the smaller constant value remains fixed, while the opposite face is moved parallel to the axis of $X$. If we also suppose no heat to be imparted to the element, we shall have, on multiplying by $dx' dy' dz'$,
\[\delta \epsilon_{V'}dx' dy' dz' = X_{X'} \delta \frac{dx}{dx'} dx' dy' dz'.\]
Now the first member of this equation evidently represents the work done upon the element by the surrounding elements; the second member must therefore have the same value. Since we must regard the forces acting on opposite faces of the elementary parallelopiped as equal and opposite, the whole work done will be zero except for the face which moves parallel to $X$. And since $\delta \frac{dx}{dx'}dx'$ represents the distance moved by this face, $X_{X'} dy' dz'$ must be equal to the component parallel to $X$ of the force acting upon this face. In general, therefore, if by the positive side of a surface for which $x'$ is constant we understand the side on which $x'$ has the greater value, we may say that $X_{X'}$ denotes the component parallel to $X$ of the force exerted by the matter on the positive side of a surface for which $x'$ is constant upon the matter on the negative side of that surface per unit of the surface measured in the state of reference. The same may be said, \textit{mutatis mutandis}, of the other symbols of the same type.

It will be convenient to use $\textstyle \sum$ and $\textstyle \sum '$ to denote summation with respect to quantities relating to the axes $X$, $Y$, $Z$, and to the axes $X'$, $Y'$, $Z'$, respectively. With this understanding we may write
\[\delta \epsilon_{V'} = t \delta \eta_{V'} + \textstyle \sum \sum ' \displaystyle \left(X_{X'} \delta \frac{dx}{dx'} \right). \tag*{\EqT{g1-e-3-356}(356)}\]
This is the complete value of the variation of $\epsilon_{V'}$ for a given element of the solid. If we multiply by $dx' dy' dz'$, and take the integral for
\Pg{g1-187}{187}the whole body, we shall obtain the value of the variation of the total energy of the body, when this is supposed invariable in substance. But if we suppose the body to be increased or diminished in substance at its surface (the increment being continuous in nature and state with the part of the body to which it is joined), to obtain the complete value of the variation of the energy of the body, we must add the integral
\[\int \epsilon_{V'} \delta N' Ds'\]
in which $Ds'$ denotes an element of the surface measured in the state of reference, and $\delta N'$ the change in position of this surface (due to the substance added or taken away) measured normally and outward in the state of reference. The complete value of the variation of the intrinsic energy of the solid is therefore
\[\iiint t \delta \eta_{V'} dx' dy' dz' + \iiint \textstyle \sum \sum^{\prime} \displaystyle \left(X_{X'} \delta \frac{dx}{dx'} \right) dx' dy' dz' + \int \epsilon_{V'} \delta N' Ds'. \tag*{\EqT{g1-e-3-357}(357)}\]
This is entirely independent of any supposition in regard to the homogeneity of the solid.

To obtain the conditions of equilibrium for solid and fluid masses in contact, we should make the variation of the energy of the whole equal to or greater than zero. But since we have already examined the conditions of equilibrium for fluids, we need here only seek the conditions of equilibrium for the interior of a solid mass and for the surfaces where it comes in contact with fluids. For this it will be necessary to consider the variations of the energy of the fluids only so far as they are immediately connected with the changes in the solid. We may suppose the solid with so much of the fluid as is in close proximity to it to be enclosed in a fixed envelop, which is impermeable to matter and to heat, and to which the solid is firmly attached wherever they meet. We may also suppose that in the narrow space or spaces between the solid and the envelop, which are filled with fluid, there is no motion of matter or transmission of heat across any surfaces which can be generated by moving normals to the surface of the solid, since the terms in the condition of equilibrium relating to such processes may be cancelled on account of the internal equilibrium of the fluids. It will be observed that this method is perfectly applicable to the case in which a fluid mass is entirely enclosed in a solid. A detached portion of the envelop will then be necessary to separate the great mass of the fluid from the small portion adjacent to the solid, which alone we have to consider. Now the variation of the energy of the fluid mass will be, by equation (\Go{g1-e-3-13}{13}),
\[\int^F t \delta D\eta - \int^{F} p \delta Dv + \textstyle \sum_{1} \displaystyle \int^F \mu_{1} \delta Dm_{1}, \tag*{\EqT{g1-e-3-358}(358)}\]
where $\int^F$ denotes an integration extending over all the elements of
\Pg{g1-188}{188}the fluid (within the envelop), and $\textstyle \sum_{1}$ denotes a summation with regard to those independently variable components of the fluid of which the solid is composed. Where the solid does not consist of substances which are components, actual or possible (see page~\Go{g1-64}{64}), of the fluid, this term is of course to be cancelled.

If we wish to take account of gravity, we may suppose that it acts in the negative direction of the axis of $Z$. It is evident that the variation of the energy due to gravity for the whole mass considered is simply
\[\iiint g \Gamma ' \delta z dx' dy' dz', \tag*{\EqT{g1-e-3-359}(359)}\]
where $g$ denotes the force of gravity, and $\Gamma '$ the density of the element in the state of reference, and the triple integration, as before, extends throughout the solid.

We have, then, for the general condition of equilibrium,
\[\begin{aligned}[b] & \iiint t\,\delta\eta_{V'}\,dx'\,dy'\,dz' + \iiint \textstyle\sum\sum{}'\displaystyle\left(X_{X'}\,\delta\frac{dx}{dx'}\right)dx'\,dy'\,dz' + \iiint g\Gamma'\,\delta z\,dx'\,dy'\,dz' \\ & \qquad + \int \epsilon_{V'}\,\delta N'\,Ds' + \int^F t\,\delta D\eta - \int^F p\,\delta Dv + \textstyle\sum_{1}\displaystyle\int^F \mu_{1}\,\delta Dm_{1} \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-360}(360)}\]
The equations of condition to which these variations are subject are:

\noindent (1) that which expresses the constancy of the total entropy,
\[\iiint \delta \eta_{V'} dx' dy' dz' + \int \eta_{V'} \delta N' Ds' + \int^F \delta D\eta = 0; \tag*{\EqT{g1-e-3-361}(361)}\]
(2) that which expresses how the value of $\delta Dv$ for any element of the fluid is determined by changes in the solid,
\[\delta Dv = - (\alpha \delta x + \beta \delta y + \gamma \delta z)Ds - v_{V'} \delta N' Ds', \tag*{\EqT{g1-e-3-362}(362)}\]
where $\alpha$, $\beta$, $\gamma$ denote the direction cosines of the normal to the surface of the body in the state to which $x$, $y$, $z$ relate, $Ds$ the element of the surface in this state corresponding to $Ds'$ in the state of reference, and $v_{V'}$ the volume of an element of the solid divided by its volume in the state of reference;

\noindent (3) those which express how the values of $\delta Dm_{1}$, $\delta Dm_{2}$, etc. for any element in the fluid are determined by the changes in the solid,
\[\left.\begin{array}{@{}L@{}}\delta Dm_{1} = - \Gamma_{1}' \delta N' Ds', \\\noalign{\vskip 2pt} \delta Dm_{2} = - \Gamma_{2}' \delta N' Ds', \\\noalign{\vskip 2pt} \text{etc.,}\end{array}\right\} \tag*{\EqT{g1-e-3-363}(363)}\]
where $\Gamma_{1}'$, $\Gamma_{2}'$, etc. denote the separate densities of the several components in the solid in the state of reference.

Now, since the variations of entropy are independent of all the other variations, the condition of equilibrium (\Go{g1-e-3-360}{360}), considered with regard to the equation of condition (\Go{g1-e-3-361}{361}), evidently requires that throughout the whole system
\[t = \text{const.} \tag*{\EqT{g1-e-3-364}(364)}\]
\Pg{g1-189}{189}We may therefore use (\Go{g1-e-3-361}{361}) to eliminate the fourth and fifth integrals from (\Go{g1-e-3-360}{360}). If we multiply (\Go{g1-e-3-362}{362}) by $p$, and take the integrals for the whole surface of the solid and for the fluid in contact with it, we obtain the equation
\[\int^F p \delta Dv = -\int p (\alpha \delta x + \beta \delta y + \gamma \delta z) Ds - \int pv_{V'} \delta N' Ds', \tag*{\EqT{g1-e-3-365}(365)}\]
by means of which we may eliminate the sixth integral from (\Go{g1-e-3-360}{360}). If we add equations (\Go{g1-e-3-363}{363}) multiplied respectively by $\mu_{1}$, $\mu_{2}$, etc., and take the integrals, we obtain the equation
\[\textstyle \sum_{1} \displaystyle \int^F \mu_{1} \delta Dm_{1} = -\int \textstyle \sum_{1} \displaystyle (\mu_{1} \Gamma_{1}') \delta N' Ds', \tag*{\EqT{g1-e-3-366}(366)}\]
by means of which we may eliminate the last integral from (\Go{g1-e-3-360}{360}).

The condition of equilibrium is thus reduced to the form
\[\begin{aligned}[b] & \iiint \textstyle\sum\sum{}'\displaystyle\left(X_{X'}\,\delta\frac{dx}{dx'}\right)dx'\,dy'\,dz' + \iiint g\Gamma'\,\delta z\,dx'\,dy'\,dz' \\ & \qquad + \int \epsilon_{V'}\,\delta N'\,Ds' - \int t\eta_{V'}\,\delta N'\,Ds' + \int p(\alpha\,\delta x + \beta\,\delta y + \gamma\,\delta z)\,Ds \\ & \qquad\qquad + \int pv_{V'}\,\delta N'\,Ds' - \int \textstyle\sum_{1}\displaystyle(\mu_{1}\Gamma_{1}')\,\delta N'\,Ds' \geqq 0,\end{aligned} \tag*{\EqT{g1-e-3-367}(367)}\]
in which the variations are independent of the equations of condition, and in which the only quantities relating to the fluids are $p$ and $\mu_{1}$, $\mu_{2}$, etc.

Now by the ordinary method of the calculus of variations, if we write $\alpha '$, $\beta '$, $\gamma '$ for the direction-cosines of the normal to the surface of the solid in the state of reference, we have
\[\iiint X_{X'} \delta \frac{dx}{dx'} dx' dy' dz' = \int \alpha ' X_{X'} \delta x Ds' - \iiint \frac{dX_{X'}}{dx'} \delta x dx' dy' dz', \tag*{\EqT{g1-e-3-368}(368)}\]
with similar expressions for the other parts into which the first integral in (\Go{g1-e-3-367}{367}) may be divided. The condition of equilibrium is thus reduced to the form
\[\begin{aligned}[b] & -\iiint \textstyle\sum\sum{}'\displaystyle\left(\frac{dX_{X'}}{dx'}\,\delta x\right)dx'\,dy'\,dz' + \iiint g\Gamma'\,\delta z\,dx'\,dy'\,dz' \\ & \qquad + \int \textstyle\sum\sum{}'\displaystyle(\alpha'X_{X'}\,\delta x)\,Ds' + \int p\textstyle\sum\displaystyle(\alpha\,\delta x)\,Ds \\ & \qquad\qquad + \int [\epsilon_{V'} - t\eta_{V'} + pv_{V'} - \textstyle\sum_{1}\displaystyle(\mu_{1}\Gamma_{1}')]\,\delta N'\,Ds' \geqq 0.\end{aligned} \tag*{\EqT{g1-e-3-369}(369)}\]

It must be observed that if the solid mass is not continuous throughout in nature and state, the surface-integral in (\Go{g1-e-3-368}{368}), and therefore the first surface-integral in (\Go{g1-e-3-369}{369}), must be taken to apply not only to the external surface of the solid, but also to every surface of discontinuity within it, and that with reference to each of the two masses separated by the surface. To satisfy the condition of
\Pg{g1-190}{190}equilibrium, as thus understood, it is necessary and sufficient that throughout the solid mass
\[\textstyle \sum \sum ' \displaystyle \left(\frac{dX_{X'}}{dx'}\delta x \right) - g \Gamma ' \delta z = 0; \tag*{\EqT{g1-e-3-370}(370)}\]
that throughout the surfaces where the solid meets the fluid
\[Ds' \textstyle \sum \sum ' \displaystyle (\alpha ' X_{X'}\delta x) + Dsp \textstyle \sum \displaystyle (\alpha \delta x)= 0, \tag*{\EqT{g1-e-3-371}(371)}\]
\begin{flalign*}&\text{and}&& [\epsilon_{V'} - t\eta_{V'} + pv_{V'} - \textstyle \sum_{1} \displaystyle (\mu_{1} \Gamma_{1}')] \delta N' \geqq 0; &&\tag*{\EqT{g1-e-3-372}(372)}\end{flalign*}
and that throughout the internal surfaces of discontinuity \[\textstyle \sum \sum ' \displaystyle (\alpha ' X_{X'} \delta x)_{1} + \textstyle \sum \sum ' \displaystyle (\alpha ' X_{X'} \delta x)_{2} = 0, \tag*{\EqT{g1-e-3-373}(373)}\] where the suffixed numerals distinguish the expressions relating to the masses on opposite sides of a surface of discontinuity.

Equation (\Go{g1-e-3-370}{370}) expresses the mechanical conditions of internal equilibrium for a continuous solid under the influence of gravity. If we expand the first term, and set the coefficients of $\delta x$, $\delta y$, and $\delta z$ separately equal to zero, we obtain
\[\left.\begin{array}{@{}L@{}}\frac{dX_{X'}}{dx'} + \frac{dX_{Y'}}{dy'} + \frac{dX_{Z'}}{dz'} = 0, \\\noalign{\vskip 6pt} \frac{dY_{X'}}{dx'} + \frac{dY_{Y'}}{dy'} + \frac{dY_{Z'}}{dz'} = 0, \\\noalign{\vskip 6pt} \frac{dZ_{X'}}{dx'} + \frac{dZ_{Y'}}{dy'} + \frac{dZ_{Z'}}{dz'} = g \Gamma '.\end{array}\right\} \tag*{\EqT{g1-e-3-374}(374)}\]
The first member of any one of these equations multiplied by $dx' dy' dz'$ evidently represents the sum of the components parallel to one of the axes $X$, $Y$, $Z$ of the forces exerted on the six faces of the element $dx' dy' dz'$ by the neighboring elements.

As the state which we have called the state of reference is arbitrary, it may be convenient for some purposes to make it coincide with the state to which $x$, $y$, $z$ relate, and the axes $X'$, $Y'$, $Z'$ with the axes $X$, $Y$, $Z$. The values of $X_{X'},\ldots Z_{Z'}$ on this particular supposition may be represented by the symbols $X_{X},\ldots Z_{Z}$. Since
\[X_{Y'} = \frac{d\epsilon_{V'}}{d \frac{dx}{dy'}},\quad\text{and}\quad Y_{X'} = \frac{d\epsilon_{V'}}{d \frac{dy}{dx'}},\]
and since, when the states, $x$, $y$, $z$ and $x'$ $y'$ $z'$ coincide, and the axes $X$, $Y$, $Z,$ and $X'$, $Y'$, $Z'$, $d\frac{dx}{dy'}$ and $d \frac{dy}{dx'}$ represent displacements which differ only by a rotation, we must have
\[X_{Y} = Y_{X}, \tag*{\EqT{g1-e-3-375}(375)}\]
and for similar reasons,
\[Y_{Z} = Z_{Y},\quad Z_{X} = X_{Z}. \tag*{\EqT{g1-e-3-376}(376)}\]
\Pg{g1-191}{191}The six quantities $X_{X}$, $Y_{Y}$, $Z_{Z}$, $X_{Y}$ or $Y_{X}$, $Y_{Z}$ or $Z_{Y}$, and $Z_{X}$ or $X_{Z}$ are called the \textit{rectangular components of stress}, the three first being the \textit{longitudinal stresses} and the three last the \textit{shearing stresses}. The mechanical conditions of internal equilibrium for a solid under the influence of gravity may therefore be expressed by the equations
\[\left.\begin{array}{@{}L@{}}\frac{dX_{X}}{dx} + \frac{dX_{Y}}{dy} + \frac{dX_{Z}}{dz} = 0, \\\noalign{\vskip 6pt} \frac{dY_{X}}{dx} + \frac{dY_{Y}}{dy} + \frac{dY_{Z}}{dz} = 0, \\\noalign{\vskip 6pt} \frac{dZ_{X}}{dx} + \frac{dZ_{Y}}{dy} + \frac{dZ_{Z}}{dz} = g \Gamma ,\end{array}\right\} \tag*{\EqT{g1-e-3-377}(377)}\]
where $\Gamma$ denotes the density of the element to which the other symbols relate. Equations (\Go{g1-e-3-375}{375}), (\Go{g1-e-3-376}{376}) are rather to be regarded as expressing necessary relations (when $X_{X},\ldots Z_{Z}$ are regarded as internal forces determined by the state of strain of the solid) than as expressing conditions of equilibrium. They will hold true of a solid which is not in equilibrium,---of one, for example, through which vibrations are propagated,---which is not the case with equations (\Go{g1-e-3-377}{377}).

Equation (\Go{g1-e-3-373}{373}) expresses the mechanical conditions of equilibrium for a surface of discontinuity within the solid. If we set the coefficients of $\delta x$, $\delta y$, $\delta z$, separately equal to zero we obtain
\[\left.\begin{array}{@{}L@{}}(\alpha ' X_{X'} + \beta ' X_{Y'} + \gamma ' X_{Z'})_{1} + (\alpha ' X_{X'} + \beta ' X_{Y'} + \gamma ' X_{Z'})_{2} = 0, \\\noalign{\vskip 2pt} (\alpha ' Y_{X'} + \beta ' Y_{Y'} + \gamma ' Y_{Z'})_{1} + (\alpha ' Y_{X'} + \beta ' Y_{Y'} + \gamma ' Y_{Z'})_{2} = 0, \\\noalign{\vskip 2pt} (\alpha ' Z_{X'} + \beta ' Z_{Y'} + \gamma ' Z_{Z'})_{1} + (\alpha ' Z_{X'} + \beta ' Z_{Y'} + \gamma ' Z_{Z'})_{2} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-378}(378)}\]
Now when the $\alpha '$, $\beta '$, $\gamma '$ represent the direction-cosines of the normal in the state of reference on the positive side of any surface within the solid, an expression of the form
\[\alpha ' X_{X'} + \beta ' X_{Y'} + \gamma ' X_{Z'} \tag*{\EqT{g1-e-3-379}(379)}\]
represents the component parallel to $X$ of the force exerted upon the surface in the strained state by the matter on the positive side per unit of area measured in the state of reference. This is evident from the consideration that in estimating the force upon any surface we may substitute for the given surface a broken one consisting of elements for each of which either $x'$ or $y'$ or $z'$ is constant. Applied to a surface bounding a solid, or any portion of a solid which may not be continuous with the rest, when the normal is drawn outward as usual, the same expression taken negatively represents the component parallel to $X$ of the force exerted upon the surface (per unit of surface measured in the state of reference) by the interior of the solid, or of the portion considered. Equations (\Go{g1-e-3-378}{378}) therefore express the condition that the force exerted upon the surface of
\Pg{g1-192}{192}discontinuity by the matter on one side and determined by its state of strain shall be equal and opposite to that exerted by the matter on the other side. Since
\[(\alpha ')_{1} = -(\alpha ')_{2},\quad (\beta ')_{1} = -(\beta ')_{2},\quad (\gamma ')_{1} = -(\gamma ')_{2},\]
we may also write
\[\left.\begin{array}{@{}L@{}}\alpha ' (X_{X'})_{1} + \beta ' (X_{Y'})_{1} + \gamma ' (X_{Z'})_{1} = \alpha ' (X_{X'})_{2} + \beta ' (X_{Y'})_{2} + \gamma ' (X_{Z'})_{2}, \\\noalign{\vskip 2pt} \text{etc.,}\end{array}\right\} \tag*{\EqT{g1-e-3-380}(380)}\]
where the signs of $\alpha '$, $\beta '$, $\gamma '$ may be determined by the normal on either side of the surface of discontinuity.

Equation (\Go{g1-e-3-371}{371}) expresses the mechanical condition of equilibrium for a surface where the solid meets a fluid. It involves the separate equations
\[\left.\begin{array}{@{}L@{}}\alpha ' X_{X'} + \beta ' X_{Y'} + \gamma ' X_{Z'} = -\alpha p \frac{Ds}{Ds'}, \\\noalign{\vskip 6pt} \alpha ' Y_{X'} + \beta ' Y_{Y'} + \gamma ' Y_{Z'} = -\beta p \frac{Ds}{Ds'}, \\\noalign{\vskip 6pt} \alpha ' Z_{X'} + \beta ' Z_{Y'} + \gamma ' Z_{Z'} = -\gamma p \frac{Ds}{Ds'},\end{array}\right\} \tag*{\EqT{g1-e-3-381}(381)}\]
the fraction $\frac{Ds}{Ds'}$ denoting the ratio of the areas of the same element of the surface in the strained and unstrained states of the solid. These equations evidently express that the force exerted by the interior of the solid upon an element of its surface, and determined by the strain of the solid, must be normal to the surface and equal (but acting in the opposite direction) to the pressure exerted by the fluid upon the same element of surface.

If we wish to replace $\alpha$ and $Ds$ by $\alpha '$, $\beta '$, $\gamma',$ and the quantities which express the strain of the element, we may make use of the following considerations. The product $\alpha Ds$ is the projection of the element $Ds$ on the $Y$-$Z$ plane. Now since the ratio $\frac{Ds}{Ds'}$ is independent of the form of the element, we may suppose that it has any convenient form. Let it be bounded by the three surfaces $x' = \text{const.}$, $y' = \text{const.}$, $z' = \text{const.}$, and let the parts of each of these surfaces included by the two others with the surface of the body be denoted by $L$, $M$, and $N$, or by $L'$, $M'$, and $N'$, according as we have reference to the strained or unstrained state of the body. The areas of $L'$, $M'$, and $N'$ are evidently $\alpha ' Ds'$, $\beta ' Ds'$, and $\gamma ' Ds'$; and the sum of the projections of $L$, $M$, and $N$ upon any plane is equal to the projection of $Ds$ upon that plane, since $L$, $M$, and $N$ with $Ds$ include a solid figure. (In propositions of this kind the \textit{sides} of surfaces must be distinguished. If the normal to $Ds$ falls outward from the small solid figure, the normals to $L$, $M$, and $N$ must fall inward, and \textit{vice versa}.) Now $L'$ is a right-angled triangle of which the perpendicular sides may be called $dy'$ and $dz'$.
\Pg{g1-193}{193}The projection of $L$ on the $Y$-$Z$ plane will be a triangle, the angular points of which are determined by the co-ordinates
\[y, z; y + \frac{dy}{dy'}dy', z + \frac{dz}{dy'}dy'; y + \frac{dy}{dz'}dz', z + \frac{dz}{dz'}dz';\]
the area of such a triangle is
\[\tfrac{1}{2}\left(\frac{dy}{dy'} \frac{dz}{dz'} - \frac{dz}{dy'} \frac{dy}{dz'}\right)dy'dz',\]
or, since $\tfrac{1}{2}dy'dz'$ represents the area of $L'$,
\[\left(\frac{dy}{dy'} \frac{dz}{dz'} - \frac{dz}{dy'} \frac{dy}{dz'} \right)\alpha ' Ds'.\]
(That this expression has the proper sign will appear if we suppose for the moment that the strain vanishes.) The areas of the projections of $M$ and $N$ upon the same plane will be obtained by changing $y'$, $z'$ and $\alpha '$ in this expression into $z'$, $x'$, and $\beta '$, and into $x'$, $y',$ and $\gamma '$. The sum of the three expressions may be substituted for $\alpha Ds$ in (\Go{g1-e-3-381}{381}).

We shall hereafter use $\textstyle \sum '$ to denote the sum of the three terms obtained by rotary substitutions of quantities relating to the axes $X'$, $Y'$, $Z'$ (i.e., by changing $x'$, $y'$, $z'$ into $y'$, $z'$, $x',$ and into $z'$, $x'$, $y',$ with similar changes in regard to $\alpha '$, $\beta '$, $\gamma ',$ and other quantities relating to these axes), and $\textstyle \sum$ to denote the sum of the three terms obtained by similar rotary changes of quantities relating to the axes $X$, $Y$, $Z$. This is only an extension of our previous use of these symbols.

With this understanding, equations (\Go{g1-e-3-381}{381}) may be reduced to the form
\[\left.\begin{array}{@{}L@{}}\textstyle \sum ' \displaystyle (\alpha ' X_{X'}) + p \textstyle \sum ' \displaystyle \left \lbrace \alpha ' \left(\frac{dy}{dy'}\frac{dz}{dz'} - \frac{dz}{dy'}\frac{dy}{dz'}\right) \right \rbrace = 0, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-382}(382)}\]

The formula (\Go{g1-e-3-372}{372}) expresses the additional condition of equilibrium which relates to the dissolving of the solid, or its growth without discontinuity. If the solid consists entirely of substances which are actual components of the fluid, and there are no passive resistances which impede the formation or dissolving of the solid, $\delta N'$ may have either positive or negative values, and we must have
\[\epsilon_{V'} - t \eta_{V'} - pv_{V'} = \textstyle \sum_{1} \displaystyle (\mu_{1} \Gamma_{1}'). \tag*{\EqT{g1-e-3-383}(383)}\]
But if some of the components of the solid are only possible components (see page~\Go{g1-64}{64}) of the fluid, $\delta N'$ is incapable of positive values, as the quantity of the solid cannot be increased, and it is sufficient for equilibrium that
\[\epsilon_{V'} - t \eta_{V'} + p_{V'} \leqq \textstyle \sum_{1} \displaystyle (\mu_{1} \Gamma_{1}'). \tag*{\EqT{g1-e-3-384}(384)}\]

To express condition (\Go{g1-e-3-383}{383}) in a form independent of the state of reference, we may use $\epsilon_{V}$, $\eta_{V}$, $\Gamma_{1}$, etc., to denote the densities of
\Pg{g1-194}{194}energy, of entropy, and of the several component substances in the \textit{variable} state of the solid. We shall obtain, on dividing the equation by $v_{V'}$,
\[\epsilon_{V} - t \eta_{V} + p = \textstyle \sum_{1} \displaystyle (\mu_{1} \Gamma_{1}). \tag*{\EqT{g1-e-3-385}(385)}\]
It will be remembered that the summation relates to the several components of the solid. If the solid is of uniform composition throughout, or if we only care to consider the contact of the solid and the fluid at a single point, we may treat the solid as composed of a single substance. If we use $\mu_{1}$ to denote the potential for this substance in the fluid, and $\Gamma$ to denote the density of the solid in the variable state ($\Gamma '$, as before denoting its density in the state of reference), we shall have
\[\epsilon_{V'} - t \eta_{V'} + pv_{V'} = \mu_{1}\Gamma ', \tag*{\EqT{g1-e-3-386}(386)}\]
\begin{flalign*}&\text{and}&& \epsilon_{V} - t \eta_{V} + p = \mu_{1}\Gamma. &&\tag*{\EqT{g1-e-3-387}(387)}\end{flalign*}

To fix our ideas in discussing this condition, let us apply it to the case of a solid body which is homogeneous in nature and in state of strain. If we denote by $\epsilon$, $\eta$, $v,$ and $m$, its energy, entropy, volume, and mass, we have
\[\epsilon - t\eta + pv = \mu_{1}m. \tag*{\EqT{g1-e-3-388}(388)}\]

Now the mechanical conditions of equilibrium for the surface where a solid meets a fluid require that the traction upon the surface determined by the state of strain of the solid shall be normal to the surface. This condition is always satisfied with respect to three surfaces at right angles to one another. In proving this well-known proposition, we shall lose nothing in generality, if we make the state of reference, which is arbitrary, coincident with the state under discussion, the axes to which these states are referred being also coincident. We shall then have, for the normal component of the traction per unit of surface across any surface for which the direction-cosines of the normal are $\alpha$, $\beta$, $\gamma$ (compare (\Go{g1-e-3-379}{379}), and for the notation $X_{X}$, etc., page~\Go{g1-190}{190}),
\[\begin{array}{@{}LL@{}}S = & \alpha (\alpha X_{X} + \beta X_{Y} + \gamma X_{Z}) \\\noalign{\vskip 2pt} & + \beta (\alpha Y_{X} + \beta Y_{Y} + \gamma Y_{Z}) \\\noalign{\vskip 2pt} & + \gamma (\alpha Z_{X} + \beta Z_{Y} + \gamma Z_{Z}),\end{array}\]
or, by (\Go{g1-e-3-375}{375}), (\Go{g1-e-3-376}{376}),
\[S = \alpha^2 X_{X} + \beta^2 Y_{Y} + \gamma^2 Z_{Z} + 2 \alpha \beta X_{Y} + 2 \beta \gamma Y_{Z} + 2 \gamma \alpha Z_{X}. \tag*{\EqT{g1-e-3-389}(389)}\]
We may also choose any convenient directions for the co-ordinate axes. Let us suppose that the direction of the axis of $X$ is so chosen that the value of $S$ for the surface perpendicular to this axis is as great as for any other surface, and that the direction of the axis of $Y$ (supposed at right angles to $X$) is such that the value of $S$ for the
\Pg{g1-195}{195}surface perpendicular to it is as great as for any other surface passing through the axis of $X$. Then, if we write $\frac{dS}{d\alpha}$, $\frac{dS}{d\beta}$, $\frac{dS}{d\gamma}$ for the differential coefficients derived from the last equation by treating $\alpha$, $\beta$, and $\gamma$ as \textit{independent} variables,
\[\frac{dS}{d\alpha}d\alpha + \frac{dS}{d\beta}d\beta + \frac{dS}{d\gamma}d\gamma = 0,\]
\begin{align*}&\text{when}\qquad \alpha d\alpha + \beta d\beta + \gamma d\gamma = 0, \\ &\text{and}\qquad \alpha = 1,\quad \beta = 0,\quad \gamma = 0. \\ &\text{That is,}\qquad \frac{dS}{d\beta} = 0,\ \text{and}\ \frac{dS}{d\gamma} = 0, \\ &\text{when}\qquad \alpha = 1,\quad \beta = 0,\quad \gamma = 0. \\ &\text{Hence}\qquad X_{Y} = 0,\quad\text{and}\quad Z_{X} = 0. \tag*{\EqT{g1-e-3-390}(390)} \\ &\text{Moreover,}\qquad \frac{dS}{d\beta}d\beta + \frac{dS}{d\gamma}d\gamma = 0, \\ &\text{when}\qquad \alpha = 0,\quad d\alpha = 0, \\ &\beta d\beta + \gamma d\gamma = 0, \\ &\text{and}\qquad \beta = 1,\quad \gamma = 0. \\ &\text{Hence}\qquad Y_{Z} = 0. \tag*{\EqT{g1-e-3-391}(391)}\end{align*}
Therefore, when the co-ordinate axes have the supposed directions, which are called the \textit{principal axes of stress}, the rectangular components of the traction across any surface ($\alpha$, $\beta$, $\gamma$) are by (\Go{g1-e-3-379}{379})
\[\alpha X_{X}, \beta Y_{Y}, \gamma Z_{Z}. \tag*{\EqT{g1-e-3-392}(392)}\]

Hence, the traction across any surface will be normal to that surface,---

(1), when the surface is perpendicular to a principal axis of stress;

(2), if two of the \textit{principal tractions} $X_{X}$, $Y_{Y}$, $Z_{Z}$ are equal, when the surface is perpendicular to the plane containing the two corresponding axes (in this case the traction across any such surface is equal to the common value of the two principal tractions);

(3), if the principal tractions are all equal, the traction is normal and constant for all surfaces.

It will be observed that in the second and third cases the positions of the principal axes of stress are partially or wholly indeterminate (so that these cases may be regarded as included in the first), but the values of the principal tractions are always determinate, although not always different.

If, therefore, a solid which is homogeneous in nature and in state of strain is bounded by six surfaces perpendicular to the principal axes of stress, the mechanical conditions of equilibrium for these surfaces may be satisfied by the contact of fluids having the proper pressures
\Pg{g1-196}{196}(see (\Go{g1-e-3-381}{381})), which will in general be different for the different pairs of opposite sides, and may be denoted by $p'$, $p''$, $p'''$. (These pressures are equal to the principal tractions of the solid taken negatively.) It will then be necessary for equilibrium with respect to the tendency of the solid to dissolve that the potential for the substance of the solid in the fluids shall have values $\mu_{1}'$, $\mu_{1}''$, $\mu_{1}''',$ determined by the equations
\[\epsilon - t\eta + p'v = \mu_{1}' m, \tag*{\EqT{g1-e-3-393}(393)}\]
\[\epsilon - t\eta + p''v = \mu_{1}'' m, \tag*{\EqT{g1-e-3-394}(394)}\]
\[\epsilon - t\eta + p'''v = \mu_{1}''' m. \tag*{\EqT{g1-e-3-395}(395)}\]
These values, it will be observed, are entirely determined by the nature and state of the solid, and their differences are equal to the differences of the corresponding pressures divided by the density of the solid.

It may be interesting to compare one of these potentials, as $\mu_{1}'$, with the potential (for the same substance) in a fluid of the same temperature $t$ and pressure $p'$ which would be in equilibrium with the same solid subjected on all sides to the uniform pressure $p'$. If we write $[\epsilon]_{p'}$, $[\eta]_{p'}$, $[v]_{p'},$ and $[\mu_{1}]_{p'}$ for the values which $\epsilon$, $\eta$, $v,$ and $\mu_{1}$ would receive on this supposition, we shall have
\[[\epsilon]_{p'} - t[\eta]_{p'} + p' [v]_{p'} = [\mu_{1}]_{p'}m. \tag*{\EqT{g1-e-3-396}(396)}\]
Subtracting this from (\Go{g1-e-3-393}{393}), we obtain
\[\epsilon - [\epsilon]_{p'} - t\eta + t[\eta]_{p'} + p'v - p' [v]_{p'} = \mu_{1}m - [\mu_{1}]_{p'}m. \tag*{\EqT{g1-e-3-397}(397)}\]
Now it follows immediately from the definitions of energy and entropy that the first four terms of this equation represent the work spent upon the solid in bringing it from the state of hydrostatic stress to the other state without change of temperature, and $p'v - p'[v]_{p'}$ evidently denotes the work done in displacing a fluid of pressure $p'$ surrounding the solid during the operation. Therefore, the first number of the equation represents the total work done in bringing the solid \textit{when surrounded by a fluid of pressure} $p'$ from the state of hydrostatic stress $p'$ to the state of stress $p'$, $p''$, $p'''$. This quantity is necessarily positive, except of course in the limiting case when $p' = p'' = p'''$. If the quantity of matter of the solid body be unity, the increase of the potential in the fluid on the side of the solid on which the pressure remains constant, which will be necessary to maintain equilibrium, is equal to the work done as above described. Hence, $\mu_{1}'$ is greater than $[\mu_{1}]_{p'}$, and for similar reasons $\mu_{1}''$ is greater than the value of the potential which would be necessary for equilibrium if the solid were subjected to the uniform pressure $p''$, and $\mu_{1}'''$ greater than that which would be necessary for equilibrium if the solid were subjected to the uniform pressure $p'''$. That is (if we
\Pg{g1-197}{197}adapt our language to what we may regard as the most general case, viz., that in which the fluids contain the substance of the solid but are not wholly composed of that substance), the fluids in equilibrium with the solid are all supersaturated with respect to the substance of the solid, except when the solid is in a state of hydrostatic stress; so that if there were present in any one of these fluids any small fragment of the same kind of solid subject to the hydrostatic pressure of the fluid, such a fragment would tend to increase. Even when no such fragment is present, although there must be perfect equilibrium so far as concerns the tendency of the solid to dissolve or to increase by the accretion of similarly strained matter, yet the presence of the solid which is subject to the distorting stresses, will doubtless facilitate the commencement of the formation of a solid of hydrostatic stress upon its surface, to the same extent, perhaps, in the case of an amorphous body, as if it were itself subject only to hydrostatic stress. This may sometimes, or perhaps generally, make it a necessary condition of equilibrium in cases of contact between a fluid and an amorphous solid which can be formed out of it, that the solid at the surface where it meets the fluid shall be sensibly in a state of hydrostatic stress.

But in the case of a solid of continuous crystalline structure, subjected to distorting stresses and in contact with solutions satisfying the conditions deduced above, although crystals of hydrostatic stress would doubtless commence to form upon its surface (if the distorting stresses and consequent supersaturation of the fluid should be carried too far), before they would commence to be formed within the fluid or on the surface of most other bodies, yet within certain limits the relations expressed by equations (\Go{g1-e-3-393}{393})--(\Go{g1-e-3-395}{395}) must admit of realization, especially when the solutions are such as can be easily supersaturated.\footnote{The effect of distorting stresses in a solid on the phenomena of crystallization and liquefaction, as well as the effect of change of hydrostatic pressure common to the solid and liquid, was first described by Professor James Thomson. See \textit{Trans. R. S. Edin.}, vol.~xvi, p.~575; and \textit{Proc. Roy. Soc.}, vol.~xi, p.~473, or \textit{Phil. Mag.}, ser.~4, vol.~xxiv, p.~395.}

It may be interesting to compare the variations of $p$, the pressure in the fluid which determines in part the stresses and the state of strain of the solid, with other variations of the stresses or strains in the solid, with respect to the relation expressed by equation (\Go{g1-e-3-388}{388}). To examine this point with complete generality, we may proceed in the following manner.

Let us consider so much of the solid as has in the state of reference the form of a cube, the edges of which are equal to unity, and parallel to the co-ordinate axes. We may suppose this body to be homogeneous in nature and in state of strain both in its state of
\Pg{g1-198}{198}reference and in its variable state. (This involves no loss of generality, since we may make the unit of length as small as we choose.) Let the fluid meet the solid on one or both of the surfaces for which $Z'$ is constant. We may suppose these surfaces to remain perpendicular to the axis of $Z$ in the variable state of the solid, and the edges in which $y'$ and $z'$ are both constant to remain parallel to the axis of $X$. It will be observed that these suppositions only fix the position of the strained body relatively to the co-ordinate axes, and do not in any way limit its state of strain.

It follows from the suppositions which we have made that
\[\frac{dz}{dx'} = \text{const.} = 0,\quad \frac{dz}{dy'} = \text{const.} = 0,\quad \frac{dy}{dx'} = \text{const.} = 0; \tag*{\EqT{g1-e-3-398}(398)}\]
\begin{flalign*}&\text{and}&& X_{Z'} = 0,\quad Y_{Z'} = 0,\quad Z_{Z'} = -p \frac{dx}{dx'} \frac{dy}{dy'}. &&\tag*{\EqT{g1-e-3-399}(399)}\end{flalign*}
Hence, by (\Go{g1-e-3-355}{355}),
\[d\epsilon_{V'} = t d\eta_{V'} + X_{X'}d\frac{dx}{dx'} + X_{Y'}d\frac{dx}{dy'} + Y_{Y'}d\frac{dy}{dy'} - p\frac{dx}{dx'}\frac{dy}{dy'}d\frac{dz}{dz'}. \tag*{\EqT{g1-e-3-400}(400)}\]
Again, by (\Go{g1-e-3-388}{388}),
\[d\epsilon = t d\eta + \eta dt - pdv - vdp + md\mu_{1}. \tag*{\EqT{g1-e-3-401}(401)}\]

Now the suppositions which have been made require that
\[v = \frac{dx}{dx'}\frac{dy}{dy'}\frac{dz}{dz'}, \tag*{\EqT{g1-e-3-402}(402)}\]
\begin{flalign*}&\text{and}&& dv = \frac{dy}{dy'}\frac{dz}{dz'} d\frac{dx}{dx'} + \frac{dz}{dz'}\frac{dx}{dx'} d\frac{dy}{dy'} + \frac{dx}{dx'}\frac{dy}{dy'} d\frac{dz}{dz'}. &&\tag*{\EqT{g1-e-3-403}(403)}\end{flalign*}
Combining equations (\Go{g1-e-3-400}{400}), (\Go{g1-e-3-401}{401}), and (\Go{g1-e-3-403}{403}), and observing that $\epsilon_{V'}$ and $\eta_{V'}$ are equivalent to $\epsilon$ and $\eta$, we obtain
\[\eta dt - vdp + md\mu_{1} = \left(X_{X'} + p\frac{dy}{dy'}\frac{dz}{dz'} \right)d\frac{dx}{dx'} + X_{Y'}d\frac{dx}{dy'} + \left(Y_{Y'} + p\frac{dz}{dz'} \frac{dx}{dx'} \right)d\frac{dy}{dy'}. \tag*{\EqT{g1-e-3-404}(404)}\]
The reader will observe that when the solid is subjected on all sides to the uniform normal pressure $p$, the coefficients of the differentials in the second member of this equation will vanish. For the expression $\frac{dy}{dy'}\frac{dz}{dz'}$ represents the projection on the $Y$-$Z$ plane of a side of the parallelopiped for which $x'$ is constant, and multiplied by $p$ it will be equal to the component parallel to the axis of $X$ of the total pressure across this side, i.e., it will be equal to $X_{X'}$ taken negatively. The case is similar with respect to the coefficient of $d\frac{dy}{dy'}$; and $X_{Y'}$ evidently denotes a force tangential to the surface on which it acts.
\Pg{g1-199}{199}It will also be observed, that if we regard the forces acting upon the sides of the solid parallelopiped as composed of the hydrostatic pressure $p$ together with additional forces, the work done in any infinitesimal variation of the state of strain of the solid by these additional forces will be represented by the second member of the equation.

We will first consider the case in which the fluid is identical in substance with the solid. We have then, by equation (\Go{g1-e-3-97}{97}), for a mass of the fluid equal to that of the solid,
\[\eta_{F}dt - v_{F}dp + md\mu_{1} = 0, \tag*{\EqT{g1-e-3-405}(405)}\]
$\eta_{F}$ and $v_{F}$ denoting the entropy and volume of the fluid. By subtraction we obtain
\[-(\eta_{F} - \eta)dt + (v_{F} - v)dp = \left(X_{X'} + p\frac{dy}{dy'}\frac{dz}{dz'} \right)d\frac{dx}{dx'} + X_{Y'} d\frac{dx}{dy'} + \left(Y_{Y'} + p\frac{dz}{dz'}\frac{dx}{dx'} \right)d\frac{dy}{dy'}. \tag*{\EqT{g1-e-3-406}(406)}\]
Now if the quantities $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\frac{dy}{dy'}$ remain constant, we shall have for the relation between the variations of temperature and pressure which is necessary for the preservation of equilibrium
\[\frac{dt}{dp} = \frac{v_{F} - v}{\eta_{F} - \eta} = t\frac{v_{F} - v}{Q}, \tag*{\EqT{g1-e-3-407}(407)}\]
where $Q$ denotes the heat which would be absorbed if the solid body should pass into the fluid state without change of temperature or pressure. This equation is similar to (\Go{g1-e-3-131}{131}), which applies to bodies subject to hydrostatic pressure. But the value of $\frac{dt}{dp}$ will not generally be the same as if the solid were subject on all sides to the uniform normal pressure $p$; for the quantities $v$ and $\eta$ (and therefore $Q$) will in general have different values. But when the pressures on all sides are normal and equal, the value of $\frac{dt}{dp}$ will be the same, whether we consider the pressure when varied as still normal and equal on all sides, or consider the quantities $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\frac{dy}{dy'}$ as constant.

But if we wish to know how the temperature is affected if the pressure between the solid and fluid remains constant, but the strain of the solid is varied in any way consistent with this supposition, the differential coefficients of $t$ with respect to the quantities which express the strain are indicated by equation (\Go{g1-e-3-406}{406}). These differential coefficients all vanish, when the pressures on all sides are normal and equal, but the differential coefficient $\frac{dt}{dp}$, when $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\frac{dy}{dy'}$ are
\Pg{g1-200}{200}constant, or when the pressures on all sides are normal and equal, vanishes only when the density of the fluid is equal to that of the solid.

The case is nearly the same when the fluid is not identical in substance with the solid, if we suppose the composition of the fluid to remain unchanged. We have necessarily with respect to the fluid
\[d\mu_{1} = \left(\frac{d\mu_{1}}{dt} \right)_{p, m}^{(F)} dt + \left(\frac{d\mu_{1}}{dp} \right)_{t, m}^{(F)} dp,\footnotemark \tag*{\EqT{g1-e-3-408}(408)}\footnotetext{A suffixed $m$ stands here, as elsewhere in this paper, for all the symbols $m_{1}$, $m_{2}$, etc., except such as may occur in the differential coefficient.}\]
where the index (\textsc{f}) is used to indicate that the expression to which it is affixed relates to the fluid. But by equation (\Go{g1-e-3-92}{92})
\[\left(\frac{d\mu_{1}}{dt} \right)_{p, m}^{(F)} = - \left(\frac{d\eta}{dm_{1}} \right)_{t, p, m}^{(F)},\quad\text{and}\quad \left(\frac{d\mu_{1}}{dp} \right)_{t, m}^{(F)} = \left(\frac{dv}{dm_{1}} \right)_{t, p, m}^{(F)}. \tag*{\EqT{g1-e-3-409}(409)}\]
Substituting these values in the preceding equation, transposing terms, and multiplying by $m$, we obtain
\[m\left(\frac{d\eta}{dm_{1}} \right)_{t, p, m}^{(F)} dt - m \left(\frac{dv}{dm_{1}} \right)_{t, p, m}^{(F)}dp + m d\mu_{1} = 0. \tag*{\EqT{g1-e-3-410}(410)}\]
By subtracting this equation from (\Go{g1-e-3-404}{404}) we may obtain an equation similar to (\Go{g1-e-3-406}{406}), except that in place of $\eta_{F}$ and $v_{F}$ we shall have the expressions
\begin{flalign*}&\text{$m\left(\frac{d\eta}{dm_{1}} \right)_{t, p, m}^{(F)}$\quad{}and\quad{}$m\left(\frac{dv}{dm_{1}} \right)_{t, p, m}^{(F)}.$}&& &&\end{flalign*}
The discussion of equation (\Go{g1-e-3-406}{406}) will therefore apply \textit{mutatis mutandis} to this case.

We may also wish to find the variations in the composition of the fluid which will be necessary for equilibrium when the pressure $p$ or the quantities $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\frac{dy}{dy'}$ are varied, the temperature remaining constant. If we know the value for the fluid of the quantity represented by $\zeta$ on page~\Go{g1-87}{87} in terms of $t$, $p$, and the quantities of the several components $m_{1}$, $m_{2}$, $m_{3}$, etc., the first of which relates to the substance of which the solid is formed, we can easily find the value of $\mu_{1}$ in terms of the same variables. Now in considering variations in the composition of the fluid, it will be sufficient if we make all but one of the components variable. We may therefore give to $m_{1}$ a constant value, and making $t$ also constant, we shall have
\[d\mu_{1} = \left(\frac{d\mu_{1}}{dp} \right)_{t, m}^{(F)}dp + \left(\frac{d\mu_{1}}{dm_{2}} \right)_{t, p, m}^{(F)}dm_{2} + \left(\frac{d\mu_{1}}{dm_{3}} \right)_{t, p, m}^{(F)}dm_{3} + \text{etc.}\]
\Pg{g1-201}{201}Substituting this value in equation (\Go{g1-e-3-404}{404}), and cancelling the term containing $dt$, we obtain
\[\begin{aligned}[b] & \left\{m\left(\frac{d\mu_{1}}{dp}\right)_{t, m}^{(F)} - v\right\}dp + m\left(\frac{d\mu_{1}}{dm_{2}}\right)_{t, p, m}^{(F)}dm_{2} + m\left(\frac{d\mu_{1}}{dm_{3}}\right)_{t, p, m}^{(F)}dm_{3} + \text{etc.} \\ & \qquad = \left(X_{X'} + p\frac{dy}{dy'}\frac{dz}{dz'}\right)d\frac{dx}{dx'} + X_{Y'}\,d\frac{dx}{dy'} + \left(Y_{Y'} + p\frac{dz}{dz'}\frac{dx}{dx'}\right)d\frac{dy}{dy'}.\end{aligned} \tag*{\EqT{g1-e-3-411}(411)}\]
This equation shows the variation in the quantity of any one of the components of the fluid (other than the substance which forms the solid) which will balance a variation of $p$, or of $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\frac{dy}{dy'}$, with respect to the tendency of the solid to dissolve.

\SubsH{g1-3-s30}{\textit{Fundamental Equations for Solids.}}

The principles developed in the preceding pages show that the solution of problems relating to the equilibrium of a solid, or at least their reduction to purely analytical processes, may be made to depend upon our knowledge of the composition and density of the solid at every point in some particular state, which we have called the state of reference, and of the relation existing between the quantities which have been represented by $\epsilon_{V'}$, $\eta_{V'}$, $\frac{dx}{dx'}$, $\frac{dx}{dy'}$, $\ldots \frac{dz}{dz'}$, $x'$, $y',$ and $z'.$ When the solid is in contact with fluids, a certain knowledge of the properties of the fluids is also requisite, but only such as is necessary for the solution of problems relating to the equilibrium of fluids among themselves.

If in any state of which a solid is capable, it is homogeneous in its nature and in its state of strain, we may choose this state as the state of reference, and the relation between $\epsilon_{V'}$, $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, will be independent of $x'$, $y'$, $z'.$ But it is not always possible, even in the case of bodies which are homogeneous in nature, to bring all the elements simultaneously into the same state of strain. It would not be possible, for example, in the case of a Prince Rupert's drop.

If, however, we know the relation between $\epsilon_{V'}$, $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, for any kind of homogeneous solid, with respect to any given state of reference, we may derive from it a similar relation with respect to any other state as a state of reference. For if $x'$, $y'$, $z'$ denote the co-ordinates of points of the solid in the first state of reference, and
\Pg{g1-202}{202}$x''$, $y''$, $z''$ the co-ordinates of the same points in the second state of reference, we shall have necessarily
\[\frac{dx}{dx'} = \frac{dx}{dx''} \frac{dx''}{dx'} + \frac{dx}{dy''} \frac{dy''}{dx'} + \frac{dx}{dz''} \frac{dz''}{dx'},\ \text{etc. (nine equations),} \tag*{\EqT{g1-e-3-412}(412)}\]
and if we write $R$ for the volume of an element in the state $(x'', y'', z'')$ divided by its volume in the state $(x', y', z')$, we shall have
\[R = \begin{vmatrix}\frac{dx''}{dx'} & \frac{dx''}{dy'} & \frac{dx''}{dz'} \\\noalign{\vskip 5pt}\frac{dy''}{dx'} & \frac{dy''}{dy'} & \frac{dy''}{dz'} \\\noalign{\vskip 5pt}\frac{dz''}{dx'} & \frac{dz''}{dy'} & \frac{dz''}{dz'}\end{vmatrix}, \tag*{\EqT{g1-e-3-413}(413)}\]
\[\epsilon_{V'} = R\epsilon_{V''},\quad \eta_{V'} = R\eta_{V''}. \tag*{\EqT{g1-e-3-414}(414)}\]
If, then, we have ascertained by experiment the value of $\epsilon_{V'}$ in terms of $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'},$ and the quantities which express the composition of the body, by the substitution of the values given in (\Go{g1-e-3-412}{412})--(\Go{g1-e-3-414}{414}), we shall obtain $\epsilon_{V''}$ in terms of $\eta_{V''}$, $\frac{dx}{dx''}$, $\ldots \frac{dz}{dz''}$, $\frac{dx''}{dx'}$, $\ldots \frac{dz''}{dz'}$, and the quantities which express the composition of the body.

We may apply this to the elements of a body which may be variable from point to point in composition and state of strain in a given state of reference $(x'', y'', z'')$, and if the body is fully described in that state of reference, both in respect to its composition and to the displacement which it would be necessary to give to a homogeneous solid of the same composition, for which $\epsilon_{V'}$ is known in terms of $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, and the quantities which express its composition, to bring it from the state of reference $(x', y', z')$ into a similar and similarly situated state of strain with that of the element of the non-homogeneous body, we may evidently regard $\frac{dx''}{dx'}$, $\ldots \frac{dz''}{dz'}$ as known for each element of the body, that is, as known in terms of $x''$, $y''$, $z''.$ We shall then have $\epsilon_{V''}$ in terms of $\eta_{V''}$, $\frac{dx}{dx''}$, $\ldots \frac{dz}{dz''}$, $x''$, $y''$, $z''$; and since the composition of the body is known in terms of $x''$, $y''$, $z''$, and the density, if not given directly, can be determined from the density of the homogeneous body in its state of reference $(x', y', z')$, this is sufficient for determining the equilibrium of any given state of the non-homogeneous solid.

An equation, therefore, which expresses for any kind of solid, and with reference to any determined state of reference, the relation
\Pg{g1-203}{203}between the quantities denoted by $\epsilon_{V'}$, $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, involving also the quantities which express the composition of the body, when that is capable of continuous variation, or any other equation from which the same relations may be deduced, may be called a \textit{fundamental equation} for that kind of solid. It will be observed that the sense in which this term is here used, is entirely analogous to that in which we have already applied the term to fluids and solids which are subject only to hydrostatic pressure.

When the fundamental equation between $\epsilon_{V'}$, $\eta_{V'}$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$ is known, we may obtain by differentiation the values of $t$, $X_{X'}$, $\ldots Z_{Z'}$ in terms of the former quantities, which will give eleven independent relations between the twenty-one quantities
\[\epsilon_{V'}, \eta_{V'}, \frac{dx}{dx'}, \ldots \frac{dz}{dz'}, t, X_{X'}, \ldots Z_{Z'}, \tag*{\EqT{g1-e-3-415}(415)}\]
which are all that exist, since ten of these quantities are independent. All these equations may also involve variables which express the composition of the body, when that is capable of continuous variation.

If we use the symbol $\psi_{V'}$ to denote the value of $\psi$ (as defined on page~\Go{g1-89}{89}) for any element of a solid divided by the volume of the element in the state of reference, we shall have
\[\psi_{V'} = \epsilon_{V'} - t\eta_{V'}. \tag*{\EqT{g1-e-3-416}(416)}\]
The equation (\Go{g1-e-3-356}{356}) may be reduced to the form
\[\delta \psi_{V'} = - \eta_{V'} \delta t + \textstyle \sum \sum ' \displaystyle \left(X_{X'}\delta \frac{dx}{dx'} \right). \tag*{\EqT{g1-e-3-417}(417)}\]
Therefore, if we know the value of $\psi_{V'}$ in terms of the variables $t$ $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'},$ together with those which express the composition of the body, we may obtain by differentiation the values of $\eta_{V'}$, $X_{X'}$, $\ldots Z_{Z'}$ in terms of the same variables. This will make eleven independent relations between the same quantities as before, except that we shall have $\psi_{V'}$ instead of $\epsilon_{V'}$. Or if we eliminate $\psi_{V'}$ by means of equation (\Go{g1-e-3-416}{416}), we shall obtain eleven independent equations between the quantities in (\Go{g1-e-3-415}{415}) and those which express the composition of the body. An equation, therefore, which determines the value of $\psi_{V'}$ as a function of the quantities $t$, $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, and the quantities which express the composition of the body when it is capable of continuous variation, is a fundamental equation for the kind of solid to which it relates.

In the discussion of the conditions of equilibrium of a solid, we might have started with the principle that it is necessary and sufficient
\Pg{g1-204}{204}for equilibrium that the temperature shall be uniform throughout the whole mass in question, and that the variation of the force-function ($- \psi$) of the same mass shall be null or negative for any variation in the state of the mass not affecting its temperature. We might have assumed that the value of $\psi$ for any same element of the solid is a function of the temperature and the state of strain, so that for constant temperature we might write
\[\delta \psi_{V'} = \textstyle \sum \sum ' \displaystyle \left(X_{X'} \delta \frac{dx}{dx'} \right),\]
the quantities $X_{X'}$, $\ldots Z_{Z'}$, being defined by this equation. This would be only a formal change in the definition of $X_{X'}$, $\ldots Z_{Z'}$ and would not affect their values, for this equation holds true of $X_{X'}$, $\ldots Z_{Z'}$ as defined by equation (\Go{g1-e-3-355}{355}). With such data, by transformations similar to those which we have employed, we might obtain similar results.\footnote{For an example of this method, see Thomson and Tait's \textit{Natural Philosophy}, vol.~i, p.~705. With regard to the general theory of elastic solids, compare also Thomson's Memoir ``On the Thermo-elastic and Thermo-magnetic Properties of Matter'' in the \textit{Quarterly Journal of Mathematics}, vol.~i, p.~57 (1855), and Green's memoirs on the propagation, reflection, and refraction of light in the \textit{Transactions of the Cambridge Philosophical Society}, vol.~vii.} It is evident that the only difference in the equations would be that $\psi_{V'}$ would take the place of $\epsilon_{V'}$, and that the terms relating to entropy would be wanting. Such a method is evidently preferable with respect to the directness with which the results are obtained. The method of this paper shows more distinctly the \textit{rôle} of \textit{energy} and \textit{entropy} in the theory of equilibrium, and can be extended more naturally to those dynamical problems in which motions take place under the condition of constancy of entropy of the elements of a solid (as when vibrations are propagated through a solid), just as the other method can be more naturally extended to dynamical problems in which the temperature is constant. (See note on page~\Go{g1-90}{90}.)

We have already had occasion to remark that the state of strain of any element considered without reference to directions in space is capable of only six independent variations. Hence, it must be possible to express the state of strain of an element by six functions of $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, which are independent of the position of the element. For these quantities we may choose the squares of the ratios of elongation of lines parallel to the three co-ordinate axes in the state of reference, and the products of the ratios of elongation for each pair of these lines multiplied by the cosine of the angle which they include in the variable state of the solid. If we denote these quantities by $A$, $B$, $C$, $a$, $b$, $c$ we shall have\Pg{g1-205}{205}
\begin{align*}&A = \textstyle \sum \displaystyle \left( \frac{dx}{dx'} \right)^2 ,\qquad B = \textstyle \sum \displaystyle \left( \frac{dx}{dy'} \right)^2 ,\qquad C = \textstyle \sum \displaystyle \left( \frac{dx}{dz'} \right)^2 , \tag*{\EqT{g1-e-3-418}(418)} \\ &a = \textstyle \sum \displaystyle \left( \frac{dx}{dy'} \frac{dx}{dz'} \right),\qquad b = \textstyle \sum \displaystyle \left( \frac{dx}{dz'} \frac{dx}{dx'} \right),\qquad c = \textstyle \sum \displaystyle \left( \frac{dx}{dx'} \frac{dx}{dy'} \right). \tag*{\EqT{g1-e-3-419}(419)}\end{align*}
The determination of the fundamental equation for a solid is thus reduced to the determination of the relation between $\epsilon_{V'}$, $\eta_{V'}$, $A$, $B$, $C$, $a$, $b$, $c,$ or of the relation between $\psi_{V'}$, $t$, $A$, $B$, $C$, $a$, $b$, $c$.

In the case of isotropic solids, the state of strain of an element, so far as it can affect the relation of $\epsilon_{V'}$ and $\eta_{V'}$, or of $\psi_{V'}$ and $t$, is capable of only three independent variations. This appears most distinctly as a consequence of the proposition that for any given strain of an element there are three lines in the element which are at right angles to one another both in its unstrained and in its strained state. If the unstrained element is isotropic, the ratios of elongation for these three lines must with $\eta_{V'}$ determine the value $\epsilon_{V'}$, or with $t$ determine the value of $\psi_{V'}$.

To demonstrate the existence of such lines, which are called the \textit{principal axes of strain}, and to find the relations of the elongations of such lines to the quantities $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, we may proceed as follows. The ratio of elongation $r$ of any line of which $\alpha '$, $\beta '$, $\gamma '$ are the direction-cosines in the state of reference is evidently given by the equation
\[\begin{array}{@{}LL@{}}r^2 & = \left(\frac{dx}{dx'}\alpha ' + \frac{dx}{dy'}\beta ' + \frac{dx}{dz'} \gamma ' \right)^2 \\\noalign{\vskip 6pt} & + \left(\frac{dy}{dx'}\alpha ' + \frac{dy}{dy'}\beta ' + \frac{dy}{dz'} \gamma ' \right)^2 \\\noalign{\vskip 6pt} & + \left(\frac{dz}{dx'}\alpha ' + \frac{dz}{dy'}\beta ' + \frac{dz}{dz'} \gamma ' \right)^2.\end{array} \tag*{\EqT{g1-e-3-420}(420)}\]
Now the proposition to be established is evidently equivalent to this---that it is always possible to give such directions to the two systems of rectangular axes $X'$, $Y'$, $Z'$, and $X$, $Y$, $Z$, that
\[\left.\begin{array}{@{}LLL@{}}\frac{dx}{dy'} = 0, & \frac{dx}{dz'} = 0, & \frac{dy}{dz'} = 0, \\\noalign{\vskip 6pt} \frac{dy}{dx'} = 0, & \frac{dz}{dx'} = 0, & \frac{dz}{dy'} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-421}(421)}\]
We may choose a line in the element for which the value of $r$ is at least as great as for any other, and make the axes of $X$ and $X'$ parallel to this line in the strained and unstrained states respectively.
\begin{flalign*}&\text{Then}&& \frac{dy}{dx'} = 0,\quad \frac{dz}{dx'} = 0. &&\tag*{\EqT{g1-e-3-422}(422)}\end{flalign*}
\Pg{g1-206}{206}Moreover, if we write $\frac{d(r^2)}{d \alpha '}$, $\frac{d(r^2)}{d \beta '}$, $\frac{d(r^2)}{d \gamma '}$ for the differential coefficients obtained from (\Go{g1-e-3-420}{420}) by treating $\alpha '$, $\beta '$, $\gamma '$ as \textit{independent} variables,
\[\begin{array}{@{}LL@{}} & \frac{d(r^2)}{d \alpha '} d\alpha ' + \frac{d(r^2)}{d \beta '} d\beta ' + \frac{d(r^2)}{d \gamma '} d\gamma ' = 0, \\\noalign{\vskip 6pt} \text{when} & \alpha ' d \alpha ' + \beta ' d\beta ' + \gamma ' d\gamma ' = 0, \\\noalign{\vskip 6pt} \text{and} & \alpha ' = 1,\quad \beta ' = 0,\quad \gamma ' = 0. \\\noalign{\vskip 6pt} \text{That is,} & \frac{d(r^2)}{d \beta '} = 0,\ \text{and}\ \frac{d(r^2)}{d \gamma '} = 0, \\\noalign{\vskip 6pt} \text{when} & \alpha ' = 1,\quad \beta ' = 0,\quad \gamma ' = 0. \\\noalign{\vskip 6pt} \text{Hence,} & \frac{dx}{dy'} = 0,\quad \frac{dx}{dz'} = 0.\end{array} \tag*{\EqT{g1-e-3-423}(423)}\]
Therefore a line of the element which in the unstrained state is perpendicular to $X'$ is perpendicular to $X$ in the strained state. Of all such lines we may choose one for which the value of $r$ is at least as great as for any other, and make the axes of $Y'$ and $Y$ parallel to this line in the unstrained and in the strained state respectively. Then
\[\frac{dz}{dy'} = 0; \tag*{\EqT{g1-e-3-424}(424)}\]
and it may easily be shown by reasoning similar to that which has just been employed that
\[\frac{dy}{dz'} = 0. \tag*{\EqT{g1-e-3-425}(425)}\]
Lines parallel to the axes of $X'$, $Y'$, and $Z'$ in the unstrained body will therefore be parallel to $X$, $Y$, and $Z$ in the strained body, and the ratios of elongation for such lines will be
\[\frac{dx}{dx'}, \frac{dy}{dy'}, \frac{dz}{dz'}.\]
These lines have the common property of a stationary value of the ratio of elongation for varying directions of the line. This appears from the form to which the general value of $r^2$ is reduced by the positions of the co-ordinate axes, viz.,
\[r^2 = \left(\frac{dx}{dx'}\right)^2 \alpha^{'2} + \left(\frac{dy}{dy'}\right)^2 \beta^{'2} + \left(\frac{dz}{dz'}\right)^2 \gamma^{'2}.\]

Having thus proved the existence of lines, with reference to any particular strain, which have the properties mentioned, let us proceed to find the relations between the ratios of elongation for these lines (the \textit{principal axes of strain}) and the quantities
\Pg{g1-207}{207}$\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$ under the most general supposition with respect to the position of the co-ordinate axes.

For any principal axis of strain we have
\[\frac{d(r^2)}{d\alpha '}d\alpha ' + \frac{d(r^2)}{d\beta '}d\beta ' + \frac{d(r^2)}{d\gamma '}d\gamma ' = 0,\]
\begin{flalign*}&\text{when}&& \alpha ' d\alpha ' + \beta ' d\beta ' + \gamma ' d\gamma ' = 0, &&\end{flalign*}
the differential coefficients in the first of these equations being determined from (\Go{g1-e-3-420}{420}) as before. Therefore,
\[\frac{1}{\alpha '} \frac{d(r^2)}{d\alpha '} = \frac{1}{\beta '} \frac{d(r^2)}{d\beta '} = \frac{1}{\gamma '} \frac{d(r^2)}{d\gamma '}. \tag*{\EqT{g1-e-3-426}(426)}\]
From (\Go{g1-e-3-420}{420}) we obtain directly
\[\frac{\alpha '}{2} \frac{d(r^2)}{d\alpha '} + \frac{\beta '}{2} \frac{d(r^2)}{d\beta '} + \frac{\gamma '}{2} \frac{d(r^2)}{d\gamma '} = r^2. \tag*{\EqT{g1-e-3-427}(427)}\]
From the two last equations, in virtue of the necessary relation $\alpha^{'2} + \beta^{'2} + \gamma^{'2} = 1$, we obtain
\[\tfrac{1}{2} \frac{d(r^2)}{d\alpha '} = \alpha ' r^2,\quad \tfrac{1}{2} \frac{d(r^2)}{d\beta '} = \beta ' r^2,\quad \tfrac{1}{2} \frac{d(r^2)}{d\gamma '} = \gamma ' r^2, \tag*{\EqT{g1-e-3-428}(428)}\]
or, if we substitute the values of the differential coefficients taken from (\Go{g1-e-3-420}{420}),
\[\left.\begin{array}{@{}L@{}}\alpha ' \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \right)^2 + \beta ' \textstyle \sum \displaystyle \left(\frac{dx}{dx'}\frac{dx}{dy'} \right) + \gamma ' \textstyle \sum \displaystyle \left(\frac{dx}{dx'}\frac{dx}{dz'} \right) = \alpha ' r^2, \\\noalign{\vskip 6pt} \alpha ' \textstyle \sum \displaystyle \left(\frac{dx}{dy'} \frac{dx}{dx'} \right) + \beta ' \textstyle \sum \displaystyle \left(\frac{dx}{dy'}\right)^2 + \gamma ' \textstyle \sum \displaystyle \left(\frac{dx}{dy'}\frac{dx}{dz'} \right) = \beta ' r^2, \\\noalign{\vskip 6pt} \alpha ' \textstyle \sum \displaystyle \left(\frac{dx}{dz'}\frac{dx}{dx'}\right) + \beta ' \textstyle \sum \displaystyle \left(\frac{dx}{dz'}\frac{dx}{dy'} \right) + \gamma ' \textstyle \sum \displaystyle \left(\frac{dx}{dz'}\right)^2 = \gamma ' r^2.\end{array}\right\} \tag*{\EqT{g1-e-3-429}(429)}\]
If we eliminate $\alpha '$, $\beta '$, $\gamma '$ from these equations, we may write the result in the form,
\[\begin{vmatrix}\textstyle \sum \displaystyle \left(\frac{dx}{dx'}\right)^2 - r^2 & \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \frac{dx}{dy'}\right) & \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \frac{dx}{dz'}\right) \\\noalign{\vskip 5pt}\textstyle \sum \displaystyle \left(\frac{dx}{dy'} \frac{dx}{dx'}\right) & \textstyle \sum \displaystyle \left(\frac{dx}{dy'}\right)^2 - r^2 & \textstyle \sum \displaystyle \left(\frac{dx}{dy'} \frac{dx}{dz'}\right) \\\noalign{\vskip 5pt}\textstyle \sum \displaystyle \left(\frac{dx}{dz'} \frac{dx}{dx'}\right) & \textstyle \sum \displaystyle \left(\frac{dx}{dz'} \frac{dx}{dy'}\right) & \textstyle \sum \displaystyle \left(\frac{dx}{dz'}\right)^2 - r^2\end{vmatrix} = 0. \tag*{\EqT{g1-e-3-430}(430)}\]
We may write
\[-r^6 + Er^4 - Fr^2 + G = 0. \tag*{\EqT{g1-e-3-431}(431)}\]
Then \[E = \textstyle \sum ' \sum \displaystyle \left(\frac{dx}{dx'} \right)^2. \tag*{\EqT{g1-e-3-432}(432)}\]
\Pg{g1-208}{208}Also\footnote{The values of $F$ and $G$ given in equations (\Go{g1-e-3-434}{434}) and (\Go{g1-e-3-438}{438}), which are here deduced at length, may be derived from inspection of equation (\Go{g1-e-3-430}{430}) by means of the usual theorems relating to the multiplication of determinants. See Salmon's \textit{Lessons Introductory to the Modern Higher Algebra}, 2d ed., Lesson III; or Baltzer's \textit{Theorie und Anwendung der Determinanten}, §5.}
\[\begin{array}{@{}RL@{}}F & = \textstyle \sum ' \displaystyle \left \{ \textstyle \sum \displaystyle \left(\frac{dx}{dx'}\right)^2 \textstyle \sum \displaystyle \left(\frac{dx}{dy'}\right)^2 - \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \frac{dx}{dy'}\right) \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \frac{dx}{dy'}\right) \right \} \\\noalign{\vskip 6pt} & = \textstyle \sum ' \sum \displaystyle \left \{ \left(\frac{dx}{dx'}\right)^2 \textstyle \sum \displaystyle \left(\frac{dx}{dy'}\right)^2 - \frac{dx}{dx'} \frac{dx}{dy'} \textstyle \sum \displaystyle \left(\frac{dx}{dx'} \frac{dx}{dy'}\right) \right \} \\\noalign{\vskip 6pt} & = \textstyle \sum ' \sum \displaystyle \left \{ \left(\frac{dx}{dx'}\right)^2 \left(\frac{dy}{dy'}\right)^2 + \left(\frac{dx}{dx'}\right)^2 \left(\frac{dz}{dy'}\right)^2 - \frac{dx}{dx'} \frac{dx}{dy'} \frac{dy}{dx'} \frac{dy}{dy'} - \frac{dx}{dx'} \frac{dx}{dy'} \frac{dz}{dx'} \frac{dz}{dy'} \right \} \\\noalign{\vskip 6pt} & = \textstyle \sum ' \sum \displaystyle \left \{ \left(\frac{dx}{dx'}\right)^2 \left(\frac{dy}{dy'}\right)^2 + \left(\frac{dy}{dx'}\right)^2 \left(\frac{dx}{dy'}\right)^2 - 2 \frac{dx}{dx'} \frac{dx}{dy'} \frac{dy}{dx'} \frac{dy}{dy'} \right \} \\\noalign{\vskip 6pt} & = \textstyle \sum ' \sum \displaystyle \left(\frac{dx}{dx'} \frac{dy}{dy'} - \frac{dy}{dx'} \frac{dx}{dy'}\right)^2.\end{array} \tag*{\EqT{g1-e-3-433}(433)}\]
This may also be written
\[F = \textstyle \sum ' \sum \displaystyle \begin{vmatrix}\frac{dx}{dx'} & \frac{dx}{dy'} \\\noalign{\vskip 5pt}\frac{dy}{dx'} & \frac{dy}{dy'}\end{vmatrix}^2. \tag*{\EqT{g1-e-3-434}(434)}\]
In the reduction of the value of $G$, it will be convenient to use the symbol $\textstyle \sum_{3+3}$ to denote the sum of the \textit{six} terms formed by changing $x$, $y$, $z,$ into $y$, $z$, $x$; $z$, $x$, $y$; $x$, $z$, $y$; $y$, $x$, $z$; and $z$, $y$, $x$; and the symbol $\textstyle \sum_{3-3}$ in the same sense except that the last three terms are to be taken negatively; also to use $\textstyle \sum_{3-3} '$ in a similar sense with respect to $x'$, $y'$, $z'$; and to use $\text{x}', \text{y}', \text{z}'$ as equivalent to $x'$, $y'$, $z'$ except that they are not to be affected by the sign of summation. With this understanding we may write
\[G = \textstyle \sum_{3-3} ' \left \{ \textstyle \sum \displaystyle \left( \frac{dx}{d\text{x}'} \frac{dx}{dx'} \right) \textstyle \sum \displaystyle \left( \frac{dx}{d\text{y}'} \frac{dx}{dy'} \right) \textstyle \sum \displaystyle \left( \frac{dx}{d\text{z}'} \frac{dx}{dz'} \right) \right \} \quad. \tag*{\EqT{g1-e-3-435}(435)}\]
In expanding the product of the three sums, we may cancel on account of the sign $\textstyle \sum_{3-3} '$ the terms which do not contain all the three expressions $dx$, $dy,$ and $dz$. Hence we may write
\[\begin{array}{@{}RL@{}}G & = \textstyle \sum_{3-3} ' \sum_{3+3} \displaystyle \left( \frac{dx}{d\text{x}'} \frac{dx}{dx'} \frac{dy}{d\text{y}'} \frac{dy}{dy'} \frac{dz}{d\text{z}'} \frac{dz}{dz'} \right) \\\noalign{\vskip 6pt} & = \textstyle \sum_{3+3} \displaystyle \left \{ \frac{dx}{dx'} \frac{dy}{dy'} \frac{dz}{dz'} \textstyle \sum_{3-3} ' \displaystyle \left(\frac{dx}{dx'} \frac{dy}{dy'} \frac{dz}{dz'} \right) \right \} \\\noalign{\vskip 6pt} & = \textstyle \sum_{3-3} \displaystyle \left( \frac{dx}{dx'} \frac{dy}{dy'} \frac{dz}{dz'}\right) \textstyle \sum_{3-3} ' \displaystyle \left(\frac{dx}{dx'} \frac{dy}{dy'} \frac{dz}{dz'} \right).\end{array} \tag*{\EqT{g1-e-3-436}(436)}\]
\Pg{g1-209}{209}Or, if we set
\[H = \begin{vmatrix}\frac{dx}{dx'} & \frac{dx}{dy'} & \frac{dx}{dz'} \\\noalign{\vskip 5pt}\frac{dy}{dx'} & \frac{dy}{dy'} & \frac{dy}{dz'} \\\noalign{\vskip 5pt}\frac{dz}{dx'} & \frac{dz}{dy'} & \frac{dz}{dz'}\end{vmatrix}, \tag*{\EqT{g1-e-3-437}(437)}\]
we shall have
\[G = H^2. \tag*{\EqT{g1-e-3-438}(438)}\]

It will be observed that $F$ represents the sum of the squares of the nine minors which can be formed from the determinant in (\Go{g1-e-3-437}{437}), and that $E$ represents the sum of the squares of the nine constituents of the same determinant.

Now we know by the theory of equations that equation (\Go{g1-e-3-431}{431}) will be satisfied in general by three different values of $r^2$, which we may denote by $r_{1}^2$, $r_{2}^2$, $r_{3}^2$, and which must represent the squares of the ratios of elongation for the three principal axes of strain; also that $E$, $F$, $G$ are symmetrical functions of $r_{1}^2$, $r_{2}^2$, $r_{3}^2$, viz.,
\[\left.\begin{array}{@{}LL@{}}E = r_{1}^2 + r_{2}^2 + r_{3}^2, & F = r_{1}^2 r_{2}^2 + r_{2}^2 r_{3}^2 + r_{3}^2 r_{1}^2, \\\noalign{\vskip 2pt} & G = r_{1}^2 r_{2}^2 r_{3}^2.\end{array}\right\} \tag*{\EqT{g1-e-3-439}(439)}\]
Hence, although it is possible to solve equation (\Go{g1-e-3-431}{431}) by the use of trigonometrical functions, it will be more simple to regard $\epsilon_{V'}$ as a function of $\eta_{V'}$ and the quantities $E$, $F$, $G$ (or $H$), which we have expressed in terms of $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}.$ Since $\epsilon_{V'}$ is a single-valued function of $\eta_{V'}$ and $r_{1}^2$, $r_{2}^2$, $r_{3}^2$ (with respect to all the changes of which the body is capable), and a symmetrical function with respect to $r_{1}^2$, $r_{2}^2$, $r_{3}^2$, and since $r_{1}^2$, $r_{2}^2$, $r_{3}^2$ are \textit{collectively} determined without ambiguity by the values of $E$, $F,$ and $H$, the quantity $\epsilon_{V'}$ must be a single-valued function of $\eta_{V'}$, $E$, $F,$ and $H$. The determination of the fundamental equation for isotropic bodies is therefore reduced to the determination of this function, or (as appears from similar considerations) the determination of $\psi_{V'}$ as a function of $t$, $E$, $F,$ and $H$.

It appears from equations (\Go{g1-e-3-439}{439}) that $E$ represents the sum of the squares of the ratios of elongation for the principal axes of strain, that $F$ represents the sum of the squares of the ratios of enlargement for the three surfaces determined by these axes, and that $G$ represents the square of the ratio of enlargement of volume. Again, equation (\Go{g1-e-3-432}{432}) shows that $E$ represents the sum of the squares of the ratios of elongation for lines parallel to $X'$, $Y',$ and $Z'$; equation (\Go{g1-e-3-434}{434}) shows that $F$ represents the sum of the squares of the ratios of enlargement for surfaces parallel to the planes $X'$-$Y'$, $Y'$-$Z'$, $Z'$-$X'$; and equation (\Go{g1-e-3-438}{438}), like (\Go{g1-e-3-439}{439}), shows that $G$ represents the square of the ratio of
\Pg{g1-210}{210}enlargement of volume. Since the position of the co-ordinate axes is arbitrary, it follows that the sum of the squares of the ratios of elongation or enlargement of three lines or surfaces which in the unstrained state are at right angles to one another, is otherwise independent of the direction of the lines or surfaces. Hence, $\tfrac{1}{3}E$ and $\tfrac{1}{3}F$ are the mean squares of the ratios of linear elongation and of superficial enlargement, for all possible directions in the unstrained solid.

There is not only a practical advantage in regarding the strain as determined by $E$, $F,$ and $H$, instead of $E$, $F,$ and $G$, because $H$ is more simply expressed in terms of $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, but there is also a certain theoretical advantage on the side of $E$, $F$, $H$. If the systems of co-ordinate axes $X$, $Y$, $Z$, and $X'$, $Y'$, $Z'$, are either identical or such as are capable of superposition, which it will always be convenient to suppose, the determinant $H$ will always have a positive value for any strain of which a body can be capable. But it is possible to give to $x$, $y$, $z$ such values as functions of $x'$, $y'$, $z'$ that $H$ shall have a negative value. For example, we may make
\[x = x',\quad y = y',\quad z = -z'. \tag*{\EqT{g1-e-3-440}(440)}\]
This will give $H = -1$, while
\[x = x',\quad y = y',\quad z = z' \tag*{\EqT{g1-e-3-441}(441)}\]
will give $H = 1$. Both (\Go{g1-e-3-440}{440}) and (\Go{g1-e-3-441}{441}) give $G = 1$. Now although such a change in the position of the particles of a body as is represented by (\Go{g1-e-3-440}{440}) cannot take place while the body remains solid, yet a method of representing strains may be considered incomplete, which confuses the cases represented by (\Go{g1-e-3-440}{440}) and (\Go{g1-e-3-441}{441}).

We may avoid all such confusion by using $E$, $F,$ and $H$ to represent a strain. Let us consider an element of the body strained which in the state $(x', y', z')$ is a cube with its edges parallel to the axes of $X'$, $Y'$, $Z'$, and call the edges $dx'$, $dy'$, $dz'$ according to the axes to which they are parallel, and consider the ends of the edges as positive for which the values of $x'$, $y',$ or $z'$ are the greater. Whatever may be the nature of the parallelopiped in the state $(x, y, z)$ which corresponds to the cube $dx'$, $dy'$, $dz'$ and is determined by the quantities $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$, it may always be brought by continuous changes to the form of a cube and to a position in which the edges $dx'$, $dy'$ shall be parallel to the axes of $X$ and $Y$, the positive ends of the edges toward the positive directions of the axes, and this may be done without giving the volume of the parallelopiped the value zero, and therefore without changing the sign of $H$. Now two cases are possible;---the positive end of the edge $dz'$ may be turned toward
\Pg{g1-211}{211}the positive or toward the negative direction of the axis of $Z$. In the first case, $H$ is evidently positive; in the second, negative. The determinant $H$ will therefore be positive or negative,---we may say, if we choose, that the volume will be positive or negative,---according as the element can or cannot be brought from the state $(x, y, z)$ to the state $(x', y', z')$ by continuous changes without giving its volume the value zero.

If we now recur to the consideration of the principal axes of strain and the principal ratios of elongation $r_{1}$, $r_{2}$, $r_{3},$ and denote by $U_{1}$, $U_{2}$, $U_{3}$ and $U_{1}'$, $U_{2}'$, $U_{3}'$ the principal axes of strain in the strained and unstrained element respectively, it is evident that the sign of $r_{1},$ for example, depends upon the direction in $U_{1}$ which we regard as corresponding to a given direction in $U_{1}'$. If we choose to associate directions in these axes so that $r_{1}$, $r_{2}$, $r_{3}$ shall all be positive, the positive or negative value of $H$ will determine whether the system of axes $U_{1}$, $U_{2}$, $U_{3}$ is or is not capable of superposition upon the system $U_{1}'$, $U_{2}'$, $U_{3}'$ so that corresponding directions in the axes shall coincide. Or, if we prefer to associate directions in the two systems of axes so that they shall be capable of superposition, corresponding directions coinciding, the positive or negative value of $H$ will determine whether an even or an odd number of the quantities $r_{1}$, $r_{2}$, $r_{3}$ are negative. In this case we may write
\[r_{1}r_{2}r_{3} = H = \begin{vmatrix}\frac{dx}{dx'} & \frac{dx}{dy'} & \frac{dx}{dz'} \\\noalign{\vskip 5pt}\frac{dy}{dx'} & \frac{dy}{dy'} & \frac{dy}{dz'} \\\noalign{\vskip 5pt}\frac{dz}{dx'} & \frac{dz}{dy'} & \frac{dz}{dz'}\end{vmatrix}. \tag*{\EqT{g1-e-3-442}(442)}\]
It will be observed that to change the signs of two of the quantities $r_{1}$, $r_{2}$, $r_{3}$ is simply to give a certain rotation to the body without changing its state of strain.

Whichever supposition we make with respect to the axes $U_{1}$, $U_{2}$, $U_{3}$, it is evident that the state of strain is completely determined by the values $E$, $F$, and $H$, not only when we limit ourselves to the consideration of such strains as are consistent with the idea of solidity, but also when we regard any values of $\frac{dx}{dx'}$, $\ldots \frac{dz}{dz'}$ as possible.

\textit{Approximative Formulæ}.---For many purposes the value of $\epsilon_{V'}$ for an isotropic solid may be represented with sufficient accuracy by the formula
\[\epsilon_{V'} = i' + e'E + f' F + h'H, \tag*{\EqT{g1-e-3-443}(443)}\]
where $i'$, $e'$, $f',$ and $h'$ denote functions of $\eta_{V'}$; or the value of $\psi_{V'}$ by the formula
\[\psi_{V'} = i + eE + f F + hH, \tag*{\EqT{g1-e-3-444}(444)}\]
\Pg{g1-212}{212}where $i$, $e$, $f$, and $h$ denote functions of $t$. Let us first consider the second of these formulæ. Since $E$, $F$, and $H$ are symmetrical functions of $r_{1}$, $r_{2}$, $r_{3}$, if $\psi_{V'}$ is any function of $t$, $E$, $F$, $H$, we must have
\[\left.\begin{array}{@{}L@{}}\frac{d\psi_{V'}}{dr_{1}} = \frac{d\psi_{V'}}{dr_{2}} = \frac{d\psi_{V'}}{dr_{3}}, \\\noalign{\vskip 6pt} \frac{d^2 \psi_{V'}}{dr_{1}^2} = \frac{d^2 \psi_{V'}}{dr_{2}^2} = \frac{d^2 \psi_{V'}}{dr_{3}^2}, \\\noalign{\vskip 6pt} \frac{d^2 \psi_{V'}}{dr_{1}dr_{2}} = \frac{d^2 \psi_{V'}}{dr_{2}dr_{3}} = \frac{d^2 \psi_{V'}}{dr_{3}dr_{1}},\end{array}\right\} \tag*{\EqT{g1-e-3-445}(445)}\]
whenever $r_{1} = r_{2} = r_{3}$. Now $i$, $e$, $f$, and $h$ may be determined (as functions of $t$) so as to give to \[\psi_{V'},\quad \frac{d\psi_{V'}}{dr_{1}},\quad \frac{d^2 \psi_{V'}}{dr_{1}^2},\quad \frac{d^2 \psi_{V'}}{dr_{1}dr_{2}}\] their proper values at every temperature for some isotropic state of strain, which may be determined by any desired condition. We shall suppose that they are determined so as to give the proper values to $\psi_{V'}$, etc., when the stresses in the solid vanish. If we denote by $r_{0}$ the common value of $r_{1}$, $r_{2}$, $r_{3}$ which will make the stresses vanish at any given temperature, and imagine the true value of $\psi_{V'}$, and also the value given by equation (\Go{g1-e-3-444}{444}) to be expressed in terms of the ascending powers of
\[r_{1} - r_{0},\quad r_{2} - r_{0},\quad r_{3} - r_{0}, \tag*{\EqT{g1-e-3-446}(446)}\]
it is evident that the expressions will coincide as far as the terms of the second degree \textit{inclusive}. That is, the errors of the values of $\psi_{V'}$ given by equation (\Go{g1-e-3-444}{444}) are of the same order of magnitude as the cubes of the above differences. The errors of the values of
\[\frac{d\psi_{V'}}{dr_{1}},\quad \frac{d\psi_{V'}}{dr_{2}},\quad \frac{d\psi_{V'}}{dr_{3}},\]
will be of the same order of magnitude as the squares of the same differences. Therefore, since
\[\frac{d\psi_{V'}}{d \frac{dx}{dx'}} = \frac{d\psi_{V'}}{dr_{1}} \frac{dr_{1}}{d \frac{dx}{dx'}} + \frac{d\psi_{V'}}{dr_{2}} \frac{dr_{2}}{d \frac{dx}{dx'}} + \frac{d\psi_{V'}}{dr_{3}} \frac{dr_{3}}{d \frac{dx}{dx'}} \tag*{\EqT{g1-e-3-447}(447)}\]
whether we regard the true value of $\psi_{V'}$ or the value given by equation (\Go{g1-e-3-444}{444}), and since the error in (\Go{g1-e-3-444}{444}) does not affect the values of
\[\frac{dr_{1}}{d \frac{dx}{dx'}},\quad \frac{dr_{2}}{d \frac{dx}{dx'}},\quad \frac{dr_{3}}{d \frac{dx}{dx'}},\]
which we may regard as determined by equations (\Go{g1-e-3-431}{431}), (\Go{g1-e-3-432}{432}), (\Go{g1-e-3-434}{434}), (\Go{g1-e-3-437}{437}) and (\Go{g1-e-3-438}{438}), the errors in the values of $X_{X'}$ derived from (\Go{g1-e-3-444}{444})
\Pg{g1-213}{213}will be of the same order of magnitude as the squares of the differences in (\Go{g1-e-3-446}{446}). The same will be true with respect to $X_{Y'}$, $X_{Z'}$, $Y_{X'}$, etc., etc.

It will be interesting to see how the quantities $e$, $f,$ and $h$ are related to those which most simply represent the elastic properties of isotropic solids. If we denote by $V$ and $R$ the \textit{elasticity of volume} and the \textit{rigidity}\footnote{See Thomson and Tait's \textit{Natural Philosophy}, vol.~i, p.~711.} (both determined under the condition of constant temperature and for states of vanishing stress), we shall have as definitions
\[V = -v \left( \frac{dp}{dv} \right)_{t},\quad\text{when}\quad v = r_{0}^3 v', \tag*{\EqT{g1-e-3-448}(448)}\]
where $p$ denotes a uniform pressure to which the solid is subjected, $v$ its volume, and $v'$ its volume in the state of reference; and
\[\left.\begin{array}{@{}C@{}}r_{0}R = \frac{dX_{Y'}}{d\frac{dx}{dy'}} = \frac{d^2 \psi_{V'}}{\left(d\frac{dx}{dy'}\right)^2}, \\\noalign{\vskip 6pt} \text{when} \frac{dx}{dx'} =  \frac{dy}{dy'} = \frac{dz}{dz'} = r_{0}, \\\noalign{\vskip 6pt} \text{and} \frac{dx}{dy'} = \frac{dx}{dz'} = \frac{dy}{dz'} = \frac{dy}{dx'} = \frac{dz}{dx'} = \frac{dz}{dy'} = 0.\end{array}\right\} \tag*{\EqT{g1-e-3-449}(449)}\]
Now when the solid is subject to uniform pressure on all sides, if we consider so much of it as has the volume unity in the state of reference, we shall have
\[r_{1} = r_{2} = r_{3} = v^{\tfrac{1}{3}}, \tag*{\EqT{g1-e-3-450}(450)}\]
and by (\Go{g1-e-3-444}{444}) and (\Go{g1-e-3-439}{439}),
\[\psi_{V'} = i + 3ev^{\tfrac{2}{3}} + 3fv^{\tfrac{4}{3}} + hv. \tag*{\EqT{g1-e-3-451}(451)}\]
Hence, by equation (\Go{g1-e-3-88}{88}), since $\psi_{V'}$ is equivalent to $\psi$,
\[-p = \left( \frac{d\psi}{dv} \right)_{t} = 2ev^{-\tfrac{1}{3}} + 4fv^{\tfrac{1}{3}} + h, \tag*{\EqT{g1-e-3-452}(452)}\]
\[-v\left( \frac{dp}{dv} \right)_{t} = -\tfrac{2}{3} ev^{-\tfrac{1}{3}} + \tfrac{4}{3}fv^{\tfrac{1}{3}}; \tag*{\EqT{g1-e-3-453}(453)}\]
and by (\Go{g1-e-3-448}{448}),
\[V = - \tfrac{2}{3}\frac{e}{r_{0}} + \tfrac{4}{3} fr_{0}. \tag*{\EqT{g1-e-3-454}(454)}\]
To obtain the value of $R$ in accordance with the definition (\Go{g1-e-3-449}{449}), we may suppose the values of $E$, $F$, and $H$ given by equations (\Go{g1-e-3-432}{432}), (\Go{g1-e-3-434}{434}), and (\Go{g1-e-3-437}{437}) to be substituted in equation (\Go{g1-e-3-444}{444}). This will give for the value of $R$
\[R = \frac{2e}{r_{0}} + 2fr_{0}. \tag*{\EqT{g1-e-3-455}(455)}\]
\Pg{g1-214}{214}Moreover, since $p$ must vanish in (\Go{g1-e-3-452}{452}) when $v = r_{0}^3$, we have
\[2e + 4fr_{0}^2 + hr_{0} = 0. \tag*{\EqT{g1-e-3-456}(456)}\]
From the three last equations may be obtained the values of $e$, $f$, $h,$ in terms of $r_{0}$, $V$, and $R$; viz.,
\[e = \tfrac{1}{3}r_{0}R - \tfrac{1}{2}r_{0}V,\quad f = \frac{R + 3V}{6r_{0}},\quad h = -\tfrac{4}{3}R - V. \tag*{\EqT{g1-e-3-457}(457)}\]
The quantity $r_{0}$, like $R$ and $V$, is a function of the temperature, the differential coefficient $\frac{d \log r_{0}}{dt}$ representing the rate of linear expansion of the solid when without stress.

It will not be necessary to discuss equation (\Go{g1-e-3-443}{443}) at length, as the case is entirely analogous to that which has just been treated. (It must be remembered that $\eta_{V'}$, in the discussion of (\Go{g1-e-3-443}{443}), will take the place everywhere of the temperature in the discussion of (\Go{g1-e-3-444}{444}).) If we denote by $V'$ and $R'$ the \textit{elasticity of volume} and the \textit{rigidity}, both determined under the condition of \textit{constant entropy}, (i.e., of \textit{no transmission of heat},) and for states of vanishing stress, we shall have the equations:---
\[V' = - \frac{2e'}{3r_{0}} + \tfrac{4}{3}f'r_{0}, \tag*{\EqT{g1-e-3-458}(458)}\]
\[R' = \frac{2e'}{r_{0}} + 2f'r_{0}, \tag*{\EqT{g1-e-3-459}(459)}\]
\[2e' + 4f'r_{0}^2 + h'r_{0} = 0. \tag*{\EqT{g1-e-3-460}(460)}\]
Whence
\[e' = \tfrac{1}{3}r_{0}R' - \tfrac{1}{2}r_{0}V',\quad f' = \frac{R' + 3V'}{6r_{0}},\quad h' = -\tfrac{4}{3}R' - V'. \tag*{\EqT{g1-e-3-461}(461)}\]
In these equations $r_{0}$, $R'$, and $V'$ are to be regarded as functions of the quantity $\eta_{V'}$.

If we wish to change from one state of reference to another (also isotropic), the changes required in the fundamental equation are easily made. If $a$ denotes the length of any line of the solid in the second state of reference divided by its length in the first, it is evident that when we change from the first state of reference to the second the values of the symbols $\epsilon_{V'}$, $\eta_{V'}$, $\psi_{V'}$, $H$ are divided by $a^3$, that of $E$ by $a^2$, and that of $F$ by $a^4$. In making the change of the state of reference, we must therefore substitute in the fundamental equation of the form (\Go{g1-e-3-444}{444}) $a^3 \psi_{V'}$, $a^2 E$, $a^4 F$, $a^3 H$ for $\psi_{V'}$, $E$, $F$, and $H$, respectively. In the fundamental equation of the form (\Go{g1-e-3-443}{443}), we must make the analogous substitutions, and also substitute $a^3 \eta_{V'}$ for $\eta_{V'}$. (It will be remembered that $i'$, $e'$, $f'$, and $h'$ represent functions of $\eta_{V'}$, and that it is only when their values in terms of $\eta_{V'}$ are substituted, that equation (\Go{g1-e-3-443}{443}) becomes a fundamental equation.)

\SubsH{g1-3-s31}{\Pg{g1-215}{215}\textit{Concerning Solids which absorb Fluids.}}

There are certain bodies which are solid with respect to some of their components, while they have other components which are fluid. In the following discussion, we shall suppose both the solidity and the fluidity to be perfect, so far as any properties are concerned which can affect the conditions of equilibrium,---i.e., we shall suppose that the solid matter of the body is entirely free from plasticity and that there are no passive resistances to the motion of the fluid components except such as vanish with the velocity of the motion,---leaving it to be determined by experiment how far and in what cases these suppositions are realized.

It is evident that equation (\Go{g1-e-3-356}{356}) must hold true with regard to such a body, when the quantities of the fluid components contained in a given element of the solid remain constant. Let $\Gamma_{a}'$, $\Gamma_{b}'$, etc., denote the quantities of the several fluid components contained in an element of the body divided by the volume of the element in the state of reference, or, in other words, let these symbols denote the densities which the several fluid components would have, if the body should be brought to the state of reference while the matter contained in each element remained unchanged. We may then say that equation (\Go{g1-e-3-356}{356}) will hold true, when $\Gamma_{a}'$, $\Gamma_{b}'$, etc., are constant. The complete value of the differential of $\epsilon_{V'}$ will therefore be given by an equation of the form
\[d\epsilon_{V'} = td\eta_{V'} + \textstyle \sum \sum ' \displaystyle \left(X_{X'}d \frac{dx}{dx'} \right) + L_{a} d\Gamma_{a}' + L_{b}d\Gamma_{b}' + \text{etc.} \tag*{\EqT{g1-e-3-462}(462)}\]

Now when the body is in a state of hydrostatic stress, the term in this equation containing the signs of summation will reduce to $-pdv_{V'}$ ($v_{V'}$ denoting, as elsewhere, the volume of the element divided by its volume in the state of reference). For in this case
\[X_{X'} = -p \left(\frac{dy}{dy'} \frac{dz}{dz'} - \frac{dz}{dy'} \frac{dy}{dz'} \right), \tag*{\EqT{g1-e-3-463}(463)}\]
\[\textstyle \sum \sum ' \displaystyle \left(X_{X'} d\frac{dx}{dx'}\right) = -p \textstyle \sum \sum ' \displaystyle \left \{ \left(\frac{dy}{dy'}\frac{dz}{dz'} - \frac{dz}{dy'}\frac{dy}{dz'}\right) d\frac{dx}{dx'} \right \}\]
\[= -pd \begin{vmatrix}\frac{dx}{dx'} & \frac{dx}{dy'} & \frac{dx}{dz'} \\\noalign{\vskip 5pt}\frac{dy}{dx'} & \frac{dy}{dy'} & \frac{dy}{dz'} \\\noalign{\vskip 5pt}\frac{dz}{dx'} & \frac{dz}{dy'} & \frac{dz}{dz'}\end{vmatrix}\]
\[= -pdv_{V'}. \tag*{\EqT{g1-e-3-464}(464)}\]
\Pg{g1-216}{216}We have, therefore, for a state of hydrostatic stress,
\[d\epsilon_{V'} = td\eta_{V'} - pdv_{V'} + L_{a}d\Gamma_{a}' + L_{b}d\Gamma_{b}' + \text{etc.,} \tag*{\EqT{g1-e-3-465}(465)}\]
and multiplying by the volume of the element in the state of reference, which we may regard as constant,
\[d\epsilon = td\eta - pdv + L_{a}dm_{a} + L_{b}dm_{b} + \text{etc.,} \tag*{\EqT{g1-e-3-466}(466)}\]
where $\epsilon$, $\eta$, $v$, $m_{a}$, $m_{b}$, etc., denote the energy, entropy, and volume of the element, and the quantities of its several fluid components. It is evident that the equation will also hold true, if these symbols are understood as relating to a homogeneous body of finite size. The only limitation with respect to the variations is that the element or body to which the symbols relate shall always contain the same solid matter. The varied state may be one of hydrostatic stress or otherwise.

But when the body is in a state of hydrostatic stress, and the solid matter is considered invariable, we have by equation (\Go{g1-e-3-12}{12})
\[d\epsilon = td\eta - pdv + \mu_{a}dm_{a} + \mu_{b}dm_{b} + \text{etc.} \tag*{\EqT{g1-e-3-467}(467)}\]
It should be remembered that the equation cited occurs in a discussion which relates only to bodies of hydrostatic stress, so that the varied state as well as the initial is there regarded as one of hydrostatic stress. But a comparison of the two last equations shows that the last will hold true without any such limitation, and moreover, that the quantities $L_{a}$, $L_{b}$, etc., when determined for a state of hydrostatic stress, are equal to the potentials $\mu_{a}$, $\mu_{b}$, etc.

Since we have hitherto used the term \textit{potential} solely with reference to bodies of hydrostatic stress, we may apply this term as we choose with regard to other bodies. We may therefore call the quantities $L_{a}$, $L_{b}$, etc., the \textit{potentials} for the several fluid components in the body considered, whether the state of the body is one of hydrostatic stress or not, since this use of the term involves only an extension of its former definition. It will also be convenient to use our ordinary symbol for a potential to represent these quantities. Equation (\Go{g1-e-3-462}{462}) may then be written
\[d\epsilon_{V'} = td\eta_{V'} + \textstyle \sum \sum ' \displaystyle \left(X_{X'}d\frac{dx}{dx'} \right) + \mu_{a}d\Gamma_{a}' + \mu_{b}d\Gamma_{b}' + \text{etc.} \tag*{\EqT{g1-e-3-468}(468)}\]
This equation holds true of solids having fluid components without any limitation with respect to the initial state or to the variations, except that the solid matter to which the symbols relate shall remain the same.

In regard to the conditions of equilibrium for a body of this kind, it is evident in the first place that if we make $\Gamma_{a}'$, $\Gamma_{b}'$, etc., constant, we shall obtain from the general criterion of equilibrium
\Pg{g1-217}{217}all the conditions which we have obtained for ordinary solids, and which are expressed by the formulæ (\Go{g1-e-3-364}{364}), (\Go{g1-e-3-374}{374}), (\Go{g1-e-3-380}{380}), (\Go{g1-e-3-382}{382})--(\Go{g1-e-3-384}{384}). The quantities $\Gamma_{1}'$, $\Gamma_{2}^{\prime}$, etc., in the last two formulæ include of course those which have just been represented by $\Gamma_{a}'$, $\Gamma_{b}'$, etc., and which relate to the fluid components of the body, as well as the corresponding quantities relating to its solid components. Again, if we suppose the solid matter of the body to remain without variation in quantity or position, it will easily appear that the potentials for the substances which form the fluid components of the solid body must satisfy the same conditions in the solid body and in the fluids in contact with it, as in the case of entirely fluid masses. See eqs. (\Go{g1-e-3-22}{22}).

The above conditions must however be slightly modified in order to make them sufficient for equilibrium. It is evident that if the solid is dissolved at its surface, the fluid components which are set free may be absorbed by the solid as well as by the fluid mass, and in like manner if the quantity of the solid is increased, the fluid components of the new portion may be taken from the previously existing solid mass. Hence, whenever the \textit{solid} components of the solid body are actual components of the fluid mass, (whether the case is the same with the \textit{fluid} components of the solid body or not,) an equation of the form (\Go{g1-e-3-383}{383}) must be satisfied, in which the potentials $\mu_{a}$, $\mu_{b}$, etc., contained implicitly in the second member of the equation are determined from the solid body. Also if the \textit{solid} components of the solid body are all possible but not all actual components of the fluid mass, a condition of the form (\Go{g1-e-3-384}{384}) must be satisfied, the values of the potentials in the second member being determined as in the preceding case.

The quantities
\[t,\quad X_{X'},\ldots Z_{Z'},\quad \mu_{a},\quad \mu_{b},\ \quad \text{etc.,} \tag*{\EqT{g1-e-3-469}(469)}\]
being differential coefficients of $\epsilon_{V'}$ with respect to thc variables
\[\eta_{V'},\quad \frac{dx}{dx'},\ldots \frac{dz}{dz'},\quad \Gamma_{a}' ,\quad \Gamma_{b}' ,\ \quad \text{etc.,} \tag*{\EqT{g1-e-3-470}(470)}\]
will of course satisfy the necessary relations
\[\frac{dt}{d\frac{dx}{dx'}} = \frac{dX_{X'}}{d\eta_{V'}},\ \quad \text{etc.} \tag*{\EqT{g1-e-3-471}(471)}\]

This result may be generalized as follows. Not only is the second member of equation (\Go{g1-e-3-468}{468}) a complete differential in its present form, but it will remain such if we transfer the sign of differentiation ($d$) from one factor to the other of any term (the sum indicated by the
\Pg{g1-218}{218}symbol $\textstyle \sum \sum '$ is here supposed to be expanded into nine terms), and at the same time change the sign of the term from $+$ to $-$. For to substitute $-\eta_{V'}dt$ for $td\eta_{V'}$, for example, is equivalent to subtracting the complete differential $d(t\eta_{V'})$. Therefore, if we consider the quantities in (\Go{g1-e-3-469}{469}) and (\Go{g1-e-3-470}{470}) which occur in any same term in equation (\Go{g1-e-3-468}{468}) as forming a pair, we may choose as independent variables either quantity of each pair, and the differential coefficient of the remaining quantity of any pair with respect to the independent variable of another pair will be equal to the differential coefficient of the remaining quantity of the second pair with respect to the independent variable of the first, taken positively, if the independent variables of these pairs are both affected by the sign $d$ in equation (\Go{g1-e-3-468}{468}), or are neither thus affected, but otherwise taken negatively. Thus
\[\left( \frac{dX_{X'}}{d\Gamma_{a}'} \right)_{\frac{dx}{dx'}} = \left( \frac{d\mu_{a}}{d\frac{dx}{dx'}} \right)_{\Gamma_{a}'},\quad \left( \frac{dX_{X'}}{d\mu_{a}} \right)_{\frac{dx}{dx'}} = - \left( \frac{d\Gamma_{a}}{d\frac{dx}{dx'}} \right)_{\mu_{a}}, \tag*{\EqT{g1-e-3-472}(472)}\]
\[\left( \frac{d\frac{dx}{dx'}}{d\mu_{a}} \right)_{X_{X'}} = \left( \frac{d\Gamma_{a}'}{dX_{X'}} \right)_{\mu_{a}},\quad \left( \frac{d\frac{dx}{dx'}}{d\Gamma_{a}'} \right)_{X_{X'}} = - \left( \frac{d\mu_{a}}{dX_{X'}} \right)_{\Gamma_{a}'}, \tag*{\EqT{g1-e-3-473}(473)}\]
where in addition to the quantities indicated by the suffixes, the following are to be considered as constant:---either $t$ or $\eta_{V'}$, either $X_{Y'}$ or $\frac{dx}{dy'}$, $\ldots$ either $Z_{Z'}$ or $\frac{dz}{dz'}$, either $\mu_{b}$ or $\Gamma_{b}'$, etc.

It will be observed that when the temperature is constant the conditions $\mu_{a} = \text{const.}$, $\mu_{b}= \text{const.}$, represent the physical condition of a body in contact with a fluid of which the phase does not vary, and which contains the components to which the potentials relate. Also that when $\Gamma_{a}'$, $\Gamma_{b}'$, etc., are constant, the heat absorbed by the body in any infinitesimal change of condition per unit of volume measured in the state of reference is represented by $td\eta_{V'}$. If we denote this quantity by $dQ_{V'}$, and use the suffix $_{Q}$ to denote the condition of no transmission of heat, we may write
\[\left( \frac{d\log t}{d\frac{dx}{dx'}} \right)_{Q} = \left( \frac{dX_{X'}}{dQ_{V'}} \right)_{\frac{dx}{dx'}},\quad \left( \frac{d\log t}{dX_{X'}} \right)_{Q} = - \left( \frac{d\frac{dx}{dx'}}{dQ_{V'}} \right)_{X_{X'}}, \tag*{\EqT{g1-e-3-474}(474)}\]
\[\left( \frac{dQ_{V'}}{dX_{X'}} \right)_{t} = \left( \frac{d\frac{dx}{dx'}}{d\log t} \right)_{X_{X'}},\quad \left( \frac{dQ_{V'}}{d\frac{dx}{dx'}} \right)_{t} = - \left( \frac{dX_{X'}}{d\log t} \right)_{\frac{dx}{dx'}}, \tag*{\EqT{g1-e-3-475}(475)}\]
where $\Gamma_{a}'$, $\Gamma_{b}'$, etc., must be regarded as constant in all the equations, and either $X_{Y'}$ or $\frac{dx}{dy'}$, $\ldots$ either $Z_{Z'}$ or $\frac{dz}{dz'}$, in each equation.

\SecH{g1-3-s32}{\Pg{g1-219}{219}Influence of Surfaces of Discontinuity upon the Equilibrium of Heterogeneous Masses.---Theory of Capillarity.}

We have hitherto supposed, in treating of heterogeneous masses in contact, that they might be considered as separated by mathematical surfaces, each mass being unaffected by the vicinity of the others, so that it might be homogeneous quite up to the separating surfaces both with respect to the density of each of its various components and also with respect to the densities of energy and entropy. That such is not rigorously the case is evident from the consideration that if it were so with respect to the densities of the components it could not be so in general with respect to the density of energy, as the sphere of molecular action is not infinitely small. But we know from observation that it is only within very small distances of such a surface that any mass is sensibly affected by its vicinity,---a natural consequence of the exceedingly small sphere of sensible molecular action,---and this fact renders possible a simple method of taking account of the variations in the densities of the component substances and of energy and entropy, which occur in the vicinity of surfaces of discontinuity. We may use this term, for the sake of brevity, without implying that the discontinuity is absolute, or that the term distinguishes any surface with mathematical precision. It may be taken to denote the non-homogeneous film which separates homogeneous or nearly homogeneous masses.

Let us consider such a surface of discontinuity in a fluid mass which is in equilibrium and uninfluenced by gravity. For the precise measurement of the quantities with which we have to do, it will be convenient to be able to refer to a geometrical surface, which shall be sensibly coincident with the physical surface of discontinuity, but shall have a precisely determined position. For this end, let us take some point in or very near to the physical surface of discontinuity, and imagine a geometrical surface to pass through this point and all other points which are similarly situated with respect to the condition of the adjacent matter. Let this geometrical surface be called the \textit{dividing surface}, and designated by the symbol $S$. It will be observed that the position of this surface is as yet to a certain extent arbitrary, but that the directions of its normals are already everywhere determined, since all the surfaces which can be formed in the manner described are evidently parallel to one another. Let us also imagine a closed surface cutting the surface $S$ and including a part of the homogeneous mass on each side. We will so far limit the form of this closed surface as to suppose that on each side of $S$, as far as there is any want of perfect homogeneity in the fluid masses, the closed surface is such as may be generated by a moving normal to $S$.
\Pg{g1-220}{220}Let the portion of $S$ which is included by the closed surface be denoted by $\mathsf{s}$, and the area of this portion by $s$. Moreover, let the mass contained within the closed surface be divided into three parts by two surfaces, one on each side of $S$, and very near to that surface, although at such distance as to lie entirely beyond the influence of the discontinuity in its vicinity. Let us call the part which contains the surface $\mathsf{s}$ (with the physical surface of discontinuity) $M$, and the homogeneous parts $M'$ and $M''$, and distinguish by $\epsilon$, $\epsilon '$, $\epsilon ''$, $\eta$, $\eta '$, $\eta ''$, $m_{1}$, $m_{1}'$, $m_{1}''$, $m_{2}$, $m_{2}'$, $m_{2}''$, etc., the energies and entropies of these masses, and the quantities which they contain of their various components.

It is necessary, however, to define more precisely what is to be understood in cases like the present by the energy of masses which are only separated from other masses by imaginary surfaces. A part of the total energy which belongs to the matter in the vicinity of the separating surface, relates to pairs of particles which are on different sides of the surface, and such energy is not in the nature of things referable to either mass by itself. Yet, to avoid the necessity of taking separate account of such energy, it will often be convenient to include it in the energies which we refer to the separate masses. When there is no break in the homogeneity at the surface, it is natural to treat the energy as distributed with a uniform density. This is essentially the case with the initial state of the system which we are considering, for it has been divided by surfaces passing in general through homogeneous masses. The only exception---that of the surface which cuts at right angles the non-homogeneous film---(apart from the consideration that without any important loss of generality we may regard the part of this surface within the film as very small compared with the other surfaces) is rather apparent than real, as there is no change in the state of the matter \textit{in the direction perpendicular to this surface}. But in the variations to be considered in the state of the system, it will not be convenient to limit ourselves to such as do not create any discontinuity at the surfaces bounding the masses $M$, $M'$, $M''$; we must therefore determine how we will estimate the energies of the masses in case of such infinitesimal discontinuities as may be supposed to arise. Now the energy of each mass will be most easily estimated by neglecting the discontinuity, i.e., if we estimate the energy on the supposition that beyond the bounding surface the phase is identical with that within the surface. This will evidently be allowable, if it does not affect the total amount of energy. To show that it does not affect this quantity, we have only to observe that, if the energy of the mass on one side of a surface where there is an infinitesimal discontinuity of phase is greater as determined by this rule than if determined by
\Pg{g1-221}{221}any other (suitable) rule, the energy of the mass on the other side must be less by the same amount when determined by the first rule than when determined by the second, since the discontinuity relative to the second mass is equal but opposite in character to the discontinuity relative to the first.

If the entropy of the mass which occupies any one of the spaces considered is not in the nature of things determined without reference to the surrounding masses, we may suppose a similar method to be applied to the estimation of entropy.

With this understanding, let us return to the consideration of the equilibrium of the three masses $M$, $M'$, and $M''$. We shall suppose that there are no limitations to the possible variations of the system due to any want of perfect mobility of the components by means of which we express the composition of the masses, and that these components are independent, i.e., that no one of them can be formed out of the others.

With regard to the mass $M$, which includes the surface of discontinuity, it is necessary for its internal equilibrium that when its boundaries are considered constant, and when we consider only \textit{reversible} variations (i.e., those of which the opposite are also possible), the variation of its energy should vanish with the variations of its entropy and of the quantities of its various components. For changes within this mass will not affect the energy or the entropy of the surrounding masses (when these quantities are estimated on the principle which we have adopted), and it may therefore be treated as an isolated system. For fixed boundaries of the mass $M$, and for reversible variations, we may therefore write
\[\delta \epsilon = A_{0}\delta \eta + A_{1}\delta m_{1} + A_{2}\delta m_{2} + \text{etc.,} \tag*{\EqT{g1-e-3-476}(476)}\]
where $A_{0}$, $A_{1}$, $A_{2}$, etc., are quantities determined by the initial (unvaried) condition of the system. It is evident that $A_{0}$ is the temperature of the lamelliform mass to which the equation relates, or the \textit{temperature at the surface of discontinuity}. By comparison of this equation with (\Go{g1-e-3-12}{12}) it will be seen that the definition of $A_{1}$, $A_{2}$, etc., is entirely analogous to that of the potentials in homogeneous masses, although the mass to which the former quantities relate is not homogeneous, while in our previous definition of potentials, only homogeneous masses were considered. By a natural extension of the term \textit{potential}, we may call the quantities $A_{1}$, $A_{2}$, etc., the \textit{potentials at the surface of discontinuity}. This designation will be farther justified by the fact, which will appear hereafter, that the value of these quantities is independent of the thickness of the lamina ($M$) to which they relate. If we employ our ordinary symbols for temperature and potentials, we may write
\[\delta \epsilon = t\delta \eta + \mu_{1} \delta m_{1} + \mu_{2} \delta m_{2} + \text{etc.} \tag*{\EqT{g1-e-3-477}(477)}\]

\Pg{g1-222}{222}If we substitute $\geqq$ for $=$ in this equation, the formula will hold true of all variations whether reversible or not;\footnote{To illustrate the difference between variations which are reversible, and those which are not, we may conceive of two entirely different substances meeting in equilibrium at a mathematical surface without being at all mixed. We may also conceive of them as mixed in a thin film about the surface where they meet, and then the amount of mixture is capable of variation both by increase and by diminution. But when they are absolutely unmixed, the amount of mixture can be increased, but is incapable of diminution, and it is then consistent with equilibrium that the value of $\delta \epsilon$ (for a variation of the system in which the substances commence to mix) should be greater than the second member of (\Go{g1-e-3-477}{477}). It is not necessary to determine whether precisely such cases actually occur; but it would not be legitimate to overlook the possible occurrence of cases in which variations may be possible while the opposite variations are not.\par It will be observed that the sense in which the term \textit{reversible} is here used is entirely different from that in which it is frequently used in treatises on thermodynamics, where a process by which a system is brought from a state $A$ to a state $B$ is called reversible, to signify that the system may also be brought from the state $B$ to the state $A$ through the same series of intermediate states taken in the reverse order by means of external agencies of the opposite character. The variation of a system from a state $A$ to a state $B$ (supposed to differ infinitely little from the first) is here called reversible when the system is capable of another state $B'$ which bears the same relation to the state $A$ that $A$ bears to $B$.} for if the variation of energy could have a value less than that of the second member of the equation, there must be variation in the condition of $M$ in which its energy is diminished without change of its entropy or of the quantities of its various components.

It is important, however, to observe that for any given values of $\delta \eta$, $\delta m_{1}$, $\delta m_{2}$, etc., while there \textit{may} be possible variations of the nature and state of $M$ for which the value of $\delta \epsilon$ is greater than that of the second member of (\Go{g1-e-3-477}{477}), there \textit{must} always be possible variations for which the value of $\delta \epsilon$ is equal to that of the second member. It will be convenient to have a notation which will enable us to express this by an equation. Let $\mathfrak{d} \epsilon$ denote the smallest value (i.e., the value nearest to $-\infty$) of $\delta \epsilon$ consistent with given values of the other variations, then
\[\mathfrak{d} \epsilon = t\delta \eta + \mu_{1}\delta m_{1} + \mu_{2}\delta m_{2} + \text{etc.} \tag*{\EqT{g1-e-3-478}(478)}\]

For the internal equilibrium of the whole mass which consists of the parts $M$, $M'$, $M''$, it is necessary that
\[\delta \epsilon + \delta \epsilon ' + \delta \epsilon '' \geqq 0 \tag*{\EqT{g1-e-3-479}(479)}\]
for all variations which do not affect the enclosing surface or the total entropy or the total quantity of any of the various components. If we also regard the surfaces separating $M$, $M'$, and $M''$ as invariable, we may derive from this condition, by equations (\Go{g1-e-3-478}{478}) and (\Go{g1-e-3-12}{12}), the following as a \textit{necessary} condition of equilibrium:---
\[t \delta \eta + \mu_{1} \delta m_{1} + \mu_{2}\delta m_{2} + \text{etc.}\]
\[+ t' \delta \eta '+ \mu_{1}' \delta m_{1}' + \mu_{2}'\delta m_{2}' + \text{etc.}\]
\[+ t'' \delta \eta ''+ \mu_{1}'' \delta m_{1}'' + \mu_{2}''\delta m_{2}'' + \text{etc.} \geqq 0, \tag*{\EqT{g1-e-3-480}(480)}\]
\Pg{g1-223}{223}the variations being subject to the equations of condition
\[\left.\begin{array}{@{}L@{}}\delta \eta + \delta \eta ' + \delta \eta '' = 0, \\\noalign{\vskip 2pt} \delta m_{1} + \delta m_{1} ' + \delta m_{1} '' = 0, \\\noalign{\vskip 2pt} \delta m_{2} + \delta m_{2} ' + \delta m_{2} '' = 0, \\\noalign{\vskip 2pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-481}(481)}\]
It may also be the case that some of the quantities $\delta m_{1} '$, $\delta m_{1} ''$, $\delta m_{2}'$, $\delta m_{2}''$, etc., are incapable of negative values or can only have the value zero. This will be the case when the substances to which these quantities relate are not actual or possible components of $M'$ or $M''$. (See page~\Go{g1-64}{64}.) To satisfy the above condition it is necessary and sufficient that
\[t = t' = t'', \tag*{\EqT{g1-e-3-482}(482)}\]
\[\mu_{1}' \delta m_{1}' \geqq \mu_{1} \delta m_{1}',\quad \mu_{2}' \delta m_{2}' \geqq \mu_{2} \delta m_{2}',\ \quad \text{etc.,} \tag*{\EqT{g1-e-3-483}(483)}\]
\[\mu_{1}'' \delta m_{1}'' \geqq \mu_{1} \delta m_{1}'',\quad \mu_{2}'' \delta m_{2}'' \geqq \mu_{2} \delta m_{2}'',\ \quad \text{etc.} \tag*{\EqT{g1-e-3-484}(484)}\]
It will be observed that, if the substance to which $\mu_{1}$, for instance, relates is an actual component of each of the homogeneous masses, we shall have $\mu_{1} = \mu_{1}' = \mu_{1}''.$ If it is an actual component of the first only of these masses, we shall have $\mu_{1} = \mu_{1}'.$ If it is also a possible component of the second homogeneous mass, we shall also have $\mu_{1} \geqq \mu_{1}''.$ If this substance occurs only at the surface of discontinuity, the value of the potential $\mu_{1}$ will not be determined by any equation, but cannot be greater than the potential for the same substance in either of the homogeneous masses in which it may be a possible component.

It appears, therefore, that the particular conditions of equilibrium \textit{relating to temperature and the potentials} which we have before obtained by neglecting the influence of the surfaces of discontinuity (pp.~\Go{g1-65}{65}, \Go{g1-66}{66}, \Go{g1-74}{74}) are not invalidated by the influence of such discontinuity in their application to homogeneous parts of the system bounded like $M'$ and $M''$ by imaginary surfaces lying within the limits of homogeneity,---a condition which may be fulfilled by surfaces very near to the surfaces of discontinuity. It appears also that similar conditions will apply to the non-homogeneous films like $M$, which separate such homogeneous masses. The properties of such films, which are of course different from those of homogeneous masses, require our farther attention.

The volume occupied by the mass $M$ is divided by the surface $\mathsf{s}$ into two parts which we will call $v'''$ and $v''''$, $v'''$ lying next to $M'$, and $v''''$ to $M''$. Let us imagine these volumes filled by masses having throughout the same temperature, pressure and potentials, and the same densities of energy and entropy, and of the various components,
\Pg{g1-224}{224}as the masses $M'$ and $M''$ respectively. We shall then have, by equation (\Go{g1-e-3-12}{12}), if we regard the volumes as constant,
\[\delta \epsilon ''' = t' \delta \eta ''' + \mu_{1}' \delta m_{1}''' + \mu_{2}' \delta m_{2}''' + \text{etc.,} \tag*{\EqT{g1-e-3-485}(485)}\]
\[\delta \epsilon '''' = t'' \delta \eta '''' + \mu_{1}'' \delta m_{1}'''' + \mu_{2}'' \delta m_{2}'''' + \text{etc.;} \tag*{\EqT{g1-e-3-486}(486)}\]
whence, by (\Go{g1-e-3-482}{482})--(\Go{g1-e-3-484}{484}), we have for reversible variations
\[\delta \epsilon ''' = t \delta \eta ''' + \mu_{1} \delta m_{1}''' + \mu_{2} \delta m_{2}''' + \text{etc.,} \tag*{\EqT{g1-e-3-487}(487)}\]
\[\delta \epsilon '''' = t \delta \eta '''' + \mu_{1} \delta m_{1}'''' + \mu_{2} \delta m_{2}'''' + \text{etc.} \tag*{\EqT{g1-e-3-488}(488)}\]
From these equations and (\Go{g1-e-3-477}{477}), we have for reversible variations
\[\delta (\epsilon - \epsilon ''' - \epsilon '''') = t \delta (\eta - \eta ''' - \eta '''') + \mu_{1} \delta (m_{1} - m_{1}''' - m_{1}'''') + \mu_{2} \delta (m_{2} - m_{2}''' - m_{2}'''') + \text{etc.} \tag*{\EqT{g1-e-3-489}(489)}\]
Or, if we set\footnote{It will be understood that the $^S$ here used is not an algebraic exponent, but is only intended as a distinguishing mark. The Roman letter $S$ has not been used to denote any quantity.}
\[\epsilon^S = \epsilon - \epsilon ''' - \epsilon '''',\quad \eta^S = \eta - \eta ''' - \eta '''', \tag*{\EqT{g1-e-3-490}(490)}\]
\[m_{1}^S = m_{1} - m_{1}''' - m_{1}'''',\quad m_{2}^S = m_{2} - m_{2}''' - m_{2}'''',\ \text{etc.,} \tag*{\EqT{g1-e-3-491}(491)}\]
we may write
\[\delta \epsilon^S = t \delta \eta^S + \mu_{1} \delta m_{1}^S + \mu_{2} \delta m_{2}^S + \text{etc.} \tag*{\EqT{g1-e-3-492}(492)}\]
This is true of reversible variations in which the surfaces which have been considered are fixed. It will be observed that $\epsilon^S$ denotes the excess of the energy of the actual mass which occupies the total volume which we have considered over that energy which it would have, if on each side of the surface $S$ the density of energy had the same uniform value quite up to that surface which it has at a sensible distance from it; and that $\eta^S$, $m_{1}^S$, $m_{2}^S$, etc., have analogous significations. It will be convenient, and need not be a source of any misconception, to call $\epsilon^S$ and $\eta^S$ the energy and entropy of the \textit{surface} (or the \textit{superficial} energy and entropy), $\frac{\epsilon^S}{s}$ and $\frac{\eta^S}{s}$ the \textit{superficial densities} of energy and entropy, $\frac{m_{1}^S}{s}$, $\frac{m_{2}^S}{s}$, etc., the \textit{superficial densities} of the several components.

Now these quantities ($\epsilon^S$, $\eta^S$, $m_{1}^S$, etc.) are determined partly by the state of the physical system which we are considering, and partly by the various imaginary surfaces by means of which these quantities have been defined. The position of these surfaces, it will be remembered, has been regarded as fixed in the variation of the system. It is evident, however, that the form of that portion of these surfaces which lies in the region of homogeneity on either side of the surface of discontinuity cannot affect the values of these quantities. To obtain the complete value of $\delta \epsilon^S$ for reversible variations, we have
\Pg{g1-225}{225}therefore only to regard variations in the position and form of the limited surface $\mathsf{s}$, as this determines all of the surfaces in question lying within the region of non-homogeneity. Let us first suppose the form of $\mathsf{s}$ to remain unvaried and only its position in space to vary, either by translation or rotation. No change in (\Go{g1-e-3-492}{492}) will be necessary to make it valid in this case. For the equation is valid if $\mathsf{s}$ remains fixed and the material system is varied in position; also, if the material system and $\mathsf{s}$ are both varied in position, while their relative position remains unchanged. Therefore, it will be valid if the surface alone varies its position.

But if the form of $\mathsf{s}$ be varied, we must add to the second member of (\Go{g1-e-3-492}{492}) terms which shall represent the value of
\[\delta \epsilon^S - t \delta \eta^S - \mu_{1}\delta m_{1}^S - \mu_{2} \delta m_{2}^S - \text{etc.}\]
due to such variation in the form of $\mathsf{s}$. If we suppose $\mathsf{s}$ to be sufficiently small to be considered uniform throughout in its curvatures- and in respect to the state of the surrounding matter, the value of the above expression will be determined by the variation of its area $\delta s$ and the variations of its principal curvatures $\delta c_{1}$ and $\delta c_{2}$, and we may write
\[\begin{alignedat}{2} \delta \epsilon^S & = t \delta \eta^S + \mu_{1} \delta m_{1}^S + \mu_{2}\delta m_{2}^S + \text{etc.} \\ & + \sigma \delta s + C_{1} \delta c_{1} + C_{2} \delta c_{2}, \\ \end{alignedat} \tag*{\EqT{g1-e-3-493}(493)}\]
or
\[\begin{alignedat}{2} \delta \epsilon^S & = t \delta \eta^S + \mu_{1} \delta m_{1}^S + \mu_{2}\delta m_{2}^S + \text{etc.} \\ & + \sigma \delta s + \tfrac{1}{2} (C_{1} + C_{2}) \delta (c_{1} + c_{2}) + \tfrac{1}{2} (C_{1} - C_{2}) \delta (c_{1} - c_{2}), \\ \end{alignedat} \tag*{\EqT{g1-e-3-494}(494)}\]
$\sigma$, $C_{1},$ and $C_{2}$ denoting quantities which are determined by the initial state of the system and the position and form of $\mathsf{s}$. The above is the complete value of the variation of $\epsilon^S$ for reversible variations of the system. But it is always possible to give such a position to the surface $\mathsf{s}$ that $C_{1} + C_{2}$ shall vanish.

To show this, it will be convenient to write the equation in the longer form \{see (\Go{g1-e-3-490}{490}), (\Go{g1-e-3-491}{491})\}
\[\begin{array}{@{}LL@{}}\delta \epsilon - t \delta \eta - \mu_{1} \delta m_{1} - \mu_{2}\delta m_{2} - \text{etc.} & \\\noalign{\vskip 6pt} - \delta \epsilon ''' + t \delta \eta ''' + \mu_{1} \delta m_{1} ''' + \mu_{2}\delta m_{2} ''' + \text{etc.} & \\\noalign{\vskip 6pt} - \delta \epsilon '''' + t \delta \eta '''' + \mu_{1} \delta m_{1} '''' + \mu_{2}\delta m_{2} '''' + \text{etc.} & \\\noalign{\vskip 6pt} = \sigma \delta s + \tfrac{1}{2}(C_{1} + C_{2}) \delta (c_{1} + c_{2}) + \tfrac{1}{2} (C_{1} - C_{2}) \delta (c_{1} - c_{2}), & \ \quad \text{\EqT{g1-e-3-495}(495)}\end{array}\]
i.e., by (\Go{g1-e-3-482}{482})--(\Go{g1-e-3-484}{484}) and (\Go{g1-e-3-12}{12}),
\[\begin{alignedat}{2} \delta \epsilon - t \delta \eta & - \mu_{1} \delta m_{1} - \mu_{2}\delta m_{2} - \text{etc.} + p' \delta v''' + p'' \delta v'''' \\ & = \sigma \delta s + \tfrac{1}{2} (C_{1} + C_{2}) \delta (c_{1} + c_{2}) + \tfrac{1}{2} (C_{1} - C_{2}) \delta (c_{1} - c_{2}). \\ \end{alignedat} \tag*{\EqT{g1-e-3-496}(496)}\]

From this equation it appears in the first place that the pressure is the same in the two homogeneous masses separated by a plane
\Pg{g1-226}{226}surface of discontinuity. For let us imagine the material system to remain unchanged, while the plane surface $\mathsf{s}$ without change of area or of form moves in the direction of its normal. As this does not affect the boundaries of the mass $M$,
\[\delta \epsilon - t \delta \eta - \mu_{1} \delta m_{1} - \mu_{2} \delta m_{2} - \text{etc.} = 0.\]
Also $\delta s = 0$, $\delta (c_{1} + c_{2}) = 0$, $\delta (c_{1} - c_{2}) = 0$, and $\delta v''' = - \delta v''''$. Hence $p' = p''$, when the surface of discontinuity is plane.

Let us now examine the effect of different positions of the surface $\mathsf{s}$ in the same material system upon the value of $C_{1} + C_{2}$, supposing at first that in the initial state of the system the surface of discontinuity is plane. Let us give the surface $\mathsf{s}$ some particular position. In the initial state of the system this surface will of course be plane like the physical surface of discontinuity, to which it is parallel. In the varied state of the system, let it become a portion of a spherical surface having positive curvature; and at sensible distances from this surface let the matter be homogeneous and with the same phases as in the initial state of the system; also at and about the surface let the state of the matter so far as possible be the same as at and about the plane surface in the initial state of the system. (Such a variation in the system may evidently take place negatively as well as positively, as the surface may be curved toward either side. But whether such a variation is consistent with the maintenance of equilibrium is of no consequence, since in the preceding equations only the initial state is supposed to be one of equilibrium.) Let the surface $\mathsf{s}$, placed as supposed, whether in the initial or the varied state of the surface, be distinguished by the symbol $\mathsf{s}'$. Without changing either the initial or the varied state of the material system, let us make another supposition with respect to the imaginary surface $\mathsf{s}$. In the unvaried system let it be parallel to its former position but removed from it a distance $\lambda$ on the side on which lie the centers of positive curvature. In the varied state of the system, let it be spherical and concentric with $\mathsf{s}'$, and separated from it by the same distance $\lambda$. It will of course lie on the same side of $\mathsf{s}'$ as in the unvaried system. Let the surface $\mathsf{s}$, placed in accordance with this second supposition, be distinguished by the symbol $\mathsf{s}''$. Both in the initial and the varied state, let the perimeters of $\mathsf{s}'$ and $\mathsf{s}''$ be traced by a common normal. Now the value of
\[\delta \epsilon - t \delta \eta - \mu_{1} \delta m_{1} - \mu_{2} \delta m_{2} - \text{etc.}\]
in equation (\Go{g1-e-3-496}{496}) is not affected by the position of $\mathsf{s}$, being determined simply by the body $M$. The same is true of $p' \delta v''' + p'' \delta v''''$ or $p' \delta (v''' + v'''')$, $v''' + v''''$ being the volume of $M$. Therefore the second member of (\Go{g1-e-3-496}{496}) will have the same value whether the expressions relate to $\mathsf{s}'$ or $\mathsf{s}''$. Moreover, $\delta (c_{1} - c_{2}) = 0$ both for $\mathsf{s}'$ and $\mathsf{s}''$. If
\Pg{g1-227}{227}we distinguish the quantities determined for $\mathsf{s}'$ and for $\mathsf{s}''$ by the marks $'$ and $''$, we may therefore write
\[\sigma ' \delta s' + \tfrac{1}{2} (C_{1}' + C_{2}') \delta (c_{1}' + c_{2}') = \sigma '' \delta s'' + \tfrac{1}{2} (C_{1}'' + C_{2}'') \delta (c_{1}'' + c_{2}'').\]
\begin{flalign*}&\text{Now if we make}&& \delta s'' = 0, &&\end{flalign*}
we shall have by geometrical necessity
\[\delta s' = s\lambda \delta (c_{1}'' + c_{2}'').\]
Hence
\[\sigma ' s \lambda \delta (c_{1}'' + c_{2}'') + \tfrac{1}{2} (C_{1}' + C_{2}') \delta (c_{1}' + c_{2}') = \tfrac{1}{2} (C_{1}'' + C_{2}'') \delta (c_{1}'' + c_{2}'').\]
\begin{flalign*}&\text{But}&& \delta (c_{1}' + c_{2}') = \delta (c_{1}'' + c_{2}''). &&\end{flalign*}
\begin{flalign*}&\text{Therefore,}&& C_{1}' + C_{2}' + 2 \sigma ' s \lambda = C_{1}'' + C_{2}''. &&\end{flalign*}
This equation shows that we may give a positive or negative value to $C_{1}'' + C_{2}''$ by placing $\mathsf{s}''$ a sufficient distance on one or on the other side of $\mathsf{s}'$. Since this is true when the (unvaried) surface is plane, it must also be true when the surface is nearly plane. And for this purpose a surface may be regarded as nearly plane, when the radii of curvature are very large in proportion to the thickness of the non-homogeneous film. This is the case when the radii of curvature have any sensible size. In general, therefore, whether the surface of discontinuity is plane or curved it is possible to place the surface $\mathsf{s}$ so that $C_{1} + C_{2}$ in equation (\Go{g1-e-3-494}{494}) shall vanish.

Now we may easily convince ourselves by equation (\Go{g1-e-3-493}{493}) that if $\mathsf{s}$ is placed within the non-homogeneous film, and $s = 1$, the quantity $\sigma$ is of the same order of magnitude as the values of $\epsilon^S$, $\eta^S$, $m_{1}^S$, $m_{2}^S$, etc., while the values of $C_{1}$ and $C_{2}$ are of the same order of magnitude as the changes in the values of the former quantities caused by increasing the curvature of $\mathsf{s}$ by unity. Hence, on account of the thinness of the non-homogeneous film, since it can be very little affected by such a change of curvature in $\mathsf{s}$, the values of $C_{1}$ and $C_{2}$ must in general be very small relatively to $\sigma$. And hence, if $\mathsf{s}'$ be placed within the non-homogeneous film, the value of $\lambda$ which will make $C_{1}'' + C_{2}''$ vanish must be very small (of the same order of magnitude as the thickness of the non-homogeneous film). The position of $\mathsf{s}$, therefore, which will make $C_{1} + C_{2}$ in (\Go{g1-e-3-494}{494}) vanish, will in general be sensibly coincident with the physical surface of discontinuity.

We shall hereafter suppose, when the contrary is not distinctly indicated, that the surface $\mathsf{s}$, in the unvaried state of the system, has such a position as to make $C_{1} + C_{2} = 0$. It will be remembered that the surface $\mathsf{s}$ is a part of a larger surface $S$, which we have called the \textit{dividing surface}, and which is coextensive with the physical surface of discontinuity. We may suppose that the position of the dividing surface is everywhere determined by similar considerations. This
\Pg{g1-228}{228}is evidently consistent with the suppositions made on page~\Go{g1-219}{219} with regard to this surface.

We may therefore cancel the term
\[\tfrac{1}{2}(C_{1} + C_{2}) \delta (c_{1} + c_{2})\]
in (\Go{g1-e-3-494}{494}). In regard to the following term, it will be observed that $C_{1}$ must necessarily be equal to $C_{2}$, when $c_{1} = c_{2}$, which is the case when the surface of discontinuity is plane. Now on account of the thinness of the non-homogeneous film, we may always regard it as composed of parts which are approximately plane. Therefore, without danger of sensible error, we may also cancel the term
\[\tfrac{1}{2}(C_{1} - C_{2}) \delta (c_{1} - c_{2}).\]

Equation (\Go{g1-e-3-494}{494}) is thus reduced to the form
\[\delta \epsilon^S = t \delta \eta^S + \sigma \delta s + \mu_{1} \delta m_{1}^S + \mu_{2} \delta m_{2}^S + \text{etc.} \tag*{\EqT{g1-e-3-497}(497)}\]
We may regard this as the complete value of $\delta \epsilon^S$, for all reversible variations in the state of the system supposed initially in equilibrium, when the dividing surface has its initial position determined in the manner described.

The above equation is of fundamental importance in the theory of capillarity. It expresses a relation with regard to surfaces of discontinuity analogous to that expressed by equation (\Go{g1-e-3-12}{12}) with regard to homogeneous masses. From the two equations may be directly deduced the conditions of equilibrium of heterogeneous masses in contact, subject or not to the action of gravity, without disregard of the influence of the surfaces of discontinuity. The general problem, including the action of gravity, we shall take up hereafter; at present we shall only consider, as hitherto, a small part of a surface of discontinuity with a part of the homogeneous mass on either side, in order to deduce the additional condition which may be found when we take account of the motion of the dividing surface.

We suppose as before that the mass especially considered is bounded by a surface of which all that lies in the region of non-homogeneity is such as may be traced by a moving normal to the dividing surface. But instead of dividing the mass as before into four parts, it will be sufficient to regard it as divided into two parts by the dividing surface. The energy, entropy, etc., of these parts, estimated on the supposition that its nature (including density of energy, etc.) is uniform quite up to the dividing surface, will be denoted by $\epsilon '$, $\eta '$, etc., $\epsilon ''$, $\eta ''$, etc. Then the total energy will be $\epsilon^S + \epsilon ' + \epsilon ''$, and the general condition of internal equilibrium will be that
\[\delta \epsilon^S + \delta \epsilon ' + \delta \epsilon '' \geqq 0, \tag*{\EqT{g1-e-3-498}(498)}\]
\Pg{g1-229}{229}when the bounding surface is fixed, and the total entropy and total quantities of the various components are constant. We may suppose $\eta^S$, $\eta '$, $\eta ''$, $m_{1}^S$, $m_{1}'$, $m_{1}''$, $m_{2}^S$, $m_{2}'$, $m_{2}'',$ etc., to be all constant. Then by (\Go{g1-e-3-497}{497}) and (\Go{g1-e-3-12}{12}) the condition reduces to
\[\sigma \delta s - p' \delta v' - p'' \delta v'' = 0. \tag*{\EqT{g1-e-3-499}(499)}\]
(We may set $=$ for $\geqq$, since changes in the position of the dividing surface can evidently take place in either of two opposite directions.) This equation has evidently the same form as if a membrane without rigidity and having a tension $\sigma$, uniform in all directions, existed at the dividing surface. Hence the particular position which we have chosen for this surface may be called the surface of tension, and $\sigma$ the superficial tension. If all parts of the dividing surface move a uniform normal distance $\delta N$, we shall have
\[\delta s = (c_{1} + c_{2})s \delta N,\quad \delta v' = s \delta N,\quad \delta v'' = -s \delta N;\]
\begin{flalign*}&\text{whence}&& \sigma (c_{1} + c_{2}) = p' - p'', &&\tag*{\EqT{g1-e-3-500}(500)}\end{flalign*}
the curvatures being positive when their centers lie on the side to which $p'$ relates. This is the condition which takes the place of that of equality of pressure (see pp.~\Go{g1-65}{65}, \Go{g1-74}{74}) for heterogeneous fluid masses in contact, when we take account of the influence of the surfaces of discontinuity. We have already seen that the conditions relating to temperature and the potentials are not affected by these surfaces.

\SubsH{g1-3-s33}{\textit{Fundamental Equations for Surfaces of Discontinuity between Fluid Masses.}}

In equation (\Go{g1-e-3-497}{497}) the initial state of the system is supposed to be one of equilibrium. The only limitation with respect to the varied state is that the variation shall be reversible, i.e., that an opposite variation shall be possible. Let us now confine our attention to variations in which the system remains in equilibrium. To distinguish this case, we may use the character $d$ instead of $\delta$, and write
\[d\epsilon^S = td\eta^S + \sigma ds + \mu_{1} dm_{1}^S + \mu_{2} dm_{2}^S + \text{etc.} \tag*{\EqT{g1-e-3-501}(501)}\]
Both the states considered being states of equilibrium, the limitation with respect to the reversibility of the variations may be neglected, since the variations will always be reversible in at least one of the states considered.

If we integrate this equation, supposing the area $s$ to increase from zero to any finite value $s$, while the material system to a part of which the equation relates remains without change, we obtain
\[\epsilon^S = t\eta^S + \sigma s + \mu_{1} m_{1}^S + \mu_{2} m_{2}^S + \text{etc.,} \tag*{\EqT{g1-e-3-502}(502)}\]
\Pg{g1-230}{230}which may be applied to any portion of any surface of discontinuity (in equilibrium) which is of the same nature throughout, or throughout which the values of $t$, $\sigma$, $\mu_{1}$, $\mu_{2}$, etc., are constant.

If we differentiate this equation, regarding all the quantities as variable, and compare the result with (\Go{g1-e-3-501}{501}), we obtain
\[\eta^S dt + s d\sigma + m_{1}^S d\mu_{1} + m_{2}^S d\mu_{2} + \text{etc.} = 0. \tag*{\EqT{g1-e-3-503}(503)}\]

If we denote the \textit{superficial densities} of energy, of entropy, and of the several component substances (see page~\Go{g1-224}{224}) by $\epsilon_{S}$, $\eta_{S}$, $\Gamma_{1}$, $\Gamma_{2}$, etc., we have
\[\epsilon_{S} = \frac{\epsilon^S}{s},\quad \eta_{S} = \frac{\eta^S}{s}, \tag*{\EqT{g1-e-3-504}(504)}\]
\[\Gamma_{1} = \frac{m_{1}^S}{s},\quad \Gamma_{2} = \frac{m_{2}^S}{s},\ \quad \text{etc.,} \tag*{\EqT{g1-e-3-505}(505)}\]
and the preceding equations may be reduced to the form
\[d\epsilon_{S} = td\eta_{S} + \mu_{1} d\Gamma_{1} + \mu_{2} d\Gamma_{2} + \text{etc.,} \tag*{\EqT{g1-e-3-506}(506)}\]
\[\epsilon_{S} = t\eta_{S} + \sigma + \mu_{1} \Gamma_{1} + \mu_{2} \Gamma_{2} + \text{etc.,} \tag*{\EqT{g1-e-3-507}(507)}\]
\[d\sigma = - \eta_{S} dt - \Gamma_{1} d\mu_{1} - \Gamma_{2} d\mu_{2} - \text{etc.} \tag*{\EqT{g1-e-3-508}(508)}\]

Now the contact of the two homogeneous masses does not impose any restriction upon the variations of phase of either, except that the temperature and the potentials for actual components shall have the same value in both. \{See (\Go{g1-e-3-482}{482})--(\Go{g1-e-3-484}{484}) and (\Go{g1-e-3-500}{500}).\} For however the values of the pressures in the homogeneous masses may vary (on account of arbitrary variations of the temperature and potentials), and however the superficial tension may vary, equation (\Go{g1-e-3-500}{500}) may always be satisfied by giving the proper curvature to the surface of tension, so long, at least, as the difference of pressures is not great. Moreover, if any of the potentials $\mu_{1}$, $\mu_{2},$ etc., relate to substances which are found only at the surface of discontinuity, their values may be varied by varying the superficial densities of those substances. The values of $t$, $\mu_{1}$, $\mu_{2},$ etc., are therefore independently variable, and it appears from equation (\Go{g1-e-3-508}{508}) that $\sigma$ is a function of these quantities. If the form of this function is known, we may derive from it by differentiation $n+1$ equations ($n$ denoting the total number of component substances) giving the values of $\eta_{S}$, $\Gamma_{1}$, $\Gamma_{2}$, etc., in terms of the variables just mentioned. This will give us, with (\Go{g1-e-3-507}{507}), $n+3$ independent equations between the $2n+4$ quantities which occur in that equation. These are all that exist, since $n+1$ of these quantities are independently variable. Or, we may consider that we have $n+3$ independent equations between the $2n+5$ quantities occurring in equation (\Go{g1-e-3-502}{502}), of which $n+2$ are independently variable.

\Pg{g1-231}{231}An equation, therefore, between
\[\sigma, t, \mu_{1}, \mu_{2}, \text{etc.,} \tag*{\EqT{g1-e-3-509}(509)}\]
may be called a fundamental equation for the surface of discontinuity. An equation between
\[\epsilon^S, \eta^S, s, m_{1}^S, m_{2}^S, \text{etc.,} \tag*{\EqT{g1-e-3-510}(510)}\]
\begin{flalign*}&\text{or between}&& \epsilon_{S}, \eta_{S}, \Gamma_{1}, \Gamma_{2}, \text{etc.} &&\tag*{\EqT{g1-e-3-511}(511)}\end{flalign*}
may also be called a fundamental equation in the same sense. For it is evident from (\Go{g1-e-3-501}{501}) that an equation may be regarded as subsisting between the variables (\Go{g1-e-3-510}{510}), and if this equation be known, since $n+2$ of the variables may be regarded as independent (viz., $n+1$ for the $n+1$ variations in the nature of the surface of discontinuity, and one for the area of the surface considered), we may obtain by differentiation and comparison with (\Go{g1-e-3-501}{501}), $n+2$ additional equations between the $2n+5$ quantities occurring in (\Go{g1-e-3-502}{502}). Equation (\Go{g1-e-3-506}{506}) shows that equivalent relations can be deduced from an equation between the variables (\Go{g1-e-3-511}{511}). It is moreover quite evident that an equation between the variables (\Go{g1-e-3-510}{510}) must be reducible to the form of an equation between the ratios of these variables, and therefore to an equation between the variables (\Go{g1-e-3-511}{511}).

The same designation may be applied to any equation from which, by differentiation and the aid only of general principles and relations, $n+3$ independent relations between the same $2n+5$ quantities may be obtained.
\begin{flalign*}&\text{If we set}&& \psi^S = \epsilon^S - t\eta^S, &&\tag*{\EqT{g1-e-3-512}(512)}\end{flalign*}
we obtain by differentiation and comparison with (\Go{g1-e-3-501}{501})
\[d\psi^S = -\eta^S dt + \sigma ds + \mu_{1} dm_{1}^S + \mu_{2} dm_{2}^S + \text{etc.} \tag*{\EqT{g1-e-3-513}(513)}\]
An equation, therefore, between $\psi^S$, $t$, $s$, $m_{1}^S$, $m_{2}^S$, etc., is a fundamental equation, and is to be regarded as entirely equivalent to either of the other fundamental equations which have been mentioned.

The reader will not fail to notice the analogy between these fundamental equations, which relate to surfaces of discontinuity, and those relating to homogeneous masses, which have been described on pages~\Go{g1-85}{85}--\Go{g1-89}{89}.

\SubsH{g1-3-s34}{\textit{On the Experimental Determination of Fundamental Equations for Surfaces of Discontinuity between Fluid Masses.}}

When all the substances which are found at a surface of discontinuity are components of one or the other of the homogeneous masses, the potentials $\mu_{1}$, $\mu_{2}$, etc., as well as the temperature, may be determined from these homogeneous masses.\footnote{It is here supposed that the thermodynamic properties of the homogeneous masses have already been investigated, and that the fundamental equations of these masses may be regarded as known.} The tension $\sigma$ may
\Pg{g1-232}{232}be determined by means of the relation (\Go{g1-e-3-500}{500}). But our measurements are practically confined to cases in which the difference of the pressures in the homogeneous masses is small; for with increasing differences of pressure the radii of curvature soon become too small for measurement. Therefore, although the equation $p' = p''$ (which is equivalent to an equation between $t$, $\mu_{1}$, $\mu_{2}$, etc., since $p'$ and $p''$ are both functions of these variables) may not be exactly satisfied in cases in which it is convenient to measure the tension, yet this equation is so nearly satisfied in all the measurements of tension which we can make, that we must regard such measurements as simply establishing the values of $\sigma$ for values of $t$, $\mu_{1}$, $\mu_{2}$, etc., which satisfy the equation $p' = p''$, but not as sufficient to establish the rate of change in the value of $\sigma$ for variations of $t$, $\mu_{1}$, $\mu_{2}$, etc., which are inconsistent with the equation $p' = p''$.

To show this more distinctly, let $t$, $\mu_{2}$, $m_{3}$, etc., remain constant, then by (\Go{g1-e-3-508}{508}) and (\Go{g1-e-3-98}{98})
\[\begin{aligned} d\sigma & = -\Gamma_{1} d\mu_{1}, \\ dp' & = \gamma_{1}' d\mu_{1}, \\ dp'' & = \gamma_{1}'' d\mu_{1},\end{aligned}\]
$\gamma_{1}'$ and $\gamma_{1}''$ denoting the densities $\frac{m_{1}'}{v'}$ and $\frac{m_{1}''}{v''}.$ Hence,
\[dp' - dp'' = (\gamma_{1}' - \gamma_{1}'') d\mu_{1},\]
\begin{flalign*}&\text{and}&& \Gamma_{1}d(p' - p'') = (\gamma_{1}'' - \gamma_{1}')d\sigma. &&\end{flalign*}
But by (\Go{g1-e-3-500}{500})
\[(c_{1} + c_{2}) d\sigma + \sigma d(c_{1} + c_{2}) = d(p' - p'').\]
Therefore,
\[\Gamma_{1}(c_{1} + c_{2})d\sigma + \Gamma_{1}\sigma d(c_{1} + c_{2}) = (\gamma_{1}'' - \gamma_{1}') d\sigma,\]
\begin{flalign*}&\text{or}&& \{\gamma_{1}'' - \gamma_{1}' - \Gamma_{1}(c_{1} + c_{2})\}d\sigma = \Gamma_{1}\sigma d(c_{1} + c_{2}). &&\end{flalign*}
Now $\Gamma_{1}(c_{1} + c_{2})$ will generally be very small compared with $\gamma_{1}'' - \gamma_{1}'.$ Neglecting the former term, we have
\[\frac{d\sigma}{\sigma} = \frac{\Gamma_{1}}{\gamma_{1}'' - \gamma_{1}'} d(c_{1} + c_{2}).\]
To integrate this equation, we may regard $\Gamma_{1}$, $\gamma_{1}'$, $\gamma_{1}''$ as constant. This will give, as an approximate value,
\[\log{\frac{\sigma}{\sigma '}} = \frac{\Gamma_{1}}{\gamma_{1}'' - \gamma_{1}'} (c_{1} + c_{2}),\]
$\sigma '$ denoting the value of $\sigma$ when the surface is plane. From this it appears that when the radii of curvature have any sensible magnitude, the value of $\sigma$ will be sensibly the same as when the surface is plane and the temperature and all the potentials except one have the same values, unless the component for which the potential has
\Pg{g1-233}{233}not the same value has very nearly the same density in the two homogeneous masses, in which case, the condition under which the variations take place is nearly equivalent to the condition that the pressures shall remain equal.

Accordingly, we cannot in general expect to determine the superficial density $\Gamma_{1}$ from its value $- \left(\frac{d\sigma}{d\mu_{1}} \right)_{t, \mu}$\footnote{The suffixed $\mu$ is used to denote that all the potentials except that occurring in the denominator of the differential coefficient are to be regarded as constant.} by measurements of superficial tensions. The case will be the same with $\Gamma_{2}$, $\Gamma_{3}$, etc., and also with $\eta_{S}$, the superficial density of entropy.

The quantities $\epsilon_{S}$, $\eta_{S}$, $\Gamma_{1}$, $\Gamma_{2}$, etc., are evidently too small in general to admit of direct measurement. When one of the components, however, is found only at the surface of discontinuity, it may be more easy to measure its superficial density than its potential. But except in this case, which is of secondary interest, it will generally be easy to determine $\sigma$ in terms of $t$, $\mu_{1}$, $\mu_{2}$, etc., with considerable accuracy for plane surfaces, and extremely difficult or impossible to determine the fundamental equation more completely.

\SubsH{g1-3-s35}{\textit{Fundamental Equations for Plane Surfaces of Discontinuity between Fluid Masses.}}

An equation giving $\sigma$ in terms of $t$, $\mu_{1}$, $\mu_{2}$, etc., which will hold true only so long as the surface of discontinuity is plane, may be called a fundamental equation for a plane surface of discontinuity.
It will be interesting to see precisely what results can be obtained from such an equation, especially with respect to the energy and entropy and the quantities of the component substances in the vicinity of the surface of discontinuity.

These results can be exhibited in a more simple form, if we deviate to a certain extent from the method which we have been following. The particular position adopted for the dividing surface (which determines the superficial densities) was chosen in order to make the term $\tfrac{1}{2}(C_{1} + C_{2}) \delta(c_{1} + c_{2})$ in (\Go{g1-e-3-494}{494}) vanish. But when the curvature of the surface is not supposed to vary, such a position of the dividing surface is not necessary for the simplification of the formula. It is evident that equation (\Go{g1-e-3-501}{501}) will hold true for plane surfaces (supposed to remain such) without reference to the position of the dividing surface, except that it shall be parallel to the surface of discontinuity. We are therefore at liberty to choose such a position for the dividing surface as may for any purpose be convenient.

None of the equations (\Go{g1-e-3-502}{502})--(\Go{g1-e-3-513}{513}), which are either derived from (\Go{g1-e-3-501}{501}), or serve to define new symbols, will be affected by such a
\Pg{g1-234}{234}change in the position of the dividing surface. But the expressions $\epsilon^S$, $\eta^S$, $m_{1}^S$, $m_{2}^S$, etc., as also $\epsilon_{S}$, $\eta_{S}$, $\Gamma_{1}$, $\Gamma_{2}$, etc., and $\psi^S$, will of course have different values when the position of that surface is changed. The quantity $\sigma$, however, which we may regard as defined by equations (\Go{g1-e-3-501}{501}), or, if we choose, by (\Go{g1-e-3-502}{502}) or (\Go{g1-e-3-507}{507}), will not be affected in value by such a change. For if the dividing surface be moved a distance $\lambda$ measured normally and toward the side to which $v''$ relates, the quantities
\[\epsilon_{S},\quad \eta_{S},\quad \Gamma_{1},\quad \Gamma_{2},\ \quad \text{etc.,}\]
will evidently receive the respective increments
\[\lambda(\epsilon_{V}'' - \epsilon_{V}'),\quad \lambda(\eta_{V}'' - \eta_{V}'),\quad \lambda(\gamma_{1}'' - \gamma_{1}'),\quad \lambda(\gamma_{2}'' - \gamma_{2}'),\ \quad \text{etc.,}\]
$\epsilon_{V}'$, $\epsilon_{V}''$, $\eta_{V}'$, $\eta_{V}''$ denoting the densities of energy and entropy in the two homogeneous masses. Hence, by equation (\Go{g1-e-3-507}{507}), $\sigma$ will receive the increment
\[\lambda (\epsilon_{V}'' - \epsilon_{V}') - t\lambda (\eta_{V}'' - \eta_{V}') - \mu_{1}\lambda (\gamma_{1}'' - \gamma_{1}') - \mu_{2}\lambda (\gamma_{2}'' - \gamma_{2}') - \text{etc.}\]
But by (\Go{g1-e-3-93}{93})
\[\begin{aligned} -p'' & = \epsilon_{V}'' - t\eta_{V}'' - \mu_{1}\gamma_{1}'' - \mu_{2}\gamma_{2}'' - \text{etc.,} \\ -p' & = \epsilon_{V}' - t\eta_{V}' - \mu_{1}\gamma_{1}' - \mu_{2}\gamma_{2}' - \text{etc.}\end{aligned}\]
Therefore, since $p' = p''$, the increment in the value of $\sigma$ is zero. The value of $\sigma$ is therefore independent of the position of the dividing surface, when this surface is plane. But when we call this quantity the superficial tension, we must remember that it will not have its characteristic properties as a tension with reference to any arbitrary surface. Considered as a tension, its position is in the surface which we have called the surface of tension, and, strictly speaking, nowhere else. The positions of the dividing surface, however, which we shall consider, will not vary from the surface of tension sufficiently to make this distinction of any practical importance.

It is generally possible to place the dividing surface so that the total quantity of any desired component in the vicinity of the surface of discontinuity shall be the same as if the density of that component were uniform on each side quite up to the dividing surface. In other words, we may place the dividing surface so as to make any one of the quantities $\Gamma_{1}$, $\Gamma_{2}$, etc., vanish. The only exception is with regard to a component which has the same density in the two homogeneous masses. With regard to a component which has very nearly the same density in the two masses such a location of the dividing surface might be objectionable, as the dividing surface might fail to coincide sensibly with the physical surface of discontinuity. Let us suppose that $\gamma_{1}'$ is not equal (nor very nearly equal) to $\gamma_{1}''$, and that the dividing surface is so placed as to make $\Gamma_{1} = 0$. Then equation (\Go{g1-e-3-508}{508}) reduces to
\[d\sigma = -\eta_{S(1)}dt - \Gamma_{2(1)}d\mu_{2} - \Gamma_{3(1)}d\mu_{3} - \text{etc.,} \tag*{\EqT{g1-e-3-514}(514)}\]
\Pg{g1-235}{235}where the symbols $\eta_{S(1)}$, $\Gamma_{2(1)}$, etc., are used for greater distinctness to denote the values of $\eta_{S}$, $\Gamma_{2}$, etc., as determined by a dividing surface placed so that $\Gamma_{1} = 0$. Now we may consider all the differentials in the second member of this equation as independent, without violating the condition that the surface shall remain plane, i.e., that $dp' = dp''$. This appears at once from the values of $dp'$ and $dp''$ given by equation (\Go{g1-e-3-98}{98}). Moreover, as has already been observed, when the fundamental equations of the two homogeneous masses are known, the equation $p' = p''$ affords a relation between the quantities $t$, $\mu_{1}$, $\mu_{2}$, etc. Hence, when the value of $\sigma$ is also known for plane surfaces in terms of $t$, $\mu_{1}$, $\mu_{2}$, etc., we can eliminate $\mu_{1}$ from this expression by means of the relation derived from the equality of pressures, and obtain the value of $\sigma$ for plane surfaces in terms of $t$, $\mu_{2}$, $\mu_{3}$, etc. From this, by differentiation, we may obtain directly the values of $\eta_{S(1)}$, $\Gamma_{2(1)}$, $\Gamma_{3(1)}$, etc., in terms of $t$, $\mu_{2}$, $\mu_{3}$, etc. This would be a convenient form of the fundamental equation. But, if the elimination of $p'$, $p''$, and $\mu_{1}$ from the finite equations presents algebraic difficulties, we can in all cases easily eliminate $dp'$, $dp''$, $d\mu_{1}$ from the corresponding differential equations and thus obtain a differential equation from which the values of $\eta_{S(1)}$, $\Gamma_{2(1)}$, $\Gamma_{3(1)}$, etc., in terms of $t$, $\mu_{1}$, $\mu_{2}$, etc., may be at once obtained by comparison with (\Go{g1-e-3-514}{514}).\footnote{If liquid mercury meets the mixed vapors of water and mercury in a plane surface, and we use $\mu_{1}$ and $\mu_{2}$ to denote the potentials of mercury and water respectively, and place the dividing surface so that $\Gamma_{1} = 0$, i.e., so that the total quantity of mercury is the same as if the liquid mercury reached this surface on one side and the mercury vapor on the other without change of density on either side, then $\Gamma_{2(1)}$ will represent the amount of water in the vicinity of this surface, per unit of surface, above that which there would be, if the water-vapor just reached the surface without change of density, and this quantity (which we may call the quantity of water condensed upon the surface of the mercury) will be determined by the equation \[\Gamma_{2(1)} = -\frac{d\sigma}{d\mu_{2}}.\] (In this differential coefficient as well as the following, the temperature is supposed to remain constant and the surface of discontinuity plane. Practically, the latter condition may be regarded as fulfilled in the case of any ordinary curvatures.)\par If the pressure in the mixed vapors conforms to the law of Dalton (see pp.~\Go{g1-155}{155}, \Go{g1-157}{157}), we shall have for constant temperature \[dp_{2} = \gamma_{2}d\mu_{2},\] where $p_{2}$ denotes the part of the pressure in the vapor due to the water-vapor, and $\gamma_{2}$ the density of the water-vapor. Hence we obtain \[\Gamma_{2(1)} = -\gamma_{2} \frac{d\sigma}{dp_{2}}.\] For temperatures below 100$^\circ$ centigrade, this will certainly be accurate, since the pressure due to the vapor of mercury may be neglected.\par The value of $\sigma$ for $p_{2} = 0$ and the temperature of 20$^\circ$ centigrade must be nearly the same as the superficial tension of mercury in contact with air, or 55.03 grammes per linear meter according to Quincke (\textit{Pogg. Ann.}, Bd.~139, p.~27). The value of $\sigma$ at the same temperature, when the condensed water begins to have the properties of water in mass, will be equal to the sum of the superficial tensions of mercury in contact with water and of water in contact with its own vapor. This will be, according to the same authority, 42.58 + 8.25, or 50.83 grammes per meter, if we neglect the difference of the tensions of water with its vapor and water with air. As $p_{2}$, therefore, increases from zero to 236400 grammes per square meter (when water begins to be condensed \textit{in mass}), $\sigma$ diminishes from about 55.03 to about 50.83 grammes per linear meter. If the general course of the values of $\sigma$ for intermediate values of $p_{2}$ were determined by experiment, we could easily form an approximate estimate of the values of the superficial density $\Gamma_{2(1)}$ for different pressures less than that of saturated vapor. It will be observed that the determination of the superficial density does not by any means depend upon inappreciable differences of superficial tension. The greatest difficulty in the determination would doubtless be that of distinguishing between the diminution of superficial tension due to the water and that due to other substances which might accidentally be present. Such determinations are of considerable practical importance on account of the use of mercury in measurements of the specific gravity of vapors.}

\Pg{g1-236}{236}The same physical relations may of course be deduced without giving up the use of the surface of tension as a dividing surface, but the formulæ which express them will be less simple. If we make $t$, $\mu_{3}$, $\mu_{4}$, etc., constant, we have by (\Go{g1-e-3-98}{98}) and (\Go{g1-e-3-508}{508})
\[\begin{aligned} dp' & = \gamma_{1}' d\mu_{1} + \gamma_{2}' d\mu_{2}, \\ dp'' & = \gamma_{1}'' d\mu_{1} + \gamma_{2}'' d\mu_{2}, \\ d\sigma & = -\Gamma_{1}d\mu_{1} - \Gamma_{2}d\mu_{2},\end{aligned}\]
where we may suppose $\Gamma_{1}$ and $\Gamma_{2}$ to be determined with reference to the surface of tension. Then, if $dp' = dp''$,
\[(\gamma_{1}' - \gamma_{1}'')d\mu_{1} + (\gamma_{2}' - \gamma_{2}'')d\mu_{2} = 0,\]
and
\[d\sigma = \Gamma_{1}\frac{\gamma_{2}' - \gamma_{2}''}{\gamma_{1}' - \gamma_{1}''}d\mu_{2} - \Gamma_{2}d\mu_{2}.\]
That is,
\[\left( \frac{d\sigma}{d\mu_{2}} \right)_{p' - p'', t, \mu_{3}, \mu_{4}, \text{etc.}} = -\Gamma_{2} + \Gamma_{1} \frac{\gamma_{2}' - \gamma_{2}''}{\gamma_{1}' - \gamma_{1}''}. \tag*{\EqT{g1-e-3-515}(515)}\]
The reader will observe that $\frac{\Gamma_{1}}{\gamma_{1}' - \gamma_{1}''}$ represents the distance between the surface of tension and that dividing surface which would make $\Gamma_{1} = 0$; the second number of the last equation is therefore equivalent to $- \Gamma_{2(1)}$.

If any component substance has the same density in the two homogeneous masses separated by a plane surface of discontinuity, the value of the superficial density for that component is independent of the position of the dividing surface. In this case alone we may derive the value of the superficial density of a component with reference to the surface of tension from the fundamental equation for plane surfaces alone. Thus in the last equation, when $\gamma_{2}' = \gamma_{2}''$, the second member will reduce to $- \Gamma_{2}$. It will be observed that to
\Pg{g1-237}{237}make $p' - p''$, $t$, $\mu_{3}$, $\mu_{4}$, etc. constant is in this case equivalent to making $t$, $\mu_{1}$, $\mu_{3}$, $\mu_{4}$, etc. constant.

Substantially the same is true of the superficial density of entropy or of energy, when either of these has the same density in the two homogeneous masses.\footnote{With respect to questions which concern only the form of surfaces of discontinuity, such precision as we have employed in regard to the position of the dividing surface is evidently quite unnecessary. This precision has not been used for the sake of the mechanical part of the problem, which does not require the surface to be defined with greater nicety than we can employ in our observations, but in order to give determinate values to the superficial densities of energy, entropy, and the component substances, which quantities, as has been seen, play an important part in the relations between the tension of a surface of discontinuity, and the composition of the masses which it separates.\par The product $\sigma s$ of the superficial tension and the area of the surface, may be regarded as the \textit{available energy} due to the surface in a system in which the temperature and the potentials $\mu_{1}$, $\mu_{2}$, etc.---or the differences of these potentials and the gravitational potential (see page~\Go{g1-148}{148}) when the system is subject to gravity---are maintained sensibly constant. The value of $\sigma$, as well as that of $s$, is sensibly independent of the precise position which we may assign to the dividing surface (so long as this is sensibly coincident with the surface of discontinuity), but $\epsilon_{S}$, the \textit{superficial density of energy}, as the term is used in this paper, like the superficial densities of entropy and of the component substances, requires a more precise localization of the dividing surface.}

\SubsH{g1-3-s36}{\textit{Concerning the Stability of Surfaces of Discontinuity between Fluid Masses.}}

We shall first consider the stability of a film separating homogeneous masses with respect to changes in its nature, while its position and the nature of the homogeneous masses are not altered. For this purpose, it will be convenient to suppose that the homogeneous masses are very large, and thoroughly stable with respect to the possible formation of any different homogeneous masses out of their components, and that the surface of discontinuity is plane and uniform.

Let us distinguish the quantities which relate to the actual components of one or both of the homogeneous masses by the suffixes $_{a}$, $_{b}$, etc., and those which relate to components which are found only at the surface of discontinuity by the suffixes $_{g}$, $_{h}$, etc., and consider the variation of the energy of the whole system in consequence of a given change in the nature of a small part of the surface of discontinuity, while the entropy of the whole system and the total quantities of the several components remain constant, as well as the volume of each of the homogeneous masses, as determined by the surface of tension. This small part of the surface of discontinuity in its changed state is supposed to be still uniform in nature, and such as may subsist in equilibrium between the given homogeneous masses, which will evidently not be sensibly altered in nature or thermodynamic state.
The remainder of the surface of discontinuity is also supposed to
\Pg{g1-238}{238}remain uniform, and on account of its infinitely greater size to be infinitely less altered in its nature than the first part. Let $\Delta \epsilon^S$ denote the increment of the superficial energy of this first part, $\Delta \eta^S$, $\Delta m_{a}^S$, $\Delta m_{b}^S$, etc., $\Delta m_{g}^S$, $\Delta m_{h}^S$, etc., the increments of its superficial entropy and of the quantities of the components which we regard as belonging to the surface. The increments of entropy and of the various components which the rest of the system receive will be expressed by
\[-\Delta \eta^S,\quad -\Delta m_{a}^S,\quad -\Delta m_{b}^S ,\ \quad \text{etc.,}\ -\Delta m_{g}^S ,\quad -\Delta m_{h}^S ,\ \quad \text{etc.,}\]
and the consequent increment of energy will be by (\Go{g1-e-3-12}{12}) and (\Go{g1-e-3-501}{501})
\[-t\Delta \eta^S - \mu_{a}\Delta m_{a}^S - \mu_{b}\Delta m_{b}^S - \text{etc.} - \mu_{g} \Delta m_{g}^S - \mu_{h}\Delta m_{h}^S - \text{etc.}\]
Hence the total increment of energy in the whole system will be
\[\left.\begin{array}{@{}LL@{}}\Delta \epsilon^S - t\Delta \eta^S & - \mu_{a} \Delta m_{a}^S - \mu_{b} \Delta m_{b}^S - \text{etc.} \\\noalign{\vskip 2pt} & -\mu_{g} \Delta m_{g}^S - \mu_{h} \Delta m_{h}^S - \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-516}(516)}\]
If the value of this expression is necessarily positive, for finite changes as well as infinitesimal in the nature of the part of the film to which $\Delta \epsilon^S$, etc. relate,\footnote{In the case of infinitesimal changes in the nature of the film, the sign $\Delta$ must be interpreted, as elsewhere in this paper, without neglect of infinitesimals of the higher orders. Otherwise, by equation (\Go{g1-e-3-501}{501}), the above expression would have the value zero.} the increment of energy of the whole system will be positive for any possible changes in the nature of the film, and the film will be stable, at least with respect to changes in its nature, as distinguished from its position. For, if we write
\[D\epsilon^S,\quad D\eta^S ,\quad Dm_{a}^S ,\quad Dm_{b}^S ,\ \quad \text{etc.,}Dm_{g}^S ,\quad Dm_{h}^S ,\ \quad \text{etc.,}\]
for the energy, etc. of any element of the surface of discontinuity, we have from the supposition just made
\[\begin{array}{@{}LL@{}}\Delta D\epsilon^S - t\Delta D\eta^S & - \mu_{a} \Delta Dm_{a}^S, - \mu_{b} \Delta Dm_{b}^S - \text{etc.} \\\noalign{\vskip 2pt} & -\mu_{g} \Delta Dm_{g}^S - \mu_{h} \Delta Dm_{h}^S - \text{etc.} > 0;\end{array} \tag*{\EqT{g1-e-3-517}(517)}\]
and integrating for the whole surface, since
\[\Delta \int Dm_{g}^S = 0,\quad \Delta \int Dm_{h}^S = 0,\ \quad \text{etc.,}\]
we have
\[\Delta \int D\epsilon^S - t\Delta \int D\eta^S - \mu_{a} \Delta \int Dm_{a}^S - \mu_{b} \Delta \int Dm_{b}^S - \text{etc.} > 0. \tag*{\EqT{g1-e-3-518}(518)}\]
Now $\Delta \int D\eta^S$ is the increment of the entropy of the whole surface, and $-\Delta \int D\eta^S$ is therefore the increment of the entropy of the two homogeneous masses. In like manner, $-\Delta \int Dm_{a}^S$, $-\Delta \int Dm_{b}^S$, etc., are the increments of the quantities of the components in these masses. The expression
\[- t\Delta \int D\eta^S - \mu_{a} \Delta \int Dm_{a}^S - \mu_{b} \Delta \int Dm_{b}^S - \text{etc.}\]
denotes therefore, according to equation (\Go{g1-e-3-12}{12}), the increment of energy of the two homogeneous masses, and since $\Delta \int D\epsilon^S$ denotes the
\Pg{g1-239}{239}increment of energy of the surface, the above condition expresses that the increment of the total energy of the system is positive. That we have only considered the possible formation of such films as are capable of existing in equilibrium between the given homogeneous masses can not invalidate the conclusion in regard to the stability of the film, for in considering whether any state of the system will have less energy than the given state, we need only consider the state of least energy, which is necessarily one of equilibrium.

If the expression (\Go{g1-e-3-516}{516}) is capable of a negative value for an infinitesimal change in the nature of the part of the film to which the symbols relate, the film is obviously unstable.

If the expression is capable of a negative value, but only for finite and not for infinitesimal changes in the nature of this part of the film, the film is \textit{practically unstable},\footnote{With respect to the sense in which this term is used, compare page~\Go{g1-79}{79}.} i.e., if such a change were made in a small part of the film, the disturbance would tend to increase. But it might be necessary that the initial disturbance should also have a finite magnitude in respect to the extent of surface in which it occurs; for we cannot suppose that the thermodynamic relations of an infinitesimal part of a surface of discontinuity are independent of the adjacent parts. On the other hand, the changes which we have been considering are such that every part of the film remains in equilibrium with the homogeneous masses on each side; and if the energy of the system can be diminished by a finite change satisfying this condition, it may perhaps be capable of diminution by an infinitesimal change which does not satisfy the same condition. We must therefore leave it undetermined whether the film, which in this case is practically unstable, is or is not unstable in the strict mathematical sense of the term.

Let us consider more particularly the condition of practical stability, in which we need not distinguish between finite and infinitesimal changes. To determine whether the expression (\Go{g1-e-3-516}{516}) is capable of a negative value, we need only consider the least value of which it is capable. Let us write it in the fuller form
\[\left.\begin{array}{@{}LL@{}}\epsilon^{S''} - \epsilon^{S'} - t(\eta^{S''} - \eta^{S'}) & - \mu_{a}(m_{a}^{S''} - m_{a}^{S'}) - \mu_{b}(m_{b}^{S''} - m_{b}^{S'}) - \text{etc.} \\\noalign{\vskip 2pt} & - \mu_{g}'(m_{g}^{S''} - m_{g}^{S'}) - \mu_{h}'(m_{h}^{S''} - m_{h}^{S'}) - \text{etc.,}\end{array}\right\} \tag*{\EqT{g1-e-3-519}(519)}\]
where the single and double accents distinguish the quantities which relate to the first and second states of the film, the letters without accents denoting those quantities which have the same value in both states. The differential of this expression when the quantities distinguished by double accents are alone considered variable, and the area of the surface is constant, will reduce by (\Go{g1-e-3-501}{501}) to the form
\[(\mu_{g}'' - \mu_{g}')dm_{g}^{S''} + (\mu_{h}'' - \mu_{h}')dm_{h}^{S''} + \text{etc.}\]
\Pg{g1-240}{240}To make this incapable of a negative value, we must have
\[\begin{array}{@{}L@{}}\mu_{g}'' = \mu_{g}',\quad\text{unless}\quad m_{g}^{S''} = 0, \\\noalign{\vskip 5pt} \mu_{h}'' = \mu_{h}',\quad\text{unless}\quad m_{h}^{S''} = 0.\end{array}\]
In virtue of these relations and by equation (\Go{g1-e-3-502}{502}), the expression (\Go{g1-e-3-519}{519}), i.e., (\Go{g1-e-3-516}{516}), will reduce to
\[\sigma '' s - \sigma ' s,\]
which will be positive or negative according as
\[\sigma '' - \sigma ' \tag*{\EqT{g1-e-3-520}(520)}\]
is positive or negative.

That is, if the tension of the film is less than that of any other film of the same components which can exist between the same homogeneous masses (which has therefore the same values of $t$, $\mu_{a}$, $\mu_{b}$, etc.), and which moreover has the same values of the potentials $\mu_{g}$, $\mu_{h}$, etc., so far as it contains the substances to which these relate, then the first film will be stable. But the film will be practically unstable, if any other such film has a less tension. (Compare the expression (\Go{g1-e-3-141}{141}), by which the practical stability of homogeneous masses is tested.)

It is, however, evidently necessary for the stability of the surface of discontinuity with respect to \textit{deformation}, that the value of the superficial tension should be positive. Moreover, since we have by (\Go{g1-e-3-502}{502}) for the surface of discontinuity
\[\epsilon^S - t\eta^S - \mu_{a}m_{a}^S - \mu_{b}m_{b}^S - \text{etc.} - \mu_{g}m_{g}^S - \mu_{h}m_{h}^S - \text{etc.} = \sigma s,\]
and by (\Go{g1-e-3-93}{93}) for the two homogeneous masses
\[\begin{aligned} \epsilon ' - t\eta ' + pv' - \mu_{a}m_{a}' - \mu_{b}m_{b}' - \text{etc.} & = 0, \\ \epsilon '' - t\eta '' + pv'' - \mu_{a}m_{a}'' - \mu_{b}m_{b}'' - \text{etc.} & = 0,\end{aligned}\]
if we denote by
\[\epsilon,\quad \eta,\quad v,\quad m_{a},\quad m_{b},\ \quad \text{etc.,}\ m_{g},\quad m_{h},\ \quad \text{etc.,}\]
the total energy, etc. of a composite mass consisting of two such homogeneous masses divided by such a surface of discontinuity, we shall have by addition of these equations
\[\epsilon - t\eta + pv - \mu_{a}m_{a} - \mu_{b}m_{b} - \text{etc.} - \mu_{g}m_{g} - \mu_{h}m_{h} - \text{etc.} = \sigma s.\]
Now if the value of $\sigma$ is negative, the value of the first member of this equation will decrease as $s$ increases, and may therefore be decreased by making the mass to consist of thin alternate strata of the two kinds of homogeneous masses which we are considering. There will be no limit to the decrease which is thus possible with a given value of $v$, so long as the equation is applicable, i.e., so long as the strata have the properties of similar bodies in mass. But it
\Pg{g1-241}{241}may easily be shown (as in a similar case on pages~\Go{g1-77}{77}, \Go{g1-78}{78}) that when the values of
\[t,\quad p,\quad \mu_{a},\quad \mu_{b},\ \quad \text{etc.,}\ \mu_{g},\quad \mu_{h},\ \quad \text{etc.,}\]
are regarded as fixed, being determined by the surface of discontinuity in question, and the values of
\[\epsilon,\quad \eta,\quad m_{a},\quad m_{b},\ \quad \text{etc.,}\ m_{g},\quad m_{h},\ \quad \text{etc.,}\]
are variable and may be determined by any body having the given volume $v$, the first member of this equation cannot have an infinite negative value, and must therefore have a least possible value, which will be negative, if any value is negative, that is, if $\sigma$ is negative.

The body determining $\epsilon$, $\eta$, etc. which will give this least value to this expression will evidently be sensibly homogeneous. With respect to the formation of such a body, the system consisting of the two homogeneous masses and the surface of discontinuity with the negative tension is by (\Go{g1-e-3-53}{53}) (see also page~\Go{g1-79}{79}) at least practically unstable, if the surface of discontinuity is very large, so that it can afford the requisite material without sensible alteration of the values of the potentials. (This limitation disappears, if all the component substances are found in the homogeneous masses.) Therefore, in a system satisfying the conditions of practical stability with respect to the possible formation of all kinds of homogeneous masses, negative tensions of the surfaces of discontinuity are necessarily excluded.

Let us now consider the condition which we obtain by applying (\Go{g1-e-3-516}{516}) to infinitesimal changes. The expression may be expanded as before to the form (\Go{g1-e-3-519}{519}), and then reduced by equation (\Go{g1-e-3-502}{502}) to the form
\[s(\sigma '' - \sigma ') + m_{g}^{S''}(\mu_{g}'' - \mu_{g}') + m_{h}^{S''}(\mu_{h}'' - \mu_{h}') + \text{etc.}\]
That the value of this expression shall be positive when the quantities are determined by two films which differ infinitely little is a necessary condition of the stability of the film to which the single accents relate. But if one film is stable, the other will in general be so too, and the distinction between the films with respect to stability is of importance only at the limits of stability. If all films for all values of $\mu_{g}$, $\mu_{h}$, etc. are stable, or all within certain limits, it is evident that the value of the expression must be positive when the quantities are determined by any two infinitesimally different films within the same limits. For such collective determinations of stability the condition may be written
\[-s\Delta \sigma - m_{g}^S \Delta \mu_{g} - m_{h}^S \Delta \mu_{h} - \text{etc.} > 0,\]
or
\[\Delta \sigma < -\Gamma_{g}\Delta \mu_{g} - \Gamma_{h}\Delta \mu_{h} - \text{etc.} \tag*{\EqT{g1-e-3-521}(521)}\]
On comparison of this formula with (\Go{g1-e-3-508}{508}), it appears that within the limits of stability the second and higher differential coefficients of the
\Pg{g1-242}{242}tension considered as a function of the potentials for the substances which are found only at the surface of discontinuity (the potentials for the substances found in the homogeneous masses and the temperature being regarded as constant) satisfy the conditions which would make the tension a maximum if the necessary conditions relative to the first differential coefficients were fulfilled.

In the foregoing discussion of stability, the surface of discontinuity is supposed plane. In this case, as the tension is supposed positive, there can be no tendency to a change of form of the surface. We now pass to the consideration of changes consisting in or connected with motion and change of form of the surface of tension, which we shall at first suppose to be and to remain spherical and uniform throughout.

In order that the equilibrium of a spherical mass entirely surrounded by an indefinitely large mass of different nature shall be neutral with respect to changes in the value of $r$, the radius of the sphere, it is evidently necessary that equation (\Go{g1-e-3-500}{500}), which in this case may be written
\[2\sigma = r(p' - p''), \tag*{\EqT{g1-e-3-522}(522)}\]
as well as the other conditions of equilibrium, shall continue to hold true for varying values of $r$. Hence, for a state of equilibrium which is on the limit between stability and instability, it is necessary that the equation
\[2d\sigma = (p' - p'')dr + rdp'\]
shall be satisfied, when the relations between $d\sigma$, $dp'$, and $dr$ are determined from the fundamental equations on the supposition that the conditions of equilibrium relating to temperature and the potentials remain satisfied. (The differential coefficients in the equations which follow are to be determined on this supposition.) Moreover, if
\[r\frac{dp'}{dr} < 2\frac{d\sigma}{dr} - p' + p'', \tag*{\EqT{g1-e-3-523}(523)}\]
i.e., if the pressure of the interior mass increases less rapidly (or decreases more rapidly) with increasing radius than is necessary to preserve neutral equilibrium, the equilibrium is stable. But if
\[r\frac{dp'}{dr} > 2\frac{d\sigma}{dr} - p' + p''; \tag*{\EqT{g1-e-3-524}(524)}\]
the equilibrium is unstable. In the remaining case, when
\[r\frac{dp'}{dr} = 2\frac{d\sigma}{dr} - p' + p'', \tag*{\EqT{g1-e-3-525}(525)}\]
farther conditions are of course necessary to determine absolutely whether the equilibrium is stable or unstable, but in general the
\Pg{g1-243}{243}equilibrium will be stable in respect to change in one direction and unstable in respect to change in the opposite direction, and is therefore to be considered unstable. In general, therefore, we may call (\Go{g1-e-3-523}{523}) the condition of stability.

When the interior mass and the surface of discontinuity are formed entirely of substances which are components of the external mass, $p'$ and $\sigma$ cannot vary, and condition (\Go{g1-e-3-524}{524}) being satisfied the equilibrium is unstable.

But if either the interior homogeneous mass or the surface of discontinuity contains substances which are not components of the enveloping mass, the equilibrium may be stable. If there is but one such substance, and we denote its densities and potential by $\gamma_{1}'$, $\Gamma_{1}$, and $\mu_{1}$, the condition of stability (\Go{g1-e-3-523}{523}) will reduce to the form
\[\left( r\frac{dp'}{d\mu_{1}} - 2\frac{d\sigma}{d\mu_{1}} \right) \frac{d\mu_{1}}{dr} < p'' - p',\]
or, by (\Go{g1-e-3-98}{98}) and (\Go{g1-e-3-508}{508}),
\[(r\gamma_{1}' + 2\Gamma_{1}) \frac{d\mu_{1}}{dr} < p'' - p'. \tag*{\EqT{g1-e-3-526}(526)}\]
In these equations and in all which follow in the discussion of this case, the temperature and the potentials $\mu_{2}$, $\mu_{3}$, etc. are to be regarded as constant. But
\[\gamma_{1}' v' + \Gamma_{1}s,\]
which represents the total quantity of the component specified by the suffix, must be constant. It is evidently equal to
\[\tfrac{4}{3}\pi r^3 \gamma_{1}' + 4\pi r^2 \Gamma_{1}.\]
Dividing by $4\pi$ and differentiating, we obtain
\[(r^2 \gamma_{1}' + 2r\Gamma_{1})dr + \tfrac{1}{3}r^3 d\gamma_{1}' + r^2 d\Gamma_{1} = 0,\]
or, since $\gamma_{1}'$ and $\Gamma_{1}$ are functions of $\mu_{1}$,
\[(r\gamma_{1}' + 2\Gamma_{1})dr + \left( \frac{r^2}{3} \frac{d\gamma_{1}'}{d\mu_{1}} + r\frac{d\Gamma_{1}}{d\mu_{1}}\right) d\mu_{1} = 0. \tag*{\EqT{g1-e-3-527}(527)}\]
By means of this equation, the condition of stability is brought to the form
\[\frac{(r\gamma_{1}' + 2\Gamma_{1})^2}{\frac{r^2}{3}\frac{d\gamma_{1}'}{d\mu_{1}} + r\frac{d\Gamma_{1}}{d\mu_{1}}} > p' - p''. \tag*{\EqT{g1-e-3-528}(528)}\]
If we eliminate $r$ by equation (\Go{g1-e-3-522}{522}), we have
\[\frac{\left( \frac{\gamma_{1}'}{p' - p''} + \frac{\Gamma_{1}}{\sigma} \right)^2}{\frac{1}{3(p' - p'')} \frac{d\gamma_{1}'}{d\mu_{1}} + \frac{1}{2\sigma} \frac{d\Gamma_{1}}{d\mu_{1}}} > 1. \tag*{\EqT{g1-e-3-529}(529)}\]
If $p'$ and $\sigma$ are known in terms of $t$, $\mu_{1}$, $\mu_{2}$, etc., we may express the first member of this condition in terms of the same variables and $p''$.
\Pg{g1-244}{244}This will enable us to determine, for any given state of the external mass, the values of $\mu_{1}$ which will make the equilibrium stable or unstable.

If the component to which $\gamma_{1}'$ and $\Gamma_{1}$ relate is found only at the surface of discontinuity, the condition of stability reduces to
\[\frac{\Gamma_{1}^2}{\sigma} \frac{d\mu_{1}}{d\Gamma_{1}} > \frac{1}{2}. \tag*{\EqT{g1-e-3-530}(530)}\]
\begin{flalign*}&\text{Since}&& \Gamma_{1} = -\frac{d\sigma}{d\mu_{1}}, &&\end{flalign*}
we may also write
\[\frac{\Gamma_{1}}{\sigma} \frac{d\sigma}{d\Gamma_{1}} < -\frac{1}{2},\quad\text{or}\quad \frac{d\log \sigma}{d\log \Gamma_{1}} < -\frac{1}{2}. \tag*{\EqT{g1-e-3-531}(531)}\]
Again, if $\Gamma_{1} = 0$ and $\frac{d\Gamma_{1}}{d\mu_{1}} = 0$, the condition of stability reduces to
\[\frac{3\gamma_{1}^{'2}}{p' - p''} \frac{d\mu_{1}}{d\gamma_{1}'} > 1. \tag*{\EqT{g1-e-3-532}(532)}\]
\begin{flalign*}&\text{Since}&& \gamma_{1}' = \frac{dp'}{d\mu_{1}}, &&\end{flalign*}
we may also write
\[\frac{\gamma_{1}'}{p' - p''} \frac{dp'}{d\gamma_{1}'} > \frac{1}{3},\quad\text{or}\quad \frac{d\log(p' - p'')}{d\log \gamma_{1}'} > \frac{1}{3}. \tag*{\EqT{g1-e-3-533}(533)}\]
When $r$ is large, this will be a close approximation for any values of $\Gamma_{1}$, unless $\gamma_{1}'$ is very small. The two special conditions (\Go{g1-e-3-531}{531}) and (\Go{g1-e-3-533}{533}) might be derived from very elementary considerations.

Similar conditions of stability may be found when there are more substances than one in the inner mass or the surface of discontinuity, which are not components of the enveloping mass. In this case, we have instead of (\Go{g1-e-3-526}{526}) a condition of the form
\[(r\gamma_{1}' + 2\Gamma_{1})\frac{d\mu_{1}}{dr} + (r\gamma_{2}' + 2\Gamma_{2}) \frac{d\mu_{2}}{dr} + \text{etc.} < p'' - p', \tag*{\EqT{g1-e-3-534}(534)}\]
from which $\frac{d\mu_{1}}{dr}$, $\frac{d\mu_{2}}{dr}$, etc. may be eliminated by means of equations derived from the conditions that
\[\gamma_{1}' v' + \Gamma_{1}s,\quad \gamma_{2}' v' + \Gamma_{2}s,\ \quad \text{etc.}\]
must be constant.

Nearly the same method may be applied to the following problem. Two different homogeneous fluids are separated by a diaphragm having a circular orifice, their volumes being invariable except by the motion of the surface of discontinuity, which adheres to the edge of the orifice;---to determine the stability or instability of this surface when in equilibrium.

\Pg{g1-245}{245}The condition of stability derived from (\Go{g1-e-3-522}{522}) may in this case be written
\[r\frac{d(p' - p'')}{dv'} < 2\frac{d\sigma}{dv'} - (p' - p'')\frac{dr}{dv'}, \tag*{\EqT{g1-e-3-535}(535)}\]
where the quantities relating to the concave side of the surface of tension are distinguished by a single accent.

If both the masses are infinitely large, or if one which contains all the components of the system is infinitely large, $p' - p''$ and $\sigma$ will be constant, and the condition reduces to
\[\frac{dr}{dv'} < 0.\]
The equilibrium will therefore be stable or unstable according as the surface of tension is less or greater than a hemisphere.

To return to the general problem:---if we denote by $x$ the part of the axis of the circular orifice intercepted between the center of the orifice and the surface of tension, by $R$ the radius of the orifice, and by $V'$ the value of $v'$ when the surface of tension is plane, we shall have the geometrical relations
\[R^2 = 2rx - x^2,\]
\begin{flalign*}&\text{and}&& \begin{aligned} v' & = V' + \tfrac{2}{3}\pi r^2 x - \tfrac{1}{3}\pi R^2 (r - x)\\ & = V' + \pi rx^2 - \tfrac{1}{3}\pi x^3 . \\ \end{aligned} &&\end{flalign*}
By differentiation we obtain
\[(r - x)dx + xdr = 0,\]
\begin{flalign*}&\text{and}&& dv' = \pi x^2 dr + (2\pi rx - \pi x^2)dx; &&\end{flalign*}
\begin{flalign*}&\text{whence}&& (r - x)dv' = -\pi rx^2 dr. \tag*{\EqT{g1-e-3-536}(536)} &&\end{flalign*}
By means of this relation, the condition of stability may be reduced to the form
\[\frac{dp'}{dv'} - \frac{dp''}{dv'} - \frac{2}{r} \frac{d\sigma}{dv'} < (p' - p'') \frac{r - x}{\pi r^2 x^2}. \tag*{\EqT{g1-e-3-537}(537)}\]

Let us now suppose that the temperature and all the potentials except one, $\mu_{1}$, are to be regarded as constant. This will be the case when one of the homogeneous masses is very large and contains all the components of the system except one, or when both these masses are very large and there is a single substance at the surface of discontinuity which is not a component of either; also when the whole system contains but a single component, and is exposed to a constant temperature at its surface. Condition (\Go{g1-e-3-537}{537}) will reduce by (\Go{g1-e-3-98}{98}) and (\Go{g1-e-3-508}{508}) to the form
\[\left(\gamma_{1}' - \gamma_{1}'' + \frac{2\Gamma_{1}}{r} \right) \frac{d\mu_{1}}{dv'} < (p' - p'') \frac{r - x}{\pi r^2 x^2}. \tag*{\EqT{g1-e-3-538}(538)}\]
\PgD{g1-246}{246}\begin{flalign*}&\text{But}&& \gamma_{1}' v' + \gamma_{1}'' v'' + \Gamma_{1}s &&\end{flalign*}
(the total quantity of the component specified by the suffix) must be constant; therefore, since
\[dv'' = -dv',\quad\text{and}\quad ds = \frac{2}{r}dv',\]
\[\left( v'\frac{d\gamma_{1}'}{d\mu_{1}} + v'' \frac{d\gamma_{1}''}{d\mu_{1}} + s\frac{d\Gamma_{1}}{d\mu_{1}} \right) d\mu_{1} + \left( \gamma_{1}' - \gamma_{1}'' + \frac{2\Gamma_{1}}{r} \right)dv' = 0. \tag*{\EqT{g1-e-3-539}(539)}\]
By this equation, the condition of stability is brought to the form
\[\frac{\left(\gamma_{1}' - \gamma_{1}'' + \frac{2\Gamma_{1}}{r} \right)^2}{v'\frac{d\gamma_{1}'}{d\mu_{1}} + v'' \frac{d\gamma_{1}''}{d\mu_{1}} + s \frac{d\Gamma_{1}}{d\mu_{1}}} > (p' - p'') \frac{x - r}{\pi x^2 r^2}. \tag*{\EqT{g1-e-3-540}(540)}\]
When the substance specified by the suffix is a component of either of the homogeneous masses, the terms $\frac{2\Gamma_{1}}{r}$ and $s \frac{d\Gamma_{1}}{d\mu_{1}}$ may generally be neglected. When it is not a component of either, the terms $\gamma_{1}'$, $\gamma_{1}''$, $v' \frac{d\gamma_{1}'}{d\mu_{1}}$, $v'' \frac{d\gamma_{1}''}{d\mu_{1}}$ may of course be cancelled, but we must not apply the formula to cases in which the substance spreads over the diaphragm separating the homogeneous masses.

In the cases just discussed, the problem of the stability of certain surfaces of tension has been solved by considering the case of neutral equilibrium,---a condition of neutral equilibrium affording the equation of the limit of stability. This method probably leads as directly as any to the result, when that consists in the determination of the value of a certain quantity at the limit of stability, or of the relation which exists at that limit between certain quantities specifying the state of the system. But problems of a more general character may require a more general treatment.

Let it be required to ascertain the stability or instability of a fluid system in a given state of equilibrium with respect to motion of the surfaces of tension and accompanying changes. It is supposed that the conditions of internal stability for the separate homogeneous masses are satisfied, as well as those conditions of stability for the surfaces of discontinuity which relate to small portions of these surfaces with the adjacent masses. (The conditions of stability which are here supposed to be satisfied have been already discussed in part and will be farther discussed hereafter.) The fundamental equations for all the masses and surfaces occurring in the system are supposed to be known. In applying the general criteria of stability which are given on page~\Go{g1-57}{57}, we encounter the following difficulty.

The question of the stability of the system is to be determined by the consideration of states of the system which are slightly varied
\Pg{g1-247}{247}from that of which the stability is in question. These varied states of the system are not in general states of equilibrium, and the relations expressed by the fundamental equations may not hold true of them. More than this,---if we attempt to describe a varied state of the system by varied values of the quantities which describe the initial state, if these varied values are such as are inconsistent with equilibrium, they may fail to determine with precision any state of the system. Thus, when the phases of two contiguous homogeneous masses are specified, if these phases are such as satisfy all the conditions of equilibrium, the nature of the surface of discontinuity (if without additional components) is entirely determined; but if the phases do not satisfy all the conditions of equilibrium, the nature of the surface of discontinuity is not only undetermined, but incapable of determination by specified values of such quantities as we have employed to express the nature of surfaces of discontinuity in equilibrium. For example, if the temperatures in contiguous homogeneous masses are different, we cannot specify the thermal state of the surface of discontinuity by assigning to it any particular temperature. It would be necessary to give the law by which the temperature passes over from one value to the other. And if this were given, we could make no use of it in the determination of other quantities, unless the rate of change of the temperature were so gradual that at every point we could regard the thermodynamic state as unaffected by the change of temperature in its vicinity. It is true that we are also ignorant in respect to surfaces of discontinuity \textit{in equilibrium} of the law of change of those quantities which are different in the two phases in contact, such as the densities of the components, but this, although unknown to us, is entirely determined by the nature of the phases in contact, so that no vagueness is occasioned in the definition of any of the quantities which we have occasion to use with reference to such surfaces of discontinuity.

It may be observed that we have established certain differential equations, especially (\Go{g1-e-3-497}{497}), in which only the initial state is necessarily one of equilibrium. Such equations may be regarded as establishing certain properties of states bordering upon those of equilibrium. But these are properties which hold true only when we disregard quantities proportional to the square of those which express the degree of variation of the system from equilibrium. Such equations are therefore sufficient for the determination of the conditions of equilibrium, but not sufficient for the determination of the conditions of stability.

We may, however, use the following method to decide the question of stability in such a case as has been described.

Beside the real system of which the stability is in question, it will be convenient to conceive of another system, to which we shall
\Pg{g1-248}{248}attribute in its initial state the same homogeneous masses and surfaces of discontinuity which belong to the real system. We shall also suppose that the homogeneous masses and surfaces of discontinuity of this system, which we may call the imaginary system, have the same fundamental equations as those of the real system. But the imaginary system is to differ from the real in that the variations of its state are limited to such as do not violate the conditions of equilibrium relating to temperature and the potentials, and that the fundamental equations of the surfaces of discontinuity hold true for these varied states, although the condition of equilibrium expressed by equation (\Go{g1-e-3-500}{500}) may not be satisfied.

Before proceeding farther, we must decide whether we are to examine the question of stability under the condition of a constant external temperature, or under the condition of no transmission of heat to or from external bodies, and in general, to what external influences we are to regard the system as subject. It will be convenient to suppose that the exterior of the system is fixed, and that neither matter nor heat can be transmitted through it. Other cases may easily be reduced to this, or treated in a manner entirely analogous.

Now if the real system in the given state is unstable, there must be some slightly varied state in which the energy is less, but the entropy and the quantities of the components the same as in the given state, and the exterior of the system unvaried. But it may easily be shown that the given state of the system may be made stable by constraining the surfaces of discontinuity to pass through certain fixed lines situated in the unvaried surfaces. Hence, if the surfaces of discontinuity are constrained to pass through corresponding fixed lines in the surfaces of discontinuity belonging to the varied state just mentioned, there must be a state of stable equilibrium for the system thus constrained which will differ infinitely little from the given state of the system, the stability of which is in question, and will have the same entropy, quantities of components, and exterior, but less energy. The imaginary system will have a similar state, since the real and imaginary systems do not differ in respect to those states which satisfy all the conditions of equilibrium for each surface of discontinuity. That is, the imaginary system has a state, differing infinitely little from the given state, and with the same entropy, quantities of components, and exterior, but with less energy.

Conversely, if the imaginary system has such a state as that just described, the real system will also have such a state. This may be shown by fixing certain lines in the surfaces of discontinuity of the imaginary system in its state of less energy and then making the energy a minimum under the conditions. The state thus determined
\Pg{g1-249}{249}will satisfy all the conditions of equilibrium for each surface of discontinuity, and the real system will therefore have a corresponding state, in which the entropy, quantities of components, and exterior will be the same as in the given state, but the energy less.

We may therefore determine whether the given system is or is not unstable, by applying the general criterion of instability (\Go{g1-e-3-7}{7}) to the imaginary system.

If the system is not unstable, the equilibrium is either neutral or stable. Of course we can determine which of these is the case by reference to the imaginary system, since the determination depends upon states of equilibrium, in regard to which the real and imaginary systems do not differ. We may therefore determine whether the equilibrium of the given system is stable, neutral, or unstable, by applying the criteria (\Go{g1-e-3-3}{3})--(\Go{g1-e-3-7}{7}) to the imaginary system.

The result which we have obtained may be expressed as follows:---In applying to a fluid system which is in equilibrium, and of which all the small parts taken separately are stable, the criteria of stable, neutral, and unstable equilibrium, we may regard the system as under constraint to satisfy the conditions of equilibrium relating to temperature and the potentials, and as satisfying the relations expressed by the fundamental equations for masses and surfaces, even when the condition of equilibrium relating to pressure \{equation (\Go{g1-e-3-500}{500})\} is not satisfied.

It follows immediately from this principle, in connection with equations (\Go{g1-e-3-501}{501}) and (\Go{g1-e-3-86}{86}), that in a stable system each surface of tension must be a surface of minimum area for constant values of the volumes which it divides, when the other surfaces bounding these volumes and the perimeter of the surface of tension are regarded as fixed; that in a system in neutral equilibrium each surface of tension will have as small an area as it can receive by any slight variations under the same limitations; and that in seeking the remaining conditions of stable or neutral equilibrium, when these are satisfied, it is only necessary to consider such varied surfaces of tension as have similar properties with reference to the varied volumes and perimeters.

We may illustrate the method which has been described by applying it to a problem but slightly different from one already (pp.~\Go{g1-244}{244}, \Go{g1-245}{245}) discussed by a different method. It is required to determine the conditions of stability for a system in equilibrium, consisting of two different homogeneous masses meeting at a surface of discontinuity, the perimeter of which is invariable, as well as the exterior of the whole system, which is also impermeable to heat.

To determine what is necessary for stability in addition to the condition of minimum area for the surface of tension, we need only
\Pg{g1-250}{250}consider those varied surfaces of tension which satisfy the same condition. We may therefore regard the surface of tension as determined by $v'$, the volume of one of the homogeneous masses. But the state of the system would evidently be completely determined by the position of the surface of tension and the temperature and potentials, if the entropy and the quantities of the components were variable; and therefore, since the entropy and the quantities of the components are constant, the state of the system must be completely determined by the position of the surface of tension. We may therefore regard all the quantities relating to the system as functions of $v'$, and the condition of stability may be written
\[\frac{d\epsilon}{dv'}dv' + \frac{1}{2} \frac{d^2 \epsilon}{dv^{'2}}dv^{'2} + \text{etc.} > 0,\]
where $\epsilon$ denotes the total energy of the system. Now the conditions of equilibrium require that
\[\frac{d\epsilon}{dv'} = 0.\]
Hence, the general condition of stability is that
\[\frac{d^2 \epsilon}{dv^{'2}} > 0. \tag*{\EqT{g1-e-3-541}(541)}\]
Now if we write $\epsilon '$, $\epsilon ''$, $\epsilon^S$ for the energies of the two masses and of the surface, we have by (\Go{g1-e-3-86}{86}) and (\Go{g1-e-3-501}{501}), since the total entropy and the total quantities of the several components are constant,
\[d\epsilon = d\epsilon ' + d\epsilon '' + d\epsilon^S = -p'dv' - p''dv'' + \sigma ds,\]
or, since $dv'' = -dv'$,
\[\frac{d\epsilon}{dv'} = -p' + p'' + \sigma \frac{ds}{dv'}. \tag*{\EqT{g1-e-3-542}(542)}\]
Hence,
\[\frac{d^2 \epsilon}{dv^{'2}} = -\frac{dp'}{dv'} + \frac{dp''}{dv'} + \frac{d\sigma}{dv'}\frac{ds}{dv'} + \sigma \frac{d^2 s}{dv^{'2}}, \tag*{\EqT{g1-e-3-543}(543)}\]
and the condition of stability may be written
\[\sigma \frac{d^2 s}{dv^{'2}} > \frac{dp'}{dv'} - \frac{dp''}{dv'} - \frac{d\sigma}{dv'}\frac{ds}{dv'}. \tag*{\EqT{g1-e-3-544}(544)}\]

If we now simplify the problem by supposing, as in the similar case on page~\Go{g1-245}{245}, that we may disregard the variations of the temperature and of all the potentials except one, the condition will reduce to
\[\sigma \frac{d^2 s}{dv^{'2}} > \left( \gamma_{1}' - \gamma_{1}'' + \Gamma_{1}\frac{ds}{dv'} \right)\frac{d\mu_{1}}{dv'}. \tag*{\EqT{g1-e-3-545}(545)}\]
\Pg{g1-251}{251}The total quantity of the substance indicated by the suffix $_{1}$ is
\[\gamma_{1}' v' + \gamma_{1}'' v'' + \Gamma_{1}s.\]
Making this constant, we have
\[\left( \gamma_{1}' - \gamma_{1}'' + \Gamma_{1} \frac{ds}{dv'} \right)dv' + \left( v'\frac{d\gamma_{1}'}{d\mu_{1}} + v'' \frac{d\gamma_{1}''}{d\mu_{1}} + s\frac{d\Gamma_{1}}{d\mu_{1}} \right)d\mu_{1} = 0. \tag*{\EqT{g1-e-3-546}(546)}\]
The condition of equilibrium is thus reduced to the form
\[\sigma \frac{d^2 s}{dv^{'2}} > -\frac{\left( \gamma_{1}' - \gamma_{1}'' + \Gamma_{1} \frac{ds}{dv'} \right)^2}{v' \frac{d\gamma_{1}'}{d\mu_{1}} + v'' \frac{d\gamma_{1}''}{d\mu_{1}} + s\frac{d\Gamma_{1}}{d\mu_{1}}}, \tag*{\EqT{g1-e-3-547}(547)}\]
where $\frac{ds}{dv'}$ and $\frac{d^2 s}{dv'}$ are to be determined from the form of the surface of tension by purely geometrical considerations, and the other differential coefficients are to be determined from the fundamental equations of the homogeneous masses and the surface of discontinuity. Condition (\Go{g1-e-3-540}{540}) may be easily deduced from this as a particular case.

The condition of stability with reference to motion of surfaces of discontinuity admits of a very simple expression when we can treat the temperature and potentials as constant. This will be the case when one or more of the homogeneous masses, containing together all the component substances, may be considered as indefinitely large, the surfaces of discontinuity being finite. For if we write $\textstyle \sum \displaystyle \Delta \epsilon$ for the sum of the variations of the energies of the several homogeneous masses, and $\textstyle \sum \displaystyle \Delta \epsilon^S$ for the sum of the variations of the energies of the several surfaces of discontinuity, the condition of stability may be written
\[\textstyle \sum \displaystyle \Delta \epsilon + \textstyle \sum \displaystyle \Delta \epsilon^S > 0, \tag*{\EqT{g1-e-3-548}(548)}\]
the total entropy and the total quantities of the several components being constant. The variations to be considered are infinitesimal, but the character $\Delta$ signifies, as elsewhere in this paper, that the expression is to be interpreted without neglect of infinitesimals of the higher orders. Since the temperature and potentials are sensibly constant, the same will be true of the pressures and surface-tensions, and by integration of (\Go{g1-e-3-86}{86}) and (\Go{g1-e-3-501}{501}) we may obtain for any homogeneous mass
\[\Delta \epsilon = t\Delta \eta - p \Delta v + \mu_{1} \Delta m_{1} + \mu_{2} \Delta m_{2} + \text{etc.,}\]
and for any surface of discontinuity
\[\Delta \epsilon^S = t\Delta \eta^S + \sigma \Delta s + \mu_{1} \Delta m_{1}^S + \mu_{2}^S \Delta m_{2} + \text{etc.}\]
These equations will hold true of finite differences, when $t$, $p$, $\sigma$, $\mu_{1}$, $\mu_{2}$, etc. are constant, and will therefore hold true of infinitesimal differences, under the same limitations, without neglect of the
\Pg{g1-252}{252}infinitesimals of the higher orders. By substitution of these values, the condition of stability will reduce to the form
\[\textstyle -\sum \displaystyle (p\Delta v) + \textstyle \sum \displaystyle (\sigma \Delta s) > 0,\]
\begin{flalign*}&\text{or}&& \textstyle \sum \displaystyle (p\Delta v) - \textstyle \sum \displaystyle (\sigma \Delta s) < 0. \tag*{\EqT{g1-e-3-549}(549)} &&\end{flalign*}
That is, the sum of the products of the volumes of the masses by their pressures, diminished by the sum of the products of the areas of the surfaces of discontinuity by their tensions, must be a maximum.
This is a purely geometrical condition, since the pressures and tensions are constant. This condition is of interest, because it is always \textit{sufficient} for stability with reference to motion of surfaces of discontinuity. For any system may be reduced to the kind described by putting certain parts of the system in communication (by means of fine tubes if necessary) with large masses of the proper temperatures and potentials. This may be done without introducing any new movable surfaces of discontinuity. The condition (\Go{g1-e-3-549}{549}) when applied to the altered system is therefore the same as when applied to the original system. But it is sufficient for the stability of the altered system, and therefore sufficient for its stability if we diminish its freedom by breaking the connection between the original system and the additional parts, and therefore sufficient for the stability of the original system.

\SubsH{g1-3-s37}{\textit{On the Possibility of the Formation of a Fluid of different Phase within any Homogeneous Fluid.}}

The study of surfaces of discontinuity throws considerable light upon the subject of the stability of such homogeneous fluid masses as have a less pressure than others formed of the same components (or some of them) and having the same temperature and the same potentials for their actual components.\footnote{See page~\Go{g1-104}{104}, where the term stable is used (as indicated on page~\Go{g1-103}{103}) in a less strict sense than in the discussion which here follows.}

In considering this subject, we must first of all inquire how far our method of treating surfaces of discontinuity is applicable to cases in which the radii of curvature of the surfaces are of insensible magnitude. That it should not be applied to such cases without limitation is evident from the consideration that we have neglected the term $\tfrac{1}{2}(C_{1} - C_{2}) \delta(c_{1} - c_{2})$ in equation (\Go{g1-e-3-494}{494}) on account of the magnitude of the radii of curvature compared with the thickness of the non-homogeneous film. (See page~\Go{g1-228}{228}.) When, however, only spherical masses are considered, this term will always disappear, since $C_{1}$ and $C_{2}$ will necessarily be equal.

\Pg{g1-253}{253}Again, the surfaces of discontinuity have been regarded as separating homogeneous masses. But we may easily conceive that a globular mass (surrounded by a large homogeneous mass of different nature) may be so small that no part of it will be homogeneous, and that even at its center the matter cannot be regarded as having any phase of matter \textit{in mass}. This, however, will cause no difficulty, if we regard the phase of the interior mass as determined by the same relations to the exterior mass as in other cases. Beside the phase of the exterior mass, there will always be another phase having the same temperature and potentials, but of the general nature of the small globule which is surrounded by that mass and in equilibrium with it. This phase is completely determined by the system considered, and in general entirely stable and perfectly capable of realization in mass, although not such that the exterior mass could exist in contact with it at a plane surface. This is the phase which we are to attribute to the mass which we conceive as existing within the dividing surface.\footnote{For example, in applying our formulæ to a microscopic globule of water in steam, by the density or pressure of the interior mass we should understand, not the actual density or pressure at the center of the globule, but the density of liquid water (in large quantities) which has the temperature and potential of the steam.}

With this understanding with regard to the phase of the fictitious interior mass, there will be no ambiguity in the meaning of any of the symbols which we have employed, when applied to cases in which the surface of discontinuity is spherical, however small the radius may be. Nor will the demonstration of the general theorems require any material modification. The dividing surface which determines the value of $\epsilon^S$, $\eta^S$, $m_{1}^S$, $m_{2}^S$, etc. is as in other cases to be placed so as to make the term $\tfrac{1}{2}(C_{1} + C_{2})\delta(c_{1} + c_{2})$ in equation (\Go{g1-e-3-494}{494}) vanish, i.e., so as to make equation (\Go{g1-e-3-497}{497}) valid. It has been shown on pages~\Go{g1-225}{225}--\Go{g1-227}{227} that when thus placed it will sensibly coincide with the physical surface of discontinuity, when this consists of a non-homogeneous film separating homogeneous masses, and having radii of curvature which are large compared with its thickness. But in regard to globular masses too small for this theorem to have any application, it will be worth while to examine how far we may be certain that the radius of the dividing surface will have a real and positive value, since it is only then that our method will have any natural application.

The value of the radius of the dividing surface, supposed spherical, of any globule in equilibrium with a surrounding homogeneous fluid may be most easily obtained by eliminating $\sigma$ from equations (\Go{g1-e-3-500}{500}) and (\Go{g1-e-3-502}{502}), which have been derived from (\Go{g1-e-3-497}{497}), and contain the radius implicitly. If we write $r$ for this radius, equation (\Go{g1-e-3-500}{500}) may be written
\[2\sigma = (p' - p'')r, \tag*{\EqT{g1-e-3-550}(550)}\]
\Pg{g1-254}{254}the single and double accents referring respectively to the interior and exterior masses. If we write $[\epsilon]$, $[\eta]$, $[m_{1}]$, $[m_{2}]$, etc., for the excess of the total energy, entropy, etc., in and about the globular mass above what would be in the same space if it were uniformly filled with matter of the phase of the exterior mass, we shall have necessarily with reference to the whole dividing surface
\[\begin{array}{@{}LLL@{}}\epsilon^S = [\epsilon] - v' (\epsilon_{V}' - \epsilon_{V}''), & \eta^S = [\eta] - v'(\eta_{V}' - \eta_{V}''), & \\\noalign{\vskip 2pt} m_{1}^S = [m_{1}] - v' (\gamma_{1}' - \gamma_{1}''), & m_{2}^S = [m_{2}] - v'(\gamma_{2}' - \gamma_{2}''), & \text{etc.,}\end{array}\]
where $\epsilon_{V}'$, $\epsilon_{V}''$, $\eta_{V}'$, $\eta_{V}''$, $\gamma_{1}'$, $\gamma_{1}''$, etc. denote, in accordance with our usage elsewhere, the volume-densities of energy, of entropy, and of the various components, in the two homogeneous masses. We may thus obtain from equation (\Go{g1-e-3-502}{502})
\[\begin{aligned} \sigma s = [\epsilon] & - v'(\epsilon_{V}' - \epsilon_{V}'') - t[\eta] + tv' (\eta_{V}' - \eta_{V}'') \\ & - \mu_{1} [m_{1}] + \mu_{1} v'(\gamma_{1}' - \gamma_{1}'') - \mu_{2}[m_{2}] + \mu_{2}v' (\gamma_{2}' - \gamma_{2}'') - \text{etc.} \\ \end{aligned} \tag*{\EqT{g1-e-3-551}(551)}\]
But by (\Go{g1-e-3-93}{93}),
\[\begin{aligned} p' & = -\epsilon_{V}' + t\eta_{V}' + \mu_{1}\gamma_{1}' + \mu_{2}\gamma_{2}' + \text{etc.}, \\ p'' & = -\epsilon_{V}'' + t\eta_{V}'' + \mu_{1}\gamma_{1}'' + \mu_{2}\gamma_{2}'' + \text{etc.}\end{aligned}\]
Let us also write for brevity
\[W = [\epsilon] - t[\eta] - \mu_{1}[m_{1}] - \mu_{2}[m_{2}] - \text{etc.} \tag*{\EqT{g1-e-3-552}(552)}\]
(It will be observed that the value of $W$ is entirely determined by the nature of the physical system considered, and that the notion of the dividing surface does not in any way enter into its definition.) We shall then have
\[\sigma s = W + v' (p' - p''), \tag*{\EqT{g1-e-3-553}(553)}\]
or, substituting for $s$ and $v'$ their values in terms of $r$,
\[4\pi r^2 \sigma = W + \tfrac{4}{3}\pi r^3 (p' - p''), \tag*{\EqT{g1-e-3-554}(554)}\]
and eliminating $\sigma$ by (\Go{g1-e-3-550}{550}),
\[\tfrac{2}{3}\pi r^3 (p' - p'') = W, \tag*{\EqT{g1-e-3-555}(555)}\]
\[r = \left( \frac{3W}{2\pi (p' - p'')} \right)^{\tfrac{1}{3}}. \tag*{\EqT{g1-e-3-556}(556)}\]

If we eliminate $r$ instead of $\sigma$, we have
\[\frac{16\pi \sigma^3}{3(p' - p'')^2} = W, \tag*{\EqT{g1-e-3-557}(557)}\]
\[\sigma = \left( \frac{3W (p' - p'')^2}{16\pi} \right)^{\tfrac{1}{3}}. \tag*{\EqT{g1-e-3-558}(558)}\]

Now, if we first suppose the difference of the pressures in the homogeneous masses to be very small, so that the surface of discontinuity is nearly plane, since without any important loss of generality we
\Pg{g1-255}{255}may regard $\sigma$ as positive (for if $\sigma$ is not positive when $p' = p''$, the surface when plane would not be stable in regard to position, as it certainly is, in every actual case, when the proper conditions are fulfilled with respect to its perimeter), we see by (\Go{g1-e-3-550}{550}) that the pressure in the interior mass must be the greater; i.e., we may regard $\sigma$, $p' - p''$, and $r$ as all positive. By (\Go{g1-e-3-555}{555}), the value of $W$ will also be positive. But it is evident from equation (\Go{g1-e-3-552}{552}), which defines $W$, that the value of this quantity is necessarily real, in any possible case of equilibrium, and can only become infinite when $r$ becomes infinite and $p' = p''$. Hence, by (\Go{g1-e-3-556}{556}) and (\Go{g1-e-3-558}{558}), as $p' - p''$ increases from very small values, $W$, $r$, and $\sigma$ have single, real, and positive values until they simultaneously reach the value zero. Within this limit, our method is evidently applicable; beyond this limit, if such exist, it will hardly be profitable to seek to interpret the equations. But it must be remembered that the vanishing of the radius of the somewhat arbitrarily determined \textit{dividing surface} may not necessarily involve the vanishing of the physical heterogeneity. It is evident, however (see pp.~\Go{g1-225}{225}--\Go{g1-227}{227}), that the globule must become insensible in magnitude before $r$ can vanish.

It may easily be shown that the quantity denoted by $W$ is the work which would be required to form (by a reversible process) the heterogeneous globule in the interior of a very large mass having initially the uniform phase of the exterior mass. For this work is equal to the increment of energy of the system when the globule is formed without change of the entropy or volume of the whole system or of the quantities of the several components. Now $[\eta]$, $[m_{1}]$, $[m_{2}]$, etc. denote the increments of entropy and of the components in the space where the globule is formed. Hence these quantities with the negative sign will be equal to the increments of entropy and of the components in the rest of the system. And hence, by equation (\Go{g1-e-3-86}{86}),
\[-t[\eta] - \mu_{1}[m_{1}] - \mu_{2}[m_{2}] - \text{etc.}\]
will denote the increment of energy in all the system except where the globule is formed. But $[\epsilon]$ denotes the increment of energy in that part of the system. Therefore, by (\Go{g1-e-3-552}{552}), $W$ denotes the total increment of energy in the circumstances supposed, or the work required for the formation of the globule.

The conclusions which may be drawn from these considerations with respect to the stability of the homogeneous mass of the pressure $p''$ (supposed less than $p'$, the pressure belonging to a different phase of the same temperature and potentials) are very obvious. Within those limits within which the method used has been justified, the mass in question must be regarded as in strictness stable with respect to the growth of a globule of the kind considered, since $W$, the work
\Pg{g1-256}{256}required for the formation of such a globule of a certain size (viz., that which would be in equilibrium with the surrounding mass), will always be positive. Nor can smaller globules be formed, for they can neither be in equilibrium with the surrounding mass, being too small, nor grow to the size of that to which $W$ relates. If, however, by any external agency such a globular mass (of the size necessary for equilibrium) were formed, the equilibrium has already (page~\Go{g1-243}{243}) been shown to be unstable, and with the least excess in size, the interior mass would tend to increase without limit except that depending on the magnitude of the exterior mass. We may therefore regard the quantity $W$ as affording a kind of measure of the \textit{stability} of the phase to which $p''$ relates. In equation (\Go{g1-e-3-557}{557}) the value of $W$ is given in terms of $\sigma$ and $p' - p''$. If the three fundamental equations which give $\sigma$, $p'$, and $p''$ in terms of the temperature and the potentials were known, we might regard the stability $(W)$ as known in terms of the same variables. It will be observed that when $p' = p''$ the value of $W$ is infinite. If $p' - p''$ increases without greater changes of the phases than are necessary for such increase, $W$ will vary at first very nearly inversely as the square of $p' - p''$. If $p' - p''$ continues to increase, it may perhaps occur that $W$ reaches the value zero; but until this occurs the phase is certainly stable with respect to the kind of change considered. Another kind of change is conceivable, which initially is small in degree but may be great in its extent in space. Stability in this respect or \textit{stability in respect to continuous changes of phase} has already been discussed (see page~\Go{g1-105}{105}), and its limits determined. These limits depend entirely upon the fundamental equation of the homogeneous mass of which the stability is in question. But with respect to the kind of changes here considered, which are initially small in extent but great in degree, it does not appear how we can fix the limits of stability with the same precision. But it is safe to say that if there is such a limit it must be at or beyond the limit at which $\sigma$ vanishes. This latter limit is determined entirely by the fundamental equation of the surface of discontinuity between the phase of which the stability is in question and that of which the possible formation is in question. We have already seen that when $\sigma$ vanishes, the radius of the dividing surface and the work $W$ vanish with it. If the fault in the homogeneity of the mass vanishes at the same time (it evidently cannot vanish sooner), the phase becomes unstable at this limit. But if the fault in the homogeneity of the physical mass does not vanish with $r$, $\sigma$ and $W$,---and no sufficient reason appears why this should not be considered as the general case,---although the amount of work necessary to upset the equilibrium of the phase is infinitesimal, this is not enough to make the phase unstable.
\Pg{g1-257}{257}It appears therefore that $W$ is a somewhat one-sided measure of stability.

It must be remembered in this connection that the fundamental equation of a surface of discontinuity can hardly be regarded as capable of experimental determination, except for plane surfaces (see pp.~\Go{g1-231}{231}--\Go{g1-233}{233}), although the relation for spherical surfaces is in the nature of things entirely determined, at least so far as the phases are separately capable of existence. Yet the foregoing discussion yields the following practical results. It has been shown that the real stability of a phase extends in general beyond that limit (discussed on pages~\Go{g1-103}{103}--\Go{g1-105}{105}), which may be called the limit of practical stability, at which the phase can exist in contact with another at a plane surface, and a formula has been deduced to express the degree of stability in such cases as measured by the amount of work necessary to upset the equilibrium of the phase when supposed to extend indefinitely in space. It has also been shown to be entirely consistent with the principles established that this stability should have limits, and the manner in which the general equations would accommodate themselves to this case has been pointed out.

By equation (\Go{g1-e-3-553}{553}), which may be written
\[W = \sigma s - (p' - p'')v', \tag*{\EqT{g1-e-3-559}(559)}\]
we see that the work $W$ consists of two parts, of which one is always positive, and is expressed by the product of the superficial tension and the area of the surface of tension, and the other is always negative, and is numerically equal to the product of the difference of pressure by the volume of the interior mass. We may regard the first part as expressing the work spent in forming the surface of tension, and the second part the work gained in forming the interior mass.\footnote{To make the physical significance of the above more clear, we may suppose the two processes to be performed separately in the following manner. We may suppose a large mass of the same phase as that which has the volume $v'$ to exist initially in the interior of the other. Of course, it must be surrounded by a resisting envelop, on account of the difference of the pressures. We may, however, suppose this envelop permeable to all the component substances, although not of such properties that a mass can form on the exterior like that within. We may allow the envelop to yield to the internal pressure until its contents are increased by $v'$ without materially affecting its superficial area. If this be done sufficiently slowly, the phase of the mass within will remain constant. (See page~\Go{g1-84}{84}.) A homogeneous mass of the volume $v'$ and of the desired phase has thus been produced, and the work gained is evidently $(p' - p'')v'$.\par Let us suppose that a small aperture is now opened and closed in the envelop so as to let out exactly the volume $v'$ of the mass within, the envelop being pressed inwards in another place so as to diminish its contents by this amount. During the extrusion of the drop and until the orifice is entirely closed, the surface of the drop must adhere to the edge of the orifice, but not elsewhere to the outside surface of the envelop. The work done in forming the surface of the drop will evidently be $\sigma s$ or $\tfrac{3}{2}(p' - p'')v'.$ Of this work, the amount $(p' - p'')v'$ will be expended in pressing the envelop inward, and the rest in opening and closing the orifice. Both the opening and the closing will be resisted by the capillary tension. If the orifice is circular, it must have, when widest open, the radius determined by equation (\Go{g1-e-3-550}{550}).} Moreover, the second of these quantities, if we neglect its
\Pg{g1-258}{258}sign, is always equal to two-thirds of the first, as appears from equation (\Go{g1-e-3-550}{550}) and the geometrical relation $v' = \tfrac{1}{3}rs$. We may therefore write
\[W = \tfrac{1}{3}\sigma s = \tfrac{1}{2}(p' - p'')v'. \tag*{\EqT{g1-e-3-560}(560)}\]

\SubsH{g1-3-s38}{\textit{On the Possible Formation at the Surface where two different Homogeneous Fluids meet of a Fluid of different Phase from either.}}

Let $A$, $B$, and $C$ be three different fluid phases of matter, which satisfy all the conditions necessary for equilibrium when they meet at plane surfaces. The components of $A$ and $B$ may be the same or different, but $C$ must have no components except such as belong to $A$ or $B$. Let us suppose masses of the phases $A$ and $B$ to be separated by a very thin sheet of the phase $C$. This sheet will not necessarily be plane, but the sum of its principal curvatures must be zero. We may treat such a system as consisting simply of masses of the phases $A$ and $B$ with a certain surface of discontinuity, for in our previous discussion there has been nothing to limit the thickness or the nature of the film separating homogeneous masses, except that its thickness has generally been supposed to be small in comparison with its radii of curvature. The value of the superficial tension for such a film will be $\sigma_{AC} + \sigma_{BC}$, if we denote by these symbols the tensions of the surfaces of contact of the phases $A$ and $C$, and $B$ and $C$, respectively.
This not only appears from evident mechanical considerations, but may also be easily verified by equations (\Go{g1-e-3-502}{502}) and (\Go{g1-e-3-93}{93}), the first of which may be regarded as defining the quantity $\sigma$. This value will not be affected by diminishing the thickness of the film, until the limit is reached at which the interior of the film ceases to have the properties of matter in mass. Now if $\sigma_{AC} + \sigma_{BC}$ is greater than $\sigma_{AB}$, the tension of the ordinary surface between $A$ and $B$, such a film will be at least practically unstable. (See page~\Go{g1-240}{240}.) We cannot suppose that $\sigma_{AB} > \sigma_{AC} + \sigma_{BC}$, for this would make the ordinary surface between $A$ and $B$ unstable and difficult to realize. If $\sigma_{AB} = \sigma_{AC} + \sigma_{BC}$, we may assume, in general, that this relation is not accidental, and that the ordinary surface of contact for $A$ and $B$ is of the kind which we have described.

Let us now suppose the phases $A$ and $B$ to vary, so as still to satisfy the conditions of equilibrium at plane contact, but so that the pressure of the phase $C$ determined by the temperature and potentials
\Pg{g1-259}{259}of $A$ and $B$ shall become less than the pressure of $A$ and $B$. A system consisting of the phases $A$ and $B$ will be entirely stable with respect to the formation of any phase like $C$. (This case is not quite identical with that considered on page~\Go{g1-104}{104}, since the system in question contains two different phases, but the principles involved are entirely the same.)

With respect to variations of the phases $A$ and $B$ in the opposite direction we must consider two cases separately. It will be convenient to denote the pressures of the three phases by $p_{A}$, $p_{B}$, $p_{C}$, and to regard these quantities as functions of the temperature and potentials.

If $\sigma_{AB} = \sigma_{AC} + \sigma_{BC}$ for values of the temperature and potentials which make $p_{A} = p_{B} = p_{C}$, it will not be possible to alter the temperature and potentials at the surface of contact of the phases $A$ and $B$ so that $p_{A} = p_{B}$, and $p_{C} > p_{A}$, for the relation of the temperature and potentials necessary for the equality of the three pressures will be preserved by the increase of the mass of the phase $C$. Such variations of the phases $A$ and $B$ might be brought about in separate masses, but if these were brought into contact, there would be an immediate formation of a mass of the phase $C$, with reduction of the phases of the adjacent masses to such as satisfy the conditions of equilibrium with that phase.

But if $\sigma_{AB} < \sigma_{AC} + \sigma_{BC}$, we can vary the temperature and potentials so that $p_{A} = p_{B}$, and $p_{C} > p_{A}$, and it will not be possible for a sheet of the phase of $C$ to form \textit{immediately}, i.e., while the pressure of $C$ is sensibly equal to that of $A$ and $B$; for mechanical work equal to $\sigma_{AC} + \sigma_{BC} - \sigma_{AB}$ per unit of surface might be obtained by bringing the system into its original condition, and therefore produced without any external expenditure, unless it be that of heat at the temperature of the system, which is evidently incapable of producing the work. The stability of the system in respect to such a change must therefore extend beyond the point where the pressure of $C$ commences to be greater than that of $A$ and $B$. We arrive at the same result if we use the expression (\Go{g1-e-3-520}{520}) as a test of stability. Since this expression has a finite positive value when the pressures of the phases are all equal, the ordinary surface of discontinuity must be stable, and it must require a finite change in the circumstances of the case to make it become unstable.\footnote{It is true that such a case as we are now considering is formally excluded in the discussion referred to, which relates to a plane surface, and in which the system is supposed thoroughly stable with respect to the possible formation of any different homogeneous masses. Yet the reader will easily convince himself that the criterion (\Go{g1-e-3-520}{520}) is perfectly valid in this case with respect to the possible formation of a thin sheet of the phase $C$, which, as we have seen, may be treated simply as a different kind of surface of discontinuity.}

\Pg{g1-260}{260}In the preceding paragraph it is shown that the surface of contact of phases $A$ and $B$ is stable under certain circumstances, with respect to the formation of a thin sheet of the phase $C$. To complete the demonstration of the stability of the surface with respect to the formation of the phase $C$, it is necessary to show that this phase cannot be formed at the surface in lentiform masses. This is the more necessary, since it is in this manner, if at all, that the phase is likely to be formed, for an incipient sheet of phase $C$ would evidently be unstable when $\sigma_{AB} < \sigma_{AC} + \sigma_{BC}$, and would immediately break up into lentiform masses.

\FigOne{g1-iii-fig10}{0.136}{Fig. 10.}

It will be convenient to consider first a lentiform mass of phase $C$ in equilibrium between masses of phases $A$ and $B$ which meet in a plane surface. Let figure~\Go{fig-g1-iii-fig10}{10} represent a section of such a system through the centers of the spherical surfaces, the mass of phase $A$ lying on the left of $DEH'FG$, and that of phase $B$ on the right of $DEH''FG$. Let the line joining the centers cut the spherical surfaces in $H'$ and $H''$, and the plane of the surface of contact of $A$ and $B$ in $I$. Let the radii of $EH'F$ and $EH''F$ be denoted by $r'$, $r''$, and the segments $IH'$, $IH''$, by $x'$, $x''$. Also let $IE$, the radius of the circle in which the spherical surfaces intersect, be denoted by $R$. By a suitable application of the general condition of equilibrium we may easily obtain the equation
\[\sigma_{AC}\frac{r' - x'}{r'} + \sigma_{BC}\frac{r'' - x''}{r''} = \sigma_{AB}, \tag*{\EqT{g1-e-3-561}(561)}\]
which signifies that the components parallel to $EF$ of the tension $\sigma_{AC}$ and $\sigma_{BC}$ are together equal to $\sigma_{AB}$. If we denote by $W$ the amount of work which must be expended in order to form such a lentiform mass as we are considering between masses of indefinite extent having the phases $A$ and $B$, we may write
\[W = M - N, \tag*{\EqT{g1-e-3-562}(562)}\]
where $M$ denotes the work expended in replacing the surface between $A$ and $B$ by the surfaces between $A$ and $C$ and $B$ and $C$, and $N$ denotes the work gained in replacing the masses of phases $A$ and $B$ by the mass of phase $C$. Then
\[M = \sigma_{AC} s_{AC} + \sigma_{BC}s_{BC} - \sigma_{AB}s_{AB}, \tag*{\EqT{g1-e-3-563}(563)}\]
where $s_{AC}$, $s_{BC}$, $s_{AB}$ denote the areas of the three surfaces concerned; and
\[N = V' (p_{C} - p_{A}) + V'' (p_{C} - p_{B}), \tag*{\EqT{g1-e-3-564}(564)}\]
\Pg{g1-261}{261}where $V'$ and $V''$ denote the volumes of the masses of the phases $A$ and $B$ which are replaced. Now by (\Go{g1-e-3-500}{500}),
\[p_{C} - p_{A} = \frac{2\sigma_{AC}}{r'},\quad\text{and}\quad p_{C} - p_{B} = \frac{2\sigma_{BC}}{r''}. \tag*{\EqT{g1-e-3-565}(565)}\]
We have also the geometrical relations
\[\left.\begin{array}{@{}L@{}}V' = \tfrac{2}{3}\pi r'^2 x' - \tfrac{1}{3}\pi R^2(r' - x'), \\\noalign{\vskip 6pt} V'' = \tfrac{2}{3}\pi r''^2 x'' - \tfrac{1}{3}\pi R^2(r'' - x'').\end{array}\right\} \tag*{\EqT{g1-e-3-566}(566)}\]
By substitution we obtain
\[\begin{aligned} N = \tfrac{4}{3}\pi \sigma_{AC} r'x' & - \tfrac{2}{3}\pi R^2 \sigma_{AC}\frac{r' - x'}{r'} \\ & + \tfrac{4}{3}\pi \sigma_{BC} r''x'' - \tfrac{2}{3} \pi R^2 \sigma_{BC} \frac{r'' - x''}{r''}, \\ \end{aligned} \tag*{\EqT{g1-e-3-567}(567)}\]
and by (\Go{g1-e-3-561}{561}),
\[N = \tfrac{4}{3}\pi \sigma_{AC} r'x' + \tfrac{4}{3}\pi \sigma_{BC} r''x'' - \tfrac{2}{3}\pi R^2 \sigma_{AB}. \tag*{\EqT{g1-e-3-568}(568)}\]
Since
\[2\pi r'x' = s_{AC},\quad 2\pi r''x'' = s_{BC},\quad \pi R^2 = s_{AB},\]
we may write
\[N = \tfrac{2}{3}(\sigma_{AC} s_{AC} + \sigma_{BC} s_{BC} - \sigma_{AB} s_{AB}). \tag*{\EqT{g1-e-3-569}(569)}\]
(The reader will observe that the ratio of $M$ and $N$ is the same as that of the corresponding quantities in the case of the spherical mass treated on pages~\Go{g1-252}{252}--\Go{g1-258}{258}.) We have therefore
\[W = \tfrac{1}{3}(\sigma_{AC}s_{AC} + \sigma_{BC}s_{BC} - \sigma_{AB}s_{AB}). \tag*{\EqT{g1-e-3-570}(570)}\]
This value is positive so long as
\[\sigma_{AC} + \sigma_{BC} > \sigma_{AB},\]
\begin{flalign*}&\text{since}&& s_{AC} > s_{AB},\quad\text{and}\quad s_{BC} > s_{AB}. &&\end{flalign*}
But at the limit, when \[\sigma_{AC} + \sigma_{BC} = \sigma_{AB},\]
we see by (\Go{g1-e-3-561}{561}) that
\[s_{AC} = s_{AB},\quad\text{and}\quad s_{BC} = s_{AB},\]
\begin{flalign*}&\text{and therefore}&& W = 0. &&\end{flalign*}
It should however be observed that in the immediate vicinity of the circle in which the three surfaces of discontinuity intersect, the physical state of each of these surfaces must be affected by the vicinity of the others. We cannot, therefore, rely upon the formula (\Go{g1-e-3-570}{570}) except when the dimensions of the lentiform mass are of sensible magnitude.

We may conclude that after we pass the limit at which $p_{C}$ becomes greater than $p_{A}$ and $p_{B}$ (supposed equal) lentiform masses of phase $C$ will not be formed until either $\sigma_{AB} = \sigma_{AC} + \sigma_{BC}$, or $p_{C} - p_{A}$ becomes so great that the lentiform mass which would be in equilibrium is one
\Pg{g1-262}{262}of insensible magnitude. \{The diminution of the radii with increasing values of $p_{C} - p_{A}$ is indicated by equation (\Go{g1-e-3-565}{565}).\} Hence, no mass of phase $C$ will be formed until one of these limits is reached. Although the demonstration relates to a \textit{plane} surface between $A$ and $B$, the result must be applicable whenever the radii of curvature have a sensible magnitude, since the effect of such curvature may be disregarded when the lentiform mass is sufficiently small.

The equilibrium of the lentiform mass of phase $C$ is easily proved to be unstable, so that the quantity $W$ affords a kind of measure of the stability of plane surfaces of contact of the phases $A$ and $B$.\footnote{If we represent phases by the position of points in such a manner that coexistent phases (in the sense in which the term is used on page~\Go{g1-96}{96}) are represented by the same point, and allow ourselves, for brevity, to speak of the phases as having the positions of the points by which they are represented, we may say that three coexistent phases are situated where three series of pairs of coexistent phases meet or intersect. If the three phases are all fluid, or when the effects of solidity may be disregarded, two cases are to be distinguished. Either the three series of coexistent phases all intersect,---this is when each of the three surface tensions is less than the sum of the two others,---or one of the series terminates where the two others intersect,---this is where one surface tension is equal to the sum of the others. The series of coexistent phases will be represented by lines or surfaces, according as the phases have one or two independently variable components. Similar relations exist when the number of components is greater, except that they are not capable of geometrical representation without some limitation, as that of constant temperature or pressure or certain constant potentials.}

Essentially the same principles apply to the more general problem in which the phases $A$ and $B$ have moderately different pressures, so that their surfaces of contact must be curved, but the radii of curvature have a sensible magnitude.

In order that a thin film of the phase $C$ may be in equilibrium between masses of the phases $A$ and $B$, the following equations must be satisfied:---
\[\begin{aligned} \sigma_{AC}(c_{1} + c_{2}) & = p_{A} - p_{C}, \\ \sigma_{BC}(c_{1} + c_{2}) & = p_{C} - p_{B},\end{aligned}\]
where $c_{1}$ and $c_{2}$ denote the principal curvatures of the film, the centers of positive curvature lying in the mass having the phase $A$. Eliminating $c_{1} + c_{2}$, we have
\[\sigma_{BC}(p_{A} - p_{C}) = \sigma_{AC}(p_{C} - p_{B}),\]
\begin{flalign*}&\text{or}&& p_{C} = \frac{\sigma_{BC} p_{A} + \sigma_{AC}p_{B}}{\sigma_{BC} + \sigma_{AC}}. &&\tag*{\EqT{g1-e-3-571}(571)}\end{flalign*}
It is evident that if $p_{C}$ has a value greater than that determined by this equation, such a film will develop into a larger mass; if $p_{C}$ has a less value, such a film will tend to diminish. Hence, when \[p_{C} < \frac{\sigma_{BC} p_{A} + \sigma_{AC}p_{B}}{\sigma_{BC} + \sigma_{AC}}, \tag*{\EqT{g1-e-3-572}(572)}\] the phases $A$ and $B$ have a stable surface of contact.

\Pg{g1-263}{263}Again, if more than one kind of surface of discontinuity is possible between $A$ and $B$, for any given values of the temperature and potentials, it will be impossible for that having the greater tension to displace the other, at the temperature and with the potentials considered. Hence, when $p_{C}$ has the value determined by equation (\Go{g1-e-3-571}{571}), and consequently $\sigma_{AC} + \sigma_{BC}$ is one value of the tension for the surface between $A$ and $B$, it is impossible that the ordinary tension of the surface $\sigma_{AB}$ should be greater than this. If $\sigma_{AB} = \sigma_{AC} + \sigma_{BC}$, when equation (\Go{g1-e-3-571}{571}) is satisfied, we may presume that a thin film of the phase $C$ actually exists at the surface between $A$ and $B$, and that a variation of the phases such as would make $p_{C}$ greater than the second member of (\Go{g1-e-3-571}{571}) cannot be brought about at that surface, as it would be prevented by the formation of a larger mass of the phase $C$. But if $\sigma_{AB} < \sigma_{AC} + \sigma_{BC}$ when equation (\Go{g1-e-3-571}{571}) is satisfied, this equation does not mark the limit of the stability of the surface between $A$ and $B$, for the temperature or potentials must receive a finite change before the film of phase $C$, or (as we shall see in the following paragraph) a lentiform mass of that phase, can be formed.

The work which must be expended in order to form on the surface between indefinitely large masses of phases $A$ and $B$ a lentiform mass of phase $C$ in equilibrium, may evidently be represented by the formula
\[\begin{aligned} W & = \sigma_{AC}S_{AC} + \sigma_{BC}S_{BC} - \sigma_{AB}S_{AB} \\ & - p_{C}V_{C} + p_{A}V_{A} + p_{B}V_{B},\\ \end{aligned} \tag*{\EqT{g1-e-3-573}(573)}\]
where $S_{AC}$, $S_{BC}$ denote the areas of the surfaces formed between $A$ and $C$, and $B$ and $C$; $S_{AB}$ the diminution of the area of the surface between $A$ and $B$; $V_{C}$ the volume formed of the phase $C$; and $V_{A}$, $V_{B}$ the diminution of the volumes of the phases $A$ and $B$. Let us now suppose $\sigma_{AC}$, $\sigma_{BC}$, $\sigma_{AB}$, $p_{A}$, $p_{B}$ to remain constant and the external boundary of the surface between $A$ and $B$ to remain fixed, while $p_{C}$ increases and the surfaces of tension receive such alterations as are necessary for equilibrium. It is not necessary that this should be physically possible in the actual system; we may suppose the changes to take place, for the sake of argument, although involving changes in the fundamental equations of the masses and surfaces considered. Then, regarding $W$ simply as an abbreviation for the second member of the preceding equation, we have
\[\begin{aligned} dW & = \sigma_{AC} dS_{AC} + \sigma_{BC}dS_{BC} - \sigma_{AB}dS_{AB} \\ & -p_{C}dV_{C} + p_{A}dV_{A} + p_{B}dV_{B} - V_{C}dp_{C}. \\ \end{aligned} \tag*{\EqT{g1-e-3-574}(574)}\]
But the conditions of equilibrium require that
\[\begin{aligned} \sigma_{AC}dS_{AC} & + \sigma_{BC}dS_{BC} - \sigma_{AB}dS_{AB} \\ & - p_{C}dV_{C} + p_{A}dV_{A} + p_{B}dV_{B} = 0. \\ \end{aligned} \tag*{\EqT{g1-e-3-575}(575)}\]
\Pg{g1-264}{264}Hence,
\[dW = -V_{C}dp_{C}. \tag*{\EqT{g1-e-3-576}(576)}\]
Now it is evident that $V_{C}$ will diminish as $p_{C}$ increases. Let us integrate the last equation supposing $p_{C}$ to increase from its original value until $V_{C}$ vanishes. This will give
\[W'' - W' = \text{a negative quantity,} \tag*{\EqT{g1-e-3-577}(577)}\]
where $W'$ and $W''$ denote the initial and final values of $W$. But $W'' = 0$. Hence $W'$ is positive. But this is the value of $W$ in the original system containing the lentiform mass, and expresses the work necessary to form the mass between the phases $A$ and $B$. It is therefore impossible that such a mass should form on a surface between these phases. We must however observe the same limitation as in the less general case already discussed,---that $p_{C} - p_{A}$, $p_{C} - p_{B}$ must not be so great that the dimensions of the lentiform mass are of insensible magnitude. It may also be observed that the value of these differences may be so small that there will not be room on the surface between the masses of phases $A$ and $B$ for a mass of phase $C$ sufficiently large for equilibrium. In this case we may consider a mass of phase $C$ which is in equilibrium upon the surface between $A$ and $B$ in virtue of a \textit{constraint} applied to the line in which the three surfaces of discontinuity intersect, which will not allow this line to become longer, although not preventing it from becoming shorter. We may prove that the value of $W$ is positive by such an integration as we have used before.

\SubsH{g1-3-s39}{\textit{Substitution of Pressures for Potentials in Fundamental Equations for Surfaces.}}

The fundamental equation of a surface which gives the value of the tension in terms of the temperature and potentials seems best adapted to the purposes of theoretical discussion, especially when the number of components is large or undetermined. But the experimental determination of the fundamental equations, or the application of any result indicated by theory to actual cases, will be facilitated by the use of other quantities in place of the potentials, which shall be capable of more direct measurement, and of which the numerical expression (when the necessary measurements have been made) shall depend upon less complex considerations. The numerical value of a potential depends not only upon the system of units employed, but also upon the arbitrary constants involved in the definition of the energy and entropy of the substance to which the potential relates, or, it may be, of the elementary substances of which that substance is formed. (See page~\Go{g1-96}{96}.) This fact and the want of means of direct measurement may give a certain vagueness to the idea of the
\Pg{g1-265}{265}potentials, and render the equations which involve them less fitted to give a clear idea of physical relations.

Now the fundamental equation of each of the homogeneous masses which are separated by any surface of discontinuity affords a relation between the pressure in that mass and the temperature and potentials. We are therefore able to eliminate one or two potentials from the fundamental equation of a surface by introducing the pressures in the adjacent masses. Again, when one of these masses is a gas-mixture which satisfies Dalton's law as given on page~\Go{g1-155}{155}, the potential for each simple gas may be expressed in terms of the temperature and the partial pressure belonging to that gas. By the introduction of these partial pressures we may eliminate as many potentials from the fundamental equation of the surface as there are simple gases in the gas-mixture.

An equation obtained by such substitutions may be regarded as a fundamental equation for the surface of discontinuity to which it relates, for when the fundamental equations of the adjacent masses are known, the equation in question is evidently equivalent to an equation between the tension, temperature, and potentials, and we must regard the knowledge of the properties of the adjacent masses as an indispensable preliminary, or an essential part, of a complete knowledge of any surface of discontinuity. It is evident, however, that from these fundamental equations involving pressures instead of potentials we cannot obtain by differentiation (without the use of the fundamental equations of the homogeneous masses) precisely the same relations as by the differentiation of the equations between the tensions, temperatures, and potentials. It will be interesting to inquire, at least in the more important cases, what relations may be obtained by differentiation from the fundamental equations just described alone.

If there is but one component, the fundamental equations of the two homogeneous masses afford one relation more than is necessary for the elimination of the potential. It may be convenient to regard the tension as a function of the temperature and the difference of the pressures. Now we have by (\Go{g1-e-3-508}{508}) and (\Go{g1-e-3-98}{98})
\[\begin{aligned} d\sigma & = -\eta_{S}dt - \Gamma d\mu_{1}, \\ d(p' - p'') & = (\eta_{V}' - \eta_{V}'')dt + (\gamma ' - \gamma '')d\mu_{1}.\end{aligned}\]
Hence we derive the equation
\[d\sigma = -\left( \eta_{S} - \frac{\Gamma}{\gamma ' - \gamma ''} (\eta_{V}' - \eta_{V}'') \right)dt - \frac{\Gamma}{\gamma ' - \gamma ''} d(p' - p''), \tag*{\EqT{g1-e-3-578}(578)}\]
which indicates the differential coefficients of $\sigma$ with respect to $t$ and $p' - p''$. For surfaces which may be regarded as nearly plane, it is
\Pg{g1-266}{266}evident that $\frac{\Gamma}{\gamma ' - \gamma ''}$ represents the distance from the surface of tension to a dividing surface located so as to make the superficial density of the single component vanish (being positive, when the latter surface is on the side specified by the double accents), and that the coefficient of $dt$ (without the negative sign) represents the superficial density of entropy as determined by the latter dividing surface, i.e., the quantity denoted by $\eta_{S(1)}$ on page~\Go{g1-235}{235}.

When there are two components, neither of which is confined to the surface of discontinuity, we may regard the tension as a function of the temperature and the pressures in the two homogeneous masses. The values of the differential coefficients of the tension with respect to these variables may be represented in a simple form if we choose such substances for the components that in the particular state considered each mass shall consist of a single component. This will always be possible when the composition of the two masses is not identical, and will evidently not affect the values of the differential coefficients. We then have
\[\begin{aligned} d\sigma & = -\eta_{S}dt - \Gamma_{'}d\mu_{'} - \Gamma_{''}d\mu_{''}, \\ dp' & = \eta_{V}'dt + \gamma ' d\mu_{'}, \\ dp'' & = \eta_{V}''dt + \gamma '' d\mu_{''},\end{aligned}\]
where the marks $_{'}$ and $_{''}$ are used instead of the usual $_{1}$ and $_{2}$ to indicate the identity of the component specified with the substance of the homogeneous masses specified by $'$ and $''$. Eliminating $d\mu_{'}$ and $d\mu_{''}$ we obtain
\[d\sigma = - \left( \eta_{S} - \frac{\Gamma_{'}}{\gamma '} \eta_{V}' - \frac{\Gamma_{''}}{\gamma ''} \eta_{V}''\right)dt - \frac{\Gamma_{'}}{\gamma '} dp' - \frac{\Gamma_{''}}{\gamma ''} dp''. \tag*{\EqT{g1-e-3-579}(579)}\]
We may generally neglect the difference of $p'$ and $p''$, and write
\[d\sigma = - \left( \eta_{S} - \frac{\Gamma_{'}}{\gamma '} \eta_{V}' - \frac{\Gamma_{''}}{\gamma ''} \eta_{V}''\right)dt - \left( \frac{\Gamma_{'}}{\gamma '} + \frac{\Gamma_{''}}{\gamma ''}\right) dp. \tag*{\EqT{g1-e-3-580}(580)}\]
The equation thus modified is strictly to be regarded as the equation for a plane surface. It is evident that $\frac{\Gamma_{'}}{\gamma '}$ and $\frac{\Gamma_{''}}{\gamma ''}$ represent the distances from the surface of tension of the two surfaces of which one would make $\Gamma_{'}$ vanish, and the other $\Gamma_{''}$, that $\frac{\Gamma_{'}}{\gamma '} + \frac{\Gamma_{''}}{\gamma ''}$ represents the distance between these two surfaces, or the \textit{diminution of volume} due to a unit of the surface of discontinuity, and that the coefficient of $dt$ (without the negative sign) represents the excess of entropy in a system consisting of a unit of the surface of discontinuity with a part of each of the adjacent masses above that which the same matter would have if it existed in two homogeneous masses of the
\Pg{g1-267}{267}same phases but without any surface of discontinuity. (A mass thus existing without any surface of discontinuity must of course be entirely surrounded by matter of the same phase.)\footnote{If we set \[V = - \frac{\Gamma_{'}}{\gamma '} - \frac{\Gamma_{''}}{\gamma ''}, \tag*{\EqT{g1-e-3-a-2}(a)}\]
\[H_{S} = \eta_{S} - \frac{\Gamma_{'}}{\gamma '}\eta_{V}' - \frac{\Gamma_{''}}{\gamma ''}\eta_{V}'', \tag*{\EqT{g1-e-3-b}(b)}\] and in like manner \[E_{S} = \epsilon_{S} - \frac{\Gamma_{'}}{\gamma '}\epsilon_{V}' - \frac{\Gamma_{''}}{\gamma ''}\epsilon_{V}'', \tag*{\EqT{g1-e-3-c}(c)}\] we may easily obtain, by means of equations (\Go{g1-e-3-93}{93}) and (\Go{g1-e-3-507}{507}), \[E_{S} = tH_{S} + \sigma - pV. \tag*{\EqT{g1-e-3-d}(d)}\] Now equation (\Go{g1-e-3-580}{580}) may be written \[d\sigma = -H_{S}dt + Vdp. \tag*{\EqT{g1-e-3-e}(e)}\] Differentiating (\textit{d}), and comparing the result with (\textit{e}), we obtain \[dE_{S} = tdH_{S} - pdV. \tag*{\EqT{g1-e-3-f}(f)}\] The quantities $E_{S}$ and $H_{S}$ might be called the superficial densities of energy and entropy quite as properly as those which we denote by $\epsilon_{S}$ and $\eta_{S}$. In fact, when the composition of both of the homogeneous masses is invariable, the quantities $E_{S}$ and $H_{S}$ are much more simple in their definition than $\epsilon_{S}$ and $\eta_{S}$, and would probably be more naturally suggested by the terms \textit{superficial density of energy} and \textit{of entropy}. It would also be natural in this case to regard the quantities of the homogeneous masses as determined by the total quantities of matter, and not by the surface of tension or any other dividing surface. But such a nomenclature and method could not readily be extended so as to treat cases of more than two components with entire generality.\par In the treatment of surfaces of discontinuity in this paper, the definitions and nomenclature which have been adopted will be strictly adhered to. The object of this note is to suggest to the reader how a different method might be used in some cases with advantage, and to show the precise relations between the quantities which are used in this paper and others which might be confounded with them, and which may be made more prominent when the subject is treated differently.}

The form in which the values of $\left( \frac{d\sigma}{dt} \right)_{p}$ and $\left( \frac{d\sigma}{dp} \right)_{t}$ are given in equation (\Go{g1-e-3-580}{580}) is adapted to give a clear idea of the relations of these quantities to the particular state of the system for which they are to be determined, but not to show how they vary with the state of the system. For this purpose it will be convenient to have the values of these differential coefficients expressed with reference to ordinary components. Let these be specified as usual by $_{1}$ and $_{2}$.
If we eliminate $d\mu_{1}$ and $d\mu_{2}$ from the equations
\[\begin{aligned} -d\sigma & = \eta_{S}dt + \Gamma_{1}d\mu_{1} + \Gamma_{2}d\mu_{2}, \\ dp & = \eta_{V}'dt + \gamma_{1}'d\mu_{1} + \gamma_{2}'d\mu_{2}, \\ dp & = \eta_{V}''dt + \gamma_{1}''d\mu_{1} + \gamma_{2}''d\mu_{2},\end{aligned}\]
we obtain
\[d\sigma = \frac{B}{A}dt + \frac{C}{A}dp, \tag*{\EqT{g1-e-3-581}(581)}\]
\Pg{g1-268}{268}where
\[A = \gamma_{1}'' \gamma_{2}' - \gamma_{1}' \gamma_{2}'', \tag*{\EqT{g1-e-3-582}(582)}\]
\[B = \begin{vmatrix} \eta_{S} & \Gamma_{1} & \Gamma_{2} \\\noalign{\vskip 3pt}\eta_{V}' & \gamma_{1}' & \gamma_{2}' \\\noalign{\vskip 3pt}\eta_{V}'' & \gamma_{1}'' & \gamma_{2}'' \end{vmatrix}, \tag*{\EqT{g1-e-3-583}(583)}\]
\[C = \Gamma_{1}(\gamma_{2}'' - \gamma_{2}') + \Gamma_{2}(\gamma_{1}' - \gamma_{1}''). \tag*{\EqT{g1-e-3-584}(584)}\]
It will be observed that $A$ vanishes when the composition of the two homogeneous masses is identical, while $B$ and $C$ do not, in general, and that the value of $A$ is negative or positive according as the mass specified by $'$ contains the component specified by $_{1}$ in a greater or less proportion than the other mass. Hence, the values both of $\left( \frac{d\sigma}{dt} \right)_{p}$ and of $\left( \frac{d\sigma}{dp} \right)_{t}$ become infinite when the difference in the composition of the masses vanishes, and change sign when the greater proportion of a component passes from one mass to the other. This might be inferred from the statements on page~\Go{g1-99}{99} respecting coexistent phases which are identical in composition, from which it appears that when two coexistent phases have nearly the same composition, a small variation of the temperature or pressure of the coexistent phases will cause a relatively very great variation in the composition of the phases. The same relations are indicated by the graphical method represented in figure~\Go{fig-g1-iii-fig06}{6} on page~\Go{g1-125}{125}.

With regard to gas-mixtures which conform to Dalton's law, we shall only consider the fundamental equation for plane surfaces, and shall suppose that there is not more than one component in the liquid which does not appear in the gas-mixture. We have already seen that in limiting the fundamental equation to plane surfaces we can get rid of one potential by choosing such a dividing surface that the superficial density of one of the components vanishes. Let this be done with respect to the component peculiar to the liquid, if such there is; if there is no such component, let it be done with respect to one of the gaseous components. Let the remaining potentials be eliminated by means of the fundamental equations of the simple gases. We may thus obtain an equation between the superficial tension, the temperature, and the several pressures of the simple gases in the gas-mixture or all but one of these pressures. Now, if we eliminate $d\mu_{2}$, $d\mu_{3}$, etc. from the equations
\[\begin{array}{@{}L@{}}d\sigma = -\eta_{S(1)}dt - \Gamma_{2(1)}d\mu_{2} - \Gamma_{3(1)}d\mu_{3} - \text{etc.,} \\\noalign{\vskip 5pt} dp_{2} = \eta_{V2}dt + \gamma_{2}d\mu_{2}, \\\noalign{\vskip 5pt} dp_{3} = \eta_{V3}dt + \gamma_{3}d\mu_{3}, \\\noalign{\vskip 5pt} \text{etc.,}\end{array}\]
where the suffix $_{1}$ relates to the component of which the surface-density has been made to vanish, and $\gamma_{2}$, $\gamma_{3}$, etc. denote the densities
\Pg{g1-269}{269}of the gases specified in the gas-mixture, and $p_{2}$, $p_{3}$, etc., $\eta_{V2}$, $\eta_{V3}$, etc. the pressures and the densities of entropy due to these several gases, we obtain
\[d\sigma = - \left( \eta_{S(1)} - \frac{\Gamma_{2(1)}}{\gamma_{2}}\eta_{V2} - \frac{\Gamma_{3(1)}}{\gamma_{3}}\eta_{V3} - \text{etc.} \right) dt - \frac{\Gamma_{2(1)}}{\gamma_{2}}dp_{2} - \frac{\Gamma_{3(1)}}{\gamma_{3}}dp_{3} - \text{etc.} \tag*{\EqT{g1-e-3-585}(585)}\]
This equation affords values of the differential coefficients of $\sigma$ with respect to $t$, $p_{2}$, $p_{3}$, etc., which may be set equal to those obtained by differentiating the equation between these variables.

\SubsH{g1-3-s40}{\textit{Thermal and Mechanical Relations pertaining to the Extension of a Surface of Discontinuity.}}

The fundamental equation of a surface of discontinuity with one or two component substances, besides its statical applications, is of use to determine the heat absorbed when the surface is extended under certain conditions.

Let us first consider the case in which there is only a single component substance. We may treat the surface as plane, and place the dividing surface so that the surface density of the single component vanishes. (See page~\Go{g1-234}{234}.) If we suppose the area of the surface to be increased by unity without change of temperature or of the quantities of liquid and vapor, the entropy of the whole will be increased by $\eta_{S(1)}$. Therefore, if we denote by $Q$ the quantity of heat which must be added to satisfy the conditions, we shall have
\[Q = t\eta_{S(1)}, \tag*{\EqT{g1-e-3-586}(586)}\]
and by (\Go{g1-e-3-514}{514}),
\[Q = -t\frac{d\sigma}{dt} = -\frac{d\sigma}{d\log t}, \tag*{\EqT{g1-e-3-587}(587)}\]
It will be observed that the condition of constant quantities of liquid and vapor as determined by the dividing surface which we have adopted is equivalent to the condition that the total volume shall remain constant.

Again, if the surface is extended without application of heat, while the pressure in the liquid and vapor remains constant, the temperature will evidently be maintained constant by condensation of the vapor. If we denote by $M$ the mass of vapor condensed per unit of surface formed, and by $\eta_{M}'$ and $\eta_{M}''$ the entropies of the liquid and vapor per unit of mass, the condition of no addition of heat will require that
\[M(\eta_{M}'' - \eta_{M}') = \eta_{S(1)}. \tag*{\EqT{g1-e-3-588}(588)}\]
\Pg{g1-270}{270}The increase of the volume of liquid will be
\[\frac{\eta_{S(1)}}{\gamma '(\eta_{M}'' - \eta_{M}')}, \tag*{\EqT{g1-e-3-589}(589)}\]
and the diminution of the volume of vapor
\[\frac{\eta_{S(1)}}{\gamma ''(\eta_{M}'' - \eta_{M}')}. \tag*{\EqT{g1-e-3-590}(590)}\]
Hence, for the work done (per unit of surface formed) by the external bodies which maintain the pressure, we shall have
\[W = \frac{p \eta_{S(1)}}{\eta_{M}'' - \eta_{M}'} \left( \frac{1}{\gamma ''} - \frac{1}{\gamma '} \right), \tag*{\EqT{g1-e-3-591}(591)}\]
and, by (\Go{g1-e-3-514}{514}) and (\Go{g1-e-3-131}{131}),
\[W = -p \frac{d\sigma}{dt} \frac{dt}{dp} = -p \frac{d\sigma}{dp} = -\frac{d\sigma}{d\log p}. \tag*{\EqT{g1-e-3-592}(592)}\]
The work expended directly in extending the film will of course be equal to $\sigma$.

Let us now consider the case in which there are two component substances, neither of which is confined to the surface. Since we cannot make the superficial density of both these substances vanish by any dividing surface, it will be best to regard the surface of tension as the dividing surface. We may, however, simplify the formula by choosing such substances for components that each homogeneous mass shall consist of a single component. Quantities relating to these components will be distinguished as on page~\Go{g1-266}{266}. If the surface is extended until its area is increased by unity, while heat is added at the surface so as to keep the temperature constant, and the pressure of the homogeneous masses is also kept constant, the phase of these masses will necessarily remain unchanged, but the quantity of one will be diminished by $\Gamma_{'}$, and that of the other by $\Gamma_{''}$. Their entropies will therefore be diminished by $\frac{\Gamma_{'}}{\gamma '}\eta_{V}'$ and $\frac{\Gamma_{''}}{\gamma ''}\eta_{V}''$, respectively. Hence, since the surface receives the increment of entropy $\eta_{S}$, the total quantity of entropy will be increased by
\[\eta_{S} - \frac{\Gamma_{'}}{\gamma '}\eta_{V}'- \frac{\Gamma_{''}}{\gamma ''}\eta_{V}'',\]
which by equation (\Go{g1-e-3-580}{580}) is equal to
\[- \left( \frac{d\sigma}{dt} \right)_{p}.\]
Therefore, for the quantity of heat $Q$ imparted to the surface, we shall have
\[Q = -t \left( \frac{d\sigma}{dt} \right)_{p} = -\left( \frac{d\sigma}{d\log t} \right)_{p}. \tag*{\EqT{g1-e-3-593}(593)}\]

\Pg{g1-271}{271}We must notice the difference between this formula and (\Go{g1-e-3-587}{587}). In (\Go{g1-e-3-593}{593}) the quantity of heat $Q$ is determined by the condition that the temperature and pressures shall remain constant. In (\Go{g1-e-3-587}{587}) these conditions are equivalent and insufficient to determine the quantity of heat. The additional condition by which $Q$ is determined may be most simply expressed by saying that the total volume must remain constant. Again, the differential coefficient in (\Go{g1-e-3-593}{593}) is defined by considering $p$ as constant; in the differential coefficient in (\Go{g1-e-3-587}{587}) $p$ cannot be considered as constant, and no condition is necessary to give the expression a definite value. Yet, notwithstanding the difference of the two cases, it is quite possible to give a single demonstration which shall be applicable to both. This may be done by considering a cycle of operations after the method employed by Sir William Thomson, who first pointed out these relations.\footnote{See \textit{Proc. Roy. Soc.}, vol.~ix, p.~255 (June, 1858); or \textit{Phil. Mag.}, ser.~4, vol.~xvii, p.~61.}

The diminution of volume (per unit of surface formed) will be
\[V = \frac{\Gamma_{'}}{\gamma '} + \frac{\Gamma_{''}}{\gamma ''} = -\left( \frac{d\sigma}{dp} \right)_{t}; \tag*{\EqT{g1-e-3-594}(594)}\]
and the work done (per unit of surface formed) by the external bodies which maintain the pressure constant will be
\[W = -p \left( \frac{d\sigma}{dp} \right)_{t} = - \left( \frac{d\sigma}{d\log p} \right)_{t}. \tag*{\EqT{g1-e-3-595}(595)}\]
Compare equation (\Go{g1-e-3-592}{592}).

The values of $Q$ and $W$ may also be expressed in terms of quantities relating to the ordinary components. By substitution in (\Go{g1-e-3-593}{593}) and (\Go{g1-e-3-595}{595}) of the values of the differential coefficients which are given by (\Go{g1-e-3-581}{581}), we obtain
\[Q = -t\frac{B}{A},\quad W = -p\frac{C}{A}, \tag*{\EqT{g1-e-3-596}(596)}\]
where $A$, $B$, and $C$ represent the expressions indicated by (\Go{g1-e-3-582}{582})--(\Go{g1-e-3-584}{584}). It will be observed that the values of $Q$ and $W$ are in general infinite for the surface of discontinuity between coexistent phases which differ infinitesimally in composition, and change sign with the quantity $A$. When the phases are absolutely identical in composition, it is not in general possible to counteract the effect of extension of the surface of discontinuity by any supply of heat. For the matter at the surface will not in general have the same composition as the homogeneous masses, and the matter required for the increased surface cannot be obtained from these masses without altering their phase. The infinite values of $Q$ and $W$ are explained by the fact that when the phases are nearly identical in composition, the extension of the surface of
\Pg{g1-272}{272}discontinuity is accompanied by the vaporization or condensation of a very large mass, according as the liquid or the vapor is the richer in that component which is necessary for the formation of the surface of discontinuity.

If, instead of considering the amount of heat necessary to keep the phases from altering while the surface of discontinuity is extended, we consider the variation of temperature caused by the extension of the surface while the pressure remains constant, it appears that this variation of temperature changes sign with $\gamma_{1}'' \gamma_{2}' - \gamma_{1}' \gamma_{2}''$, but vanishes with this quantity, i.e., vanishes when the composition of the phases becomes the same. This may be inferred from the statements on page~\Go{g1-99}{99}, or from a consideration of the figure on page~\Go{g1-125}{125}. When the composition of the homogeneous masses is initially absolutely identical, the effect on the temperature of a finite extension or contraction of the surface of discontinuity will be the same,---either of the two will lower or raise the temperature according as the temperature is a maximum or minimum for constant pressure.

The effect of the extension of a surface of discontinuity which is most easily verified by experiment is the effect upon the tension before complete equilibrium has been reëstablished throughout the adjacent masses. A fresh surface between coexistent phases may be regarded in this connection as an extreme case of a recently extended surface. When sufficient time has elapsed after the extension of a surface originally in equilibrium between coexistent phases, the superficial tension will evidently have sensibly its original value, unless there are substances at the surface which are either not found at all in the adjacent masses, or are found only in quantities comparable to those in which they exist at the surface. But a surface newly formed or extended may have a very different tension.

This will not be the case, however, when there is only a single component substance, since all the processes necessary for equilibrium are confined to a film of insensible thickness, and will require no appreciable time for their completion.

When there are two components, neither of which is confined to the surface of discontinuity, the reëstablishment of equilibrium after the extension of the surface does not necessitate any processes reaching into the interior of the masses except the transmission of heat between the surface of discontinuity and the interior of the masses. It appears from equation (\Go{g1-e-3-593}{593}) that if the tension of the surface diminishes with a rise of temperature, heat must be supplied to the surface to maintain the temperature uniform when the surface is extended, i.e., the effect of extending the surface is to cool it; but if the tension of any surface increases with the temperature, the
\Pg{g1-273}{273}effect of extending the surface will be to raise its temperature. In either case, it will be observed, the immediate effect of extending the surface is to increase its tension. A contraction of the surface will of course have the opposite effect. But the time necessary for the reëstablishment of sensible thermal equilibrium after extension or contraction of the surface must in most cases be very short.

In regard to the formation or extension of a surface between two coexistent phases of more than two components, there are two extreme cases which it is desirable to notice. When the superficial density of each of the components is exceedingly small compared with its density in either of the homogeneous masses, the matter (as well as the heat) necessary for the formation or extension of the normal surface can be taken from the immediate vicinity of the surface without sensibly changing the properties of the masses from which it is taken. But if any one of these superficial densities has a considerable value, while the density of the same component is very small in each of the homogeneous masses, both absolutely and relatively to the densities of the other components, the matter necessary for the formation or extension of the normal surface must come from a considerable distance. Especially if we consider that a small difference of density of such a component in one of the homogeneous masses will probably make a considerable difference in the value of the corresponding potential \{see eq. (\Go{g1-e-3-217}{217})\}, and that a small difference in the value of the potential will make a considerable difference in the tension \{see eq. (\Go{g1-e-3-508}{508})\}, it will be evident that in this case a considerable time will be necessary after the formation of a fresh surface or the extension of an old one for the reëstablishment of the normal value of the superficial tension. In intermediate cases, the reëstablishment of the normal tension will take place with different degrees of rapidity.

But whatever the number of component substances, provided that it is greater than one, and whether the reëstablishment of equilibrium is slow or rapid, extension of the surface will generally produce increase and contraction decrease of the tension. It would evidently be inconsistent with stability that the opposite effects should be produced. In general, therefore, a fresh surface between coexistent phases has a greater tension than an old one.\footnote{When, however, homogeneous masses which have not coexistent phases are brought into contact, the superficial tension may increase with the course of time. The superficial tension of a drop of alcohol and water placed in a large room will increase as the potential for alcohol is equalized throughout the room, and is diminished in the vicinity of the surface of discontinuity.} By the use of fresh surfaces, in experiments in capillarity, we may sometimes avoid the effect of minute quantities of foreign substances, which may be
\Pg{g1-274}{274}present without our knowledge or desire, in the fluids which meet at the surface investigated.

When the establishment of equilibrium is rapid, the variation of the tension from its normal value will be manifested especially during the extension or contraction of the surface, the phenomenon resembling that of viscosity, except that the variations of tension arising from variations in the densities at and about the surface will be the same in all directions, while the variations of tension due to any property of the surface really analogous to viscosity would be greatest in the direction of the most rapid extension.

We may here notice the different action of traces in the homogeneous masses of those substances which increase the tension and of those which diminish it. When the volume-densities of a component are very small, its surface-density may have a considerable positive value, but can only have a very minute negative one.\footnote{It is here supposed that we have chosen for components such substances as are incapable of resolution into other components which are independently variable in the homogeneous masses. In a mixture of alcohol and water, for example, the components must be pure alcohol and pure water.} For the value when negative cannot exceed (numerically) the product of the greater volume-density by the thickness of the non-homogeneous film. Each of these quantities is exceedingly small. The surface-density when positive is of the same order of magnitude as the thickness of the non-homogeneous film, but is not necessarily small compared with other surface-densities because the volume-densities of the same substance in the adjacent masses are small. Now the potential of a substance which forms a very small part of a homogeneous mass certainly increases, and probably very rapidly, as the proportion of that component is increased. \{See (\Go{g1-e-3-171}{171}) and (\Go{g1-e-3-217}{217}).\} The pressure, temperature, and the other potentials, will not be sensibly affected. \{See (\Go{g1-e-3-98}{98}).\} But the effect on the tension of this increase of the potential will be proportional to the surface-density, and will be to diminish the tension when the surface-density is positive. \{See (\Go{g1-e-3-508}{508}).\} It is therefore quite possible that a very small trace of a substance in the homogeneous masses should greatly diminish the tension, but not possible that such a trace should greatly increase it.\footnote{From the experiments of M. E. Duclaux (\textit{Annales de Chimie et de Physique}, ser.~4, vol.~xxi, p.~383), it appears that one per cent. of alcohol in water will diminish the superficial tension to .933, the value for pure water being unity. The experiments do not extend to pure alcohol, but the difference of the tensions for mixtures of alcohol and water containing 10 and 20 per cent. water is comparatively small, the tensions being .322 and .336 respectively.\par According to the same authority (page~427 of the volume cited), one 3200th part of Castile soap will reduce the superficial tension of water by one-fourth; one 800th part of soap by one-half. These determinations, as well as those relating to alcohol and water, are made by the method of drops, the weight of the drops of different liquids (from the same pipette) being regarded as proportional to their superficial tensions.\par M. Athanase Dupré has determined the superficial tensions of solutions of soap by different methods. A statical method gives for one part of common soap in 5000 of water a superficial tension about one-half as great as for pure water, but if the tension be measured on a jet close to the orifice, the value (for the same solution) is sensibly identical with that of pure water. He explains these different values of the superficial tension of the same solution as well as the great effect on the superficial tension which a very small quantity of soap or other trifling impurity may produce, by the tendency of the soap or other substance to form a film on the surface of the liquid. (See \textit{Annales de Chimie et de Physique}, ser.~4, vol.~vii, p.~409, and vol.~ix, p.~379.)}

\SubsH{g1-3-s41}{\Pg{g1-275}{275}\textit{Impermeable Films.}}

We have so far supposed, in treating of surfaces of discontinuity, that they afford no obstacle to the passage of any of the component substances from either of the homogeneous masses to the other. The case, however, must be considered, in which there is a film of matter at the surface of discontinuity which is impermeable to some or all of the components of the contiguous masses. Such may be the case, for example, when a film of oil is spread on a surface of water, even when the film is too thin to exhibit the properties of the oil in mass. In such cases, if there is communication between the contiguous masses through other parts of the system to which they belong, such that the components in question can pass freely from one mass to the other, the impossibility of a direct passage through the film may be regarded as an immaterial circumstance, so far as states of equilibrium are concerned, and our formulæ will require no change. But when there is no such indirect communication, the potential for any component for which the film is impermeable may have entirely different values on opposite sides of the film, and the case evidently requires a modification of our usual method.

A single consideration will suggest the proper treatment of such cases. If a certain component which is found on both sides of a film cannot pass from either side to the other, the fact that the part of the component which is on one side is the same kind of matter with the part on the other side may be disregarded. All the general relations must hold true, which would hold if they were really different substances. We may therefore write $\mu_{1}$ for the potential of the component on one side of the film, and $\mu_{2}$ for the potential of the same substance (to be treated as if it were a different substance) on the other side; $m_{1}^S$ for the excess of the quantity of the substance on the first side of the film above the quantity which would be on that side of the dividing surface (whether this is determined by the surface of tension or otherwise) if the density of the substance were the same near the dividing surface as at a distance, and $m_{2}^S$ for a similar quantity relating to the other side of the film and dividing
\Pg{g1-276}{276}surface. On the same principle, we may use $\Gamma_{1}$ and $\Gamma_{2}$ to denote the values of $m_{1}^S$ and $m_{2}^S$ per unit of surface, and $m_{1}'$, $m_{2}''$, $\gamma_{1}'$, $\gamma_{2}''$ to denote the quantities of the substance and its densities in the two homogeneous masses.

With such a notation, which may be extended to cases in which the film is impermeable to any number of components, the equations relating to the surface and the contiguous masses will evidently have the same form as if the substances specified by the different suffixes were all really different. The superficial tension will be a function of $\mu_{1}$ and $\mu_{2}$, with the temperature and the potentials for the other components, and $-\Gamma_{1}$, $-\Gamma_{2}$ will be equal to its differential coefficients with respect to $\mu_{1}$ and $\mu_{2}$. In a word, all the general relations which have been demonstrated may be applied to this case, if we remember always to treat the component as a different substance according as it is found on one side or the other of the impermeable film.

When there is free passage for the component specified by the suffixes $_{1}$ and $_{2}$ through other parts of the system (or through any flaws in the film), we shall have in case of equilibrium $\mu_{1} = \mu_{2}$. If we wish to obtain the fundamental equation for the surface when satisfying this condition, without reference to other possible states of the surface, we may set a single symbol for $\mu_{1}$ and $\mu_{2}$ in the more general form of the fundamental equation. Cases may occur of an impermeability which is not absolute, but which renders the transmission of some of the components exceedingly slow. In such cases, it may be necessary to distinguish at least two different fundamental equations, one relating to a state of approximate equilibrium which may be quickly established, and another relating to the ultimate state of complete equilibrium. The latter may be derived from the former by such substitutions as that just indicated.

\SubsH{g1-3-s42}{\textit{The Conditions of Internal Equilibrium for a System of Heterogeneous Fluid Masses without neglect of the Influence of the Surfaces of Discontinuity or of Gravity.}}

Let us now seek the complete value of the variation of the energy of a system of heterogeneous fluid masses, in which the influence of gravity and of the surfaces of discontinuity shall be included, and deduce from it the conditions of internal equilibrium for such a system. In accordance with the method which has been developed, the intrinsic energy (i.e. the part of the energy which is independent of gravity), the entropy, and the quantities of the several components must each be divided into two parts, one of which we regard as belonging to the surfaces which divide approximately homogeneous
\Pg{g1-277}{277}masses, and the other as belonging to these masses. The elements of intrinsic energy, entropy, etc., relating to an element of surface $Ds$ will be denoted by $D\epsilon^S$, $D\eta^S$, $Dm_{1}^S$, $Dm_{2}^S$, etc., and those relating to an element of volume $Dv$, by $D\epsilon^V$, $D\eta^V$, $Dm_{1}^V$, $Dm_{2}^V$, etc. We shall also use $Dm^S$ or $\Gamma Ds$ and $Dm^V$ or $\gamma Dv$ to denote the total quantities of matter relating to the elements $Ds$ and $Dv$ respectively. That is,
\[Dm^S = \Gamma Ds = Dm_{1}^S + Dm_{2}^S + \text{etc.,} \tag*{\EqT{g1-e-3-597}(597)}\]
\[Dm^V = \gamma Dv = Dm_{1}^V + Dm_{2}^V + \text{etc.} \tag*{\EqT{g1-e-3-598}(598)}\]
The part of the energy which is due to gravity must also be divided into two parts, one of which relates to the elements $Dm^S$, and the other to the elements $Dm^V$. The complete value of the variation of the energy of the system will be represented by the expression
\[\delta \int D\epsilon^V + \delta \int D\epsilon^S + \delta \int gz Dm^V + \delta \int gz Dm^S, \tag*{\EqT{g1-e-3-599}(599)}\]
in which $g$ denotes the force of gravity, and $z$ the height of the element above a fixed horizontal plane.

It will be convenient to limit ourselves at first to the consideration of reversible variations. This will exclude the formation of new masses or surfaces. We may therefore regard any infinitesimal variation in the state of the system as consisting of infinitesimal variations of the quantities relating to its several elements, and bring the sign of variation in the preceding formula after the sign of integration. If we then substitute for $\delta D\epsilon^V$, $\delta D\epsilon^S$, $\delta Dm^V$, $\delta Dm^S$, the values given by equations (\Go{g1-e-3-13}{13}), (\Go{g1-e-3-497}{497}), (\Go{g1-e-3-597}{597}), (\Go{g1-e-3-598}{598}), we shall have for the condition of equilibrium with respect to reversible variations of the internal state of the system
\[\begin{aligned} \int t\delta D\eta^V & - \int p \delta Dv + \int \mu_{1} \delta Dm_{1}^V + \int \mu_{2} \delta Dm_{2}^V + \text{etc.} \\ + \int t\delta D\eta^S & + \int \sigma \delta Ds + \int \mu_{1} \delta Dm_{1}^S + \int \mu_{2} \delta Dm_{2}^S + \text{etc.} \\ & + \int g \delta z Dm^V + \int gz \delta Dm_{1}^V + \int gz \delta Dm_{2}^V + \text{etc.} \\ & + \int g \delta z Dm^S + \int gz \delta Dm_{1}^S + \int gz \delta Dm_{2}^S + \text{etc.} & = 0.\\ \end{aligned} \tag*{\EqT{g1-e-3-600}(600)}\]
Since equation (\Go{g1-e-3-497}{497}) relates to surfaces of discontinuity which are initially in equilibrium, it might seem that this condition, although always necessary for equilibrium, may not always be sufficient. It is evident, however, from the form of the condition, that it includes the particular conditions of equilibrium relating to every possible deformation of the system, or reversible variation in the distribution of entropy or of the several components. It therefore includes all the relations between the different parts of the system which are necessary for equilibrium, so far as reversible variations are concerned. (The necessary relations between the various quantities relating to each element of the masses and surfaces are expressed
\Pg{g1-278}{278}by the fundamental equation of the mass or surface concerned, or may be immediately derived from it. See pp.~\Go{g1-85}{85}--\Go{g1-89}{89} and \Go{g1-229}{229}--\Go{g1-231}{231}.)

The variations in (\Go{g1-e-3-600}{600}) are subject to the conditions which arise from the nature of the system and from the supposition that the changes in the system are not such as to affect external bodies. This supposition is necessary, unless we are to consider the variations in the state of the external bodies, and is evidently allowable in seeking the conditions of equilibrium which relate to the interior of the system.\footnote{We have sometimes given a physical expression to a supposition of this kind, in problems in which the peculiar condition of matter in the vicinity of surfaces of discontinuity was to be neglected, by regarding the system as surrounded by a rigid and impermeable envelop. But the more exact treatment which we are now to give the problem of equilibrium would require us to take account of the influence of the envelop on the immediately adjacent matter. Since this involves the consideration of surfaces of discontinuity between solids and fluids, and we wish to limit ourselves at present to the consideration of the equilibrium of fluid masses, we shall give up the conception of an impermeable envelop, and regard the system as bounded simply by an imaginary surface, which is not a surface of discontinuity. The variations of the system must be such as do not deform the surface, nor affect the matter external to it.} But before we consider the equations of condition in detail, we may divide the condition of equilibrium (\Go{g1-e-3-600}{600}) into the three conditions
\[\int t \delta D\eta^V + \int t \delta D\eta^S = 0, \tag*{\EqT{g1-e-3-601}(601)}\]
\[- \int p \delta Dv + \int \sigma \delta Ds + \int g \delta z Dm^V + \int g \delta z Dm^S = 0, \tag*{\EqT{g1-e-3-602}(602)}\]
\[\begin{gathered}\int \mu_{1} \delta Dm_{1}^V + \int \mu_{1} \delta Dm_{1}^S + \int gz \delta Dm_{1}^V + \int gz \delta Dm_{1}^S \\ + \int \mu_{2} \delta Dm_{2}^V + \int \mu_{2} \delta Dm_{2}^S + \int gz \delta Dm_{2}^V + \int gz \delta Dm_{2}^S \\ + \text{etc.} = 0.\end{gathered} \tag*{\EqT{g1-e-3-603}(603)}\]
For the variations which occur in any one of the three are evidently independent of those which occur in the other two, and the equations of condition will relate to one or another of these conditions separately.

The variations in condition (\Go{g1-e-3-601}{601}) are subject to the condition that the entropy of the whole system shall remain constant. This may be expressed by the equation
\[\int \delta D\eta^V + \int \delta D\eta^S = 0. \tag*{\EqT{g1-e-3-604}(604)}\]
To satisfy the condition thus limited it is necessary and sufficient that
\[t = \text{const.} \tag*{\EqT{g1-e-3-605}(605)}\]
throughout the whole system, which is the condition of thermal equilibrium.

The conditions of mechanical equilibrium, or those that relate to the possible deformation of the system, are contained in (\Go{g1-e-3-602}{602}), which may also be written
\[- \int p \delta Dv + \int \sigma \delta Ds + \int g \gamma \delta z Dv + \int g \Gamma \delta z Ds = 0. \tag*{\EqT{g1-e-3-606}(606)}\]
\Pg{g1-279}{279}It will be observed that this condition has the same form as if the different fluids were separated by heavy and elastic membranes without rigidity and having at every point a tension uniform in all directions in the plane of the surface. The variations in this formula, beside their necessary geometrical relations, are subject to the conditions that the external surface of the system, and the lines in which the surfaces of discontinuity meet it, are fixed. The formula may be reduced by any of the usual methods, so as to give the particular conditions of mechanical equilibrium. Perhaps the following method will lead as directly as any to the desired result.

It will be observed the quantities affected by $\delta$ in (\Go{g1-e-3-606}{606}) relate exclusively to the position and size of the elements of volume and surface into which the system is divided, and that the variations $\delta p$ and $\delta \sigma$ do not enter into the formula either explicitly or implicitly. The equations of condition which concern this formula also relate exclusively to the variations of the system of geometrical elements, and do not contain either $\delta p$ or $\delta \sigma$. Hence, in determining whether the first member of the formula has the value zero for every possible variation of the system of geometrical elements, we may assign to $\delta p$ and $\delta \sigma$ any values whatever which may simplify the solution of the problem, without inquiring whether such values are physically possible.

Now when the system is in its initial state, the pressure $p$, in each of the parts into which the system is divided by the surfaces of tension, is a function of the co-ordinates which determine the position of the element $Dv$, to which the pressure relates. In the varied state of the system, the element $Dv$ will in general have a different position. Let the variation $\delta p$ be determined solely by the change in position of the element $Dv$. This may be expressed by the equation
\[\delta p = \frac{dp}{dx}\delta x + \frac{dp}{dy}\delta y + \frac{dp}{dz}\delta z, \tag*{\EqT{g1-e-3-607}(607)}\]
in which $\frac{dp}{dx}$, $\frac{dp}{dy}$, $\frac{dp}{dz}$ are determined by the function mentioned, and $\delta x$, $\delta y$, $\delta z$ by the variation of the position of the element $Dv$.

Again, in the initial state of the system the tension $\sigma$, in each of the different surfaces of discontinuity, is a function of two co-ordinates $\omega_{1}$, $\omega_{2}$, which determine the position of the element $Ds$. In the varied state of the system, this element will in general have a different position. The change of position may be resolved into a component lying in the surface and another normal to it. Let the variation $\delta \sigma$ be determined solely by the first of these components of the motion of $Ds$. This may be expressed by the equation
\[\delta \sigma = \frac{d\sigma}{d\omega_{1}}\delta\omega_{1} + \frac{d\sigma}{d\omega_{2}}\delta\omega_{2}, \tag*{\EqT{g1-e-3-608}(608)}\]
\Pg{g1-280}{280}in which $\frac{d\sigma}{d\omega_{1}}$, $\frac{d\sigma}{d\omega_{2}}$ are determined by the function mentioned, and $\delta \omega_{1}$, $\delta \omega_{2}$, by the component of the motion of $Ds$ which lies in the plane of the surface.

With this understanding, which is also to apply to $\delta p$ and $\delta \sigma$ when contained implicitly in any expression, we shall proceed to the reduction of the condition (\Go{g1-e-3-606}{606}).

With respect to any one of the volumes into which the system is divided by the surfaces of discontinuity, we may write
\[\int p \delta Dv = \delta \int p Dv - \int \delta p Dv.\]
But it is evident that
\[\delta \int p Dv = \int p \delta N Ds,\]
where the second integral relates to the surfaces of discontinuity bounding the volume considered, and $\delta N$ denotes the normal component of the motion of an element of the surface, measured outward. Hence,
\[\int p \delta Dv = \int p \delta N Ds - \int \delta p Dv.\]
Since this equation is true of each separate volume into which the system is divided, we may write for the whole system
\[\int p \delta Dv = \int (p' - p'') \delta N Ds - \int \delta p Dv, \tag*{\EqT{g1-e-3-609}(609)}\]
where $p'$ and $p''$ denote the pressures on opposite sides of the element $Ds$, and $\delta N$ is measured toward the side specified by double accents.

Again, for each of the surfaces of discontinuity, taken separately,
\[\int \sigma \delta Ds = \delta \int \sigma Ds - \int \delta \sigma Ds,\]
and
\[\delta \int \sigma Ds = \int \sigma (c_{1} + c_{2}) \delta N Ds + \int \sigma \delta T Dl,\]
where $c_{1}$ and $c_{2}$ denote the principal curvatures of the surface (positive, when the centers are on the side opposite to that toward which $\delta N$ is measured), $Dl$ an element of the perimeter of the surface, and $\delta T$ the component of the motion of this element which lies in the plane of the surface and is perpendicular to the perimeter (positive, when it extends the surface). Hence we have for the whole system
\[\int \sigma \delta Ds = \int \sigma (c_{1} + c_{2}) \delta N Ds + \int \textstyle \sum \displaystyle (\sigma \delta T) Dl - \int \delta \sigma Ds, \tag*{\EqT{g1-e-3-610}(610)}\]
where the integration of the elements $Dl$ extends to all the lines in which the surfaces of discontinuity meet, and the symbol $\textstyle \sum$ denotes a summation with respect to the several surfaces which meet in such a line.

By equations (\Go{g1-e-3-609}{609}) and (\Go{g1-e-3-610}{610}), the general condition of mechanical equilibrium is reduced to the form
\[\begin{aligned} & -\int (p' - p'')\,\delta N\,Ds + \int \delta p\,Dv + \int \sigma(c_{1} + c_{2})\,\delta N\,Ds \\ & \qquad + \int \textstyle\sum\displaystyle(\sigma\,\delta T)\,Dl - \int \delta\sigma\,Ds + \int g\gamma\,\delta z\,Dv + \int g\Gamma\,\delta z\,Ds = 0.\end{aligned}\]
\Pg{g1-281}{281}Arranging and combining terms, we have
\[\int (g\gamma \delta z + \delta p)Dv + \int[(p'' - p')\delta N + \sigma(c_{1} + c_{2})\delta N + g\Gamma \delta z - \delta \sigma]Ds + \int \textstyle \sum \displaystyle (\sigma \delta T)Dl = 0. \tag*{\EqT{g1-e-3-611}(611)}\]
To satisfy this condition, it is evidently necessary that the coefficients of $Dv$, $Ds$, and $Dl$ shall vanish throughout the system.

In order that the coefficient of $Dv$ shall vanish, it is necessary and sufficient that in each of the masses into which the system is divided by the surfaces of tension, $p$ shall be a function of $z$ alone, such that
\[\frac{dp}{dz} = -g\gamma . \tag*{\EqT{g1-e-3-612}(612)}\]

In order that the coefficient of $Ds$ shall vanish in all cases, it is necessary and sufficient that it shall vanish for normal and for tangential movements of the surface. For normal movements we may write
\[\delta \sigma = 0,\quad\text{and}\quad \delta z = \cos \theta \delta N,\]
where $\theta$ denotes the angle which the normal makes with a vertical line. The first condition therefore gives the equation
\[p' - p'' = \sigma(c_{1} + c_{2}) + g\Gamma \cos \theta, \tag*{\EqT{g1-e-3-613}(613)}\]
which must hold true at every point in every surface of discontinuity. The condition with respect to tangential movements shows that in each surface of tension $\sigma$ is a function of $z$ alone, such that
\[\frac{d\sigma}{dz} = g\Gamma . \tag*{\EqT{g1-e-3-614}(614)}\]

In order that the coefficient of $Dl$ in (\Go{g1-e-3-611}{611}) shall vanish, we must have, for every point in every line in which surfaces of discontinuity meet, and for any infinitesimal displacement of the line,
\[\textstyle \sum \displaystyle (\sigma \delta T) = 0. \tag*{\EqT{g1-e-3-615}(615)}\]
This condition evidently expresses the same relations between the tensions of the surfaces meeting in the line and the directions of perpendiculars to the line drawn in the planes of the various surfaces, which hold for the magnitudes and directions of forces in equilibrium in a plane.

In condition (\Go{g1-e-3-603}{603}), the variations which relate to any component are to be regarded as having the value zero in any part of the system in which that substance is not an actual component.\footnote{The term \textit{actual component} has been defined for homogeneous masses on page~\Go{g1-64}{64}, and the definition may be extended to surfaces of discontinuity. It will be observed that if a substance is an actual component of either of the masses separated by a surface of discontinuity, it must be regarded as an actual component for that surface, as well as when it occurs at the surface but not in either of the contiguous masses.} The same is true
\Pg{g1-282}{282}with respect to the equations of condition, which are of the form
\[\left.\begin{array}{@{}C@{}}\int \delta Dm_{1}^V + \int \delta Dm_{1}^S = 0, \\ \int \delta Dm_{2}^V + \int \delta Dm_{2}^S = 0, \\ \text{etc.}\end{array}\right\} \tag*{\EqT{g1-e-3-616}(616)}\]
(It is here supposed that the various components are independent, i.e., that none can be formed out of others, and that the parts of the system in which any component actually occurs are not entirely separated by parts in which it does not occur.) To satisfy the condition (\Go{g1-e-3-603}{603}), subject to these equations of condition, it is necessary and sufficient that the conditions
\[\left.\begin{array}{@{}L@{}}\mu_{1} + gz = M_{1}, \\\noalign{\vskip 2pt} \mu_{2} + gz = M_{2}, \\\noalign{\vskip 2pt} \text{etc.,}\end{array}\right\} \tag*{\EqT{g1-e-3-617}(617)}\]
($M_{1}$, $M_{2}$, etc. denoting constants,) shall each hold true in those parts of the system in which the substance specified is an actual component. We may here add the condition of equilibrium relative to the possible absorption of any substance (to be specified by the suffix $_{a}$) by parts of the system of which it is not an actual component, viz., that the expression $\mu_{a} + gz$ must not have a less value in such parts of the system than in a contiguous part in which the substance is an actual component.

From equation (\Go{g1-e-3-613}{613}) with (\Go{g1-e-3-605}{605}) and (\Go{g1-e-3-617}{617}) we may easily obtain the differential equation of a surface of tension (in the geometrical sense of the term), when $p'$, $p''$, and $\sigma$ are known in terms of the temperature and potentials. For $c_{1} + c_{2}$ and $\theta$ may be expressed in terms of the first and second differential coefficients of $z$ with respect to the horizontal co-ordinates, and $p'$, $p''$, $\sigma$, and $\Gamma$ in terms of the temperature and potentials. But the temperature is constant, and for each of the potentials we may substitute---$gz$ increased by a constant. We thus obtain an equation in which the only variables are $z$ and its first and second differential coefficients with respect to the horizontal co-ordinates. But it will rarely be necessary to use so exact a method. Within moderate differences of level, we may regard $\gamma '$, $\gamma ''$, and $\sigma$ as constant. We may then integrate the equation \{derived from (\Go{g1-e-3-612}{612})\}
\[d(p' - p'') = g(\gamma '' - \gamma ')dz,\]
which will give
\[p' - p'' = g(\gamma '' - \gamma ')z, \tag*{\EqT{g1-e-3-618}(618)}\]
where $z$ is to be measured from the horizontal plane for which $p' = p''$. Substituting this value in (\Go{g1-e-3-613}{613}), and neglecting the term containing $\Gamma$, we have
\[c_{1} + c_{2} = \frac{g(\gamma '' - \gamma ')}{\sigma}z, \tag*{\EqT{g1-e-3-619}(619)}\]
\Pg{g1-283}{283}where the coefficient of $z$ is to be regarded as constant. Now the value of $z$ cannot be very large, in any surface of sensible dimensions, unless $\gamma '' - \gamma '$ is very small. We may therefore consider this equation as practically exact, unless the densities of the contiguous masses are very nearly equal. If we substitute for the sum of the curvatures its value in terms of the differential coefficients of $z$ with respect to the horizontal rectangular co-ordinates, $x$ and $y$, we have
\[\frac{\left(1 + \frac{dz^2}{dy^2} \right) \frac{d^2 z}{dx^2} - 2\frac{dz}{dx} \frac{dz}{dy} \frac{d^2 z}{dxdy} + \left(1 + \frac{dz^2}{dx^2}\right)\frac{d^2 z}{dy^2}}{\left( 1 + \frac{dz^2}{dx^2} + \frac{dz^2}{dy^2} \right)^{\tfrac{3}{2}}} = \frac{g(\gamma '' - \gamma ')}{\sigma}z. \tag*{\EqT{g1-e-3-620}(620)}\]
With regard to the sign of the root in the denominator of the fraction, it is to be observed that, if we always take the positive value of the root, the value of the whole fraction will be positive or negative according as the greater concavity is turned upward or downward. But we wish the value of the fraction to be positive when the greater concavity is turned toward the mass specified by a single accent. We should therefore take the positive or negative value of the root according as this mass is above or below the surface.

The particular conditions of equilibrium which are given in the last paragraph but one may be regarded in general as the conditions of chemical equilibrium between the different parts of the system, since they relate to the separate components.\footnote{Concerning another kind of conditions of chemical equilibrium, which relate to the molecular arrangement of the components, and not to their sensible distribution in space, see pages~\Go{g1-138}{138}--\Go{g1-144}{144}.} But such a designation is not entirely appropriate unless the number of components is greater than one. In no case are the conditions of mechanical equilibrium entirely independent of those which relate to temperature and the potentials. For the conditions (\Go{g1-e-3-612}{612}) and (\Go{g1-e-3-614}{614}) may be regarded as consequences of (\Go{g1-e-3-605}{605}) and (\Go{g1-e-3-617}{617}) in virtue of the necessary relations (\Go{g1-e-3-98}{98}) and (\Go{g1-e-3-508}{508}).\footnote{Compare page~\Go{g1-146}{146}, where a similar problem is treated without regard to the influence of the surfaces of discontinuity.}

The mechanical conditions of equilibrium, however, have an especial importance, since we may always regard them as satisfied in any liquid (and not decidedly viscous) mass in which no sensible motions are observable. In such a mass, when isolated, the attainment of mechanical equilibrium will take place very soon; thermal and chemical equilibrium will follow more slowly. The thermal equilibrium will generally require less time for its approximate attainment than the chemical; but the processes by which the latter is produced will generally cause certain inequalities of temperature until a state of complete equilibrium is reached.

\Pg{g1-284}{284}When a surface of discontinuity has more components than one which do not occur in the contiguous masses, the adjustment of the potentials for these components in accordance with equations (\Go{g1-e-3-617}{617}) may take place very slowly, or not at all, for want of sufficient mobility in the components of the surface. But when this surface has only one component which does not occur in the contiguous masses, and the temperature and potentials in these masses satisfy the conditions of equilibrium, the potential for the component peculiar to the surface will very quickly conform to the law expressed in (\Go{g1-e-3-617}{617}), since this is a necessary consequence of the condition of mechanical equilibrium (\Go{g1-e-3-614}{614}) in connection with the conditions relating to temperature and the potentials which we have supposed to be satisfied. The necessary distribution of the substance peculiar to the surface will be brought about by expansions and contractions of the surface. If the surface meets a third mass containing this component and no other which is foreign to the masses divided by the surface, the potential for this component in the surface will of course be determined by that in the mass which it meets.

The particular conditions of mechanical equilibrium (\Go{g1-e-3-612}{612})--(\Go{g1-e-3-615}{615}), which may be regarded as expressing the relations which must subsist between contiguous portions of a fluid system in a state of mechanical equilibrium, are serviceable in determining whether a given system is or is not in such a state. But the mechanical theorems which relate to finite parts of the system, although they may be deduced from these conditions by integration, may generally be more easily obtained by a suitable application of the general condition of mechanical equilibrium (\Go{g1-e-3-606}{606}), or by the application of ordinary mechanical principles to the system regarded as subject to the forces indicated by this equation.

It will be observed that the conditions of equilibrium relating to temperature and the potentials are not affected by the surfaces of discontinuity. \{Compare (\Go{g1-e-3-228}{228}) and (\Go{g1-e-3-234}{234}).\}\footnote{If the fluid system is divided into separate masses by solid diaphragms which are permeable to all the components of the fluids independently, the conditions of equilibrium of the fluids relating to temperature and the potentials will not be affected. (Compare page~\Go{g1-84}{84}.) The propositions which follow in the above paragraph may be extended to this case.} Since a phase cannot vary continuously without variations of the temperature or the potentials, it follows from these conditions that the phase at any point in a fluid system which has the same independently variable components throughout, and is in equilibrium under the influence of gravity, must be one of a certain number of phases which are completely determined by the phase at any given point and the difference of level of the two points considered. If the phases
\Pg{g1-285}{285}throughout the fluid system satisfy the general condition of practical stability for phases existing in large masses (viz., that the pressure shall be the least consistent with the temperature and potentials), they will be entirely determined by the phase at any given point and the differences of level. (Compare page~\Go{g1-149}{149}, where the subject is treated without regard to the influence of the surfaces of discontinuity.)

\textit{Conditions of equilibrium relating to irreversible changes.}---The conditions of equilibrium relating to the absorption, by any part of the system, of substances which are not actual components of that part have been given on page~\Go{g1-282}{282}. Those relating to the formation of new masses and surfaces are included in the conditions of stability relating to such changes, and are not always distinguishable from them. They are evidently independent of the action of gravity. We have already discussed the conditions of stability with respect to the formation of new fluid masses within a homogeneous fluid and at the surface when two such masses meet (see pages~\Go{g1-252}{252}--\Go{g1-264}{264}), as well as the condition relating to the possibility of a change in the nature of a surface of discontinuity. (See pages~\Go{g1-237}{237}--\Go{g1-240}{240}, where the surface considered is plane, but the result may easily be extended to curved surfaces.) We shall hereafter consider, in some of the more important cases, the conditions of stability with respect to the formation of new masses and surfaces which are peculiar to lines in which several surfaces of discontinuity meet, and points in which several such lines meet.

\textit{Conditions of stability relating to the whole system.}---Besides the conditions of stability relating to very small parts of a system, which are substantially independent of the action of gravity, and are discussed elsewhere, there are other conditions, which relate to the whole system or to considerable parts of it. To determine the question of the stability of a given fluid system under the influence of gravity, when all the conditions of equilibrium are satisfied as well as those conditions of stability which relate to small parts of the system taken separately, we may use the method described on page~\Go{g1-249}{249}, the demonstration of which (pages~\Go{g1-247}{247}, \Go{g1-248}{248}) will not require any essential modification on account of gravity.

When the variations of temperature and of the quantities $M_{1}$, $M_{2}$, etc. \{see (\Go{g1-e-3-617}{617})\} involved in the changes considered are so small that they may be neglected, the condition of stability takes a very simple form, as we have already seen to be the case with respect to a system uninfluenced by gravity. (See page~\Go{g1-251}{251}.)

We have to consider a varied state of the system in which the total entropy and the total quantities of the various components are unchanged, and all variations vanish at the exterior of the system,---
\Pg{g1-286}{286}in which, moreover, the conditions of equilibrium relating to temperature and the potentials are satisfied, and the relations expressed by the fundamental equations of the masses and surfaces are to be regarded as satisfied, although the state of the system is not one of complete equilibrium. Let us imagine the state of the system to vary continuously in the course of time in accordance with these conditions and use the symbol $d$ to denote the simultaneous changes which take place at any instant. If we denote the total energy of the system by $E$, the value of $dE$ may be expanded like that of $\delta E$ in (\Go{g1-e-3-599}{599}) and (\Go{g1-e-3-600}{600}), and then reduced (since the values of $t$, $\mu_{1} + gz$, $\mu_{2} + gz$, etc., are uniform throughout the system, and the total entropy and total quantities of the several components are constant) to the form
\[\begin{aligned} dE & = -\int pdDv + \int gdz Dm^V + \int \sigma dDs + \int g dz Dm^S \\ & = -\int pdDv + \int g \gamma dz Dv + \int \sigma dDs + \int g \Gamma dz Ds, \\ \end{aligned} \tag*{\EqT{g1-e-3-621}(621)}\]
where the integrations relate to the elements expressed by the symbol $D$. The value of $p$ at any point in any of the various masses, and that of $\sigma$ at any point in any of the various surfaces of discontinuity are entirely determined by the temperature and potentials at the point considered. If the variations of $t$ and $M_{1}$, $M_{2}$, etc. are to be neglected, the variations of $p$ and $\sigma$ will be determined solely by the change in position of the point considered. Therefore, by (\Go{g1-e-3-612}{612}) and (\Go{g1-e-3-614}{614}),
\[dp = -g \gamma dz,\quad d\sigma = g\Gamma dz;\]
and
\[\begin{aligned} dE & = -\int pdDv - \int dp Dv + \int \sigma dDs + \int d\sigma Ds \\ & = -d \int pDv + d \int \sigma Ds. \\ \end{aligned} \tag*{\EqT{g1-e-3-622}(622)}\]
If we now integrate with respect to $d$, commencing at the given state of the system, we obtain
\[\Delta E = -\Delta \int pDv + \Delta \int \sigma Ds, \tag*{\EqT{g1-e-3-623}(623)}\]
where $\Delta$ denotes the value of a quantity in a varied state of the system diminished by its value in the given state. This is true for finite variations, and is therefore true for infinitesimal variations without neglect of the infinitesimals of the higher orders. The condition of stability is therefore that
\[\Delta \int pDv - \Delta \int \sigma Ds < 0, \tag*{\EqT{g1-e-3-624}(624)}\]
or that the quantity
\[\int pDv - \int \sigma Ds \tag*{\EqT{g1-e-3-625}(625)}\]
has a maximum value, the values of $p$ and $\sigma$, for each different mass or surface, being regarded as determined functions of $z$. (In ordinary cases $\sigma$ may be regarded as constant in each surface of discontinuity, and $p$ as a linear function of $z$ in each different mass.) It may easily
\Pg{g1-287}{287}be shown (compare page~\Go{g1-252}{252}) that this condition is always \textit{sufficient} for stability with reference to motion of surfaces of discontinuity, even when the variations of $t$, $M_{1}$, $M_{2}$, etc. cannot be neglected in the determination of the \textit{necessary} condition of stability with respect to such changes.

\SubsH{g1-3-s43}{\textit{On the Possibility of the Formation of a New Surface of Discontinuity where several Surfaces of Discontinuity meet.}}

When more than three surfaces of discontinuity between homogeneous masses meet along a line, we may conceive of a new surface being formed between any two of the masses which do not meet in a surface in the original state of the system. The condition of stability with respect to the formation of such a surface may be easily obtained by the consideration of the limit between stability and instability, as exemplified by a system which is in equilibrium when a very small surface of the kind is formed.

To fix our ideas, let us suppose that there are four homogeneous masses $A$, $B$, $C$, and $D$, which meet one another in four surfaces, which we may call $\text{A-B, B-C, C-D}$, and $\text{D-A}$, these surfaces all meeting along a line $L$. This is indicated in figure~\Go{fig-g1-iii-fig11}{11} by a section of the surfaces cutting the line $L$ at right angles at a point $O$. In an infinitesimal variation of the state of the system, we may conceive of a small surface being formed between $A$ and $C$ (to be called $\text{A-C}$), so that the section of the surfaces of discontinuity by the same plane takes the form indicated in figure~\Go{fig-g1-iii-fig12}{12}. Let us suppose that the condition of equilibrium (\Go{g1-e-3-615}{615}) is satisfied both for the line $L$ in which the surfaces of discontinuity meet in the original state of the system, and for the two such lines (which we may call $L'$ and $L''$) in the varied state of the system, at least at the points $O'$ and $O''$ where they are cut by the plane of section. We may therefore form a quadrilateral of which the sides $\alpha \beta$, $\beta \gamma$, $\gamma \delta$, $\delta \alpha$ are equal in numerical value to the tensions of the several surfaces $\text{A-B, B-C, C-D, D-A}$, and are parallel to the normals to these surfaces at the point $O$ in the original state of the system. In like manner, for the varied state
\Pg{g1-288}{288}of the system we can construct two triangles having similar relations to the surfaces of discontinuity meeting at $O'$ and $O''$. But the directions of the normals to the surfaces $\text{A-B}$ and $\text{B-C}$ at $O'$ and to $\text{C-D}$ and $\text{D-A}$ at $O''$ in the varied state of the system differ infinitely little from the directions of the corresponding normals at $O$ in the initial state. We may therefore regard $\alpha \beta$, $\beta \gamma$ as two sides of the triangle representing the surfaces meeting at $O'$, and $\gamma \delta$, $\delta \alpha$ as two sides of the triangle representing the surfaces meeting at $O''$. Therefore, if we join $\alpha \gamma$, this line will represent the direction of the normal to the surface $\text{A-C}$, and the value of its tension. If the tension of a surface between such masses as $A$ and $C$ had been greater than that represented by $\alpha \gamma$, it is evident that the initial state of the system of surfaces (represented in figure~\Go{fig-g1-iii-fig11}{11}) would have been stable with respect to the possible formation of any such surface. If the tension had been less, the state of the system would have been at least practically unstable. To determine whether it is unstable in the strict sense of the term, or whether or not it is properly to be regarded as in equilibrium, would require a more refined analysis than we have used.\footnote{We may here remark that a nearer approximation in the theory of equilibrium and stability might be attained by taking special account, in our general equations, of the lines in which surfaces of discontinuity meet. These lines might be treated in a manner entirely analogous to that in which we have treated surfaces of discontinuity. We might recognize linear densities of energy, of entropy, and of the several substances which occur about the line, also a certain linear tension. With respect to these quantities and the temperature and potentials, relations would hold analogous to those which have been demonstrated for surfaces of discontinuity. (See pp.~\Go{g1-229}{229}--\Go{g1-231}{231}.) If the sum of the tensions of the lines $L'$ and $L''$, mentioned above, is greater than the tension of the line $L$, this line will be in strictness stable (although practically unstable) with respect to the formation of a surface between $A$ and $C$, when the tension of such a surface is a little less than that represented by the diagonal $\alpha \gamma$.\par The different use of the term \textit{practically unstable} in different parts of this paper need not create confusion, since the general meaning of the term is in all cases the same. A system is called practically unstable when a very small (not necessarily indefinitely small) disturbance or variation in its condition will produce a considerable change. In the former part of this paper, in which the influence of surfaces of discontinuity was neglected, a system was regarded as practically unstable when such a result would be produced by a disturbance of the same order of magnitude as the quantities relating to surfaces of discontinuity which were neglected. But where surfaces of discontinuity are considered, a system is not regarded as practically unstable, unless the disturbance which will produce such a result is very small compared with the quantities relating to surfaces of discontinuity of any appreciable magnitude.}

\FigRow{\FigIn{g1-iii-fig11}{0.241}{Fig.~\Go{fig-g1-iii-fig11}{11}.}\FigIn{g1-iii-fig12}{0.267}{Fig.~\Go{fig-g1-iii-fig12}{12}.}\FigIn{g1-iii-fig13}{0.205}{Fig.~\Go{fig-g1-iii-fig13}{13}.}}

The result which we have obtained may be generalized as follows. When more than three surfaces of discontinuity in a fluid system meet in equilibrium along a line, with respect to the surfaces and masses immediately adjacent to any point of this line, we may form a polygon of which the angular points shall correspond in order to the different masses separated by the surfaces of discontinuity, and
\Pg{g1-289}{289}the sides to these surfaces, each side being perpendicular to the corresponding surface, and equal to its tension. With respect to the formation of new surfaces of discontinuity in the vicinity of the point especially considered, the system is stable, if every diagonal of the polygon is less, and practically unstable, if any diagonal is greater, than the tension which would belong to the surface of discontinuity between the corresponding masses. In the limiting case, when the diagonal is exactly equal to the tension of the corresponding surface, the system may often be determined to be unstable by the application of the principle enunciated to an adjacent point of the line in which the surfaces of discontinuity meet. But when, in the polygons constructed for all points of the line, no diagonal is in any case greater than the tension of the corresponding surface, but a certain diagonal is equal to the tension in the polygons constructed for a finite portion of the line, farther investigations are necessary to determine the stability of the system. For this purpose, the method described on page~\Go{g1-249}{249} is evidently applicable.

A similar proposition may be enunciated in many cases with respect to a point about which the angular space is divided into solid angles by surfaces of discontinuity. If these surfaces are in equilibrium, we can always form a closed solid figure without re-entrant angles of which the angular points shall correspond to the several masses, the edges to the surfaces of discontinuity, and the sides to the lines in which these edges meet, the edges being perpendicular to the corresponding surfaces, and equal to their tensions, and the sides being perpendicular to the corresponding lines. Now if the solid angles in the physical system are such as may be subtended by the sides and bases of a triangular prism enclosing the vertical point, or can be derived from such by deformation, the figure representing the tensions will have the form of two triangular pyramids on opposite sides of the same base, and the system will be stable or practically unstable with respect to the formation of a surface between the masses which only meet in a point, according as the tension of a surface between such masses is greater or less than the diagonal joining the corresponding angular points of the solid representing the tensions. This will easily appear on consideration of the case in which a very small surface between the masses would be in equilibrium.

\SubsH{g1-3-s44}{\textit{The Conditions of Stability for Fluids relating to the Formation of a New Phase at a Line in which Three Surfaces of Discontinuity meet.}}

With regard to the formation of new phases there are particular conditions of stability which relate to lines in which several surfaces
\Pg{g1-290}{290}of discontinuity meet. We may limit ourselves to the case in which there are three such surfaces, this being the only one of frequent occurrence, and may treat them as meeting in a straight line. It will be convenient to commence by considering the equilibrium of a system in which such a line is replaced by a filament of a different phase.

Let us suppose that three homogeneous fluid masses, $A$, $B$, and $C$ are separated by cylindrical (or plane) surfaces, $\text{A-B, B-C, C-A}$, which at first meet in a straight line, each of the surface-tensions $\sigma_{AB}$, $\sigma_{BC}$, $\sigma_{CA}$ being less than the sum of the other two. Let us suppose that the system is then modified by the introduction of a fourth fluid mass $D$, which is placed between $A$, $B$, and $C$, and is separated from them by cylindrical surfaces $\text{D-A, D-B, D-C}$ meeting $\text{A-B, B-C}$, and $\text{C-A}$ in
straight lines. The general form of the surfaces is shown by figure~\Go{fig-g1-iii-fig14}{14}, in which the full lines represent a section perpendicular to all the surfaces. The system thus modified is to be in equilibrium, as well as the original system, the position of the surfaces $\text{A-B, B-C, C-A}$ being unchanged. That the last condition is consistent with equilibrium will appear from the following mechanical considerations.

\FigRow{\FigIn{g1-iii-fig14}{0.292}{Fig.~\Go{fig-g1-iii-fig14}{14}.}\FigIn{g1-iii-fig15}{0.24}{Fig.~\Go{fig-g1-iii-fig15}{15}.}\FigIn{g1-iii-fig16}{0.24}{Fig.~\Go{fig-g1-iii-fig16}{16}.}}

\noindent Let $v_{D}$ denote the volume of the mass $D$ per unit of length or the area of the curvilinear triangle $abc$. Equilibrium is evidently possible for any values of the surface tensions (if only $\sigma_{AB}$, $\sigma_{BC}$, $\sigma_{CA}$ satisfy the condition mentioned above, and the tensions of the three surfaces meeting at each of the edges of $D$ satisfy a similar condition) with any value (not too large) of $v_{D}$, if the edges of $D$ are constrained to remain in the original surfaces $\text{A-B, B-C}$, and $\text{C-A}$, or these surfaces extended, if necessary, without change of curvature. (In certain cases one of the surfaces $\text{D-A, D-B, D-C}$ may disappear and $D$ will be bounded by only two cylindrical surfaces.) We may therefore regard the system as maintained in equilibrium by forces applied to the edges of $D$ and acting at right angles to $\text{A-B, B-C, C-A}$. The same forces would keep the system in equilibrium if $D$ were rigid. They must therefore have a zero resultant, since the nature of the mass $D$ is immaterial when it is rigid, and no forces external to the system would be required to keep a corresponding part of the original system in
\Pg{g1-291}{291}equilibrium. But it is evident from the points of application and directions of these forces that they cannot have a zero resultant unless each force is zero. We may therefore introduce a fourth mass $D$ without disturbing the parts which remain of the surfaces $\text{A-B, B-C, C-D}$.

It will be observed that all the angles at $a$, $b$, $c$, and $d$ in figure~\Go{fig-g1-iii-fig14}{14} are entirely determined by the six surface-tensions $\sigma_{AB}$, $\sigma_{BC}$, $\sigma_{CA}$, $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$. (See (\Go{g1-e-3-615}{615}).) The angles may be derived from the tensions by the following construction, which will also indicate some important properties. If we form a triangle $\alpha \beta \gamma$ (figure~\Go{fig-g1-iii-fig15}{15} or 16) having sides equal to $\sigma_{AB}$, $\sigma_{BC}$, $\sigma_{CA}$, the angles of the triangle will be supplements of the angles at $d$. To fix our ideas, we may suppose the sides of the triangle to be perpendicular to the surfaces at $d$. Upon $\beta \gamma$ we may then construct (as in figure~\Go{fig-g1-iii-fig16}{16}) a triangle $\beta \gamma \delta '$ having sides equal to $\sigma_{BC}$, $\sigma_{DC}$, $\sigma_{DB}$, upon $\gamma \alpha$ a triangle $\gamma \alpha \delta ''$ having sides equal to $\sigma_{CA}$, $\sigma_{DA}$, $\sigma_{DC}$, and upon $\alpha \beta$ a triangle $\alpha \beta \delta '''$ having sides equal to $\sigma_{AB}$, $\sigma_{DB}$, $\sigma_{DA}$. These triangles are to be on the same sides of the lines $\beta \gamma$, $\gamma\alpha$, $\alpha \beta$, respectively, as the triangle $\alpha \beta \gamma$. The angles of these triangles will be supplements of the angles of the surfaces of discontinuity at $a$, $b$, and $c$. Thus $\beta\gamma\delta ' = dab$, and $\alpha\gamma\delta '' = dba$. Now if $\delta '$ and $\delta ''$ fall together in a single point $\delta$ within the triangle $\alpha\beta\gamma$, $\delta '''$ will fall in the same point, as in figure~\Go{fig-g1-iii-fig15}{15}. In this case we shall have $\beta\gamma\delta + \alpha \gamma\delta = \alpha \gamma \beta$, and the three angles of the curvilinear triangle $adb$ will be together equal to two right angles. The same will be true of the three angles of each of the triangles $bdc$, $cda$, and hence of the three angles of the triangle $abc$. But if $\delta '$, $\delta ''$, $\delta '''$ do not fall together in the same point within the triangle $\alpha \beta \gamma$, it is either possible to bring these points to coincide within the triangle by increasing some or all of the tensions $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$, or to effect the same result by diminishing some or all of these tensions. (This will easily appear when one of the points $\delta '$, $\delta ''$, $\delta '''$ falls within the triangle, if we let the two tensions which determine this point remain constant, and the third tension vary. When all the points $\delta '$, $\delta ''$, $\delta '''$ fall without the triangle $\alpha \beta \gamma$, we may suppose the greatest of the tensions $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$---the two greatest, when these are equal, and all three when they all are equal---to diminish until one of the points $\delta '$, $\delta ''$, $\delta '''$ is brought within the triangle $\alpha \beta \gamma$.) In the first case we may say that the tensions of the new surfaces are too small to be represented by the distances of an internal point from the vertices of the triangle representing the tensions of the original surfaces (or, for brevity, that they are too small to be represented as in figure~\Go{fig-g1-iii-fig15}{15}); in the second case we may say that they are too great to be thus represented. In the first case, the sum of the angles in each of the triangles $adb$, $bdc$, $cda$ is less than two right angles (compare figures~\Go{fig-g1-iii-fig14}{14} and \Go{fig-g1-iii-fig16}{16});
\Pg{g1-292}{292}in the second case, each pair of the triangles $\alpha \beta \delta'''$, $\beta \gamma \delta '$, $\gamma \alpha \delta ''$ will overlap, at least when the tensions $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$ are only a little too great to be represented as in figure~\Go{fig-g1-iii-fig15}{15}, and the sum of the angles of each of the triangles $adb$, $bdc$, $cda$ will be greater than two right angles.

Let us denote by $v_{A}$, $v_{B}$, $v_{C}$ the portions of $v_{D}$ which were originally occupied by the masses $A$, $B$, $C$, respectively, by $s_{DA}$, $s_{DB}$, $s_{DC}$, the areas of the surfaces specified per unit of length of the mass $D$, and by $s_{AB}$, $s_{BC}$, $s_{CA}$, the areas of the surfaces specified which were replaced by the mass $D$ per unit of its length. In numerical value, $v_{A}$, $v_{B}$, $v_{C}$ will be equal to the areas of the curvilinear triangles $bcd$, $cad$, $abd$; and $s_{DA}$, $s_{DB}$, $s_{DC}$, $s_{AB}$, $s_{BC}$, $s_{CA}$ to the lengths of the lines $bc$, $ca$, $ab$, $cd$, $ad$, $bd$. Also let
\[W_{S} = \sigma_{DA} s_{DA} + \sigma_{DB}s_{DB} + \sigma_{DC}s_{DC} - \sigma_{AB}s_{AB} - \sigma_{BC}s_{BC} - \sigma_{CA}s_{CA}, \tag*{\EqT{g1-e-3-626}(626)}\]
\begin{flalign*}&\text{and}&& W_{V} = p_{D}v_{D} - p_{A}v_{A} - p_{B}v_{B} - p_{C}v_{C}. &&\tag*{\EqT{g1-e-3-627}(627)}\end{flalign*}
The general condition of mechanical equilibrium for a system of homogeneous masses not influenced by gravity, when the exterior of the whole system is fixed, may be written
\[\textstyle \sum \displaystyle (\sigma \delta s) - \textstyle \sum \displaystyle (p \delta v) = 0. \tag*{\EqT{g1-e-3-628}(628)}\]
(See (\Go{g1-e-3-606}{606}).) If we apply this both to the original system consisting of the masses $A$, $B$, and $C$, and to the system modified by the introduction of the mass $D$, and take the difference of the results, supposing the deformation of the system to be the same in each case, we shall have
\[\begin{aligned}[b] & \sigma_{DA}\,\delta s_{DA} + \sigma_{DB}\,\delta s_{DB} + \sigma_{DC}\,\delta s_{DC} - \sigma_{AB}\,\delta s_{AB} - \sigma_{BC}\,\delta s_{BC} \\ & \qquad - \sigma_{CA}\,\delta s_{CA} - p_{D}\,\delta v_{D} + p_{A}\,\delta v_{A} + p_{B}\,\delta v_{B} + p_{C}\,\delta v_{C} = 0.\end{aligned} \tag*{\EqT{g1-e-3-629}(629)}\]
In view of this relation, if we differentiate (\Go{g1-e-3-626}{626}) and (\Go{g1-e-3-627}{627}) regarding all quantities except the pressures as variable, we obtain
\[dW_{S} - dW_{V} = s_{DA}d\sigma_{DA} + s_{DB}d\sigma_{DB} + s_{DC}d\sigma_{DC} - s_{AB}d\sigma_{AB} - s_{BC}d\sigma_{BC} - s_{CA}d\sigma_{CA}. \tag*{\EqT{g1-e-3-630}(630)}\]
Let us now suppose the system to vary in size, remaining always similar to itself in form, and that the tensions diminish in the same ratio as lines, while the pressures remain constant. Such changes will evidently not impair the equilibrium. Since all the quantities $s_{DA}$, $\sigma_{DA}$, $s_{DB}$, $\sigma_{DB}$, etc. vary in the same ratio,
\[s_{DA}d\sigma_{DA} = \tfrac{1}{2}d(\sigma_{DA}s_{DA}),\quad s_{DB}d\sigma_{DB} = \tfrac{1}{2}d(\sigma_{DB}s_{DB}),\ \quad \text{etc.} \tag*{\EqT{g1-e-3-631}(631)}\]
We have therefore by integration of (\Go{g1-e-3-630}{630})
\[W_{S} - W_{V} = \tfrac{1}{2}(\sigma_{DA}s_{DA} + \sigma_{DB}s_{DB} + \sigma_{DC}s_{DC} - \sigma_{AB}s_{AB} - \sigma_{BC}s_{BC} - \sigma_{CA}s_{CA}), \tag*{\EqT{g1-e-3-632}(632)}\]
whence, by (\Go{g1-e-3-626}{626}),
\[W_{S} = 2W_{V}. \tag*{\EqT{g1-e-3-633}(633)}\]

\Pg{g1-293}{293}The condition of stability for the system when the pressures and tensions are regarded as constant, and the position of the surfaces $\text{A-B, B-C, C-A}$ as fixed, is that $W_{S} - W_{V}$ shall be a minimum under the same conditions. (See (\Go{g1-e-3-549}{549}).) Now for any constant values of the tensions and of $p_{A}$, $p_{B}$, $p_{C}$, we may make $v_{D}$ so small that when it varies, the system remaining in equilibrium (which will in general require a variation of $p_{D}$), we may neglect the curvatures of the lines $da$, $db$, $dc$, and regard the figure $abcd$ as remaining similar to itself. For the \textit{total curvature} (i.e., the curvature measured in degrees) of each of the lines $ab$, $bc$, $ca$ may be regarded as constant, being equal to the constant difference of the sum of the angles of one of the curvilinear triangles $adb$, $bdc$, $cda$ and two right angles. Therefore, when $v_{D}$ is very small, and the system is so deformed that equilibrium would be preserved if $p_{D}$ had the proper variation, but this pressure as well as the others and all the tensions remain constant, $W_{S}$ will vary as the lines in the figure $abcd$, and $W_{V}$ as the square of these lines. Therefore, for such deformations,
\[W_{V} \propto W_{S}^2 .\]
This shows that the system cannot be stable for constant pressures and tensions when $v_{D}$ is small and $W_{V}$ is positive, since $W_{S} - W_{V}$ will not be a minimum. It also shows that the system is stable when $W_{V}$ is negative. For, to determine whether $W_{S} - W_{V}$ is a minimum for constant values of the pressures and tensions, it will evidently be sufficient to consider such varied forms of the system as give the least value to $W_{S} - W_{V}$ for any value of $v_{D}$ in connection with the constant pressures and tensions. And it may easily be shown that such forms of the system are those which would preserve equilibrium if $p_{D}$ had the proper value.

These results will enable us to determine the most important questions relating to the stability of a line along which three homogeneous fluids $A$, $B$, $C$ meet, with respect to the formation of a different fluid $D$. The components of $D$ must of course be such as are found in the surrounding bodies. We shall regard $p_{D}$ and $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$ as determined by that phase of $D$ which satisfies the conditions of equilibrium with the other bodies relating to temperature and the potentials. These quantities are therefore determinable, by means of the fundamental equations of the mass $D$ and of the surfaces $\text{D-A, D-B, D-C}$, from the temperature and potentials of the given system.

Let us first consider the case in which the tensions, thus determined, can be represented as in figure~\Go{fig-g1-iii-fig15}{15}, and $p_{D}$ has a value consistent with the equilibrium of a small mass such as we have been considering. It appears from the preceding discussion that
\Pg{g1-294}{294}when $v_{D}$ is sufficiently small the figure $abcd$ may be regarded as rectilinear, and that its angles are entirely determined by its tensions. Hence the ratios of $v_{A}$, $v_{B}$, $v_{C}$, $v_{D}$, for sufficiently small values of $v_{D}$, are determined by the tensions alone, and for convenience in calculating these ratios, we may suppose $p_{A}$, $p_{B}$, $p_{C}$ to be equal, which will make the figure $abcd$ absolutely rectilinear, and make $p_{D}$ equal to the other pressures, since it is supposed that this quantity has the value necessary for equilibrium. We may obtain a simple expression for the ratios of $v_{A}$, $v_{B}$, $v_{C}$, $v_{D}$ in terms of the tensions in the following manner. We shall write $[\text{DBC}]$, $[\text{DCA}]$, etc., to denote the areas of triangles having sides equal to the tensions of the surfaces between the masses specified.
\[\begin{array}{@{}LL@{}}v_{A}:v_{B} & ::\text{triangle}\,\,bdc : \text{triangle}\,\,adc \\\noalign{\vskip 2pt} & :: bc \sin bcd : ac \sin acd \\\noalign{\vskip 2pt} & :: \sin bac \sin bcd : \sin abc \sin acd \\\noalign{\vskip 2pt} & :: \sin \gamma \delta \beta \sin \delta \alpha \beta : \sin \gamma \delta \alpha \sin \delta\beta\alpha \\\noalign{\vskip 2pt} & :: \sin{\gamma \delta \beta}\,\,\delta \beta : \sin{\gamma \delta \alpha}\,\,\delta\alpha \\\noalign{\vskip 2pt} & :: \text{triangle}\,\,\gamma \delta \beta : \text{triangle}\,\,\gamma \delta \alpha \\\noalign{\vskip 2pt} & :: [\text{DBC}] : [\text{DCA}].\end{array}\]
Hence,
\[v_{A} : v_{B} : v_{C} : v_{D} :: [\text{DBC}] : [\text{DCA}] : [\text{DAB}] : [\text{ABC}], \tag*{\EqT{g1-e-3-634}(634)}\]
where
\[\tfrac{1}{4}\sqrt{}[(\sigma_{AB} + \sigma_{BC} + \sigma_{CA})(\sigma_{AB} + \sigma_{BC} - \sigma_{CA})(\sigma_{BC} + \sigma_{CA} - \sigma_{AB})(\sigma_{CA} + \sigma_{AB} - \sigma_{BC})]\]
may be written for $[\text{ABC}]$, and analogous expressions for the other symbols, the sign $\sqrt{}$ denoting the positive root of the necessarily positive expression which follows. This proportion will hold true in any case of equilibrium, when the tensions satisfy the condition mentioned and $v_{D}$ is sufficiently small. Now if $p_{A} = p_{B} = p_{C},$ $p_{D}$ will have the same value, and we shall have by (\Go{g1-e-3-627}{627}) $W_{V} = 0$, and by (\Go{g1-e-3-633}{633}) $W_{S} = 0$. But when $v_{D}$ is very small, the value of $W_{S}$ is entirely determined by the tensions and $v_{D}$. Therefore, whenever the tensions satisfy the condition supposed, and $v_{D}$ is very small (whether $p_{A}$, $p_{B}$, $p_{C}$ are equal or unequal),
\[0 = W_{S} = W_{V} = p_{D}v_{D} - p_{A}v_{A} - p_{B}v_{B} - p_{C}v_{C}, \tag*{\EqT{g1-e-3-635}(635)}\]
which with (\Go{g1-e-3-634}{634}) gives
\[p_{D} = \frac{[\text{DBC}]p_{A} + [\text{DCA}]p_{B} + [\text{DAB}]p_{C}}{[\text{DBC}] + [\text{DCA}] + [\text{DAB}]}. \tag*{\EqT{g1-e-3-636}(636)}\]
Since this is the only value of $p_{D}$ for which equilibrium is possible when the tensions satisfy the condition supposed and $v_{D}$ is small, it follows that when $p_{D}$ has a less value, the line where the fluids
\Pg{g1-295}{295}$A$, $B$, $C$ meet is stable with respect to the formation of the fluid $D$. When $p_{D}$ has a greater value, if such a line can exist at all, it must be at least practically unstable, i.e., if only a very small mass of the fluid $D$ should be formed it would tend to increase.

Let us next consider the case in which the tensions of the new surfaces are too small to be represented as in figure~\Go{fig-g1-iii-fig15}{15}. If the pressures and tensions are consistent with equilibrium for any very small value of $v_{D}$, the angles of each of the curvilinear triangles $adb$, $bdc$, $cda$ will be together less than two right angles, and the lines $ab$, $bc$, $ca$ will be convex toward the mass $D$. For given values of the pressures and tensions, it will be easy to determine the magnitude of $v_{D}$. For the tensions will give the total curvatures (in degrees) of the lines $ab$, $bc$, $ca$; and the pressures will give the radii of curvature. These lines are thus completely determined. In order that $v_{D}$ shall be very small it is evidently necessary that $p_{D}$ shall be less than the other pressures. Yet if the tensions of the new surfaces are only a very little too small to be represented as in figure~\Go{fig-g1-iii-fig15}{15}, $v_{D}$ may be quite small when the value of $p_{D}$ is only a little less than that given by equation (\Go{g1-e-3-636}{636}). In any case, when the tensions of the new surfaces are too small to be represented as in figure~\Go{fig-g1-iii-fig15}{15}, and $v_{D}$ is small, $W_{V}$ is negative, and the equilibrium of the mass $D$ is stable. Moreover, $W_{S} - W_{V}$, which represents the work necessary to form the mass $D$ with its surfaces in place of the other masses and surfaces, is negative.

With respect to the stability of a line in which the surfaces $\text{A-B, B-C, C-A}$ meet, when the tensions of the new surfaces are too small to be represented as in figure~\Go{fig-g1-iii-fig15}{15}, we first observe that when the pressures and tensions are such as to make $v_{D}$ moderately small but not so small as to be neglected (this will be when $p_{D}$ is somewhat smaller than the second member of (\Go{g1-e-3-636}{636}),---more or less smaller according as the tensions differ more or less from such as are represented in figure~\Go{fig-g1-iii-fig15}{15}), the equilibrium of such a line as that supposed (if it is capable of existing at all) is at least practically unstable. For greater values of $p_{D}$ (with the same values of the other pressures and the tensions) the same will be true. For somewhat smaller values of $p_{D}$, the mass of the phase $D$ which will be formed will be so small, that we may neglect this mass and regard the surfaces $\text{A-B, B-C, C-A}$ as meeting in a line in stable equilibrium. For still smaller values of $p_{D}$, we may likewise regard the surfaces $\text{A-B, B-C, C-A}$ as capable of meeting in stable equilibrium. It may be observed that when $v_{D}$, as determined by our equations, becomes quite insensible, the conception of a small mass $D$ having the properties deducible from our equations ceases to be accurate, since the matter in the vicinity of a line where these surfaces of discontinuity meet must be
\Pg{g1-296}{296}in a peculiar state of equilibrium not recognized by our equations.\footnote{See note on page~\Go{g1-288}{288}. We may here add that the linear tension there mentioned may have a negative value. This would be the case with respect to a line in which three surfaces of discontinuity are regarded as meeting, but where nevertheless there really exists in stable equilibrium a filament of different phase from the three surrounding masses. The value of the linear tension for the supposed line, would be nearly equal to the value of $W_{S} - W_{V}$ for the actually existing filament. (For the exact value of the linear tension it would be necessary to add the sum of the linear tensions of the three edges of the filament.) We may regard two soap-bubbles adhering together as an example of this case. The reader will easily convince himself that in an exact treatment of the equilibrium of such a double bubble we must recognize a certain negative tension in the line of intersection of the three surfaces of discontinuity.} But this cannot affect the validity of our conclusion with respect to the stability of the line in question.

The case remains to be considered in which the tensions of the new surfaces are too great to be represented as in figure~\Go{fig-g1-iii-fig15}{15}. Let us suppose that they are not very much too great to be thus represented. When the pressures are such as to make $v_{D}$ moderately small (in case of equilibrium) but not so small that the mass $D$ to which it relates ceases to have the properties of matter in mass (this will be when $p_{D}$ is somewhat greater than the second member of (\Go{g1-e-3-636}{636}),---more or less greater according as the tensions differ more or less from such as are represented in figure~\Go{fig-g1-iii-fig15}{15}), the line where the surfaces $\text{A-B, B-C, C-A}$ meet will be in stable equilibrium with respect to the formation of such a mass as we have considered, since $W_{S} - W_{V}$ will be positive. The same will be true for less values of $p_{D}$. For greater values of $p_{D}$, the value of $W_{S} - W_{V}$, which measures the stability with respect to the kind of change considered, diminishes. It does not vanish, according to our equations, for finite values of $p_{D}$. But these equations are not to be trusted beyond the limit at which the mass $D$ ceases to be of sensible magnitude.

But when the tensions are such as we now suppose, we must also consider the possible formation of a mass $D$ within a closed figure in which the surfaces $\text{D-A, D-B, D-C}$ meet together (with the surfaces $\text{A-B, B-C, C-A}$) in two opposite points. If such a figure is to be in equilibrium, the six tensions must be such as can be represented by the six distances of four points in space (see pages~\Go{g1-288}{288}, \Go{g1-289}{289}),---a condition which evidently agrees with the supposition which we have made. If we denote by $w_{V}$ the work gained in forming the mass $D$ (of such size and form as to be in equilibrium) in place of the other masses, and by $w_{S}$ the work expended in forming the new surfaces in place of the old, it may easily be shown by a method similar to that used on page~\Go{g1-292}{292} that $w_{S} = \tfrac{3}{2}w_{V}$. From this we obtain $w_{S} - w_{V} = \tfrac{1}{2}w_{V}$. This is evidently positive when $p_{D}$ is greater than the other pressures. But it diminishes with increase of $p_{D}$, as easily appears from the
\Pg{g1-297}{297}equivalent expression $\tfrac{1}{3}w_{S}$. Hence the line of intersection of the surfaces of discontinuity $\text{A-B, B-C, C-A}$ is stable for values of $p_{D}$ greater than the other pressures (and therefore for all values of $p_{D}$) so long as our method is to be regarded as accurate, which will be so long as the mass $D$ which would be in equilibrium has a sensible size.

In certain cases in which the tensions of the new surfaces are much too large to be represented as in figure~\Go{fig-g1-iii-fig15}{15}, the reasoning of the two last paragraphs will cease to be applicable. These are cases in which the six tensions cannot be represented by the sides of a tetrahedron. It is not necessary to discuss these cases, which are distinguished by the different shape which the mass $D$ would take if it should be formed, since it is evident that they can constitute no exception to the results which we have obtained. For an increase of the values of $\sigma_{DA}$, $\sigma_{DB}$, $\sigma_{DC}$ cannot favor the formation of $D$, and hence cannot impair the stability of the line considered, as deduced from our equations. Nor can an increase of these tensions essentially affect the fact that the stability thus demonstrated may fail to be realized when $p_{D}$ is considerably greater than the other pressures, since the \textit{a priori} demonstration of the stability of any one of the surfaces $\text{A-B, B-C, C-A}$, taken singly, is subject to the limitation mentioned. (See pages~\Go{g1-261}{261}, \Go{g1-262}{262}.)

\SubsH{g1-3-s45}{\textit{The Condition of Stability for Fluids relating to the Formation of a New Phase at a Point where the Vertices of Four Different Masses meet.}}

Let four different fluid masses $A$, $B$, $C$, $D$ meet about a point, so as to form the six surfaces of discontinuity $\text{A-B, B-C, C-A, D-A, D-B, D-C}$, which meet in the four lines $\text{A-B-C, B-C-D, C-D-A, D-A-B}$, these lines meeting in the vertical point. Let us suppose the system stable in other respects, and consider the conditions of stability for the vertical point with respect to the possible formation of a different fluid mass $E$.

If the system can be in equilibrium when the vertical point has been replaced by a mass $E$ against which the four masses $A$, $B$, $C$, $D$ abut, being truncated at their vertices, it is evident that $E$ will have four vertices, at each of which six surfaces of discontinuity meet. (Thus at one vertex there will be the surfaces formed by $A$, $B$, $C$, and $E$.) The tensions of each set of six surfaces (like those of the six surfaces formed by $A$, $B$, $C$, and $D$) must therefore be such that they can be represented by the six edges of a tetrahedron. When the tensions do not satisfy these relations, there will be no particular condition of stability for the point about which $A$, $B$, $C$, and $D$ meet, since if a mass $E$ should be formed, it would distribute itself along some of the lines or surfaces which meet at the vertical point, and it
\Pg{g1-298}{298}is therefore sufficient to consider the stability of these lines and surfaces. We shall suppose that the relations mentioned are satisfied.

If we denote by $W_{V}$ the work gained in forming the mass $E$ (of such size and form as to be in equilibrium) in place of the portions of the other masses which are suppressed, and by $W_{S}$ the work expended in forming the new surfaces in place of the old, it may easily be shown by a method similar to that used on page~\Go{g1-292}{292} that
\[W_{S} = \tfrac{3}{2}W_{V}, \tag*{\EqT{g1-e-3-637}(637)}\]
\begin{flalign*}&\text{whence}&& W_{S} - W_{V} = \tfrac{1}{2}W_{V}; &&\tag*{\EqT{g1-e-3-638}(638)}\end{flalign*}
also, that when the volume $E$ is small, the equilibrium of $E$ will be stable or unstable according as $W_{S}$ and $W_{V}$ are negative or positive.

A critical relation for the tensions is that which makes equilibrium possible for the system of the five masses $A$, $B$, $C$, $D$, $E$, when all the surfaces are plane. The ten tensions may then be represented in magnitude and direction by the ten distances of five points in space $\alpha$, $\beta$, $\gamma$, $\delta$, $\epsilon$, viz., the tension of $\text{A-B}$ and the direction of its normal by the line $\alpha \beta$, etc. The point $\epsilon$ will lie within the tetrahedron formed by the other points. If we write $v_{E}$ for the volume of $E$, and $v_{A}$, $v_{B}$, $v_{C}$, $v_{D}$ for the volumes of the parts of the other masses which are suppressed to make room for $E$, we have evidently
\[W_{V} = p_{E}v_{E} - p_{A}v_{A} - p_{B}v_{B} - p_{C}v_{C} - p_{D}v_{D}. \tag*{\EqT{g1-e-3-639}(639)}\]
Hence, when all the surfaces are plane, $W_{V} = 0$, and $W_{S} = 0$. Now equilibrium is always possible for a given small value of $v_{E}$ with any given values of the tensions and of $p_{A}$, $p_{B}$, $p_{C}$, $p_{D}$. When the tensions satisfy the critical relation, $W_{S} = 0$, if $p_{A} = p_{B} = p_{C} = p_{D}$. But when $v_{E}$ is small and constant, the value of $W_{S}$ must be independent of $p_{A}$, $p_{B}$, $p_{C}$, $p_{D}$, since the angles of the surfaces are determined by the tensions and their curvatures may be neglected. Hence, $W_{S} = 0$, and $W_{V} = 0$, when the critical relation is satisfied and $v_{E}$ small. This gives
\[p_{E} = \frac{v_{A}p_{A} + v_{B}p_{B} + v_{C}p_{C} + v_{D}p_{D}}{v_{E}}. \tag*{\EqT{g1-e-3-640}(640)}\]
In calculating the ratios of $v_{A}$, $v_{B}$, $v_{C}$, $v_{D}$, $v_{E}$, we may suppose all the surfaces to be plane. Then $E$ will have the form of a tetrahedron, the vertices of which may be called $\text{a, b, c, d}$ (each vertex being named after the mass which is not found there), and $v_{A}$, $v_{B}$, $v_{C}$, $v_{D}$ will be the volumes of the tetrahedra into which it may be divided by planes passing through its edges and an interior point $\text{e}$. The volumes of these tetrahedra are proportional to those of the five tetrahedra of the figure $\alpha\beta\gamma\delta\epsilon$, as will easily appear if we recollect that the line $\text{ab}$ is common to the surfaces $\text{C-D, D-E, E-C}$, and therefore perpendicular to the surface common to the lines $\gamma\delta$, $\delta\epsilon$, $\epsilon\gamma$, i.e. to the surface $\gamma\delta\epsilon$, and so in other cases (it will be observed that $\gamma$, $\delta$, and $\epsilon$ are the letters which do not correspond to $\text{a}$ or $\text{b}$); also
\Pg{g1-299}{299}that the surface $\text{abc}$ is the surface $\text{D-E}$ and therefore perpendicular to $\delta\epsilon$, etc. Let $\text{tetr abcd}$, $\text{trian abc}$, etc. denote the volume of the tetrahedron or the area of the triangle specified, $\sin{(\text{ab, bc})}$, $\sin{(\text{abc, dbc})}$, $\sin{(\text{abc, ad})}$, etc. the sines of the angles made by the lines and surfaces specified, and $[\text{BCDE}]$, $[\text{CDEA}]$, etc. the volumes of tetrahedra having edges equal to the tensions of the surfaces between the masses specified. Then, since we may express the volume of a tetrahedron either by $\tfrac{1}{3}$ of the product of one side, an edge leading to the opposite vertex, and the sine of the angle which these make, or by $\tfrac{2}{3}$ of the product of two sides divided by the common edge and multiplied by the sine of the included angle,
\[\begin{array}{@{}LL@{}}v_{A} : v_{B} & :: \text{tetr bcde} : \text{tetr acde} \\\noalign{\vskip 6pt} & ::\text{bc}\,\,\sin {(\text{bc, cde})} : \text{ac}\,\,\sin {(\text{ac, cde})} \\\noalign{\vskip 6pt} & :: \sin {(\text{ba, ac})} \sin {(\text{bc, cde})} : \sin {(\text{ab, bc})} \sin {(\text{ac, cde})} \\\noalign{\vskip 6pt} & :: \sin {(\gamma\delta\epsilon,\,\beta\delta\epsilon)} \sin {(\alpha\delta\epsilon,\,\alpha\beta)} : \,\sin {(\gamma\delta\epsilon,\,\alpha\delta\epsilon)}\,\sin{(\beta\delta\epsilon,\,\alpha\beta)} \\\noalign{\vskip 6pt} & :: \frac{\text{tetr }\gamma\beta\delta\epsilon\,\text{tetr }\beta\alpha\delta\epsilon}{\text{trian }\beta\delta\epsilon\,\text{trian }\alpha\delta\epsilon}\,\,:\,\,\frac{\text{tetr }\gamma\alpha\delta\epsilon\,\text{tetr }\alpha\beta\delta\epsilon}{\text{trian }\alpha\delta\epsilon\,\text{trian }\beta\delta\epsilon} \\\noalign{\vskip 6pt} & :: \text{tetr }\gamma\beta\delta\epsilon\,\,:\,\,\text{tetr }\gamma\alpha\delta\epsilon \\\noalign{\vskip 6pt} & :: [\text{BCDE}]\,\,:\,\,[\text{CDEA}].\end{array}\]
Hence,
\[v_{A} : v_{B} : v_{C} : v_{D} :: [\text{BCDE}] : [\text{CDEA}] : [\text{DEAB}] : [\text{EABC}], \tag*{\EqT{g1-e-3-641}(641)}\]
and (\Go{g1-e-3-640}{640}) may be written
\[p_{E} = \frac{[\text{BCDE}]p_{A} + [\text{CDEA}]p_{B} + [\text{DEAB}]p_{C} + [\text{EABC}]p_{D}}{[\text{BCDE}] + [\text{CDEA}] + [\text{DEAB}] + [\text{EABC}]}. \tag*{\EqT{g1-e-3-642}(642)}\]
If the value of $p_{E}$ is less than this, when the tensions satisfy the critical relation, the point where vertices of the masses $A$, $B$, $C$, $D$ meet is stable with respect to the formation of any mass of the nature of $E$. But if the value of $p_{E}$ is greater, either the masses $A$, $B$, $C$, $D$ cannot meet at a point in equilibrium, or the equilibrium will be at least practically unstable.

When the tensions of the new surfaces are too small to satisfy the critical relation with the other tensions, these surfaces will be convex toward $E$; when their tensions are too great for that relation, the surfaces will be concave toward $E$. In the first case, $W_{V}$ is negative, and the equilibrium of the five masses $A$, $B$, $C$, $D$, $E$ is stable, but the equilibrium of the four masses $A$, $B$, $C$, $D$ meeting at a point is impossible or at least practically unstable. This is subject to the limitation that when $p_{E}$ is sufficiently small the mass $E$ which will form will be so small that it may be neglected. This will only be the case when $p_{E}$ is smaller---in general considerably smaller---than the second member of (\Go{g1-e-3-642}{642}). In the second case, the equilibrium of the five masses $A$, $B$, $C$, $D$, $E$ will be unstable, but the equilibrium
\Pg{g1-300}{300}of the four masses $A$, $B$, $C$, $D$ will be stable unless $v_{E}$ (calculated for the case of the five masses) is of insensible magnitude. This will only be the case when $p_{E}$ is greater---in general considerably greater---than the second member of (\Go{g1-e-3-642}{642}).

\SubsH{g1-3-s46}{\textit{Liquid Films.}}

When a fluid exists in the form of a thin film between other fluids, the great inequality of its extension in different directions will give rise to certain peculiar properties, even when its thickness is sufficient for its interior to have the properties of matter in mass. The frequent occurrence of such films, and the remarkable properties which they exhibit, entitle them to particular consideration. To fix our ideas, we shall suppose that the film is liquid and that the contiguous fluids are gaseous. The reader will observe our results are not dependent, so far as their general character is concerned, upon this supposition.

Let us imagine the film to be divided by surfaces perpendicular to its sides into small portions of which all the dimensions are of the same order of magnitude as the thickness of the film,---such portions to be called \textit{elements of the film},---it is evident that far less time will in general be required for the attainment of approximate equilibrium between the different parts of any such element and the other fluids which are immediately contiguous, than for the attainment of equilibrium between all the different elements of the film. There will accordingly be a time, commencing shortly after the formation of the film, in which its separate elements may be regarded as satisfying the conditions of internal equilibrium, and of equilibrium with the contiguous gases, while they may not satisfy all the conditions of equilibrium with each other. It is when the changes due to this want of complete equilibrium take place so slowly that the film appears to be at rest, except so far as it accommodates itself to any change in the external conditions to which it is subjected, that the characteristic properties of the film are most striking and most sharply defined.

Let us therefore consider the properties which will belong to a film sufficiently thick for its interior to have the properties of matter in mass, in virtue of the approximate equilibrium of all its elements taken separately, when the matter contained in each element is regarded as invariable, with the exception of certain substances which are components of the contiguous gas-masses and have their potentials thereby determined. The occurrence of a film which precisely satisfies these conditions may be exceptional, but the discussion of this somewhat ideal case will enable us to understand the principal laws which determine the behavior of liquid films in general.

\Pg{g1-301}{301}Let us first consider the properties which will belong to each element of the film under the conditions mentioned. Let us suppose the element extended, while the temperature and the potentials which are determined by the contiguous gas-masses are unchanged. If the film has no components except those of which the potentials are maintained constant, there will be no variation of tension in its surfaces. The same will be true when the film has only one component of which the potential is not maintained constant, provided that this is a component of the interior of the film and not of its surface alone. If we regard the thickness of the film as determined by \textit{dividing surfaces} which make the surface-density of this component vanish, the thickness will vary inversely as the area of the element of the film, but no change will be produced in the nature or the tension of its surfaces. If, however, the single component of which the potential is not maintained constant is confined to the surfaces of the film, an extension of the element will generally produce a decrease in the potential of this component, and an increase of tension. This will certainly be true in those cases in which the component shows a tendency to distribute itself with a uniform superficial density.

When the film has two or more components of which the potentials are not maintained constant by the contiguous gas-masses, they will not in general exist in the same proportion in the interior of the film as on its surfaces, but those components which diminish the tensions will be found in greater proportion on the surfaces. When the film is extended, there will therefore not be enough of these substances to keep up the same volume- and surface-densities as before, and the deficiency will cause a certain increase of tension. The value of the \textit{elasticity of the film} (i.e., the infinitesimal increase of the united tensions of its surfaces divided by the infinitesimal increase of area in a unit of surface) may be calculated from the quantities which specify the nature of the film, when the fundamental equations of the interior mass, of the contiguous gas-masses, and of the two surfaces of discontinuity are known. We may illustrate this by a simple example.

Let us suppose that the two surfaces of a plane film are entirely alike, that the contiguous gas-masses are identical in phase, and that they determine the potentials of all the components of the film except two. Let us call these components $S_{1}$ and $S_{2}$, the latter denoting that which occurs in greater proportion on the surface than in the interior of the film. Let us denote by $\gamma_{1}$ and $\gamma_{2}$ the densities of these components in the interior of the film, by $\lambda$ the thickness of the film determined by such dividing surfaces as make the surface-density of $S_{1}$ vanish (see page~\Go{g1-234}{234}), by $\Gamma_{2(1)}$ the surface-density of the other component as determined by the same
\Pg{g1-302}{302}surfaces, by $\sigma$ and $s$ the tension and area of one of these surfaces, and by $E$ the elasticity of the film when extended under the supposition that the total quantities of $S_{1}$ and $S_{2}$ in the part of the film extended are invariable, as also the temperature and the potentials of the other components. From the definition of $E$ we have
\[2d\sigma = E\frac{ds}{s}, \tag*{\EqT{g1-e-3-643}(643)}\]
and from the conditions of the extension of the film
\[\frac{ds}{s} = -\frac{d(\lambda \gamma_{1})}{\lambda \gamma_{1}} = -\frac{d(\lambda \gamma_{2} + 2\Gamma_{2(1)})}{\lambda \gamma_{2} + 2\Gamma_{2(1)}}. \tag*{\EqT{g1-e-3-644}(644)}\]
Hence we obtain
\[\begin{aligned} \lambda \gamma_{1}\frac{ds}{s} & = -\gamma_{1} d\lambda - \lambda d\gamma_{1}, \\ (\lambda \gamma_{2} + 2\Gamma_{2(1)})\frac{ds}{s} & = -\gamma_{2}d\lambda - \lambda d\gamma_{2} - 2d\Gamma_{2(1)}\end{aligned}\]
; and eliminating $d\lambda$,
\[2\gamma_{1}\Gamma_{2(1)}\frac{ds}{s} = -\lambda \gamma_{1} d\gamma_{2} + \lambda \gamma_{2} d\gamma_{1} - 2\gamma_{1}d\Gamma_{2(1)}. \tag*{\EqT{g1-e-3-645}(645)}\]
\begin{flalign*}&\text{If we set}&& r = \frac{\gamma_{2}}{\gamma_{1}}, &&\tag*{\EqT{g1-e-3-646}(646)}\end{flalign*}
\begin{flalign*}&\text{we have}&& dr = \frac{\gamma_{1}d\gamma_{2} - \gamma_{2} d\gamma_{1}}{\gamma_{1}^2}, &&\tag*{\EqT{g1-e-3-647}(647)}\end{flalign*}
\begin{flalign*}&\text{and}&& 2\Gamma_{2(1)}\frac{ds}{s} = -\lambda \gamma_{1}dr - 2d\Gamma_{2(1)}. &&\tag*{\EqT{g1-e-3-648}(648)}\end{flalign*}
With this equation we may eliminate $ds$ from (\Go{g1-e-3-643}{643}). We may also eliminate $d\sigma$ by the necessary relation (see (\Go{g1-e-3-514}{514}))
\[d\sigma = -\Gamma_{2(1)}d\mu_{2}.\]
This will give
\[4\Gamma_{2(1)}^2 d\mu_{2} = E(\lambda \gamma_{1}dr + 2d\Gamma_{2(1)}), \tag*{\EqT{g1-e-3-649}(649)}\]
or
\[\frac{4\Gamma_{2(1)}^2}{E} = \lambda \gamma_{1} \frac{dr}{d\mu_{2}} + 2\frac{d\Gamma_{2(1)}}{d\mu_{2}}, \tag*{\EqT{g1-e-3-650}(650)}\]
where the differential coefficients are to be determined on the conditions that the temperature and all the potentials except $\mu_{1}$ and $\mu_{2}$ are constant, and that the pressure in the interior of the film shall remain equal to that in the contiguous gas-masses. The latter condition may be expressed by the equation
\[(\gamma_{1} - \gamma_{1}') d\mu_{1} + (\gamma_{2} - \gamma_{2}') d\mu_{2} = 0, \tag*{\EqT{g1-e-3-651}(651)}\]
in which $\gamma_{1}'$ and $\gamma_{2}'$ denote the densities of $S_{1}$ and $S_{2}$ in the contiguous gas-masses. (See (\Go{g1-e-3-98}{98}).) When the tension of the surfaces of the film and the pressures in its interior and in the contiguous
\Pg{g1-303}{303}gas-masses are known in terms of the temperature and potentials, equation (\Go{g1-e-3-650}{650}) will give the value of $E$ in terms of the same variables together with $\lambda$.

If we write $G_{1}$ and $G_{2}$ for the total quantities of $S_{1}$ and $S_{2}$ per unit of area of the film, we have
\[G_{1} = \lambda \gamma_{1}, \tag*{\EqT{g1-e-3-652}(652)}\]
\[G_{2} = \lambda \gamma_{2} + 2\Gamma_{2(1)}. \tag*{\EqT{g1-e-3-653}(653)}\]
Therefore,
\[G_{2} = G_{1}r + 2\Gamma_{2(1)},\]
\[\left( \frac{dG_{2}}{d\mu_{2}} \right)_{G_{1}} = \lambda \gamma_{1} \frac{dr}{d\mu_{2}} + 2\frac{d\Gamma_{2(1)}}{d\mu_{2}}, \tag*{\EqT{g1-e-3-654}(654)}\]
where the differential coefficients in the second member are to be determined as in (\Go{g1-e-3-650}{650}), and that in the first member with the additional condition that $G_{1}$ is constant. Therefore,
\[\frac{4\Gamma_{2(1)}^2}{E} = \left( \frac{dG_{2}}{d\mu_{2}} \right)_{G_{1}},\]
and
\[E = 4\Gamma_{2(1)}^2 \left( \frac{d\mu_{2}}{dG_{2}} \right)_{G_{1}}, \tag*{\EqT{g1-e-3-655}(655)}\]
the last differential coefficient being determined by the same conditions as that in the preceding equation. It will be observed that the value of $E$ will be positive in any ordinary case.

These equations give the elasticity of any element of the film when the temperature and the potentials for the substances which are found in the contiguous gas-masses are regarded as constant, and the potentials for the other components, $\mu_{1}$ and $\mu_{2}$, have had time to equalize themselves throughout the element considered. The increase of tension immediately after a rapid extension will be greater than that given by these equations.

The existence of this elasticity, which has thus been established from \textit{a priori} considerations, is clearly indicated by the phenomena which liquid films present. Yet it is not to be demonstrated simply by comparing the tensions of films of different thickness, even when they are made from the same liquid, for difference of thickness does not necessarily involve any difference of tension. When the phases within the films as well as without are the same, and the surfaces of the films are also the same, there will be no difference of tension. Nor will the tension of the same film be altered, if a part of the interior drains away in the course of time, without affecting the surfaces. In case the thickness of the film is reduced by evaporation, the tension may be either increased or diminished. (The evaporation of the substance $S_{1}$, in the case we have just considered, would diminish the tension.) Yet it may easily be shown that
\Pg{g1-304}{304}extension increases the tension of a film and contraction diminishes it. When a plane film is held vertically, the tension of the upper portions must evidently be greater than that of the lower. The tensions in every part of the film may be reduced to equality by turning it into a horizontal position. By restoring the original position we may restore the original tensions, or nearly so. It is evident that the same element of the film is capable of supporting very unequal tensions. Nor can this be always attributed to viscosity of the film. For in many cases, if we hold the film nearly horizontal, and elevate first one side and then another, the lighter portions of the film will dart from one side to the other, so as to show a very striking mobility in the film. The differences of tension which cause these rapid movements are only a very small fraction of the difference of tension in the upper and lower portions of the film when held vertically.

If we account for the power of an element of the film to support an increase of tension by viscosity, it will be necessary to suppose that the viscosity offers a resistance to a deformation of the film in which its surface is enlarged and its thickness diminished, which is enormously great in comparison with the resistance to a deformation in which the film is extended in the direction of one tangent and contracted in the direction of another, while its thickness and the areas of its surfaces remain constant. This is not to be readily admitted as a physical explanation, although to a certain extent the phenomena resemble those which would be caused by such a singular viscosity. (See page~\Go{g1-274}{274}.) The only natural explanation of the phenomena is that the extension of an element of the film, which is the immediate result of an increase of external force applied to its perimeter, causes an increase of its tension, by which it is brought into true equilibrium with the external forces.

The phenomena to which we have referred are such as are apparent to a very cursory observation. In the following experiment, which is described by M. Plateau,\footnote{\textit{Statique expérimentale et théorique des liquides soumis aux seules forces moléculaires}, vol.~i, p.~294.} an increased tension is manifested in a film while contracting after a previous extension. The warmth of a finger brought near to a bubble of soap-water with glycerine, which is thin enough to show colors, causes a spot to appear indicating a diminution of thickness. When the finger is removed, the spot returns to its original color. This indicates a contraction, which would be resisted by any viscosity of the film, and can only be due to an excess of tension in the portion stretched, on the return of its original temperature.

We have so far supposed that the film is thick enough for its
\Pg{g1-305}{305}interior to have the properties of matter in mass. Its properties are then entirely determined by those of the three phases and the two surfaces of discontinuity. From these we can also determine, in part at least, the properties of a film at the limit at which the interior ceases to have the properties of matter in mass. The elasticity of the film, which increases with its thinness, cannot of course vanish at that limit, so that the film cannot become unstable with respect to extension and contraction of its elements immediately after passing that limit.

Yet a certain kind of instability will probably arise, which we may here notice, although it relates to changes in which the condition of the invariability of the quantities of certain components in an element of the film is not satisfied. With respect to variations in the distribution of its components, a film will in general be stable, when its interior has the properties of matter in mass, with the single exception of variations affecting its thickness without any change of phase or of the nature of the surfaces. With respect to this kind of change, which may be brought about by a current in the interior of the film, the equilibrium is neutral. But when the interior ceases to have the properties of matter in mass, it is to be supposed that the equilibrium will generally become unstable in this respect. For it is not likely that the neutral equilibrium will be unaffected by such a change of circumstances, and since the film certainly becomes unstable when it is sufficiently reduced in thickness, it is most natural to suppose that the first effect of diminishing the thickness will be in the direction of instability rather than in that of stability. (We are here considering liquid films between gaseous masses. In certain other cases, the opposite supposition might be more natural, as in respect to a film of water between mercury and air, which would certainly become stable when sufficiently reduced in thickness.)

Let us now return to our former suppositions---that the film is thick enough for the interior to have the properties of matter in mass, and that the matter in each element is invariable, except with respect to those substances which have their potentials determined by the contiguous gas-masses---and consider what conditions are necessary for equilibrium in such a case.

In consequence of the supposed equilibrium of its several elements, such a film may be treated as a simple surface of discontinuity between the contiguous gas-masses (which may be similar or different), whenever its radius of curvature is very large in comparison with its thickness,---a condition which we shall always suppose to be fulfilled. With respect to the film considered in this light, the mechanical conditions of equilibrium will always be satisfied, or very nearly so, as soon as a state of approximate rest is attained, except in those
\Pg{g1-306}{306}cases in which the film exhibits a decided viscosity. That is, the relations (\Go{g1-e-3-613}{613}), (\Go{g1-e-3-614}{614}), (\Go{g1-e-3-615}{615}) will hold true, when by $\sigma$ we understand the tension of the film regarded as a simple surface of discontinuity (this is equivalent to the sum of the tensions of the two surfaces of the film), and by $\Gamma$ its mass per unit of area diminished by the mass of gas which would occupy the same space if the film should be suppressed and the gases should meet at its surface of tension. This \textit{surface of tension of the film} will evidently divide the distance between the surfaces of tension for the two surfaces of the film taken separately, in the inverse ratio of their tensions. For practical purposes, we may regard $\Gamma$ simply as the mass of the film per unit of area. It will be observed that the terms containing $\Gamma$ in (\Go{g1-e-3-613}{613}) and (\Go{g1-e-3-614}{614}) are not to be neglected in our present application of these equations.

But the mechanical conditions of equilibrium for the film regarded as an approximately homogeneous mass in the form of a thin sheet bounded by two surfaces of discontinuity are not necessarily satisfied when the film is in a state of apparent rest. In fact, these conditions cannot be satisfied (in any place where the force of gravity has an appreciable intensity) unless the film is horizontal. For the pressure in the interior of the film cannot satisfy simultaneously condition (\Go{g1-e-3-612}{612}), which requires it to vary rapidly with the height $z$, and condition (\Go{g1-e-3-613}{613}) applied separately to the different surfaces, which makes it a certain mean between the pressures in the adjacent gas-masses. Nor can these conditions be deduced from the general condition of mechanical equilibrium (\Go{g1-e-3-606}{606}) or (\Go{g1-e-3-611}{611}), without supposing that the interior of the film is free to move independently of the surfaces, which is contrary to what we have supposed.

Moreover, the potentials of the various components of the film will not in general satisfy conditions (\Go{g1-e-3-617}{617}), and cannot (when the temperature is uniform) unless the film is horizontal. For if these conditions were satisfied, equation (\Go{g1-e-3-612}{612}) would follow as a consequence. (See page~\Go{g1-283}{283}.)

We may here remark that such a film as we are considering cannot form any exception to the principle indicated on page~\Go{g1-284}{284},---that when a surface of discontinuity which satisfies the conditions of mechanical equilibrium has only one component which is not found in the contiguous masses, and these masses satisfy all the conditions of equilibrium, the potential for the component mentioned must satisfy the law expressed in (\Go{g1-e-3-617}{617}), as a consequence of the condition of mechanical equilibrium (\Go{g1-e-3-614}{614}). Therefore, as we have just seen that it is impossible that all the potentials in a liquid film which is not horizontal should conform to (\Go{g1-e-3-617}{617}) when the temperature is uniform, it follows that if a liquid film exhibits any persistence which is
\Pg{g1-307}{307}not due to viscosity, or to a horizontal position, or to differences of temperature, it must have more than one component of which the potential is not determined by the contiguous gas-masses in accordance with (\Go{g1-e-3-617}{617}).

The difficulties of the quantitative experimental verification of the properties which have been described would be very great, even in cases in which the conditions we have imagined were entirely fulfilled. Yet the general effect of any divergence from these conditions will be easily perceived, and when allowance is made for such divergence, the general behavior of liquid films will be seen to agree with the requirements of theory.

The formation of a liquid film takes place most symmetrically when a bubble of air rises to the top of a mass of the liquid. The motion of the liquid, as it is displaced by the bubble, is evidently such as to stretch the two surfaces in which the liquid meets the air, where these surfaces approach one another. This will cause an increase of tension, which will tend to restrain the extension of the surfaces. The extent to which this effect is produced will vary with the nature of the liquid. Let us suppose that the case is one in which the liquid contains one or more components which, although constituting but a very small part of its mass, greatly reduce its tension. Such components will exist in excess on the surfaces of the liquid. In this case the restraint upon the extension of the surfaces will be considerable, and as the bubble of air rises above the general level of the liquid, the motion of the latter will consist largely of a running out from between the two surfaces. But this running out of the liquid will be greatly retarded by its viscosity as soon as it is reduced to the thickness of a film, and the effect of the extension of the surfaces in increasing their tension will become greater and more permanent as the quantity of liquid diminishes which is available for supplying the substances which go to form the increased surfaces.

We may form a rough estimate of the amount of motion which is possible for the interior of a liquid film, relatively to its exterior, by calculating the descent of water between parallel vertical planes at which the motion of the water is reduced to zero. If we use the coefficient of viscosity as determined by Helmholtz and Piotrowski,\footnote{\textit{Sitzungsberichte der Wiener Akademie} (\textit{mathemat.-naturwiss. Classe}), B. xl, S. 607. The calculation of formula (\Go{g1-e-3-656}{656}) and that of the factor ($\tfrac{8}{3}$) applied to the formula of Poiseuille, to adapt it to a current between plane surfaces, have been made by means of the general equations of the motion of a viscous liquid as given in the memoir referred to.} we obtain
\[V = 581 D^2, \tag*{\EqT{g1-e-3-656}(656)}\]
where $V$ denotes the mean velocity of the water (i.e., that velocity
\Pg{g1-308}{308}which, if it were uniform throughout the whole space between the fixed planes, would give the same discharge of water as the actual variable velocity) expressed in millimeters per second, and $D$ denotes the distance in millimeters between the fixed planes, which is supposed to be very small in proportion to their other dimensions. This is for the temperature of 24.5$^\circ$ C. For the same temperature, the experiments of Poiseuille\footnote{\textit{Ibid.}, p.~653; or \textit{Mémoires des Savants Étrangers,} vol.~ix, p.~532.} give
\[V = 337 D^2\]
for the descent of water in long capillary tubes, which is equivalent to
\[V = 899 D^2 \tag*{\EqT{g1-e-3-657}(657)}\]
for descent between parallel planes. The numerical coefficient in this equation differs considerably from that in (\Go{g1-e-3-656}{656}), which is derived from experiments of an entirely different nature, but we may at least conclude that in a film of a liquid which has a viscosity and specific gravity not very different from those of water at the temperature mentioned the mean velocity of the interior relatively to the surfaces will not probably exceed $1000 D^2$. This is a velocity of .1\textsuperscript{mm} per second for a thickness of .01\textsuperscript{mm}, .06\textsuperscript{mm} per \textit{minute} for a thickness of .001 (which corresponds to the red of the fifth order in a film of water), and .036\textsuperscript{mm} per \textit{hour} for a thickness of .0001\textsuperscript{mm} (which corresponds to the white of the first order). Such an internal current is evidently consistent with great persistence of the film, especially in those cases in which the film can exist in a state of the greatest tenuity. On the other hand, the above equations give so large a value of $V$ for thicknesses of 1\textsuperscript{mm} or .1\textsuperscript{mm}, that the film can evidently be formed without carrying up any great weight of liquid, and any such thicknesses as these can have only a momentary existence.

A little consideration will show that the phenomenon is essentially of the same nature when films are formed in any other way, as by dipping a ring or the mouth of a cup in the liquid and then withdrawing it. When the film is formed in the mouth of a pipe, it may sometimes be extended so as to form a large bubble. Since the elasticity (i.e., the increase of the tension with extension) is greater in the thinner parts, the thicker parts will be most extended, and the effect of this process (so far as it is not modified by gravity) will be to diminish the ratio of the greatest to the least thickness of the film. During this extension, as well as at other times, the increased elasticity due to imperfect communication of heat, etc., will serve to protect the bubble from fracture by shocks received from the air or the pipe. If the bubble is now laid upon a suitable support, the condition (\Go{g1-e-3-613}{613}) will be realized almost instantly. The bubble will
\Pg{g1-309}{309}then tend toward conformity with condition (\Go{g1-e-3-614}{614}), the lighter portions rising to the top, more or less slowly, according to the viscosity of the film. The resulting difference of thickness between the upper and the lower parts of the bubble is due partly to the greater tension to which the upper parts are subject, and partly to a difference in the matter of which they are composed. When the film has only two components of which the potentials are not determined by the contiguous atmosphere, the laws which govern the arrangement of the elements of the film may be very simply expressed. If we call these components $S_{1}$ and $S_{2}$, the latter denoting (as on page~\Go{g1-301}{301}) that which exists in excess at the surface, one element of the film will tend toward the same level with another, or a higher, or a lower level, according as the quantity of $S_{2}$ bears the same ratio to the quantity of $S_{1}$ in the first element as in the second, or a greater, or a less ratio.

When a film, however formed, satisfies both the conditions (\Go{g1-e-3-613}{613}) and (\Go{g1-e-3-614}{614}), its thickness being sufficient for its interior to have the properties of matter in mass, the interior will still be subject to the slow current which we have already described, if it is truly fluid, however great its viscosity may be. It seems probable, however, that this process is often totally arrested by a certain gelatinous consistency of the mass in question, in virtue of which, although practically fluid in its behavior with reference to ordinary stresses, it may have the properties of a solid with respect to such very small stresses as those which are caused by gravity in the interior of a very thin film which satisfies the conditions (\Go{g1-e-3-613}{613}) and (\Go{g1-e-3-614}{614}).

However this may be, there is another cause which is often more potent in producing changes in a film, when the conditions just mentioned are approximately satisfied, than the action of gravity on its interior. This will be seen if we turn our attention to the edge where the film is terminated. At such an edge we generally find a liquid mass, continuous in phase with the interior of the film, which is bounded by concave surfaces, and in which the pressure is therefore less than in the interior of the film. This liquid mass therefore exerts a strong suction upon the interior of the film, by which its thickness is rapidly reduced. This effect is best seen when a film which has been formed in a ring is held in a vertical position. Unless the film is very viscous, its diminished thickness near the edge causes a rapid upward current on each side, while the central portion slowly descends. Also at the bottom of the film, where the edge is nearly horizontal, portions which have become thinned escape from their position of unstable equilibrium beneath heavier portions, and pass upwards, traversing the central portion of the film until they find a position of stable equilibrium. By these processes, the whole film is rapidly reduced in thickness.

\Pg{g1-310}{310}The energy of the suction which produces these effects may be inferred from the following considerations. The pressure in the slender liquid mass which encircles the film is of course variable, being greater in the lower portions than in the upper, but it is everywhere less than the pressure of the atmosphere. Let us take a point where the pressure is less than that of the atmosphere by an amount represented by a column of the liquid one centimeter in height. (It is probable that much greater differences of pressure occur.) At a point near by in the interior of the film the pressure is that of the atmosphere. Now if the difference of pressure of these two points were distributed uniformly through the space of one centimeter, the intensity of its action would be exactly equal to that of gravity. But since the change of pressure must take place very suddenly (in a small fraction of a millimeter), its effect in producing a current in a limited space must be enormously great compared with that of gravity.

Since the process just described is connected with the descent of the liquid in the mass encircling the film, we may regard it as another example of the downward tendency of the interior of the film. There is a third way in which this descent may take place, when the principal component of the interior is volatile, viz., through the air. Thus, in the case of a film of soap-water, if we suppose the atmosphere to be of such humidity that the potential for water at a level mid-way between the top and bottom of the film has the same value in the atmosphere as in the film, it may easily be shown that evaporation will take place in the upper portions and condensation in the lower. These processes, if the atmosphere were otherwise undisturbed, would occasion currents of diffusion and other currents, the general effect of which would be to carry the moisture downward. Such a precise adjustment would be hardly attainable, and the processes described would not be so rapid as to have a practical importance.

But when the potential for water in the atmosphere differs considerably from that in the film, as in the case of a film of soap-water in a dry atmosphere, or a film of soap-water with glycerine in a moist atmosphere, the effect of evaporation or condensation is not to be neglected. In the first case, the diminution of the thickness of the film will be accelerated, in the second, retarded. In the case of the film containing glycerine, it should be observed that the water condensed cannot in all respects replace the fluid carried down by the internal current but that the two processes together will tend to wash out the glycerine from the film.

But when a component which greatly diminishes the tension of the film, although forming but a small fraction of its mass (therefore
\Pg{g1-311}{311}existing in excess at the surface), is volatile, the effect of evaporation and condensation may be considerable, even when the mean value of the potential for that component is the same in the film as in the surrounding atmosphere. To illustrate this, let us take the simple case of two components $S_{1}$ and $S_{2}$, as before. (See page~\Go{g1-301}{301}.) It appears from equation (\Go{g1-e-3-508}{508}) that the potentials must vary in the film with the height $z$, since the tension does, and from (\Go{g1-e-3-98}{98}) that these variations must (very nearly) satisfy the relation
\[\gamma_{1}\frac{d\mu_{1}}{dz} + \gamma_{2}\frac{d\mu_{2}}{dz} = 0, \tag*{\EqT{g1-e-3-658}(658)}\]
$\gamma_{1}$ and $\gamma_{2}$ denoting the densities of $S_{1}$ and $S_{2}$ in the interior of the film. The variation of the potential of $S_{2}$ as we pass from one level to another is therefore as much more rapid than that of $S_{1}$, as its density in the interior of the film is less. If then the resistances restraining the evaporation, transmission through the atmosphere, and condensation of the two substances are the same, these processes will go on much more rapidly with respect to $S_{2}$. It will be observed that the values of $\frac{d\mu_{1}}{dz}$ and $\frac{d\mu_{2}}{dz}$ will have opposite signs, the tendency of $S_{1}$ being to pass down through the atmosphere, and that of $S_{2}$ to pass up. Moreover, it may easily be shown that the evaporation or condensation of $S_{2}$ will produce a very much greater effect than the evaporation or condensation of the same quantity of $S_{1}$. These effects are really of the same kind. For if condensation of $S_{2}$ takes place at the top of the film, it will cause a diminution of tension, and thus occasion an extension of this part of the film, by which its thickness will be reduced, as it would be by evaporation of $S_{1}$. We may infer that it is a general condition of the persistence of liquid films, that the substance which causes the diminution of tension in the lower parts of the film must not be volatile.

But apart from any action of the atmosphere, we have seen that a film which is truly fluid in its interior is in general subject to a continual diminution of thickness by the internal currents due to gravity and the suction at its edge. Sooner or later, the interior will somewhere cease to have the properties of matter in mass. The film will then probably become unstable with respect to a flux of the interior (see page~\Go{g1-305}{305}), the thinnest parts tending to become still more thin (apart from any external cause) very much as if there were an attraction between the surfaces of the film, insensible at greater distances, but becoming sensible when the thickness of the film is sufficiently reduced. We should expect this to determine the rupture of the film, and such is doubtless the case with most liquids. In a film of soap-water, however, the rupture does not take place, and the processes
\Pg{g1-312}{312}which go on can be watched. It is apparent even to a very superficial observation that a film of which the tint is approaching the black exhibits a remarkable instability. The continuous change of tint is interrupted by the breaking out and rapid extension of black spots. That in the formation of these black spots a separation of different substances takes place, and not simply an extension of a part of the film, is shown by the fact that the film is made thicker at the edge of these spots.

This is very distinctly seen in a plane vertical film, when a single black spot breaks out and spreads rapidly over a considerable area which was before of a nearly uniform tint approaching the black. The edge of the black spot as it spreads is marked as it were by a string of bright beads, which unite together on touching, and thus becoming larger, glide down across the bands of color below. Under favorable circumstances, there is often quite a shower of these bright spots. They are evidently small spots very much thicker---apparently many
times thicker---than the part of the film out of which they are formed. Now if the formation of the black spots were due to a simple extension of the film, it is evident that no such appearance would be presented. The thickening of the edge of the film cannot be accounted for by \textit{contraction}. For an extension of the upper portion of the film and contraction of the lower and thicker portion, with descent of the intervening portions, would be far less resisted by viscosity, and far more favored by gravity than such extensions and contractions as would produce the appearances described. But the rapid formation of a thin spot by an internal current would cause an accumulation at the edge of the spot of the material forming the interior of the film, and necessitate a thickening of the film in that place.

That which is most difficult to account for in the formation of the black spots is the arrest of the process by which the film grows thinner. It seems most natural to account for this, \textit{if possible}, by passive resistance to motion due to a very viscous or gelatinous condition of the film. For it does not seem likely that the film, after becoming unstable by the flux of matter from its interior, would become stable (without the support of such resistance) by a continuance of the same process. On the other hand, gelatinous properties are very marked in soap-water which contains somewhat more soap than is best for the formation of films, and it is entirely natural that, even when such properties are wanting in the interior of a mass or thick film of a liquid, they may still exist in the immediate vicinity of the surface (where we know that the soap or some of its components exists in excess), or throughout a film which is so thin that the interior has ceased to have the properties of matter
\Pg{g1-313}{313}in mass.\footnote{The experiments of M. Plateau (chapter VII of the work already cited) show that this is the case to a very remarkable degree with respect to a solution of saponine. With respect to soap-water, however, they do not indicate any greater superficial viscosity than belongs to pure water. But the resistance to an internal current, such as we are considering, is not necessarily measured by the resistance to such motions as those of the experiments referred to.} But these considerations do not amount to any \textit{a priori} probability of an arrest of the tendency toward an internal current between adjacent elements of a black spot which may differ slightly in thickness, in time to prevent rupture of the film. For, in a thick film, the increase of the tension with the extension, which is necessary for its stability with respect to extension, is connected with an excess of the soap (or of some of its components) at the surface as compared with the interior of the film. With respect to the black spots, although the interior has ceased to have the properties of matter in mass, and any quantitative determinations derived from the surfaces of a mass of the liquid will not be applicable, it is natural to account for the stability with reference to extension by supposing that the same general difference of composition still exists. If therefore we account for the arrest of internal currents by the increasing density of soap or some of its components in the interior of the film, we must still suppose that the characteristic difference of composition in the interior and surface of the film has not been obliterated.

The preceding discussion relates to liquid films between masses of gas. Similar considerations will apply to liquid films between other liquids or between a liquid and a gas, and to films of gas between masses of liquid. The latter may be formed by gently depositing a liquid drop upon the surface of a mass of the same or a different liquid. This may be done (with suitable liquids) so that the continuity of the air separating the liquid drop and mass is not broken, but a film of air is formed, which, if the liquids are similar, is a counterpart of the liquid film which is formed by a bubble of air rising to the top of a mass of the liquid. (If the bubble has the same volume as the drop, the films will have precisely the same form, as well as the rest of the surfaces which bound the bubble and the drop.) Sometimes, when the weight and momentum of the drop carry it through the surface of the mass on which it falls, it appears surrounded by a complete spherical film of air, which is the counterpart on a small scale of a soap-bubble hovering in air.\footnote{These spherical air-films are easily formed in soap-water. They are distinguishable from ordinary air-bubbles by their general behavior and by their appearance. The two concentric spherical surfaces are distinctly seen, the diameter of one appearing to be about three-quarters as large as that of the other. This is of course an optical illusion, depending upon the index of refraction of the liquid.} Since, however, the substance to which the necessary differences of
\Pg{g1-314}{314}tension in the film are mainly due is a component of the liquid masses on each side of the air film, the necessary differences of the potential of this substance cannot be permanently maintained, and these films have little persistence compared with films of soap-water in air. In this respect, the case of these air-films is analogous to that of liquid films in an atmosphere containing substances by which their tension is greatly reduced. Compare pages~\Go{g1-310}{310}, \Go{g1-311}{311}.

\SubsH{g1-3-s47}{\textit{Surfaces of Discontinuity between Solids and Fluids.}}

We have hitherto treated of surfaces of discontinuity on the supposition that the contiguous masses are fluid. This is by far the most simple case for any rigorous treatment, since the masses are necessarily isotropic both in nature and in their state of strain. In this case, moreover, the mobility of the masses allows a satisfactory experimental verification of the mechanical conditions of equilibrium. On the other hand, the rigidity of solids is in general so great, that any tendency of the surfaces of discontinuity to variation in area or form may be neglected in comparison with the forces which are produced in the interior of the solids by any sensible strains, so that it is not generally necessary to take account of the surfaces of discontinuity in determining the state of strain of solid masses. But we must take account of the nature of the surfaces of discontinuity between solids and fluids with reference to the tendency toward solidification or dissolution at such surfaces, and also with reference to the tendencies of different fluids to spread over the surfaces of solids.

Let us therefore consider a surface of discontinuity between a fluid and a solid, the latter being either isotropic or of a continuous crystalline structure, and subject to any kind of stress compatible with a state of mechanical equilibrium with the fluid. We shall not exclude the case in which substances foreign to the contiguous masses are present in small quantities at the surface of discontinuity, but we shall suppose that the nature of this surface (i.e., of the non-homogeneous film between the approximately homogeneous masses) is entirely determined by the nature and state of the masses which it separates, and the quantities of the foreign substances which may be present. The notions of the \textit{dividing surface}, and of the \textit{superficial densities} of energy, entropy, and the several components, which we have used with respect to surfaces of discontinuity between fluids (see pages~\Go{g1-219}{219} and \Go{g1-224}{224}), will evidently apply without modification to the present case. We shall use the suffix $_{1}$ with reference to the substance of the solid, and shall suppose the dividing surface to be determined so as to make the superficial density of this substance vanish. The superficial densities of energy, of entropy, and of the
\Pg{g1-315}{315}other component substances may then be denoted by our usual symbols (see page~\Go{g1-235}{235}),
\[\epsilon_{S(1)},\quad \eta_{S(1)},\quad \Gamma_{2(1)},\quad \Gamma_{3(1)},\ \quad \text{etc.}\]
Let the quantity $\sigma$ be defined by the equation
\[\sigma = \epsilon_{S(1)} - t\eta_{S(1)} - \mu_{2}\Gamma_{2(1)} - \mu_{3}\Gamma_{3(1)} - \text{etc.,} \tag*{\EqT{g1-e-3-659}(659)}\]
in which $t$ denotes the temperature, and $\mu_{2}$, $\mu_{3}$, etc. the potentials for the substances specified at the surface of discontinuity.

As in the case of two fluid masses (see page~\Go{g1-257}{257}), we may regard $\sigma$ as expressing the work spent in forming a unit of the surface of discontinuity---under certain conditions, which we need not here specify---but it cannot properly be regarded as expressing the tension of the surface. The latter quantity depends upon the work spent in \textit{stretching} the surface, while the quantity $\sigma$ depends upon the work spent in \textit{forming} the surface. With respect to perfectly fluid masses, these processes are not distinguishable, unless the surface of discontinuity has components which are not found in the contiguous masses, and even in this case (since the surface must be supposed to be formed out of matter supplied at the same potentials which belong to the matter in the surface) the work spent in increasing the surface infinitesimally by stretching is identical with that which must be spent in forming an equal infinitesimal amount of new surface. But when one of the masses is solid, and its states of strain are to be distinguished, there is no such equivalence between the stretching of the surface and the forming of new surface.\footnote{This will appear more distinctly if we consider a particular case. Let us consider a thin plane sheet of a crystal in a vacuum (which may be regarded as a limiting case of a very attenuated fluid), and let us suppose that the two surfaces of the sheet are alike. By applying the proper forces to the edges of the sheet, we can make all stress vanish in its interior. The \textit{tensions} of the two surfaces are in equilibrium with these forces, and are measured by them. But the tensions of the surfaces, thus determined, may evidently have different values in different directions, and are entirely different from the quantity which we denote by $\sigma$, which represents the work required to form a unit of the surface by any reversible process, and is not connected with any idea of direction.\par In certain cases, however, it appears probable that the values of $\sigma$ and of the superficial tension will not greatly differ. This is especially true of the numerous bodies which, although generally (and for many purposes properly) regarded as solids, are really very viscous fluids. Even when a body exhibits no fluid properties at its actual temperature, if its surface has been formed at a higher temperature, at which the body was fluid, and the change from the fluid to the solid state has been by insensible gradations, we may suppose that the value of $\sigma$ coincided with the superficial tension until the body was decidedly solid, and that they will only differ so far as they may be differently affected by subsequent variations of temperature and of the stresses applied to the solid. Moreover, when an amorphous solid is in a state of equilibrium with a solvent, although it may have no fluid properties in its interior, it seems not improbable that the particles at its surface, which have a greater degree of mobility, may so arrange themselves that the value of $\sigma$ will coincide with the superficial tension, as in the case of fluids.}

\Pg{g1-316}{316}With these preliminary notions, we now proceed to discuss the condition of equilibrium which relates to the dissolving of a solid at the surface where it meets a fluid, when the thermal and mechanical conditions of equilibrium are satisfied. It will be necessary for us to consider the case of isotropic and of crystallized bodies separately, since in the former the value of $\sigma$ is independent of the direction of the surface, except so far as it may be influenced by the state of strain of the solid, while in the latter the value of $\sigma$ varies greatly with the direction of the surface with respect to the axes of crystallization, and in such a manner as to have a large number of sharply defined minima.\footnote{The differential coefficients of $\sigma$ with respect to the direction-cosines of the surface appear to be discontinuous functions of the latter quantities.} This may be inferred from the phenomena which crystalline bodies present, as will appear more distinctly in the following discussion. Accordingly, while a variation in the direction of an element of the surface may be neglected (with respect to its effect on the value of $\sigma$) in the case of isotropic solids, it is quite otherwise with crystals. Also, while the surfaces of equilibrium between fluids and soluble isotropic solids are without discontinuities of direction, being in general curved, a crystal in a state of equilibrium with a fluid in which it can dissolve is bounded in general by a broken surface consisting of sensibly plane portions.

For isotropic solids, the conditions of equilibrium may be deduced as follows. If we suppose that the solid is unchanged, except that an infinitesimal portion is dissolved at the surface where it meets the fluid, and that the fluid is considerable in quantity and remains homogeneous, the increment of energy in the vicinity of the surface will be represented by the expression
\[\int [\epsilon_{V}' - \epsilon_{V}'' + (c_{1} + c_{2})\epsilon_{S(1)}]\delta N Ds\]
where $Ds$ denotes an element of the surface, $\delta N$ the variation in its position (measured normally, and regarded as \textit{negative} when the solid is dissolved), $c_{1}$ and $c_{2}$ its principal curvatures (positive when their centers lie on the same side as the solid), $\epsilon_{S(1)}$ the surface-density of energy, $\epsilon_{V}'$ and $\epsilon_{V}''$ the volume-densities of energy in the solid and fluid respectively, and the sign of integration relates to the elements $Ds$. In like manner, the increments of entropy and of the quantities of the several components in the vicinity of the surface will be
\[\begin{array}{@{}L@{}}\int [\eta_{V}' - \eta_{V}'' + (c_{1} + c_{2})\eta_{S(1)}]\delta N Ds, \\\noalign{\vskip 5pt} \int [\gamma_{1}' - \gamma_{1}'']\delta N Ds, \\\noalign{\vskip 5pt} \int [-\gamma_{2}'' + (c_{1} + c_{2})\Gamma_{2(1)}]\delta N Ds, \\\noalign{\vskip 5pt} \quad\text{etc.}\end{array}\]
The entropy and the matter of different kinds representd by these
\Pg{g1-317}{317}expressions we may suppose to be derived from the fluid mass. These expressions, therefore, with a change of sign, will represent the increments of entropy and of the quantities of the components in the whole space occupied by the fluid except that which is immediately contiguous to the solid. Since this space may be regarded as constant, the increment of energy in this space may be obtained (according to equation (\Go{g1-e-3-12}{12})) by multiplying the above expression relating to entropy by $-t$, and those relating to the components by $-\mu_{1}''$, $-\mu_{2}$, etc.,\footnote{The potential $\mu_{1}''$ is marked by double accents in order to indicate that its value is to be determined in the fluid mass, and to distinguish it from the potential $\mu_{1}'$ relating to the solid mass (when this is in a state of isotropic stress), which, as we shall see, may not always have the same value. The other potentials $\mu_{2}$, etc., have the same values as in (\Go{g1-e-3-659}{659}), and consist of two classes, one of which relates to substances which are components of the fluid mass (these might be marked by the double accents), and the other relates to substances found only at the surface of discontinuity. The expressions to be multiplied by the potentials of this latter class all have the value zero.} and taking the sum. If to this we add the above expression for the increment of energy near the surface, we obtain the increment of energy for the whole system. Now by (\Go{g1-e-3-93}{93}) we have
\[p'' = -\epsilon_{V}'' + t\eta_{V}'' + \mu_{1}'' \gamma_{1}'' + \mu_{2}\gamma_{2}'' + \text{etc.}\]
By this equation and (\Go{g1-e-3-659}{659}), our expression for the total increment of energy in the system may be reduced to the form
\[\int[\epsilon_{V}' - t\eta_{V}' - \mu_{1}''\gamma_{1}' + p'' + (c_{1} + c_{2})\sigma]\delta N Ds. \tag*{\EqT{g1-e-3-660}(660)}\]
In order that this shall vanish for any values of $\delta N$, it is necessary that the coefficient of $\delta N Ds$ shall vanish. This gives for the condition of equilibrium
\[\mu_{1}'' = \frac{\epsilon_{V}' - t\eta_{V}' + p'' + (c_{1} + c_{2})\sigma}{\gamma_{1}'}. \tag*{\EqT{g1-e-3-661}(661)}\]
This equation is identical with (\Go{g1-e-3-387}{387}), with the exception of the term containing $\sigma$, which vanishes when the surface is plane.\footnote{In equation (\Go{g1-e-3-387}{387}), the density of the solid is denoted by $\Gamma$, which is therefore equivalent to $\gamma_{1}'$ in (\Go{g1-e-3-661}{661}).}

We may also observe that when the solid has no stresses except an isotropic pressure, if the quantity represented by $\sigma$ is equal to the true tension of the surface, $p'' + (c_{1} + c_{2})\sigma$ will represent the pressure in the interior of the solid, and the second member of the equation will represent (see equation (\Go{g1-e-3-93}{93})) the value of the potential in the solid for the substance of which it consists. In this case, therefore, the equation reduces to
\[\mu_{1}'' = \mu_{1}',\]
that is, it expresses the equality of the potentials for the substance of
\Pg{g1-318}{318}the solid in the two masses---the same condition which would subsist if both masses were fluid.

Moreover, the compressibility of all solids is so small that, although $\sigma$ may not represent the true tension of the surface, nor $p'' + (c_{1} + c_{2})\sigma$ the true pressure in the solid when its stresses are isotropic, the quantities $\epsilon_{V}'$ and $\eta_{V}'$ if calculated for the pressure $p'' + (c_{1} + c_{2})\sigma$ with the actual temperature will have sensibly the same values as if calculated for the true pressure of the solid. Hence, the second member of equation (\Go{g1-e-3-661}{661}), when the stresses of the solid are sensibly isotropic, is sensibly equal to the potential of the same body at the same temperature but with the pressure $p'' + (c_{1} + c_{2})\sigma$, and the condition of equilibrium with respect to dissolving for a solid of isotropic stresses may be expressed with sufficient accuracy by saying that the potential for the substance of the solid in the fluid must have this value. In like manner, when the solid is not in a state of isotropic stress, the difference of the two pressures in question will not sensibly affect the values of $\epsilon_{V}'$ and $\eta_{V}'$, and the value of the second member of the equation may be calculated as if $p'' + (c_{1} + c_{2})\sigma$ represented the true pressure in the solid in the direction of the normal to the surface. Therefore, if we had taken for granted that the quantity $\sigma$ represents the tension of a surface between a solid and a fluid, as it does when both masses are fluid, this assumption would not have led us into any practical error in determining the value of the potential $\mu_{1}''$ which is necessary for equilibrium. On the other hand, if in the case of any amorphous body the value of $\sigma$ differs notably from the true surface-tension, the latter quantity substituted for $\sigma$ in (\Go{g1-e-3-661}{661}) will make the second member of the equation equal to the true value of $\mu_{1}'$, when the stresses are isotropic, but this will not be equal to the value of $\mu_{1}''$ in case of equilibrium, unless $c_{1} + c_{2} = 0$.

When the stresses in the solid are not isotropic, equation (\Go{g1-e-3-661}{661}) may be regarded as expressing the condition of equilibrium with respect to the dissolving of the solid, and is to be distinguished from the condition of equilibrium with respect to an increase of solid matter, since the new matter would doubtless be deposited in a state of isotropic stress. (The case would of course be different with crystalline bodies, which are not considered here.) The value of $\mu_{1}''$ necessary for equilibrium with respect to the formation of new matter is a little less than that necessary for equilibrium with respect to the dissolving of the solid. In regard to the actual behavior of the solid and fluid, all that the theory enables us to predict with certainty is that the solid will not dissolve if the value of the potential $\mu_{1}''$ is greater than that given by the equation for the solid with its distorting stresses, and that new matter will not be formed if the
value of $\mu_{1}''$ is less than the same equation would give for the case of
\Pg{g1-319}{319}the solid with isotropic stresses.\footnote{The possibility that the new solid matter might differ in composition from the original solid is here left out of account. This point has been discussed on pages~\Go{g1-79}{79}--\Go{g1-82}{82}, but without reference to the state of strain of the solid or the influence of the curvature of the surface of discontinuity. The statement made above may be generalized so as to hold true of the formation of new solid matter of any kind on the surface as follows:---that new solid matter of any kind will not be formed upon the surface (with more than insensible thickness), if the second member of (\Go{g1-e-3-661}{661}) calculated for such new matter is greater than the potential in the fluid for such matter.} It seems probable, however, that if the fluid in contact with the solid is not renewed, the system will generally find a state of equilibrium in which the outermost portion of the solid will be in a state of isotropic stress. If at first the solid should dissolve, this would supersaturate the fluid, perhaps until a state is reached satisfying the condition of equilibrium with the stressed solid, and then, if not before, a deposition of solid matter in a state of isotropic stress would be likely to commence and go on until the fluid is reduced to a state of equilibrium with this new solid matter.

The action of gravity will not affect the nature of the condition of equilibrium for any single point at which the fluid meets the solid, but it will cause the values of $p''$ and $\mu_{1}''$ in (\Go{g1-e-3-661}{661}) to vary according to the laws expressed by (\Go{g1-e-3-612}{612}) and (\Go{g1-e-3-617}{617}). If we suppose that the outer part of the solid is in a state of isotropic stress, which is the most important case, since it is the only one in which the equilibrium is in every sense stable, we have seen that the condition (\Go{g1-e-3-661}{661}) is at least sensibly equivalent to this:---that the potential for the substance of the solid which would belong to the solid mass at the temperature $t$ and the pressure $p'' + (c_{1} + c_{2})\sigma$ must be equal to $\mu_{1}''$. Or, if we denote by $(p')$ the pressure belonging to solid with the temperature $t$ and the potential equal to $\mu_{1}''$, the condition may be expressed in the form
\[(p') = p'' + (c_{1} + c_{2})\sigma . \tag*{\EqT{g1-e-3-662}(662)}\]
Now if we write $\gamma ''$ for the total density of the fluid, we have by (\Go{g1-e-3-612}{612})
\[dp'' = -g\gamma '' dz.\]
\begin{flalign*}&\text{By (98)}&& d(p') = \gamma_{1}' d\mu_{1}'', &&\end{flalign*}
\begin{flalign*}&\text{and by (617)}&& d\mu_{1}'' = -gdz; &&\end{flalign*}
\begin{flalign*}&\text{whence}&& d(p') = -g \gamma_{1}'dz. &&\end{flalign*}
Accordingly we have
\[d(p') - dp'' = g(\gamma '' - \gamma_{1}')dz,\]
and
\[(p') - p'' = g(\gamma '' - \gamma_{1}')z,\]
$z$ being measured from the horizontal plane for which $(p') = p''$. Substituting this value in (\Go{g1-e-3-662}{662}), we obtain
\[c_{1} + c_{2} = \frac{g(\gamma '' - \gamma_{1}')}{\sigma}z, \tag*{\EqT{g1-e-3-663}(663)}\]
\Pg{g1-320}{320}precisely as if both masses were fluid, and $\sigma$ denoted the tension of their common surface, and $(p')$ the true pressure in the mass specified. (Compare (\Go{g1-e-3-619}{619}).)

The obstacles to an exact experimental realization of these relations are very great, principally from the want of absolute uniformity in the internal structure of amorphous solids, and on account of the passive resistances to the processes which are necessary to bring about a state satisfying the conditions of theoretical equilibrium, but it may be easy to verify the general tendency toward diminution of surface, which is implied in the foregoing equations.\footnote{It seems probable that a tendency of this kind plays an important part in some of the phenomena which have been observed with respect to the freezing together of pieces of ice. (See especially Professor Faraday's ``Note on Regelation'' in the \textit{Proceedings of the Royal Society}, vol.~x, p.~440; or in the \textit{Philosophical Magazine}, 4th ser., vol.~xxi, p.~146.) Although this is a body of crystalline structure, and the action which takes place is doubtless influenced to a certain extent by the directions of the axes of crystallization, yet since the phenomena have not been observed to depend upon the orientation of the pieces of ice we may conclude that the effect, so far as its general character is concerned, is such as might take place with an isotropic body. In other words, for the purposes of a general explanation of the phenomena we may neglect the differences in the values of $\sigma_{IW}$ (the suffixes are used to indicate that the symbol relates to the surface between ice and water) for different orientations of the axes of crystallization, and also neglect the influence of the surface of discontinuity with respect to crystalline structure, which must be formed by the freezing together of the two masses of ice when the axes of crystallization in the two masses are not similarly directed. In reality, this surface---or the necessity of the formation of such a surface if the pieces of ice freeze together---must exert an influence adverse to their union, measured by a quantity $\sigma_{II}$, which is determined for this surface by the same principles as when one of two contiguous masses is fluid, and varies with the orientations of the two systems of crystallographic axes relatively to each other and to the surface. But under the circumstances of the experiment, since we may neglect the possibility of the two systems of axes having precisely the same directions, this influence is probably of a tolerably constant character, and is evidently not sufficient to alter the general nature of the result. In order wholly to prevent the tendency of pieces of ice to freeze together, when meeting in water with curved surfaces and without pressure, it would be necessary that $\sigma_{II} \geqq 2\sigma_{IW}$, except so far as the case is modified by passive resistances to change, and by the inequality in the values of $\sigma_{II}$ and $\sigma_{IW}$ for different directions of the axes of crystallization.\par It will be observed that this view of the phenomena is in harmony with the opinion of Professor Faraday. With respect to the union of pieces of ice as an indirect consequence of pressure, see page~\Go{g1-198}{198} of volume xi of the \textit{Proceedings of the Royal Society}; or the \textit{Philosophical Magazine}, 4th ser., vol.~xxiii, p.~407.}

Let us apply the same method to the case in which the solid is a crystal. The surface between the solid and fluid will now consist of plane portions, the directions of which may be regarded as invariable. If the crystal grows on one side a distance $\delta N$, without other change, the increment of energy in the vicinity of the surface will be
\[(\epsilon_{V}' - \epsilon_{V}'')s \delta N + \textstyle \sum ' \displaystyle (\epsilon_{S(1)}' l' \operatorname{cosec} \omega ' - \epsilon_{S(1)} l' \cot \omega ')\delta N,\]
\Pg{g1-321}{321}where $\epsilon_{V}'$ and $\epsilon_{V}''$ denote the volume-densities of energy in the crystal and fluid respectively, $s$ the area of the side on which the crystal grows, $\epsilon_{S(1)}$ the surface-density of energy on that side, $\epsilon_{S(1)}'$ the surface-density of energy on an adjacent side, $\omega '$ the external angle of these two sides, $l'$ their common edge, and the symbol $\textstyle \sum '$ a summation with respect to the different sides adjacent to the first. The increments of entropy and of the quantities of the several components will be represented by analogous formulæ, and if we deduce as on pages~\Go{g1-316}{316}, \Go{g1-317}{317} the expression for the increase of energy in the whole system due to the growth of the crystal without change of the total entropy or volume, and set this expression equal to zero, we shall obtain for the condition of equilibrium
\[(\epsilon_{V}' - t\eta_{V}' - \mu_{1}'' \gamma_{1}' + p'')s\,\delta N + \textstyle \sum ' \displaystyle (\sigma ' l' \operatorname{cosec} \omega ' - \sigma l' \cot \omega ')\delta N = 0, \tag*{\EqT{g1-e-3-664}(664)}\]
where $\sigma$ and $\sigma '$ relate respectively to the same sides as $\epsilon_{S(1)}$ and $\epsilon_{S(1)}'$ in the preceding formula. This gives
\[\mu_{1}'' = \frac{\epsilon_{V}' - t\eta_{V}' + p''}{\gamma_{1}'} + \frac{\textstyle \sum ' \displaystyle (\sigma ' l' \operatorname{cosec} \omega ' - \sigma l' \cot \omega ')}{s\gamma_{1}'}. \tag*{\EqT{g1-e-3-665}(665)}\]

It will be observed that unless the side especially considered is small or narrow, we may neglect the second fraction in this equation, which will then give the same value of $\mu_{1}''$ as equation (\Go{g1-e-3-387}{387}), or as equation (\Go{g1-e-3-661}{661}) applied to a plane surface.

Since a similar equation must hold true with respect to every other side of the crystal of which the equilibrium is not affected by meeting some other body, the condition of equilibrium for the crystalline form (when unaffected by gravity) is that the expression
\[\frac{\textstyle \sum ' \displaystyle (\sigma ' l' \operatorname{cosec} \omega ' - \sigma l' \cot \omega ')}{s} \tag*{\EqT{g1-e-3-666}(666)}\]
shall have the same value for each side of the crystal. (By the value of this expression for any side of the crystal is meant its value when $\sigma$ and $s$ are determined by that side and the other quantities by the surrounding sides in succession in connection with the first side.) This condition will not be affected by a change in the size of a crystal while its proportions remain the same. But the tendencies of similar crystals toward the form required by this condition, as measured by the inequalities in the composition or the temperature of the surrounding fluid which would counterbalance them, will be inversely as the linear dimensions of the crystals, as appears from the preceding equation.

If we write $v$ for the volume of a crystal, and $\textstyle \sum \displaystyle (\sigma s)$ for the sum of the areas of all its sides multiplied each by the corresponding value of $\sigma$, the numerator and denominator of the fraction (\Go{g1-e-3-666}{666}), multiplied each by $\delta N$, may be represented by $\delta \textstyle \sum \displaystyle (\sigma s)$ and $\delta v$
\Pg{g1-322}{322}respectively. The value of the fraction is therefore equal to that of the differential coefficient
\[\frac{d \textstyle \sum \displaystyle (\sigma s)}{dv}\]
as determined by the displacement of a particular side while the other sides are fixed. The condition of equilibrium for the form of a crystal (when the influence of gravity may be neglected) is that the value of this differential coefficient must be independent of the particular side which is supposed to be displaced. For a constant volume of the crystal, $\textstyle \sum \displaystyle (\sigma s)$ has therefore a minimum value when the condition of equilibrium is satisfied, as may easily be proved more directly.

When there are no foreign substances at the surfaces of the crystal, and the surrounding fluid is indefinitely extended, the quantity $\textstyle \sum \displaystyle (\sigma s)$ represents the work required to form the surfaces of the crystal, and the coefficient of $s\,\,\delta N$ in (\Go{g1-e-3-664}{664}) with its sign reversed represents the work gained in forming a mass of volume unity like the crystal but regarded as without surfaces. We may denote the work required to form the crystal by
\[W_{S} - W_{V},\]
$W_{S}$ denoting the work required to form the surfaces \{i.e., $\textstyle \sum \displaystyle (\sigma s)$\}, and $W_{V}$ the work gained in forming the mass as distinguished from the surfaces. Equation (\Go{g1-e-3-664}{664}) may then be written
\[-\delta W_{V} + \textstyle \sum \displaystyle (\sigma \delta s) = 0. \tag*{\EqT{g1-e-3-667}(667)}\]
Now (\Go{g1-e-3-664}{664}) would evidently continue to hold true if the crystal were diminished in size, remaining similar to itself in form and in nature, if the values of $\sigma$ in all the sides were supposed to diminish in the same ratio as the linear dimensions of the crystal. The variation of $W_{S}$ would then be determined by the relation
\[dW_{S} = d\textstyle \sum \displaystyle (\sigma s) = \tfrac{3}{2} \textstyle \sum \displaystyle (\sigma ds),\]
and that of $W_{V}$ by (\Go{g1-e-3-667}{667}). Hence,
\[dW_{S} = \tfrac{3}{2}dW_{V},\]
and, since $W_{S}$ and $W_{V}$ vanish together,
\[W_{S} = \tfrac{3}{2}W_{V},\]
\[W_{S} - W_{V} = \tfrac{1}{3}W_{S} = \tfrac{1}{2}W_{V}, \tag*{\EqT{g1-e-3-668}(668)}\]
---the same relation which we have before seen to subsist with respect to a spherical mass of fluid as well as in other cases. (See pages~\Go{g1-257}{257}, \Go{g1-261}{261}, \Go{g1-298}{298}.)

The equilibrium of the crystal is unstable with respect to variations in size when the surrounding fluid is indefinitely extended, but it may be made stable by limiting the quantity of the fluid.

\Pg{g1-323}{323}To take account of the influence of gravity, we must give to $\mu_{1}''$ and $p''$ in (\Go{g1-e-3-665}{665}) their average values in the side considered. These coincide (when the fluid is in a state of internal equilibrium) with their values at the center of gravity of the side. The values of $\gamma_{1}'$, $\epsilon_{V}'$, $\eta_{V}'$ may be regarded as constant, so far as the influence of gravity is concerned. Now since by (\Go{g1-e-3-612}{612}) and (\Go{g1-e-3-617}{617})
\[dp'' = -g\gamma '' dz,\]
and
\[d\mu_{1}'' = -gdz,\]
we have
\[d(\gamma_{1}'\mu_{1}'' - p'') = g(\gamma '' - \gamma_{1}')dz.\]
Comparing (\Go{g1-e-3-664}{664}), we see that the upper or the lower faces of the crystal will have the greater tendency to grow (other things being equal), according as the crystal is lighter or heavier than the fluid. When the densities of the two masses are equal, the effect of gravity on the form of the crystal may be neglected.

In the preceding paragraph the fluid is regarded as in a state of internal equilibrium. If we suppose the composition and temperature of the fluid to be uniform, the condition which will make the effect of gravity vanish will be that
\[\frac{d(\gamma_{1}' \mu_{1}'' - p'')}{dz} = 0,\]
when the value of the differential coefficient is determined in accordance with this supposition. This condition reduces to
\[\left( \frac{d\mu_{1}}{dp} \right)_{t, m}'' = \frac{1}{\gamma_{1}'},\footnotemark\footnotetext{A suffixed $m$ is used to represent all the symbols $m_{1}$, $m_{2}$, etc., except such as may occur in the differential coefficient.}\]
which, by equation (\Go{g1-e-3-92}{92}), is equivalent to
\[\left( \frac{dv}{dm_{1}} \right)_{t, p, m}'' = \frac{1}{\gamma_{1}'}. \tag*{\EqT{g1-e-3-669}(669)}\]
The tendency of a crystal to grow will be greater in the upper or lower parts of the fluid, according as the growth of a crystal at constant temperature and pressure will produce expansion or contraction.

Again, we may suppose the composition of the fluid and its entropy per unit of mass to be uniform. The temperature will then vary with the pressure, that is, with $z$. We may also suppose the temperature of different crystals or different parts of the same crystal to be determined by the fluid in contact with them. These conditions express a state which may perhaps be realized when the fluid is gently stirred. Owing to the differences of temperature we cannot regard $\epsilon_{V}'$ and $\eta_{V}'$
\Pg{g1-324}{324}in (\Go{g1-e-3-664}{664}) as constant, but we may regard their variations as subject to the relation $d\epsilon_{V}' = td\eta_{V}'$. Therefore, if we make $\eta_{V}' = 0$ for the mean temperature of the fluid (which involves no real loss of generality), we may treat $\epsilon_{V}' - t\eta_{V}'$ as constant. We shall then have for the condition that the effect of gravity shall vanish
\[\frac{d(\gamma_{1}'\mu_{1}'' - p'')}{dz} = 0,\]
which signifies in the present case that
\[\left( \frac{d\mu_{1}}{dp} \right)_{\eta, m}'' = \frac{1}{\gamma_{1}'},\]
or, by (\Go{g1-e-3-90}{90}),
\[\left( \frac{dv}{dm_{1}} \right)_{\eta, p, m}'' = \frac{1}{\gamma_{1}'}. \tag*{\EqT{g1-e-3-670}(670)}\]
Since the entropy of the crystal is zero, this equation expresses that the dissolving of a small crystal in a considerable quantity of the fluid will produce neither expansion nor contraction, when the pressure is maintained constant and no heat is supplied or taken away.

The manner in which crystals actually grow or dissolve is often principally determined by other differences of phase in the surrounding fluid than those which have been considered in the preceding paragraph. This is especially the case when the crystal is growing or dissolving rapidly. When the great mass of the fluid is considerably supersaturated, the action of the crystal keeps the part immediately contiguous to it nearer the state of exact saturation. The farthest projecting parts of the crystal will therefore be most exposed to the action of the supersaturated fluid, and will grow most rapidly. The same parts of a crystal will dissolve most rapidly in a fluid considerably below saturation.\footnote{See O. Lehmann, ``Ueber das Wachsthum der Krystalle,'' \textit{Zeitschrift für Krystallographie und Mineralogie}, Bd.~i, S. 453; or the review of the paper in Wiedemann's \textit{Beiblätter}, Bd.~ii, S. 1.}

But even when the fluid is supersaturated only so much as is necessary in order that the crystal shall grow at all, it is not to be expected that the form in which $\textstyle \sum \displaystyle (\sigma s)$ has a minimum value (or such a modification of that form as may be due to gravity or to the influence of the body supporting the crystal) will always be the ultimate result. For we cannot imagine a body of the internal structure and external form of a crystal to grow or dissolve by an entirely continuous process, or by a process in the same sense continuous as condensation or evaporation between a liquid and gas, or the corresponding processes between an amorphous solid and a fluid. The process is rather to be regarded as periodic, and the formula (\Go{g1-e-3-664}{664})
\Pg{g1-325}{325}cannot properly represent the true value of the quantities intended unless $\delta N$ is equal to the distance between two successive layers of molecules in the crystal, or a multiple of that distance. Since this can hardly be treated as an infinitesimal, we can only conclude with certainty that sensible changes cannot take place for which the expression (\Go{g1-e-3-664}{664}) would have a positive value.\footnote{That it is necessary that certain relations shall be precisely satisfied in order that equilibrium may subsist between a liquid and gas with respect to evaporation, is explained (see Clausius, ``Ueber die Art der Bewegung, welche wir Wärme nennen,'' \textit{Pogg. Ann.}, Bd.~c, S. 353; or \textit{Abhand. über die mechan. Wärmetheorie,} XIV) by supposing that a passage of individual molecules from the one mass to the other is continually taking place, so that the slightest circumstance may give the preponderance to the passage of matter in either direction. The same supposition may be applied, at least in many cases, to the equilibrium between amorphous solids and fluids. Also in the case of crystals in equilibrium with fluids, there may be a passage of individual molecules from one mass to the other, so as to cause insensible fluctuations in the mass of the solid. If these fluctuations are such as to cause the occasional deposit or removal of a whole layer of particles, the least cause would be sufficient to make the probability of one kind of change prevail over that of the other, and it would be necessary for equilibrium that the theoretical conditions deduced above should be precisely satisfied. But this supposition seems quite improbable, except with respect to a very small side.\par The following view of the molecular state of a crystal when in equilibrium with respect to growth or dissolution appears as probable as any. Since the molecules at the corners and edges of a perfect crystal would be less firmly held in their places than those in the middle of a side, we may suppose that when the condition of theoretical equilibrium (\Go{g1-e-3-665}{665}) is satisfied several of the outermost layers of molecules on each side of the crystal are incomplete toward the edges. The boundaries of these imperfect layers probably fluctuate, as individual molecules attach themselves to the crystal or detach themselves, but not so that a layer is entirely removed (on any side of considerable size), to be restored again simply by the irregularities of the motions of the individual molecules. Single molecules or small groups of molecules may indeed attach themselves to the side of the crystal but they will speedily be dislodged, and if any molecules are thrown out from the middle of a surface, these deficiencies will also soon be made good; nor will the frequency of these occurrences be such as greatly to affect the general smoothness of the surfaces, except near the edges where the surfaces fall off somewhat, as before described. Now a continued growth on any side of a crystal is impossible unless new layers can be formed. This will require a value of $\mu_{1}''$ which may exceed that given by equation (\Go{g1-e-3-665}{665}) by a finite quantity. Since the difficulty in the formation of a new layer is at or near the commencement of the formation, the necessary value of $\mu_{1}''$ may be independent of the area of the side, except when the side is very small. The value of $\mu_{1}''$ which is necessary for the growth of the crystal will however be different for different kinds of surfaces, and probably will generally be greatest for the surfaces for which $\sigma$ is least.\par On the whole, it seems not improbable that the form of very minute crystals in equilibrium with solvents is principally determined by equation (\Go{g1-e-3-665}{665}), (i.e., by the condition that $\textstyle \sum \displaystyle (\sigma s)$ shall be a minimum for the volume of the crystal except so far as the case is modified by gravity or the contact of other bodies), but as they grow larger (in a solvent no more supersaturated than is necessary to make them grow at all), the deposition of new matter on the different surfaces will be determined more by the nature (orientation) of the surfaces and less by their size and relations to the surrounding surfaces. As a final result, a large crystal, thus formed, will generally be bounded by those surfaces alone on which the deposit of new matter takes place least readily, with small, perhaps insensible truncations. If one kind of surfaces satisfying this condition cannot form a closed figure, the crystal will be bounded by two or three kinds of surfaces determined by the same condition. The kinds of surface thus determined will probably generally be those for which $\sigma$ has the least values. But the relative development of the different kinds of sides, even if unmodified by gravity or the contact of other bodies, will not be such as to make $\textstyle \sum \displaystyle (\sigma s)$ a minimum. The growth of the crystal will finally be confined to sides of a single kind.\par It does not appear that any part of the operation of removing a layer of molecules presents any especial difficulty so marked as that of commencing a new layer; yet the values of $\mu_{1}''$ which will just allow the different stages of the process to go on must be slightly different, and therefore, for the continued dissolving of the crystal the value of $\mu_{1}''$ must be less (by a finite quantity) than that given by equation (\Go{g1-e-3-665}{665}). It seems probable that this would be especially true of those sides for which $\sigma$ has the least values. The effect of dissolving a crystal (even when it is done as slowly as possible) is therefore to produce a form which probably differs from that of theoretical equilibrium in a direction opposite to that of a growing crystal.}

\Pg{g1-326}{326}Let us now examine the special condition of equilibrium which relates to a line at which three different masses meet, when one or more of these masses is solid. If we apply the method of pages~\Go{g1-316}{316}, \Go{g1-317}{317} to a system containing such a line, it is evident that we shall obtain in the expression corresponding to (\Go{g1-e-3-660}{660}), beside the integral relating to the surfaces, a term of the form
\[\int \textstyle \sum \displaystyle (\sigma \delta T)Dl\]
to be interpreted as the similar term in (\Go{g1-e-3-611}{611}), except so far as the definition of $\sigma$ has been modified in its extension to solid masses. In order that this term shall be incapable of a negative value it is necessary that at every point of the line
\[\textstyle \sum \displaystyle (\sigma \delta T) \geqq 0 \tag*{\EqT{g1-e-3-671}(671)}\]
for any \textit{possible} displacement of the line. Those displacements are to be regarded as possible which are not prevented by the solidity of the masses, when the interior of every solid mass is regarded as incapable of motion. At the surfaces between solid and fluid masses, the processes of solidification and dissolution will be possible in some cases, and impossible in others.

The simplest case is when two masses are fluid and the third is solid and insoluble. Let us denote the solid by $S$, the fluids by $A$ and $B$, and the angles filled by these fluids by $\alpha$ and $\beta$ respectively. If the surface of the solid is continuous at the line where it meets the two fluids, the condition of equilibrium reduces to
\[\sigma_{AB} \cos \alpha = \sigma_{BS} - \sigma_{AS}. \tag*{\EqT{g1-e-3-672}(672)}\]
If the line where these masses meet is at an edge of the solid, the condition of equilibrium is that
\[\left.\begin{array}{@{}LL@{}} & \sigma_{AB} \cos \alpha \leqq \sigma_{BS} - \sigma_{AS}, \\\noalign{\vskip 2pt} \quad \text{and} & \sigma_{AB} \cos \beta \leqq \sigma_{AS} - \sigma_{BS};\end{array}\right\} \tag*{\EqT{g1-e-3-673}(673)}\]
which reduces to the preceding when $\alpha + \beta = \pi$. Since the displacement of the line can take place by a purely mechanical process, this
\Pg{g1-327}{327}condition is capable of a more satisfactory experimental verification than those conditions which relate to processes of solidification and dissolution. Yet the frictional resistance to a displacement of the line is enormously greater than in the case of three fluids, since the relative displacements of contiguous portions of matter are enormously greater. Moreover, foreign substances adhering to the solid are not easily displaced, and cannot be distributed by extensions and contractions of the surface of discontinuity, as in the case of fluid masses. Hence, the distribution of such substances is arbitrary to a greater extent than in the case of fluid masses (in which a single foreign substance in any surface of discontinuity is uniformly distributed, and a greater number are at least so distributed as to make the tension of the surface uniform), and the presence of these substances will modify the conditions of equilibrium in a more irregular manner.

If one or more of three surfaces of discontinuity which meet in a line divides an amorphous solid from a fluid in which it is soluble, such a surface is to be regarded as movable, and the particular conditions involved in (\Go{g1-e-3-671}{671}) will be accordingly modified. If the soluble solid is a crystal, the case will properly be treated by the method used on pages~\Go{g1-320}{320}, \Go{g1-321}{321}. The condition of equilibrium relating to the line will not in this case be entirely separable from those relating to the adjacent surfaces, since a displacement of the line will involve a displacement of the whole side of the crystal which is terminated at this line. But the expression for the total increment of energy in the system due to any internal changes not involving any variation in the total entropy or volume will consist of two parts, of which one relates to the properties of the masses of the system, and the other may be expressed in the form
\[\delta \textstyle \sum \displaystyle (\sigma s),\]
the summation relating to all the surfaces of discontinuity. This indicates the same tendency towards changes diminishing the value of $\textstyle \sum \displaystyle (\sigma s)$, which appears in other cases.\footnote{The freezing together of wool and ice may be mentioned here. The fact that a fiber of wool which remains in contact with a block of ice under water will become attached to it seems to be strictly analogous to the fact that if a solid body be brought into such a position that it just touches the free surface of water, the water will generally rise up about the point of contact so as to touch the solid over a surface of some extent. The condition of the latter phenomenon is \[\sigma_{SA} + \sigma_{WA} > \sigma_{SW},\] where the suffixes $_{S}$, $_{A}$, and $_{W}$ refer to the solid, to air, and to water, respectively. In like manner, the condition for the freezing of the ice to the wool, if we neglect the æolotropic properties of the ice, is \[\sigma_{SW} + \sigma_{IW} > \sigma_{SI},\] where the suffixes $_{S}$, $_{W}$, and $_{I}$ relate to wool, to water, and to ice, respectively. See \textit{Proc. Roy. Soc.}, vol.~x, p.~447; or \textit{Phil. Mag.}, 4th ser., vol.~xxi, p.~151.}

\Pg{g1-328}{328}\textit{General Relations.}---For any constant state of strain of the surface of the solid we may write
\[d\epsilon_{S(1)} = td\eta_{S(1)} + \mu_{2}d\Gamma_{2(1)} + \mu_{3}d\Gamma_{3(1)} + \text{etc.,} \tag*{\EqT{g1-e-3-674}(674)}\]
since this relation is implied in the definition of the quantities involved. From this and (\Go{g1-e-3-659}{659}) we obtain
\[d\sigma = -\eta_{S(1)}dt - \Gamma_{2(1)}d\mu_{2} - \Gamma_{3(1)}d\mu_{3} - \text{etc.,} \tag*{\EqT{g1-e-3-675}(675)}\]
which is subject, in strictness, to the same limitation---that the state of strain of the surface of the solid remains the same. But this limitation may in most cases be neglected. (If the quantity $\sigma$ represented the true tension of the surface, as in the case of a surface between fluids, the limitation would be wholly unnecessary.)

\textit{Another method and notation}.---We have so far supposed that we have to do with a non-homogeneous film of matter between two homogeneous (or very nearly homogeneous) masses, and that the nature and state of this film is in all respects determined by the nature and state of these masses together with the quantities of the foreign substances which may be present in the film. (See page~\Go{g1-314}{314}.) Problems relating to processes of solidification and dissolution seem hardly capable of a satisfactory solution, except on this supposition, which appears in general allowable with respect to the surfaces produced by these processes. But in considering the equilibrium of fluids at the surface of an unchangeable solid, such a limitation is neither necessary nor convenient. The following method of treating the subject will be found more simple and at the same time more
general.

Let us suppose the superficial density of energy to be determined by the excess of energy in the vicinity of the surface over that which would belong to the solid, if (with the same temperature and state of strain) it were bounded by a vacuum in place of the fluid, and to the fluid, if it extended with a uniform volume-density of energy just up to the surface of the solid, or, if in any case this does not sufficiently define a surface, to a surface determined in some definite way by the exterior particles of the solid. Let us use the symbol $(\epsilon_{S})$ to denote the superficial energy \textit{thus defined}. Let us suppose a superficial density of entropy to be determined in a manner entirely analogous, and be denoted by $(\eta_{S})$. In like manner also, for all the components of the fluid, and for all foreign fluid substances which may be present at the surface, let the superficial densities be determined, and denoted by $(\Gamma_{2})$, $(\Gamma_{3})$, etc. These \textit{superficial densities of the fluid components} relate solely to the matter which is fluid or movable. All matter which is immovably attached to the solid mass is to be regarded as a part of the same. Moreover, let $\varsigma$ be defined by the equation
\[\varsigma = (\epsilon_{S}) - t(\eta_{S}) - \mu_{2}(\Gamma_{2}) - \mu_{3}(\Gamma_{3}) - \text{etc.} \tag*{\EqT{g1-e-3-676}(676)}\]
\Pg{g1-329}{329}These quantities will satisfy the following general relations:---
\[d(\epsilon_{S}) = td(\eta_{S}) + \mu_{2}d(\Gamma_{2}) + \mu_{3}d(\Gamma_{3}) + \text{etc.,} \tag*{\EqT{g1-e-3-677}(677)}\]
\[d\varsigma = -(\eta_{S})dt - (\Gamma_{2})d\mu_{2} - (\Gamma_{3})d\mu_{3} = \text{etc.} \tag*{\EqT{g1-e-3-678}(678)}\]
In strictness, these relations are subject to the same limitation as (\Go{g1-e-3-674}{674}) and (\Go{g1-e-3-675}{675}). But this limitation may generally be neglected. In fact, the values of $\varsigma$, $(\epsilon_{S})$, etc. must in general be much less affected by variations in the state of strain of the surface of the solid than those of $\sigma$, $\epsilon_{S(1)}$, etc.

The quantity $\varsigma$ evidently represents the tendency to contraction in that portion of the surface of the fluid which is in contact with the solid. It may be called \textit{the superficial tension of the fluid in contact with the solid}. Its value may be either positive or negative.

It will be observed for the same solid surface and for the same temperature but for different fluids the values of $\sigma$ (in all cases to which the definition of this quantity is applicable) will differ from those of $\varsigma$ by a constant, viz., the value of $\sigma$ for the solid surface in a vacuum.

For the condition of equilibrium of two different fluids at a line on the surface of the solid, we may easily obtain
\[\sigma_{AB} \cos \alpha = \varsigma_{BS} - \varsigma_{AS}, \tag*{\EqT{g1-e-3-679}(679)}\]
the suffixes, etc., being used as in (\Go{g1-e-3-672}{672}), and the condition being subject to the same modification when the fluids meet at an edge of the solid.

It must also be regarded as a condition of theoretical equilibrium at the line considered (subject, like (\Go{g1-e-3-679}{679}), to limitation on account of passive resistances to motion), that if there are any foreign substances in the surfaces $\text{A-S}$ and $\text{B-S}$, the potentials for these substances shall have the same value on both sides of the line; or, if any such substance is found only on one side of the line, that the potential for that substance must not have a less value on the other side; and that the potentials for the components of the mass $A$, for example, must have the same values in the surface $\text{B-C}$ as in the mass $A$, or, if they are not actual components of the surface $\text{B-C}$, a value not less than in $A$. Hence, we cannot determine the difference of the surface-tensions of two fluids in contact with the same solid, by bringing them together upon the surface of the solid, unless these conditions are satisfied, as well as those which are necessary to prevent the mixing of the fluid masses.

The investigation on pages~\Go{g1-276}{276}--\Go{g1-282}{282} of the conditions of equilibrium for a fluid system under the influence of gravity may easily be extended to the case in which the system is bounded by or includes solid masses, when these can be treated as rigid and incapable of
\Pg{g1-330}{330}dissolution. The general condition of mechanical equilibrium would be of the form
\[\begin{aligned}[b] & -\int p\,\delta Dv + \int g\gamma\,\delta z\,Dv + \int \sigma\,\delta Ds + \int g\Gamma\,\delta z\,Ds \\ & \qquad + \int g\,\delta \text{z}\,\text{Dm} + \int \varsigma\,\delta Ds + \int g(\Gamma)\,\delta z\,Ds = 0,\end{aligned} \tag*{\EqT{g1-e-3-680}(680)}\]
where the first four integrals relate to the fluid masses and the surfaces which divide them, and have the same signification as in equation (\Go{g1-e-3-606}{606}), the fifth integral relates to the movable solid masses, and the sixth and seventh to the surfaces between the solids and fluids, $(\Gamma)$ denoting the sum of the quantities $(\Gamma_{2})$, $(\Gamma_{3})$, etc. It should be observed that at the surface where a fluid meets a solid $\delta \text{z}$ and $\delta z$, which indicate respectively the displacements of the solid and the fluid, may have different values, but the components of these displacements which are normal to the surface must be equal.

From this equation, among other particular conditions of equilibrium, we may derive the following:---
\[d\varsigma = g(\Gamma)dz \tag*{\EqT{g1-e-3-681}(681)}\]
(compare (\Go{g1-e-3-614}{614})), which expresses the law governing the distribution of a thin fluid film on the surface of a solid, when there are no passive resistances to its motion.

By applying equation (\Go{g1-e-3-680}{680}) to the case of a vertical cylindrical tube containing two different fluids, we may easily obtain the well-known theorem that the product of the perimeter of the internal surface by the difference $\varsigma ' - \varsigma ''$ of the superficial tensions of the upper and lower fluids in contact with the tube is equal to the excess of weight of the matter in the tube above that which would be there, if the boundary between the fluids were in the horizontal plane at which their pressures would be equal. In this theorem, we may either include or exclude the weight of a film of fluid matter adhering to the tube. The proposition is usually applied to the column of fluid \textit{in mass} between the horizontal plane for which $p' = p''$ and the actual boundary between the two fluids. The superficial tensions $\varsigma '$ and $\varsigma ''$ are then to be measured in the vicinity of this column. But we may also include the weight of a film adhering to the internal surface of the tube. For example, in the case of water in equilibrium with its own vapor in a tube, the weight of all the water-substance in the tube above the plane $p' = p''$, diminished by that of the water-vapor which would fill the same space, is equal to the perimeter multiplied by the difference in the values of $\varsigma$ at the top of the tube and at the plane $p' = p''$. If the height of the tube is infinite, the value of $\varsigma$ at the top vanishes, and the weight of the film of water adhering to the tube and of the mass of liquid water above the plane $p' = p''$ diminished by the weight of vapor which would fill the same space is equal in numerical value but of opposite sign to the product of the perimeter of the internal
\Pg{g1-331}{331}surface of the tube multiplied by $\varsigma ''$, the superficial tension of liquid water in contact with the tube at the pressure at which the water and its vapor would be in equilibrium at a plane surface. In this sense, the total weight of water which can be supported by the tube per unit of the perimeter of its surface is directly measured by the value of $-\varsigma$ for water in contact with the tube.

\SecH{g1-3-s48}{Modification of the Conditions of Equilibrium by Electromotive Force.---Theory of a Perfect Electro-Chemical Apparatus.}

We know by experience that in certain fluids (electrolytic conductors) there is a connection between the fluxes of the component substances and that of electricity. The quantitative relation between these fluxes may be expressed by an equation of the form
\[De = \frac{Dm_{\text{a}}}{\alpha_{\text{a}}} + \frac{Dm_{\text{b}}}{\alpha_{\text{b}}} + \text{etc.} - \frac{Dm_{\text{g}}}{\alpha_{\text{g}}} - \frac{Dm_{\text{h}}}{\alpha_{\text{h}}} - \text{etc.,} \tag*{\EqT{g1-e-3-682}(682)}\]
where $De$, $Dm_{\text{a}}$, etc. denote the infinitesimal quantities of electricity and of the components of the fluid which pass simultaneously through any same surface, which may be either at rest or in motion, and $\alpha_{\text{a}}$, $\alpha_{\text{b}}$, etc., $\alpha_{\text{g}}$, $\alpha_{\text{h}}$, etc. denote positive constants. We may evidently regard $Dm_{\text{a}}$, $Dm_{\text{b}}$, etc., $Dm_{\text{g}}$, $Dm_{\text{h}}$, etc. as independent of one another. For, if they were not so, one or more could be expressed in terms of the others, and we could reduce the equation to a shorter form in which all the terms of this kind would be independent.

Since the motion of the fluid as a whole will not involve any electrical current, the densities of the components specified by the suffixes must satisfy the relation
\[\frac{\gamma_{\text{a}}}{\alpha_{\text{a}}} + \frac{\gamma_{\text{b}}}{\alpha_{\text{b}}} + \text{etc.} = \frac{\gamma_{\text{g}}}{\alpha_{\text{g}}} + \frac{\gamma_{\text{h}}}{\alpha_{\text{h}}} + \text{etc.} \tag*{\EqT{g1-e-3-683}(683)}\]
These densities, therefore, are not independently variable, like the densities of the components which we have employed in other cases.

We may account for the relation (\Go{g1-e-3-682}{682}) by supposing that electricity (positive or negative) is inseparably attached to the different kinds of molecules, so long as they remain in the interior of the fluid, in such a way that the quantities $\alpha_{\text{a}}$, $\alpha_{\text{b}}$, etc. of the substances specified are each charged with a unit of positive electricity, and the quantities $\alpha_{\text{g}}$, $\alpha_{\text{h}}$, etc. of the substances specified by these suffixes are each charged with a unit of negative electricity. The relation (\Go{g1-e-3-683}{683}) is accounted for by the fact that the constants $\alpha_{\text{a}}$, $\alpha_{\text{g}}$, etc. are so small that the electrical charge of any sensible portion of the fluid varying sensibly from the law expressed in (\Go{g1-e-3-683}{683}) would be enormously great, so that the formation of such a mass would be resisted by a very great force.

\Pg{g1-332}{332}It will be observed that the choice of the substances which we regard as the components of the fluid is to some extent arbitrary, and that the same physical relations may be expressed by different equations of the form (\Go{g1-e-3-682}{682}), in which the fluxes are expressed with reference to different sets of components. If the components chosen are such as represent what we believe to be the actual molecular constitution of the fluid, those of which the fluxes appear in the equation of the form (\Go{g1-e-3-682}{682}) are called the \textit{ions}, and the constants of the equation are called their \textit{electro-chemical equivalents}. For our present purpose, which has nothing to do with any theories of molecular constitution, we may choose such a set of components as may be convenient, and call those \textit{ions}, of which the fluxes appear in the equation of the form (\Go{g1-e-3-682}{682}), without farther limitation.

Now, since the fluxes of the independently variable components of an electrolytic fluid do not necessitate any electrical currents, all the conditions of equilibrium which relate to the movements of these components will be the same as if the fluid were incapable of the electrolytic process. Therefore all the conditions of equilibrium which we have found without reference to electrical considerations, will apply to an electrolytic fluid and its independently variable components. But we have still to seek the remaining conditions of equilibrium, which relate to the possibility of electrolytic conduction.

For simplicity, we shall suppose that the fluid is without internal surfaces of discontinuity (and therefore homogeneous except so far as it may be slightly affected by gravity), and that it meets metallic conductors (\textit{electrodes}) in different parts of its surface, being otherwise bounded by non-conductors. The only electrical currents which it is necessary to consider are those which enter the electrolyte at one electrode and leave it at another.

If all the conditions of equilibrium are fulfilled in a given state of the system, except those which relate to changes involving a flux of electricity, and we imagine the state of the system to be varied by the passage from one electrode to another of the quantity of electricity $\delta e$ accompanied by the quantity $\delta m_{\text{a}}$ of the component specified, without any flux of the other components or any variation in the total entropy, the total variation of energy in the system will be represented by the expression
\[(V'' - V')\delta e + (\mu_{\text{a}}'' - \mu_{\text{a}}')\delta m_{\text{a}} + (\Upsilon ' - \Upsilon '')\delta m_{\text{a}},\]
in which $V'$, $V''$ denote the electrical potentials in pieces of the same kind of metal connected with the two electrodes, $\Upsilon '$, $\Upsilon ''$, the gravitational potentials at the two electrodes, and $\mu_{\text{a}}'$, $\mu_{\text{a}}''$, the intrinsic potentials for the substance specified. The first term represents the increment of the potential energy of electricity, the second the
\Pg{g1-333}{333}increment of the intrinsic energy of the ponderable matter, and the third the increment of the energy due to gravitation.\footnote{It is here supposed that the gravitational potential may be regarded as constant for each electrode. When this is not the case the expression may be applied to small parts of the electrodes taken separately.} But by (\Go{g1-e-3-682}{682})
\[\delta m_{\text{a}} = \alpha_{\text{a}}\delta \epsilon .\]
It is therefore necessary for equilibrium that
\[V'' - V' + \alpha_{\text{a}}(\mu_{\text{a}}'' - \mu_{\text{a}}' - \Upsilon '' + \Upsilon ') = 0. \tag*{\EqT{g1-e-3-684}(684)}\]
To extend this relation to all the electrodes we may write
\[V' + \alpha_{\text{a}}(\mu_{\text{a}}' - \Upsilon ') = V'' + \alpha_{\text{a}} (\mu_{\text{a}}'' - \Upsilon '') = V''' + \alpha_{\text{a}}(\mu_{\text{a}}''' - \Upsilon ''') = \text{etc.} \tag*{\EqT{g1-e-3-685}(685)}\]
For each of the other cations (specified by \textsubscript{$_{\text{b}}$} etc.) there will be a similar condition, and for each of the anions a condition of the form
\[V' - \alpha_{\text{g}}(\mu_{\text{g}}' - \Upsilon ') = V'' - \alpha_{\text{g}}(\mu_{\text{g}}'' - \Upsilon '') = V''' - \alpha_{\text{g}}(\mu_{\text{g}}''' - \Upsilon ''') = \text{etc.} \tag*{\EqT{g1-e-3-686}(686)}\]

When the effect of gravity may be neglected, and there are but two electrodes, as in a galvanic or electrolytic cell, we have for any cation
\[V'' - V' = \alpha_{\text{a}}(\mu_{\text{a}}' - \mu_{\text{a}}''), \tag*{\EqT{g1-e-3-687}(687)}\]
and for any anion
\[V'' - V' = \alpha_{\text{g}}(\mu_{\text{g}}'' - \mu_{\text{g}}'), \tag*{\EqT{g1-e-3-688}(688)}\]
where $V'' - V'$ denotes the electromotive force of the combination. That is:---

\textit{When all the conditions of equilibrium are fulfilled in a galvanic or electrolytic cell, the electromotive force is equal to the difference in the values of the potential for any ion or apparent ion at the surfaces of the electrodes multiplied by the electro-chemical equivalent of that ion, the greater potential of an anion being at the same electrode as the greater electrical potential, and the reverse being true of a cation.}

Let us apply this principle to different cases.

(I.) If the ion is an independently variable component of an electrode, or by itself constitutes an electrode, the potential for the ion (in any case of equilibrium which does not depend upon passive resistances to change) will have the same value within the electrode as on its surface, and will be determined by the composition of the electrode with its temperature and pressure. This might be illustrated by a cell with electrodes of mercury containing certain quantities of zinc in solution (or with one such electrode and the other of pure zinc) and an electrolytic fluid containing a salt of zinc, but not capable of dissolving the mercury.\footnote{If the electrolytic fluid dissolved the mercury as well as the zinc, equilibrium could only subsist when the electromotive force is zero, and the composition of the electrodes identical. For when the electrodes are formed of the two metals in different proportions, that which has the greater potential for zinc will have the less potential for mercury. (See equation (\Go{g1-e-3-98}{98}).) This is inconsistent with equilibrium, according to the principle mentioned above, if both metals can act as cations.} We may regard
\Pg{g1-334}{334}a cell in which hydrogen acts as an ion between electrodes of palladium charged with hydrogen as another illustration of the same principle, but the solidity of the electrodes and the consequent resistance to the diffusion of the hydrogen within them (a process which cannot be assisted by convective currents as in a liquid mass) present considerable obstacles to the experimental verification of the relation.

(II.) Sometimes the ion is soluble (as an independently variable component) in the electrolytic fluid. Of course its condition in the fluid when thus dissolved must be entirely different from its condition when acting on an ion, in which case its quantity is not independently variable, as we have already seen. Its diffusion in the fluid in this state of solution is not necessarily connected with any electrical current, and in other relations its properties may be entirely changed. In any discussion of the internal properties of the fluid (with respect to its fundamental equation, for example), it would be necessary to treat it as a different substance. (See page~\Go{g1-63}{63}.) But if the process by which the charge of electricity passes into the electrode, and the ion is dissolved in the electrolyte is \textit{reversible}, we may evidently regard the potentials for the substance of the ion in (\Go{g1-e-3-687}{687}) or (\Go{g1-e-3-688}{688}) as relating to the substance thus dissolved in the electrolyte. In case of absolute equilibrium, the density of the substance thus dissolved would of course be uniform throughout the fluid (since it can move independently of any electrical current), so that by the strict application of our principle we only obtain the somewhat barren result that if any of the ions are soluble in the fluid without their electrical charges, the electromotive force must vanish in any case of absolute equilibrium not dependent upon passive resistances. Nevertheless, cases in which the ion is thus dissolved in the electrolytic fluid only to a very small extent, and its passage from one electrode to the other by ordinary diffusion is extremely slow, may be regarded as approximating to the case in which it is incapable of diffusion. In such cases, we may regard the relations (\Go{g1-e-3-687}{687}), (\Go{g1-e-3-688}{688}) as approximately valid, although the condition of equilibrium relating to the diffusion of the dissolved ion is not satisfied. This may be the case with hydrogen and oxygen as ions (or apparent ions) between electrodes of platinum in some of its forms.

(III.) The ion may appear in mass at the electrode. If it be a conductor of electricity, it may be regarded as forming an electrode, as soon as the deposit has become thick enough to have the properties of matter in mass. The case therefore will not be different from that first considered. When the ion is a non-conductor, a continuous thick deposit on the electrode would of course prevent the possibility of an
\Pg{g1-335}{335}electrical current. But the case in which the ion being a non-conductor is disengaged in masses contiguous to the electrode but not entirely covering it, is an important one. It may be illustrated by hydrogen appearing in bubbles at a cathode. In case of perfect equilibrium, independent of passive resistances, the potential of the ion in (\Go{g1-e-3-687}{687}) or (\Go{g1-e-3-688}{688}) may be determined in such a mass. Yet the circumstances are quite unfavorable for the establishment of perfect equilibrium, unless the ion is to some extent absorbed by the electrode or electrolytic fluid, or the electrode is fluid. For if the ion must pass immediately into the non-conducting mass, while the electricity passes into the electrode, it is evident that the only possible terminus of an electrolytic current is at the line where the electrode, the non-conducting mass, and the electrolytic fluid meet, so that the electrolytic process is necessarily greatly retarded, and an approximate ceasing of the current cannot be regarded as evidence that a state of approximate equilibrium has been reached. But even a slight degree of solubility of the ion in the electrolytic fluid or in the electrode may greatly diminish the resistance to the electrolytic process, and help toward producing that state of complete equilibrium which is supposed in the theorem we are discussing. And the mobility of the surface of a liquid electrode may act in the same way. When the ion is absorbed by the electrode, or by the electrolytic fluid, the case of course comes under the heads which we have already considered, yet the fact that the ion is set free in mass is important, since it is in such a mass that the determination of the value of the potential will generally be most easily made.

(IV.) When the ion is not absorbed either by the electrode or by the electrolytic fluid, and is not set free in mass, it may still be deposited on the surface of the electrode. Although this can take place only to a limited extent (without forming a body having the properties of matter in mass), yet the electro-chemical equivalents of all substances are so small that a very considerable flux of electricity may take place before the deposit will have the properties of matter in mass. Even when the ion appears in mass, or is absorbed by the electrode or electrolytic fluid, the non-homogeneous film between the electrolytic fluid and the electrode may contain an additional portion of it. Whether the ion is confined to the surface of the electrode or not, we may regard this as one of the cases in which we have to recognize a certain superficial density of substances at surfaces of discontinuity, the general theory of which we have already considered.

The deposit of the ion will affect the superficial tension of the electrode if it is liquid, or the closely related quantity which we have denoted by the same symbol $\sigma$ (see pages~\Go{g1-314}{314}--\Go{g1-331}{331}) if the electrode is solid. The effect can of course be best observed in the case of a liquid
\Pg{g1-336}{336}electrode. But whether the electrodes are liquid or solid, if the external electromotive force $V' - V''$ applied to an electrolytic combination is varied, when it is too weak to produce a lasting current, and the electrodes are thereby brought into a new state of polarization in which they make equilibrium with the altered value of the electromotive force, without change in the nature of the electrodes or of the electrolytic fluid, then by (\Go{g1-e-3-508}{508}) or (\Go{g1-e-3-675}{675})
\[\begin{aligned} d\sigma ' & = -\Gamma_{\text{a}}' d\mu_{\text{a}}', \\ d\sigma '' & = -\Gamma_{\text{a}}'' d\mu_{\text{a}}''\end{aligned}\]
; and by (\Go{g1-e-3-687}{687}),
\[d(V' - V'') = -\alpha_{\text{a}}(d\mu_{\text{a}}' - d\mu_{\text{a}}'').\]
Hence
\[d(V' - V'') = \frac{\alpha_{\text{a}}}{\Gamma_{\text{a}}'}d\sigma ' - \frac{\alpha_{\text{a}}}{\Gamma_{\text{a}}''}d\sigma ''. \tag*{\EqT{g1-e-3-689}(689)}\]
If we suppose that the state of polarization of only one of the electrodes is affected (as will be the case when its surface is very small compared with that of the other), we have
\[d\sigma ' = \frac{\Gamma_{\text{a}}'}{\alpha_{\text{a}}}d(V' - V''). \tag*{\EqT{g1-e-3-690}(690)}\]
The superficial tension of one of the electrodes is then a function of the electromotive force.

This principle has been applied by M. Lippmann to the construction of the electrometer which bears his name.\footnote{See his memoir: ``Relations entre les phénomènes électriques et capillaires,'' \textit{Annales de Chimie et de Physique}, 5$^\text{e}$ série, t. v, p.~494.} In applying equations (\Go{g1-e-3-689}{689}) and (\Go{g1-e-3-690}{690}) to dilute sulphuric acid between electrodes of mercury, as in a Lippmann's electrometer, we may suppose that the suffix refers to hydrogen. It will be most convenient to suppose the \textit{dividing surface} to be so placed as to make the surface-density of mercury zero. (See page~\Go{g1-234}{234}.) The matter which exists in excess or deficiency at the surface may then be expressed by the surface-densities of sulphuric acid, of water, and of hydrogen. The value of the last may be determined from equation (\Go{g1-e-3-690}{690}). According to M. Lippmann's determinations, it is negative when the surface is in its natural state (i.e., the state to which it tends when no external electromotive force is applied), since $\sigma '$ increases with $V'' - V'$. When $V'' - V'$ is equal to nine-tenths of the electromotive force of a Daniell's cell, the electrode to which $V''$ relates remaining in its natural state, the tension $\sigma '$ of the surface of the other electrode has a maximum value, and there is no excess or deficiency of hydrogen at that surface. This is the condition toward which a surface tends when it is extended while no flux of electricity takes place. The flux of electricity per unit of new surface formed, which will maintain a surface in a
\Pg{g1-337}{337}constant condition while it is extended, is represented by $\frac{\Gamma_{\text{a}}'}{\alpha_{\text{a}}}$ in numerical value, and its direction, when $\Gamma_{\text{a}}'$ is negative, is from the mercury into the acid.

We have so far supposed, in the main, that there are no passive resistances to change, except such as vanish with the rapidity of the processes which they resist. The actual condition of things with respect to passive resistances appears to be nearly as follows. There does not appear to be any passive resistance to the electrolytic process by which an ion is transferred from one electrode to another, except such as vanishes with the rapidity of the process. For, in any case of equilibrium, the smallest variation of the externally applied electromotive force appears to be sufficient to cause a (temporary) electrolytic current. But the case is not the same with respect to the molecular changes by which the ion passes into new combinations or relations, as when it enters into the mass of the electrodes, or separates itself in mass, or is dissolved (no longer with the properties of an ion) in the electrolytic fluid. In virtue of the passive resistance to these processes, the external electromotive force may often vary within wide limits, without creating any current by which the ion is transferred from one of the masses considered to the other. In other words, the value of $V' - V''$ may often differ greatly from that obtained from (\Go{g1-e-3-687}{687}) or (\Go{g1-e-3-688}{688}) when we determine the values of the potentials for the ion as in cases I, II, and III. We may, however, regard these equations as entirely valid, when the potentials for the ions are determined at the surface of the electrodes with reference to the ion in the condition in which it is brought there or taken away by an electrolytic current, without any attendant irreversible processes. But in a complete discussion of the properties of the surface of an electrode it may be necessary to distinguish (both in respect to surface-densities and to potentials) between the substance of the ion in this condition and the same substance in other conditions into which it cannot pass (directly) without irreversible processes. No such distinction, however, is necessary when the substance of the ion can pass at the surface of the electrode by reversible processes from any one of the conditions in which it appears to any other.

The formulæ (\Go{g1-e-3-687}{687}), (\Go{g1-e-3-688}{688}) afford as many equations as there are ions. These, however, amount to only one independent equation additional to those which relate to the independently variable components of the electrolytic fluid. This appears from the consideration that a flux of any cation may be combined with a flux of any anion in the same direction so as to involve no electrical current, and that this may be regarded as the flux of an independently variable component of the electrolytic fluid.

\SubsH{g1-3-s49}{\Pg{g1-338}{338}\textit{General Properties of a Perfect Electro-chemical Apparatus.}}

When an electrical current passes through a galvanic or electrolytic cell, the state of the cell is altered. If no changes take place in the cell except during the passage of the current, and all changes which accompany the current can be reversed by reversing the current, the cell may be called a perfect electro-chemical apparatus. The electromotive force of the cell may be determined by the equations which have just been given. But some of the general relations to which such an apparatus is subject may be conveniently stated in a form in which the ions are not explicitly mentioned.

In the most general case, we may regard the cell as subject to external action of four different kinds. (1) The supply of electricity at one electrode and the withdrawal of the same quantity at the other. (2) The supply or withdrawal of a certain quantity of heat. (3) The action of gravity. (4) The motion of the surfaces enclosing the apparatus, as when its volume is increased by the liberation of gases.

The increase of the energy in the cell is necessarily equal to that which it receives from external sources. We may express this by the equation
\[d\epsilon = (V' - V'')de + dQ + dW_{\text{G}} + dW_{\text{P}}, \tag*{\EqT{g1-e-3-691}(691)}\]
in which $d\epsilon$ denotes the increment of the intrinsic energy of the cell, $de$ the quantity of electricity which passes through it, $V'$ and $V''$ the electrical potentials in masses of the same kind of metal connected with the anode and cathode respectively, $dQ$ the heat received from external bodies, $dW_{\text{G}}$ the work done by gravity, and $dW_{\text{P}}$ the work done by the pressures which act on the external surface of the apparatus.

The conditions under which we suppose the processes to take place are such that the increase of the entropy of the apparatus is equal to the entropy which it receives from external sources. The only external source of entropy is the heat which is communicated to the cell by the surrounding bodies. If we write $d\eta$ for the increment of entropy in the cell, and $t$ for the temperature, we have
\[d\eta = \frac{dQ}{t}. \tag*{\EqT{g1-e-3-692}(692)}\]

Eliminating $dQ$, we obtain
\[d\epsilon = (V' - V'')de + td\eta + dW_{\text{G}} + dW_{\text{P}}, \tag*{\EqT{g1-e-3-693}(693)}\]
or
\[V'' - V' = -\frac{d\epsilon}{de} + t\frac{d\eta}{de} + \frac{dW_{\text{G}}}{de} + \frac{dW_{\text{P}}}{de}. \tag*{\EqT{g1-e-3-694}(694)}\]

It is worth while to notice that if we give up the condition of the reversibility of the processes, so that the cell is no longer supposed
\Pg{g1-339}{339}to be a perfect electro-chemical apparatus, the relation (\Go{g1-e-3-691}{691}) will still subsist. But, if we still suppose, for simplicity, that all parts of the cell have the same temperature, which is \textit{necessarily} the case with a perfect electro-chemical apparatus, we shall have, instead of (\Go{g1-e-3-692}{692}),
\[d\eta \geqq \frac{dQ}{t}, \tag*{\EqT{g1-e-3-695}(695)}\]
and instead of (\Go{g1-e-3-693}{693}), (\Go{g1-e-3-694}{694})
\[(V'' - V')de \leqq -d\epsilon + td\eta + dW_{\text{G}} + dW_{\text{P}}. \tag*{\EqT{g1-e-3-696}(696)}\]

The values of the several terms of the second member of (\Go{g1-e-3-694}{694}) for a given cell, will vary with the external influences to which the cell is subjected. If the cell is enclosed (with the products of electrolysis) in a rigid envelop, the last term will vanish. The term relating to gravity is generally to be neglected. If no heat is supplied or withdrawn, the term containing $d\eta$ will vanish. But in the calculation of the electromotive force, which is the most important application of the equation, it is generally more convenient to suppose that the temperature remains constant.

The quantities expressed by the terms containing $dQ$ and $d\eta$ in (\Go{g1-e-3-691}{691}), (\Go{g1-e-3-693}{693}), (\Go{g1-e-3-694}{694}), and (\Go{g1-e-3-696}{696}) are frequently neglected in the consideration of cells of which the temperature is supposed to remain constant. In other words, it is frequently assumed that neither heat nor cold is produced by the passage of an electrical current through a perfect electro-chemical combination (except that heat which may be indefinitely diminished by increasing the time in which a given quantity of electricity passes), and that only \textit{heat} can be produced in \textit{any} cell, unless it be by processes of a secondary nature, which are not immediately or necessarily connected with the process of electrolysis.

It does not appear that this assumption is justified by any sufficient reason. In fact, it is easy to find a case in which the electromotive force is determined entirely by the term $t\frac{d\eta}{de}$ in (\Go{g1-e-3-694}{694}), all the other terms in the second member of the equation vanishing. This is true of a Grove's gas battery charged with hydrogen and nitrogen. In this case, the hydrogen passes over to the nitrogen,---a process which does not alter the energy of the cell, when maintained at a constant temperature. The work done by external pressures is evidently nothing, and that done by gravity is (or may be) nothing. Yet an electrical current is produced. The work done (or which may be done) by the current outside of the cell is the equivalent of the work (or of a part of the work) which might be gained by allowing the gases to mix in other ways. This is equal, as has been shown by
\Pg{g1-340}{340}Lord Rayleigh,\footnote{\textit{Philosophical Magazine}, vol.~xlix, p.~311.} to the work which may be gained by allowing each gas separately to expand at constant temperature from its initial volume to the volume occupied by the two gases together. The same work is equal, as appears from equations (\Go{g1-e-3-278}{278}), (\Go{g1-e-3-279}{279}) on page~\Go{g1-156}{156} (see also page~\Go{g1-159}{159}), to the increase of the entropy of the system multiplied by the temperature.

It is possible to vary the construction of the cell in such a way that nitrogen or other neutral gas will not be necessary. Let the cell consist of a U-shaped tube of sufficient height, and have pure hydrogen at each pole under very unequal pressures (as of one and two atmospheres respectively) which are maintained constant by properly weighted pistons, sliding in the arms of the tube. The difference of the pressures in the gas-masses at the two electrodes must of course be balanced by the difference in the height of the two columns of acidulated water. It will hardly be doubted that such an apparatus would have an electromotive force acting in the direction of a current which would carry the hydrogen from the denser to the rarer mass. Certainly the gas could not be carried in the opposite direction by an external electromotive force without the expenditure of as much (electromotive) work as is equal to the mechanical work necessary to pump the gas from the one arm of the tube to the other. And if by any modification of the metallic electrodes (which remain unchanged by the passage of electricity) we could reduce the passive resistances to zero, so that the hydrogen could be carried reversibly from one mass to the other without finite variation of the electromotive force, the only possible value of the electromotive force would be represented by the expression $t\frac{d\eta}{de}$, as a very close approximation. It will be observed that although gravity plays an essential part in a cell of this kind by maintaining the difference of pressure in the masses of hydrogen, the electromotive force cannot possibly be ascribed to gravity, since the work done by gravity, when hydrogen passes from the denser to the rarer mass, is negative.

Again, it is entirely improbable that the electrical currents caused by differences in the concentration of solutions of salts (as in a cell containing sulphate of zinc between zinc electrodes, or sulphate of copper between copper electrodes, the solution of the salt being of unequal strength at the two electrodes), which have recently been investigated theoretically and experimentally by MM. Helmholtz and Moser,\footnote{\textit{Annalen der Physik und Chemie}, Neue Folge, Band iii, February, 1878.} are confined to cases in which the mixture of solutions of different degrees of concentration will produce heat. Yet in cases in which the mixture of more and less concentrated solutions is not
\Pg{g1-341}{341}attended with evolution or absorption of heat, the electromotive force must vanish in a cell of the kind considered, if it is determined simply by the diminution of energy in the cell. And when the mixture produces cold, the same rule would make any electromotive force impossible except in the direction which would tend to increase the difference of concentration. Such conclusions would be quite irreconcilable with the theory of the phenomena given by Professor Helmholtz.

A more striking example of the necessity of taking account of the variations of entropy in the cell in \textit{a priori} determinations of electromotive force is afforded by electrodes of zinc and mercury in a solution of sulphate of zinc. Since heat is absorbed when zinc is dissolved in mercury,\footnote{J. Regnauld, \textit{Comptes Rendus}, t. li, p.~778.} the energy of the cell is increased by a transfer of zinc to the mercury, when the temperature is maintained constant. Yet in this combination, the electromotive force acts in the direction of the current producing such a transfer.\footnote{Gaugain, \textit{Comptes Rendus}, t. xlii, p.~\Go{g1-430}{430}.} The couple presents certain anomalies when a considerable quantity of zinc is united with the mercury. The electromotive force changes its direction, so that this case is usually cited as an illustration of the principle that the electromotive force is in the direction of the current which diminishes the energy of the cell, i.e., which produces or allows those changes which are accompanied by evolution of heat when they take place directly. But whatever may be the cause of the electromotive force which has been observed acting in the direction from the amalgam through the electrolyte to the zinc (a force which according to the determinations of M. Gaugain is only one twenty-fifth part of that which acts in the reverse direction when pure mercury takes the place of the amalgam), these anomalies can hardly affect the general conclusions with which alone we are here concerned. If the electrodes of a cell are pure zinc and an amalgam containing zinc not in excess of the amount which the mercury will dissolve at the temperature of the experiment without losing its fluidity, and if the only change (other than thermal) accompanying a current is a transfer of zinc from one electrode to the other,---conditions which may not have been satisfied in all the experiments recorded, but which it is allowable to suppose in a theoretical discussion, and which certainly will not be regarded as inconsistent with the fact that heat is absorbed when zinc is dissolved in mercury,---it is impossible that the electromotive force should be in the direction of a current transferring zinc from the amalgam to the electrode of pure zinc. For, since the zinc eliminated from the amalgam by the electrolytic process might be re-dissolved directly,
\Pg{g1-342}{342}such a direction of the electromotive force would involve the possibility of obtaining an indefinite amount of electromotive work, and therefore of mechanical work, without other expenditure than that of heat at the constant temperature of the cell.

None of the cases which we have been considering involve combinations by definite proportions, and, except in the case of the cell with electrodes of mercury and zinc, the electromotive forces are quite small. It may perhaps be thought that with respect to those cells in which combinations take place by definite proportions the electromotive force may be calculated with substantial accuracy from the diminution of the energy, without regarding the variation of entropy. But the phenomena of chemical combination do not in general seem to indicate any possibility of obtaining from the combination of substances by any process whatever an amount of mechanical work which is equivalent to the heat produced by the direct union of the substances.

A kilogramme of hydrogen, for example, combining by combustion under the pressure of the atmosphere with eight kilogrammes of oxygen to form liquid water, yields an amount of heat which may be represented in round numbers by 34000 calories.\footnote{See Rühlmann's \textit{Handbuch der mechanischen Wärmetheorie}, Bd.~ii, p.~290.} We may suppose that the gases are taken at the temperature of 0$^\circ$ C., and that the water is reduced to the same temperature. \textit{But this heat cannot be obtained at any temperature desired}. A very high temperature has the effect of preventing to a greater or less extent, the combination of the elements. Thus, according to M. Sainte-Claire Deville,\footnote{\textit{Comptes Rendus}, t. lvi, p.~\Go{g1-199}{199}; and t. lxiv, 67.} the temperature obtained by the combustion of hydrogen and oxygen cannot much if at all exceed 2500$^\circ$ C., which implies that less than one-half of the hydrogen and oxygen present combine at that temperature. This relates to combustion under the pressure of the atmosphere. According to the determinations of Professor Bunsen\footnote{\textit{Pogg. Ann.}, Bd.~cxxxi (1867), p.~161.} in regard to combustion in a confined space, only one-third of a mixture of hydrogen and oxygen will form a chemical compound at the temperature of 2850$^\circ$ C. and a pressure of ten atmospheres, and only a little more than one-half when the temperature is reduced by the addition of nitrogen to 2024$^\circ$ C., and the pressure to about three atmospheres \textit{exclusive} of the part due to the nitrogen.

Now 10 calories at 2500$^\circ$ C. are to be regarded as reversibly convertible into one calorie at 4$^\circ$ C. together with the mechanical work representing the energy of 9 calories. If, therefore, all the 34000 calories obtainable from the union of hydrogen and oxygen under atmospheric pressure could be obtained at the temperature of
\Pg{g1-343}{343}2500$^\circ$ C., and no higher, we should estimate the electromotive work performed in a perfect electro-chemical apparatus in which these elements are combined or separated at ordinary temperatures and under atmospheric pressure as representing nine-tenths of the 34000 calories, and the heat evolved or absorbed in the apparatus as representing one-tenth of the 34000 calories.\footnote{These numbers are not subject to correction for the pressure of the atmosphere, since the 34000 calories relate to combustion under the same pressure.} This, of course, would give an electromotive force exactly nine-tenths as great as is obtained on the supposition that all the 34000 calories are convertible into electromotive or mechanical work. But, according to all indications, the estimate 2500$^\circ$ C. (for the temperature at which we may regard all the heat of combustion as obtainable) is far too high,\footnote{Unless the received ideas concerning the behavior of gases at high temperatures are quite erroneous, it is possible to indicate the general character of a process (involving at most only such difficulties as are neglected in theoretical discussions) by which water may be converted into separate masses of hydrogen and oxygen without other expenditure than that of an amount of heat equal to the difference of energy of the matter in the two states and supplied at a temperature far below 2500$^\circ$ C. The essential parts of the process would be (1) vaporizing the water and heating it to a temperature at which a considerable part will be dissociated, (2) the partial separation of the hydrogen and oxygen by filtration, and (\Go{g1-e-3-3}{3}) the cooling of both gaseous masses until the vapor they contain is condensed. A little calculation will show that in a continuous process all the heat obtained in the operation of cooling the products of filtration could be utilized in heating fresh water.} and we must regard the theoretical value of the electromotive force necessary to electrolyze water as considerably less than nine-tenths of the value obtained on the supposition that it is necessary for the electromotive agent to supply all the energy necessary for the process.

The case is essentially the same with respect to the electrolysis of hydrochloric acid, which is probably a more typical example of the process than the electrolysis of water. The phenomenon of dissociation is equally marked, and occurs at a much lower temperature, more than half of the gas being dissociated at 1400$^\circ$ C.\footnote{Sainte-Claire Deville, \textit{Comptes Rendus}, t. lxiv, p.~\Go{g1-67}{67}.} And the heat which is obtained by the combination of hydrochloric acid gas with water, especially with water which already contains a considerable quantity of the acid, is probably only to be obtained at temperatures comparatively low. This indicates that the theoretical value of the electromotive force necessary to electrolyze this acid (i.e., the electromotive force which would be necessary in a reversible electro-chemical apparatus) must be very much less than that which could perform in electromotive work the equivalent of all the heat evolved in the combination of hydrogen, chlorine and water to form the liquid submitted to electrolysis. This presumption, based upon
\Pg{g1-344}{344}the phenomena exhibited in the direct combination of the substances, is corroborated by the experiments of M. Favre, who has observed an absorption of heat in the cell in which this acid was electrolyzed.\footnote{See \textit{Mémoires des Savants Étrangers}, sér. 2, t. xxv, no. 1, p.~\Go{g1-142}{142}; or \textit{Comptes Rendus}, t. lxxiii, p.~973. The figures obtained by M. Favre will be given hereafter, in connection with others of the same nature.} The electromotive work expended must therefore have been less than the increase of energy in the cell.

In both cases of composition in definite proportions which we have considered, the compound has more entropy than its elements, and the difference is by no means inconsiderable. This appears to be the rule rather than the exception with respect to compounds which have less energy than their elements. Yet it would be rash to assert that it is an invariable rule. And when one substance is substituted for another in a compound, we may expect great diversity in the relations of energy and entropy.

In some cases there is a striking correspondence between the electromotive force of a cell and the rate of diminution of its energy per unit of electricity transmitted, the temperature remaining constant. A Daniell's cell is a notable example of this correspondence. It may perhaps be regarded as a very significant case, since of all cells in common use, it has the most constant electromotive force, and most nearly approaches the condition of reversibility. If we apply our previous notation (compare (\Go{g1-e-3-691}{691})) with the substitution of finite for infinitesimal differences to the determinations of M. Favre,\footnote{See \textit{Mém. Savants Étrang.}, loc. cit., p.~90; or \textit{Comptes Rendus}, t. lxix, p.~35, where the numbers are slightly different.} estimating energy in calories, we have for each equivalent (32.6 kilogrammes) of zinc dissolved
\[(V'' - V')\Delta e = \text{24327}^{\text{cal.}},\quad \Delta \epsilon = -\text{25394}^{\text{cal.}},\quad \Delta Q = -\text{1067}^{\text{cal.}}.\]
It will be observed that the electromotive work performed by the cell is about four per cent. less than the diminution of energy in the cell.\footnote{A comparison of the experiments of different physicists has in some cases given a much closer correspondence. See Wiedemann's \textit{Galvanismus}, etc., 2\textsuperscript{te} Auflage, Bd.~ii, §§~1117, 1118.} The value of $\Delta Q$, which, when negative, represents the heat evolved in the cell when the external resistance of the circuit is very great, was determined by direct measurement, and does not appear to have been corrected for the resistance of the cell. This correction would diminish the value of $-\Delta Q$, and increase that of $(V'' - V')\Delta e$, which was obtained by subtracting $-\Delta Q$ from $-\Delta \epsilon$.

It appears that under certain conditions neither heat nor cold is produced in a Grove's cell. For M. Favre has found that with different degrees of concentration of the nitric acid sometimes heat
\Pg{g1-345}{345}and sometimes cold is produced.\footnote{\textit{Mém Savants Étrang.,} loc. cit., p.~93; or \textit{Comptes Rendus,} t. lxix, p.~37, and t. lxxiii, p.~893.} When neither is produced, of course the electromotive force of the cell is exactly equal to its diminution of energy per unit of electricity transmitted. But such a coincidence is far less significant than the fact that an absorption of heat has been observed. With acid containing about seven equivalents of water $(\text{HNO}_{6} + \text{7HO}) [\text{HNO}_{3} + 3\tfrac{1}{2}\text{H}_{2}\text{O}]$, M. Favre has found
\[(V'' - V')\Delta e = 46781^{\text{cal.}},\quad \Delta \epsilon = -41824^{\text{cal.}},\quad \Delta Q = 4957^{\text{cal.}};\]
and with acid containing about one equivalent of water
\[\begin{array}{@{}L@{}}(\text{HNO}_{6} + \text{HO}) [\text{HNO}_{3} + \tfrac{1}{2}\text{H}_{2}\text{O}], \\\noalign{\vskip 5pt} (V'' - V')\Delta e = 49847^{\text{cal.}},\quad \Delta \epsilon = -52714^{\text{cal.}},\quad \Delta Q = -2867^{\text{cal.}}.\end{array}\]
In the first example, it will be observed that the quantity of heat absorbed in the cell is not small, and that the electromotive force is nearly one-eighth greater than can be accounted for by the diminution of energy in the cell.

This absorption of heat in the cell he has observed in other cases, in which the chemical processes are much more simple.

For electrodes of cadmium and platinum in hydrochloric acid his experiments give\footnote{\textit{Comptes Rendus}, t. lxviii, p. 1305. The total heat obtained in the whole circuit (including the cell) when all the electromotive work is turned into heat, was ascertained by direct experiment. This quantity, 7968 calories, is evidently represented by $(V'' - V')\Delta e - \Delta Q$, also by $-\Delta e + \Delta W_{\text{P}}$. (See (\Go{g1-e-3-691}{691}).) The value of $(V'' - V')\Delta e$ is obtained by adding $\Delta Q$, and that of $-\Delta \epsilon$ by adding $-\Delta W_{\text{P}}$, which is easily estimated, being determined by the evolution of one kilogramme of hydrogen.}
\[\begin{aligned} (V'' - V')\Delta e & = 9256^{\text{cal.}}, & \Delta \epsilon &= -8258^{\text{cal.}}, \\ \Delta W_{\text{P}} & = -290^{\text{cal.}}, \qquad & \Delta Q &= 1288^{\text{cal.}}. \end{aligned}\]
In this case the electromotive force is nearly one-sixth greater than can be accounted for by the diminution of energy in the cell with the work done against the pressure of the atmosphere.

For electrodes of zinc and platinum in the same acid one series of
experiments gives\footnote{\textit{Ibid.}}
\[\begin{aligned} (V'' - V')\Delta e & = 16950^{\text{cal.}}, & \Delta \epsilon &= -16189^{\text{cal.}}, \\ \Delta W_{\text{P}} & = -290^{\text{cal.}}, \qquad & \Delta Q &= 1051^{\text{cal.}}; \end{aligned}\]
and a later series,\footnote{\textit{Mém. Savants Étrang.}, loc. cit., p.~145.}
\[\begin{aligned} (V'' - V')\Delta e & = 16738^{\text{cal.}}, & \Delta \epsilon &= -17702^{\text{cal.}}, \\ \Delta W_{\text{P}} & = -290^{\text{cal.}}, \qquad & \Delta Q &= -674^{\text{cal.}}. \end{aligned}\]

In the electrolysis of hydrochloric acid in a cell with a porous partition, he has found\footnote{\textit{Ibid.}, p.~142.}
\[(V' - V'')\Delta e = 34825^{\text{cal.}}\quad \Delta Q = 2113^{\text{cal.}},\]
\Pg{g1-346}{346}whence
\[\Delta \epsilon - \Delta W_{\text{P}} = 36938.\]
We cannot assign a precise value to $\Delta W_{\text{P}}$, since the quantity of chlorine which was evolved in the form of gas is not stated. But the value of $-\Delta W_{\text{P}}$ must lie between 290\textsuperscript{cal.} and 580\textsuperscript{cal.}, probably nearer to the former.

The great difference in the results of the two series of experiments relating to electrodes of zinc and platinum in hydrochloric acid is most naturally explained by supposing some difference in the conditions of the experiment, as in the concentration of the acid, or in the extent to which the substitution of zinc for hydrogen took place.\footnote{It should perhaps be stated that in his extended memoir published in 1877 in the \textit{Mémoires des Savants Étrangers,} in which he has presumably collected those results of his experiments which he regards as most important and most accurate, M. Favre does not mention the absorption of heat in a cell of this kind, or in the similar cell in which cadmium takes the place of zinc. This may be taken to indicate a decided preference for the later experiments which showed an evolution of heat. Whatever the ground of this preference may have been, it can hardly destroy the significance of the absorption of heat, which was a matter of direct observation in repeated experiments. See \textit{Comptes Rendus,} t. lxviii, p. 1305.} That which it is important for us to observe in all these cases is that there are conditions under which heat is absorbed in a galvanic or electrolytic cell, so that the galvanic cell has a greater electromotive force than can be accounted for by the diminution of its energy, and the operation of electrolysis requires a less electromotive force than would be calculated from the increase of energy in the cell,---especially when the work done against the pressure of the atmosphere is taken into account.

It should be noticed that in all these experiments the quantity represented by $\Delta Q$ (which is the critical quantity with respect to the point at issue) was determined by direct measurement of the heat absorbed or evolved by the cell when placed alone in a calorimeter. The resistance of the circuit was made so great by a rheostat placed outside of the calorimeter that the resistance of the cell was regarded as insignificant in comparison, and no correction appears to have been made in any case for this resistance. With exception of the error due to this circumstance, which would in all cases diminish the heat absorbed in the cell (or increase the heat evolved), the probable error of $\Delta Q$ must be very small in comparison with that of $(V' - V'')\Delta e$, or with that of $\Delta \epsilon$, which were in general determined by the comparison of different calorimetrical measurements, involving very much greater quantities of heat.

In considering the numbers which have been cited, we should remember that when hydrogen is evolved as gas the process is in general very far from reversible. In a perfect electrochemical
\Pg{g1-347}{347}apparatus, the same changes in the cell would yield a much greater amount of electromotive work, or absorb a much less amount. In either case, the value of $\Delta Q$ would be much greater than in the imperfect apparatus, the difference being measured perhaps by thousands of calories.\footnote{Except in the case of the Grove's cell, in which the reactions are quite complicated, the absorption of heat is most marked in the electrolysis of hydrochloric acid. The latter case is interesting, since the experiments confirm the presumption afforded by the behavior of the substances in other circumstances. (See page~\Go{g1-343}{343}.) In addition to the circumstances mentioned above tending to diminish the observed absorption of heat, the following, which are peculiar to this case, should be noticed.\par The electrolysis was performed in a cell with a porous partition, in order to prevent the chlorine and hydrogen dissolved in the liquid from coming in contact with each other. It had appeared in a previous series of experiments (\textit{Mém. Savants Étrang.}, loc. cit., p.~131; or \textit{Comptes Rendus,} t. lxvi, p. 1231), that a very considerable amount of heat might be produced by the chemical union of the gases in solution. In a cell without partition, instead of an absorption, an evolution of heat took place, which sometimes exceeded 5000 calories. If, therefore, the partition did not perfectly perform its office, this could only cause a diminution in the value of $\Delta Q$.\par A large part at least of the chlorine appears to have been absorbed by the electrolytic fluid. It is probable that a slight difference in the circumstances of the experiment---a diminution of pressure, for example,---might have caused the greater part of the chlorine to be evolved as gas, without essentially affecting the electromotive force. The solution of chlorine in water presents some anomalies, and may be attended with complex reactions, but it appears to be always attended with a very considerable evolution of heat. (See Berthelot, \textit{Comptes Rendus}, t. lxxvi, p. 1514.) If we regard the evolution of the chlorine in the form of gas as the normal process, we may suppose that the absorption of heat in the cell was greatly diminished by the retention of the chlorine in solution.\par Under certain circumstances, oxygen is evolved in the electrolysis of dilute hydrochloric acid. It does not appear that this took place to any considerable extent in the experiments which we are considering. But so far as it may have occurred, we may regard it as a case of the electrolysis of water. The significance of the fact of the absorption of heat is not thereby affected.}

It often occurs in a galvanic or electrolytic cell that an ion which is set free at one of the electrodes appears in part as gas, and is in part absorbed by the electrolytic fluid, and in part absorbed by the electrode. In such cases, a slight variation in the circumstances, which would not sensibly affect the electromotive force, would cause all of the ion to be disposed of in one of the three ways mentioned, if the current were sufficiently weak. This would make a considerable difference in the variation of energy in the cell, and the electromotive force cannot certainly be calculated from the variation of energy alone in all these cases. The correction due to the work performed against the pressure of the atmosphere when the ion is set free as gas will not help us in reconciling these differences. It will appear on consideration that this correction will in general increase the discordance in the values of the electromotive force. Nor does it distinctly appear which of these cases is to be regarded
\Pg{g1-348}{348}as normal and which are to be rejected as involving secondary processes.\footnote{It will be observed that in using the formulæ (\Go{g1-e-3-694}{694}) and (\Go{g1-e-3-696}{696}) we do not have to make any distinction between \textit{primary} and \textit{secondary} processes. The only limitation to the generality of these formulæ depends upon the \textit{reversibility} of the processes, and this limitation does not apply to (\Go{g1-e-3-696}{696}).}

If in any case secondary processes are excluded, we should expect it to be when the ion is identical in substance with the electrode upon which it is deposited, or from which it passes into the electrolyte. But even in this case we do not escape the difficulty of the different forms in which the substance may appear. If the temperature of the experiment is at the melting point of a metal which forms the ion and the electrode, a slight variation of temperature will cause the ion to be deposited in the solid or in the liquid state, or, if the current is in the opposite direction, to be taken up from a solid or from a liquid body. Since this will make a considerable difference in the variation of energy, we obtain different values for the electromotive force above and below the melting point of the metal, unless we also take account of the variations of entropy. Experiment does not indicate the existence of any such difference,\footnote{M. Raoult has experimented with a galvanic element having an electrode of bismuth in contact with phosphoric acid containing phosphate of bismuth in solution. (See \textit{Comptes Rendus}, t. lxviii, p.~643.) Since this metal absorbs in melting 12.64 calories per kilogramme or 885 calories per equivalent (70\textsuperscript{kil.}), while a Daniell's cell yields about 24000 calories of electromotive work per equivalent of metal, the solid or liquid state of the bismuth ought to make a difference of electromotive force represented by .037 of a Daniell's cell, if the electromotive force depended simply upon the energy of the cell. But in M. Raoult's experiments no sudden change of electromotive force was manifested at the moment when the bismuth changed its state of aggregation. In fact, a change of temperature in the electrode from about fifteen degrees above to about fifteen degrees below the temperature of fusion only occasioned a variation of electromotive force equal to .002 of a Daniell's cell.\par Experiments upon lead and tin gave similar results.} and when we take account of variations of entropy, as in equation (\Go{g1-e-3-694}{694}), it is apparent that there ought not to be any, the terms $\frac{d\epsilon}{de}$ and $t\frac{d\eta}{de}$ being both affected by the same difference, viz., the heat of fusion of an electrochemical equivalent of the metal. In fact, if such a difference existed, it would be easy to devise arrangements by which the heat yielded by a metal in passing from the liquid to the solid state could be transformed into electromotive work (and therefore into mechanical work) without other expenditure.

The foregoing examples will be sufficient, it is believed, to show the necessity of regarding other considerations in determining the electromotive force of a galvanic or electrolytic cell than the variation of its energy alone (when its temperature is supposed to remain constant), or corrected only for the work which may be done by external
\Pg{g1-349}{349}pressures or by gravity. But the relations expressed by (\Go{g1-e-3-693}{693}), (\Go{g1-e-3-694}{694}), and (\Go{g1-e-3-696}{696}) may be put in a briefer form.

If we set, as on page~\Go{g1-89}{89},
\[\psi = \epsilon - t\eta,\]
we have, for any constant temperature,
\[d\psi = d\epsilon - td\eta ;\]
and for any perfect electro-chemical apparatus, the temperature of which is maintained constant,
\[V'' - V' = -\frac{d\psi}{de} + \frac{dW_{\text{G}}}{de} + \frac{dW_{\text{P}}}{de}; \tag*{\EqT{g1-e-3-697}(697)}\]
and for any cell whatever, when the temperature is maintained uniform and constant,
\[(V'' - V')de \leqq -d\psi + dW_{\text{G}} + dW_{\text{P}}. \tag*{\EqT{g1-e-3-698}(698)}\]

In a cell of any ordinary dimensions, the work done by gravity, as well as the inequalities of pressure in different parts of the cell may be neglected. If the pressure as well as the temperature is maintained uniform and constant, and we set, as on page~\Go{g1-91}{91},
\[\zeta = \epsilon - t\eta + pv,\]
where $p$ denotes the pressure in the cell, and $v$ its total volume (including the products of electrolysis), we have
\[d\zeta = d\epsilon - td\eta + pdv,\]
and for a perfect electro-chemical apparatus,
\[V'' - V' = -\frac{d\zeta}{de}, \tag*{\EqT{g1-e-3-699}(699)}\]
or for any cell,
\[(V'' - V')de \leqq -d\zeta . \tag*{\EqT{g1-e-3-700}(700)}\]

\SecH{g1-3-s50}{\Pg{g1-350}{350}SYNOPSIS OF SUBJECTS TREATED.}

\SynLine{0mm}{\textsc{Preliminary Remark} on the rôle of energy and entropy in the theory of thermodynamic systems,}{\Go{g1-55}{55}}

\SynHead{\textsc{criteria of equilibrium and stability.}}

\SynLine{0mm}{Criteria enunciated,}{\Go{g1-56}{56}}

\SynLine{0mm}{Meaning of the term \textit{possible variations},}{\Go{g1-57}{57}}

\SynLine{0mm}{Passive resistances,}{\Go{g1-58}{58}}

\SynLine{0mm}{Validity of the criteria,}{\Go{g1-58}{58}}

\SynHead{\textsc{the conditions of equilibrium for heterogeneous masses in contact, when uninfluenced by gravity, electricity, distortion of the solid masses, or capillary tensions.}}

\SynLine{0mm}{Statement of the problem,}{\Go{g1-62}{62}}

\SynLine{0mm}{Conditions relating to equilibrium between the initially existing homogeneous parts of the system,}{\Go{g1-62}{62}}

\SynLine{5mm}{Meaning of the term \textit{homogeneous},}{\Go{g1-63}{63}}

\SynLine{5mm}{Variation of the energy of a homogeneous mass,}{\Go{g1-63}{63}}

\SynLine{5mm}{Choice of substances to be regarded as components.---Actual and possible components,}{\Go{g1-63}{63}}

\SynLine{5mm}{Deduction of the particular conditions of equilibrium when all parts of the system have the same components,}{\Go{g1-64}{64}}

\SynLine{5mm}{Definition of the potentials for the component substances in the various homogeneous masses,}{\Go{g1-65}{65}}

\SynLine{5mm}{Case in which certain substances are only possible components in a part of the system,}{\Go{g1-66}{66}}

\SynLine{5mm}{Form of the particular conditions of equilibrium when there are relations of convertibility between the substances which are regarded as the components of the different masses,}{\Go{g1-67}{67}}

\SynLine{0mm}{Conditions relating to the possible formation of masses unlike any previously existing,}{\Go{g1-70}{70}}

\SynLine{5mm}{Very small masses cannot be treated by the same method as those of considerable size,}{\Go{g1-75}{75}}

\SynLine{5mm}{Sense in which formula (\Go{g1-e-3-52}{52}) may be regarded as expressing the condition sought,}{\Go{g1-75}{75}}

\SynLine{5mm}{Condition (\Go{g1-e-3-53}{53}) is always sufficient for equilibrium, but not always necessary,}{\Go{g1-77}{77}}

\SynLine{5mm}{A mass in which this condition is not satisfied, is at least \textit{practically} unstable, (This condition is farther discussed under the head of \textit{Stability}. See p.~\Go{g1-100}{100}.)}{\Go{g1-79}{79}}

\SynLine{0mm}{Effect of solidity of any part of the system,}{\Go{g1-79}{79}}

\SynLine{0mm}{Effect of additional equations of condition,}{\Go{g1-82}{82}}

\SynLine{0mm}{Effect of a diaphragm,---equilibrium of osmotic forces,}{\Go{g1-83}{83}}

\SynHead{\textsc{fundamental equations.}}

\SynLine{0mm}{Definition and properties,}{\Go{g1-85}{85}}

\SynLine{0mm}{Concerning the quantities $\psi$, $\chi$, $\zeta$,}{\Go{g1-89}{89}}

\SynLine{5mm}{Expression of the criterion of equilibrium by means of the quantity $\psi$,}{\Go{g1-90}{90}}

\SynLine{5mm}{Expression of the criterion of equilibrium in certain cases by means of the quantity $\zeta$,}{\Go{g1-91}{91}}

\SynHead{\textsc{potentials.}}

\SynLine{0mm}{The value of a potential for a substance in a given mass is not dependent on the other substances which may be chosen to represent the composition of the mass,}{\Go{g1-92}{92}}

\SynLine{0mm}{Potentials defined so as to render this property evident,}{\Go{g1-93}{93}}
\SynLine{0mm}{\Pg{g1-351}{351}In the same homogeneous mass we may distinguish the potentials for an indefinite number of substances, each of which has a perfectly determined value. Between the potentials for different substances in the same homogeneous mass the same equations will subsist as between the units of these substances,}{\Go{g1-93}{93}}

\SynLine{0mm}{The values of potentials depend upon the arbitrary constants involved in the definition of the energy and entropy of each elementary substance,}{\Go{g1-95}{95}}

\SynHead{\textsc{coexistent phases.}}

\SynLine{0mm}{Definition of \textit{phases}---of \textit{coexistent phases},}{\Go{g1-96}{96}}

\SynLine{0mm}{Number of the independent variations which are possible in a system of coexistent phases,}{\Go{g1-96}{96}}

\SynLine{5mm}{Case of $n$+1 coexistent phases,}{\Go{g1-97}{97}}

\SynLine{5mm}{Cases of a less number of coexistent phases,}{\Go{g1-99}{99}}

\SynHead{\textsc{internal stability of homogeneous fluids as indicated by fundamental equations.}}

\SynLine{0mm}{General condition of absolute stability,}{\Go{g1-100}{100}}

\SynLine{0mm}{Other forms of the condition,}{\Go{g1-104}{104}}

\SynLine{0mm}{Stability in respect to continuous changes of phase,}{\Go{g1-105}{105}}

\SynLine{5mm}{Conditions which characterize the limits of stability in this respect,}{\Go{g1-112}{112}}

\SynHead{\textsc{geometrical illustrations.}}

\SynLine{0mm}{Surfaces in which the composition of the body represented is constant,}{\Go{g1-115}{115}}

\SynLine{0mm}{Surfaces and curves in which the composition of the body represented is variable and its temperature and pressure are constant,}{\Go{g1-118}{118}}

\SynHead{\textsc{critical phases.}}

\SynLine{0mm}{Definition,}{\Go{g1-129}{129}}

\SynLine{0mm}{Number of independent variations which are possible for a critical phase while remaining such,}{\Go{g1-130}{130}}

\SynLine{0mm}{Analytical expression of the conditions which characterize critical phases.---Situation of critical phases with respect to the limits of stability,}{\Go{g1-130}{130}}

\SynLine{0mm}{Variations which are possible under different circumstances in the condition of a mass initially in a critical phase,}{\Go{g1-132}{132}}

\SynLine{0mm}{\textsc{on the values of the potentials when the quantity of one of the components is very small.}}{\Go{g1-135}{135}}

\SynHead{\textsc{on certain points relating to the molecular constitution of bodies.}}

\SynLine{0mm}{Proximate and ultimate components,}{\Go{g1-138}{138}}

\SynLine{0mm}{Phases of dissipated energy,}{\Go{g1-140}{140}}

\SynLine{0mm}{Catalysis,---perfect catalytic agent,}{\Go{g1-141}{141}}

\SynLine{0mm}{A fundamental equation for phases of dissipated energy may be formed from the more general form of the fundamental equation,}{\Go{g1-142}{142}}

\SynLine{0mm}{The phases of dissipated energy may sometimes be the only phases the existence of which can be experimentally verified,}{\Go{g1-142}{142}}

\SynHead{\textsc{the conditions of equilibrium for heterogeneous masses under the influence of gravity.}}

\SynHead{The problem is treated by two different methods:}

\SynLine{5mm}{The elements of volume are regarded as variable,}{\Go{g1-144}{144}}

\SynLine{5mm}{The elements of volume are regarded as fixed,}{\Go{g1-147}{147}}

\SynHead{\textsc{fundamental equations of ideal gases and gas-mixtures.}}

\SynLine{0mm}{Ideal gas,}{\Go{g1-150}{150}}

\SynLine{0mm}{Ideal gas-mixture---Dalton's Law,}{\Go{g1-154}{154}}

\SynLine{0mm}{Inferences in regard to potentials in liquids and solids,}{\Go{g1-164}{164}}

\SynLine{0mm}{Considerations relating to the increase of entropy due to the mixture of gases by diffusion,}{\Go{g1-165}{165}}
\SynLine{0mm}{\Pg{g1-352}{352}The phases of dissipated energy of an ideal gas-mixture with components which are chemically related,}{\Go{g1-168}{168}}

\SynLine{0mm}{Gas-mixtures with convertible components,}{\Go{g1-172}{172}}

\SynLine{5mm}{Case of peroxide of nitrogen,}{\Go{g1-175}{175}}

\SynLine{5mm}{Fundamental equations for the phases of equilibrium,}{\Go{g1-182}{182}}

\SynHead{\textsc{solids.}}

\SynLine{0mm}{The conditions of internal and external equilibrium for solids in contact with fluids with regard to all possible states of strain,}{\Go{g1-184}{184}}

\SynLine{5mm}{Strains expressed by nine differential coefficients,}{\Go{g1-185}{185}}

\SynLine{5mm}{Variation of energy in an element of a solid,}{\Go{g1-186}{186}}

\SynLine{5mm}{Deduction of the conditions of equilibrium,}{\Go{g1-187}{187}}

\SynLine{5mm}{Discussion of the condition which relates to the dissolving of the solid,}{\Go{g1-193}{193}}

\SynLine{0mm}{Fundamental equations for solids,}{\Go{g1-201}{201}}

\SynLine{0mm}{Concerning solids which absorb fluids,}{\Go{g1-215}{215}}

\SynHead{\textsc{theory of capillarity.}}

\SynHead{\textit{Surfaces of discontinuity between fluid masses.}}

\SynLine{0mm}{Preliminary notions.---Surfaces of discontinuity.---Dividing surface,}{\Go{g1-219}{219}}

\SynLine{0mm}{Discussion of the problem.---The particular conditions of equilibrium for contiguous masses relating to temperature and the potentials which have already been obtained are not invalidated by the influence of the surface of discontinuity.---Superficial energy and entropy.---Superficial densities of the component substances.---General expression for the variation of the superficial energy.---Condition of equilibrium relating to the pressures in the contiguous masses,}{\Go{g1-219}{219}}

\SynLine{0mm}{Fundamental equations for surfaces of discontinuity between fluid masses,}{\Go{g1-229}{229}}

\SynLine{5mm}{Experimental determination of the same,}{\Go{g1-231}{231}}

\SynLine{5mm}{Fundamental equations for plane surfaces,}{\Go{g1-233}{233}}

\SynHead{Stability of surfaces of discontinuity---}

\SynLine{5mm}{(1) with respect to changes in the nature of the surface,}{\Go{g1-237}{237}}

\SynLine{5mm}{(2) with respect to changes in which the form of the surface is varied,}{\Go{g1-242}{242}}

\SynLine{0mm}{On the possibility of the formation of a fluid of different phase within any homogeneous fluid,}{\Go{g1-252}{252}}

\SynLine{0mm}{On the possible formation at the surface where two different homogeneous fluids meet of a fluid of different phase from either,}{\Go{g1-258}{258}}

\SynLine{0mm}{Substitution of pressures for potentials in fundamental equations for surfaces,}{\Go{g1-264}{264}}

\SynLine{0mm}{Thermal and mechanical relations pertaining to the extension of surfaces of discontinuity,}{\Go{g1-269}{269}}

\SynLine{0mm}{Impermeable films,}{\Go{g1-275}{275}}

\SynLine{0mm}{The conditions of internal equilibrium for a system of heterogeneous fluid masses without neglect of the influence of the surfaces of discontinuity or of gravity,}{\Go{g1-276}{276}}

\SynLine{5mm}{Conditions of stability,}{\Go{g1-285}{285}}

\SynLine{0mm}{On the possibility of the formation of a new surface of discontinuity where several surfaces of discontinuity meet,}{\Go{g1-287}{287}}

\SynLine{0mm}{The conditions of stability for fluids relating to the formation of a new phase at a line in which three surfaces of discontinuity meet,}{\Go{g1-289}{289}}

\SynLine{0mm}{The conditions of stability for fluids relating to the formation of a new phase at a point where the vertices of four different masses meet,}{\Go{g1-297}{297}}

\SynLine{0mm}{Liquid films,}{\Go{g1-300}{300}}

\SynLine{5mm}{Definition of an element of the film,}{\Go{g1-300}{300}}

\SynLine{5mm}{Each element may generally be regarded as in a state of equilibrium.---Properties of an element in such a state and sufficiently thick for its interior to have the properties of matter in mass.---Conditions under which an extension of the film will not cause an increase of tension.---When the film has more than one component which does not belong to the contiguous masses, extension will in general cause an increase of tension.---Value of the elasticity of the film deduced from the fundamental equations of the surfaces and masses.---Elasticity manifest to observation,}{\Go{g1-300}{300}}

\SynLine{5mm}{The elasticity of a film does not vanish at the limit at which its interior ceases to have the properties of matter in mass, but a certain kind of instability is developed,}{\Go{g1-305}{305}}

\SynLine{5mm}{Application of the conditions of equilibrium already deduced for a system under the influence of gravity (pages~\Go{g1-281}{281}, \Go{g1-282}{282}) to the case of a liquid film,}{\Go{g1-305}{305}}

\SynLine{5mm}{Concerning the formation of liquid films and the processes which lead to their destruction.---Black spots in films of soap-water,}{\Go{g1-307}{307}}

\SynHead{\Pg{g1-353}{353}\textit{Surfaces of discontinuity between solids and fluids.}}

 \SynLine{0mm}{Preliminary notions,}{\Go{g1-314}{314}}

\SynLine{0mm}{Conditions of equilibrium for isotropic solids,}{\Go{g1-316}{316}}

\SynLine{5mm}{Effect of gravity,}{\Go{g1-319}{319}}

\SynLine{0mm}{Conditions of equilibrium in the case of crystals,}{\Go{g1-320}{320}}

\SynLine{5mm}{Effect of gravity,}{\Go{g1-323}{323}}

\SynLine{5mm}{Limitations,}{\Go{g1-323}{323}}

\SynLine{0mm}{Conditions of equilibrium for a line at which three different masses meet, one of which is solid,}{\Go{g1-326}{326}}

\SynLine{0mm}{General relations,}{\Go{g1-328}{328}}

\SynLine{0mm}{Another method and notation,}{\Go{g1-328}{328}}

\SynHead{\textsc{electromotive force.}}

\SynLine{0mm}{Modification of the conditions of equilibrium by electromotive force,}{\Go{g1-331}{331}}

\SynLine{5mm}{Equation of fluxes.---Ions.---Electro-chemical equivalents,}{\Go{g1-331}{331}}

\SynLine{5mm}{Conditions of equilibrium,}{\Go{g1-332}{332}}

\SynLine{5mm}{Four cases,}{\Go{g1-333}{333}}

\SynLine{5mm}{Lippmann's electrometer,}{\Go{g1-336}{336}}

\SynLine{5mm}{Limitations due to passive resistances,}{\Go{g1-337}{337}}

\SynLine{0mm}{General properties of a perfect electro-chemical apparatus,}{\Go{g1-338}{338}}

\SynLine{5mm}{Reversibility the test of perfection,}{\Go{g1-338}{338}}

\SynLine{5mm}{Determination of the electromotive force from the changes which take place in the cell.---Modification of the formula for the case of an imperfect apparatus,}{\Go{g1-338}{338}}

\SynLine{5mm}{When the temperature of the cell is regarded as constant, it is not allowable to neglect the variation of entropy due to heat absorbed or evolved.---This is shown by a Grove's gas battery charged with hydrogen and nitrogen,}{\Go{g1-339}{339}}

\SynLine{10mm}{by the currents caused by differences in the concentration of the electrolyte,}{\Go{g1-340}{340}}

\SynLine{10mm}{and by electrodes of zinc and mercury in a solution of sulphate of zinc,}{\Go{g1-341}{341}}

\SynLine{5mm}{That the same is true when the chemical processes take place by definite proportions is shown by \textit{a priori} considerations based on the phenomena exhibited in the direct combination of the elements of water or of hydrochloric acid,}{\Go{g1-342}{342}}

\SynLine{10mm}{and by the absorption of heat which M. Favre has in many cases observed in a galvanic or electrolytic cell,}{\Go{g1-345}{345}}

\SynLine{5mm}{The different physical states in which the ion is deposited do not affect the value of the electromotive force, if the phases are coexistent.---Experiments of M. Raoult,}{\Go{g1-347}{347}}

\SynLine{5mm}{Other formulæ for the electromotive force,}{\Go{g1-349}{349}}

\PaperH{g1-paper-4}{\Pg{g1-354}{354}IV.}{ON THE EQUILIBRIUM OF HETEROGENEOUS SUBSTANCES.}{\textsc{Abstract of the Preceding Paper by the Author.}\\[2pt] First printed in the \textit{American Journal of Science}, third series, vol.~16, pp.~441--458 (December 1878).}

\textsc{It} is an inference naturally suggested by the general increase of entropy which accompanies the changes occurring in any isolated material system that when the entropy of the system has reached a maximum, the system will be in a state of equilibrium. Although this principle has by no means escaped the attention of physicists, its importance does not appear to have been duly appreciated. Little has been done to develop the principle as a foundation for the general theory of thermodynamic equilibrium.

The principle may be formulated as follows, constituting a criterion of equilibrium:---

I. \textit{For the equilibrium of any isolated system it is necessary and sufficient that in all possible variations of the state of the system which do not alter its energy, the variation of its entropy shall either vanish or be negative.}

The following form, which is easily shown to be equivalent to the preceding, is often more convenient in application:---

II. \textit{For the equilibrium of any isolated system it is necessary and sufficient that in all possible variations of the state of the system which do not alter its entropy, the variation of its energy shall either vanish or be positive.}

If we denote the energy and entropy of the system by $\epsilon$ and $\eta$ respectively, the criterion of equilibrium may be expressed by either of the formulæ
\[(\delta \eta)_{\epsilon}\leqq 0, \tag*{\EqT{g1-e-4-1}(1)}\]
\[(\delta \epsilon)_{\eta}\geqq 0. \tag*{\EqT{g1-e-4-2}(2)}\]

Again, if we assume that the temperature of the system is uniform, and denote its absolute temperature by $t$, and set
\[\psi = \epsilon - t\eta, \tag*{\EqT{g1-e-4-3}(3)}\]
the remaining conditions of equilibrium may be expressed by the formula
\[(\delta \psi)_{t}\geqq 0, \tag*{\EqT{g1-e-4-4}(4)}\]
\Pg{g1-355}{355}the suffixed letter, as in the preceding cases, indicating that the quantity which it represents is constant. This condition, in connection with that of uniform temperature, may be shown to be equivalent to (\Go{g1-e-4-1}{1}) or (\Go{g1-e-4-2}{2}). The difference of the values of $\psi$ for two different states of the system which have the same temperature represents the work which would be expended in bringing the system from one state to the other by a reversible process and without change of temperature.

If the system is incapable of thermal changes, like the systems considered in theoretical mechanics, we may regard the entropy as having the constant value zero. Conditions (\Go{g1-e-4-2}{2}) and (\Go{g1-e-4-4}{4}) may then be written
\[\delta\epsilon \geqq 0,\quad \delta\psi \geqq 0,\]
and are obviously identical in signification, since in this case $\psi = \epsilon$.

Conditions (\Go{g1-e-4-2}{2}) and (\Go{g1-e-4-4}{4}), as criteria of equilibrium, may therefore both be regarded as extensions of the criterion employed in ordinary statics to the more general case of a thermodynamic system. In fact, each of the quantities $-\epsilon$ and $-\psi$ (relating to a system without sensible motion) may be regarded as a kind of force-function for the system,---the former as the force-function \textit{for constant entropy} (i.e., when only such states of the system are considered as have the same entropy), and the latter as the force-function \textit{for constant temperature} (i.e., when only such states of the system are considered as have the same uniform temperature).

In the deduction of the particular conditions of equilibrium for any system, the general formula (\Go{g1-e-4-4}{4}) has an evident advantage over (\Go{g1-e-4-1}{1}) or (\Go{g1-e-4-2}{2}) with respect to the brevity of the processes of reduction, since the limitation of constant temperature applies to every part of the system taken separately, and diminishes by one the number of independent variations in the state of these parts which we have to consider. Moreover, the transition from the systems considered in ordinary mechanics to thermodynamic systems is most naturally made by this formula, since it has always been customary to apply the principles of theoretical mechanics to real systems on the supposition (more or less distinctly conceived and expressed) that the temperature of the system remains constant, the mechanical properties of a thermodynamic system maintained at a constant temperature being such as might be imagined to belong to a purely mechanical system, and admitting of representation by a force-function, as follows directly from the fundamental laws of thermodynamics.

Notwithstanding these considerations, the author has preferred in general to use condition (\Go{g1-e-4-2}{2}) as the criterion of equilibrium, believing that it would be useful to exhibit the conditions of equilibrium of thermodynamic systems in connection with those quantities which
\Pg{g1-356}{356}are most simple and most general in their definitions, and which appear most important in the general theory of such systems. The slightly different form in which the subject would develop itself, if condition (\Go{g1-e-4-4}{4}) had been chosen as a point of departure instead of (\Go{g1-e-4-2}{2}), is occasionally indicated.

\textit{Equilibrium of masses in contact.}---The first problem to which the criterion is applied is the determination of the conditions of equilibrium for different masses in contact, when uninfluenced by gravity, electricity, distortion of the solid masses, or capillary tensions. The statement of the result is facilitated by the following definition.

If to any homogeneous mass in a state of hydrostatic stress we suppose an infinitesimal quantity of any substance to be added, the mass remaining homogeneous and its entropy and volume remaining unchanged, the increase of the energy of the mass divided by the quantity of the substance added is the \textit{potential} for that substance in the mass considered.

In addition to equality of temperature and pressure in the masses in contact, it is necessary for equilibrium that the potential for every substance which is an independently variable component of any of the different masses shall have the same value in all of which it is such a component, so far as they are in contact with one another. But if a substance, without being an actual component of a certain mass in the given state of the system, is capable of being absorbed by it, it is sufficient if the value of the potential for that substance in that mass is not less than in any contiguous mass of which the substance is an actual component. We may regard these conditions as sufficient for equilibrium with respect to infinitesimal variations in the composition and thermodynamic state of the different masses in contact. There are certain other conditions which relate to the possible formation of masses entirely different in composition or state from any initially existing. These conditions are best regarded as determining the stability of the system, and will be mentioned under that head.

Anything which restricts the free movement of the component substances, or of the masses as such, may diminish the number of conditions which are necessary for equilibrium.

\textit{Equilibrium of osmotic forces.}---If we suppose two fluid masses to be separated by a diaphragm which is permeable to some of the component substances and not to others, of the conditions of equilibrium which have just been mentioned, those will still subsist which relate to temperature and the potentials for the substances to which the diaphragm is permeable, but those relating to the potentials for the substances to which the diaphragm is impermeable will no longer be necessary. Whether the pressure must be the same in the two
\Pg{g1-357}{357}fluids will depend upon the rigidity of the diaphragm. Even when the diaphragm is permeable to all the components without restriction, equality of pressure in the two fluids is not always necessary for equilibrium.

\textit{Effect of gravity.}---In a system subject to the action of gravity, the potential for each substance, instead of having a uniform value throughout the system, so far as the substance actually occurs as an independently variable component, will decrease uniformly with increasing height, the difference of its values at different levels being equal to the difference of level multiplied by the force of gravity.

\textit{Fundamental equations.}---Let $\epsilon$, $\eta$, $v$, $t$ and $p$ denote respectively the energy, entropy, volume, (absolute) temperature, and pressure of a homogeneous mass, which may be either fluid or solid, provided that it is subject only to hydrostatic pressures, and let $m_{1}$, $m_{2},\ldots m_{n}$ denote the quantities of its independently variable components, and $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ the potentials for these components. It is easily shown that $\epsilon$ is a function of $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, and that the complete value of $d\epsilon$ is given by the equation
\[d\epsilon = td\eta - pdv + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-4-5}(5)}\]
Now if $\epsilon$ is known in terms of $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, we can obtain by differentiation $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ in terms of the same variables. This will make $n+3$ independent known relations between the $2n+5$ variables, $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$. These are all that exist, for of these variables, $n+2$ are evidently independent. Now upon these relations depend a very large class of the properties of the compound considered,---we may say in general, all its thermal, mechanical, and chemical properties, so far as \textit{active tendencies} are concerned, in cases in which the form of the mass does not require consideration. A single equation from which all these relations may be deduced may be called a fundamental equation. An equation between $\epsilon$, $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, $m_{n}$ is a fundamental equation. But there are other equations which possess the same property.

If we suppose the quantity $\psi$ to be determined for such a mass as we are considering by equation (\Go{g1-e-4-3}{3}), we may obtain by differentiation and comparison with (\Go{g1-e-4-5}{5})
\[d\psi = -\eta dt - pdv + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-4-6}(6)}\]
If, then, $\psi$ is known as a function of $t$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$, we can find $\eta$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ in terms of the same variables. If we then substitute for $\psi$ in our original equation its value taken from equation (\Go{g1-e-4-3}{3}) we shall have again $n+3$ independent relations between the same $2n+5$ variables as before.

Let
\[\zeta = \epsilon - t\eta + pv, \tag*{\EqT{g1-e-4-7}(7)}\]
\Pg{g1-358}{358}then, by (\Go{g1-e-4-5}{5}),
\[d\zeta = -\eta dt + vdp + \mu_{1}dm_{1} + \mu_{2}dm_{2} \ldots + \mu_{n}dm_{n}. \tag*{\EqT{g1-e-4-8}(8)}\]

If, then, $\zeta$ is known as a function of $t$, $p$, $m_{1}$, $m_{2},\ldots m_{n}$, we can find $\eta$, $v$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$ in terms of the same variables. By eliminating $\zeta$, we may obtain again $n+3$ independent relations between the same $2n+5$ variables as at first.\footnote{The properties of the quantities $-\psi$ and $-\zeta$ regarded as functions of the temperature and volume, and temperature and pressure, respectively, the composition of the body being regarded as invariable, have been discussed by M. Massieu in a memoir entitled ``Sur les fonctions caractéristiques des divers fluides et sur la théorie des vapeurs'' (\textit{Mém. Savants Étrang.}, t. xxii). A brief sketch of his method in a form slightly different from that ultimately adopted is given in \textit{Comptes Rendus}, t. lxix (1869), pp.~858 and 1057, and a report on his memoir by M. Bertrand in \textit{Comptes Rendus}, t. lxxi, p.~\Go{g1-257}{257}. M. Massieu appears to have been the first to solve the problem of representing all the properties of a body of invariable composition which are concerned in reversible processes by means of a single function.}

If we integrate (\Go{g1-e-4-5}{5}), (\Go{g1-e-4-6}{6}) and (\Go{g1-e-4-8}{8}), supposing the quantity of the compound substance considered to vary from zero to any finite value, its nature and state remaining unchanged, we obtain
\[\epsilon = t\eta - pv + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-4-9}(9)}\]
\[\psi = -pv + \mu_{1}m_{1} + \mu_{2}m_{2} \ldots + \mu_{n}m_{n}, \tag*{\EqT{g1-e-4-10}(10)}\]
\[\zeta = \mu_{1}m_{1} + \mu_{2}m_{2} \ldots +\mu_{n}m_{n}. \tag*{\EqT{g1-e-4-11}(11)}\]

If we differentiate (\Go{g1-e-4-9}{9}) in the most general manner, and compare the result with (\Go{g1-e-4-5}{5}), we obtain
\[-vdp + \eta dt + m_{1}d\mu_{1} + m_{2}d\mu_{2} \ldots + m_{n}d\mu_{n} = 0, \tag*{\EqT{g1-e-4-12}(12)}\]
or
\[dp = \frac{\eta}{v}dt + \frac{m_{1}}{v}d\mu_{1} + \frac{m_{2}}{v}d\mu_{2} \ldots + \frac{m_{n}}{v}d\mu_{n} = 0. \tag*{\EqT{g1-e-4-13}(13)}\]

Hence, there is a relation between the $n+2$ quantities $t$, $p$, $\mu_{1}$, $\mu_{2},\ldots \mu_{n}$, which, if known, will enable us to find in terms of these quantities all the ratios of the $n+2$ quantities $\eta$, $v$, $m_{1}$, $m_{2},\ldots m_{n}$. With (\Go{g1-e-4-9}{9}), this will make $n+3$ independent relations between the same $2n+5$ variables as at first.

Any equation, therefore, between the quantities
\[\begin{array}{@{}LLLLLLL@{}} & \epsilon, & \eta, & v, & m_{1}, & m_{2},\ldots m_{n}, \\\noalign{\vskip 2pt} \text{or} & \psi, & t, & v, & m_{1}, & m_{2},\ldots m_{n}, \\\noalign{\vskip 2pt} \text{or} & \zeta, & t, & p, & m_{1}, & m_{2},\ldots m_{n}, \\\noalign{\vskip 2pt} \text{or} & & t, & p, & \mu_{1}, & \mu_{2},\ldots \mu_{n}, & \end{array}\]
is a fundamental equation, and any such is entirely equivalent to any other.

\textit{Coexistent phases.}---In considering the different homogeneous bodies which can be formed out of any set of component substances, it is convenient to have a term which shall refer solely to the composition
\Pg{g1-359}{359}and thermodynamic state of any such body without regard to its size or form. The word \textit{phase} has been chosen for this purpose. Such bodies as differ in composition or state are called different phases of the matter considered, all bodies which differ only in size and form being regarded as different examples of the same phase. Phases which can exist together, the dividing surfaces being plane, in an equilibrium which does not depend upon passive resistances to change, are called \textit{coexistent}.

The number of independent variations of which a system of coexistent phases is capable is $n+2-r$, where $r$ denotes the number of phases, and $n$ the number of independently variable components in the whole system. For the system of phases is completely specified by the temperature, the pressure, and the $n$ potentials, and between these $n+2$ quantities there are $r$ independent relations (one for each phase), which characterize the system of phases.

When the number of phases exceeds the number of components by unity, the system is capable of a single variation of phase. The pressure and all the potentials may be regarded as functions of the temperature. The determination of these functions depends upon the elimination of the proper quantities from the fundamental equations in $p$, $t$, $\mu_{1}$, $\mu_{2}$, etc. for the several members of the system. But without a knowledge of these fundamental equations, the values of the differential coefficients such as $\dfrac{dp}{dt}$ may be expressed in terms of the entropies and volumes of the different bodies and the quantities of their several components. For this end we have only to eliminate the differentials of the potentials from the different equations of the form (\Go{g1-e-4-12}{12}) relating to the different bodies. In the simplest case, when there is but one component, we obtain the well-known formula
\[\frac{dp}{dt} = \frac{\eta ' - \eta ''}{v' - v''} = \frac{Q}{t(v'' - v')},\]
in which $v'$, $v''$, $\eta '$, $\eta ''$ denote the volumes and entropies of a given quantity of the substance in the two phases, and $Q$ the heat which it absorbs in passing from one phase to the other.

It is easily shown that if the temperature of two coexistent phases of two components is maintained constant, the pressure is in general a maximum or minimum when the composition of the phases is identical. In like manner, if the pressure of the phases is maintained constant, the temperature is in general a maximum or minimum when the composition of the phases is identical. The series of simultaneous values of $t$ and $p$ for which the composition of two coexistent phases is identical separates those simultaneous values of $t$ and $p$ for which no coexistent phases are possible from those for which there are two pairs of coexistent phases.

\Pg{g1-360}{360}If the temperature of three coexistent phases of three components is maintained constant, the pressure is in general a maximum or minimum when the composition of one of the phases is such as can be produced by combining the other two. If the pressure is maintained constant, the temperature is in general a maximum or minimum when the same condition in regard to the composition of the phases is fulfilled.

\textit{Stability of fluids.}---A criterion of the stability of a homogeneous fluid, or of a system of coexistent fluid phases, is afforded by the expression
\[\epsilon - t'\eta + p'v - \mu_{1}'m_{1} - \mu_{2}'m_{2} \ldots - \mu_{n}'m_{n}, \tag*{\EqT{g1-e-4-14}(14)}\]
in which the values of the accented letters are to be determined by the phase or system of phases of which the stability is in question, and the values of the unaccented letters by any other phase of the same components, the possible formation of which is in question. We may call the former constants, and the latter variables. Now if the value of the expression, thus determined, is always positive for any possible values of the variables, the phase or system of phases will be stable with respect to the formation of any new phases of its components. But if the expression is capable of a negative value, the phase or system is at least \textit{practically} unstable. By this is meant that, although, strictly speaking, an infinitely small disturbance or change may not be sufficient to destroy the equilibrium, yet a very small change in the initial state will be sufficient to do so. The presence of a small portion of matter in a phase for which the above expression has a negative value will in general be sufficient to produce this result. In the case of a system of phases, it is of course supposed that their contiguity is such that the formation of the new phase does not involve any transportation of matter through finite distances.

The preceding criterion affords a convenient point of departure in the discussion of the stability of homogeneous fluids. Of the other forms in which the criterion may be expressed, the following is perhaps the most useful:---

\textit{If the pressure of a fluid is greater than that of any other phase of its independent variable components which has the same temperature and potentials, the fluid is stable with respect to the formation of any other phase of these components; but if its pressure is not as great as that of some such phase, it will be practically unstable.}

\textit{Stability of fluids with respect to continuous changes of phase}.---In considering the changes which may take place in any mass, we have often to distinguish between infinitesimal changes in existing phases, and the formation of entirely new phases. A phase of a fluid may be stable with respect to the former kind of change, and unstable with respect to the latter. In this case, it may be capable of continued
\Pg{g1-361}{361}existence in virtue of properties which prevent the commencement of discontinuous changes. But a phase which is unstable with respect to continuous changes is evidently incapable of permanent existence on a large scale except in consequence of passive resistances to change. To obtain the conditions of stability with respect to continuous changes, we have only to limit the application of the variables in (\Go{g1-e-4-14}{14}) to phases adjacent to the given phase. We obtain results of the following nature.

The stability of any phase with respect to continuous changes depends upon the same conditions with respect to the second and higher differential coefficients of the density of energy regarded as a function of the density of entropy and the densities of the several components, which would make the density of energy a minimum, if the necessary conditions with respect to the first differential coefficients were fulfilled.

Again, it is necessary and sufficient for the stability with respect to continuous changes of all the phases within any given limits, that within those limits the same conditions should be fulfilled with respect to the second and higher differential coefficients of the pressure regarded as a function of the temperature and the several potentials, which would make the pressure a minimum, if the necessary conditions with respect to the first differential coefficients were fulfilled.

The equation of the limits of stability with respect to continuous changes may be written
\[\left( \frac{d\mu_{n}}{d\gamma_{n}} \right)_{t, \mu_{1},\ldots \mu_{n-1}} = 0,\quad\text{or}\quad \left( \frac{d^2p}{d\mu_{n}^2} \right)_{t, \mu_{1},\ldots \mu_{n-1}} = \infty, \tag*{\EqT{g1-e-4-15}(15)}\]
where $\gamma_{n}$ denotes the density of the component specified or $m_{n} \div v$. It is in general immaterial to what component the suffix $_{n}$ is regarded as relating.

\textit{Critical phases.}---The variations of two coexistent phases are sometimes limited by the vanishing of the difference between them. Phases at which this occurs are called \textit{critical phases}. A critical phase, like any other, is capable of $n+1$ independent variations, $n$ denoting the number of independently variable components. But when subject to the condition of remaining a critical phase, it is capable of only $n-1$ independent variations. There are therefore two independent equations which characterize critical phases. These may be written
\[\left( \frac{d\mu_{n}}{d\gamma_{n}} \right)_{t, \mu_{1},\ldots \mu_{n-1}} = 0,\quad \left( \frac{d^2\mu_{n}}{d\gamma_{n}^2} \right)_{t, \mu_{1},\ldots \mu_{n-1}} = 0. \tag*{\EqT{g1-e-4-16}(16)}\]
It will be observed that the first of these equations is identical with the equation of the limit of stability with respect to continuous
\Pg{g1-362}{362}changes. In fact, stable critical phases are situated at that limit. They are also situated at the limit of stability with respect to discontinuous changes. These limits are in general distinct, but touch each other at critical phases.

\textit{Geometrical illustrations.}---In an earlier paper,\footnote{[Vol.~I, p.~\Go{g1-33}{33}.]} the author has described a method of representing the thermodynamic properties of substances of invariable composition by means of surfaces. The volume, entropy, and energy of a constant quantity of the substance are represented by rectangular coordinates. This method corresponds to the first kind of fundamental equation described above. Any other kind of fundamental equation for a substance of invariable composition will suggest an analogous geometrical method. In the present paper, the method in which the coordinates represent temperature, pressure, and the potential, is briefly considered. But when the composition of the body is variable, the fundamental equation cannot be completely represented by any surface or finite number of surfaces. In the case of three components, if we regard the temperature and pressure as constant, as well as the total quantity of matter, the relations between $\zeta$, $m_{1}$, $m_{2}$, $m_{3}$ may be represented by a surface in which the distances of a point from the three sides of a triangular prism represent the quantities $m_{1}$, $m_{2}$, $m_{3}$, and the distance of the point from the base of the prism represents the quantity $\zeta$. In the case of two components, analogous relations may be represented by a plane curve. Such methods are especially useful for illustrating the combinations and separations of the components, and the changes in states of aggregation, which take place when the substances are exposed in varying proportions to the temperature and pressure considered.

\textit{Fundamental equations of ideal gases and gas-mixtures.}---From the physical properties which we attribute to ideal gases, it is easy to deduce their fundamental equations. The fundamental equation in $\epsilon$, $\eta$, $v$, and $m$ for an ideal gas is
\[c\log \frac{\epsilon - \text{E}m}{cm} = \frac{\eta}{m} - \text{H} + a \log \frac{m}{v}; \tag*{\EqT{g1-e-4-17}(17)}\]
that in $\psi$, $t$, $v$, and $m$ is
\[\psi = \text{E}m + mt \left(c - \text{H} - c \log t + a \log \frac{m}{v}\right); \tag*{\EqT{g1-e-4-18}(18)}\]
that in $p$, $t$, and $\mu$ is
\[p = ae^{\frac{\text{H} - c - a}{a}}t^{\frac{c+a}{a}}e^{\frac{\mu - \text{E}}{at}}, \tag*{\EqT{g1-e-4-19}(19)}\]
where $e$ denotes the base of the Naperian system of logarithms. As for the other constants, $c$ denotes the specific heat of the gas at
\Pg{g1-363}{363}constant volume, $a$ denotes the constant value of $pv\div mt$, $\text{E}$ and $\text{H}$ depend upon the zeros of energy and entropy. The two last equations may be abbreviated by the use of different constants. The properties of fundamental equations mentioned above may easily be verified in each case by differentiation.

The law of Dalton respecting a mixture of different gases affords a point of departure for the discussion of such mixtures and the establishment of their fundamental equations. It is found convenient to give the law the following form:---

\textit{The pressure in a mixture of different gases is equal to the sum of the pressures of the different gases as existing each by itself at the same temperature and with the same value of its potential.}

A mixture of ideal gases which satisfies this law is called an \textit{ideal gas-mixture}. Its fundamental equation in $p$, $t$, $\mu_{1}$, $\mu_{2}$, etc. is evidently of the form
\[p = \textstyle \sum_{1} \displaystyle \left(a_{1}e^{\frac{\text{H}_{1} - c_{1} - a_{1}}{a_{1}}}t^{\frac{c_{1} + a_{1}}{a_{1}}} e^{\frac{\mu_{1} - \text{E}_{1}}{a_{1}t}}\right), \tag*{\EqT{g1-e-4-20}(20)}\]
where $\textstyle \sum_{1}$ denotes summation with respect to the different components of the mixture. From this may be deduced other fundamental equations for ideal gas-mixtures. That in $\psi$, $t$, $v$, $m_{1}$, $m_{2}$, etc. is
\[\psi = \textstyle \sum_{1} \displaystyle \left( \text{E}_{1}m_{1} + m_{1}t\left( c_{1} - \text{H}_{1} - c_{1}\log t + a_{1} \log \frac{m_{1}}{v}\right) \right). \tag*{\EqT{g1-e-4-21}(21)}\]

\textit{Phases of dissipated energy of ideal gas-mixtures.}---When the proximate components of a gas-mixture are so related that some of them can be formed out of others, although not necessarily in the gas-mixture itself at the temperatures considered, there are certain phases of the gas-mixture which deserve especial attention. These are the \textit{phases of dissipated energy}, i.e., those phases in which the energy of the mass has the least value consistent with its entropy and volume. An atmosphere of such a phase could not furnish a source of mechanical power to any machine or chemical engine working within it, as other phases of the same matter might do. Nor can such phases be affected by any catalytic agent. A \textit{perfect catalytic agent} would reduce any other phase of the gas-mixture to a phase of dissipated energy. The condition which will make the energy a minimum is that the potentials for the proximate components shall satisfy an equation similar to that which expresses the relation between the units of weight of these components. For example, if the components were hydrogen, oxygen and water, since one gram of hydrogen with eight grams of oxygen are chemically equivalent to nine grams of water, the potentials for these substances in a phase of dissipated energy must satisfy the relation
\[\mu_{\text{H}} + 8\mu_{\text{O}} = 9\mu_{\text{W}}.\]

\Pg{g1-364}{364}\textit{Gas-mixtures with convertible components.}---The theory of the phases of dissipated energy of an ideal gas-mixture derives an especial interest from its possible application to the case of those gas-mixtures in which the chemical composition and resolution of the components can take place in the gas-mixture itself, and actually does take place, so that the quantities of the proximate components are entirely determined by the quantities of a smaller number of ultimate components, with the temperature and pressure. These may be called \textit{gas-mixtures with convertible components}. If the general laws of \textit{ideal} gas-mixtures apply in any such case, it may easily be shown that the phases of dissipated energy are the only phases which can exist. We can form a fundamental equation which shall relate solely to these phases. For this end, we first form the equation in $p$, $t$, $\mu_{1}$, $\mu_{2}$, etc. for the gas-mixture, regarding its proximate components as \textit{not} convertible. This equation will contain a potential for every proximate component of the gas-mixture. We then eliminate one (or more) of these potentials by means of the relations which exist between them in virtue of the convertibility of the components to which they relate, leaving the potentials which relate to those substances which naturally express the ultimate composition of the gas-mixture.

The validity of the results thus obtained depends upon the applicability of the laws of ideal gas-mixtures to cases in which chemical action takes place. Some of these laws are generally regarded as capable of such application, others are not so regarded. But it may be shown that in the very important case in which the components of a gas are convertible at certain temperatures, and not at others, the theory proposed may be established without other assumptions than such as are generally admitted.

It is, however, only by experiments upon gas-mixtures with convertible components, that the validity of any theory concerning them can be satisfactorily established.

The vapor of the peroxide of nitrogen appears to be a mixture of two different vapors, of one of which the molecular formula is double that of the other. If we suppose that the vapor conforms to the laws of an ideal gas-mixture in a state of dissipated energy, we may obtain an equation between the temperature, pressure, and density of the vapor, which exhibits a somewhat striking agreement with the results of experiment.

\textit{Equilibrium of stressed solids.}---The second part of the paper\footnote{[It begins in vol.~I on p.~\Go{g1-184}{184}.]} commences with a discussion of the conditions of internal and external equilibrium for solids in contact with fluids with regard to all possible states of strain of the solids. These conditions are deduced by
\Pg{g1-365}{365}analytical processes from the general condition of equilibrium (\Go{g1-e-4-2}{2}). The condition of equilibrium which relates to the dissolving of the solid at a surface where it meets a fluid may be expressed by the equation
\[\mu_{1} = \frac{\epsilon - t\eta + pv}{m}, \tag*{\EqT{g1-e-4-22}(22)}\]
where $\epsilon$, $\eta$, $v$, and $m_{1}$ denote respectively the energy, entropy, volume, and mass of the solid, if it is homogeneous in nature and state of strain,---otherwise, of any small portion which may be treated as thus homogeneous,---$\mu_{1}$ the potential in the fluid for the substance of which the solid consists, $p$ the pressure in the fluid and therefore one of the principal pressures in the solid, and $t$ the temperature. It will be observed that when the pressure in the solid is isotropic, the second member of this equation will represent the potential in the solid for the substance of which it consists \{see (\Go{g1-e-4-9}{9})\}, and the condition reduces to the equality of the potential in the two masses, just as if it were a case of two fluids. But if the stresses in the solid are not isotropic, the value of the second member of the equation is not entirely determined by the nature and state of the solid, but has in general three different values (for the same solid at the same temperature, and in the same state of strain) corresponding to the three principal pressures in the solid. If a solid in the form of a right parallelopiped is subject to different pressures on its three pairs of opposite sides by fluids in which it is soluble, it is in general necessary for equilibrium that the composition of the fluids shall be different.

The \textit{fundamental equations} which have been described above are limited, in their application to solids, to the case in which the stresses in the solid are isotropic. An example of a more general form of fundamental equation for a solid, is afforded by an equation between the energy and entropy of a given quantity of the solid, and the quantities which express its state of strain, or by an equation between $\psi$ \{see (\Go{g1-e-4-3}{3})\} as determined for a given quantity of the solid, the temperature, and the quantities which express the state of strain.

\textit{Capillarity.}---The solution of the problems which precede may be regarded as a first approximation, in which the peculiar state of thermodynamic equilibrium about the surfaces of discontinuity is neglected. To take account of the condition of things at these surfaces, the following method is used. Let us suppose that two homogeneous fluid masses are separated by a surface of discontinuity, i.e., by a very thin non-homogeneous film. Now we may imagine a state of things in which each of the homogeneous masses extends without variation of the densities of its several components, or of the densities of energy and entropy, quite up to a geometrical surface (to be called the dividing surface) at which the masses meet. We may suppose this surface to be sensibly coincident with the physical surface
\Pg{g1-366}{366}of discontinuity. Now if we compare the actual state of things with the supposed state, there will be in the former in the vicinity of the surface a certain (positive or negative) excess of energy, of entropy, and of each of the component substances. These quantities are denoted by $\epsilon^{\text{S}}$, $\eta^{\text{S}}$, $m_{1}^{\text{S}}$, $m_{2}^{\text{S}}$, etc., and are treated as belonging to the surface. The \textsuperscript{$^{\text{S}}$} is used simply as a distinguishing mark, and must not be taken for an algebraic exponent.

It is shown that the conditions of equilibrium already obtained relating to the temperature and the potentials of the homogeneous masses, are not affected by the surfaces of discontinuity, and that the complete value of $\delta \epsilon^{\text{S}}$ is given by the equation
\[\delta \epsilon^{\text{S}} = t\delta \eta^{\text{S}} + \sigma \delta s + \mu_{1}\delta m_{1}^{\text{S}} + \mu_{2}\delta m_{2}^{\text{S}} + \text{etc.,} \tag*{\EqT{g1-e-4-23}(23)}\]
in which $s$ denotes the area of the surface considered, $t$ the temperature, $\mu_{1}$, $\mu_{2}$, etc., the potentials for the various components in the adjacent masses. It may be, however, that some of the components are found only at the surface of discontinuity, in which case the letter $\mu$ with the suffix relating to such a substance denotes, as the equation shows, the rate of increase of energy at the surface per unit of the substance added, when the entropy, the area of the surface, and the quantities of the other components are unchanged. The quantity $\sigma$ we may regard as defined by the equation itself, or by the following, which is obtained by integration:
\[\epsilon^{\text{S}} = t\eta^{\text{S}} + \sigma s + \mu_{1}m_{1}^{\text{S}} + \mu_{2}m_{2}^{\text{S}} + \text{etc.} \tag*{\EqT{g1-e-4-24}(24)}\]

There are terms relating to variations of the curvatures of the surface which might be added, but it is shown that we can give the dividing surface such a position as to make these terms vanish, and it is found convenient to regard its position as thus determined. It is always sensibly coincident with the physical surface of discontinuity. (Yet in treating of plane surfaces, this supposition in regard to the position of the dividing surface is unnecessary, and it is sometimes convenient to suppose that its position is determined by other considerations.)

With the aid of (\Go{g1-e-4-23}{23}), the remaining condition of equilibrium for contiguous homogeneous masses is found, viz.,
\[\sigma (c_{1} + c_{2}) = p' - p'', \tag*{\EqT{g1-e-4-25}(25)}\]
where $p'$, $p''$ denote the pressures in the two masses, and $c_{1}$, $c_{2}$ the principal curvatures of the surface. Since this equation has the same form as if a tension equal to $\sigma$ resided at the surface, the quantity $\sigma$ is called (as is usual) the \textit{superficial tension}, and the dividing surface in the particular position above mentioned is called the \textit{surface of tension}.

By differentiation of (\Go{g1-e-4-24}{24}) and comparison with (\Go{g1-e-4-23}{23}), we obtain
\[d\sigma = -\eta_{\text{S}}dt - \Gamma_{1}d\mu_{1} - \Gamma_{2}d\mu_{2} - \text{etc.,} \tag*{\EqT{g1-e-4-26}(26)}\]
\Pg{g1-367}{367}where $\eta_{\text{S}}$, $\Gamma_{1}$, $\Gamma_{2}$, etc. are written for $\frac{\eta^{\text{S}}}{s}$, $\frac{m_{1}^{\text{S}}}{s}$, $\frac{m_{2}^{\text{S}}}{s}$, etc., and denote the superficial densities of entropy and of the various substances. We may regard $\sigma$ as a function of $t$, $\mu_{1}$, $\mu_{2}$, etc., from which if known $\eta_{\text{S}}$, $\Gamma_{1}$, $\Gamma_{2}$, etc. may be determined in terms of the same variables. An equation between $\sigma$, $t$, $\mu_{1}$, $\mu_{2}$, etc. may therefore be called a \textit{fundamental equation for the surface of discontinuity}. The same may be said of an equation between $\epsilon^{\text{S}}$, $\eta^{\text{S}}$, $m_{1}^{\text{S}}$, $m_{2}^{\text{S}}$, etc.

It is necessary for the stability of a surface of discontinuity that its tension shall be as small as that of any other surface which can exist between the same homogeneous masses with the same temperature and potentials. Besides this condition, which relates to the nature of the surface of discontinuity, there are other conditions of stability, which relate to the possible motion of such surfaces. One of these is that the tension shall be positive. The others are of a less simple nature, depending upon the extent and form of the surface of discontinuity, and in general upon the whole system of which it is a part. The most simple case of a system with a surface of discontinuity is that of two coexistent phases separated by a spherical surface, the outer mass being of indefinite extent. When the interior mass and the surface of discontinuity are formed entirely of substances which are components of the surrounding mass, the equilibrium is always unstable; in other cases, the equilibrium may be stable. Thus, the equilibrium of a drop of water in an atmosphere of vapor is unstable, but may be made stable by the addition of a little salt. The analytical conditions which determine the stability or instability of the system are easily found, when the temperature and potentials of the system are regarded as known, as well as the fundamental equations for the interior mass and the surface of discontinuity.

The study of surfaces of discontinuity throws considerable light upon the subject of the stability of such phases of fluids as have a less pressure than other phases of the same components with the same temperature and potentials. Let the pressure of the phase of which the stability is in question be denoted by $p'$, and that of the other phase of the same temperature and potentials by $p''$. A spherical mass of the second phase and of a radius determined by the equation
\[2\sigma = (p'' - p')r, \tag*{\EqT{g1-e-4-27}(27)}\]
would be in equilibrium with a surrounding mass of the first phase. This equilibrium, as we have just seen, is unstable, when the surrounding mass is indefinitely extended. A spherical mass a little larger would tend to increase indefinitely. The work required to form such a spherical mass, by a reversible process, in the interior of an infinite mass of the other phase, is given by the equation
\[W = \sigma s - (p'' - p')v''. \tag*{\EqT{g1-e-4-28}(28)}\]
\Pg{g1-368}{368}The term $\sigma s$ represents the work spent in forming the surface, and the term $(p'' - p')v''$ the work gained in forming the interior mass. The second of these quantities is always equal to two-thirds of the first. The value of $\text{W}$ is therefore positive, and the phase is in strictness stable, the quantity $\text{W}$ affording a kind of measure of its stability. We may easily express the value of $\text{W}$ in a form which does not involve any geometrical magnitudes, viz.,
\[\text{W} = \frac{16\pi\sigma^3}{3(p'' - p')^2}, \tag*{\EqT{g1-e-4-29}(29)}\]
where $p''$, $p'$ and $\sigma$ may be regarded as functions of the temperature and potentials. It will be seen that the stability, thus measured, is infinite for an infinitesimal difference of pressures, but decreases very rapidly as the difference of pressures increases. These conclusions are all, however, practically limited to the case in which the value of $r$, as determined by equation (\Go{g1-e-4-27}{27}), is of sensible magnitude.

With respect to the somewhat similar problem of the stability of the surface of contact of two phases with respect to the formation of a new phase, the following results are obtained. Let the phases (supposed to have the same temperature and potentials) be denoted by $\text{A}$, $\text{B}$, and $\text{C}$; their pressures by $p_{\text{A}}$, $p_{\text{B}}$ and $p_{\text{C}}$; and the tensions of the three possible surfaces by $\sigma_{\text{AB}}$, $\sigma_{\text{BC}}$, $\sigma_{\text{AC}}$. If $p_{\text{C}}$ is less than
\[\frac{\sigma_{\text{BC}}p_{\text{A}} + \sigma_{\text{AC}}p_{\text{B}}}{\sigma_{\text{BC}} + \sigma_{\text{AC}}},\]
there will be no tendency toward the formation of the new phase at the surface between $\text{A}$ and $\text{B}$. If the temperature or potentials are now varied until $p_{\text{C}}$ is equal to the above expression, there are two cases to be distinguished. The tension $\sigma_{\text{AB}}$ will be either equal to $\sigma_{\text{AC}} + \sigma_{\text{BC}}$ or less. (A greater value could only relate to an unstable and therefore unusual surface.) If $\sigma_{\text{AB}} = \sigma_{\text{AC}} + \sigma_{\text{BC}},$ a farther variation of the temperature or potentials, making $p_{\text{C}}$ greater than the above expression, would cause the phase $\text{C}$ to be formed at the surface between $\text{A}$ and $\text{B}$. But if $\sigma_{\text{AB}} < \sigma_{\text{AC}} + \sigma_{\text{BC}},$ the surface between $\text{A}$ and $\text{B}$ would remain stable, but with rapidly diminishing stability, after $p_\text{C}$ has passed the limit mentioned.

The conditions of stability for a line where several surfaces of discontinuity meet, with respect to the possible formation of a new surface, are capable of a very simple expression. If the surfaces $\text{A-B}$, $\text{B-C}$, $\text{C-D}$, $\text{D-A}$, separating the masses $\text{A, B, C, D}$, meet along a line, it is necessary for equilibrium that their tensions and directions at any point of the line should be such that a quadrilateral $\alpha$, $\beta$, $\gamma$, $\delta$ may be formed with sides representing in direction and length the normals and tensions of the successive surfaces. For the stability
\Pg{g1-369}{369}of the system with reference to the possible formation of surfaces between $\text{A}$ and $\text{C}$, or between $\text{B}$ and $\text{D}$, it is farther necessary that the tensions $\sigma_{\text{AC}}$ and $\sigma_{\text{BD}}$ should be greater than the diagonals $\alpha\gamma$ and $\beta\delta$ respectively. The conditions of stability are entirely analogous in the case of a greater number of surfaces. For the conditions of stability relating to the formation of a new phase at a line in which three surfaces of discontinuity meet, or at a point where four different phases meet, the reader is referred to the original paper.

\textit{Liquid films.}---When a fluid exists in the form of a very thin film between other fluids, the great inequality of its extension in different directions will give rise to certain peculiar properties, even when its thickness is sufficient for its interior to have the properties of matter in mass. The most important case is where the film is liquid and the contiguous fluids are gaseous. If we imagine the film to be divided into elements of the same order of magnitude as its thickness, each element extending through the film from side to side, it is evident that far less time will in general be required for the attainment of approximate equilibrium between the different parts of any such element and the contiguous gases than for the attainment of equilibrium between all the different elements of the film.

There will accordingly be a time, commencing shortly after the formation of the film, in which its separate elements may be regarded as satisfying the conditions of internal equilibrium, and of equilibrium with the contiguous gases, while they may not satisfy all the conditions of equilibrium with each other. It is when the changes due to this want of complete equilibrium take place so slowly that the film appears to be at rest, except so far as it accommodates itself to any change in the external conditions to which it is subjected, that the characteristic properties of the film are most striking and most sharply defined. It is from this point of view that these bodies are discussed. They are regarded as satisfying a certain well-defined class of conditions of equilibrium, but as not satisfying at all certain other conditions which would be necessary for complete equilibrium, in consequence of which they are subject to gradual changes, which ultimately determine their rupture.

The elasticity of a film (i.e., the increase of its tension when extended) is easily accounted for. It follows from the general relations given above that when a film has more than one component, those components which diminish the tension will be found in greater proportion on the surfaces. When the film is extended, there will not be enough of these substances to keep up the same volume- and surface-densities as before, and the deficiency will cause a certain increase of tension. It does not follow that a thinner film has always a greater tension than a thicker formed of the same liquid. When the phases
\Pg{g1-370}{370}within the films as well as without are the same, and the surfaces of the films are also the same, there will be no difference of tension. Nor will the tension of the same film be altered, if a part of the interior drains away in the course of time, without affecting the surfaces. If the thickness of the film is reduced by evaporation, its tension may be either increased or diminished, according to the relative volatility of its different components.

Let us now suppose that the thickness of the film is reduced until the limit is reached at which the interior ceases to have the properties of matter in mass. The elasticity of the film, which determines its stability with respect to extension and contraction, does not vanish at this limit. But a certain kind of instability will generally arise, in virtue of which inequalities in the thickness of the film will tend to increase through currents in the interior of the film. This probably leads to the destruction of the film, in the case of most liquids. In a film of soap-water, the kind of instability described seems to be manifested in the breaking out of the black spots. But the sudden diminution in thickness which takes place in parts of the film is arrested by some unknown cause, possibly by viscous or gelatinous properties, so that the rupture of the film does not necessarily follow.

\textit{Electromotive force}.---The conditions of equilibrium may be modified by electromotive force. Of such cases a galvanic or electrolytic cell may be regarded as the type. With respect to the potentials for the ions and the electrical potential the following relation may be noticed:---

\textit{When all the conditions of equilibrium are fulfilled in a galvanic or electrolytic cell, the electromotive force is equal to the difference in the values of the potential for any ion at the surfaces of the electrodes multiplied by the electro-chemical equivalent of that ion, the greater potential of an anion being at the same electrode as the greater electrical potential, and the reverse being true of a cation.}

The relation which exists between the electromotive force of a perfect electro-chemical apparatus (i.e., a galvanic or electrolytic cell which satisfies the condition of reversibility), and the changes in the cell which accompany the passage of electricity, may be expressed by the equation
\[d\epsilon = (\text{V}' - \text{V}'')de + td\eta + d\text{W}_{\text{G}} + d\text{W}_{\text{P}}, \tag*{\EqT{g1-e-4-30}(30)}\]
in which $d\epsilon$ denotes the increment of the intrinsic energy in the apparatus, $d\eta$ the increment of entropy, $de$ the quantity of electricity which passes through it, $\text{V}'$ and $\text{V}''$ the electrical potentials in pieces of the same kind of metal connected with the anode and cathode respectively, $d\text{W}_{\text{G}}$ the work done by gravity, and $d\text{W}_{\text{P}}$ the work done by the pressures which act on the external surface of the apparatus. The term $d\text{W}_{\text{G}}$ may generally be neglected. The same is true of $d\text{W}_{\text{P}}$, when gases are not concerned. If no heat is supplied or withdrawn
\Pg{g1-371}{371}the term $td\eta$ will vanish. But in the calculation of electromotive forces, which is the most important application of the equation, it is convenient and customary to suppose that the temperature is maintained constant. Now this term $td\eta$, which represents the heat absorbed by the cell, is frequently neglected in the consideration of cells of which the temperature is supposed to remain constant. In other words, it is frequently assumed that neither heat or cold is produced by the passage of an electrical current through a perfect electro-chemical apparatus (except that heat which may be indefinitely diminished by increasing the time in which a given quantity of electricity passes), unless it be by processes of a secondary nature, which are not immediately or necessarily connected with the process of electrolysis.

That this assumption is incorrect is shown by the electromotive force of a gas battery charged with hydrogen and nitrogen, by the currents caused by differences in the concentration of the electrolyte, by electrodes of zinc and mercury in a solution of sulphate of zinc, by \textit{a priori} considerations based on the phenomena exhibited in the direct combination of the elements of water or of hydrochloric acid, by the absorption of heat which M. Favre has in many cases observed in a galvanic or electrolytic cell, and by the fact that the solid or liquid state of an electrode (at its temperature of fusion) does not affect the electromotive force.
\PaperH{g1-paper-5}{\Pg{g1-372}{372}V.}{ON THE VAPOR-DENSITIES OF PEROXIDE OF NITROGEN, FORMIC ACID, ACETIC ACID, AND PERCHLORIDE OF PHOSPHORUS.}{First printed in the \textit{American Journal of Science}, third series, vol.~18 (October and November 1879).}

\textsc{The} relation between temperature, pressure, and volume, for the vapor of each of these substances differs widely from that expressed by the usual laws for the gaseous state,---the laws known most widely by the names of Mariotte, Gay-Lussac, and Avogadro. The \textit{density} of each vapor, in the sense in which the term is usually employed in chemical treatises, i.e., its density taken relatively to air of the same temperature and pressure,\footnote{The language of this paper will be conformed to this usage.} has not a constant value, but varies nearly in the ratio of one to two. And these variations are exhibited at pressures not exceeding that of the atmosphere and at temperatures comprised between zero and $200^{\circ}$ or $300^{\circ}$ of the centigrade scale.

Such anomalies have been explained by the supposition that the vapor consists of a mixture of two or three different kinds of gas or vapor, which have different densities. Thus it is supposed that the vapor of peroxide of nitrogen is a gas-mixture, the components of which are represented (in the newer chemical notation) by NO\textsubscript{2} and N\textsubscript{2}O\textsubscript{4} respectively. The densities corresponding to these formulæ are 1.589 and 3.178. The density of the mixture should have a value intermediate between these numbers, which is substantially the case with the actual vapor. The case is similar with respect to the vapor of formic acid, which we may regard as a mixture of CH\textsubscript{2}O\textsubscript{2} (density 1.589) and C\textsubscript{2}H\textsubscript{4}O\textsubscript{4} (density 3.178), and the vapor of acetic acid, which we may regard as a mixture of C\textsubscript{2}H\textsubscript{4}O\textsubscript{2} (density 2.073) and C\textsubscript{4}H\textsubscript{8}O\textsubscript{4} (density 4.146). In the case of perchloride of phosphorus, we must suppose the vapor to consist of three parts; PCl\textsubscript{5} (the proper perchloride, density 7.20), PCl\textsubscript{3} (the protochloride, density 4.98), and Cl\textsubscript{2} (chlorine, density 2.22). Since the chlorine and protochloride arise from the decomposition of the perchloride, there must be as many molecules of the type Cl\textsubscript{2} as of the type PCl\textsubscript{3}. Now a gas-mixture containing an equal number
\Pg{g1-373}{373}of molecules of PCl\textsubscript{3} and Cl\textsubscript{2} will have the density $\tfrac{1}{2}$(4.98 + 2.22) or 3.60. It follows that, at least so far as the range of the possible values of its density is concerned, we may regard the vapor as a mixture in variable proportions of two kinds of gas having the densities 7.20 and 3.60 respectively. The observed values of the density accord with this supposition.

These hypotheses respecting the constitution of the vapors are corroborated, in the case of peroxide of nitrogen and perchloride of phosphorus, by other circumstances. The varying color of the first vapor may be accounted for by supposing that the molecules of the type N\textsubscript{2}O\textsubscript{4} are colorless, while each molecule of the type NO\textsubscript{2} has a constant color. This supposition affords a simple relation between the density of the vapor and the depth of its color, which has been verified by experiment.\footnote{Salet, ``Sur la coloration du peroxyde d'azote,'' \textit{Comptes Rendus}, t. lxvii, p.~488.}

The vapor of the perchloride of phosphorus shows with increasing temperature in an increasing degree the characteristic color of chlorine. The amount of the color appears to be such as is required by the hypothesis respecting the constitution of the vapor on the very probable supposition that the perchloride proper is colorless, but the case hardly admits of such exact numerical determinations as are possible with respect to the peroxide of nitrogen.\footnote{H. Sainte-Claire Deville, ``Sur les densités de vapeur,'' \textit{Comptes Rendus}, t. lxii, p. 1157.} But since the products of dissociation are in this case dissimilar, they may be partially separated by diffusion through a neutral gas, the lighter chlorine diffusing more rapidly than the heavier protochloride. The fact of dissociation has in this way been proved by direct experiment.\footnote{Wanklyn and Robinson, ``On Diffusion of Vapours: a means of distinguishing between apparent and real Vapour-densities of Chemical Compounds,'' \textit{Proc. Roy. Soc.}, vol.~xii, p.~507.}

In the case of acetic and formic acids, we have no other evidence than the variations of the densities in support of the hypothesis of the compound nature of the vapor, yet if these variations shall appear to follow the same law as those of the peroxide of nitrogen and the perchloride of phosphorus, it will be difficult to refer them to a different cause.

But however it may be with these acids, the peroxide of nitrogen and the perchloride of phosphorus evidently furnish us with the means of studying the laws of chemical equilibrium in gas-mixtures in which chemical change is possible and does in fact take place reversibly, with varying conditions of temperature and pressure. Or, if from any considerations we can deduce a general law
\Pg{g1-374}{374}determining the proportions of the component gases necessary for the equilibrium of such a mixture under any given conditions, these substances afford an appropriate test for such a law.

In a former paper\footnote{``On the Equilibrium of Heterogeneous Substances,'' this volume, page~\Go{g1-55}{55}. The equations referred to are (\Go{g1-e-3-313}{313}), (\Go{g1-e-3-317}{317}), (\Go{g1-e-3-319}{319}), and (\Go{g1-e-3-320}{320}), on pages~\Go{g1-171}{171} and \Go{g1-172}{172}. The applicability of these equations to such cases as we are now considering is discussed under the heading ``Gas-mixtures with Convertible Components,'' page~\Go{g1-172}{172}.} by the present writer, equations were proposed to express the relation between the temperature, the pressure or the volume, and the quantities of the components in such a gas-mixture as we are considering---a \textit{gas-mixture of convertible components} in the language of that paper. Applied to the vapor of the peroxide of nitrogen, these equations led to a formula giving the density in terms of the temperature and pressure, which was shown to agree very closely with the experiments of Deville and Troost, and much less closely, but apparently within the limits of possible error, with the experiments of Playfair and Wanklyn. Since the publication of that paper, new determinations of the density have been published in different quarters, which render it possible to compare the equation with the results of experiment throughout a wider range of temperature and pressure. In the present paper, all experimental determinations of the density of this vapor which have come to the knowledge of the writer are cited, and compared with the values demanded by the formula, and a similar comparison of theory and experiment is made with respect to each of the other substances which have been mentioned.

The considerations from which these formulæ were deduced may be briefly stated as follows. It will be observed that they are based rather upon an extension of generally acknowledged principles to a new class of cases than upon the introduction of any new principle.

The energy of a gas-mixture may be represented by an expression of the form
\[m_{1}(c_{1}t + \text{E}_{1}) + m_{2}(c_{2}t + \text{E}_{2}) + \text{etc.,}\]
with as many terms as there are different kinds of gas in the mixture, $m_{1}$, $m_{2}$, etc. denoting the quantities (by weight) of the several component gases, $c_{1}$, $c_{2}$, etc., their several specific heats at constant volume, $\text{E}_{1}$, $\text{E}_{2}$, etc., other constants, and $t$ the absolute temperature. In like manner the entropy of the gas-mixture is expressed by
\[m_{1}\left( \text{H}_{1} + c_{1}\log_{\text{N}}t - a_{1}\log_{\text{N}}\frac{m_{1}}{v} \right) + m_{2}\left( \text{H}_{2} + c_{2}\log_{\text{N}}t - a_{2}\log_{\text{N}}\frac{m_{2}}{v} \right) + \text{etc.,}\]
where $v$ denotes the volume, and $\text{H}_{1}$, $a_{1}$, $\text{H}_{2}$, $a_{2}$, etc. denote constants relating to the component gases, $a_{1}$, $a_{2}$, etc. being inversely proportional to their several densities. The logarithms are Naperian.
\Pg{g1-375}{375}These expressions for energy and entropy will undoubtedly apply to mixtures of different gases, whatever their chemical relations may be (with such limitations and with such a degree of approximation as belong to other laws of the gaseous state), when no chemical action can take place under the conditions considered. If we assume that they will apply to such cases as we are now considering, although chemical action is possible, and suppose the equilibrium of the mixture with respect to chemical change to be determined by the condition that its entropy has the greatest value consistent with its energy and its volume, we may easily obtain an equation between $m_{1}$, $m_{2}$, etc., $t$ and $v$.\footnote{For certain \textit{a priori} considerations which give a degree of probability to these assumptions, the reader is referred to the paper already cited.}

The condition that the energy does not vary, gives
\[(m_{1}c_{1} + m_{2}c_{2} + \text{etc.})dt + (c_{1}t + \text{E}_{1})dm_{1} + (c_{2}t + \text{E}_{2})dm_{2} + \text{etc.} = 0. \tag*{\EqT{g1-e-5-1}(1)}\]
The condition that the entropy is a maximum implies that its variation vanishes, when the energy and volume are constant.
This gives
\[\begin{gathered}\frac{m_{1}c_{1} + m_{2}c_{2} + \text{etc.}}{t}dt + \left( \text{H}_{1} - a_{1} + c_{1} \log_{\text{N}}t - a_{1} \log_{\text{N}}\frac{m_{1}}{v} \right) dm_{1} \\ + \left( \text{H}_{2} - a_{2} + c_{2} \log_{\text{N}}t - a_{2} \log_{\text{N}}\frac{m_{2}}{v} \right) dm_{2} + \text{etc.} = 0.\end{gathered} \tag*{\EqT{g1-e-5-2}(2)}\]
Eliminating $dt$, we have
\[\begin{gathered}\left( \text{H}_{1} - a_{1} - c_{1} - \frac{\text{E}_{1}}{t} + c_{1} \log_{\text{N}}t - a_{1} \log_{\text{N}}\frac{m_{1}}{v} \right) dm_{1} \\ + \left( \text{H}_{2} - a_{2} - c_{2} - \frac{\text{E}_{2}}{t} + c_{2} \log_{\text{N}}t - a_{2} \log_{\text{N}}\frac{m_{2}}{v} \right) dm_{2} + \text{etc.} = 0.\end{gathered} \tag*{\EqT{g1-e-5-3}(3)}\]

If the case is like that of the peroxide of nitrogen, this equation will have two terms, of which the second may refer to the denser component of the gas-mixture. We shall then have $a_{1} = 2a_{2}$, and $dm_{1} = -dm_{2}$, and the equation will reduce to the form
\[\log \frac{m_{2}v}{m_{1}^2} = -\text{A} - \text{B}\log t + \frac{\text{C}}{t}, \tag*{\EqT{g1-e-5-4}(4)}\]
where common logarithms have been substituted for Naperian, and $\text{A, B}$ and $\text{C}$ are constants. If in place of the quantities of the components we introduce the partial pressures, $p_{1}$, $p_{2}$, due to these components and measured in millimeters of mercury, by means of the relations
\[m_{1} = \frac{p_{1}v}{a_{1}t}\quad m_{2} = \frac{p_{2}v}{\frac{1}{2}a_{1}t},\]
\Pg{g1-376}{376}where $a_{1}$ denotes a constant, we have
\[\begin{aligned} \log \frac{p_{2}}{p_{1}^2} & = -(\text{A} + \log 2a_{1}) - (1 + \text{B})\log t + \frac{\text{C}}{t} \\ & = -\text{A}' - \text{B}'\log t + \frac{\text{C}}{t}, \\ \end{aligned} \tag*{\EqT{g1-e-5-5}(5)}\]
where $\text{A}'$ and $\text{B}'$ are new constants. Now if we denote by $p$ the total pressure of the gas-mixture (in millimeters of mercury), by $\text{D}$ its density (relative to air of the same temperature and pressure), and by $\text{D}_{1}$ the theoretical density of the rarer component, we shall have
\[p : p + p_{2} :: \text{D}_{1} : \text{D}.\]
This appears from the consideration that $p + p_{2}$ represents what the pressure would become, if without change of temperature or volume all the matter in the gas-mixture could take the form of the rarer component. Hence,
\[\begin{aligned} p_{2} & = p\frac{\text{D} - \text{D}_{1}}{\text{D}_{1}}, \\ p_{1} & = p - p_{2} = p \frac{2\text{D}_{1} - \text{D}}{\text{D}_{1}},\end{aligned}\]
\begin{flalign*}&\text{and}&& \frac{p_{2}}{p_{1}^2} = \frac{\text{D}_{1}(\text{D} - \text{D}_{1})}{p(2\text{D}_{1} - \text{D})^2}. &&\end{flalign*}
By substitution in (\Go{g1-e-5-5}{5}) we obtain
\[\log \frac{\text{D}_{1} (\text{D} - \text{D}_{1})}{(2\text{D}_{1} - \text{D})^2} = -\text{A}' - \text{B}' \log t + \frac{\text{C}}{t} + \log p. \tag*{\EqT{g1-e-5-6}(6)}\]
By this formula, when the values of the constants are determined, we may calculate the density of the gas-mixture from its temperature and pressure. The value of $\text{D}_{1}$ may be obtained from the molecular formula of the rarer component. If we compare equations (\Go{g1-e-5-3}{3}), (\Go{g1-e-5-4}{4}) and (\Go{g1-e-5-5}{5}), we see that
\[\text{B}' = \text{B} + 1,\quad \text{B} = \frac{c_{1} - c_{2}}{a_{2}}.\]
Now $c_{1} - c_{2}$ is the difference of the specific heats at constant volume of NO\textsubscript{2} and N\textsubscript{2}O\textsubscript{4}. The general rule that the specific heat of a gas at constant volume and per unit of weight is independent of its \textit{condensation}, would make $c_{1} = c_{2}$, $\text{B} = 0$, and $\text{B}' = 1$. It may easily be shown, with respect to any of the substances considered in this paper,\footnote{For the case of peroxide of nitrogen, see pp.~\Go{g1-180}{180}, \Go{g1-181}{181} in the paper cited above.} that unless the numerical value of $\text{B}'$ greatly exceeds unity, the term $\text{B}' \log t$ may be neglected without serious error, if its omission is compensated in the values given to $\text{A}'$ and $\text{C}$. We may therefore cancel this term, and then determine the remaining constants by comparison of the formula with the results of experiment.

\Pg{g1-377}{377}In the case of a mixture of Cl\textsubscript{2}, PCl\textsubscript{3} and PCl\textsubscript{5}, equation (\Go{g1-e-5-3}{3}) will have three terms distinguished by different suffixes. To fix our ideas, we may make these suffixes \textsubscript{2}, \textsubscript{3} and \textsubscript{5}, referring to Cl\textsubscript{2}, PCl\textsubscript{3} and PCl\textsubscript{5} respectively. Since the constants $a_{2}$, $a_{3}$ and $a_{5}$ are inversely proportional to the densities of these gases,
\[a_{2}dm_{2} = a_{3}dm_{3} = -a_{5}dm_{5},\]
and we may substitute $\frac{1}{a_{2}}$, $\frac{1}{a_{3}}$, $\frac{-1}{a_{5}}$ for $dm_{2}$, $dm_{3}$ and $dm_{5}$ in equation (\Go{g1-e-5-3}{3}), which is thus reduced to the form
\[\log \frac{m_{5}v}{m_{2}m_{3}} = -\text{A} - \text{B}\log t + \frac{\text{C}}{t}. \tag*{\EqT{g1-e-5-7}(7)}\]
If we eliminate $m_{2}$, $m_{3}$, $m_{5}$ by means of the partial pressures $p_{2}$, $p_{3}$, $p_{5}$, we obtain
\[\log \frac{p_{5}}{4p_{2}p_{3}} = -\text{A}' - \text{B}' \log t + \frac{\text{C}}{t}, \tag*{\EqT{g1-e-5-8}(8)}\]
when $\text{A}'$, $\text{B}'$, like $\text{A, B}$ and $\text{C}$, are constants. If the chlorine and the protochloride are in such proportions as arise from the decomposition of the perchloride, $p_{2} = p_{3}$ and $4p_{2}p_{3} = (p_{2} + p_{3})^2$. In this case, therefore, we have
\[\log \frac{p_{5}}{(p_{2} + p_{3})^2} = -\text{A}' - \text{B}' \log t + \frac{\text{C}}{t}. \tag*{\EqT{g1-e-5-9}(9)}\]
It will be seen that this equation is of the same form as equation (\Go{g1-e-5-5}{5}), when $p_{5}$ in (\Go{g1-e-5-9}{9}) is regarded as corresponding to $p_{2}$ in (\Go{g1-e-5-5}{5}), and $p_{2} + p_{3}$ in (\Go{g1-e-5-9}{9}), which represents the pressure due to the products of decomposition, is regarded as corresponding to $p_{1}$ in (\Go{g1-e-5-5}{5}), which has the same signification. It follows that equation (\Go{g1-e-5-5}{5}), as well as (\Go{g1-e-5-6}{6}), which is derived from it, may be regarded as applying to the vapor of perchloride of phosphorus, when the values of the constants are properly determined. This result might have been anticipated, but the longer course which we have taken has given us the more general equations, (\Go{g1-e-5-7}{7}) and (\Go{g1-e-5-8}{8}), which will apply to cases in which there is an excess of chlorine or of the protochloride.

If the gas-mixture considered, in addition to the components capable of chemical action, contains a neutral gas, the expressions for the energy and entropy of the gas-mixture should properly each contain a term relating to this neutral gas. This would make it necessary to add $c_{n}m_{n}$ to the coefficient of $dt$ in (\Go{g1-e-5-1}{1}), and $\frac{c_{n}m_{n}}{t}$ to the coefficient of $dt$ in (\Go{g1-e-5-2}{2}), the suffix $_{n}$ being used to mark the quantities relating to the neutral gas. But these quantities would disappear with the elimination of $dt$, and equation (\Go{g1-e-5-3}{3}) and all the subsequent equations would require no modification, if only $p$ and $\text{D}$ are estimated (in accordance with usage) with exclusion of the pressure and weight
\Pg{g1-378}{378}due to the neutral gas. This result, which may be extended to any number of neutral gases, is simply an expression of Dalton's Law.

We now proceed to the comparison of the formulæ, especially of equation (\Go{g1-e-5-6}{6}), with the results of experiment.

\TableFl{\textsc{Table I.---Peroxide of Nitrogen.}\\
\textit{Experiments at Atmospheric Pressure.}\\
{\small\textsc{Mitscherlich,---R. Müller,---Deville} and \textsc{Troost.}}}{\scriptsize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{d{3.2}|d{3.1}|d{1.3}|d{1.2}d{1.2}d{1.2}d{1.2}|d{1.2}d{1.2}d{1.2}d{1.3}}
\hline
\multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{Pressure.}}} & \multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{\Th{Density\\calculated\\by eq.~(\Go{g1-e-5-10}{10}).}}}} & \multicolumn{4}{c|}{Density observed.} & \multicolumn{4}{c}{Excess of observed density.} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{M---h.} & \multicolumn{3}{c|}{Deville \& Troost.} & \multicolumn{1}{c}{M---h.} & \multicolumn{3}{c}{Deville \& Troost.} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{M---r.} & \multicolumn{3}{c|}{\downbracefill} & \multicolumn{1}{c}{M---r.} & \multicolumn{3}{c}{\downbracefill} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{} & \multicolumn{1}{c}{I.} & \multicolumn{1}{c}{II.} & \multicolumn{1}{c|}{III.} & \multicolumn{1}{c}{} & \multicolumn{1}{c}{I.} & \multicolumn{1}{c}{II.} & \multicolumn{1}{c}{III.} \\
\hline
183.2 & (760\rlap{$)$} & 1.592 &  &  &  & 1.57 &  &  &  & -.022 \\
154.0 & (760\rlap{$)$} & 1.597 &  &  &  & 1.58 &  &  &  & -.017 \\
151.8 & (760\rlap{$)$} & 1.598 &  & 1.50 &  &  &  & -.10 &  & \\
135.0 & (760\rlap{$)$} & 1.607 &  &  &  & 1.60 &  &  &  & -.007 \\
121.8 & (760\rlap{$)$} & 1.622 &  & 1.64 &  &  &  & +.02 &  & \\
121.5 & (760\rlap{$)$} & 1.622 &  &  &  & 1.62 &  &  &  & -.002 \\
111.3 & (760\rlap{$)$} & 1.641 &  &  &  & 1.65 &  &  &  & +.009 \\
100.25 & 760 & 1.677 & 1.72 &  &  &  & +.04 &  &  & \\
100.1 & (760\rlap{$)$} & 1.676 &  &  &  & 1.68 &  &  &  & +.004 \\
100.0 & (760\rlap{$)$} & 1.677 &  & 1.71 &  &  &  & +.03 &  & \\
90.0 & (760\rlap{$)$} & 1.728 &  &  &  & 1.72 &  &  &  & -.008 \\
84.4 & (760\rlap{$)$} & 1.768 &  & 1.83 &  &  &  & +.06 &  & \\
80.6 & (760\rlap{$)$} & 1.801 &  &  &  & 1.80 &  &  &  & -.001 \\
79 & 748 & 1.814 & 1.84 &  &  &  & +.03 &  &  & \\
77.4 & (760\rlap{$)$} & 1.833 &  &  & 1.85 &  &  &  & +.02 & \\
70.0 & (760\rlap{$)$} & 1.920 &  &  &  & 1.92 &  &  &  & .000 \\
70 & 754.5 & 1.919 & 1.95 &  &  &  & +.03 &  &  & \\
68.8 & (760\rlap{$)$} & 1.937 &  & 1.99 &  &  &  & +.05 &  & \\
66.0 & (760\rlap{$)$} & 1.976 &  &  & 2.03 &  &  &  & +.05 & \\
60.2 & (760\rlap{$)$} & 2.067 &  &  &  & 2.08 &  &  &  & +.013 \\
55.0 & (760\rlap{$)$} & 2.157 &  &  & 2.20 &  &  &  & +.04 & \\
52 & 757 & 2.211 & 2.26 &  &  &  & +.05 &  &  & \\
49.7 & (760\rlap{$)$} & 2.255 &  & 2.34 &  &  &  & +.09 &  & \\
49.6 & (760\rlap{$)$} & 2.256 &  &  &  & 2.27 &  &  &  & +.014 \\
45.1 & (760\rlap{$)$} & 2.342 &  &  & 2.40 &  &  &  & +.06 & \\
39.8 & (760\rlap{$)$} & 2.443 &  &  &  & 2.46 &  &  &  & +.017 \\
35.4 & (760\rlap{$)$} & 2.524 &  &  &  & 2.53 &  &  &  & +.006 \\
35.2 & (760\rlap{$)$} & 2.528 &  & 2.66 &  &  &  & +.13 &  & \\
34.6 & (760\rlap{$)$} & 2.539 &  &  & 2.62 &  &  &  & +.08 & \\
32 & 748 & 2.582 & 2.65 &  &  &  & +.07 &  &  & \\
28.7 & (760\rlap{$)$} & 2.642 &  & 2.80 &  &  &  & +.16 &  & \\
28 & 751 & 2.652 & 2.70 &  &  &  & +.05 &  &  & \\
27.6 & (760\rlap{$)$} & 2.661 &  &  & 2.70 &  &  &  & +.04 & \\
26.7 & (760\rlap{$)$} & 2.676 &  &  &  & 2.65 &  &  &  & -.026 \\
\hline
\end{tabular}}

\textit{Peroxide of nitrogen.}---If we take the constants of the equation for this substance from the paper already cited,\footnote{See equation (\Go{g1-e-3-336}{336}) on page~\Go{g1-177}{177},---also the following equations in which the density is given in terms of the temperature and pressure. In comparing these equations, it must be observed that in (\Go{g1-e-3-336}{336}) the pressures are measured in atmospheres, but in this paper in millimeters of mercury.} we have
\[\log \frac{15.89 (\text{D} - 1.589)}{(3.178 - \text{D})^2} = \frac{3118.6}{t_{\text{C}} + 273} + \log p - 12.451, \tag*{\EqT{g1-e-5-10}(10)}\]
$t_{\text{C}}$ denoting the temperature on the centigrade scale. The numbers 3.178 and 1.589 represent the theoretical densities of $\mathrm{N_{2}O_{4}}$ and NO\textsubscript{2}
\Pg{g1-379}{379}respectively. The two other constants were determined by the experiments of Deville and Troost.

The results of these and other experiments at atmospheric pressure, all made by Dumas' method, are exhibited in Table I. The first three columns give the temperature (centigrade), the pressure (in millimeters of mercury),\footnote{760\textsuperscript{mm} has been assumed as the pressure of the atmosphere in all cases in which the precise pressure is not recorded in the published account of the experiments. The figures inserted in the columns of pressures are in such cases enclosed in parentheses. The same course has been followed in the subsequent tables. With respect to the principal series of observations by Deville and Troost (series III), it is stated that the barometer varied between 747 and 764 millimeters. A difference of 13 millimeters in the pressure would in no case cause a difference of .005 in the calculated densities. In this series, therefore, the errors due to this circumstance are not very serious.} and the density calculated from the temperature and pressure by equation (\Go{g1-e-5-10}{10}). The subsequent columns give the densities observed by different authorities, and the excess of the observed over the calculated densities. In the first column of observed densities, we have one observation by Mitscherlich\footnote{\textit{Pogg. Ann.}, vol.~xxix (1833), p.~220.} (at 100.25$^\circ$) and five by R. Müller.\footnote{\textit{Lieb. Ann.}, vol.~cxxii (1862), p.~15.} The three remaining columns contain each the results of a series of experiments by Deville and Troost.\footnote{\textit{Comptes Rendus}, vol.~lxiv (1867), p.~237.} In each series the experiments were made with increasing temperatures, and with the same vessel, without refilling. It should be observed that the results of the three series are not regarded by their distinguished authors as of equal weight. It is expressly stated that the numbers in the two earlier series, and especially in the first, may be less exact. The last series agrees very closely with the formula. It was from this that the constants of the formula were determined. The experiments of series I and II, and those of Mitscherlich and Müller, give somewhat larger values, with a single exception, as is best seen in the columns which give the excess of the observed density. The differences between the different columns are far too regular to be attributed to the accidental errors of the individual observations, except in the case of the experiment at 151.8$^\circ$, where some accident has evidently occurred either in the experiment itself or in the reduction of the result. Setting this observation aside, we must look for some constant cause for the other discrepancies between the different series.

We can hardly attribute these discrepancies to difference in the material employed, or to air or other foreign substance imperfectly expelled from the flask. For impurities which increase the density would make the divergence between the different series greatest when the densities are the least, whereas the divergences seem to vanish as the density approaches the limiting value. (A similar
\Pg{g1-380}{380}objection would apply to the supposition of any error in the determination of the weight of the flask when filled with air alone.) But if we should attribute the divergences to an impurity which diminishes the density (as air), we should be driven to the conclusion that the first series of Deville and Troost gives the most correct results, and that all the best attested numbers at temperatures below 90$^\circ$ are considerably in the wrong. It does not seem possible to account for these discrepancies by any causes which would apply to cases of normal or constant density. They are illustrations of the general fact that when the density varies rapidly with the temperature, determinations of density for the same temperature and pressure by different observers, or different determinations by the same observer, exhibit discordances which are entirely of a different order of magnitude from those which occur with substances of normal or constant densities, or which occur with the same substance at temperatures at which the density approaches a constant value. In some cases such results may be accounted for by carelessness on the part of the observers, not controlled by a comparison of the result with a value already known. But such an explanation is inadequate to explain the general fact, and evidently inadmissible in the present case.

It is probable that these discrepancies are in part attributable to a circumstance which has been noticed by M. Wurtz, in his account of his experiments upon the vapor-density of bromhydrate of amylene, in the following words:---``Le temps pendant lequel la vapeur est maintenue à la température où l'on détermine la densité n'est pas sans influence sur les nombres obtenus. C'est ce qui résult des deux expériences faites à 225 degrés avec des produits identiques. Dans la première, la vapeur a été portée rapidement à 225 degrés. Dans la seconde elle a été maintenue pendant dix minutes à cette température. On voit que les nombres trouvés pour les densités ont été fort différents. (The numbers were 4.69 and 3.68 respectively.) Ce résultat ne doit point surprendre si l'on considère que le phénomène de décomposition de la vapeur doit absorber de la chaleur, et que les quantités de chaleur nécessaires pour produire et la dilatation et la décomposition ne sauraient être fournies instantanément.''\footnote{\textit{Comptes Rendus,} t. lx, p.~730.}

It is not difficult to form an estimate of the quantities of heat which come into play in such cases. With respect to peroxide of nitrogen, it was estimated in the paper already cited that the heat absorbed in the conversion of a unit of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2} under constant pressure is represented by 7181 $a_{2}$. (The heat is supposed to be measured in units of mechanical work.) Now the external
\Pg{g1-381}{381}work done by the conversion of a unit of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2} under constant pressure is $a_{2}t$. Therefore, the ratio of the heat absorbed to the external work done by the conversion of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2} is $7181 \div t$, or 23 at the temperature of 40$^\circ$ centigrade. Let us next consider how much more rapidly this vapor expands with increase of temperature at constant pressure than air. From the necessary relation
\[v = \frac{kmt}{p\text{D}},\]
where $m$ denotes the weight of the vapor, and $k$ a constant, we obtain
\[\left( \frac{dv}{dt} \right)_{p} = \frac{v}{t} - \frac{v}{\text{D}}\left( \frac{d\text{D}}{dt} \right)_{p},\]
where the suffix $_{p}$ indicates that the differential coefficients are for constant pressure. The last term of this expression evidently denotes the part of the expansion which is due to the conversion of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2}, and the preceding term the expansion which would take place if there were no such conversion, and which is identical with the expansion of the same volume of air under the same circumstances. The ratio of the two terms is $-\frac{t}{\text{D}}\left( \frac{d\text{D}}{dt} \right)_{p}$, the numerical value of which for the temperature of 40$^\circ$ is 2.42, as may be found by differentiating equation (\Go{g1-e-5-10}{10}), or, with less precision, from the numbers in the third column of Table I. Let us now suppose that equal volumes of peroxide of nitrogen and of air at the temperature of 40$^\circ$ and the pressure of one atmosphere receive equal infinitesimal increments of temperature under constant pressure. The heat absorbed by the peroxide of nitrogen on account of the conversion of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2} is 23 times the external work due to the same cause, and this work is 2.42 times the external work done by the expansion of the air. But the heat absorbed by the air in expanding under constant pressure is well known to be 3.5 times the work done. Therefore the heat absorbed on account of the conversion of $\mathrm{N_{2}O_{4}}$ into NO\textsubscript{2} is (23 $\times$ 2.42 ÷ 3.5 =) 15.9 times the heat absorbed by the air. To obtain the whole heat absorbed by the vapor we must add that which would be required if no conversion took place. At 40$^\circ$ the vapor of peroxide of nitrogen contains about 54 molecules of $\mathrm{N_{2}O_{4}}$ to 46 of NO\textsubscript{2}, as may easily be calculated from its density. The specific heat for constant pressure of a mixture in such proportions of gases of such molecular formulæ, if no chemical action could take place, would be about twice that of the same volume of air. Adding this to the heat absorbed by the chemical action we obtain the final result,---that at 40$^\circ$ and the pressure of the atmosphere the specific
\Pg{g1-382}{382}heat of peroxide of nitrogen at constant pressure is about eighteen times that of the same volume of air.\footnote{Similar calculations from less precise data for the bromhydrate of amylene at 225$^\circ$ seem to indicate a specific heat as much as forty times as great as that of the same volume of air.}

But the greater amount of heat which is required to bring the vapor to the desired temperature is only one factor in the increased liability to error in cases of this kind. The expansion of peroxide of nitrogen for increase of temperature under constant pressure at 40$^\circ$ is 3.42 times that of air. If, then, in a determination of density, the vapor fails to reach the temperature of the bath, the error due to the difference of the temperature of the vapor and the bath, will be 3.42 times as great as would be caused by the same difference of temperatures in the case of any vapor or gas having a constant density. When we consider that we are liable not only to the same, but to a much greater difference of temperatures in a case like that of peroxide of nitrogen, when the exposure to the heat is of the same duration, it is evident that the common test of the exactness of a process for the determination of vapor-densities, by applying it to a case in which the density is nearly constant, is entirely insufficient.

That the experiments of the III\textsuperscript{d} series of Deville and Troost give numbers so regular and so much lower than the other experiments is probably to be attributed in part to the length of time of exposure to the heat of the experiment, which was half an hour in this series,---for the other series, the time is not given.

Another point should be considered in this connection. During the heating of the vapor in the bath, it is not immaterial whether the flask is open or closed. This will appear, if we compare the values of $\left( \frac{d\text{D}}{dt} \right)_{p}$ and $\left( \frac{d\text{D}}{dt} \right)_{v},$ the differential coefficients of the density with respect to the temperature on the suppositions, respectively, of constant pressure, and of constant volume. For 40$^\circ$, we have
\[\left( \frac{d\text{D}}{dt} \right)_{p} = .0189,\quad \left( \frac{d\text{D}}{dt} \right)_{v} = .0163,\]
the first number being obtained immediately from equation (\Go{g1-e-5-10}{10}) by differentiation, and the second by differentiation after substitution of $\frac{kmt}{v\text{D}}$ for $p$. The ratio of these numbers evidently gives the proportion in which the chemical change takes place under the two suppositions. This shows that only about six-sevenths of the heat required for the chemical change can be supplied before opening the flask, and the remainder of this heat as well as that required for expansion must be supplied after the opening. The errors due
\Pg{g1-383}{383}to this source may evidently be diminished by diminishing the intervals of temperature between the successive experiments in a series of this kind, and also by diminishing the opening made in the flask, which increases the time for which the flask may be left open without danger of the entrance of air. In the III\textsuperscript{d} series of experiments by Deville and Troost, the intervals of temperature did not exceed ten degrees (except after the density had nearly reached its limiting value), and the neck of the flask was drawn out into a very fine tube.

In Table II, which relates to experiments on the same substance at pressures less than that of the atmosphere, the principal series is that of Naumann,\footnote{\textit{Berichte der deutschen chemischen Gesellschaft}, Jahrgang xi (1878), S. 2045.} which commences a few degrees below the lowest temperatures of Deville and Troost, and extends to $-6^\circ$ centigrade, the pressures varying from 301 to 84 millimeters. These experiments were made by the method of Gay-Lussac. The numbers in the column of observed densities have been re-calculated from the more immediate results of the experiments, and are not in all cases identical with those given in Professor Naumann's paper. Every case of difference is marked with brackets. Instead of the numbers [2.66], [2.62], [2.85], [2.94], Naumann's paper has 2.57, 2.65, 2.84, 3.01, respectively. In some cases the temperatures and pressures of two experiments are so nearly the same that it would be allowable to average the results, at least in the column of excess of observed density. In such cases the numbers in this column have been united by a brace. The greatest difference between the observed and calculated densities is .16, which occurs at the least pressure, 84 millimeters. In this experiment the weight of the substance employed is also less than in any other experiment. Under such circumstances, the liability to error is of course greatly increased. The average difference between the observed and calculated densities is .063. Since these differences are almost uniformly positive and increase as the temperature diminishes, it is evident that they might be considerably diminished by slight changes in the constants of equation (\Go{g1-e-5-10}{10}), without seriously impairing the agreement of that equation with the experiments of Deville and Troost. But it has not seemed necessary to re-calculate the formula, which, in its present form, will at least illustrate the degree of accuracy with which densities at low pressures and at temperatures below the boiling point of the liquid may be derived from experiments at atmospheric pressure above the boiling point. Moreover, the excess of observed density may be due in part to a circumstance mentioned by Professor Naumann, that the chemical action between the vapor and the
\Pg{g1-384}{384}mercury diminished the volume of the vapor, and thus increased the numbers obtained for the density.

\TableFl{\textsc{Table II.---Peroxide of Nitrogen.}\\
\textit{Experiments at less than Atmospheric Pressure.}\\
{\small\textsc{Playfair and Wanklyn,---Troost,---Naumann.}}}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{3pt}
\begin{tabular}{d{3.1}|d{3.1}|d{1.3}|d{1.3}d{1.2}d{2.2}|d{1.3}d{1.2}d{1.2}l@{\,}}
\hline
\multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{Pressure.}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Density\\calculated\\by eq.~(\Go{g1-e-5-10}{10}).}}}} & \multicolumn{3}{c|}{Density observed.} & \multicolumn{4}{c}{Excess of obs. density.} \\[6.5pt]
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{P. \& W.} & \multicolumn{1}{c}{T.} & \multicolumn{1}{c|}{N.} & \multicolumn{1}{c}{P. \& W.} & \multicolumn{1}{c}{T.} & \multicolumn{1}{c}{N.} & \\[6.5pt]
\hline
97.5 & (301\rlap{$)$} & 1.631 & 1.783 &  &  & +.152 &  &  & \\
27 & 35 & 1.90 &  & 1.6 &  &  & -.30 &  & \\
27 & 16 & 1.77 &  & 1.59 &  &  & -.18 &  & \\
24.5 & (323\rlap{$)$} & 2.524 & 2.52 &  &  & -.004 &  &  & \\
22.5 & 136.5 & 2.34 &  &  & 2.35 &  &  & +.01 & \\
22.5 & 101 & 2.26 &  &  & 2.28 &  &  & +.02 & \\
21.5 & 161 & 2.41 &  &  & 2.38 &  &  & -.03 & \multicolumn{1}{@{}l@{}}{\TwoBrace} \\
20.8 & 153.5 & 2.41 &  &  & 2.46 &  &  & +.05 & \\
20 & 301 & 2.59 &  &  & 2.70 &  &  & +.11 & \\
18.5 & 136 & 2.43 &  &  & 2.45 &  &  & +.02 & \\
18 & 279 & 2.61 &  &  & 2.71 &  &  & +.10 & \\
17.5 & 172 & 2.51 &  &  & 2.52 &  &  & +.01 & \multicolumn{1}{@{}l@{}}{\TwoBrace} \\
16.8 & 172 & 2.53 &  &  & 2.55 &  &  & +.02 & \\
16.5 & 224 & 2.59 &  &  & [2.66] &  &  & +.07 & \multicolumn{1}{@{}l@{}}{\TwoBrace} \\
16 & 228.5 & 2.61 &  &  & [2.62] &  &  & +.01 & \\
14.5 & 175 & 2.58 &  &  & 2.63 &  &  & +.05 & \\
11.3 & (159\rlap{$)$} & 2.620 & 2.645 &  &  & +.025 &  &  & \\
11 & 190 & 2.66 &  &  & 2.76 &  &  & +.10 & \\
10.5 & 163 & 2.64 &  &  & 2.73 &  &  & +.09 & \\
4.2 & (129\rlap{$)$} & 2.710 & 2.588 &  &  & -.122 &  &  & \\
4 & 172.5 & 2.77 &  &  & 2.85 &  &  & +.08 & \\
2.5 & 145 & 2.76 &  &  & [2.85] &  &  & +.09 & \\
1 & 138 & 2.78 &  &  & 2.84 &  &  & +.06 & \\
-1 & 153 & 2.83 &  &  & 2.87 &  &  & +.04 & \\
-3 & 84 & 2.76 &  &  & 2.92 &  &  & +.16 & \\
-5 & 123 & 2.85 &  &  & 2.98 &  &  & +.13 & \multicolumn{1}{@{}l@{}}{\TwoBrace} \\
-6 & 125.5 & 2.87 &  &  & [2.94] &  &  & +.07 & \\
\hline
\end{tabular}}

The same table includes two experiments of Troost,\footnote{\textit{Comptes Rendus}, t. lxxxvi (1878), p. 1395.} by Dumas' method, but at the very low pressures of 35\textsuperscript{mm} and 16\textsuperscript{mm}. In such experiments we cannot expect a close agreement with the formula, for the same error in the determination of the weight of the vapor, which would make a difference of .01 in the density in experiments at atmospheric pressure, would make a difference of .21 or .47 in the circumstances of these experiments. In fact, the numbers obtained differ considerably from those demanded by the formula.

There remain four experiments by Playfair and Wanklyn\footnote{\textit{Trans. Roy. Soc. Edinb.}, vol. xxii (1861), p. 463.} in which Dumas' method was varied by diluting the vapor with nitrogen. The numbers in the column of pressures represent the total pressure diminished by the pressure which the nitrogen alone would have exerted. They are not quite accurate, since the data given in the memoir cited only enable us to determine the ratios
\Pg{g1-385}{385}of the total and the partial pressures. The numbers here given are obtained by setting the total pressure, which was that of the atmosphere at the time of the experiment, equal to 760\textsuperscript{mm}. The effect of this inaccuracy upon the calculated densities would be small. Two of these observations agree closely with the formula; and two show considerable divergence, but in opposite directions, and these are the two in which the quantities of peroxide of nitrogen were the smallest. The differences appear to be attributable rather to the difficulty of a precise determination of the quantities of nitrogen and of vapor, than to any effect of the one upon the other.

Special interest attaches to experiments at the same or nearly the same temperature but different pressures. For with experiments at the same temperature, the constants of the formula which are determined by observation are reduced to one, so that the verification of the formula by experiment cannot possibly be regarded as a case of interpolation. It is not necessary that the temperatures should be exactly the same, for it will be conceded that the formula represents the actual function well enough to answer for adjusting slight differences of temperature ; but it is necessary that the range of pressures should be considerable in order that the differences of density should be large in proportion to the probable errors of observation. But the pressures must not be so low that accurate determinations become impossible.

In the experiments of Naumann we see some fair correspondences with the formula in respect to the influence of pressure, especially in the first four experiments of the list, where, if we average the results of the third and fourth experiments, as is evidently allowable, the observed values follow very closely the fluctuations of the calculated, extending from 2.26 to 2.41. In other cases the agreement is less satisfactory. The circumstance that the experiments at the two highest pressures (301 and 279\textsuperscript{mm}) give results exceeding the calculated values considerably more than any other experiments at adjacent temperatures may seem to indicate that the densities increase with the pressures more rapidly than the formula allows; but the differences are not too large to be ascribed to errors of observation, and the experiment at the lowest pressure (84\textsuperscript{mm}) also shows a large excess of observed density.

A much more critical test may be found in the comparison of Naumann's experiments with those of Deville and Troost, notwithstanding the interval of about 4$^\circ$ of temperature. The formula requires that a diminution of pressure from 760 to 101 millimeters shall reduce the density from 2.676 at 26.7$^\circ$ to 2.26 at 22.5$^\circ$, notwithstanding the effect of the change of temperature. Experiment
\Pg{g1-386}{386}gives a reduction of density from 2.65 to 2.28, which is about one-ninth less. This is, it will be observed, a deviation from the formula in the opposite direction from that which the experiments of Naumann alone, or a comparison of the experiments of Troost with those of Deville and Troost, seemed to indicate. The experiment here compared with Naumann's belongs to the III\textsuperscript{d} series of Deville and Troost. If instead of this experiment we should take an average of the experiments at lowest temperature in the II\textsuperscript{d} and III\textsuperscript{d} series, the agreement with the formula with respect to the effect of change of pressure would be almost perfect.

\textit{Formic acid.}---In Table III, the determinations of Bineau are compared with the densities calculated by the formula
\[\log \frac{1.589(\text{D} - 1.589)}{(3.178 - \text{D})^2} = \frac{3800}{t_{\text{C}} + 273} + \log p - 12.641. \tag*{\EqT{g1-e-5-11}(11)}\]
The observed densities are taken from the eighteenth volume of the third series of the \textit{Annales de Chimie et de Physique} (1846), except in three cases, distinguished by parentheses, which are earlier determinations published in the nineteenth volume of the \textit{Comptes Rendus} (1844). It may be added that the pressure (\Go{g1-e-3-687}{687}) for the experiment at 108$^\circ$ is taken from Erdmann's \textit{Journal für praktische Chemie} (vol.~xl, p.~44), the impression being imperfect in the \textit{Annales}, in the copies to which the writer has been able to refer, where the figures look much like 637. (The pressure 637 would make the calculated density 2.28.)

In the column which gives the excess of observed densities, the effect of nearness to the state of saturation is often very marked. Such cases are distinguished by an asterisk. The temperature of 99.5$^\circ$ is below the boiling point of formic acid, and the higher pressures employed at this temperature cannot be far from the pressure of saturated vapor. With respect to lower temperatures, we have the statement of Bineau that the pressure of saturated vapor is about 19\textsuperscript{mm} at 13$^\circ$, 20.5\textsuperscript{mm} at 15$^\circ$, 33.5\textsuperscript{mm} at 22$^\circ$, and 53.5\textsuperscript{mm} at 32$^\circ$. By interpolation between the \textit{logarithms} of these pressures (in a single case, by \textit{extrapolation}), we obtain the following result:---

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{ld{2.2}d{2.2}d{2.2}d{2.2}d{2.2}}
Temperature, & 10.5 & 12.5 & 16 & 18.5 & 22 \\
Pressure of sat. vapor, & 16.6 & 18.5 & 22 & 26.2 & 33.5 \\
Pressure of experiment, & 14.69 & 15.20 & 15.97 & 23.53 & 25.17 \\
\end{tabular}}

\TableFl{\Pg{g1-387}{387}\textsc{Table III.---Formic Acid.}\\
{\small\textsc{Experiments of Bineau.}}}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{longtable}{d{3.1}|d{3.2}|d{1.2}|d{2.2}|d{2.2}}
\hline
\multicolumn{1}{c|}{Temperature.} & \multicolumn{1}{c|}{Pressure.} & \multicolumn{1}{c|}{\Th{Density\\calculated by\\eq.~(\Go{g1-e-5-11}{11}).}} & \multicolumn{1}{c|}{\Th{Density\\observed.}} & \multicolumn{1}{c}{\Th{Excess\\of observed\\density.}} \\
\hline
\endhead
216.0 & 690 & 1.60 & 1.61 & +.01 \\
184.0 & 750 & 1.64 & 1.68 & +.04 \\
125.5 & 687 & 2.03 & 2.05 & +.02 \\
125.5 & 645 & 2.02 & 2.03 & +.01 \\
124.5 & 670 & 2.04 & 2.06 & +.02 \\
124.5 & 640 & 2.03 & 2.04 & +.01 \\
118.0 & 655 & 2.13 & (2.14) & (+.01) \\
118.0 & 650 & 2.13 & 2.13 & .00 \\
117.5 & 688 & 2.15 & 2.13 & -.02 \\
115.5 & 649 & 2.17 & 2.20 & +.03 \\
115.5 & 640 & 2.16 & 2.16 & .00 \\
115 & 655 & 2.18 & (2.13) & (-.05) \\
111.5 & 690 & 2.25 & 2.22 & -.03 \\
111.5 & 690 & 2.25 & 2.25 & .00 \\
111 & 608 & 2.22 & (2.13) & (-.09) \\
108 & [687\rlap{$]$} & 2.30 & 2.31 & +.01 \\
105.0 & 691 & 2.35 & 2.35 & .00 \\
105.0 & 650 & 2.34 & 2.33 & -.01 \\
105.0 & 630 & 2.33 & 2.32 & -.01 \\
101.0 & 693 & 2.42 & 2.44 & +.02 \\
101.0 & 650 & 2.40 & 2.41 & +.01 \\
99.5 & 690 & 2.44 & 2.52 & +.08\rlap{*} \\
99.5 & 684 & 2.44 & 2.49 & +.05 \\
99.5 & 676 & 2.44 & 2.46 & +.02 \\
99.5 & 662 & 2.43 & 2.44 & +.01 \\
99.5 & 641 & 2.42 & 2.42 & .00 \\
99.5 & 619 & 2.41 & 2.41 & .00 \\
99.5 & 602 & 2.41 & 2.40 & -.01 \\
99.5 & 557 & 2.39 & 2.34 & -.05 \\
 &  &  &  & \\[-6pt]
34.5 & 28.94 & 2.82 & 2.77 & -.05 \\
31.5 & 3.04 & 2.40 & 2.60 & +.20 \\
30.5 & 8.83 & 2.67 & 2.69 & +.02 \\
30.0 & 18.28 & 2.81 & 2.76 & -.05 \\
29.0 & 27.40 & 2.88 & 2.83 & -.05 \\
24.5 & 17.39 & 2.88 & 2.86 & -.02 \\
22.0 & 25.17 & 2.95 & 3.05 & +.10\rlap{*} \\
20.0 & 16.67 & 2.93 & 2.94 & +.01 \\
20.0 & 7.99 & 2.84 & 2.85 & +.01 \\
20.0 & 2.72 & 2.64 & 2.80 & +.16 \\
18.5 & 23.53 & 2.98 & 3.23 & +.25\rlap{*} \\
16.0 & 15.97 & 2.97 & 3.13 & +.16\rlap{*} \\
15.5 & 2.61 & 2.72 & 2.86 & +.14 \\
15.0 & 7.60 & 2.90 & 2.93 & +.03 \\
12.5 & 15.20 & 3.00 & 3.14 & +.14\rlap{*} \\
11.0 & 7.26 & 2.95 & 3.02 & +.07 \\
10.5 & 14.69 & 3.01 & 3.23 & +.22\rlap{*} \\
\hline
\end{longtable}}
Whether the large excess of observed density in these cases represents a property of the vapor, or an incipient condensation on the walls of the vessel which contains it, as has been supposed by eminent physicists in similar cases, we need not here discuss.

If we reject these cases of nearly saturated vapor, as well as the three earlier determinations, there remain 25 experiments at pressures somewhat less than one atmosphere in which the maximum difference
\Pg{g1-388}{388}between the observed and calculated densities is .05, and the average difference .016; nine experiments at pressures ranging from 29\textsuperscript{mm} to 7\textsuperscript{mm}, in which the maximum difference is .07 and the average .035; and three experiments at pressures of about 3\textsuperscript{mm}, in which the average difference is .17. The extraordinary precision of the determinations at low pressures is doubtless due to the large scale on which the experiments were conducted. All the experiments at temperatures below 99$^\circ$ were made with a globe of the capacity of 5$\tfrac{1}{2}$ liters with a stem of suitable length to hold the barometric column.

The agreement is certainly as good as could be desired, and shows the accuracy of which the method of observation is capable. But in no part of the thermometric scale do we find so great a range of pressures as might be desired, without using pressures too low for accurate results, or observations which are to be rejected for other reasons.

\textit{Acetic acid.}---For this substance the densities have been calculated by the formula
\[\log \frac{2.073 (\text{D} - 2.073)}{(4.146 - \text{D})^2} = \frac{3520}{t_{\text{C}} + 273} + \log p - 11.349, \tag*{\EqT{g1-e-5-12}(12)}\]
the constants 3520 and 11.349 being derived from the determinations of Cahours and Bineau, which with those of Horstmann and Troost are given in Table IV. The experiments of Cahours and Horstmann were made under atmospheric pressure, those of Horstmann\footnote{\textit{Lieb. Ann.}, suppl. vi, p.~65.} by the method of Bunsen, those of Cahours presumably by the method of Dumas. The numbers in the first column of the densities observed by Cahours are taken from the twentieth volume (1845) of the \textit{Comptes Rendus}, except a few cases, distinguished by parentheses, which are taken from the preceding volume (1844).
The numbers in the second column are taken from his \textit{Leçons de chimie générale élémentaire}, 1856. These numbers seem to be based in part upon new experiments and in part upon a revision of the observations recorded in the \textit{Comptes Rendus}, the calculations being carried out to another figure of decimals. They are therefore entitled to a greater weight than the numbers of the preceding column.

The agreement of the formula with the numbers given in the \textit{Leçons de chimie} is very good, the greatest divergences being .080 at 190$^\circ$ and .062 at 180$^\circ$. But at 190$^\circ$ the table in the \textit{Comptes Rendus} agrees precisely with the formula, and at 171$^\circ$ (the next experiment) it shows a divergence in the opposite direction. The next divergences in the order of magnitude are $-.033$, $-.036$, $-.032$
\TableFl{\Pg{g1-389}{389}\textsc{Table IV.---Acetic Acid.}\\
{\small\textsc{Experiments of Cahours,---Horstmann,---Bineau,---Troost.}}}{\scriptsize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.5pt}
\begin{longtable}{d{3.1}|d{3.2}|d{1.3}|d{2.2}d{1.3}d{1.3}|d{2.2}d{1.3}d{1.3}}
\hline
\multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{Pressure.}}} & \multicolumn{1}{c|}{\multirow{4}{*}[-2.5pt]{\Zero{\Th{Density\\calculated\\by eq.~(\Go{g1-e-5-12}{12}).}}}} & \multicolumn{3}{c|}{Density observed.} & \multicolumn{3}{c}{Excess of observed density.} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{2}{c}{Cahours.} & \multicolumn{1}{c|}{} & \multicolumn{2}{c}{Cahours.} & \multicolumn{1}{c}{} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{2}{c}{\downbracefill} & \multicolumn{1}{c|}{} & \multicolumn{2}{c}{\downbracefill} & \multicolumn{1}{c}{} \\
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{C. R.} & \multicolumn{1}{c}{Leçons.} & \multicolumn{1}{c|}{\Th{Horst-\\mann.}} & \multicolumn{1}{c}{C. R.} & \multicolumn{1}{c}{Leçons.} & \multicolumn{1}{c}{\Th{Horst-\\mann.}} \\
\hline
\endhead
338 & (760\rlap{$)$} & 2.077 & 2.08 &  &  & .00 &  & \\
336 & (760\rlap{$)$} & 2.077 &  & 2.082 &  &  & +.005 & \\
327 & (760\rlap{$)$} & 2.078 & 2.08 & 2.085 &  & .00 & +.007 & \\
321 & (760\rlap{$)$} & 2.079 & 2.08 & 2.083 &  & .00 & +.004 & \\
308 & (760\rlap{$)$} & 2.081 &  & 2.085 &  &  & +.004 & \\
300 & (760\rlap{$)$} & 2.082 & 2.08 &  &  & .00 &  & \\
295 & (760\rlap{$)$} & 2.084 &  & 2.083 &  &  & -.001 & \\
280 & (760\rlap{$)$} & 2.089 & 2.08 &  &  & -.01 &  & \\
272 & (760\rlap{$)$} & 2.093 &  & 2.088 &  &  & -.005 & \\
254.6 & 747.2 & 2.105 &  &  & 2.135 &  &  & +.030 \\
252 & (760\rlap{$)$} & 2.108 &  & 2.090 &  &  & -.018 & \\
250 & (760\rlap{$)$} & 2.111 & 2.08 &  &  & -.03 &  & \\
240 & (760\rlap{$)$} & 2.122 &  & 2.090 &  &  & -.032 & \\
233.5 & 752.8 & 2.132 &  &  & 2.195 &  &  & +.063 \\
231 & (760\rlap{$)$} & 2.137 & (2.12) & 2.101 &  & (-.02) & -.036 & \\
230 & (760\rlap{$)$} & 2.139 & 2.09 &  &  & -.05 &  & \\
219 & (760\rlap{$)$} & 2.165 & 2.17 & 2.132 &  & +.01 & -.033 & \\
200 & (760\rlap{$)$} & 2.239 & 2.22 & 2.248 &  & -.02 & +.009 & \\
190 & (760\rlap{$)$} & 2.298 & 2.30 & 2.378 &  & .00 & +.080 & \\
181.7 & 749.7 & 2.359 &  &  & 2.419 &  &  & +.060 \\
180 & (760\rlap{$)$} & 2.376 &  & 2.438 &  &  & +.062 & \\
171 & (760\rlap{$)$} & 2.466 & 2.42 &  &  & -.05 &  & \\
170 & (760\rlap{$)$} & 2.477 &  & 2.480 &  &  & +.003 & \\
165.0 & 754.1 & 2.534 &  &  & 2.647 &  &  & +.113 \\
162 & (760\rlap{$)$} & 2.575 &  & 2.583 &  &  & +.008 & \\
160.3 & 751.6 & 2.594 &  &  & 2.649 &  &  & +.055 \\
160 & (760\rlap{$)$} & 2.601 & 2.48 &  &  & -.12 &  & \\
152 & (760\rlap{$)$} & 2.716 & (2.72) & 2.727 &  & (.00) & +.011 & \\
150 & (760\rlap{$)$} & 2.747 & 2.75 &  &  & .00 &  & \\
145 & (760\rlap{$)$} & 2.826 & (2.75) &  &  & (-.08) &  & \\
140 & (760\rlap{$)$} & 2.910 & 2.90 & 2.907 &  & -.01 & -.003 & \\
134.3 & 748.8 & 3.001 &  &  & 3.108 &  &  & +.107 \\
131.3 & 754.1 & 3.055 &  &  & 3.070 &  &  & +.015 \\
130 & (760\rlap{$)$} & 3.082 & 3.12 & 3.105 &  & +.04 & +.023 & \\
128.6 & 752.9 & 3.103 &  &  & 3.079 &  &  & -.024 \\
125 & (760\rlap{$)$} & 3.168 & 3.20 &  &  & +.03 &  & \\
124 & (760\rlap{$)$} & 3.185 &  & 3.194 &  &  & +.009 & \\
\cline{4-9}
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{Bineau.} & \multicolumn{1}{c}{} & \multicolumn{1}{c|}{Troost.} & \multicolumn{1}{c}{Bineau.} & \multicolumn{1}{c}{} & \multicolumn{1}{c}{Troost.} \\
132 & 757 & 3.05 & (2.86) &  &  & (-.19) &  & \\
130 & 59.7 & 2.31 &  &  & 2.12 &  &  & -.19 \\
130 & 30.6 & 2.21 &  &  & 2.10 &  &  & -.11 \\
129 & 633 & 3.03 & (2.88) &  &  & (-.15) &  & \\
36.5 & 11.32 & 3.63 & 3.62 &  &  & -.01 &  & \\
35.0 & 11.19 & 3.65 & 3.64 &  &  & -.01 &  & \\
30.0 & 6.03 & 3.61 & 3.60 &  &  & -.01 &  & \\
28.0 & 10.03 & 3.75 & 3.75 &  &  & .00 &  & \\
24.0 & 5.75 & 3.71 & 3.70 &  &  & -.01 &  & \\
22.0 & 8.64 & 3.82 & 3.85 &  &  & +.03 &  & \\
22 & 2.70 & 3.59 & 3.56 &  &  & -.03 &  & \\
21.0 & 4.06 & 3.70 & 3.72 &  &  & +.02 &  & \\
20.5 & 10.03 & 3.86 & 3.95 &  &  & +.09 &  & \\
20.0 & 8.55 & 3.84 & 3.88 &  &  & +.04 &  & \\
20.0 & 5.56 & 3.77 & 3.77 &  &  & .00 &  & \\
19.0 & 4.00 & 3.73 & 3.75 &  &  & +.02 &  & \\
19 & 2.60 & 3.65 & 3.66 &  &  & +.01 &  & \\
12.0 & 5.23 & 3.88 & 3.92 &  &  & +.04 &  & \\
12 & 2.44 & 3.77 & 3.80 &  &  & +.03 &  & \\
11.5 & 3.76 & 3.84 & 3.88 &  &  & +.04 &  & \\
\hline
\end{longtable}}
\Pg{g1-390}{390}at 219$^\circ$, 231$^\circ$, 240$^\circ$, respectively. Here the table in the \textit{Comptes Rendus} agrees substantially with that of the \textit{Leçons}, but the experiments of Horstmann show a divergence in the opposite direction. In fact, the three columns of observed densities nowhere agree in the direction of their divergence from the formula.

The somewhat decided differences between the results of Horstmann and those of Cahours may be due in part to the different methods of observation, especially to the entirely different manner of applying the heat and measuring the temperature. But the higher values obtained by Horstmann cannot be accounted for by too short an exposure to the source of heat, for his experiments were made with decreasing temperatures.

The determinations of Bineau are taken from the same sources as those on formic acid, the earlier determinations being distinguished as before by parentheses. One of these (at 132$^\circ$) was made by the method of Dumas, the other by that of Gay-Lussac. The smallness of the observed densities appears due to the presence of water. (An acidimetric test gave 295 parts of acid in 306.) The other experiments were made with the same apparatus which was used with formic acid and show even greater regularity in their results than the experiments with that substance. Only in one case is the influence of proximity to saturation seen, viz., at 20.5$^\circ$ and 10.03\textsuperscript{mm}, the pressure of saturated vapor at this temperature being about 12.7\textsuperscript{mm}.\footnote{This number is obtained from data given by Bineau by the same kind of interpolation which was used for formic acid.} In the remaining fifteen observations of this series, notwithstanding the very low pressures employed (from 2.44 to 11.32), the greatest difference between the observations and the formula is .04, and the average difference .02.

The two observations by Troost\footnote{\textit{Comptes Rendus}, vol.~lxxxvi (1878), p. 1395.} were made by the method of Dumas, but at pressures very low for this method. The results obtained differ considerably from the formula, but not so much as in the case of his experiments at low pressure with peroxide of nitrogen.

Table V contains the experiments of Naumann\footnote{\textit{Lieb. Ann.}, vol.~clv, p.~325.} on acetic acid. These consist of ten series (distinguished by the letters A, B, C, etc.) of observations by Hoffmann's method.\footnote{This is a modification of the method of Gay-Lussac, in which the heat is supplied by a vapor bath.} The temperatures of the observations in the different series are for the most part the same, so that for each temperature we have observations through a wide range of pressures. Within each compartment of the table are given
\TableFl{\Pg{g1-391}{391}\textsc{Table V.---Acetic Acid.}\\
{\small\textsc{Experiments of Naumann.}}}{\scriptsize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.1pt}
\begin{longtable}{r@{\,}l|d{3.2}|d{3.2}|d{3.2}|d{3.2}|d{3.2}|d{3.2}|d{3.2}|d{3.2}|d{3.2}}
\hline
 &  & \multicolumn{9}{c}{\textsc{Temperature.}} \\
\cline{3-11}
 &  & \multicolumn{1}{c|}{78$^\circ$} & \multicolumn{1}{c|}{100$^\circ$} & \multicolumn{1}{c|}{110$^\circ$} & \multicolumn{1}{c|}{120$^\circ$} & \multicolumn{1}{c|}{130$^\circ$} & \multicolumn{1}{c|}{140$^\circ$} & \multicolumn{1}{c|}{150$^\circ$} & \multicolumn{1}{c|}{160$^\circ$} & \multicolumn{1}{c}{185$^\circ$} \\
\hline
\endhead
\FourRows{A} & Pressure. &  & 393.5 & 411 & 432 & 455 & 477 & 498.5 &  & 565 \\
 & D. calc. &  & 3.39 & 3.23 & 3.06 & 2.90 & 2.75 & 2.61 &  & 2.28 \\
 & D. obs. &  & 3.44 & 3.31 & 3.14 & 2.97 & 2.82 & 2.68 &  & 2.36 \\
 & Exc. of D. obs. &  & +.05 & +.08 & +.08 & +.07 & +.07 & +.07 &  & +.08 \\
\hline
\FourRows{B} & Pressure. &  & 342.3 & 359.3 & 377.5 & 398.5 & 417.5 & 436.5 &  & 495 \\
 & D. calc. &  & 3.35 & 3.18 & 3.02 & 2.85 & 2.70 & 2.57 &  & 2.26 \\
 & D. obs. &  & 3.37 & 3.22 & 3.06 & 2.89 & 2.75 & 2.63 &  & 2.31 \\
 & Exc. of D. obs. &  & +.02 & +.04 & +.04 & +.04 & +.05 & +.06 &  & +.05 \\
\hline
\FourRows{C} & Pressure. &  & 258 &  &  &  &  &  &  & 382 \\
 & D. calc. &  & 3.26 &  &  &  &  &  &  & 2.22 \\
 & D. obs. &  & 3.17 &  &  &  &  &  &  & 2.25 \\
 & Exc. of D. obs. &  & -.09 &  &  &  &  &  &  & +.03 \\
\hline
\FourRows{D} & Pressure. &  & 232 &  & 252 & 274 & 287.5 & 300 &  & 335 \\
 & D. calc. &  & 3.23 &  & 2.87 & 2.72 & 2.58 & 2.46 &  & 2.21 \\
 & D. obs. &  & 3.12 &  & 2.94 & 2.68 & 2.54 & 2.44 &  & 2.23 \\
 & Exc. of D. obs. &  & -.11 &  & +.07 & -.04 & -.04 & -.02 &  & +.02 \\
\hline
\FourRows{E} & Pressure. & 164 & 186 & 197 & 209 & 221 & 232 & 243 & 253 & 269 \\
 & D. calc. & 3.53 & 3.15 & 2.97 & 2.81 & 2.65 & 2.52 & 2.41 & 2.32 & 2.18 \\
 & D. obs. & 3.41 & 3.06 & 2.91 & 2.75 & 2.61 & 2.50 & 2.40 & 2.31 & 2.22 \\
 & Exc. of D. obs. & -.12 & -.09 & -.06 & -.06 & -.04 & -.02 & -.01 & -.01 & +.04 \\
\hline
\FourRows{F} & Pressure. & 149 & 168 &  &  & 201 &  &  &  & \\
 & D. calc. & 3.50 & 3.12 &  &  & 2.62 &  &  &  & \\
 & D. obs. & 3.34 & 3.01 &  &  & 2.56 &  &  &  & \\
 & Exc. of D. obs. & -.16 & -.11 &  &  & -.06 &  &  &  & \\
\hline
\FourRows{G} & Pressure. & 137 & 156 & 166.5 & 180 & 188 & 199 & 208.2 &  & 230 \\
 & D. calc. & 3.48 & 3.09 & 2.92 & 2.75 & 2.60 & 2.47 & 2.37 &  & 2.17 \\
 & D. obs. & 3.26 & 2.98 & 2.81 & 2.61 & 2.50 & 2.40 & 2.29 &  & 2.14 \\
 & Exc. of D. obs. & -.22 & -.11 & -.11 & -.14 & -.10 & -.07 & -.08 &  & -.03 \\
\hline
\FourRows{H} & Pressure. & 113 & 130 & 138.5 & 149 & 157.5 & 168.2 & 175 &  & 191.5 \\
 & D. calc. & 3.42 & 3.03 & 2.85 & 2.69 & 2.55 & 2.43 & 2.33 &  & 2.15 \\
 & D. obs. & 3.25 & 2.94 & 2.78 & 2.60 & 2.47 & 2.32 & 2.26 &  & 2.13 \\
 & Exc. of D. obs. & -.17 & -.09 & -.07 & -.09 & -.08 & -.11 & -.07 &  & -.02 \\
\hline
\FourRows{J} & Pressure. & 80 & 92 & 98.5 & 106 & 112.5 & 117.3 &  & 129.2 & \\
 & D. calc. & 3.32 & 2.91 & 2.73 & 2.58 & 2.45 & 2.35 &  & 2.21 & \\
 & D. obs. & 3.06 & 2.76 & 2.61 & 2.46 & 2.34 & 2.27 &  & 2.11 & \\
 & Exc. of D. obs. & -.26 & -.15 & -.12 & -.12 & -.11 & -.08 &  & -.10 & \\
\hline
\FourRows{K} & Pressure. & 66 & 77.7 & 84 & 89.5 & 93 & 98 & 103 &  & 110.5 \\
 & D. calc. & 3.26 & 2.85 & 2.68 & 2.53 & 2.40 & 2.31 & 2.24 &  & 2.12 \\
 & D. obs. & 3.04 & 2.66 & 2.49 & 2.37 & 2.32 & 2.24 & 2.16 &  & 2.11 \\
 & Exc. of D. obs. & -.22 & -.19 & -.19 & -.16 & -.08 & -.07 & -.08 &  & -.01 \\
\hline
\end{longtable}}
in order the pressure of an experiment, the density calculated by equation (\Go{g1-e-5-12}{12}), the observed density, and the excess of observed density, the temperature of the experiment being given at the head of the column. These experiments, taken by themselves, seem to show an effect of pressure upon the density about one third greater than is indicated by the formula. But the divergences (of which the greatest is .26 and the average .085) are not large in view of the fact that the experiments were undertaken rather with the desire of obtaining a great number of observations with moderate labor, than with the intention of attaining the greatest possible accuracy.

\Pg{g1-392}{392}The quantity of acid diminishes somewhat regularly from .2084 grams in series A to .0185 in series K. The volume, which was 154\textsuperscript{cc} in the experiment at 185$^\circ$ in series A, diminishes in the successive series, and in the same series with diminishing temperature, to 69.6\textsuperscript{cc} in the experiment at 78$^\circ$ in series K. It is worthy of notice that the greatest deviations from the formula occur where the liability to error is most serious with respect to pressure (which was measured without a cathetometer), to volume, and to the quantity of acid.

Far more serious than the absolute amount of these divergences, is the regularity which they exhibit. But it must be remembered that the observations are by no means entirely independent, and many sources of possible error, such as the calibration of the tube and the determination of the quantity of acid, might affect the results with considerable regularity.

Only to a slight degree can the divergences from the formula be accounted for by an insufficient exposure to the temperature of the experiment. The observations, except those at 78$^\circ$, were made with increasing temperatures, and the greatest divergences from the formula are not in the positive direction. Yet the positive divergences occur where we should most expect to find them, if they were due to this cause, viz., in the series in which the greatest quantities of acid were used, and in cases in which the temperature seems to have been raised at once an unusual number of degrees. (See especially the observation at 120$^\circ$ in series D, and in general the observations at 185$^\circ$, which exhibit if not a positive at least a diminution of negative excess.) In the observations at 78$^\circ$, which were the last of each series, and therefore followed a fall of temperature from 185$^\circ$, we find in some cases, especially in series G, H, and J, a negative divergence much greater than in the other determinations of the same series, and which appears to be referable to this circumstance.

In Table VI are exhibited the results of experiments by Playfair and Wanklyn,\footnote{\textit{Trans. Roy. Soc. Edinb.}, vol.~xxii, p.~455.} in which the vapor of the acid was diluted with hydrogen or, in a single case (the experiment at 95.5$^\circ$), by air. Columns I and II of the observed densities relate each to a series of observations by the method of Gay-Lussac, column III contains four independent determinations by the method of Dumas. The numbers in the column of pressures are, as in other similar cases, the partial pressures obtained by subtracting from the total pressure (which was never very much less than that of the atmosphere) that which would be exerted by the hydrogen or air alone.

The first observation of the first series gives the density 1.936, which is doubtless too small, since it is much less than the theoretical
\Pg{g1-393}{393}limit 2.073. Since the greater part of the measurements from which this number was calculated were also used in reducing the other observations of the series, the error probably affects the other observations, and in a somewhat increased degree. This will account only for a part of the difference between the observations and the formula. The remaining part of the differences in this series, and the somewhat smaller differences in the next, may be due to the fact that the experiments of both series were conducted with descending temperatures. Yet the experiments of the third column, which were made by Dumas' method, do not exhibit any preponderance of positive values for the excess of observed density, but rather the opposite.

\TableFl{\textsc{Table VI.---Acetic Acid.}\\
{\small\textsc{Experiments of Playfair and Wanklyn.}}}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{d{3.1}|d{4.1}|d{1.3}|d{1.3}d{1.3}d{1.3}|d{1.3}d{1.3}d{1.3}}
\hline
\multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{Pressure.}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Density\\calculated\\by eq.~(\Go{g1-e-5-12}{12}).}}}} & \multicolumn{3}{c|}{Density observed.} & \multicolumn{3}{c}{Excess of observed density.} \\[6.5pt]
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{I.} & \multicolumn{1}{c}{II.} & \multicolumn{1}{c|}{III.} & \multicolumn{1}{c}{I.} & \multicolumn{1}{c}{II.} & \multicolumn{1}{c}{III.} \\[6.5pt]
\hline
212.5 & 322.8 & 2.124 &  & 2.060 &  &  & -.064 & \\
194 & 326.0 & 2.168 &  & 2.055 &  &  & -.113 & \\
186 & 254.4 & 2.173 & 1.936 &  &  & -.237 &  & \\
182 & 319.4 & 2.213 &  & 2.108 &  &  & -.105 & \\
166.5 & 289.5 & 2.293 &  & 2.350 &  &  & +.057 & \\
163 & 245.8 & 2.290 & 2.017 &  &  & -.273 &  & \\
132 & 227.5 & 2.628 & 2.292 &  &  & -.336 &  & \\
130.5 & 285.7 & 2.729 &  & 2.426 &  &  & -.303 & \\
119 & 269.0 & 2.914 &  & 2.623 &  &  & -.291 & \\
116.5 & 211.3 & 2.876 & 2.371 &  &  & -.505 &  & \\
95.5 & (123.8) & 3.105 &  &  & 2.594 &  &  & -.511 \\
86.5 & (200.4) & 3.432 &  &  & 3.172 &  &  & -.260 \\
79.9 & (83.3) & 3.297 &  &  & 3.340 &  &  & +.043 \\
62.5 & (46.2) & 3.473 &  &  & 3.950 &  &  & +.477 \\
\hline
\end{tabular}}

On the whole, these experiments furnish no decisive indication of any influence of the hydrogen or air upon the vapor. They may be thought to corroborate slightly the tendency observed in the experiments of Naumann and Troost toward lower densities than the formula gives at very low pressures. Yet where the experiments of Naumann show the greatest deficiency in observed density (at 78$^\circ$ and 80\textsuperscript{mm}), an experiment of Playfair and Wanklyn, at almost precisely the same temperature and pressure, gives a trifling excess of observed density, and at a little lower temperature and pressure, where we should expect from the experiments of Naumann that the deficiency would be still greater, an experiment of Playfair and Wanklyn shows a great excess of density.

By combining the experiments of Cahours, Naumann and Troost, we may obtain observations of density at 130$^\circ$ for a very wide range of pressures. For one atmosphere, we may regard the formula as coinciding with the average of the numbers given by Cahours. For pressures between three-quarters and one-half of an atmosphere the experiments of Naumann show an excess of density; at pressures
\Pg{g1-394}{394}below half an atmosphere the experiments both of Naumann and of Troost show a deficiency of density as compared with the formula. For an indefinite diminution of pressure, there can be little doubt that the real density, like the value given by the formula, approaches the theoretical value 2.073. The greatest excess in numbers obtained by experiment is .07; the greatest deficiency is .19, which occurs at 59.7\textsuperscript{mm}; the next in order of magnitude is .11, which occurs more than once. These discrepancies are certainly such as may be accounted for by errors of observation. They do not appear to be greater than we might expect on the hypothesis of the entire correctness of the formula. On the other hand, the agreement is greater than we should expect, if we reject the theory on which the formula was obtained. It is about such as we might expect in a suitable formula of interpolation with three constants, which have been determined by the values of the density for one atmosphere, for half an atmosphere, and for infinitesimal pressures. But we must regard the actual formula, in its application to this single temperature, as having only two constants, of which one is determined so as to make the formula give the theoretical value for infinitesimal pressures, and the other so as to make it agree with the experiments of Cahours at the pressure of one atmosphere.

An entirely different method has been employed by Horstmann\footnote{\textit{Berichte der deutschen chemischen Gesellschaft}, Jahrg. iii (1870), S. 78; and Jahrg. xi (1878), S. 1287.} to determine the vapor-density of this substance. A current of dried air is forced through the liquid acid, which is heated to promote evaporation, and the mixture of air and vapor is cooled to any desired temperature, with deposition of the excess of acid, by passing upward through a spiral tube in a suitable bath. The acid is then separated from the air, and the quantity of each determined. It is assumed that the air is exactly saturated with vapor on leaving the coil, and that it has the temperature of the bath. If we know the pressure of saturated vapor for that temperature, and assume the validity of Dalton's law, it is easy to calculate the density of the vapor. For the pressure of the air is found by subtracting the pressure of the vapor from the total pressure (the experiments were so conducted that this was the same as the actual pressure of the atmosphere), and the ratio of the weights of the acid and the air obtained by analysis, divided by the ratio of their pressures, will give the ratio of their densities. The pressures of saturated vapor employed by Horstmann are those given by Landolt,\footnote{\textit{Lieb. Ann.}, suppl. vi (1868), p. 157.} and differ greatly from the determinations of Regnault, in some cases being nearly twice as great,---a difference noticed but not explained by Landolt, who however gives
\Pg{g1-395}{395}determinations (previously unpublished) of Wüllner, which somewhat exceed his own. (On the other hand, the observations of Bineau substantially agree with those of Regnault.)

If we compare the observations of Horstmann with the values given by equation (12), on the basis of Landolt's pressures, we find a very marked disagreement, as may be seen by the following numbers, which relate to the highest temperatures of Horstmann's experiments, where the disagreement is least:---

\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{ld{3.2}d{3.2}d{3.2}d{3.2}d{3.2}d{3.2}d{3.2}d{3.2}}
Temperature & 63.1 & 62.9 & 59.9 & 51.1 & 49.0 & 48.7 & 44.6 & 41.4 \\
Pressure (Land.) & 110.0 & 109.2 & 97.0 & 69.0 & 63.4 & 63.0 & 53.1 & 46.6 \\
Density calc. eq. (12) & 3.67 & 3.67 & 3.69 & 3.75 & 3.77 & 3.77 & 3.79 & 3.81 \\
Density obs. & 3.19 & 3.11 & 3.12 & 3.16 & 2.89 & 2.98 & 2.75 & 2.62 \\
\end{tabular}}

\noindent It will be observed that while the values obtained from equation (12) increase with diminishing temperatures, the values obtained from Horstmann's experiments diminish. This diminution continues as far as the experiments go, until finally at 12$^\circ$ or 15$^\circ$ the densities are only one half as great as those obtained by Bineau, by direct experiment at the same temperatures and at somewhat less pressures, in a series of observations which bear every mark of a very exceptional precision. (Compare Tables VII and IV.) The explanation of this disagreement is doubtless to be found in the values of the pressures employed in the calculations, and it will be interesting to see how the results may be modified by the adoption of different pressures.

In determinations of the pressure of saturated vapors, too great values are so much more easily accounted for than errors in the opposite direction, especially when the pressures are small, that especial interest attaches to the lowest figures which are supported by a competent authority. The experiments of Regnault\footnote{\textit{Mém. Acad. Sciences}, vol. xxvi, p. 758. The experiments date from 1844.} were made with three different preparations of acetic acid, of which the second was once, and the third twice, purified by distillation over anhydrous phosphoric acid. Each distillation considerably diminished the pressure of the saturated vapor, the effect of the second distillation being about half that of the first. The numbers obtained with the third preparation are given in the following table with their logarithms, and the differences of the logarithms for one degree of temperature:---

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{12pt}
\begin{tabular}{d{2.2}d{2.3}d{1.4}c}
\multicolumn{1}{c}{Temperature.} & \multicolumn{1}{c}{Pressure.} & \multicolumn{1}{c}{log. pressure.} & \multicolumn{1}{c}{diff. per 1$^\circ$.} \\
9.71 & 6.42 & .8075 & \\
12.12 & 7.33 & .8651 & \multicolumn{1}{c}{\Between{.0239}} \\
14.33 & 8.42 & .9253 & \multicolumn{1}{c}{\Between{.0272}} \\
14.87 & 8.59 & .9340 & \multicolumn{1}{c}{\Between{.0161}} \\
17.23 & 9.85 & .9934 & \multicolumn{1}{c}{\Between{.0252}} \\
19.84 & 11.455 & 1.0590 & \multicolumn{1}{c}{\Between{.0251}} \\
22.37 & 13.15 & 1.1189 & \multicolumn{1}{c}{\Between{.0237}} \\
25.28 & 15.36 & 1.1864 & \multicolumn{1}{c}{\Between{.0232}} \\
\end{tabular}}
\Pg{g1-396}{396}The uniformity of the numbers in the last column shows the remarkable precision of the determinations. At the same time it is evident that the differences in these numbers are due principally to the errors of observation, so that numbers obtained by interpolation between the logarithms of the observed pressures will be somewhat better (on account of averaging of the errors) than the original determinations.

The values obtained by such an interpolation have been used for the comparison of Horstmann's experiments with the formula (12) which is given in Table VII. Unfortunately this comparison cannot be extended above 25$^\circ$, which is the limit of Regnault's experiments. The first three columns of the table give the temperatures of Horstmann's experiments, the pressures corresponding to these temperatures according to the determinations of Landolt, and the density deduced from Horstmann's experiments by the use of these pressures. To
\TableFl{\textsc{Table VII.---Acetic Acid.}\\
\textit{Determinations of Vapor-density by Distillation.}}{\scriptsize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{3pt}
\begin{tabular}{d{2.1}||d{2.1}|d{1.2}||d{2.2}|d{1.2}|d{1.2}|d{1.2}d{1.2}}
\hline
\multicolumn{1}{c||}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Pressure\\acc. to\\Landolt.}}}} & \multicolumn{1}{c||}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Density\\observed,\\Horstmann\\and Landolt.}}}} & \multicolumn{1}{c|}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Pressure\\acc. to\\Regnault.}}}} & \multicolumn{1}{c|}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Density\\calc. from\\Regnault's\\pressures\\by eq.~(12).}}}} & \multicolumn{1}{c|}{\multirow{3}{*}[-12.25pt]{\Zero{\Th{Density\\observed,\\Horstmann\\and Regnault.}}}} & \multicolumn{2}{c}{Excess of} \\[6.5pt]
\multicolumn{1}{c||}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c||}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{2}{c}{observed density.} \\[6.5pt]
\multicolumn{1}{c||}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c||}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{I.} & \multicolumn{1}{c}{II.} \\[6.5pt]
\hline
25.0 & 23.5 & 2.42 & 15.13 & 3.86 & 3.80 & -.06 & \\
23.8 & 22.4 & 2.23 & 14.19 & 3.86 & 3.56 &  & -.30 \\
22.6 & 21.6 & 2.29 & 13.31 & 3.87 & 3.76 & -.11 & \\
21.5 & 20.4 & 2.24 & 12.54 & 3.87 & 3.68 & -.19 & \\
20.4 & 19.2 & 2.05 & 11.81 & 3.88 & 3.37 &  & -.51 \\
20.2 & 19.0 & 2.28 & 11.68 & 3.88 & 3.75 & -.13 & \\
20.0 & 18.9 & 2.13 & 11.56 & 3.88 & 3.52 &  & -.36 \\
17.4 & 16.8 & 2.09 & 9.95 & 3.89 & 3.56 & -.33 & \\
15.6 & 15.6 & 1.98 & 8.96 & 3.90 & 3.48 & -.42 & \\
15.3 & 15.3 & 1.95 & 8.81 & 3.90 & 3.42 &  & -.48 \\
15.3 & 15.3 & 1.85 & 8.81 & 3.90 & 3.24 &  & -.66 \\
14.7 & 15.1 & 1.78 & 8.54 & 3.91 & 3.18 & -.73 & \\
12.7 & 13.7 & 1.96 & 7.60 & 3.91 & 3.56 & -.35 & \\
12.4 & 13.5 & 1.89 & 7.46 & 3.92 & 3.45 & -.47 & \\
\hline
\end{tabular}}
these columns, which are taken from Horstmann's paper, are added the pressure derived from Regnault's observations by the logarithmic interpolation described above, the density calculated by equation (12) from these pressures and the temperatures of the first column, and the densities obtained by combining Horstmann's experiments with Regnault's pressures. This column is derived from the second, third and fourth, as follows. If $w$ and $\text{W}$ denote respectively the weights of vapor and of air which pass through the apparatus in the same time, $\text{P}$ the height of the barometer, and $p_{\text{L}}$ the pressure of saturated vapor as determined by Landolt, the densities obtained on the basis of Landolt's pressures, and given in the third column, are evidently represented by $\frac{w(\text{P} - p_{\text{L}})}{\text{W}p_{\text{L}}}$. The numbers of the fifth column, which are represented in the same way by $\frac{w(\text{P} - p_{\text{R}})}{\text{W}p_{\text{R}}}$, where $p_{\text{R}}$ denotes the
\Pg{g1-397}{397}pressure as determined by Regnault's experiments, have been calculated by the present writer by multiplying the numbers of the third column by $\frac{p_{\text{L}}(\text{P} - p_{\text{R}})}{p_{\text{R}}(\text{P} - p_{\text{L}})}$.

As the height of the barometer in Horstmann's experiments is not given, it has been necessary to assume $\text{P} = 760$. The inaccuracy due to this circumstance is evidently trifling. The last two columns of the table, which relate to different series of experiments by Horstmann (a distinction not observed in other parts of the table), give the excess of the densities thus obtained from Horstmann's and Regnault's experiments above the values calculated from equation (12) with the use of Regnault's determinations of pressure.

The densities obtained by experiment are without exception less than those obtained from equation (12). At the highest temperatures, where the liability to error is the least, both in respect to the measurement of the pressure of saturated vapor and in respect to the analysis of the product of distillation, the results of experiment are most uniform, and most nearly approach the numbers required by the formula. At the lowest temperatures, the greatest observed density is about one-eleventh less than that required by the formula, the difference being about the same as between the highest and lowest observed values for the same temperature.

Since each successive purification of the substance employed by Regnault diminished the pressure of its vapor, it is not improbable that the pressures might have been still farther diminished by farther purification of the substance. The pressures which we have used are therefore liable to the suspicion of being too high, and it is quite possible that more accurate values of the pressure would still farther reduce the deficiency of observed density.

\textit{Perchloride of phosphorus.}---For this substance, we have at atmospheric pressure a single determination of vapor-density by Mitscherlich,\footnote{\textit{Pogg. Ann.}, vol. xxix (1833), p. 221.} and a series of determinations by Cahours;\footnote{\textit{Comptes Rendus}, vol. xxi (1845), p. 625; and \textit{Annales de Chimie et de Physique}, ser. 3, vol. xx (1847), p. 369.} at lower pressures we have determinations by Wurtz\footnote{\textit{Comptes Rendus}, vol. lxxvi (1873), p. 601.} and by Troost and Hautefeuille.\footnote{\textit{Ibid.}, vol. lxxxiii (1876), p. 977.} In the experiments of Wurtz the pressure was reduced by mixing the vapor with air. In Table VIII all these determinations are compared with the formula
\[\log \frac{3.6 (\text{D} - 3.6)}{(7.2 - \text{D})^2} = \frac{5441}{t_{\text{C}} + 273} + \log p - 14.353. \tag*{\EqT{g1-e-5-13}(13)}\]
The differences between the calculated and observed values are often large, in six cases exceeding .30; but they exhibit in general that
\Pg{g1-398}{398}irregularity which is characteristic of errors of observation. We should expect large errors in the observed densities, on account of the difficulty of obtaining the substance in a state of purity, and because the large value of the density renders it very sensitive to the effect of impurities which diminish the density,---also because the specific heat of the vapor is great, as shown by the numerator of the fraction in the second member of (\Go{g1-e-5-13}{13}),\footnote{Compare \textit{Equilib. Het. Subs.}, this volume p.~\Go{g1-180}{180}, and \textit{supra} pp.~\Go{g1-380}{380}--\Go{g1-382}{382}.} and because the density varies very rapidly with the temperature as seen by the numbers in the third column of Table VIII.

\TableFl{\textsc{Table VIII.---Perchloride of Phosphorus.}\\
{\small\textsc{Experiments of Mitscherlich, Cahours, Wurtz, and Troost and Hautefeuille.}}}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{d{3.1}|d{3.1}|d{1.3}|d{1.3}d{1.3}|d{1.3}d{1.3}}
\hline
\multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Tempera-\\ture.}}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{Pressure.}}} & \multicolumn{1}{c|}{\multirow{2}{*}[-9pt]{\Zero{\Th{Density\\calculated\\by eq.~(\Go{g1-e-5-13}{13}).}}}} & \multicolumn{2}{c|}{Density observed.} & \multicolumn{2}{c}{Excess of observed density.} \\[6.5pt]
\multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c|}{} & \multicolumn{1}{c}{Mitscherlich.} & \multicolumn{1}{c|}{Cahours.} & \multicolumn{1}{c}{Mitscherlich.} & \multicolumn{1}{c}{Cahours.} \\[6.5pt]
\hline
336 & (760\rlap{$)$} & 3.610 &  & 3.656 &  & +.046 \\
327 & 754 & 3.614 &  & 3.656 &  & +.042 \\
300 & 765 & 3.637 &  & 3.654 &  & +.017 \\
289 & (760\rlap{$)$} & 3.656 &  & 3.69 &  & +.034 \\
288 & 763 & 3.659 &  & 3.67 &  & +.011 \\
274 & 755 & 3.701 &  & 3.84 &  & +.139 \\
250 & 751 & 3.862 &  & 3.991 &  & +.129 \\
230 & 746 & 4.159 &  & 4.302 &  & +.142 \\
222 & 753 & 4.344 & 4.85 &  & +.506 & \\
208 & (760\rlap{$)$} & 4.752 &  & 4.73 &  & -.021 \\
200 & 758 & 5.018 &  & 4.851 &  & -.167 \\
190 & 758 & 5.368 &  & 4.987 &  & -.381 \\
182 & 757 & 5.646 &  & 5.078 &  & -.568 \\
\cline{4-7}
 &  &  & \multicolumn{1}{c}{Wurtz.} & \multicolumn{1}{c|}{T. \& H.} & \multicolumn{1}{c}{Wurtz.} & \multicolumn{1}{c}{T. \& H.} \\
178.5 & 227.2 & 5.053 &  & 5.150 &  & +.097 \\
175.8 & 253.7 & 5.223 &  & 5.235 &  & +.012 \\
167.6 & 221.8 & 5.456 &  & 5.415 &  & -.041 \\
154.7 & 221 & 5.926 &  & 5.619 &  & -.307 \\
150.1 & 225 & 6.086 &  & 5.886 &  & -.200 \\
148.6 & 244 & 6.169 &  & 5.964 &  & -.205 \\
145 & 391 & 6.45 & 6.55 &  & +.10 & \\
145 & 311 & 6.37 & 6.70 &  & +.33 & \\
145 & 307 & 6.36 & 6.33 &  & -.03 & \\
144.7 & 247 & 6.287 &  & 6.14 &  & -.147 \\
137 & 281 & 6.53 & 6.48 &  & -.05 & \\
137 & 269 & 6.51 & 6.54 &  & +.03 & \\
137 & 243 & 6.48 & 6.46 &  & -.02 & \\
137 & 234 & 6.47 & 6.42 &  & -.05 & \\
137 & 148 & 6.31 & 6.47 &  & +.16 & \\
129 & 191 & 6.59 & 6.18 &  & -.41 & \\
129 & 170 & 6.56 & 6.63 &  & +.07 & \\
129 & 165 & 6.55 & 6.31 &  & -.24 & \\
\hline
\end{tabular}}

But at the two lowest temperatures of Cahours' experiments, the differences of the observed and calculated densities (.381 and .568) are not only great, but exhibit, in connection with the adjacent numbers, a regularity which suggests a very different law from that of the
\Pg{g1-399}{399}formula. In fact, the densities obtained by Cahours at atmospheric pressure and those obtained by Troost and Hautefeuille at pressures a little less than one-third of an atmosphere seem to form a continuous series, notwithstanding the abrupt change of pressure. Yet it is difficult to admit that the density is independent of the pressure. So radical a difference between the behavior of this substance and that of the others which we have been considering requires unequivocal evidence. Now it is worthy of notice that the experiment at 182$^\circ$, in which the greatest discrepancy is seen, is not given in the first record of the experiments, which was in the \textit{Comptes Rendus} in 1845. It is given in the \textit{Annales de Chimie et de Physique} in 1847, where it is called the first experiment. (The experiment at 336$^\circ$ is also omitted in the \textit{Comptes Rendus} and that at 208$^\circ$ in the \textit{Annales},---otherwise the lists are the same.) If it was the first experiment in point of time, which is apparently the meaning, it was made before the publication in the \textit{Comptes Rendus}, and we can only account for its omission by supposing that it was a preliminary experiment, in which its distinguished author did not feel sufficient confidence to include it at first with his other determinations, although he afterwards concluded to insert it. If we reject this observation as doubtful, the disagreement between the formula and observation appears to be within the limits of possible error, but additional experiments will be necessary to confirm the formula.\footnote{Additional experiments on the density of this vapor have been made by M. Cahours, concerning which he says in 1866: ``Les déterminations qui je viens d'effectuer à 170 et 172 degrés (ce corps bout vers 160 à 165 degrés) m'ont donné des nombres qui, bien que notablement plus forts que ceux que j'ai obtenus antérieurement à 182 et 185 degrés, sont encore bien éloignés de celui que correspond à 4 volumes,'' \textit{Comptes Rendus}, t. 63, p. 16. So far as the present writer has been able to ascertain, these determinations have not been published. The formula gives 6.025 for 170$^\circ$ and 5.973 for 172$^\circ$, at atmospheric pressure. The number corresponding to four volumes is 7.20.}

Experiments have also been made by M. Wurtz in which the vapor of the perchloride of phosphorus was diluted with that of the protochloride.\footnote{\textit{Comptes Rendus}, vol. lxxvi (1873), p. 601.} These experiments may be used to test equation (8), which, when the values of its constants are determined by equation (13), reduces to the form
\[\log \frac{p_{5}}{p_{2}p_{3}} = \frac{5441}{t_{\text{C}} + 273} - 13.751, \tag*{\EqT{g1-e-5-14}(14)}\]
where $p_{5}$, $p_{2}$, and $p_{3}$ denote the partial pressures due respectively to the PCl\textsubscript{5}, the Cl\textsubscript{2}, and the PCl\textsubscript{3}, existing as such in the gas-mixture. Since these quantities cannot be the subjects of immediate observation, a farther transformation of the equation will be convenient. Let $\text{M}_{3}$, $\text{M}_{2}$ denote the quantities of the protochloride and of chlorine of which the mixture may be formed, and $\text{P}_{3}$, $\text{P}_{2}$ the pressure which
\Pg{g1-400}{400}would belong to each of these if existing by itself with the same volume and temperature. These quantities will be connected by the equations
\[\text{P}_{2} = \frac{kt\text{M}_{2}}{2.22 v},\quad \text{P}_{3} = \frac{kt\text{M}_{3}}{4.98 v}, \tag*{\EqT{g1-e-5-15}(15)}\]
where $k$ denotes the same constant as on page~\Go{g1-381}{381}. From the evident relations
\[\text{P}_{2} = p_{2} + p_{5},\quad \text{P}_{3} = p_{3} + p_{5},\quad p = p_{2} + p_{3} + p_{5},\]
we obtain
\[p_{5} = \text{P}_{2} + \text{P}_{3} - p,\quad p_{2} = p - \text{P}_{3},\quad p_{3} = p - \text{P}_{2};\]
and by substitution of these values in equation (\Go{g1-e-5-14}{14}),
\[\log \frac{\text{P}_{2} + \text{P}_{3} - p}{(p - \text{P}_{2})(p - \text{P}_{3})} = \frac{5441}{t_{\text{C}} + 273} - 13.751. \tag*{\EqT{g1-e-5-16}(16)}\]
In view of the relations (\Go{g1-e-5-15}{15}), this may be regarded as an equation between the pressure, the temperature, the volume, and the quantities of protochloride of phosphorus and chlorine into which the gas-mixture is resolvable.

\TableFl{\textsc{Table IX.---Perchloride and Protochloride of Phosphorus.}\\
{\small\textsc{Experiments on the Mixed Vapors by Wurtz.}}}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|d{3.2}|d{3.1}|d{3.0}|d{1.2}|d{3.1}|d{3.1}|d{3.1}|d{3.1}}
\hline
\multicolumn{1}{c|}{\Th{No. of\\exp.}} & \multicolumn{1}{c|}{$t_{\mathrm{c}}$} & \multicolumn{1}{c|}{\Th{$p$\\(obs.)}} & \multicolumn{1}{c|}{$\pi$} & \multicolumn{1}{c|}{$\delta$} & \multicolumn{1}{c|}{$\mathrm{P}_2$} & \multicolumn{1}{c|}{$\mathrm{P}_3$} & \multicolumn{1}{c|}{\Th{$p$\\calculated\\by eq.~(\Go{g1-e-5-16}{16}).}} & \multicolumn{1}{c}{\Th{Excess\\of obs. value\\of $p$.}} \\
\hline
XII & 173.29 & 756.1 & 423 & 6.68 & 392.4 & 725.5 & 760.7 & -4.6 \\
X & 165.4 & 748.4 & 413 & 6.80 & 390.1 & 725.5 & 747.9 & +.5 \\
VII & 176.24 & 751.0 & 411 & 6.88 & 392.7 & 732.7 & 773.1 & -22.1 \\
VIII & 169.35 & 724.1 & 394 & 7.16 & 391.8 & 721.9 & 750.5 & -26.4 \\
V & 175.26 & 743.3 & 343 & 7.03 & 334.9 & 735.2 & 764.4 & -21.1 \\
II & 164.9 & 758.5 & 338 & 7.38 & 346.4 & 766.9 & 782.9 & -24.4 \\
XI & 175.75 & 760.0 & 318 & 7.00 & 309.2 & 751.2 & 776.8 & -16.8 \\
IV & 175.26 & 756.3 & 271 & 7.06 & 265.7 & 751.0 & 770.9 & -14.6 \\
IX & 160.47 & 753.5 & 214 & 7.44 & 221.1 & 760.6 & 766.8 & -13.3 \\
I & 165.4 & 760.0 & 194 & 7.25 & 195.3 & 761.3 & 768.5 & -8.5 \\
VI & 170.34 & 751.2 & 174 & 8.30 & 200.6 & 777.8 & 787.6 & -36.4 \\
III & 174.28 & 742.7 & 168 & 7.74 & 180.6 & 755.3 & 766.5 & -23.8 \\
\hline
\end{tabular}}

It is in this form that we shall apply the equation to the experiments of M. Wurtz, the results of which are exhibited in Table IX. The first column gives the number distinguishing each experiment in the original memoir; the second, the temperature; the third, the observed pressure ($p$) of the mixture of PCl\textsubscript{5}, PCl\textsubscript{3}, and Cl\textsubscript{2}, which is the barometric pressure corrected for the small quantity of air remaining in the flask; the fourth, the pressure $\pi$ due to the \textit{possible perchloride}, found by subtracting the pressure due to the excess of protochloride (this pressure is calculated from the theoretical density of the protochloride) from the total pressure; the fifth, the density $\delta$ of the possible perchloride calculated from its pressure $\pi$ with the temperature and volume. The numbers of these five columns are taken
\Pg{g1-401}{401}from the memoir cited, except that the correction of the barometric pressures has been applied by the present writer in accordance with the data furnished in that memoir. The two next columns contain the values of $\text{P}_{2}$ and $\text{P}_{3}$. These would naturally be calculated from $\text{M}_{2}$ and $\text{M}_{3}$ by equations (\Go{g1-e-5-15}{15}). But since the values of $\text{M}_{2}$ and $\text{M}_{3}$ have not been given explicitly, those of $\text{P}_{2}$ and $\text{P}_{3}$ have been calculated from the recorded values of $\pi$ and $\delta$. Since the weight of the \textit{possible perchloride} is $\frac{7.2}{2.22}\text{M}_{2}$, we have
\[\delta = \frac{7.2\text{M}_{2}kt}{2.22 v \pi} = \frac{7.2}{\pi}\text{P}_{3}.\]
Moreover,
\[p - \pi = \text{P}_{3} - \text{P}_{2},\]
since both members of the equation express the pressure due to the excess of the protochloride. The values of $\text{P}_{2}$ and $\text{P}_{3}$ were obtained by these equations.

The eighth column of the table gives the values of $p$ calculated from the preceding values of $t_{\text{C}}$, $\text{P}_{2}$, and $\text{P}_{3}$, by equation (\Go{g1-e-5-16}{16}); and the last column, the difference of the observed and calculated values of $p$. The average difference is 18\textsuperscript{mm}, or a little more than two per cent., the observed pressure being almost uniformly less than the calculated value. This deficiency of pressure is doubtless to be accounted for by a fact which MM. Troost and Hautefeuille have noticed in this connection. The protochloride of phosphorus deviates quite appreciably from the laws of Mariotte, Gay-Lussac, and Avogadro, the product of the volume and pressure of a given quantity of vapor at 180$^\circ$ and the pressure of one atmosphere being 1.548 per cent. less than at the same temperature and the pressure of one-half an atmosphere.\footnote{Troost and Hautefeuille, \textit{Comptes Rendus}, vol.~lxxxiii (1876), p.~334.} Now we may assume as a general rule that when the product of volume and pressure of a gas is slightly less than the theoretical number (calculated by the laws of Mariotte, Gay-Lussac, and Avogadro) the difference for any same temperature is nearly proportional to the pressure.\footnote{Andrews, ``On the Gaseous State of Matter,'' \textit{Phil. Trans.}, vol.~clxvi (1876), p.~447.} It is therefore probable that between 160$^\circ$ and 180$^\circ$, at pressures of about one atmosphere, the product of volume and pressure for protochloride of phosphorus is somewhat more than three per cent. less than the theoretical number. The experiments of Wurtz, as exhibited in Table IX, show that the pressure, and therefore the product of volume and pressure (we may evidently give the volume any constant value as unity), in a mixture consisting principally of the protochloride is on the average a little more than two per cent. less than is demanded by theory, the differences being greater when the proportion of the protochloride is
\Pg{g1-402}{402}greater. The deviation from the calculated values is therefore in the same direction and about such in quantity as we should expect.\footnote{The deviation of the protochloride of phosphorus from the laws of ideal gases shows the impossibility of any very close agreement between such equations as have been deduced in this paper and the results of experiment in the case of gas-mixtures in which this substance is one of the components. With respect to the question whether future experiments on the vapor of the perchloride (alone, or with an excess of chlorine or of the protochloride) will reduce the disagreement between the calculated and observed values to such magnitudes as occur in the case of the protochloride alone, it would be rash to attempt to anticipate the result of experiment.}

M. Wurtz has remarked that the average value of $\delta$ (the density of the \textit{possible perchloride}) is nearly identical with the theoretical density of the perchloride, and appears inclined to attribute the variations from this value to the errors of experiment. Yet it appears very distinctly in Table IX, in which the experiments are arranged according to the value of $\pi$ (the pressure due to the \textit{possible perchloride}), that $\delta$ increases as $\pi$ diminishes. The experiments of MM. Troost and Hautefeuille show that the coincidence remarked by M. Wurtz is due to the fact that on the average in these experiments the deficiency of the density of the possible perchloride (compared with the theoretical value) is counterbalanced by the excess of density of the protochloride. When $\pi > 400$, the effect of the deficiency in the density of the possible perchloride distinctly preponderates; when $\pi < 250$, the effect of the excess of density in the protochloride distinctly preponderates. But the magnitude of the differences concerned is not such as to invalidate the general conclusion established by the experiments of M. Wurtz, that the dissociation of the perchloride may be prevented (at least approximately) by mixing it with a large quantity of the protochloride.

\textit{Table for facilitating calculation.}---The numerical solution of equations (\Go{g1-e-5-10}{10}), (\Go{g1-e-5-11}{11}), (\Go{g1-e-5-12}{12}) and (\Go{g1-e-5-13}{13}) for given values of $t$ and $p$ may be facilitated by the use of a table. If we set
\[\Delta = \frac{\text{D}}{\text{D}_{1}}, \tag*{\EqT{g1-e-5-17}(17)}\]
\[\text{L} = \log \frac{1000 \text{D}_{1}(\text{D} - \text{D}_{1})}{(2\text{D}_{1} - \text{D})^2} = \log \frac{1000(\Delta - 1)}{(2 - \Delta)^2}, \tag*{\EqT{g1-e-5-18}(18)}\]
we have for peroxide of nitrogen,
\[\text{L} = \frac{3118.6}{t_{\text{C}} + 273} + \log p - 9.451; \tag*{\EqT{g1-e-5-19}(19)}\]
for formic acid,
\[\text{L} = \frac{3800}{t_{\text{C}} + 273} + \log p - 9.641; \tag*{\EqT{g1-e-5-20}(20)}\]
for acetic acid,
\[\text{L} = \frac{3520}{t_{\text{C}} + 273} + \log p - 8.349; \tag*{\EqT{g1-e-5-21}(21)}\]
\Pg{g1-403}{403}and for perchloride of phosphorus,
\[\text{L} = \frac{5441}{t_{\text{C}} + 273} + \log p - 11.353. \tag*{\EqT{g1-e-5-22}(22)}\]
By these equations the values of $\text{L}$ are easily calculated. The values of $\Delta$ may then be obtained by inspection (with interpolation when necessary) of the following table. From $\Delta$ the value of $\text{D}$ may be obtained by multiplying by $\text{D}_{1}$, viz., by 1.589 for peroxide of nitrogen or formic acid, by 2.073 for acetic acid, and by 3.6 for perchloride of phosphorus.\footnote{The value of $\Delta$ diminished by unity expresses the ratio of the number of the molecules of the more complex type to the whole number of molecules. Thus, if $\Delta = 1.20$, in the case of peroxide of nitrogen there are 20 molecules of the type N\textsubscript{2}O\textsubscript{4} to 80 of the type NO\textsubscript{2}, or in the case of perchloride of phosphorus there are 20 molecules of the type PCl\textsubscript{5} to 40 of the type PCl\textsubscript{3} and 40 of the type Cl\textsubscript{2}. A consideration of the varying values of $\Delta$ is therefore more instructive than that of the values of $\text{D}$, and it would in some respects be better to make the comparison of theory and experiment with respect to the values of $\Delta$.}

\TableFl{\textsc{Table X.}\\
For the solution of the equation: $\log\dfrac{1000(\Delta-1)}{(2-\Delta)^2}=\mathrm{L}$.}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{d{1.1}|d{1.3}|d{2.0}||d{1.1}|d{1.3}|d{2.0}||d{1.1}|d{1.3}|d{2.0}}
\hline
\multicolumn{1}{c|}{L} & \multicolumn{1}{c|}{$\Delta$} & \multicolumn{1}{c||}{Diff.} & \multicolumn{1}{c|}{L} & \multicolumn{1}{c|}{$\Delta$} & \multicolumn{1}{c||}{Diff.} & \multicolumn{1}{c|}{L} & \multicolumn{1}{c|}{$\Delta$} & \multicolumn{1}{c}{Diff.} \\
\hline
.7 & 1.005 &  & 3.0 & 1.382 &  & 5.3 & 1.932 & \\
.8 & 1.006 & \multicolumn{1}{c||}{\Between{1}} & 3.1 & 1.421 & \multicolumn{1}{c||}{\Between{39}} & 5.4 & 1.939 & \multicolumn{1}{c}{\Between{7}} \\
.9 & 1.008 & \multicolumn{1}{c||}{\Between{2}} & 3.2 & 1.461 & \multicolumn{1}{c||}{\Between{40}} & 5.5 & 1.945 & \multicolumn{1}{c}{\Between{6}} \\
1.0 & 1.010 & \multicolumn{1}{c||}{\Between{2}} & 3.3 & 1.500 & \multicolumn{1}{c||}{\Between{39}} & 5.6 & 1.951 & \multicolumn{1}{c}{\Between{6}} \\
1.1 & 1.012 & \multicolumn{1}{c||}{\Between{2}} & 3.4 & 1.537 & \multicolumn{1}{c||}{\Between{37}} & 5.7 & 1.956 & \multicolumn{1}{c}{\Between{5}} \\
1.2 & 1.015 & \multicolumn{1}{c||}{\Between{3}} & 3.5 & 1.574 & \multicolumn{1}{c||}{\Between{37}} & 5.8 & 1.961 & \multicolumn{1}{c}{\Between{5}} \\
1.3 & 1.019 & \multicolumn{1}{c||}{\Between{4}} & 3.6 & 1.609 & \multicolumn{1}{c||}{\Between{35}} & 5.9 & 1.965 & \multicolumn{1}{c}{\Between{4}} \\
1.4 & 1.024 & \multicolumn{1}{c||}{\Between{5}} & 3.7 & 1.642 & \multicolumn{1}{c||}{\Between{33}} & 6.0 & 1.969 & \multicolumn{1}{c}{\Between{4}} \\
1.5 & 1.030 & \multicolumn{1}{c||}{\Between{6}} & 3.8 & 1.673 & \multicolumn{1}{c||}{\Between{31}} & 6.1 & 1.972 & \multicolumn{1}{c}{\Between{3}} \\
1.6 & 1.037 & \multicolumn{1}{c||}{\Between{7}} & 3.9 & 1.703 & \multicolumn{1}{c||}{\Between{30}} & 6.2 & 1.975 & \multicolumn{1}{c}{\Between{3}} \\
1.7 & 1.046 & \multicolumn{1}{c||}{\Between{9}} & 4.0 & 1.730 & \multicolumn{1}{c||}{\Between{27}} & 6.3 & 1.978 & \multicolumn{1}{c}{\Between{3}} \\
1.8 & 1.056 & \multicolumn{1}{c||}{\Between{10}} & 4.1 & 1.755 & \multicolumn{1}{c||}{\Between{25}} & 6.4 & 1.980 & \multicolumn{1}{c}{\Between{2}} \\
1.9 & 1.069 & \multicolumn{1}{c||}{\Between{13}} & 4.2 & 1.778 & \multicolumn{1}{c||}{\Between{23}} & 6.5 & 1.982 & \multicolumn{1}{c}{\Between{2}} \\
2.0 & 1.084 & \multicolumn{1}{c||}{\Between{15}} & 4.3 & 1.800 & \multicolumn{1}{c||}{\Between{22}} & 6.6 & 1.984 & \multicolumn{1}{c}{\Between{2}} \\
2.1 & 1.102 & \multicolumn{1}{c||}{\Between{18}} & 4.4 & 1.819 & \multicolumn{1}{c||}{\Between{19}} & 6.7 & 1.986 & \multicolumn{1}{c}{\Between{2}} \\
2.2 & 1.122 & \multicolumn{1}{c||}{\Between{20}} & 4.5 & 1.837 & \multicolumn{1}{c||}{\Between{18}} & 6.8 & 1.987 & \multicolumn{1}{c}{\Between{1}} \\
2.3 & 1.146 & \multicolumn{1}{c||}{\Between{24}} & 4.6 & 1.854 & \multicolumn{1}{c||}{\Between{17}} & 6.9 & 1.989 & \multicolumn{1}{c}{\Between{2}} \\
2.4 & 1.172 & \multicolumn{1}{c||}{\Between{26}} & 4.7 & 1.868 & \multicolumn{1}{c||}{\Between{14}} & 7.0 & 1.990 & \multicolumn{1}{c}{\Between{1}} \\
2.5 & 1.202 & \multicolumn{1}{c||}{\Between{30}} & 4.8 & 1.882 & \multicolumn{1}{c||}{\Between{14}} & 7.2 & 1.992 & \\
2.6 & 1.234 & \multicolumn{1}{c||}{\Between{32}} & 4.9 & 1.894 & \multicolumn{1}{c||}{\Between{12}} & 7.4 & 1.994 & \\
2.7 & 1.268 & \multicolumn{1}{c||}{\Between{34}} & 5.0 & 1.905 & \multicolumn{1}{c||}{\Between{11}} & 7.6 & 1.995 & \\
2.8 & 1.305 & \multicolumn{1}{c||}{\Between{37}} & 5.1 & 1.915 & \multicolumn{1}{c||}{\Between{10}} & 7.8 & 1.996 & \\
2.9 & 1.343 & \multicolumn{1}{c||}{\Between{38}} & 5.2 & 1.924 & \multicolumn{1}{c||}{\Between{9}} & 8.0 & 1.997 & \\
3.0 & 1.382 & \multicolumn{1}{c||}{\Between{39}} & 5.3 & 1.932 & \multicolumn{1}{c||}{\Between{8}} & 9.0 & 1.999 & \\
\hline
\end{tabular}}

The constants of these equations are of course subject to correction by future experiments, which must also decide the more general question in what cases, and within what limits, and with what degree of approximation, the actual relations can be expressed by equations of such form. In the case of perchloride of phosphorus especially, the formula proposed requires confirmation.
\PaperH{g1-paper-6}{\Pg{g1-404}{404}VI.}{ON AN ALLEGED EXCEPTION TO THE SECOND LAW OF THERMODYNAMICS.}{First printed in \textit{Science}, vol.~1, p.~160 (March 16, 1883).}

\textsc{According} to the received doctrine of radiation, heat is transmitted with the same intensity in all directions and at all points within any space which is void of ponderable matter and entirely surrounded by stationary bodies of the same temperature. We may apply this principle to the arrangement recently proposed by Prof. H. T. Eddy\footnote{\textit{Journ. Frankl. Inst.,} March, 1883.} for transferring heat from a colder body $\text{A}$ to a warmer $\text{B}$ without expenditure of work.

In its simplest form the arrangement consists of parallel screens, which are placed between the bodies $\text{A}$ and $\text{B}$, and have the form of very thin disks with certain apertures, and the property of totally reflecting heat. These disks, or screens, are supposed to be fixed on a common axis, and to revolve with a constant velocity. For the purposes of theoretical discussion, we may allow this velocity to be kept up without expenditure of work, since we may suppose the experiment to be made \textit{in vacuo}. If the dimensions and velocity of the apparatus are such that the screens receive a considerable change of position during the time in which radiant heat traverses the distances between them, the apertures in the screens may be so placed that radiations can pass from $\text{A}$ to $\text{B}$, but not from $\text{B}$ to $\text{A}$. It is inferred that it is possible, by such means, to make heat pass from a colder to a warmer body without compensation.

In order to judge of the validity of this inference, let us suppose thermal equilibrium to subsist initially in the system, and inquire whether the motion of the screens will have any tendency to disturb that equilibrium. We suppose, then, that the screens, the bodies $\text{A}$ and $\text{B}$, and the walls enclosing the space in which the experiment is made, have all the same temperature, and that the spaces between and around the screens and the bodies $\text{A}$ and $\text{B}$ are filled with the radiations which belong to that temperature, according to the principle cited above. Under such circumstances, it is evident that the presence of the screens, whether at rest or in motion, will not have
\Pg{g1-405}{405}any influence upon the intensity of the radiations passing through the spaces between and around them; since the heat reflected by a screen in any direction is the exact equivalent of that which would proceed in the same direction (without reflection) if the screen were not there. So, also, the heat passing through any aperture in a screen is the exact equivalent of that which would be reflected in the same direction if there were no aperture. The quantities of radiant heat which fall upon the bodies $\text{A}$ and $\text{B}$ are therefore entirely unchanged by the presence and the motion of the screens, and their temperature cannot be affected.

We may conclude \textit{a fortiori} that $\text{B}$ will not grow warmer if $\text{A}$ is colder than $\text{B}$, and none of the other bodies present are warmer than $\text{B}$.

Since the body $\text{A}$, for example, when the screens are in motion, does not receive radiations from every body to which it sends them, it is not without interest to inquire from what bodies it will receive its share of heat. This problem may be solved most readily by supposing the screens to move in the opposite direction, with the same velocity as before. One may easily convince himself that every body which receives radiant heat from A when the apparatus moves backward, will impart heat to $\text{A}$ when the apparatus moves forward, and to exactly the same amount, if its temperature is the same as that of $\text{A}$.
\PaperH{g1-paper-7}{\Pg{g1-406}{406}VII.}{ELECTROCHEMICAL THERMODYNAMICS.}{\textit{Two letters to the Secretary of the Electrolysis Committee of the British Association for the Advancement of Science.}\\[2pt] First printed in the \textit{Report of the British Association for the Advancement of Science}, 1886, pp.~388, 389, and 1888, pp.~343--346.}

\Right{New Haven, \textit{January} 8, 1887.}

Professor \textsc{Oliver J. Lodge},

Dear Sir,---Please accept my thanks for the proof copy of your ``Report on Electrolysis in its Physical and Chemical Bearings,'' which I received a few days ago with the invitation, as I understand it, to comment thereon.

I do not know that I have anything to say on the subjects more specifically discussed in this report, but I hope I shall not do violence to the spirit of your kind invitation or too much presume on your patience if I shall say a few words on that part of the general subject which you discussed with great clearness in your last report on pages~745 ff. (Aberdeen). To be more readily understood, I shall use your notation and terminology, and consider the most simple case possible.

Suppose that two radicles unite in a galvanic cell during the passage of a unit of electricity, and suppose that the same quantities of the radicles would give $\theta \epsilon$ units of heat in uniting directly, that is, without production of current; will the union of the radicles in the galvanic cell give $J \theta \epsilon$ units of electrical work? Certainly not, unless the radicles can produce the heat at an infinitely high temperature, which is not, so far as we know, the usual case. Suppose the highest temperature at which the heat can be produced is $t''$, so that at this temperature the union of the radicles with evolution of heat is a reversible process; and let $t'$ be the temperature of the cell, both temperatures being measured on the absolute scale. Now $\theta \epsilon$ units of heat at the temperature $t''$ are equivalent to $\theta \epsilon \frac{t'}{t''}$ units of heat at the temperature $t'$, together with $J\theta \epsilon \frac{t'' - t'}{t''}$ units of mechanical or electrical work. (I use the term ``equivalent'' \textit{strictly} to denote
\Pg{g1-407}{407}reciprocal convertibility, and not in the loose and often misleading sense in which we speak of heat and work as equivalent when there is only a one-sided convertibility.) Therefore the \textit{rendement} of a perfect or reversible galvanic cell would be $\text{J}\theta\epsilon \frac{t'' - t'}{t''}$ units of electrical work, with $\theta \epsilon \frac{t'}{t''}$ units of (reversible) heat, for each unit of electricity which passes.

You will observe that we have thus solved a very different problem from that which finds its answer in the Joule-Helmholtz-Thomson equation with term for reversible heat. That equation gives a relation between the \textsc{e.m.f.} and the reversible heat and certain other quantities, so that if we set up the cell and measure the reversible heat, we may determine the \textsc{e.m.f.} without direct measurement, or \textit{vice versâ}. But the considerations just adduced enable us to predict both the electromotive force and the reversible heat without setting up the cell at all. Only in the case that the reversible heat is zero does this distinction vanish, and not then unless we have some way of knowing \textit{à priori} that this is the case.

From this point of view it will appear, I think, that the production of reversible heat is by no means anything accidental, or superposed, or separable, but that it belongs to the very essence of the operation.

The thermochemical data on which such a prediction of \textsc{e.m.f.} and reversible heat is based must be something more than the heat of union of the radicles. They must give information on the more delicate question of the temperature at which that heat can be obtained. In the terminology of Clausius they must relate to entropy as well as to energy---a field of inquiry which has been far too much neglected.

Essentially the same view of the subject I have given in a form more general and more analytical, and, I fear, less easily intelligible, in the closing pages of a somewhat lengthy paper on the ``Equilibrium of Heterogeneous Substances'' (\textit{Conn. Acad. Trans.}, vol.~iii, 1878), of which I send you the Second Part, which contains the passage in question. My separate edition of the First Part has long been exhausted. The question whether the ``reversible heat'' is a negligible quantity is discussed somewhat at length on pages~510--519.\footnote{[Vol.~I, pp.~\Go{g1-339}{339}--\Go{g1-347}{347}.]} On page~503\footnote{[Vol.~I, p.~\Go{g1-333}{333}.]} is shown the connection between the electromotive force of a cell and the difference in the value of (what I call) the \textit{potential for one of the ions} at the electrodes. The definition of the \textit{potential for a material substance}, in the sense in which I use the term, will be found on page~443\footnote{[Vol.~I, p.~\Go{g1-356}{356}.]} of the synopsis from the \textit{Am. Jour. Sci.}, vol.~xvi, which I enclose. I cannot say that the term has been adopted by
\Pg{g1-408}{408}physicists. It has, however, received the unqualified commendation of Professor Maxwell (although not with reference to this particular application---see his lecture on the ``Equilibrium of Heterogeneous Substances,'' in the science conferences at South Kensington, 1876); and I do not see how we can do very well without the idea in certain kinds of investigations.

Hoping that the importance of the subject will excuse the length of this letter,

\Right{I remain,}

\Right{Yours faithfully,}

\Right{\textsc{J. Willard Gibbs}.}

\Right{New Haven, \textit{November} 21, 1887.}

Professor \textsc{Oliver J. Lodge},

Dear Sir,---As the letter which I wrote you some time since concerning the \textit{rendement} of a perfect or reversible galvanic cell seems to have occasioned some discussion, I should like to express my views a little more fully.

It is easy to put the matter in the canonical form of a Carnot's cycle. Let a unit of electricity pass through the cell producing certain changes. We may suppose the cell brought back to its original condition by some reversible chemical process, involving a certain expenditure (positive or negative) of work and heat, but involving no electrical current nor any permanent changes in other bodies except the supply of this work and heat.

Now the first law of thermodynamics requires that the algebraic sum of all the work and heat (measured in ``equivalent'' units) supplied by external bodies during the passage of the electricity through the cell, and the subsequent processes by which the cell is restored to its original condition, shall be zero.

And the second law requires that the algebraic sum of all the heat received from external bodies, divided, each portion thereof, by the absolute temperature at which it is received, shall be zero.

Let us write $\text{W}$ for the work and $\text{Q}$ for the heat supplied by external bodies during the passage of the electricity, and $[\text{W}]$, $[\text{Q}]$ for the work and heat supplied in the subsequent processes.
\begin{flalign*}&\text{Then}&& \text{W} + \text{Q} + [\text{W}] + [\text{Q}] = 0, &&\tag*{\EqT{g1-e-7-1}(1)}\end{flalign*}
\begin{flalign*}&\text{and}&& \frac{\text{Q}}{t'} + \int \frac{d[\text{Q}]}{t} = 0, &&\tag*{\EqT{g1-e-7-2}(2)}\end{flalign*}
where $t$ under the integral sign denotes the temperature at which the element of heat $d[\text{Q}]$ is supplied, and $t'$ the temperature of the cell, which we may suppose constant.

\Pg{g1-409}{409}Now the work $\text{W}$ includes that required to carry a unit of electricity from the cathode having the potential $\text{V}''$ to the anode having the potential $\text{V}'$. (These potentials are to be measured in masses of the same kind of metal attached to the electrodes.) When there is any change of volume, a part of the work will be done by the atmosphere or other body enclosing the cell. Let this part be denoted by $\text{W}_{\text{P}}$. In some cases it may be necessary to add a term relating to gravity, but as such considerations are somewhat foreign to the essential nature of the problem which we are considering, we may set such cases aside. We have then
\[\text{W} = \text{V}' - \text{V}'' + \text{W}_{\text{P}} \tag*{\EqT{g1-e-7-3}(3)}\]

Combining these equations we obtain
\[\text{V}'' - \text{V}' = \text{W}_{\text{P}} + [\text{W}] + [\text{Q}] - t' \int \frac{d[\text{Q}]}{t}. \tag*{\EqT{g1-e-7-4}(4)}\]

It will be observed that this equation gives the electromotive force in terms of quantities which may be determined \textit{without setting up the cell}.

Now $[\text{W}] + [\text{Q}]$ represents the increase of the intrinsic energy of the substances in the cell during the processes to which the brackets relate, and $\int \frac{d[\text{Q}]}{t}$ represents their increase of entropy during the same processes. The same expressions, therefore, with the contrary signs, will represent the increase of energy and entropy in the cell during the passage of the current. We may therefore write
\[\text{V}'' - \text{V}' = -\Delta \epsilon + t'\Delta \eta + \text{W}_{\text{P}}, \tag*{\EqT{g1-e-7-5}(5)}\]
where $\Delta \epsilon$ and $\Delta\eta$ denote respectively the increase of energy and entropy in the cell during the passage of a unit of electricity. This equation is identical in meaning, and nearly so in form, with equation (\Go{g1-e-3-694}{694}) of the paper cited in my former letter, except that the latter contains the term relating to gravity. See \textit{Trans. Conn. Acad.}, iii (1878), p.~509.\footnote{[Vol.~I, p.~\Go{g1-338}{338}.]} The matter is thus reduced to a question of energy and entropy. Thus, if we knew the energy and entropy of oxygen and hydrogen at the temperature and pressure at which they are disengaged in an electrolytic cell, and also the energy and entropy of the acidulated water from which they are set free (the latter, in strictness, as functions of the degree of concentration of the acid), we could at once determine the electromotive force for a reversible cell. This would be a limit below which the electromotive force required in an actual cell used electrolytically could not fall, and above which the electromotive force of any such cell used to produce a current (as in a Grove's gas battery) could not reach.

\Pg{g1-410}{410}Returning to equation (\Go{g1-e-7-4}{4}), we may observe that if $t$ under the integral sign has a constant value, say $t''$, the equation will reduce to
\[\text{V}'' - \text{V}' = \frac{t'' - t'}{t''} [\text{Q}] + [\text{W}] + \text{W}_{\text{P}}. \tag*{\EqT{g1-e-7-6}(6)}\]

Such would be the case if we should suppose that at the temperature $t''$ the chemical processes to which the brackets relate take place reversibly with evolution or absorption of heat, and that the heat required to bring the substances from the temperature of the cell to the temperature $t''$, and that obtained in bringing them back again to the temperature of the cell, may be neglected as counterbalancing each other. This is the point of view of my former letter. I do not know that it is necessary to discuss the question whether any such case has a real existence. It appears to me that in supposing such a case we do not exceed the liberty usually allowed in theoretical discussions. But if this should appear doubtful, I would observe that the equation (\Go{g1-e-7-6}{6}) must hold in all cases if we give a slightly different definition to $t''$, viz., if $t''$ be defined as a temperature determined so that
\[\frac{[\text{Q}]}{t''} = \int \frac{d[\text{Q}]}{t}. \tag*{\EqT{g1-e-7-7}(7)}\]

The temperature $t''$, thus defined, will have an important physical meaning. For by means of perfect thermo-dynamic engines we may change a supply of heat $[\text{Q}]$ at the constant temperature $t''$ into a supply distributed among the various temperatures represented by $t$ in the manner implied in the integral, or \textit{vice versâ}. We may, therefore, while vastly complicating the experimental operations involved, obtain a theoretical result which may be very simply stated and discussed. For we now see that after the passage of the current we may (theoretically) by reversible processes bring back the cell to its original state simply by the expenditure of the heat $[\text{Q}]$ supplied at the temperature $t''$, with perhaps a certain amount of work represented by $[\text{W}]$, and that the electromotive force of the cell is determined by these quantities in the manner indicated by equation (\Go{g1-e-7-6}{6}), which may sometimes be further simplified by the vanishing of $[\text{W}]$ and $\text{W}_{\text{P}}$.

If the current causes a separation of radicles, which are afterwards united with evolution of heat, $[\text{Q}]$ being in this case negative, $t''$ represents the highest temperature at which this heat can be obtained. I do not mean the highest at which any part of the heat can be obtained---that would be quite indefinite---but the highest at which the whole can be obtained. I should add that if the effect of the union of the radicles is obtained partly in work---$[\text{W}]$, and partly in heat---$[\text{Q}]$, we may vary the proportion of work and heat; and $t''$
\Pg{g1-411}{411}will then vary directly as $[\text{Q}]$. But if the effect is obtained entirely in heat, $t''$ will have a perfectly definite value.

It is easy to show that these results are in complete accordance with Helmholtz's differential equation. We have only to differentiate the value which we have found for the electromotive force. For this purpose equation (\Go{g1-e-7-5}{5}) is most suitable. It will be convenient to write $\text{E}$ for the electromotive force $\text{V}' - \text{V}''$, and for the differences $\Delta\epsilon$, $\Delta\eta$ to write the fuller forms $\epsilon '' - \epsilon '$, $\eta '' - \eta'$, where the single and double accents distinguish the values before and after the passage of the current. We may also set $p(v' - v'')$ for $\text{W}_{\text{P}}$, where $p$ is the pressure (supposed uniform) to which the cell is subjected, and $v'' - v'$ is the increase of volume due to the passage of the current. If we also omit the accent on the $t$, which is no longer required, the equation will read
\[\text{E} = \epsilon '' - \epsilon ' - t(\eta '' - \eta ') + p (v'' - v'). \tag*{\EqT{g1-e-7-8}(8)}\]
If we suppose the temperature to vary, the pressure remaining constant, we have
\[d\text{E} = d\epsilon '' - d\epsilon ' - td\eta '' + td\eta ' - (\eta '' - \eta ')dt + pdv'' - pdv'. \tag*{\EqT{g1-e-7-9}(9)}\]

Now, the increase of energy $d\epsilon '$ is equal to the heat required to increase the temperature of the cell by $dt$ diminished by the work done by the cell in expanding. Since $d\eta '$ is the heat imparted divided by the temperature, the heat imparted is $td\eta '$, and the work is obviously $pdv'$. Hence
\[d\epsilon ' = td\eta ' - pdv',\]
and in like manner
\[d\epsilon '' = td\eta '' - pdv''.\]

If we substitute these values, the equation becomes
\[d\text{E} = (\eta ' - \eta '')dt. \tag*{\EqT{g1-e-7-10}(10)}\]
We have already seen that $\eta ' - \eta ''$ represents the integral $\int \frac{d[\text{Q}]}{t}$ of equations (\Go{g1-e-7-2}{2}) and (\Go{g1-e-7-4}{4}), which by equation (\Go{g1-e-7-2}{2}) is equal to the reversible heat evolved, $-\text{Q}$, divided by the temperature of the cell, which we now call $t$. Substitution of this value gives
\[\frac{d\text{E}}{dt} = -\frac{\text{Q}}{t}, \tag*{\EqT{g1-e-7-11}(11)}\]
which is Helmholtz's equation.

These results of the second law of thermodynamics are of course not to be applied to any real cells, except so far as they approach the condition of reversible action. They give, however, in many cases limits on one side of which the actual values must lie. Thus, if we set $\leqq$ for $=$ in equations (\Go{g1-e-7-2}{2}), (\Go{g1-e-7-4}{4}), (\Go{g1-e-7-5}{5}), (\Go{g1-e-7-6}{6}), and $\geqq$ for $=$ in (\Go{g1-e-7-8}{8}), the formula will there hold true without the limitation of reversibility.
\Pg{g1-412}{412}But we cannot get anything by differentiating an inequality, and it does not appear \textit{à priori} which side of (\Go{g1-e-7-10}{10}) is the greater when the condition of reversibility is not satisfied. The term $\frac{\text{Q}}{t}$ in (\Go{g1-e-7-11}{11}) is certainly not greater than $\eta '' - \eta '$, for which it was substituted. But this does not determine which side of (\Go{g1-e-7-11}{11}) is the greater in case of irreversibility. It is the same with Helmholtz's method of proof, which is quite different from that here given, but indicates nothing except so far as the condition of reversibility is fulfilled. (See \textit{Sitzungsberichte Berl. Acad.}, 1882, pp.~24, 25.)

I fear that it is a poor requital for the kind wish which you expressed at Manchester, that I were present to explain and support my position, for me to impose so long a letter upon you. Trusting, however, in your forbearance, I remain, yours faithfully,

\Right{\textsc{J. Willard Gibbs}.}

\PaperH{g1-paper-8}{\Pg{g1-413}{413}VIII.}{SEMI-PERMEABLE FILMS AND OSMOTIC PRESSURE.}{First printed in \textit{Nature}, vol.~55, pp.~461, 462 (March 18, 1897).}

\textsc{Lord Kelvin's} very interesting problem concerning molecules which differ only in their power of passing a diaphragm (see \textit{Nature} for January 21, p.~272), seems only to require for its solution the relation between density and pressure for the fluid at the temperature of the experiment, when this relation for small densities becomes that of an ideal gas; in other cases, a single numerical constant in addition to the relation between density and pressure is sufficient.

This will, perhaps, appear most readily if we imagine each of the vessels $\text{A}$ and $\text{B}$ connected with a vertical column of the fluid which it contains, these columns extending upwards until the state of an ideal gas is reached. The equilibrium which we suppose to subsist will not be disturbed by communications between the columns at as many levels as we choose, if these communications are always made through the same kind of semi-permeable diaphragm as that which separates the vessels $\text{A}$ and $\text{B}$. It will be observed that the difference of level at which any same pressure is found in the two columns is a constant quantity, easily determined in the upper parts (where the fluids are in the ideal gaseous state) as a function of the composition of the fluid in the A-column, and giving at once the height above the vessel $\text{A}$, where in the A-column we find a pressure equal to that in the vessel $\text{B}$.

In fact, we have in either column
\[dp = -g\gamma dz,\]
where the letters denote respectively pressure, force of gravity, density, and vertical elevation. If we set
\[\frac{1}{\gamma} = \text{F}'(p),\]
we have
\[\text{F}'(p)dp = -gdz.\]
Integrating, with a different constant for each column, we get
\[\text{F}(p_{\text{A}}) = -g(z - \text{C}_{\text{A}}),\]
\[\text{F}(p_{\text{B}}) = -g(z - \text{C}_{\text{B}}),\]
\[\text{F}(p_{\text{A}}) - \text{F}(p_{\text{B}}) = g(\text{C}_{\text{A}} - \text{C}_{\text{B}}).\]
\Pg{g1-414}{414}In the upper regions,
\[\begin{aligned} \text{F}'(p) & = \frac{1}{\gamma} = \frac{at}{p}; \\ \therefore \text{F}(p) & = at \log p,\end{aligned}\]
where $t$ denotes temperature, and $a$ the constant of the law of Boyle and Charles. Hence,
\[at\log p_{\text{A}} - at \log p_{\text{B}} = g(\text{C}_{\text{A}} - \text{C}_{\text{B}}).\]
Moreover, if $1\,:\,n$ represents the constant ratio in which the S- and D-molecules are mixed in the A-column, we shall have in the upper regions, where the S-molecules have the same density in the two columns,
\[\begin{array}{@{}L@{}}\gamma_{\text{A}} = (1 + n)\gamma_{\text{B}},\quad p_{\text{A}} = (1 + n)p_{\text{B}}, \\\noalign{\vskip 5pt} g(\text{C}_{\text{A}} - \text{C}_{\text{B}}) = at \log (1 + n).\end{array}\]
Therefore, at any height,
\[\text{F}(p_{\text{A}}) - \text{F}(p_{\text{B}}) = at \log (1 + n).\]
This equation gives the required relation between the pressures in $\text{A}$ and $\text{B}$ and the composition of the fluid in $\text{A}$. It agrees with van't Hoff's law, for when $n$ is small the equation may be written
\[\text{F}'(p_{\text{A}})(p_{\text{A}} - p_{\text{B}}) = atn\]
or
\[p_{\text{A}} - p_{\text{B}} = atn\gamma_{\text{A}}.\]

But we must not suppose, in any literal sense, that this difference of pressure represents the part of the pressure in $\text{A}$ which is exerted by the D-molecules, for that would make the total pressure calculable by the law of Boyle and Charles.

To show that the case is substantially the same, at least for any one temperature, when the fluid is not volatile, we may suppose that we have many kinds of molecules, $\text{A, B, C}$, etc., which are identical in all properties except in regard to passing diaphragms. Let us imagine a row of vertical cylinders or tubes closed at both ends. Let the first contain A-molecules sufficient to give the pressure $p'$ at a certain level. Then let it be connected with the second cylinder through a diaphragm impermeable to B-molecules, freely permeable to all others. Let the second cylinder contain such quantities of A- and B-molecules as to be in equilibrium with the first cylinder, and to have a certain pressure $p''$ at the level of $p'$ in the first cylinder. At a higher level this second cylinder will have the pressure which we have called $p'$. There let it be connected with the third cylinder through a diaphragm impermeable to C-molecules, and to them alone. Let this third cylinder contain such quantities of A-, B-, and C-molecules as to be in equilibrium with the second cylinder, and have the pressure $p''$ at the diaphragm; and so on, the connections being so made, and the
\Pg{g1-415}{415}quantities of the several kinds of molecules so regulated, that the pressures at all the diaphragms shall have the same two values.

It is evident that the vertical distance between successive connections must be everywhere the same, say $l$; also, that at all the diaphragms, on the side of the greater pressure, the proportion of molecules which can and which cannot pass the diaphragm must be the same. Let the ratio be $1\,:\,n$. If we write $\gamma_{\text{A}}$, $\gamma_{\text{B}}$, etc., for the densities of the several kinds of molecules, and $\gamma$ for the total density, we have for the second cylinder
\[\frac{\gamma_{\text{A}} + \gamma_{\text{B}}}{\gamma_{\text{A}}} = 1 + n.\]
For the third cylinder we have this equation, and also
\[\frac{\gamma_{\text{A}} + \gamma_{\text{B}} + \gamma_{\text{C}}}{\gamma_{\text{A}} + \gamma_{\text{B}}} = 1 + n,\]
which gives
\[\frac{\gamma_{\text{A}} + \gamma_{\text{B}} + \gamma_{\text{C}}}{\gamma_{\text{A}}} = (1 + n)^2.\]
In this way, we have for the $r$th cylinder
\[\frac{\gamma}{\gamma_{\text{A}}} = (1 + n)^{r - 1}.\]
Now the vertical distance between equal pressures in the first and $r$th cylinders, is
\[(r - 1)l.\]

Now the equilibrium will not be destroyed if we connect all the cylinders with the first through diaphragms impermeable to all except A-molecules. And the last equation shows that as $\gamma / \gamma_{\text{A}}$ increases geometrically, the vertical distance between any pressure in the column when this ratio of densities is found, and the same pressure in the first cylinder increases arithmetically. This distance, therefore, may be represented by $\log (\gamma / \gamma_{\text{A}})$ multiplied by a constant. This is identical with our result for a volatile liquid, except that for that case we found the value of the constant to be $at / g$.

The following demonstration of van't Hoff's law, which is intended to apply to existing substances, requires only that the solutum, i.e., dissolved substance, should be capable of the ideal gaseous state, and that its molecules, as they occur in the gas, should not be broken up in the solution, nor united to one another in more complex molecules.

It will be convenient to use certain quantities which may be called the \textit{potentials} of the solvent and of the solutum, the term being thus defined:---In any sensibly homogeneous mass, the \textit{potential} of any independently variable component substance is the differential coefficient of the thermodynamic energy of the mass taken with respect
\Pg{g1-416}{416}to that component, the entropy and volume of the mass and the quantities of its other components remaining constant. The advantage of using such \textit{potentials} in the theory of semi-permeable diaphragms consists partly in the convenient form of the conditions of equilibrium, the potential for any substance to which a diaphragm is freely permeable having the same value on both sides of the diaphragm, and partly in our ability to express van't Hoff's law as a relation between the quantities characterising the state of the solution, without reference to any experimental arrangement (see \textit{Transactions of the Connecticut Academy}, vol.~iii, pp.~116, 138, 148, 194) [vol.~I, pp.~\Go{g1-63}{63}, \Go{g1-83}{83}, \Go{g1-92}{92}, \Go{g1-135}{135}].

Let there be three reservoirs, $\text{R}'$, $\text{R}''$, $\text{R}'''$, of which the first contains the solvent alone, maintained in a constant state of temperature and pressure, the second the solution, and the third the solutum alone. Let $\text{R}'$ and $\text{R}''$ be connected through a diaphragm freely permeable to the solvent, but impermeable to the solutum, and let $\text{R}''$ and $\text{R}'''$ be connected through a diaphragm impermeable to the solvent, but freely permeable to the solutum. We have then, if we write $\mu_{1}$ and $\mu_{2}$ for the potentials of the solvent and the solutum, and distinguish by accents quantities relating to the several reservoirs,
\[\mu_{1}'' = \mu_{1}' = \text{const.,}\quad \mu_{2}'' = \mu_{2}'''.\]
Now if the quantity of the solutum in the apparatus be varied, the ratio in which it is divided in equilibrium between the reservoirs $\text{R}''$ and $\text{R}'''$ will be constant, so long as its densities in the two reservoirs, $\gamma_{2}''$, $\gamma_{2}'''$, are small. For let us suppose that there is only a single molecule of the solutum. It will wander through $\text{R}''$ and $\text{R}'''$, and in a time sufficiently long the parts of the time spent respectively in $\text{R}''$ and $\text{R}'''$, which for convenience we may suppose of equal volume, will approach a constant ratio, say $1:\text{B}$. Now if we put in the apparatus a considerable number of molecules, they will divide themselves between $\text{R}'$ and $\text{R}''$ sensibly in the ratio $1:\text{B}$, so long as they do not sensibly interfere with one another, i.e., so long as the number of molecules of the solutum which are within the spheres of action of other molecules of the solutum is a negligible part of the whole, both in $\text{R}''$ and $\text{R}'''$. With this limitation we have, therefore,
\[\gamma_{2}''' = \text{B}\gamma_{2}''.\]
Now in $\text{R}'''$ let the solutum have the properties of an ideal gas, which give for any constant temperature (\textit{ibid}. p.~212) [vol.~I, p.~\Go{g1-152}{152}]
\[\mu_{2}''' = a_{2}t\log \gamma_{2}''' + \text{C},\]
where $a_{2}$ is the constant of the law of Boyle and Charles, and $\text{C}$ another constant. Therefore,
\[\mu_{2}'' = a_{2}t\log(\text{B}\gamma_{2}'') + \text{C}.\]

\Pg{g1-417}{417}This equation, in which a single constant may evidently take the place of $\text{B}$ and $\text{C}$, may be regarded as expressing the property of the solution implied in van't Hoff's law. For we have the general thermodynamic relation (\textit{ibid}. p.~143) [vol.~I, p.~\Go{g1-88}{88}].
\[vdp = \eta dt + m_{1}d\mu_{1} + m_{2}d\mu_{2},\]
where $v$ and $\eta$ denote the volume and entropy of the mass considered, and $m_{1}$ and $m_{2}$ the quantities of its components. Applied to this case, since $t$ and $\mu_{1}$ are constant, this becomes
\[dp'' = \gamma_{2}'' d\mu_{2}''.\]
Substituting the value of $d\mu_{2}''$, derived from the last finite equation, we have
\[dp'' = a_{2}td\gamma_{2}'',\]
whence, integrating from $\gamma_{2}'' = 0$ and $p'' = p'$, we get
\[p'' - p' = a_{2}t\gamma_{2}'',\]
which evidently expresses van't Hoff's law.

We may extend this proof to cases in which the solutum is not volatile by supposing that we give to its molecules mutually repulsive molecular forces, which, however, are entirely inoperative with respect to any other kind of molecules. In this way we may make the solutum capable of the ideal gaseous state. But the relations pertaining to the contents of $\text{R}''$ will not be affected by these new forces, since we suppose that only a negligible part of the molecules of the solutum are within the range of such forces. Therefore these relations cannot depend on the new forces, and must exist without them.

To give up the condition that the molecules of the solutum shall not be broken up in the solution, nor united to one another in more complex molecules, would involve the consideration of a good many cases, which it would be difficult to unite in a brief demonstration. The result, however, seems to be that the increase of pressure is to be estimated by Avogadro's law from the number of molecules in the solution which contain any part of the solutum, without reference to the quantity in each.

\Right{\textsc{J. Willard Gibbs}.}

New Haven, Connecticut, \textit{February} 18.
\PaperH{g1-paper-9}{\Pg{g1-418}{418}IX.}{UNPUBLISHED FRAGMENTS.}{[Pages of a supplement to the paper on the equilibrium of heterogeneous substances. Gibbs was at work on it when he died, for a new printing of his papers on thermodynamics.] \Orn{} [The list that follows is Gibbs's own and lay with the manuscript. Apart from loose notes he had written on two of its subjects, the first and the fourth.]}

On the values of potentials in liquids for small components. (Temperature coefficients.)

On the fundamental equations of molecules with latent differences.

On the fundamental equations for vanishing components.

On the equations of electric motion.

On the liquid state, $p = 0$.

On entropy as mixed-up-ness.

Geometrical illustrations.

On similarity in thermodynamics.

Cryohydrates.
\SecH{g1-9-s1}{\Pg{g1-419}{419}On the Values of Potentials in Liquids for Substances which form but a Small Part of the whole Mass.\footnote{The object of this chapter is to show the relation of the doctrine of potentials to van't Hoff's Law (what form van't Hoff's Law takes from the standpoint of the potentials); and to the modern theory of dilute solutions as developed by van't Hoff and Arrhenius. ``Equilib. Het. Subs.'' [vol.~I], pp.~\Go{g1-135}{135}--\Go{g1-138}{138}, \Go{g1-138}{138}--\Go{g1-144}{144}, \Go{g1-164}{164}--\Go{g1-165}{165}, \Go{g1-168}{168}--\Go{g1-172}{172}, \Go{g1-172}{172}--\Go{g1-184}{184}.}}

The value of a potential\footnote{For the definition of this term see p.~\Go{g1-93}{93}, also pp.~\Go{g1-92}{92}--\Go{g1-96}{96}.} for a volatile substance in a liquid may be measured in a coexistent gaseous phase,\footnote{In some cases a semi-permeable membrane may be necessary. (Enlarge.) (Is the term \textit{coexistent} right in this case?)} and so far as the latter may be treated as an ideal gas or gas-mixture,\footnote{Definition. (Enlarge.)} the value of the potential will be given by the equation (\Go{g1-e-3-276}{276}), [vol.~I, p.~\Go{g1-156}{156}] which may be briefly written
\[\mu = \text{func}(t) + at\log \gamma_{\text{gas}}, \tag*{\EqT{g1-e-9-1}[1]}\]
where $\mu$ is the potential of the volatile substance considered, either in the liquid or in the gas, $t$ the absolute temperature, $\gamma_{\text{gas}}$ the density of the volatile substance in the gas and $a$ the constant of the law of Boyle and Charles. Since this last quantity is inversely proportional to the molecular weight we may set
\[a = \frac{A}{M},\]
where $M$ denotes the molecular weight, and $A$ an absolute constant (the constant of the law of Boyle, Charles, and Avogadro),\footnote{$\frac{pvM}{mt} = A,$\quad{}$pv = \frac{m}{M}At.$ Is \textit{absolute} used correctly?} and write the equation in the form
\[\mu = \text{func}(t) + \frac{At}{M}\log \gamma_{\text{gas}}, \tag*{\EqT{g1-e-9-2}[2]}\]
in which the value of the potential depends explicitly on the molecular weight.

The validity of this equation, it is to be observed, is only limited by the applicability of the laws of ideal gases to the gaseous phase; there is no limitation in regard to the proportion of the substance in question to the whole liquid mass. Thus at 20$^\circ$ Cent. the equation may be determined by the potential for water or for alcohol in a mixture of the two substances in any proportions, since the vapor of the mixture may be regarded as an ideal gas-mixture. But at a temperature at which we approach the critical state, the same is not true without limitation, since the coexistent gaseous phase cannot be treated as an ideal gas-mixture. At the same temperature however, if we limit ourselves to cases in which the proportion of water does not exceed $\tfrac{1}{10}$ of one per cent., and suppose the density of the
\Pg{g1-420}{420}water-vapor, $\gamma_{\text{gas}}$, to be measured in a space containing only water-vapor and separated from the liquid by a diaphragm permeable to water and not to alcohol, then the above equation would probably be applicable, since then the water-vapor might probably be treated as an ideal gas. The same would be true (\textit{mutatis mutandis}) of the potential for alcohol in a mixture of alcohol and water containing not more than $\tfrac{1}{10}$ of one per cent. of alcohol.\footnote{Also the potentials of water and alcohol in a mixture may be measured in a vertical tube of sufficient height. [Vol.~I, p.~\Go{g1-413}{413}.]}

This law, however, which makes the potential in a liquid depend upon the density of the substance in some other phase is manifestly not convenient for use. We may get over this difficulty most simply by the law of Henry according to which the ratio of the densities of a substance in coexistent liquid and gaseous phases is (in cases to which the law applies) constant. If $\gamma$ be the density in the liquid phase and $\gamma_{\text{gas}}$ in the gas, we have
\[\gamma_{\text{gas}} = c\gamma, \tag*{\EqT{g1-e-9-3}[3]}\]
and by substitution in equation [\Go{g1-e-9-2}{2}] we have
\[\mu = \text{func}(t) + \frac{At}{M}\log c\gamma,\]
\begin{flalign*}&\text{or}&& \mu = \text{func}(t) + \frac{At}{M}\log \gamma, &&\tag*{\EqT{g1-e-9-4}[4]}\end{flalign*}
where the function of the temperature has been increased by $\frac{At}{M}\log c$.

With this value of the potential, which is manifestly demonstrated only to be used so far as the law of Henry applies, in connection with the general equation (\Go{g1-e-3-98}{98}), [vol.~I, p.~\Go{g1-88}{88}] viz.,
\[dp = \frac{\eta}{v}dt + \frac{m_{1}}{v}d\mu_{1} + \frac{m_{2}}{v}d\mu_{2} \ldots + \frac{m_{n}}{v}d\mu_{n},\]
we may calculate the osmotic pressure, etc., etc., as we shall see more particularly hereafter.

\Centre{I. Osmotic pressure. \\ II. Lowering freezing point. \\ III. Diminishing pressure of other gas. \\ IIIa. Effect on total pressure. \\ IIII. Raising boiling point with one pressure. \\ IIIIa. Raising boiling point with two pressures. \\ V. Interpolation formula for mixtures of liquids.}

In fact, when $\gamma_{\text{D}}$\footnote{[$D$: the dissolved substance. $S$: the solvent.]} is small, we have approximately
\[\gamma_{\text{D}}d\mu_{\text{D}} = \frac{At}{M_{\text{D}}}d\gamma_{\text{D}} = At d\frac{n_{\text{D}}}{v}, \tag*{\EqT{g1-e-9-5}[5]}\]
\Pg{g1-421}{421}where $n_{\text{D}}$ denotes the number of molecules of the form ($D$). Hence we have for the solution
\[dp = \frac{\eta}{v}dt + \gamma_{\text{S}}d\mu_{\text{S}} + At\,d\frac{n_{\text{D}}}{v}. \tag*{\EqT{g1-e-9-6}[6]}\]

If $t$ is constant, and also $\mu_{\text{S}}$,---a condition realized in equilibrium, when the solution is separated from the pure solvent by a diaphragm permeable to the solvent but not to the solutum,---the equation reduces to
\[dp = At\,d\frac{n_{\text{D}}}{v}.\]
\begin{flalign*}&\text{Whence}&& p - p' = \frac{At}{M_{\text{D}}}\gamma_{\text{D}} = At\frac{n_{\text{D}}}{v}, &&\tag*{\EqT{g1-e-9-7}[7]}\end{flalign*}
$p'$ being the pressure where $\gamma_{\text{D}} = 0$, i.e., in the pure solvent. Here $p - p'$ is the so-called osmotic pressure, and $\frac{At}{M_{\text{D}}}\gamma_{\text{D}}$ is the pressure as calculated\footnote{Not experimentally found.} by the laws of Boyle, Charles, and Avogadro for the solutum in the space occupied by the solution. The equation manifestly expresses van't Hoff's law.

For a coexistent solid phase of the solvent, with constant pressure, the general equation gives
\[0 = \eta dt + m_{\text{S}} d\mu_{\text{S}} + v\,At\,d\gamma_{\text{D}}\]
for the solution, and
\[0 = \eta ' dt + m_{1}d\mu_{\text{S}}\]
for the solid coexistent phase. Here $t$ and $\mu_{\text{S}}$ have necessarily the same values in the two equations, and we may suppose the quantity of one of the phases to be so chosen as to make the values of $m_{\text{S}}$ equal in the two equations. This gives
\[(\eta ' - \eta)dt = v\frac{At}{M_{\text{D}}} d\gamma_{\text{D}}. \tag*{\EqT{g1-e-9-8}[8]}\]

In integrating from $\gamma_{\text{D}} = 0$ to any small value of $\gamma_{\text{D}}$, we may treat the coefficients of $dt$ and $d\gamma_{\text{D}}$ as having the same constant values as when $\gamma_{\text{D}} = 0$. This gives
\[(\eta ' - \eta)\Delta t = v\frac{At}{M_{\text{D}}}\gamma_{\text{D}} = \frac{At}{M_{\text{D}}}m_{\text{D}}.\]

If we write $Q_{\text{S}}$ for $\frac{t(\eta - \eta ')}{m_{\text{S}}}$ (the latent heat of melting for the unit of weight of the solvent), we get
\[-\Delta t = \frac{At}{M_{\text{D}}}m_{\text{D}}\frac{t}{Q_{\text{S}}m_{\text{S}}},\]
\begin{flalign*}&\text{or}&& -\Delta t = \frac{\frac{m_{\text{D}}}{M_{\text{D}}}}{\frac{m_{\text{S}}}{M_{\text{S}}}} \frac{At^2}{Q_{\text{S}}M_{\text{S}}} = \frac{m_{\text{D}}}{M_{\text{D}}}\frac{At^2}{Q_{\text{S}}m_{\text{S}}}, &&\tag*{\EqT{g1-e-9-9}[9]}\end{flalign*}
\Pg{g1-422}{422}$m_{\text{S}}Q_{\text{S}}$ is the latent heat of so much of the solvent as occurs in the solution. (Or make $m_{\text{S}} = 1$.)

Raoult makes $\Delta t \propto \frac{m_{\text{D}}}{M_{\text{D}}}$, with exceptions.

With a coexistent gaseous phase of the solvent (the solutum being not volatile), we have for the solution
\[dp = \gamma_{\text{S}}d\mu_{\text{S}} + \frac{At}{M_{\text{D}}}d\gamma_{\text{D}},\]
and for the gaseous phase
\[dp = \gamma_{\text{S}}'d\mu_{\text{S}}.\]

Here, on account of the coexistence of the phases, $p$ and $\mu_{\text{S}}$ and $dp$ and $d\mu_{\text{S}}$ have the same values. Hence
\[\begin{aligned} dp & = \frac{\gamma_{\text{S}}}{\gamma_{\text{S}}'}dp + \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}, \\ -dp \frac{(\gamma_{\text{S}} - \gamma_{\text{S}}')}{\gamma_{\text{S}}'} & = \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}.\end{aligned}\]
\begin{flalign*}&\text{Say}&& -dp = \frac{\gamma_{\text{S}}'}{\gamma_{\text{S}}} \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}, &&\end{flalign*}
\[p - P = \frac{\gamma_{\text{S}}'}{\gamma_{\text{S}}} \frac{At}{M_{\text{D}}} \gamma_{\text{D}},\footnotemark \tag*{\EqT{g1-e-9-10}[10]}\footnotetext{[$p$: the vapor pressure over the solvent alone. $P$: over the solution.]}\]
\begin{flalign*}&\text{or\footnote{[For a vapor that is an ideal gas $\gamma_{\text{S}}'=\frac{pM_{\text{S}}}{At}$.]}\quad{}$-\frac{dp}{p} = \frac{M_{\text{S}}}{\gamma_{\text{S}}} \frac{d\gamma_{\text{D}}}{M_{\text{D}}},$}&& &&\end{flalign*}
\[\frac{p - P}{p} = \frac{M_{\text{S}}}{\gamma_{\text{S}}} \frac{\gamma_{\text{D}}}{M_{\text{D}}}. \tag*{\EqT{g1-e-9-11}[11]}\]

$M_{\text{D}}$ is the molecular weight [of the dissolved substance] in solution;

$M_{\text{S}}$ is the molecular weight [of the solvent] in vapor.

But the foregoing equation suggests a generalization which is not confined to cases in which the law of Henry has been proved. The letter $M$ in the equation has been defined as the molecular weight of the substance in the form of gas. Now the molecular weight which figures in the relation between the potential and the density of a substance in a liquid would naturally be the molecular weight of the substance as it exists in the liquid. It is therefore a natural supposition suggested by the equation that, in the case where Henry's law holds good, and consequently eq. [\Go{g1-e-9-4}{4}], the molecular weight of the solutum is the same in the liquid and in the gaseous phase; that in
\Pg{g1-423}{423}case the law of Henry and eq. [\Go{g1-e-9-4}{4}] do not hold, it may be on account of a difference in the molecular weight in the gas and the liquid, and that the eq. [\Go{g1-e-9-4}{4}] may still hold if we give the proper value to $M$ in that equation, viz., the molecular weight in the liquid.

But as these considerations, although natural, fall somewhat short of a rigorous demonstration, let us scrutinize the case more carefully. It is easy to give an \textit{a priori} demonstration of Henry's law and equation [\Go{g1-e-9-4}{4}] in cases in which there is only one molecular formula for the solutum in liquid and in gas, so long as the density both in liquid and in gas is so small that we may neglect the mutual action of the molecules of the solutum. In such a case the molecules of the solutum will be divided between the liquid and the gas in a (sensibly) constant ratio (the volume of the liquid and gas being kept constant), simply because every molecule, moving as if there were no others, would spend the same part of its time in the vapor and in the liquid as if the others were absent, and the number of the molecules being large, this would make the division sensibly constant. This proof will apply in cases in which the law of Henry can hardly be experimentally demonstrated, because the density of the solutum as gas is so small as to escape our power of measurement. Also in cases in which a semi-permeable diaphragm is necessary, an arrangement very convenient for theoretical demonstrations, but imperfectly realizable in practice. (Also in cases in [where a] difference of level is necessary, with or without diaphragm.) But in every case when the law of Henry is demonstrably untrue for dilute solutions, we may be sure that there is more than one value of the molecular weight of the solutum in the phases considered.

This theoretical proof will apply to cases in which experimental proof is impossible:

(1) When the density in gas is too small to measure.

(2) When the density in gas is too great, either the total density or the partial. (Diaphragm or vertical column.)

(3) When the liquid (or other phase) is sensitive to pressure and not in equilibrium with the gas.

Will the various theorems exist in these cases?

If one or both appear in a larger molecular form, the densities of $\gamma_{\text{M}}$ and $\gamma_{\text{M}}'$\footnote{[$\gamma$ in the liquid, $\gamma'$ in the gas.]} are proportional and
\[\left.\begin{array}{@{}L@{}}\gamma_{2\text{M}} \propto \gamma_{\text{M}}^2,\quad \gamma_{\text{2M}}' \propto \gamma_{\text{M}}^{'2}, \\\noalign{\vskip 2pt} \mu_{\text{2M}} = \mu_{\text{M}} = \mu_{\text{M}}' = \mu_{\text{2M}}',\end{array}\right\}\]
hence one equation of form, $\mu_{\text{M}} = \frac{At}{M}\log \gamma_{\text{M}}$ proves all.

\Pg{g1-424}{424}Let us next consider the case in which the solutum appears with more than one molecular formula in the liquid or gas or both. Now there are two cases, that in which the quantities of the substance with the different molecular formulae are independently variable, and that in which they are not. In the [former] case there is no question. If, for example, hydrogen appears with the molecular formula $H_{2}$ and also in molecules with the molecular formula $\mathrm{H_{2}O}$, these are to be treated as separate substances, and we have the two equations
\[\mu_{\text{H}_{2}} = \text{func}(t) + \frac{At}{M_{\text{H}_{2}}}\log \gamma_{\text{H}_{2}},\]
and
\[\mu_{\text{H}_{2}\text{O}} = \text{func}(t) + \frac{At}{M_{\text{H}_{2}\text{O}}}\log \gamma_{\text{H}_{2}\text{O}},\]
and also if free oxygen is present
\[\mu_{\text{O}_{2}} = \text{func}(t) + \frac{At}{M_{\text{O}_{2}}}\log \gamma_{\text{O}_{2}}.\]
But when the quantities of the substance associated in the different molecular combinations are not independently variable, then we have the equation
\[M_{1}\mu_{1} + M_{2}\mu_{2} = M_{12}\mu_{12}, \tag*{\EqT{g1-e-9-13}[13]}\]
which is exact and certain, and the considerations adduced on p. (\footnote{[The manuscript has no number here; it seems to be p.~\Go{g1-423}{423}.]}), which are not limited to gases, seem to show that in this case the equations of the form (\footnote{[No number in the manuscript; it seems to be [\Go{g1-e-3-12}{12}].]}) all continue to subsist, but we have also the equation of form (\footnote{[No number in the manuscript; it seems to be [\Go{g1-e-9-13}{13}].]}).

It would therefore appear that we may regard the equation
\[\mu = \text{func}(t) + \frac{At}{M}\log \gamma\]
as expressing a general law of nature, where the letter $M$ is the molecular weight corresponding to any molecular combination in the liquid and $\gamma$ is the density of the matter which has that molecular formula, provided that the density $\gamma$ is so small that of the molecules which it represents only a negligible fraction at any time are within the spheres of each other's attraction. It goes without saying that the law is approximative, as the last condition can only be satisfied approximately for any finite value of $\gamma$. (Need of verification on account of the unknown $M$.)

[Here the connected text breaks off. Loose notes follow.]

\Pg{g1-425}{425}In case of one molecular formula in liquid and none in gas, we may give the molecules repelling forces which will make the gas possible. (?) [Vol.~I, p.~\Go{g1-417}{417}.]

Deduce Ostwald's law in more general form.

Deduce interpolation formula.

What use can we make of Latent Differences? $\mu_{\text{A}}$, $\mu_{\text{AA}}$, $\mu_{\text{B}}$, $\mu_{\text{BB}}$, $\mu_{\text{AB}}$ all conform to law, I think.

\SecH{g1-9-s2}{[On the Equations of Electric Motion.]}

\Centre{[On this subject the manuscript has only a shortened copy of a letter that Gibbs had written to Wilder D.~Bancroft of Cornell University in May 1899. The letter stands here in full. Bancroft printed most of it in 1903, in his article ``Chemical Potential and Electromotive Force,'' \textit{Journal of Physical Chemistry}, vol.~7, p.~416.]}

My dear Prof. Bancroft:

\quad{}A working theory of galvanic cells requires (as you suggest) that we should be able to evaluate the (intrinsic or chemical) potentials involved, and your formula
\[d\mu = Rt\,d\log p,\]
is all right as you interpret it. I should perhaps prefer to write
\[\mu_{\text{D}} = B + \frac{At}{M_{\text{D}}}\log \gamma_{\text{D}}, \tag*{\EqT{g1-e-9-1-2}(1)}\]
\begin{flalign*}&\text{or}&& \gamma_{\text{D}}d\mu_{\text{D}} = \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}, &&\tag*{\EqT{g1-e-9-2-2}(2)}\end{flalign*}
for small values of $\gamma_{\text{D}}$, where $\gamma_{\text{D}}$ is the density of a component (say the mass of the solutum divided by the volume of the solution), $M_{\text{D}}$ its molecular weight (viz., for the kind of molecule which actually exists in the solution), $A$ the constant of Avogadro's Law $\left( \frac{pv}{mt} = \frac{A}{M} \right),$ and $B$ a quantity which depends upon the solvent and the solutum, as well as the temperature, but which may be regarded as independent of $\gamma_{\text{D}}$ so long as this is small, and which is practically independent of the pressure in ordinary cases.

\Pg{g1-426}{426}We may avoid `hedging' in regard to $B$ by using the differential equation (\Go{g1-e-9-2-2}{2}). We may simply say that this equation holds for changes produced by varying the quantity of ($D$), when $\gamma_{\text{D}}$ is small. It is not limited to changes in which $t$ is constant, for the change in $\mu_{\text{D}}$ due to $t$ appearing in (\Go{g1-e-9-1-2}{1}) (both explicitly, and implicitly in $B$) becomes negligible when multiplied by the small quantity $\gamma_{\text{D}}$.

The formula contains the molecular weight $M_{\text{D}}$, and if all the solutum has not the same molecular formula, the $\gamma_{\text{D}}$ must be understood as relating only to a single kind of molecule.

Thus if a salt (\textsubscript{12}) is partly dissociated into the ions (\textsubscript{1}) and (\textsubscript{2}), we will have the three equations
\[\begin{aligned} \mu_{1} & = B_{1} + \frac{At}{M_{1}}\log \gamma_{1}. \\ \mu_{2} & = B_{2} + \frac{At}{M_{2}}\log \gamma_{2}, \\ \mu_{12} & = B_{12} + \frac{At}{M_{12}}\log \gamma_{12}.\end{aligned}\]
The three potentials are also connected by the relation
\[M_{1}\mu_{1} + M_{2}\mu_{2} = M_{12}\mu_{12},\]
which determines the amount of dissociation. We have, namely,
\[M_{1}B_{1} + M_{2}B_{2} - M_{12}B_{12} + At \log\frac{\gamma_{1}\gamma_{2}}{\gamma_{12}} = 0,\]
which makes $\frac{\gamma_{1}\gamma_{2}}{\gamma_{12}}$ constant, for constant temperature and solvent.

I may observe in passing that this relation, eq. (\Go{g1-e-9-1-2}{1}) or (\Go{g1-e-9-2-2}{2}), which is so fundamental in the modern theory of solutions, is somewhat vaguely indicated in my ``Equilib. Het. Subs.'' (See [vol.~I] pp.~\Go{g1-135}{135}--\Go{g1-138}{138}, \Go{g1-156}{156}, and \Go{g1-164}{164}--\Go{g1-165}{165}.) I say vaguely, because the coefficient of the logarithm is only given (in the general case) as constant for a given solvent and temperature. The generalization that this coefficient is in all cases of exactly the same form as for gases, even to the details which arise in cases of dissociation, is due to van't Hoff in connection with Arrhenius, who suggested that the ``discords'' are but ``harmonies not understood,'' and that exceptions vanish when we use the true molecular weights. At all events, eq. (\Go{g1-e-9-2-2}{2}) with (\Go{g1-e-3-98}{98}) (\textit{E.H.S.}) gives for a solvent ($S$) with one dissolved substance ($D$),
\[dp = \frac{\eta}{v}dt + \frac{m_{\text{S}}}{v}d\mu_{\text{S}} + \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}.\]
If we integrate, keeping $t$ constant and also $\mu_{\text{S}}$ (by connection with the pure solvent through a semi-permeable diaphragm), we have van't Hoff's Law,
\[p - p' = \frac{At}{M_{\text{D}}} \gamma_{\text{D}}.\]
\Pg{g1-427}{427}In the above case of dissociation the formula would be
\[p - p_{1} = At \left( \frac{\gamma_{1}}{M_{1}} + \frac{\gamma_{2}}{M_{2}} + \frac{\gamma_{3}}{M_{3}} \right).\]

For a coexistent solid phase of the solvent we have for constant pressure
\[\begin{aligned} 0 & = \eta dt + md\mu_{\text{S}} + v\frac{At}{M_{\text{D}}} d\gamma_{\text{D}}, \\ 0 & = \eta ' dt + md\mu_{\text{S}},\end{aligned}\]
$m_{\text{S}}$ being for convenience taken the same in both phases.
\begin{flalign*}&\text{Then}&& (\eta ' - \eta)dt = v \frac{At}{M_{\text{D}}}d\gamma_{\text{D}}. &&\end{flalign*}

In integrating for small values of $\gamma_{\text{D}}$ we may treat the coefficients of $dt$ and $d\gamma_{\text{D}}$ as constant. This gives
\[(\eta ' - \eta)\Delta t = v\frac{At}{M_{\text{D}}}\gamma_{\text{D}} = At \frac{m_{\text{D}}}{M_{\text{D}}},\]
or if we write $Q_{\text{S}}$ for $\frac{t(\eta - \eta ')}{m_{\text{S}}}$ (the latent heat of melting for the unit of weight of the solvent), we have
\[-\Delta t = \frac{At^2m_{\text{D}}}{Q_{\text{S}}M_{\text{D}}m_{\text{S}}}.\]
This may be written
\[-\Delta t \frac{m_{\text{S}}}{m_{\text{D}}} \frac{M_{\text{D}}}{M_{\text{S}}} = \frac{At^2}{Q_{\text{S}}M_{\text{S}}}.\]

According to Raoult, the first member of this equation has a value nearly identical for all solvents and solutes (supposed definite compounds). This would make the second member the same for all liquids of ``definite'' composition, when we give $M_{\text{S}}$ the value for the molecule in the liquid state. I should think it more likely that these properties should hold for the two members of the equation
\[-\frac{\Delta t}{t}\frac{m_{\text{S}}}{m_{\text{D}}} \frac{M_{\text{D}}}{M_{\text{S}}} = \frac{At}{Q_{\text{S}}M_{\text{S}}},\]
which are pure numbers (of no dimensions in physical units). In this form it has a certain analogy with van der Waals' law of ``corresponding states.''

With a coexistent vapor phase of the solvent, we have
\[\begin{aligned} v\,dp & = m_{\text{S}}d\mu_{\text{S}} + v\frac{At}{M_{\text{D}}}d\gamma_{\text{D}}, \\ v'\,dp & = m_{\text{S}}d\mu_{\text{S}}, \\ (v - v')dp & = v\frac{At}{M_{\text{D}}}d\gamma_{\text{D}}, \\ -dp & = \frac{v}{v' - v}\frac{At}{M_{\text{D}}}d\gamma_{\text{D}}. \end{aligned}\]
\Pg{g1-428}{428}We may regard $\frac{v}{v' - v}$ as constant in integrating (for small $\gamma_{\text{D}}$), which gives
\[P - p = \frac{v}{v' - v} At \frac{\gamma_{\text{D}}}{M_{\text{D}}}.\]
\begin{flalign*}&\text{Now}&& \frac{At}{v' - v} = \frac{At}{v'} = \frac{PM_{\text{S}}}{m_{\text{S}}}\ \text{nearly, which gives} &&\end{flalign*}
\[\frac{P - p}{P} = \frac{m_{\text{D}}}{m_{\text{S}}} \frac{M_{\text{S}}}{M_{\text{D}}},\ \text{which is Raoult's Law.}\]
Raoult found values about 5 per cent. larger than this, which agrees very well with the fact that $\frac{At}{v' - v}$ is somewhat larger than $\frac{PM_{\text{S}}}{m_{\text{S}}}.$ It is also to be observed that $M_{\text{D}}$ relates to the molecules in the solution, but $M_{\text{S}}$ to the molecules in the vapor. Or, with a coexistent vapor phase of the solutum (alone or mixed with other vapors or gases), we have
\[\begin{aligned} \mu & = B + \frac{At}{M_{\text{D}}}\log \gamma_{\text{D}}, \\ \mu & = B' + \frac{At}{M_{\text{D}}}\log \gamma_{\text{D}}', \\ \frac{B' - B}{At} M_{\text{D}} & = \log \frac{\gamma_{\text{D}}}{\gamma_{\text{D}}'}, \end{aligned}\]
which makes $\frac{\gamma_{\text{D}}}{\gamma_{\text{D}}'}$ constant for the same solvent, solutum, and temperature, according to Henry's Law.

So for the galvanic cell which you first consider, I should write
\[V'' - V' = \alpha_{a}(\mu ' - \mu '') = \alpha_{a}\frac{At}{M_{a}}\log \frac{\gamma_{a}'}{\gamma_{a}''},\]
$\gamma_{a}'$, $\gamma_{a}''$ being the densities, supposed small, of the cation ($a$) in the two electrodes, which are supposed identical except for the dissolved ($a$). Here $\alpha_{a}$ has reference to the solution and $M_{a}$ to the electrodes. It may be more convenient to divide $\alpha_{a}$ into the factors $E_{a}$, $\alpha_{\text{H}}$, where $\alpha_{\text{H}}$ is the weight of hydrogen which carries the unit of electricity, and $E_{a}$ the weight of ($a$) which carries the same quantity of electricity as the unit of weight of hydrogen. In other words $E_{a}$ is Faraday's ``electrochemical equivalent'' and $\alpha_{a}$ is Maxwell's ``electrochemical equivalent.'' This gives
\[V'' - V' = \alpha_{\text{H}}At\frac{E_{a}}{M_{a}}\log \frac{\gamma_{a}'}{\gamma_{a}''},\]
where $\alpha_{\text{H}}A$ is your $R$ and $\frac{M_{a}}{E_{a}}$ your $v$, $v'.$\footnote{[The valencies of the ions].}

\Pg{g1-429}{429}The meagreness of the results obtained in my \textit{E.H.S.} in the matter of electrolysis has a deeper reason than the difficulty of the evaluation of the potentials.

In the first place, cases of true equilibrium (even for open circuit) are quite exceptional. Thus the single case of unequal concentration of the electrolyte cannot be one of equilibrium since the process of diffusion cannot be stopped. Cases in which equilibrium does not subsist were formally excluded by my subject, and indeed could not be satisfactorily treated without the introduction of new ideas quite foreign to those necessary for the treatment of equilibrium.

Again, the consideration of the electrical potential in the electrolyte, and especially the consideration of the difference of potential in electrolyte and electrode, involves the consideration of quantities of which we have no apparent means of physical measurement, while the difference of potential in ``pieces of metal of the same kind attached to the electrodes'' is exactly one of the things which we can and do measure.

Nevertheless, with some hedging in regard to the definition of the electrical potential, we may apply
\[V'' - V' = \alpha_{a} (\mu_{a}' - \mu_{a}'')\]
to points in electrolyte ($'$) and electrode ($''$).

This gives
\[V'' - V ' = \alpha_{a}\left( B_{a} +  \frac{At}{M_{a}} \log \gamma_{a} - \mu_{a}'' \right),\]
\begin{flalign*}&\text{say,}&& V'' - V' = \frac{\alpha_{a}At}{M_{a}}\log \frac{\gamma_{a}}{G}. &&\end{flalign*}

The $G$ like the $P$ of your formula seems to depend on the solvent, presumably varies with the temperature, but as Nernst remarks does not depend on the other ion associated with ($a$), so long as the solution is dilute.

The case of unequal concentration, or, in general, cases in which the electrolyte is not homogeneous, I should treat as follows; Let us suppose for convenience that the cell is in form of a rectangular parallelopiped with edge parallel to axis of $x$ and cross section of unit area. The electrolyte is supposed homogeneous in planes parallel to the ends, which are formed by the electrodes.

Of course we should have equilibrium if proper forces could be applied to prevent the migration of the ions and also of the part of the solutum which is not dissociated. What would these forces be? For the molecules (\textsubscript{12}) which are not dissociated, the force per unit of mass would be $\frac{d\mu_{12}}{dx}.$ (The problem is practically the same as that discussed in \textit{E.H.S.} [vol.~I], pp.~\Go{g1-144}{144} ff.) If the unit of mass of
\Pg{g1-430}{430}the cation (\textsubscript{1}) has the charge $c_{1}$, the force necessary to prevent its migration would be
\[\frac{d\mu_{1}}{dx} + c_{1}\frac{dV}{dx}.\]

For an anion (\textsubscript{2}) the force would be
\[\frac{d\mu_{2}}{dx} - c_{2}\frac{dV}{dx}.\footnotemark\footnotetext{[$c_{2}$ is counted positive: the amount of negative electricity that goes with a unit of the anion.]}\]

Now we may suppose that the same ion in different parts of a dilute solution will have velocities proportional to the forces which would be required to prevent its motion. We may therefore write for the velocity of the cation (\textsubscript{1}),
\[-\frac{k_{1}}{c_{1}}\left( \frac{d\mu_{1}}{dx} + c_{1}\frac{dV}{dx} \right),\]
and for the flux of the cation (\textsubscript{1}),
\[\phi_{1} = -\frac{k_{1}}{c_{1}}\gamma_{1} \left( \frac{d\mu_{1}}{dx} + c_{1} \frac{dV}{dx} \right) = -At \frac{k_{1}}{c_{1}M_{1}}\frac{d\gamma_{1}}{dx} - k_{1}\frac{dV}{dx}\gamma_{1}; \tag*{\EqT{g1-e-9-3-2}(3)}\]
for the flux of the anion (\textsubscript{2}),
\[\phi_{2} = -\frac{k_{2}}{c_{2}}\gamma_{2} \left( \frac{d\mu_{2}}{dx} - c_{2} \frac{dV}{dx} \right) = -At \frac{k_{2}}{c_{2}M_{2}}\frac{d\gamma_{2}}{dx} + k_{2}\frac{dV}{dx}\gamma_{2}, \tag*{\EqT{g1-e-9-4-2}(4)}\]
where $k_{1}$, $k_{2}$ are constants (`migration velocities') depending on the solvent, the temperature, and the ion.\footnote{[Both fluxes are positive when they go towards greater $x$.]} Now whatever the number of ions the flux of electricity is given by the equation
\[\phi = \textstyle \sum \displaystyle \pm c_{1}\phi_{1},\footnotemark\footnotetext{[The double sign is there because $c$ gives only the amount of the charge.]}\]
where the upper sign is for cations and the lower for anions, and the summation for all ions. This gives
\[\phi = At \textstyle \sum \displaystyle \mp \frac{k_{1}}{M_{1}} \frac{d\gamma_{1}}{dx} - \frac{dV}{dx} \textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}.\]

That is,
\[\phi \frac{dx}{\textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}} = At \frac{\textstyle \sum \displaystyle \mp \frac{k_{1}}{M_{1}} d\gamma_{1}}{\textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}} - dV.\]

The form of this equation shows that since $\phi$ is the current, $\frac{dx}{\textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}}$ is the ``resistance'' of an elementary slice of the cell, and the next term the (internal) electromotive force of that slice.

\Pg{g1-431}{431}Integrating from one point to another in the electrolyte,
\[\phi \int \frac{dx}{\textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}} = At \int \frac{\textstyle \sum \displaystyle \mp \frac{k_{1}}{M_{1}}d\gamma_{1}}{\textstyle \sum \displaystyle c_{1}k_{1}\gamma_{1}} + V' - V''.\]

The evaluation of these integrals which denote the resistance and electromotive force for a finite part of the electrolyte depends on the distribution of the ions in the cell. For one salt with varying concentration,
\[\phi \frac{dx}{c_{1}k_{1}\gamma_{1} + c_{2}k_{2}\gamma_{2}} = At \frac{-\frac{k_{1}}{M_{1}}d\gamma_{1} + \frac{k_{2}}{M_{2}}d\gamma_{2}}{c_{1}k_{1}\gamma_{1} + c_{2}k_{2}\gamma_{2}} - dV,\]
or, since $c_{1}\gamma_{1} = c_{2}\gamma_{2}$ and $c_{1}d\gamma_{1} = c_{2}d\gamma_{2}$,
\[\phi \frac{dx}{c_{1}k_{1}\gamma_{1} + c_{2}k_{2}\gamma_{2}} = At \frac{-\frac{k_{1}}{c_{1}M_{1}} + \frac{k_{2}}{c_{2}M_{2}}}{k_{1} + k_{2}} \frac{d\gamma_{1}}{\gamma_{1}} - dV,\]
\[\phi \int \frac{dx}{c_{1}k_{1}\gamma_{1} + c_{2}k_{2}\gamma_{2}} = At \frac{-\frac{k_{1}}{c_{1}M_{1}} + \frac{k_{2}}{c_{2}M_{2}}}{k_{1} + k_{2}} \log \frac{\gamma_{1}''}{\gamma_{1}'} + V' - V''.\]

The resistance depends on the concentration throughout the part of the cell considered, but the electromotive force depends only on the concentration at the terminal points ($'$ and $''$).

For $c_{1}M_{1}$ and $c_{2}M_{2}$ we may write $\frac{v_{1}}{\alpha_{\text{H}}}$ and $\frac{v_{2}}{\alpha_{\text{H}}}$, where $v_{1}$ and $v_{2}$ are the ``valencies'' of the molecules. This gives $V'' - V' = \alpha_{\text{H}} At \frac{\frac{k_{1}}{v_{1}} - \frac{k_{2}}{v_{2}}}{k_{1} + k_{2}} \log \frac{\gamma_{1}'}{\gamma_{1}''},$\quad{}for\quad{}$\phi = 0$\quad{}(circuit open).

I think this is identical with your equation (V) when your ions have the same valency.

Planck's problem is less simple.\footnote{[M.~Planck, \textit{Annalen der Physik und Chemie}, vol.~40 (1890), p.~561.]} We may regard it as relating to a tube connecting the two great reservoirs filled with different electrolytes of same concentration, i.e., $\textstyle \sum_{0} \displaystyle c_{0} \gamma_{0}' = \textstyle \sum_{0} \displaystyle c_{0} \gamma_{0}''$. I use (\textsubscript{0}) for any ion, (\textsubscript{1}) for any cation, (\textsubscript{2}) for any anion. [One accent belongs to the first reservoir, two to the second.]

The tube is supposed to have reached a stationary state and dissociation is complete. The number of ions is immaterial, but they all must have the same valency $v$.

Now by equations (\Go{g1-e-9-3-2}{3}) and (\Go{g1-e-9-4-2}{4}), since $c_{0}M_{0} = \frac{v}{\alpha_{\text{H}}}$,
\[\phi_{0} = -\frac{\alpha At}{v}k_{0} \frac{d\gamma_{0}}{dx} \mp k_{0}\frac{dV}{dx}\gamma_{0},\]
\Pg{g1-432}{432}or, writing $T$ for the constant $\frac{\alpha At}{v},$
\[\begin{aligned} \phi_{0} & = -Tk_{0} \frac{d\gamma_{0}}{dx} \mp k_{0}\gamma_{0} \frac{dV}{dx}, \\ \frac{c_{0}\phi_{0}}{k_{0}} & = -Tc_{0} \frac{d\gamma_{0}}{dx} \mp c_{0}\gamma_{0} \frac{dV}{dx}, \\ \textstyle \sum_{0} \displaystyle \frac{c_{0}\phi_{0}}{k_{0}} & = -T\textstyle \sum_{0} \displaystyle \frac{c_{0}d\gamma_{0}}{dx} \end{aligned}\]

[Since $\sum c_{1}\gamma_{1}=\sum c_{2}\gamma_{2}$, the terms with $\frac{dV}{dx}$ cancel in the sum. In the same way]
\[\textstyle \sum_{0} \displaystyle \pm \frac{c_{0}\phi_{0}}{k_{0}} = -\frac{dV}{dx}\textstyle \sum_{0} \displaystyle c_{0}\gamma_{0}.\]

The first equation makes $\frac{d\textstyle \sum_{0} \displaystyle c_{0}\gamma_{0}}{dx}$ constant throughout the tube, and since $\textstyle \sum_{0} \displaystyle c_{0}\gamma_{0}'' = \textstyle \sum_{0} \displaystyle c_{0}\gamma_{0}',$ $\textstyle \sum \displaystyle c_{0}\gamma_{0}$ must be constant throughout the tube. The second equation then makes $\frac{dV}{dx}$ constant throughout the tube. Let $X = -\frac{dV}{dx}.$

Our original equation is
\[\phi_{0} = -Tk_{0}\frac{d\gamma_{0}}{dx} \pm Xk_{0}\gamma_{0}.\]

Now with $X$ constant this is easily integrated.
\[\begin{aligned} \frac{\phi_{0}}{Xk} & = -\frac{T}{X} \frac{d\gamma_{0}}{dx} \pm \gamma_{0}, \\ \pm \frac{T}{X} \frac{d\gamma_{0}}{dx} & = \gamma_{0} \mp \frac{\phi_{0}}{Xk_{0}}, \\ \frac{d\gamma_{0}}{\gamma_{0} \mp \frac{\phi_{0}}{Xk_{0}}} & = \pm \frac{X}{T} dx, \\ \log \left( \gamma_{0} \mp \frac{\phi_{0}}{Xk_{0}} \right) & = \pm \frac{X}{T}x + \log H_{0}, \\ \gamma_{0} \mp \frac{\phi_{0}}{Xk_{0}} & = H_{0} e^{\pm \frac{X}{T}x}. \end{aligned}\]

To determine $H_{0}$ we have
\[\gamma_{0}'' - \gamma_{0}' = H_{0} \left(e^{\pm \frac{X}{T}x''} - e^{\pm \frac{X}{T}x'} \right).\]

If we put the origin of coordinates in the middle of the tube we have
\[x' = -x''.\]
\Pg{g1-433}{433}\noindent
\[\begin{array}{@{}L@{\quad}L@{\qquad}L@{}}\text{Let} & P = e^{\frac{X}{T}x''}, & \gamma_{0}'' - \gamma_{0}' = \pm H_{0} (P - P^{-1}). \\\noalign{\vskip 8pt} \text{Let} & \Delta_{0} = \gamma_{0}'' - \gamma_{0}', & \gamma_{0} \mp \frac{\phi_{0}}{Xk_{0}} = \pm \Delta_{0} \frac{e^{\pm \frac{X}{T}x}}{P - P^{-1}},\end{array}\]
\[c_{0}k_{0}\gamma_{0} \mp \frac{c_{0}\phi_{0}}{X} = \pm c_{0}k_{0}\Delta_{0} \frac{e^{\pm \frac{X}{T}x}}{P - P^{-1}}.\]
The condition of no electrical current gives
\[\textstyle \sum_{0} \displaystyle c_{0}k_{0}\gamma_{0} = \textstyle \sum_{0} \displaystyle \pm c_{0}k_{0} \Delta_{0} \frac{e^{\pm \frac{X}{T}x}}{P - P^{-1}}.\]
Apply to both ends and add,
\[\begin{aligned} \textstyle \sum_{0} \displaystyle c_{0}k_{0}\gamma_{0}'' + \textstyle \sum_{0} \displaystyle c_{0}k_{0}\gamma_{0}' & = \textstyle \sum_{0} \displaystyle \pm c_{0}k_{0} \Delta_{0} \frac{e^{\pm \frac{X}{T}x''} + e^{\pm \frac{X}{T}x'}}{P - P^{-1}},\\ & = \textstyle \sum_{0} \displaystyle \pm c_{0}k_{0} \Delta_{0} \frac{P + P^{-1}}{P - P^{-1}}.\end{aligned}\]

If we set, to abridge,
\[\begin{aligned} K_{1}' = \textstyle \sum_{1} \displaystyle c_{1}k_{1}\gamma_{1}', & \quad K_{1}'' = \textstyle \sum_{1} \displaystyle c_{1}k_{1}\gamma_{1}'', \\ K_{2}' = \textstyle \sum_{2} \displaystyle c_{2}k_{2}\gamma_{2}', & \quad K_{2}'' = \textstyle \sum_{2} \displaystyle c_{2}k_{2}\gamma_{2}''. \end{aligned}\]

When the summations are for cations or anions \textit{separately}, the last equation may be written
\[K_{1}'' + K_{2}'' + K_{1}' + K_{2}' = \frac{P + P^{-1}}{P - P^{-1}} (K_{1}'' - K_{1}' - K_{2}'' + K_{2}'),\]
\begin{flalign*}&\text{which gives}&& P^2 = \frac{K_{1}'' + K_{2}'}{K_{2}'' + K_{1}'}. &&\end{flalign*}
\[\begin{array}{@{}LRLLRL@{}}\quad \text{Now} & \log P & = \frac{X}{T} x'' = \frac{-X}{T}x', & \quad & 2\log P & = \frac{X(x'' - x')}{T} = \frac{V' - V''}{T}, \\\noalign{\vskip 6pt} & \frac{V' - V''}{T} & = \log \frac{K_{1}'' + K_{2}'}{K_{1}' + K_{2}''}, & \quad & V'' - V' & = \frac{A\alpha t}{v}\log \frac{K_{1}' + K_{2}''}{K_{1}'' + K_{2}'}.\end{array}\]

$K_{1}'$ is the part of the conductivity of the first electrolyte which is due to the cations.

If the first electrolyte contains only one cation (\textsubscript{1}) and one anion (\textsubscript{2}), and the second only one cation (\textsubscript{3}) and one anion (\textsubscript{4}), we have
\[\begin{array}{@{}LRL@{}} & V'' - V' & = \frac{A\alpha t}{v} \log \frac{c_{1}k_{1}\gamma_{1}' + c_{4}k_{4}\gamma_{4}''}{c_{3}k_{3}\gamma_{3}'' + c_{2}k_{2}\gamma_{2}'}, \\\noalign{\vskip 6pt} \quad \text{or, since} & c_{1}\gamma_{1}' & = c_{2}\gamma_{2}' = c_{3}\gamma_{3}'' = c_{4}\gamma_{4}'', \\\noalign{\vskip 6pt} & V'' - V' & = \frac{A\alpha t}{v}\log \frac{k_{1} + k_{4}}{k_{3} + k_{2}},\end{array}\]
like the formula which you quote.

\Pg{g1-434}{434}I regret that I have been obliged to delay my writing so long. I presume that you would have preferred to have me reply more promptly and more briefly. But the matter did not seem to be capable of being dispatched in few words.

One might easily economize in letters in the formulae by referring densities ($\gamma$) and potentials ($\mu$) to equivalent or molecular weights, as you have done, but I thought I was more sure to be understood with the notations which I have used. Moreover, since the molecular weight is often the doubtful point in the whole problem, there is a certain advantage in bringing it in explicitly rather than implicitly, so that we can see at a glance how a change in our assumptions in regard to the molecules will affect the measurable quantities.

\Right{Yours, very sincerely,}

\Right{\textsc{J. Willard Gibbs.}}

\VolH{g2}{Volume II}{Volume II. Dynamics, vector analysis, light}
\begin{center}\color{Ink}\vspace*{13mm}{\LARGE THE}\par\vskip 5mm{\Huge SCIENTIFIC PAPERS}\par\vskip 9mm{\small OF}\par\vskip 9mm{\LARGE J. WILLARD GIBBS, \textsc{Ph.D., LL.D.}}\par\vskip 3mm
{\footnotesize FORMERLY PROFESSOR OF MATHEMATICAL PHYSICS IN YALE UNIVERSITY\par}\vskip 17mm{\large\itshape IN TWO VOLUMES}\par\vskip 15mm{\large VOL. II.\\[4pt]}DYNAMICS\\VECTOR ANALYSIS AND MULTIPLE ALGEBRA\\ELECTROMAGNETIC THEORY OF LIGHT\\ETC.\par\vskip 22mm LONGMANS, GREEN, AND CO.\\[2pt]{\small 39 PATERNOSTER ROW, LONDON\\NEW YORK AND BOMBAY\\1906}\end{center}
\clearpage
\PaperH{g2-paper-1}{\Pg{g2-1}{1}I.}{ON THE FUNDAMENTAL FORMULÆ OF DYNAMICS.}{First printed in the \textit{American Journal of Mathematics}, vol.~2, pp.~49--64 (1879).\\[2pt] \textit{Formation of a new Indeterminate Formula of Motion by the Substitution of the Variations of the Components of Acceleration for the Variations of the Coordinates in the usual Formula.}}

The laws of motion are frequently expressed by an equation of the form
\[\sum [(X - m\ddot{x})\delta x + (Y - m\ddot{y})\delta y + (Z - m\ddot{z})\delta z] = 0, \tag*{\EqT{g2-e-1-1}(1)}\]
in which
\[\begin{array}{@{}RL@{}}m & \text{denotes the mass of a particle of the system considered,} \\ x, y, z & \text{its rectangular coordinates,} \\ \ddot{x}, \ddot{y}, \ddot{z} & \text{the second differential coefficients of the coordinates with} \\ & \qquad\text{respect to the time,} \\ X, Y, Z & \text{the components of the forces acting on the particle,} \\ \delta x, \delta y, \delta z & \text{any arbitrary variations of the coordinates which are} \\ & \qquad\text{simultaneously possible, and} \\ \Sigma & \text{a summation with respect to all the particles of the system.}\end{array}\]

It is evident that we may substitute for $\delta x$, $\delta y$, $\delta z$ any other expressions which are capable of the same and only of the same sets of simultaneous values.

Now if the nature of the system is such that certain functions $A$, $B$, etc. of the coordinates must be constant, or given functions of the time, we have
\[\left.\begin{array}{@{}L@{}}\sum \left(\frac{dA}{dx}\delta x + \frac{dA}{dy}\delta y + \frac{dA}{dz}\delta z \right) = 0, \\\noalign{\vskip 6pt} \sum \left(\frac{dB}{dx}\delta x + \frac{dB}{dy}\delta y + \frac{dB}{dz}\delta z \right) = 0, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g2-e-1-2}(2)}\]

These are the \textit{equations of condition}, to which the variations in the general equation of motion (\Go{g2-e-1-1}{1}) are subject. But if $A$ is constant or a determined function of the time, the same must be true of $\dot{A}$ and $\ddot{A}$. Now
\[\dot{A} = \sum \left(\frac{dA}{dx}\dot{x} + \frac{dA}{dy}\dot{y} + \frac{dA}{dz}\dot{z} \right)\]
\begin{flalign*}&\text{and}&& \ddot{A} = \sum \left(\frac{dA}{dx}\ddot{x} + \frac{dA}{dy}\ddot{y} + \frac{dA}{dz}\ddot{z} \right) + H, &&\end{flalign*}
\Pg{g2-2}{2}where $H$ represents terms containing only the second differential coefficients of $A$ with respect to the coordinates, and the first differential coefficients of the coordinates with respect to the time. Therefore, if we conceive of a variation affecting the accelerations of the particles at the time considered, but not their positions or velocities, we have
\[\left.\begin{array}{@{}L@{}}\delta \ddot{A} = \sum \left(\frac{dA}{dx}\delta \ddot{x} + \frac{dA}{dy}\delta \ddot{y} + \frac{dA}{dz}\delta \ddot{z} \right) = 0, \\\noalign{\vskip 6pt} \text{and, in like manner,} \\\noalign{\vskip 6pt} \delta \ddot{B} = \sum \left(\frac{dB}{dx}\delta \ddot{x} + \frac{dB}{dy}\delta \ddot{y} + \frac{dB}{dz}\delta \ddot{z} \right) = 0, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g2-e-1-3}(3)}\]

Comparing these equations with (\Go{g2-e-1-2}{2}), we see that when the \textit{accelerations} of the particles are regarded as subject to the variation denoted by $\delta$, but not their positions or velocities, the possible values of $\delta \ddot{x}$, $\delta \ddot{y}$, $\delta \ddot{z}$ are subject to precisely the same restrictions as the values of $\delta x$, $\delta y$, $\delta z$, when the \textit{positions} of the particles are regarded as variable. We may, therefore, write for the general equation of motion
\[\sum [(X - m \ddot{x})\delta \ddot{x} + (Y - m \ddot{y})\delta \ddot{y} + (Z - m \ddot{z})\delta \ddot{z}] = 0, \tag*{\EqT{g2-e-1-4}(4)}\]
regarding the positions and velocities of the particles as unaffected by the variation denoted by $\delta$,---a condition which may be expressed by the equations
\[\left.\begin{array}{@{}LLL@{}}\delta x = 0, & \delta y = 0, & \delta z = 0, \\\noalign{\vskip 2pt} \delta \dot{x} = 0, & \delta \dot{y} = 0, & \delta \dot{z} = 0.\end{array}\right\} \tag*{\EqT{g2-e-1-5}(5)}\]

We have so far supposed that the conditions which restrict the possible motions of the systems may be expressed by \textit{equations} between the coordinates alone or the coordinates and the time. To extend the formula of motion to cases in which the conditions are expressed by the characters $\leqq$ or $\geqq$, we may write
\[\sum [(X - m \ddot{x})\delta \ddot{x} + (Y - m \ddot{y})\delta \ddot{y} + (Z - m \ddot{z})\delta \ddot{z}] \leqq 0. \tag*{\EqT{g2-e-1-6}(6)}\]

The conditions which determine the possible values of $\delta \ddot{x}$, $\delta \ddot{y}$, $\delta \ddot{z},$ will not, in such cases, be entirely similar to those which determine the possible values of $\delta x$, $\delta y$, $\delta z,$ when the coordinates are regarded as variable. Nevertheless, the laws of motion are correctly expressed by the formula (\Go{g2-e-1-6}{6}), while the formula
\[\sum [(X - m \ddot{x})\delta x + (Y - m \ddot{y})\delta y + (Z - m \ddot{z})\delta z] \leqq 0, \tag*{\EqT{g2-e-1-7}(7)}\]
does not, as naturally interpreted, give so complete and accurate an expression of the laws of motion.

This may be illustrated by a simple example.

Let it be required to find the acceleration of a material point, which, at a given instant, is moving with given velocity on the
\Pg{g2-3}{3}frictionless surface of a body (which it cannot penetrate, but which it may leave), and is acted on by given forces. For simplicity, we may suppose that the normal to the surface, drawn outward from the moving point at the moment considered, is parallel to the axis of $X$ and in the positive direction. The only restriction on the values of $\delta x$, $\delta y$, $\delta z$ is that
\[\delta x \geqq 0.\]
Formula (\Go{g2-e-1-7}{7}) will therefore give
\[\ddot{x} \geqq \frac{X}{m},\quad \ddot{y} = \frac{Y}{m},\quad \ddot{z} = \frac{Z}{m}.\]
The condition that the point shall not penetrate the body gives another condition for the value of $\ddot{x}$. If the point remains upon the surface, $\ddot{x}$ must have a certain value $N$, determined by the form of the surface and the velocity of the point. If the value of $\ddot{x}$ is less than this, the point must penetrate the body. Therefore,
\[\ddot{x} \geqq N.\]
But this does not suffice to determine the acceleration of the point.

Let us now apply formula (\Go{g2-e-1-6}{6}) to the same problem. Since $\ddot{x}$ cannot be less than $N$,
\[\text{if}\ \ddot{x} = N,\quad \delta \ddot{x} \geqq 0.\]
This is the only restriction on the value of $\delta \ddot{x}$, for if $\ddot{x} > N$, the value of $\delta \ddot{x}$ is entirely arbitrary. Formula (\Go{g2-e-1-6}{6}), therefore, requires that
\[\begin{array}{@{}LL@{}}\text{if}\ \ddot{x} = N, & \ddot{x} \geqq \frac{X}{m}; \\\noalign{\vskip 6pt} \text{but if}\ \ddot{x} > N, & \ddot{x} = \frac{X}{m}:\end{array}\]
---that is (since $\ddot{x}$ cannot be less than $N$), that $\ddot{x}$ shall be equal to the greater of the quantities $N$ and $\frac{X}{m}$, or to both, if they are equal,---and that
\[\ddot{y} = \frac{Y}{m},\quad \ddot{z} = \frac{Z}{m}.\]
The values of $\ddot{x}$, $\ddot{y}$, $\ddot{z}$ are therefore entirely determined by this formula in connection with the conditions afforded by the constraints of the system.\footnote{The failure of the formula (\Go{g2-e-1-7}{7}) in this case is rather apparent than real; for, although the formula apparently allows to $\ddot{x}$, at the instant considered, a value exceeding both $N$ and $\frac{X}{m}$, it does not allow this for any interval, however short. For if $\ddot{x} < N$, the point will immediately leave the surface, and then the formula requires that $\ddot{x} = \frac{X}{m}.$}

The following considerations will show that what is true in this case is also true in general, when the conditions to which the system
\Pg{g2-4}{4}is subject are such that certain functions of the coordinates cannot exceed certain limits, either constant or variable with the time. If certain values of $\delta \ddot{x}$, $\delta \ddot{y}$, $\delta \ddot{z}$ (with unvaried values of $x$, $y$, $z$, and $\dot{x}$, $\dot{y}$, $\dot{z}$) are simultaneously possible at a given instant, equal or proportional values with the same signs must be possible for $\delta x$, $\delta y$, $\delta z$ immediately after the instant considered, and must satisfy formula (\Go{g2-e-1-1}{1}), and therefore (\Go{g2-e-1-6}{6}), in connection with the values of $\ddot{x}$, $\ddot{y}$, $\ddot{z}$, $X$, $Y$, $Z$ immediately
after that instant. The values of $\ddot{x}$, $\ddot{y}$, $\ddot{z}$, thus determined, are of course the very quantities which we wish to obtain, since the acceleration of a point at a given instant does not denote anything different from its acceleration immediately after that instant.

For an example of a somewhat different class of cases, we may suppose that in a system, otherwise free, $\dot{x}$ cannot have a negative value. Such a condition does not seem to affect the possible values of $\delta x$, as naturally interpreted in a dynamical problem. Yet, if we should regard the value of $\delta x$ in (\Go{g2-e-1-7}{7}) as arbitrary, we should obtain
\[\ddot{x} = \frac{X}{m},\]
which might be erroneous. But if we regard $\delta x$ as expressing a velocity of which the system, if at rest, would be capable (which is not a natural signification of the expression), we should have $\delta x \geqq 0$, which, with (\Go{g2-e-1-7}{7}), gives
\[\ddot{x} \geqq \frac{X}{m}.\]
This is not incorrect, but it leaves the acceleration undetermined. If we should regard $\delta x$ as denoting such a variation of the velocity as is possible for the system when it has its given velocity (this also is not a natural signification of the expression), formula (\Go{g2-e-1-7}{7}) would give the correct value of $\ddot{x}$ except when $\dot{x} = 0$. In this case (which cannot be regarded as exceptional in a problem of this kind), we should have $\delta x \geqq 0$, which will leave $\ddot{x}$ undetermined, as before.

The application of formula (\Go{g2-e-1-6}{6}), in problems of this kind, presents no difficulty. From the condition
\[\dot{x} \geqq 0,\]
\begin{flalign*}&\text{we obtain, first,}&& \text{if}\quad \dot{x} = 0,\quad \ddot{x} \geqq 0, && \\ &\text{then,}&& \text{if}\quad \dot{x} = 0\quad \text{and}\quad \ddot{x} = 0,\quad \delta \ddot{x} \geqq 0, &&\end{flalign*}
which is the only limitation on the value of $\delta \ddot{x}$. With this condition, we deduce from (\Go{g2-e-1-6}{6}) that either
\[\dot{x} = 0,\quad \ddot{x} = 0,\quad\text{and}\quad \ddot{x} \geqq \frac{X}{m};\]
\begin{flalign*}&\text{or}&& \ddot{x} = \frac{X}{m}. &&\end{flalign*}
\Pg{g2-5}{5}That is, if $\dot{x} = 0$, $\ddot{x}$ has the greater of the values $\frac{X}{m}$ and 0; otherwise, $\ddot{x} = \frac{X}{m}$.

In cases of this kind also, in which the function which cannot exceed a certain value involves the velocities (with or without the coordinates), one may easily convince himself that formula (\Go{g2-e-1-6}{6}) is always valid, and always sufficient to determine the accelerations with the aid of the conditions afforded by the constraints of the system.

But instead of examining such cases in detail, we shall proceed to consider the subject from a more general point of view.

\SubsH{g2-1-s1}{\textit{Comparison of the New Formula with the Statical Principle of Virtual Velocities.---Case of Discontinuous Changes of Velocity.}}

Formula (\Go{g2-e-1-1}{1}) has so far served as a point of departure. The general validity of this, the received form of the indeterminate equation of motion, being assumed, it has been shown that formula (\Go{g2-e-1-6}{6}) will be valid and sufficient, even in cases in which both (\Go{g2-e-1-1}{1}) and (\Go{g2-e-1-7}{7}) fail. We now proceed to show that the statical principle of \textit{virtual velocities}, when its real signification is carefully considered, leads directly to formula (\Go{g2-e-1-6}{6}), or to an analogous formula for the determination of the discontinuous changes of velocity, when such occur. This will be the case even if we start with the usual analytical expression of the principle
\[\textstyle \sum \displaystyle (X \delta x + Y \delta y + Z \delta z) \leqq 0, \tag*{\EqT{g2-e-1-8}(8)}\]
to which, at first sight, formula (\Go{g2-e-1-6}{6}) appears less closely related than (\Go{g2-e-1-7}{7}). For the variations of the coordinates in this formula must be regarded as relating to differences between the configuration which the system has at a certain time, and which it will continue to have in case of equilibrium, and some other configuration which the system might be supposed to have at some subsequent time. These temporal relations are not indicated explicitly in the notation, and should not be, since the statical problem does not involve the time in any quantitative manner. But in a dynamical problem, in which we take account of the time, it is hardly natural to use $\delta x$, $\delta y$, $\delta z$ in the same sense. In any problem in which $x$, $y$, $z$ are regarded as functions of the time, $\delta x$, $\delta y$, $\delta z$ are naturally understood to relate to differences between the configuration which the system has at a certain time, and some other configuration which it might (conceivably) have had at that time \textit{instead of} that which it actually had.

Now when we suppose a point to have a certain position, specified by $x$, $y$, $z$, at a certain time, its position at that time is no longer a subject of hypothesis or of question. It is its future positions which
\Pg{g2-6}{6}form the subject of inquiry. Its position in the immediate future is naturally specified by
\[x + \dot{x}dt + \tfrac{1}{2} \ddot{x}dt^2 + \text{etc.},\quad y + \dot{y}dt + \tfrac{1}{2} \ddot{y}dt^2 + \text{etc.},\quad z + \dot{z}dt + \tfrac{1}{2} \ddot{z}dt^2 + \text{etc.},\]
and we may regard the variations of these expressions as corresponding to the $\delta x$, $\delta y$, $\delta z$ of the statical problem. It is evidently sufficient to take account of the first term of these expressions of which the variation is not zero. Now, $x$, $y$, $z$, as has already been said, are to be regarded as constant. With respect to the terms containing $\dot{x}$, $\dot{y}$, $\dot{z}$, two cases are to be distinguished, according as there is, or is not, a finite change of velocity at the instant considered.

Let us first consider the most important case, in which there is no discontinuous change of velocity. In this case, $\dot{x}$, $\dot{y}$, $\dot{z}$ are not to be regarded as variable (by $\delta$), and the variations of the above expressions are represented by
\[\tfrac{1}{2}\delta \ddot{x}dt^2,\quad \tfrac{1}{2}\delta \ddot{y}dt^2,\quad \tfrac{1}{2}\delta \ddot{z}dt^2,\]
which are, therefore, to be substituted for $\delta x$, $\delta y$, $\delta z$ in the general formula of equilibrium (\Go{g2-e-1-8}{8}) to adapt it to the conditions of a dynamical problem. By this substitution (in which the common factor $\tfrac{1}{2}dt^2$ may of course be omitted), and the addition of the terms expressing the reaction against acceleration, we obtain formula (\Go{g2-e-1-6}{6}).

But if the circumstances are such that there is (or may be) a discontinuity in the values of $\dot{x}$, $\dot{y}$, $\dot{z}$ at the instant considered, it is necessary to distinguish the values of these expressions before and after the abrupt change. For this purpose, we may apply $\dot{x}$, $\dot{y}$, $\dot{z}$ to the original values, and denote the changed values by $\dot{x} + \Delta \dot{x}$, $\dot{y} + \Delta \dot{y}$, $\dot{z} + \Delta \dot{z}$. The value of $x$ at a time very shortly subsequent to the instant considered, will be expressed by $x + (\dot{x} + \Delta \dot{x})dt + \text{etc.}$, in which we may regard $\Delta \dot{x}$ as subject to the variation denoted by $\delta$. The variation of the expression is therefore $\delta \Delta \dot{x}dt$. Instead of $-m \ddot{x}$, which expresses the reaction against acceleration, we need in the present case $-m \Delta \dot{x}$ to express the reaction against the abrupt change of velocity. A reaction against such a change of velocity is, of course, to be regarded as infinite in intensity in comparison with reactions due to acceleration, and ordinary forces (such as cause acceleration) may be neglected in comparison. If, however, we conceive of the system as acted on by impulsive forces (i.e., such as have no finite duration, but are capable of producing finite changes of velocity, and are measured numerically by the discontinuities of velocity which they produce in the unit of mass), these forces should be combined with the reactions due to the discontinuities of velocity in the general formula which determines these discontinuities. If the impulsive forces are specified by $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$, the formula will be
\[[(\mathrm{X} - m\Delta \dot{x})\delta \Delta \dot{x} + (\mathrm{Y} - m\Delta \dot{y})\delta \Delta \dot{y} + (\mathrm{Z} - m\Delta \dot{z})\delta \Delta \dot{z})] \leqq 0. \tag*{\EqT{g2-e-1-9}(9)}\]

\Pg{g2-7}{7}The reader will remark the strict analogy between this formula and (\Go{g2-e-1-6}{6}), which would perhaps be more clearly exhibited if we should write $\frac{d\dot{x}}{dt}$, $\frac{d\dot{y}}{dt}$, $\frac{d\dot{z}}{dt}$ for $\ddot{x}$, $\ddot{y}$, $\ddot{z}$ in that formula.

But these formulæ may be established in a much more direct manner. For the formula (\Go{g2-e-1-8}{8}), although for many purposes the most convenient expression of the principle of virtual velocities, is by no means the most convenient for our present purpose. As the usual name of the principle implies, it holds true of velocities as well as of displacements, and is perhaps more simple and more evident when thus applied.\footnote{Even in Statics, the principle of virtual \textit{velocities}, as distinguished from that of virtual \textit{displacements}, has a certain advantage in respect of its evidence. The demonstration of the principle in the first section of the \textit{Mécanique Analytique}, if velocities had been considered instead of displacements, would not have been exposed to an objection, which has been expressed by M. Bertrand in the following words: ``On a objecté, avec raison, à cette assertion de Lagrange l'example d'un point pesant en équilibre au sommet le plus élevé d'une courbe; il est évident qu'un déplacement infiniment petit le ferait descendre, et, pourtant, ce déplacement ne se produit pas.'' (\textit{Mécanique Analytique}, troisème édition, tome 1, page~22, note de M. Bertrand.) The value of $z$ (the height of the point above a horizontal plane) can certainly be diminished by a displacement of the point, but the value of $\dot{z}$ is not affected by any velocity given to the point.\par The real difficulty in the consideration of displacements is that they are only possible at a time subsequent to that in which the system has the configuration to which the question of equilibrium relates. We may make the interval of time infinitely short, but it will always be difficult, in the establishing of fundamental principles, to treat a conception of this kind (relating to what is possible after an infinitesimal interval of time) with the same rigor as the idea of velocities or accelerations, which, in the cases to which (\Go{g2-e-1-9}{9}) and (\Go{g2-e-1-6}{6}) respectively relate, we may regard as communicated immediately to the system.}

If we wish to apply the principle, thus understood, to a moving system so as to determine whether certain changes of velocity specified by $\Delta \dot{x}$, $\Delta \dot{y}$, $\Delta \dot{z}$ are those which the system will really receive at a given instant, the velocities to be multiplied into the forces and reactions in the most simple application of the principle are manifestly such as may be imagined to be compounded with the assumed velocities, and are therefore properly specified by $\delta \Delta \dot{x}$, $\delta \Delta \dot{y}$, $\delta \Delta \dot{z}.$ The formula (\Go{g2-e-1-9}{9}) may therefore be regarded as the most direct application of the principle of virtual velocities to discontinuous changes of velocity in a moving system.

In the case of a system in which there are no discontinuous changes of velocity, but which is subject to forces tending to produce accelerations, when we wish to determine whether certain accelerations, specified by $\ddot{x}$, $\ddot{y}$, $\ddot{z},$ are such as the system will really receive, it is evidently necessary to consider whether any possible variation of these accelerations is favored more than it is opposed by the forces
\Pg{g2-8}{8}and reactions of the system. The formula (\Go{g2-e-1-6}{6}) expresses a criterion of this kind in the most simple and direct manner. If we regard a force as a tendency to increase a quantity expressed by $\ddot{x}$, the product of the force by $\delta \ddot{x}$ is the natural measure of the extent to which this tendency is satisfied by an arbitrary variation of the accelerations. The principle expressed by the formula may not be very accurately designated by the words \textit{virtual velocities}, but it certainly does not differ from the principle of virtual velocities (in the stricter sense of the term), more than this differs from that of
virtual displacements,---a difference so slight that the distinction of the names is rarely insisted upon, and that it is often very difficult to tell which form of the principle is especially intended, even when the principle is enunciated or discussed somewhat at length.

But, although the formulæ (\Go{g2-e-1-6}{6}) and (\Go{g2-e-1-9}{9}) differ so little from the ordinary formulæ, they not only have a marked advantage in respect of precision and accuracy, but also may be more satisfactory to the mind, in that the changes considered (to which $\delta$ relates), are not so violently opposed to all the possibilities of the case as are those which are represented by the variations of the coordinates.\footnote{It may have seemed to some readers of the \textit{Mécanique Analytique}---a work of which the unity of method is one of the most striking characteristics, and that to which its universally recognized artistic merit is in great measure due---that the treatment of dynamical problems in that work is not entirely analogous to the treatment of statical problems. The statical question, whether a system will remain in equilibrium in a given configuration, is determined by Lagrange by considering all possible motions of the system and inquiring whether there is any reason why the system should take any one of them. A similar method in dynamics would be based upon a comparison of a proposed motion with all other motions of which the system is capable without violating its kinematical conditions. Instead of this, Lagrange virtually reduces the dynamical problem to a statical one, and considers, not the possible variations of the proposed motion, but the motions which would be possible if the system were at rest. This reduction of a given problem to a simpler one, which has already been solved, is a method which has its advantages, but it is not the characteristic method of the \textit{Mécanique Analytique}. That which most distinguishes the plan of this treatise from the usual type is the direct application of the general principle to each particular case.\par The point is perhaps of small moment, and may be differently regarded by others, but it is mentioned here because it was a feeling of this kind (whether justified or not) and the desire to express the formula of motion by means of a maximum or minimum condition, in which the conditions under which the maximum or minimum subsists should be such as the problem naturally affords (Gauss's principle of \textit{least constraint} being at the time unknown to the present writer, and the conditions under which the minimum subsists in the principle of \textit{least action} being such that that is hardly satisfactory as a fundamental principle), which led to the formulæ proposed in this paper.} Moreover, as we shall see, they naturally lead to various important laws of motion.

\SubsH{g2-1-s2}{\textit{Transformation of the New Formula.}}

Let us now consider some of the transformations of which our general formula (\Go{g2-e-1-6}{6}) is capable. If we separate the terms containing
\Pg{g2-9}{9}the masses of the particles from those which contain the forces, we have
\[\textstyle \sum \displaystyle (X \delta \ddot{x} + Y\delta \ddot{y} + Z \delta \ddot{z}) - \textstyle \sum \displaystyle [\tfrac{1}{2} m\delta (\ddot{x}^2 + \ddot{y}^2 + \ddot{z}^2)] \leqq 0, \tag*{\EqT{g2-e-1-10}(10)}\]
or, if we write $u$ for the acceleration of a particle,
\[\textstyle \sum \displaystyle (X \delta \ddot{x} + Y\delta \ddot{y} + Z \delta \ddot{z}) - \delta \textstyle \sum \displaystyle (\tfrac{1}{2} mu^2) \leqq 0. \tag*{\EqT{g2-e-1-11}(11)}\]

If, instead of terms of the form $X\delta x$, or in addition to such terms, equation (\Go{g2-e-1-1}{1}) had contained terms of the form $P \delta p$, in which $p$ denotes any quantity determined by the configuration of the system, it is evident that these would give terms of the form $P\delta \ddot{p}$ in (\Go{g2-e-1-6}{6}), (\Go{g2-e-1-10}{10}) and (\Go{g2-e-1-11}{11}). For the considerations which justified the substitution of $\delta \ddot{x}$, $\delta \ddot{y}$, $\delta \ddot{z}$ for $\delta x$, $\delta y$, $\delta z$ in the usual formula were in no respect dependent upon the fact that $x$, $y$, $z$ denote rectangular coordinates, but would apply equally to any other quantities which are determined by the configuration of the system.

Hence, if the moments of all the forces of the system are represented by the sum
\[\mathfrak{S}(Pdp),\]
the general formula of motion may be written
\[\mathfrak{S}(P\delta \ddot{p}) - \delta \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2) \leqq 0 \tag*{\EqT{g2-e-1-12}(12)}\]

If the forces admit of a force-function $V$, we have
\[\delta \ddot{V} - \delta \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2) \leqq 0,\]
\begin{flalign*}&\text{or}&& \delta [\ddot{V} - \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2)] \leqq 0. &&\tag*{\EqT{g2-e-1-13}(13)}\end{flalign*}

But if the forces are determined in any way whatever by the configuration and velocities of the system, with or without the time, $X$, $Y$, $Z$ and $P$ will be unaffected by the variation denoted by $\delta$, and we may write the formula of motion in the form
\[\delta \textstyle \sum \displaystyle (X\ddot{x} + Y\ddot{y} + Z\ddot{z} - \tfrac{1}{2}mu^2) \leqq 0, \tag*{\EqT{g2-e-1-14}(14)}\]
\begin{flalign*}&\text{or}&& \delta [\mathfrak{S}(P\ddot{p}) - \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2)] \leqq 0. &&\tag*{\EqT{g2-e-1-15}(15)}\end{flalign*}

If the forces are determined by the configuration alone, or the configuration and the time, $\delta \dot{X} = 0$, $\delta\dot{Y} = 0$, $\delta \dot{Z} = 0$, $\delta \dot{P} = 0$, and the
general formula may be written
\[\delta \left [ \frac{d}{dt} \textstyle \sum \displaystyle (X\dot{x} + Y\dot{y} + Z\dot{z}) - \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2) \right ] \quad \leqq 0, \tag*{\EqT{g2-e-1-16}(16)}\]
\begin{flalign*}&\text{or}&& \delta \left [ \frac{d}{dt} \mathfrak{S}(P\dot{p}) - \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2) \right ] \quad \leqq 0. &&\tag*{\EqT{g2-e-1-17}(17)}\end{flalign*}

The quantity affected by $\delta$ in any one of the last five formulæ has not only a maximum value, but absolutely the greatest value consistent with the constraints of the system. This may be shown in reference to (\Go{g2-e-1-15}{15}) by giving to $\ddot{p}$, $\ddot{x}$, $\ddot{y}$, $\ddot{z}$, contained explicitly or implicitly in the expression affected by $\delta$, any possible finite
\Pg{g2-10}{10}increments $\ddot{p}'$, $\ddot{x}'$, $\ddot{y}'. \ddot{z}'$, and subtracting the original value of the expression from the value thus modified. Now,
\[\begin{aligned} \mathfrak{S}[P (\ddot{p} + \ddot{p}')] & - \textstyle \sum \displaystyle [\tfrac{1}{2}m\{(\ddot{x} + \ddot{x}')^2 + (\ddot{y} + \ddot{y}')^2 + (\ddot{z} + \ddot{z}')^2\}] \\ & -\mathfrak{S}(P\ddot{p}) + \textstyle \sum \displaystyle [\tfrac{1}{2}m(\ddot{x}^2 + \ddot{y}^2 + \ddot{z}^2)] \\ & = \mathfrak{S}(P\ddot{p}') - \textstyle \sum \displaystyle [m (\ddot{x}\ddot{x}' + \ddot{y}\ddot{y}' + \ddot{z}\ddot{z}')] - \textstyle \sum \displaystyle [\tfrac{1}{2}m (\ddot{x}'^2 + \ddot{y}'^2 + \ddot{z}'^2)]. \end{aligned}\]
But since $\ddot{p}'$, $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}'$ are proportional to and of the same sign with possible values of $\delta\ddot{p}$, $\delta\ddot{x}$, $\delta\ddot{y}$, $\delta\ddot{z}$, we have, by the general formula of motion,
\[\mathfrak{S}(P\ddot{p}') - \textstyle \sum \displaystyle [m(\ddot{x}\ddot{x}' + \ddot{y}\ddot{y}' + \ddot{z}\ddot{z}')] \leqq 0.\]
The second member of the preceding equation is therefore negative. The first member is therefore negative, which proves the proposition with respect to (\Go{g2-e-1-15}{15}). The demonstration is precisely the same with respect to (\Go{g2-e-1-13}{13}) and (\Go{g2-e-1-14}{14}), which may be regarded as particular cases of (\Go{g2-e-1-15}{15}).

To show the same with regard to (\Go{g2-e-1-16}{16}) and (\Go{g2-e-1-17}{17}), we have only to observe that the quantities affected by $\delta$ in these formulæ differ from those affected by the same symbol in (\Go{g2-e-1-14}{14}) and (\Go{g2-e-1-15}{15}) only by the terms
\[\textstyle \sum \displaystyle (\dot{X}\dot{x} + \dot{Y}\dot{y} + \dot{Z}\dot{z})\quad\text{and}\quad \mathfrak{S}(\dot{P}\dot{p}),\]
which will not be affected by any change in the accelerations of the system.

When the forces are determined by the configuration (with or without the time), the principle may be enunciated as follows: The accelerations in the system are always such that the acceleration of the rate of work done by the forces diminished by one-half the sum of the products of the masses of the particles by the squares of their accelerations has the greatest possible value.

The formula (\Go{g2-e-1-17}{17}), although in appearance less simple than (\Go{g2-e-1-15}{15}), not only is more easily enunciated in words, but has the advantage that the quantity $\frac{d}{dt}\mathfrak{S}(P\dot{p})$ is entirely determined by the system with its forces and motions, which is not the case with $\mathfrak{S}(P\ddot{p})$. The value of the latter expression depends upon the manner in which we choose to represent the forces. For example, if a material point is revolving in a circle under the influence of a central force, we may write either $X\ddot{x} + Y\ddot{y} + Z\ddot{z}$ or $R\ddot{r}$ for $P\ddot{p}$, $R$ and $r$ denoting respectively the force and radius vector. Now $X\ddot{x} + Y\ddot{y} + Z\ddot{z}$ is manifestly unequal to $R\ddot{r}$. But $X\dot{x} + Y\dot{y} + Z\dot{z}$ is equal to $R\dot{r}$, and $\frac{d}{dt}(X\dot{x} + Y\dot{y} + Z\dot{z})$ is equal to $\frac{d}{dt}(R\dot{r})$.

It may not be without interest to see what shape our general formulæ will take in one of the most important cases of forces dependent upon the velocities. If a body which can be treated as a point is moving in a medium which presents a resistance expressed by
\Pg{g2-11}{11}any function of the velocity, the terms due to that resistance in the general formula of motion may be expressed in the form
\[\delta \left[ \phi (v) \frac{\dot{x}}{v}\ddot{x} + \phi (v) \frac{\dot{y}}{v}\ddot{y} + \phi (v) \frac{\dot{z}}{v}\ddot{z} \right],\]
where $v$ denotes the velocity and $\phi (v)$ the resistance. But
\[\frac{\dot{x}\ddot{x}}{v} + \frac{\dot{y}\ddot{y}}{v} + \frac{\dot{z}\ddot{z}}{v} = \frac{dv}{dt} = \dot{v}.\]
The terms due to the resistance reduce, therefore, to
\[\delta [\phi (v)\dot{v}],\]
\begin{flalign*}&\text{or,}&& \delta \frac{d}{dt} f(v), &&\end{flalign*}
where $f$ denotes the primitive of the function denoted by $\phi$.

\textit{Discontinuous Changes of Velocity.}---Formula (\Go{g2-e-1-9}{9}), which relates to discontinuous changes of velocity, is capable of similar transformations.
\begin{flalign*}&\text{If we set}&& w^2 = \Delta \dot{x}^2 + \Delta \dot{y}^2 + \Delta \dot{z}^2, &&\end{flalign*}
the formula reduces to
\[\delta \textstyle \sum \displaystyle (\mathrm{X}\Delta \dot{x} + \mathrm{Y}\Delta \dot{y} + \mathrm{Z}\Delta \dot{z} - \tfrac{1}{2}mw^2) \leqq 0, \tag*{\EqT{g2-e-1-18}(18)}\]
where $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ are to be regarded as constant. If $\mathfrak{S}(\text{P}dp)$ represents the sum of the moments of the impulsive forces, and we regard $\text{P}$ as constant, we have
\[\delta [\mathfrak{S}(\text{P}\Delta \dot{p}) - \textstyle \sum \displaystyle (\tfrac{1}{2}mw^2)] \leqq 0. \tag*{\EqT{g2-e-1-19}(19)}\]
The expressions affected by $\delta$ in these formulæ have a greater value than they would receive from any other changes of velocity consistent with the constraints of the system.

\SubsH{g2-1-s3}{\textit{Deduction of other Properties of Motion.}}

The principles which have been established furnish a convenient point of departure for the demonstration of various properties of motion relating to \textit{maxima} and \textit{minima}. We may obtain several such properties by considering how the accelerations of a system, at a given instant, will be modified by changes of the forces or of the constraints to which the system is subject. Let us suppose that the forces $X$, $Y$, $Z$ of a system receive the increments $X'$, $Y'$, $Z'$, in consequence of which, and of certain additional constraints, which do not produce any discontinuity in the velocities, the components of acceleration $\ddot{x}$, $\ddot{y}$, $\ddot{z}$ receive the increments $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}'$. The expression
\[\begin{aligned} \textstyle \sum \displaystyle [(X + X') (\ddot{x} + \ddot{x}') & + (Y + Y') (\ddot{y} + \ddot{y}') + (Z + Z') (\ddot{z} + \ddot{z}') \\ & -\tfrac{1}{2}m \{(\ddot{x} + \ddot{x}')^2 + (\ddot{y} + \ddot{y}')^2 + (\ddot{z} + \ddot{z}')^2\}] \end{aligned} \tag*{\EqT{g2-e-1-20}(20)}\]
will be the greatest possible for any values of $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}'$ consistent with the constraints. But this expression may be divided into three parts,
\[\textstyle \sum \displaystyle [(X + X') \ddot{x} + (Y + Y') \ddot{y} + (Z + Z') \ddot{z} - \tfrac{1}{2}m (\ddot{x}^2 + \ddot{y}^2 + \ddot{z}^2)], \tag*{\EqT{g2-e-1-21}(21)}\]
\[\textstyle \sum \displaystyle [X\ddot{x}' + Y\ddot{y}' + Z\ddot{z}' - m (\ddot{x}\ddot{x}' + \ddot{y}\ddot{y}' + \ddot{z}\ddot{z}')], \tag*{\EqT{g2-e-1-22}(22)}\]
\begin{flalign*}&\text{and}&& \textstyle \sum \displaystyle [X'\ddot{x}' + Y'\ddot{y}' + Z'\ddot{z}' - \tfrac{1}{2}m (\ddot{x}^{'2} + \ddot{y}^{'2} + \ddot{z}^{'2})]. &&\tag*{\EqT{g2-e-1-23}(23)}\end{flalign*}

\Pg{g2-12}{12}The first part is evidently constant with reference to variations of $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}'$, and may, therefore, be neglected. With respect to the second part we observe that by the general formula of the motion we have
\[\textstyle \sum \displaystyle [X\delta\ddot{x} + Y\delta\ddot{y} + Z\delta\ddot{z} - m (\ddot{x}\delta\ddot{x} + \ddot{y}\delta\ddot{y} + \ddot{z}\delta\ddot{z})] = 0\]
for all values of $\delta \ddot{x}$, $\delta\ddot{y}$, $\delta \ddot{z}$ which are possible and reversible before the addition of the new constraints. But values proportional to $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}'$, and of the same sign, are evidently consistent with the original constraints, and when the components of acceleration are altered to $\ddot{x} + \ddot{x}'$, $\ddot{y} + \ddot{y}'$, $\ddot{z} + \ddot{z}'$, variations of these quantities proportional to and of the same sign as $-\ddot{x}'$, $-\ddot{y}'$, $-\ddot{z}'$ are evidently consistent with the original constraints. Now if these latter variations were not possible before the accelerations were modified by the addition of the new forces and constraints, it must be that some constraint was then operative which afterwards ceased to be so. The expression (\Go{g2-e-1-22}{22}) will, therefore, be equal to zero, provided only that all the constraints which were operative before the addition of the new forces and constraints, remain operative afterwards.\footnote{As an illustration of the significance of this limitation, we may consider the condition afforded by the impenetrability of two bodies in contact. Let us suppose that if subject only to the original forces and constraints they would continue in contact, but that, under the influence of the additional forces and constraints, the contact will cease. The impenetrability of the bodies then ceases to be operative as a constraint. Such cases form an exception to the principle which is to be established. But there are no exceptions when all the original constraints are expressed by \textit{equations}.} With this limitation, therefore, the expression (\Go{g2-e-1-23}{23}) must have the greatest value consistent with the constraints. This principle may be expressed without reference to rectangular coordinates. If we write $u'$ for the relative acceleration due to the additional forces and constraints, we have
\[u^{'2} = \ddot{x}^{'2} + \ddot{y}^{'2} + \ddot{z}^{'2},\]
and expression (\Go{g2-e-1-23}{23}) reduces to
\[\textstyle \sum \displaystyle (X' \ddot{x}' + Y' \ddot{y}' + Z' \ddot{z}' - \tfrac{1}{2}mu^{'2}). \tag*{\EqT{g2-e-1-24}(24)}\]

If the sum of the moments of the additional forces which are considered is represented by $\mathfrak{S}(Qdq)$ (the $q$ representing quantities determined by the configuration of the system), we have
\[\textstyle \sum \displaystyle (X' \dot{x} + Y' \dot{y} + Z' \dot{z}) = \mathfrak{S}(Q\dot{q}).\]
We may distinguish the values of $\frac{d^2q}{dt^2}$ immediately before and immediately after the application of the additional forces and constraints by the expressions $\ddot{q}$ and $\ddot{q} + \ddot{q}'$. With this understanding, we have, by differentiation of the preceding equation,
\[\begin{array}{@{}L@{}}\textstyle \sum \displaystyle [\dot{X}' \dot{x} + \dot{Y}' \dot{y} + \dot{Z}' \dot{z} + X' (\ddot{x} + \ddot{x}') + Y (\ddot{y} + \ddot{y}') + Z' (\ddot{z} + \ddot{z}')] \\\noalign{\vskip 5pt} = \mathfrak{S}[\dot{Q}\dot{q} + Q(\ddot{q} + \ddot{q}')]\end{array}\]
;
\Pg{g2-13}{13}whence it appears that $\textstyle \sum \displaystyle (X' \ddot{x}' + Y' \ddot{y}' + Z' \ddot{z}')$ differs from $\mathfrak{S}(Q\ddot{q}')$ only by quantities which are independent of the relative acceleration due to the additional forces and constraints. It follows that these relative accelerations are such as to make
\[\mathfrak{S}(Q\ddot{q}') - \textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2}) \tag*{\EqT{g2-e-1-25}(25)}\]
a maximum.

It will be observed that the condition which determines these relative accelerations is of precisely the same form as that which determines absolute accelerations.

An important case is that in which new constraints are added but no new forces. The relative accelerations are determined in this case by the condition that $\textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2})$ is a minimum. In any case of motion, in which finite forces do not act at points, lines or surfaces, we may first calculate the accelerations which would be produced if there were no constraints, and then determine the relative accelerations due to the constraints by the condition that $\textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2})$ is a minimum. This is Gauss's principle of \textit{least constraint}.\footnote{This principle may be derived very directly from the general formula (\Go{g2-e-1-6}{6}), or \textit{vice versa}, for $\textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2})$ may be put in the form \[\textstyle \sum \displaystyle \left[ \tfrac{1}{2}m \left \{ \left( \ddot{x} - \frac{X}{m} \right)^2 + \left( \ddot{y} - \frac{Y}{m} \right)^2 + \left( \ddot{z} - \frac{Z}{m} \right)^2 \right \} \quad \right],\] the variation of which, with the sign changed, is identical with the first member of (\Go{g2-e-1-6}{6}).}

Again, in any case of motion, we may suppose $u$ to denote the acceleration which would be produced by the constraints alone, and $u'$ the relative acceleration produced by the forces; we then have
\[\textstyle \sum \displaystyle [m (\ddot{x} \ddot{x}' + \ddot{y} \ddot{y}' + \ddot{z} \ddot{z}')] = 0,\]
whence, if we write $u''$ for the resultant or actual acceleration,
\[\textstyle \sum \displaystyle (\tfrac{1}{2}mu^2) + \textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2}) = \textstyle \sum \displaystyle (\tfrac{1}{2}mu^{''2}).\]
Moreover, differentiating (\Go{g2-e-1-25}{25}), we obtain
\[\mathfrak{S}(Q\delta \ddot{q}') - \textstyle \sum \displaystyle [m (\ddot{x}'\,\delta\ddot{x}' + \ddot{y}'\, \delta\ddot{y}' + \ddot{z}'\, \delta\ddot{z}')] = 0,\]
whence, since $\delta \ddot{q}'$, $\delta \ddot{x}'$, $\delta \ddot{y}'$, $\delta \ddot{z}'$ may have values proportional to $\ddot{q}'$, $\ddot{x}'$, $\ddot{y}'$, $\ddot{z}',$
\[\mathfrak{S}(Q\ddot{q}') = 2 \textstyle \sum \displaystyle (\tfrac{1}{2}mu^{'2}).\]
These relations are similar to those which exist with respect to \textit{vis viva} and impulsive forces.

\SubsH{g2-1-s4}{\textit{Particular Equations of Motion.}}

From the general formula (\Go{g2-e-1-12}{12}), we may easily obtain particular equations which will express the laws of motion in a very general form.

Let $d\omega_{1}$, $d\omega_{2},$ etc. be infinitesimals (not necessarily complete differentials) the values of which are independent, and by means
\Pg{g2-14}{14}of which we can perfectly define any infinitesimal change in the configuration of the system; and let
\[\dot{\omega}_{1} = \frac{d\omega_{1}}{dt},\quad \dot{\omega}_{2} = \frac{d\omega_{2}}{dt}\,\,\text{etc.,}\]
where $d\omega_{1}$, $d\omega_{2}$ are to be determined by the change in the configuration in the interval of time $dt$; and let
\[\ddot{\omega}_{1} = \frac{d\dot{\omega}_{1}}{dt},\quad \ddot{\omega}_{2} = \frac{d\dot{\omega}_{2}}{dt}\,\,\text{etc.}\]
\begin{flalign*}&\text{Also let}&& U = \textstyle \sum \displaystyle (\tfrac{1}{2}mu^2). &&\end{flalign*}

It is evident that $U$ can be expressed in terms of $\dot{\omega}_{1}$, $\dot{\omega}_{2}$, etc., $\ddot{\omega}_{1}$, $\ddot{\omega}_{2}$, etc., and the quantities which express the configuration of the system, and that (since $\delta$ is used to denote a variation which does not affect the configuration or the velocities),
\[\delta U = \frac{dU}{d\ddot{\omega}_{1}}\delta \ddot{\omega}_{1} + \frac{dU}{d\ddot{\omega}_{2}}\delta \ddot{\omega}_{2} + \text{etc.}\]
Moreover, since the quantities $p$ in the general formula are entirely determined by the configuration of the system
\[\dot{p} = \frac{dp}{d{\omega}_{1}} \dot{\omega}_{1} + \frac{dp}{d\omega_{2}} \dot{\omega}_{2} + \text{etc.,}\]
where $\frac{dp}{d\omega_{1}}$ denotes the ratio of simultaneous values of $dp$ and $d\omega_{1}$, when $d\omega_{2}$, etc. are equal to zero, and $\frac{dp}{d\omega_{2}}$, etc. are to be interpreted on the same principle. Multiplying by $P$, and taking the sum with respect to the several forces, we have
\[\mathfrak{S}(P\dot{p}) = \Omega_{1}\dot{\omega}_{1} + \Omega_{2}\dot{\omega}_{2} + \text{etc.,}\]
\begin{flalign*}&\text{where}&& \Omega_{1} = \mathfrak{S}\left( P \frac{dp}{d\omega_{1}} \right),\quad \Omega_{2} = \mathfrak{S}\left( P \frac{dp}{d\omega_{2}} \right),\quad \text{etc.} &&\end{flalign*}

If we differentiate with respect to $t$, and take the variation denoted by $\delta$, we obtain
\[\mathfrak{S}(P\delta \ddot{p}) = \Omega_{1}\delta \ddot{\omega}_{1} + \Omega_{2}\delta \ddot{\omega}_{2} + \text{etc.}\]
The general formula (\Go{g2-e-1-12}{12}) is thus reduced to the form
\[\left( \Omega_{1} - \frac{dU}{d\ddot{\omega}_{1}} \right) \delta \ddot{\omega}_{1} + \left( \Omega_{2} - \frac{dU}{d\ddot{\omega}_{2}} \right) \delta \ddot{\omega}_{2} + \text{etc.} \geqq 0. \tag*{\EqT{g2-e-1-26}(26)}\]
If the forces have a potential $V$, we may write
\[\left( \frac{dV}{d\omega_{1}} - \frac{dU}{d\ddot{\omega}_{1}} \right) \delta \ddot{\omega}_{1} + \left( \frac{dV}{d\omega_{2}} - \frac{dU}{d\ddot{\omega}_{2}} \right) \delta \ddot{\omega}_{2} + \text{etc.,} \tag*{\EqT{g2-e-1-27}(27)}\]
where $\frac{dV}{d\omega_{1}}$ denotes the ratio of $dV$ and $d\omega_{1}$ when $d\omega_{2}$, etc. have the value zero, and the analogous expressions are to be interpreted on the same principle.

\Pg{g2-15}{15}If the variations $\delta \omega_{1}$, $\delta \omega_{2}$, etc. are capable both of positive and of negative values, we must have
\[\frac{dU}{d\ddot{\omega}_{1}} = \Omega_{1},\quad \frac{dU}{d\ddot{\omega}_{2}} = \Omega_{2},\ \quad \text{etc.,} \tag*{\EqT{g2-e-1-28}(28)}\]
\begin{flalign*}&\text{or,}&& \frac{dU}{d\ddot{\omega}_{1}} = \frac{dV}{d\omega_{1}},\quad \frac{dU}{d\ddot{\omega}_{2}} = \frac{dV}{d\omega_{2}},\ \quad \text{etc.} &&\tag*{\EqT{g2-e-1-29}(29)}\end{flalign*}

To illustrate the use of these equations in a case in which $d\omega_{1}$, $d\omega_{2}$, etc. are not exact differentials, we may apply them to the problem of the rotation of a rigid body of which one point is fixed. If $d\omega_{1}$, $d\omega_{2}$, $d\omega_{3}$ denote infinitesimal rotations about the principal axes which pass through the fixed point, $\Omega_{1}$, $\Omega_{2}$, $\Omega_{3}$ will denote the moments of the impressed forces about these axes, and the value of $U$ will be given by the formula
\[\begin{aligned} 2U & = (a + b + c)(\dot{\omega}_{1}^2 + \dot{\omega}_{2}^2 + \dot{\omega}_{3}^2)^2 - (\dot{\omega}_{1}^2 + \dot{\omega}_{2}^2 + \dot{\omega}_{3}^2)(a\dot{\omega}_{1}^2 + b\dot{\omega}_{2}^2 + c\dot{\omega}_{3}^2) \\ & + 2(b - c) \dot{\omega}_{2} \dot{\omega}_{3} \ddot{\omega}_{1} + 2(c - a) \dot{\omega}_{3} \dot{\omega}_{1} \ddot{\omega}_{2} + 2(a - b) \dot{\omega}_{1} \dot{\omega}_{2} \ddot{\omega}_{3} \\ & + (b + c)\ddot{\omega}_{1}^2 + (c + a)\ddot{\omega}_{2}^2 + (a + b)\ddot{\omega}_{3}^2, \end{aligned}\]
where $a$, $b$, and $c$ are constants, $a + b$, $b + c$, $c + a$ being the \textit{moments of inertia} about the three axes. Hence,
\[\begin{array}{@{}LL@{}}\frac{dU}{d\ddot{\omega}_{1}} = (b - c)\dot{\omega}_{2} \dot{\omega}_{3} + (b + c)\ddot{\omega}_{1}, & \frac{dU}{d\ddot{\omega}_{2}} = (c - a)\dot{\omega}_{3} \dot{\omega}_{1} + (c + a)\ddot{\omega}_{2}, \\\noalign{\vskip 6pt} \multicolumn{2}{C}{\frac{dU}{d\ddot{\omega}_{3}} = (a - b)\dot{\omega}_{1} \dot{\omega}_{2} + (a + b)\ddot{\omega}_{3};}\end{array}\]
and the equations of motion are
\[\begin{aligned} \ddot{\omega}_{1} & = \frac{(c - b)\dot{\omega}_{2}\dot{\omega}_{3} + \Omega_{1}}{c + b}, \\ \ddot{\omega}_{2} & = \frac{(a - c)\dot{\omega}_{3}\dot{\omega}_{1} + \Omega_{2}}{a + c}, \\ \ddot{\omega}_{3} & = \frac{(b - a)\dot{\omega}_{1}\dot{\omega}_{2} + \Omega_{3}}{b + a}.\end{aligned}\]
\PaperH{g2-paper-2}{\Pg{g2-16}{16}II.}{ON THE FUNDAMENTAL FORMULA OF STATISTICAL MECHANICS, WITH APPLICATIONS TO ASTRONOMY AND THERMODYNAMICS.}{First printed in the \textit{Proceedings of the American Association for the Advancement of Science}, vol.~33, pp.~57, 58 (1884).\\[2pt] \textsc{(abstract.)}}

\textsc{Suppose} that we have a great number of systems which consist of material points and are identical in character, but different in configuration and velocities, and in which the forces are determined by the configuration alone. Let the number of systems in which the coordinates and velocities lie severally between the following limits, viz., between
\[\begin{array}{@{}LLL@{}}x_{1} & \text{and} & x_{1} + dx_{1}, \\\noalign{\vskip 2pt} y_{1} & \text{and} & y_{1} + dy_{1}, \\\noalign{\vskip 2pt} z_{1} & \text{and} & z_{1} + dz_{1}, \\\noalign{\vskip 2pt} x_{2} & \text{and} & x_{2} + dx_{2}, \\\noalign{\vskip 2pt} & \text{etc.,} & \\\noalign{\vskip 2pt} \dot{x}_{1} & \text{and} & \dot{x}_{1} + d\dot{x}_{1}, \\\noalign{\vskip 2pt} \dot{y}_{1} & \text{and} & \dot{y}_{1} + d\dot{y}_{1}, \\\noalign{\vskip 2pt} \dot{z}_{1} & \text{and} & \dot{z}_{1} + d\dot{z}_{1}, \\\noalign{\vskip 2pt} \dot{x}_{2} & \text{and} & \dot{x}_{2} + d\dot{x}_{2}, \\\noalign{\vskip 2pt} & \text{etc.,} & \end{array}\]
be denoted by
\[L\quad dx_{1}\quad dy_{1}\quad dz_{1}\quad dx_{2}\ \quad \text{etc.}\ d\dot{x}_{1}\quad d\dot{y}_{1}\quad d\dot{z}_{1}\quad d\dot{x}_{2}\ \quad \text{etc.}\]
The manner in which the quantity $L$ varies with the time is given by the equation
\[\frac{dL}{dt} = \textstyle -\sum \displaystyle \left[\frac{dL}{dx}\dot{x} + \frac{dL}{d\dot{x}} \ddot{x} \right],\]
where $t$, $x_{1}$, $y_{1}$, $z_{1}$, $x_{2}$, etc., $\dot{x}_{1}$, $\dot{y}_{1}$, $\dot{z}_{1}$, $\dot{x}_{2}$, etc., are the independent variables, and the summation relates to all the coordinates.

The object of the paper is to establish this proposition (which is not claimed as new, but which has hardly received the recognition which it deserves) and to show its applications to astronomy and thermodynamics.

\PaperH{g2-paper-3}{\Pg{g2-17}{17}III.}{ELEMENTS OF VECTOR ANALYSIS.}{Printed privately in New Haven: what stands here on pp.~\Go{g2-17}{17}--\Go{g2-50}{50} in 1881, the rest up to p.~\Go{g2-90}{90} in 1884.}

(The fundamental principles of the following analysis are such as are familiar under a slightly different form to students of quaternions. The manner in which the subject is developed is somewhat different from that followed in treatises on quaternions, since the object of the writer does not require any use of the conception of the quaternion, being simply to give a suitable notation for those relations between vectors, or between vectors and scalars, which seem most important, and which lend themselves most readily to analytical transformations, and to explain some of these transformations. As a precedent for such a departure from quaternionic usage, Clifford's \textit{Kinematic} may be cited. In this connection, the name of Grassmann may also be mentioned, to whose system the following method attaches itself in some respects more closely than to that of Hamilton.)

\SecH{g2-3-s1}{CHAPTER I.\\[3pt] \HSc{concerning the algebra of vectors.}}

\SubsH{g2-3-s2}{\textit{Fundamental Notions.}}

\Num{g2-3-n1}{1}{N}\textit{Definition.}---If anything has magnitude and direction, its magnitude and direction taken together constitute what is called a vector.

The numerical description of a vector requires three numbers, but nothing prevents us from using a single letter for its symbolical designation. An algebra or analytical method in which a single letter or other expression is used to specify a vector may be called a \textit{vector algebra} or \textit{vector analysis}.

\textit{Def.}---As distinguished from vectors the real (positive or negative) quantities of ordinary algebra are called \textit{scalars}.\footnote{The imaginaries of ordinary algebra may be called \textit{biscalars}, and that which corresponds to them in the theory of vectors, \textit{bivectors}. But we shall have no occasion to consider either of these. [But see the note on p.~\Go{g2-84}{84} of vol.~II.]}

As it is convenient that the form of the letter should indicate whether a vector or a scalar is denoted, we shall use the small Greek letters to denote vectors, and the small English letters to denote scalars. (The three letters, $i$, $j$, $k$, will make an exception, to be mentioned more particularly hereafter. Moreover, $\pi$ will be used in its usual scalar sense, to denote the ratio of the circumference of a circle to its diameter.)

\Num{g2-3-n2}{2}{N}\Pg{g2-18}{18}\textit{Def.}---Vectors are said to be \textit{equal} when they are the same both in direction and in magnitude. This equality is denoted by the ordinary sign, as $\alpha = \beta$. The reader will observe that this \textit{vector equation} is the equivalent of three scalar equations.

A vector is said to be equal to zero, when its magnitude is zero. Such vectors may be set equal to one another, irrespectively of any considerations relating to direction.

\Num{g2-3-n3}{3}{N}Perhaps the most simple example of a vector is afforded by a directed straight line, as the line drawn from $\text{A}$ to $\text{B}$. We may use the notation $\overline{\text{AB}}$ to denote this line as a vector, i.e., to denote its length and direction without regard to its position in other respects. The points $\text{A}$ and $\text{B}$ may be distinguished as the \textit{origin} and the \textit{terminus} of the vector. Since any magnitude may be represented by a length, any vector may be represented by a directed line; and it will often be convenient to use language relating to vectors, which refers to them as thus represented.

\SubsH{g2-3-s3}{\textit{Reversal of Direction, Scalar Multiplication and Division.}}

\Num{g2-3-n4}{4}{N}The negative sign ($-$) reverses the direction of a vector. (Sometimes the sign $+$ may be used to call attention to the fact that the vector has not the negative sign.)

\textit{Def.}---A vector is said to be \textit{multiplied} or \textit{divided by a scalar} when its magnitude is multiplied or divided by the numerical value of the scalar and its direction is either unchanged or reversed according as the scalar is positive or negative. These operations are represented by the same methods as multiplication and division in algebra, and are to be regarded as substantially identical with them. The terms \textit{scalar multiplication} and \textit{scalar division} are used to denote multiplication and division by scalars, whether the quantity multiplied or divided is a scalar or a vector.

\Num{g2-3-n5}{5}{N}\textit{Def.}---A unit vector is a vector of which the magnitude is unity.

Any vector may be regarded as the product of a positive scalar (the magnitude of the vector) and a unit vector.

The notation $\alpha_{0}$ may be used to denote the magnitude of the vector $\alpha$.

\SubsH{g2-3-s4}{\textit{Addition and Subtraction of Vectors.}}

\Num{g2-3-n6}{6}{N}\textit{Def.}---The \textit{sum} of the vectors $\alpha$, $\beta$, etc. (written $\alpha + \beta + \text{etc.}$) is the vector found by the following process. Assuming any point $\text{A}$, we determine successively the points $\text{B, C}$, etc., so that $\overline{\text{AB}} = \alpha$, $\overline{\text{BC}} = \beta$, etc. The vector drawn from $\text{A}$ to the last point thus determined is the sum required. This is sometimes called the \textit{geometrical} sum, to distinguish it from an \textit{algebraic} sum or an \textit{arithmetical} sum. It is also called the resultant, and $\alpha$, $\beta$, etc. are called the components.
\Pg{g2-19}{19}When the vectors to be added are all parallel to the same straight line, geometrical addition reduces to algebraic; when they have all the same direction, geometrical addition like algebraic reduces to arithmetical.

It may easily be shown that the value of a sum is not affected by changing the order of two consecutive terms, and therefore that it is not affected by any change in the order of the terms. Again, it is evident from the definition that the value of a sum is not altered by uniting any of its terms in brackets, as $\alpha + [\beta + \gamma] + \text{etc.,}$ which is in effect to substitute the sum of the terms enclosed for the terms themselves among the vectors to be added. In other words, the commutative and associative principles of arithmetical and algebraic addition hold true of geometrical addition.

\Num{g2-3-n7}{7}{N}\textit{Def.}---A vector is said to be subtracted when it is added after reversal of direction. This is indicated by the use of the sign $-$ instead of $+$.

\Num{g2-3-n8}{8}{N}It is easily shown that the distributive principle of arithmetical and algebraic multiplication applies to the multiplication of sums of vectors by scalars or sums of scalars, i.e.,
\[\begin{aligned} (m + n + \text{etc.}) [\alpha + \beta + \text{etc.}] & = m\alpha + n\alpha &+ \text{etc.} \\ & + m\beta + n\beta &+ \text{etc.} \\ & &+ \text{etc.} \end{aligned}\]

\Num{g2-3-n9}{9}{N}\textit{Vector Equations.}--- If we have equations between sums and differences of vectors, we may transpose terms in them, multiply or divide by any scalar, and add or subtract the equations, precisely as in the case of the equations of ordinary algebra. Hence, if we have several such equations containing known and unknown vectors, the processes of elimination and reduction by which the unknown vectors may be expressed in terms of the known are precisely the same, and subject to the same limitations, as if the letters representing vectors represented scalars. This will be evident if we consider that in the multiplications incident to elimination in the supposed scalar equations the multipliers are the coefficients of the unknown quantities, or functions of these coefficients, and that such multiplications may be applied to the vector equations, since the coefficients are scalars.

\Num{g2-3-n10}{10}{N}\textit{Linear relation of four vectors, Coordinates.}---If $\alpha$, $\beta$, and $\gamma$ are any given vectors not parallel to the same plane, any other vector $\rho$ may be expressed in the form
\[\rho = a\alpha + b\beta + c\gamma .\]
If $\alpha$, $\beta$, and $\gamma$ are unit vectors, $a$, $b$, and $c$ are the ordinary scalar components of $\rho$ parallel to $\alpha$, $\beta$, and $\gamma$. If $\rho = \overline{\text{OP}}$, ($\alpha$, $\beta$, $\gamma$ being unit vectors), $a$, $b$, and $c$ are the cartesian coordinates of the point $\text{P}$ referred to axes through $\text{O}$ parallel to $\alpha$, $\beta$, and $\gamma$. When the values of these scalars are given, $\rho$ is said to be given in terms of $\alpha$, $\beta$, and $\gamma$.
\Pg{g2-20}{20}It is generally in this way that the value of a vector is specified, viz., in terms of three known vectors. For such purposes of reference, a system of three mutually perpendicular vectors has certain evident advantages.

\Num{g2-3-n11}{11}{N}\textit{Normal systems of unit vectors.}---The letters $i$, $j$, $k$ are appropriated to the designation of a \textit{normal system of unit vectors}, i.e., three unit vectors, each of which is at right angles to the other two and determined in direction by them in a perfectly definite manner. We shall always suppose that $k$ is on the side of the $i\text{-}j$ plane on which a rotation from $i$ to $j$ (through one right angle) appears counter-clockwise. In other words, the directions of $i$, $j$, and $k$ are to be so determined that if they be turned (remaining rigidly connected with each other) so that $i$ points to the east, and $j$ to the north, $k$ will point upward. When rectangular axes of $\text{X}$, $\text{Y}$, and $\text{Z}$ are employed, their directions will be conformed to a similar condition, and $i$, $j$, $k$ (when the contrary is not stated) will be supposed parallel to these axes respectively. We may have occasion to use more than one such system of unit vectors, just as we may use more than one system of coordinate axes. In such cases, the different systems may be distinguished by accents or otherwise.

\Num{g2-3-n12}{12}{N}\textit{Numerical computation of a geometrical sum.}---If
\[\begin{array}{@{}L@{}}\rho = a\alpha + b\beta + c\gamma, \\\noalign{\vskip 2pt} \sigma = a'\alpha + b'\beta + c'\gamma, \\\noalign{\vskip 2pt} \text{etc.,}\end{array}\]
then
\[\rho + \sigma + \text{etc.} = (a + a' + \text{etc.})\alpha + (b + b' + \text{etc.})\beta + (c + c' + \text{etc.})\gamma,\]
i.e., the coefficients by which a geometrical sum is expressed in terms of three vectors are the sums of the coefficients by which the separate terms of the geometrical sum are expressed in terms of the same three vectors.

\SubsH{g2-3-s5}{\textit{Direct and Skew Products of Vectors.}}

\Num{g2-3-n13}{13}{N}\textit{Def.}---The \textit{direct product} of $\alpha$ and $\beta$ (written $\alpha . \beta$) is the scalar quantity obtained by multiplying the product of their magnitudes by the cosine of the angle made by their directions.

\Num{g2-3-n14}{14}{N}\textit{Def.}---The \textit{skew product} of $\alpha$ and $\beta$ (written $\alpha \times \beta$) is a vector function of $\alpha$ and $\beta$. Its magnitude is obtained by multiplying the product of the magnitudes of $\alpha$ and $\beta$ by the sine of the angle made by their directions. Its direction is at right angles to $\alpha$ and $\beta$, and on that side of the plane containing $\alpha$ and $\beta$ (supposed drawn from a common origin) on which a rotation from $\alpha$ to $\beta$ through an arc of less than 180$^\circ$ appears counter-clockwise.

The direction of $\alpha \times \beta$ may also be defined as that in which an ordinary screw advances as it turns so as to carry $\alpha$ toward $\beta$.

\Pg{g2-21}{21}Again, if $\alpha$ be directed toward the east, and $\beta$ lie in the same horizontal plane and on the north side of $\alpha$, $\alpha \times \beta$ will be directed upward.

\Num{g2-3-n15}{15}{N}It is evident from the preceding definitions that
\[\alpha . \beta = \beta . \alpha,\quad\text{and}\quad \alpha \times \beta = -\beta \times \alpha.\]
\begin{flalign*}&\text{\NumT{g2-3-n16}{16}{N} Moreover,}&& [n\alpha] . \beta = \alpha . [n\beta] = n[\alpha . \beta], &&\end{flalign*}
\begin{flalign*}&\text{and}&& [n\alpha] \times \beta = \alpha \times [n\beta] = n[\alpha \times \beta]. &&\end{flalign*}
The brackets may therefore be omitted in such expressions.

\Num{g2-3-n17}{17}{N}From the definitions of No.~\Go{g2-3-n11}{11} it appears that
\[\begin{array}{@{}LLL@{}}\multicolumn{3}{C}{i . i = j. j = k . k = 1,} \\\noalign{\vskip 2pt} \multicolumn{3}{C}{i . j = j . i = i . k = k . i = j . k = k . j = 0,} \\\noalign{\vskip 2pt} i \times i = 0, & j \times j = 0, & k \times k = 0, \\\noalign{\vskip 2pt} i \times j = k, & j \times k = i, & k \times i = j, \\\noalign{\vskip 2pt} j \times i = -k, & k \times j = -i, & i \times k = -j.\end{array}\]

\Num{g2-3-n18}{18}{N}If we resolve $\beta$ into two components $\beta '$ and $\beta ''$, of which the first is parallel and the second perpendicular to $\alpha$, we shall have
\[\alpha . \beta = \alpha . \beta '\quad\text{and}\quad \alpha \times \beta = \alpha \times \beta ''.\]
\Num{g2-3-n19}{19}{N}$\alpha . [\beta + \gamma] = \alpha . \beta + \alpha . \gamma$ and $\alpha \times [\beta + \gamma] = \alpha \times \beta + \alpha \times \gamma .$

To prove this, let $\sigma = \beta + \gamma$, and resolve each of the vectors $\beta$, $\gamma$, $\sigma$ into two components, one parallel and the other perpendicular to $\alpha$. Let these be $\beta '$, $\beta ''$, $\gamma '$, $\gamma ''$, $\sigma '$, $\sigma ''.$ Then the equations to be proved
will reduce by the last section to
\[\alpha . \sigma ' = \alpha . \beta ' + \alpha . \gamma '\quad\text{and}\quad \alpha \times \sigma '' = \alpha \times \beta '' + \alpha \times \gamma ''.\]
Now since $\sigma = \beta + \gamma$ we may form a triangle in space, the sides of which shall be $\beta$, $\gamma$, and $\sigma .$ Projecting this on a plane perpendicular to $\alpha$, we obtain a triangle having the sides $\beta ''$, $\gamma '',$ and $\sigma '',$ which affords the relation $\sigma '' = \beta '' + \gamma ''.$ If we pass planes perpendicular to $\alpha$ through the vertices of the first triangle, they will give on a line parallel to $\alpha$ segments equal to $\beta '$, $\gamma '$, $\sigma '.$ Thus we obtain the relation $\sigma ' = \beta ' + \gamma '.$ Therefore $\alpha . \sigma ' = \alpha . \beta ' + \alpha . \gamma ',$ since all the cosines involved in these products are equal to unity. Moreover, if $\alpha$ is a unit vector, we shall evidently have $\alpha \times \sigma '' = \alpha \times \beta '' + \alpha \times \gamma '',$ since the effect of the skew multiplication by $\alpha$ upon vectors in a plane perpendicular to $\alpha$ is simply to rotate them all 90$^\circ$ in that plane. But any case may be reduced to this by dividing both sides of the equation to be proved by the magnitude of $\alpha .$ The propositions are therefore proved.

\Num{g2-3-n20}{20}{N}Hence,
\[\begin{array}{@{}L@{}}[\alpha + \beta] . \gamma = \alpha . \gamma + \beta . \gamma ,\quad [\alpha + \beta] \times \gamma = \alpha \times \gamma + \beta \times \gamma , \\\noalign{\vskip 5pt} [\alpha + \beta] . [\gamma + \delta] = \alpha . \gamma + \alpha . \delta + \beta . \gamma + \beta . \delta , \\\noalign{\vskip 5pt} [\alpha + \beta] \times [\gamma + \delta] = \alpha \times \gamma + \alpha \times \delta + \beta \times \gamma + \beta \times \delta\end{array}\]
;
\Pg{g2-22}{22}and, in general, direct and skew products of sums of vectors may be expanded precisely as the products of sums in algebra, except that in skew products the order of the factors must not be changed without compensation in the sign of the term. If any of the terms in the factors have negative signs, the signs of the expanded product (when there is no change in the order of the factors) will be determined by the same rules as in algebra. It is on account of this analogy with algebraic products that these functions of vectors are called \textit{products} and that other terms relating to multiplication are applied to them.

\Num{g2-3-n21}{21}{N}\textit{Numerical calculation of direct and skew products.}---The properties demonstrated in the last two paragraphs (which may be briefly expressed by saying that the operations of direct and skew multiplication are distributive) afford the rule for the numerical calculation of a direct product, or of the components of a skew product, when the rectangular components of the factors are given numerically. In fact, if
\[\alpha = xi + yj + zk,\quad\text{and}\quad \beta = x'i + y'j + z'k;\]
\[\alpha . \beta = xx' + yy' + zz',\]
\begin{flalign*}&\text{and}&& \alpha \times \beta = (yz' - zy')i + (zx' - xz')j + (xy' - yx')k. &&\end{flalign*}

\Num{g2-3-n22}{22}{N}\textit{Representation of the area of a parallelogram by a skew product}.---It will be easily seen that $\alpha \times \beta$ represents in magnitude the area of the parallelogram of which $\alpha$ and $\beta$ (supposed drawn from a common origin) are the sides, and that it represents in direction the normal to the plane of the parallelogram on the side on which the rotation from $\alpha$ toward $\beta$ appears counter-clockwise.

\Num{g2-3-n23}{23}{N}\textit{Representation of the volume of a parallelopiped by a triple product.}---It will also be seen that $\alpha \times \beta . \gamma$\footnote{Since the sign $\times$ is only used between vectors, the skew multiplication in expressions of this kind is evidently to be performed first. In other words, the above expression must be interpreted as $[\alpha \times \beta] . \gamma$.} represents in numerical value the volume of the parallelopiped of which $\alpha$, $\beta$, and $\gamma$ (supposed drawn from a common origin) are the edges, and that the value of the expression is positive or negative according as $\gamma$ lies on the side of the plane of $\alpha$ and $\beta$ on which the rotation from $\alpha$ to $\beta$ appears counter-clockwise, or on the opposite side.

\Num{g2-3-n24}{24}{N}Hence,
\[\begin{aligned} \alpha \times \beta . \gamma & = \beta \times \gamma . \alpha = \gamma \times \alpha . \beta = \gamma . \alpha \times \beta = \alpha . \beta \times \gamma\\ & = \beta . \gamma \times \alpha = -\beta \times \alpha . \gamma = -\gamma \times \beta . \alpha = -\alpha \times \gamma . \beta \\ & = -\gamma . \beta \times \alpha = -\alpha . \gamma \times \beta = -\beta . \alpha \times \gamma . \end{aligned}\]
It will be observed that all the products of this type, which can be made with three given vectors, are the same in numerical value, and
\Pg{g2-23}{23}that any two such products are of the same or opposite character in respect to sign, according as the cyclic order of the letters is the same or different. The product vanishes when two of the vectors are parallel to the same line, or when the three are parallel to the same plane.

This kind of product may be called the scalar product of the three vectors. There are two other kinds of products of three vectors, both of which are vectors, viz., products of the type $(\alpha . \beta)\gamma$ or $\gamma(\alpha . \beta)$, and products of the type $\alpha \times [\beta \times \gamma]$ or $[\gamma \times \beta] \times \alpha$.

\Num{g2-3-n25}{25}{N}$i . j \times k = j . k \times i = k . i \times j = 1.$\quad{}$i . k \times j = k . j \times i = j . i \times k = -1.$

\noindent From these equations, which follow immediately from those of No.~\Go{g2-3-n17}{17}, the propositions of the last section might have been derived, viz., by substituting for $\alpha$, $\beta$, and $\gamma$, respectively, expressions of the form $xi + yj + zk$, $x'i + y'j + z'k$, and $x''i + y''j + z''k$.\footnote{The student who is familiar with the nature of determinants will not fail to observe that the triple product $\alpha . \beta \times \gamma$ is the determinant formed by the nine rectangular components of $\alpha$, $\beta$, and $\gamma$, nor that the rectangular components of $\alpha \times \beta$ are determinants of the second order formed from the components of $\alpha$ and $\beta$. (See the last equation of No.~\Go{g2-3-n21}{21}.)} Such a method, which may be called \textit{expansion in terms of} $i$, $j$, and $k$, will on many occasions afford very simple, although perhaps lengthy, demonstrations.

\Num{g2-3-n26}{26}{N}\textit{Triple products containing only two different letters.}---The significance and the relations of $(\alpha . \alpha) \beta$, $(\alpha . \beta)\alpha$, and $\alpha \times [\alpha \times \beta]$ will be most evident, if we consider $\beta$ as made up of two components, $\beta '$ and $\beta ''$, respectively parallel and perpendicular to $\alpha$. Then
\[\begin{array}{@{}LRL@{}} & \beta & = \beta ' + \beta '', \\\noalign{\vskip 2pt} & (\alpha . \beta)\alpha & = (\alpha . \beta ')\alpha = (\alpha . \alpha)\beta ', \\\noalign{\vskip 2pt} & \alpha \times [\alpha \times \beta] & = \alpha \times [\alpha \times \beta ''] = - (\alpha . \alpha) \beta ''. \\\noalign{\vskip 2pt} \quad \text{Hence,} & \alpha \times [\alpha \times \beta] & = (\alpha . \beta)\alpha - (\alpha . \alpha) \beta .\end{array}\]

\Num{g2-3-n27}{27}{N}\textit{General relation of the vector products of three factors.}---In the triple product $\alpha \times [\beta \times \gamma]$ we may set
\[\alpha = l \beta + m \gamma + n \beta \times \gamma ,\]
unless $\beta$ and $\gamma$ have the same direction. Then
\[\begin{aligned} \alpha \times [\beta \times \gamma] & = l\beta \times [\beta \times \gamma] + m\gamma \times [\beta \times \gamma]\\ & = l(\beta . \gamma)\beta - l(\beta . \beta) \gamma - m(\gamma . \beta)\gamma + m(\gamma . \gamma) \beta\\ & = (l\beta . \gamma + m\gamma . \gamma) \beta - (l\beta . \beta + m\gamma . \beta)\gamma . \end{aligned}\]
\begin{flalign*}&\text{But}&& l\beta . \gamma + m\gamma . \gamma = \alpha . \gamma,\quad\text{and}\quad l\beta . \beta + m\gamma . \beta = \alpha . \beta . &&\end{flalign*}
\begin{flalign*}&\text{Therefore}&& \alpha \times [\beta \times \gamma] = (\alpha . \gamma) \beta - (\alpha . \beta) \gamma, &&\end{flalign*}
which is evidently true, when $\beta$ and $\gamma$ have the same directions. It may also be written
\[[\gamma \times \beta] \times \alpha = \beta (\gamma . \alpha) - \gamma (\beta . \alpha).\]

\Num{g2-3-n28}{28}{N}\Pg{g2-24}{24}This principle may be used in the transformation of more complex products. It will be observed that its application will always simultaneously eliminate, or introduce, two signs of skew multiplication.

The student will easily prove the following identical equations, which, although of considerable importance, are here given principally as exercises in the application of the preceding formulæ.

\Num{g2-3-n29}{29}{N}$\alpha \times [\beta \times \gamma] + \beta \times [\gamma \times \alpha] + \gamma \times [\alpha \times \beta] = 0.$
\[\begin{array}{@{}LRL@{}}\text{\NumT{g2-3-n30}{30}{N}} & [\alpha \times \beta] . [\gamma \times \delta] & = (\alpha . \gamma) (\beta . \delta) - (\alpha . \delta) (\beta . \gamma). \\\noalign{\vskip 2pt} \text{\NumT{g2-3-n31}{31}{N}} & [\alpha \times \beta] \times [\gamma \times \delta] & = (\alpha . \gamma \times \delta)\beta - (\beta . \gamma \times \delta)\alpha = (\alpha . \beta \times \delta)\gamma - (\alpha . \beta \times \gamma)\delta . \\\noalign{\vskip 2pt} \text{\NumT{g2-3-n32}{32}{N}} & \alpha \times [\beta \times [\gamma \times \delta]] & = (\alpha . \gamma \times \delta)\beta - (\alpha . \beta)\gamma \times \delta = (\beta . \delta)\alpha \times \gamma - (\beta . \gamma) \alpha \times \delta . \\\noalign{\vskip 2pt} \text{\NumT{g2-3-n33}{33}{N}} & [\alpha \times \beta] . [\gamma \times \delta] \times [\epsilon \times \zeta] & = (\alpha . \beta \times \delta) (\gamma . \epsilon \times \zeta) - (\alpha . \beta \times \gamma) (\delta . \epsilon \times \zeta) \\\noalign{\vskip 2pt} & & = (\alpha . \beta \times \epsilon) (\zeta . \gamma \times \delta) - (\alpha . \beta \times \zeta) (\epsilon . \gamma \times \delta) \\\noalign{\vskip 2pt} & & = (\gamma . \delta \times \alpha) (\beta . \epsilon \times \zeta) - (\gamma . \delta \times \beta) (\alpha . \epsilon \times \zeta). \\\noalign{\vskip 2pt} \text{\NumT{g2-3-n34}{34}{N}} & [\alpha \times \beta] . [\beta \times \gamma] \times [\gamma \times \alpha] & = (\alpha . \beta \times \gamma)^2 .\end{array}\]

\Num{g2-3-n35}{35}{N}The student will also easily convince himself that a product formed of any number of letters (representing vectors) combined in any possible way by scalar, direct, and skew multiplications may be reduced by the principles of Nos.~\Go{g2-3-n24}{24} and \Go{g2-3-n27}{27} to a sum of products, each of which consists of scalar factors of the forms $\alpha . \beta$ and $\alpha . \beta \times \gamma$, with a single vector factor of the form $\alpha$ or $\alpha \times \beta$, when the original product is a vector.

\Num{g2-3-n36}{36}{N}\textit{Elimination of scalars from vector equations.}---It has already been observed that the elimination of vectors from equations of the form
\[a\alpha + b\beta + c\gamma + d\delta + \text{etc.} = 0\]
is performed by the same rule as the eliminations of ordinary algebra. (See No.~\Go{g2-3-n9}{9}.) But the elimination of scalars from such equations is at least formally different. Since a single vector equation is the equivalent of three scalar equations, we must be able to deduce from such an equation a scalar equation from which two of the scalars which appear in the original vector equation have been eliminated. We shall see how this may be done, if we consider the scalar equation
\[a\alpha . \lambda + b\beta . \lambda + c\gamma . \lambda + d\delta . \lambda + \text{etc.} = 0,\]
which is derived from the above vector equation by direct multiplication by a vector $\lambda$. We may regard the original equation as the equivalent of the three scalar equations obtained by substituting for $\alpha$, $\beta$, $\gamma$, $\delta$, etc., their $\text{X-}$, $\text{Y-}$, and $\text{Z-}$components. The second equation would be derived from these by multiplying them respectively by
\Pg{g2-25}{25}the $\text{X-}$, $\text{Y-}$, and $\text{Z-}$components of $\lambda$ and adding. Hence the second equation may be regarded as the most general form of a scalar equation of the first degree in $a$, $b$, $c$, $d,$ etc., which can be derived from the original vector equation or its equivalent three scalar equations. If we wish to have two of the scalars, as $b$ and $c$, disappear, we have only to choose for $\lambda$ a vector perpendicular to $\beta$ and $\gamma$. Such a vector is $\beta \times \gamma$. We thus obtain
\[a\alpha . \beta \times \gamma + d\delta . \beta \times \gamma + \text{etc.} = 0.\]

\Num{g2-3-n37}{37}{N}\textit{Relations of four vectors.}---By this method of elimination we may find the values of the coefficients $a$, $b$, and $c$ in the equation
\[\rho = a\alpha + b\beta + c\gamma, \tag*{\EqT{g2-e-3-n37-1}(1)}\]
by which any vector $\rho$ is expressed in terms of three others. (See No.~\Go{g2-3-n10}{10}.) If we multiply \textit{directly} by $\beta \times \gamma$, $\gamma \times \alpha$, and $\alpha \times \beta$, we obtain
\[\rho . \beta \times \gamma = a\alpha . \beta \times \gamma ,\quad \rho . \gamma \times \alpha = b\beta . \gamma \times \alpha,\quad \rho . \alpha \times \beta = c\gamma . \alpha \times \beta; \tag*{\EqT{g2-e-3-n37-2}(2)}\]
whence
\[a = \frac{\rho . \beta \times \gamma}{\alpha . \beta \times \gamma},\quad b = \frac{\rho . \gamma \times \alpha}{\alpha . \beta \times \gamma},\quad c = \frac{\rho . \alpha \times \beta}{\alpha . \beta \times \gamma}. \tag*{\EqT{g2-e-3-n37-3}(3)}\]
By substitution of these values, we obtain the identical equation,
\[(\alpha . \beta \times \gamma) \rho = (\rho . \beta \times \gamma)\alpha + (\rho . \gamma \times \alpha)\beta + (\rho . \alpha \times \beta)\gamma. \tag*{\EqT{g2-e-3-n37-4}(4)}\]
(Compare No.~\Go{g2-3-n31}{31}.) If we wish the four vectors to appear symmetrically in the equation we may write
\[(\alpha . \beta \times \gamma)\rho - (\beta . \gamma \times \rho)\alpha + (\gamma . \rho \times \alpha)\beta - (\rho . \alpha \times \beta)\gamma = 0. \tag*{\EqT{g2-e-3-n37-5}(5)}\]

If we wish to express $\rho$ as a sum of vectors having directions perpendicular to the planes of $\alpha$ and $\beta,$ of $\beta$ and $\gamma$, and of $\gamma$ and $\alpha$, we may write
\[\rho = e\beta \times \gamma + f\gamma \times \alpha + g\alpha \times \beta. \tag*{\EqT{g2-e-3-n37-6}(6)}\]
To obtain the values of $e$, $f$, $g$, we multiply \textit{directly} by $\alpha$, by $\beta$, and by $\gamma$. This gives
\[e = \frac{\rho . \alpha}{\beta . \gamma \times \alpha},\quad f = \frac{\rho . \beta}{\gamma . \alpha \times \beta},\quad g = \frac{\rho . \gamma}{\alpha . \beta \times \gamma}. \tag*{\EqT{g2-e-3-n37-7}(7)}\]
Substituting these values we obtain the identical equation
\[(\alpha . \beta \times \gamma)\rho = (\rho . \alpha)\beta \times \gamma + (\rho . \beta)\gamma \times \alpha + (\rho . \gamma)\alpha \times \beta. \tag*{\EqT{g2-e-3-n37-8}(8)}\]
(Compare No.~\Go{g2-3-n32}{32}.)

\Num{g2-3-n38}{38}{N}\textit{Reciprocal systems of vectors.}--- The results of the preceding section may be more compactly expressed if we use the abbreviations
\[\alpha ' = \frac{\beta \times \gamma}{\alpha . \beta \times \gamma},\quad \beta ' = \frac{\gamma \times \alpha}{\beta . \gamma \times \alpha},\quad \gamma ' = \frac{\alpha \times \beta}{\gamma . \alpha \times \beta}. \tag*{\EqT{g2-e-3-n38-1}(1)}\]
The identical equations (\Go{g2-e-3-n38-4}{4}) and (\Go{g2-e-3-n38-8}{8}) of the preceding number thus become
\[\rho = (\rho . \alpha ')\alpha + (\rho . \beta ')\beta + (\rho . \gamma ')\gamma, \tag*{\EqT{g2-e-3-n38-2}(2)}\]
\[\rho = (\rho . \alpha)\alpha ' + (\rho . \beta)\beta ' + (\rho . \gamma)\gamma '. \tag*{\EqT{g2-e-3-n38-3}(3)}\]
\Pg{g2-26}{26}We may infer from the similarity of these equations that the relations of $\alpha$, $\beta$, $\gamma$, and $\alpha '$, $\beta '$, $\gamma '$ are reciprocal, a proposition which is easily proved directly. For the equations
\[\alpha = \frac{\beta ' \times \gamma '}{\alpha '. \beta ' \times \gamma '},\quad \beta = \frac{\gamma ' \times \alpha '}{\beta '. \gamma ' \times \alpha '},\quad \gamma = \frac{\alpha ' \times \beta '}{\gamma '. \alpha ' \times \beta '} \tag*{\EqT{g2-e-3-n38-4}(4)}\]
are satisfied identically by the substitution of the values of $\alpha '$, $\beta '$, and $\gamma '$ given in equations (\Go{g2-e-3-n38-1}{1}). (See Nos.~\Go{g2-3-n31}{31} and \Go{g2-3-n34}{34}.)

\textit{Def.}---It will be convenient to use the term \textit{reciprocal} to designate these relations, i.e., we shall say that three vectors are \textit{reciprocals} of three others, when they satisfy relations similar to those expressed in equations (\Go{g2-e-3-n38-1}{1}) or (\Go{g2-e-3-n38-4}{4}).

With this understanding we may say:---

The coefficients by which any vector is expressed in terms of three other vectors are the direct products of that vector with the reciprocals of the three.

Among other relations which are satisfied by reciprocal systems of vectors are the following:
\[\alpha . \alpha ' = \beta . \beta ' = \gamma . \gamma '= 1,\]
\[\alpha . \beta ' = 0,\quad \alpha . \gamma ' = 0,\quad \beta . \alpha ' = 0,\quad \beta . \gamma ' = 0,\quad \gamma . \alpha ' = 0,\quad \gamma . \beta ' = 0. \tag*{\EqT{g2-e-3-n38-5}(5)}\]
These nine equations may be regarded as defining the relations between $\alpha$, $\beta$, $\gamma$, and $\alpha '$, $\beta '$, $\gamma '$ as reciprocals.
\[(\alpha . \beta \times \gamma) (\alpha ' . \beta ' \times \gamma ') = 1. \tag*{\EqT{g2-e-3-n38-6}(6)}\]
(See No.~\Go{g2-3-n34}{34}.)
\[\alpha \times \alpha ' + \beta \times \beta ' + \gamma \times \gamma ' = 0. \tag*{\EqT{g2-e-3-n38-7}(7)}\]
(See No.~\Go{g2-3-n29}{29}.)

A system of three mutually perpendicular unit vectors is reciprocal to itself, and only such a system.

The identical equation
\[\rho = (\rho . i)i + (\rho . j)j + (\rho . k)k \tag*{\EqT{g2-e-3-n38-8}(8)}\]
may be regarded as a particular case of equation (\Go{g2-e-3-n38-2}{2}).

The system reciprocal to $\alpha \times \beta$, $\beta \times \gamma$, $\gamma \times \alpha$ is
\[\alpha ' \times \beta ',\quad \beta ' \times \gamma ',\quad \gamma ' \times \alpha ',\]
or
\[\frac{\alpha}{\alpha . \beta \times \gamma},\quad \frac{\beta}{\alpha . \beta \times \gamma},\quad \frac{\gamma}{\alpha . \beta \times \gamma}.\]

38$a$. If we multiply the identical equation (\Go{g2-e-3-n37-8}{8}) of No.~\Go{g2-3-n37}{37} by $\sigma \times \tau$, we obtain the equation
\[(\alpha . \beta \times \gamma) (\rho . \sigma \times \tau) = \alpha . \rho (\beta . \sigma \, \gamma . \tau - \beta . \tau \, \gamma . \sigma) + \beta . \rho (\gamma . \sigma \, \alpha . \tau - \gamma . \tau \, \alpha . \sigma) + \gamma . \rho (\alpha . \sigma \, \beta . \tau - \alpha . \tau \, \beta . \sigma),\]
which is therefore identical. But this equation cannot subsist identically, unless
\[(\alpha . \beta \times \gamma)\sigma \times \tau = \alpha (\beta . \sigma \, \gamma . \tau - \beta . \tau \, \gamma . \sigma) + \beta(\gamma . \sigma \, \alpha . \tau - \gamma . \tau \, \alpha . \sigma) + \gamma(\alpha . \sigma \, \beta . \tau - \alpha . \tau \, \beta . \sigma)\]
\Pg{g2-27}{27}is also an identical equation. (The reader will observe that in each of these equations the second member may be expressed as a determinant.)

From these transformations, with those already given, it follows that a product formed of any number of letters (representing vectors and scalars), combined in any possible way by scalar, direct, and skew multiplications, may be reduced to a sum of products, containing each the sign $\times$ once and only once, when the original product contains it an odd number of times, or entirely free from the sign, when the original product contains it an even number of times.

\Num{g2-3-n39}{39}{N}\textit{Scalar equations of the first degree with respect to an unknown vector.}---It is easily shown that any scalar equation of the first degree with respect to an unknown vector $\rho$, in which all the other quantities are known, may be reduced to the form
\[\rho . \alpha = a,\]
in which $\alpha$ and $a$ are known. (See No.~\Go{g2-3-n35}{35}.) Three such equations will afford the value of $\rho$ (by equation (\Go{g2-e-3-n37-8}{8}) of No.~\Go{g2-3-n37}{37}, or equation (\Go{g2-e-3-n38-3}{3}) of No.~\Go{g2-3-n38}{38}), which may be used to eliminate $\rho$ from any other equation either scalar or vector.

When we have four scalar equations of the first degree with respect to $\rho$, the elimination may be performed most symmetrically by substituting the values of $\rho . \alpha$, etc., in the equation
\[(\rho . \alpha)(\beta . \gamma \times \delta) - (\rho . \beta)(\gamma . \delta \times \alpha) + (\rho . \gamma)(\delta . \alpha \times \beta) - (\rho . \delta)(\alpha . \beta \times \gamma) = 0,\]
which is obtained from equation (\Go{g2-e-3-n37-8}{8}) of No.~\Go{g2-3-n37}{37} by multiplying directly by $\delta$. It may also be obtained from equation (\Go{g2-e-3-n37-5}{5}) of No.~\Go{g2-3-n37}{37} by writing $\delta$ for $\rho$, and then multiplying directly by $\rho$.

\Num{g2-3-n40}{40}{N}\textit{Solution of a vector equation of the first degree with respect to the unknown vector.}---It is now easy to solve an equation of the form
\[\delta = \alpha(\lambda . \rho) + \beta(\mu . \rho) + \gamma (\nu . \rho), \tag*{\EqT{g2-e-3-n40-1}(1)}\]
where $\alpha$, $\beta$, $\gamma$, $\delta$, $\lambda$, $\mu$, and $\nu$ represent known vectors. Multiplying directly by $\beta \times \gamma$, by $\gamma \times \alpha$, and by $\alpha \times \beta$, we obtain
\[\beta . \gamma \times \delta = (\beta . \gamma \times \alpha)(\lambda . \rho),\quad \gamma . \alpha \times \delta = (\gamma . \alpha \times \beta)(\mu . \rho),\]
\[\alpha . \beta \times \delta = (\alpha . \beta \times \gamma)(\nu . \rho);\]
\begin{flalign*}&\text{or}&& \alpha ' . \delta = \lambda . \rho,\quad \beta ' . \delta = \mu . \rho,\quad \gamma ' . \delta = \nu . \rho, &&\end{flalign*}
where $\alpha '$, $\beta '$, $\gamma '$ are the reciprocals of $\alpha$, $\beta$, $\gamma$. Substituting these values in the identical equation
\[\rho = \lambda '(\lambda . \rho) + \mu '(\mu . \rho) + \nu ' (\nu . \rho),\]
in which $\lambda '$, $\mu '$, $\nu '$ are the reciprocals of $\lambda$, $\mu$, $\nu$ (see No.~\Go{g2-3-n38}{38}), we have
\[\rho = \lambda '(\alpha ' . \delta) + \mu '(\beta ' . \delta) + \nu ' (\gamma ' . \delta), \tag*{\EqT{g2-e-3-n40-2}(2)}\]
which is the solution required.

\Pg{g2-28}{28}It results from the principle stated in No.~\Go{g2-3-n35}{35}, that any vector equation of the first degree with respect to $\rho$ may be reduced to the form
\[\begin{array}{@{}LRL@{}} & \delta = & \alpha (\lambda . \rho) + \beta (\mu . \rho) + \gamma (\nu . \rho) + a\rho + \epsilon \times \rho. \\\noalign{\vskip 2pt} \quad \text{But} & a\rho = & a\lambda '(\lambda . \rho) + a\mu '(\mu . \rho) + a\nu '(\nu . \rho), \\\noalign{\vskip 2pt} \quad \text{and} & \epsilon \times \rho = & \epsilon \times \lambda '(\lambda . \rho) + \epsilon \times \mu '(\mu . \rho) + \epsilon \times \nu '(\nu . \rho),\end{array}\]
where $\lambda '$, $\mu '$, $\nu '$ represent, as before, the reciprocals of $\lambda$, $\mu$, $\nu$. By substitution of these values the equation is reduced to the form of equation (\Go{g2-e-3-n40-1}{1}), which may therefore be regarded as the most general form of a vector equation of the first degree with respect to $\rho$.

\Num{g2-3-n41}{41}{N}\textit{Relations between two normal systems of unit vectors.}---If $i$, $j$, $k$, and $i'$, $j'$, $k'$ are two normal systems of unit vectors, we have
\[\left.\begin{array}{@{}RL@{}}i' & = (i . i')i + (j . i')j + (k . i')k, \\\noalign{\vskip 2pt} j' & = (i . j')i + (j . j')j + (k . j')k, \\\noalign{\vskip 2pt} k' & = (i . k')i + (j . k')j + (k . k')k,\end{array}\right\} \tag*{\EqT{g2-e-3-n41-1}(1)}\]
\begin{flalign*}\text{and}&&\left.\begin{array}{@{}RL@{}}i & = (i . i')i' + (i . j')j' + (i . k')k', \\\noalign{\vskip 2pt} j & = (j . i')i' + (j . j')j' + (j . k')k', \\\noalign{\vskip 2pt} k & = (k . i')i' + (k . j')j' + (k . k')k'.\end{array}\right\}&&\tag*{\EqT{g2-e-3-n41-2}(2)}\end{flalign*}
(See equation (\Go{g2-e-3-n38-8}{8}) of No.~\Go{g2-3-n38}{38}.)

The nine coefficients in these equations are evidently the cosines of the nine angles made by a vector of one system with a vector of the other system. The principal relations of these cosines are easily deduced. By direct multiplication of each of the preceding equations with itself, we obtain six equations of the type
\[(i . i')^2 + (j . i')^2 + (k . i')^2 = 1. \tag*{\EqT{g2-e-3-n41-3}(3)}\]
By direct multiplication of equations (\Go{g2-e-3-n41-1}{1}) with each other, and of equations (\Go{g2-e-3-n41-2}{2}) with each other, we obtain six of the type
\[(i . i')(i . j') + (j . i')(j . j') + (k . i')(k . j') = 0. \tag*{\EqT{g2-e-3-n41-4}(4)}\]
By skew multiplication of equations (\Go{g2-e-3-n41-1}{1}) with each other, we obtain three of the type
\[\begin{aligned} k' = \{ (j . i')(k . j') - (k . i')(j . j') \} i + \{ (k . i')(i . j') & - (i . i')(k . j') \} j \\ & + \{ (i . i')(j . j') - (j . i')(i . j') \} k. \end{aligned}\]
Comparing these three equations with the original three, we obtain nine of the type
\[i . k' = (j . i')(k . j') - (k . i')(j . j'). \tag*{\EqT{g2-e-3-n41-5}(5)}\]
Finally, if we equate the scalar product of the three right hand members of (\Go{g2-e-3-n41-1}{1}) with that of the three left hand members, we obtain
\[\begin{aligned} (i . i')(j & . j')(k . k') + (i . j')(j . k')(k . i') + (i . k')(j . i')(k . j') \\ & - (k . i')(j. j')(i . k') - (k . j')(j . k')(i . i') - (k . k')(j . i')(i . j') = 1. \end{aligned} \tag*{\EqT{g2-e-3-n41-6}(6)}\]

Equations (\Go{g2-e-3-n41-1}{1}) and (\Go{g2-e-3-n41-2}{2}) (if the expressions in the parentheses are supposed replaced by numerical values) represent the linear relations
\Pg{g2-29}{29}which subsist between one vector of one system and the three vectors of the other system. If we desire to express the similar relations which subsist between two vectors of one system and two of the other, we may take the skew products of equations (\Go{g2-e-3-n41-1}{1}) with equations (\Go{g2-e-3-n41-2}{2}), after transposing all terms in the latter. This will afford nine equations of the type
\[(i . j')k' - (i . k')j' = (k . i')j - (j . i')k. \tag*{\EqT{g2-e-3-n41-7}(7)}\]
We may divide an equation by an indeterminate direct factor. [Note in Gibbs's hand.]

\SecH{g2-3-s6}{CHAPTER II.\\[3pt] \HSc{concerning the differential and integral calculus of vectors.}}

\Num{g2-3-n42}{42}{N}\textit{Differentials of vectors.}---The \textit{differential} of a vector is the \textit{geometrical} difference of two values of that vector which differ infinitely little. It is itself a vector, and may make any angle with the vector differentiated. It is expressed by the same sign ($d$) as the differentials of ordinary analysis.

With reference to any fixed axes, the components of the differential of a vector are manifestly equal to the differentials of the components of the vector, i.e., if $\alpha$, $\beta$, and $\gamma$ are fixed unit vectors, and
\[\rho = x\alpha + y\beta + z\gamma,\]
\[d\rho = dx\,\alpha + dy\,\beta + dz\,\gamma.\]

\Num{g2-3-n43}{43}{N}\textit{Differential of a function of several variables.}---The differential of a vector or scalar function of any number of vector or scalar variables is evidently the sum (geometrical or algebraic, according as the function is vector or scalar) of the differentials of the function due to the separate variation of the several variables.

\Num{g2-3-n44}{44}{N}\textit{Differential of a product.}---The differential of a product of any kind due to the variation of a single factor is obtained by prefixing the sign of differentiation to that factor in the product. This is evidently true of differentials, since it will hold true even of finite differences.

\Num{g2-3-n45}{45}{N}From these principles we obtain the following identical equations:
\[d(\alpha + \beta) = d\alpha + d\beta, \tag*{\EqT{g2-e-3-n45-1}(1)}\]
\[d(n\alpha) = dn\,\alpha + n\,d\alpha, \tag*{\EqT{g2-e-3-n45-2}(2)}\]
\[d(\alpha . \beta) = d\alpha . \beta + \alpha . d\beta, \tag*{\EqT{g2-e-3-n45-3}(3)}\]
\[d[\alpha \times \beta] = d\alpha \times \beta + \alpha \times d\beta, \tag*{\EqT{g2-e-3-n45-4}(4)}\]
\[d(\alpha . \beta \times \gamma) = d\alpha . \beta \times \gamma + \alpha . d\beta \times \gamma + \alpha . \beta \times d\gamma, \tag*{\EqT{g2-e-3-n45-5}(5)}\]
\[d[(\alpha . \beta)\gamma] = (d\alpha . \beta) \gamma + (\alpha . d\beta) \gamma + (\alpha . \beta) d\gamma. \tag*{\EqT{g2-e-3-n45-6}(6)}\]

\Num{g2-3-n46}{46}{N}\Pg{g2-30}{30}\textit{Differential coefficient with respect to a scalar.}---The quotient obtained by dividing the differential of a vector due to the variation of any scalar of which it is a function by the differential of that scalar is called the differential coefficient of the vector with respect to the scalar, and is indicated in the same manner as the differential coefficients of ordinary analysis.

If we suppose the quantities occurring in the six equations of the last section to be functions of a scalar $t$, we may substitute $\frac{d}{dt}$ for $d$ in those equations since this is only to divide all terms by the scalar $dt$.

\Num{g2-3-n47}{47}{N}\textit{Successive differentiations.}---The differential coefficient of a vector with respect to a scalar is of course a finite vector, of which we may take the differential, or the differential coefficient with respect to the same or any other scalar. We thus obtain differential coefficients of the higher orders, which are indicated as in the scalar calculus.

A few examples will serve for illustration.

If $\rho$ is the vector drawn from a fixed origin to a moving point at any time $t$, $\frac{d\rho}{dt}$ will be the vector representing the velocity of the point, and $\frac{d^2\rho}{dt^2}$ the vector representing its acceleration.

If $\rho$ is the vector drawn from a fixed origin to any point on a curve, and $s$ the distance of that point measured on the curve from any fixed point, $\frac{d\rho}{ds}$ is a unit vector, tangent to the curve and having the direction in which $s$ increases; $\frac{d^2\rho}{ds^2}$ is a vector directed from a point on the curve to the center of curvature, and equal to the curvature; $\frac{d\rho}{ds} \times \frac{d^2\rho}{ds^2}$ is the normal to the osculating plane, directed to the side on which the curve appears described counter-clockwise about the center of curvature, and equal to the curvature. The tortuosity (or rate of rotation of the osculating plane, considered as positive when the rotation appears counter-clockwise as seen from the direction in which $s$ increases) is represented by
\[\frac{\frac{d\rho}{ds} \cdot \frac{d^2\rho}{ds^2} \times \frac{d^3\rho}{ds^3}}{\frac{d^2\rho}{ds^2} \cdot \frac{d^2\rho}{ds^2}}.\]

\Num{g2-3-n48}{48}{N}\textit{Integration of an equation between differentials.}---If $t$ and $u$ are two single-valued continuous scalar functions of any number of scalar or vector variables, and
\[\begin{array}{@{}LRL@{}} & dt = & du, \\\noalign{\vskip 2pt} \quad \text{then} & t = & u + a,\end{array}\]
where $a$ is a scalar constant.

\Pg{g2-31}{31}Or, if $\tau$ and $\omega$ are two single-valued continuous vector functions of any number of scalar or vector variables, and
\[\begin{array}{@{}LRL@{}} & d\tau = & d\omega, \\\noalign{\vskip 2pt} \quad \text{then} & \tau = & \omega + \alpha,\end{array}\]
where $\alpha$ is a vector constant.

When the above hypotheses are not satisfied in general, but will be satisfied if the variations of the independent variables are confined within certain limits, then the conclusions will hold within those limits, provided that we can pass by continuous variation of the independent variables from any values within the limits to any other values within them, without transgressing the limits.

\Num{g2-3-n49}{49}{N}So far, it will be observed, all operations have been entirely analogous to those of the ordinary calculus.

\SubsH{g2-3-s7}{\textit{Functions of Position in Space.}}

\Num{g2-3-n50}{50}{N}\textit{Def.}---If $u$ is any scalar function of position in space (i.e., any scalar quantity having continuously varying values in space), $\nabla u$ is the vector function of position in space which has everywhere the direction of the most rapid increase of $u$, and a magnitude equal to the rate of that increase per unit of length. $\nabla u$ may be called the \textit{derivative} of $u$, and $u$, the \textit{primitive} of $\nabla u.$

We may also take any one of the Nos.~\Go{g2-3-n51}{51}, \Go{g2-3-n52}{52}, \Go{g2-3-n53}{53} for the definition of $\nabla u.$

\Num{g2-3-n51}{51}{N}If $\rho$ is the vector defining the position of a point in space,
\[du = \nabla u . d\rho.\]
\begin{flalign*}&\text{\NumT{g2-3-n52}{52}{N}}&& \nabla u = i \frac{du}{dx} + j \frac{du}{dy} + k \frac{du}{dz}. &&\end{flalign*}
\begin{flalign*}&\text{\NumT{g2-3-n53}{53}{N}}&& \frac{du}{dx} = i. \nabla u,\quad \frac{du}{dy} = j . \nabla u,\quad \frac{du}{dz} = k . \nabla u. &&\end{flalign*}
\Num{g2-3-n54}{54}{N}\textit{Def.}---If $\omega$ is a vector having continuously varying values in space,
\[\begin{array}{@{}LRLR@{}} & \nabla . \,\omega = & i . \frac{d\omega}{dx} + j . \frac{d\omega}{dy} + k . \frac{d\omega}{dz}, & \ \quad \text{\EqT{g2-e-3-n54-1}(1)} \\\noalign{\vskip 6pt} \quad \text{and} & \nabla \times \omega = & i \times \frac{d\omega}{dx} + j \times \frac{d\omega}{dy} + k \times \frac{d\omega}{dz}. & \ \quad \text{\EqT{g2-e-3-n54-2}(2)}\end{array}\]

$\nabla . \,\omega$ is called the \textit{divergence} of $\omega$ and $\nabla \times \omega$ its \textit{curl}.

If we set
\[\omega = \text{X}i + \text{Y}j + \text{Z}k,\]
we obtain by substitution the equations
\[\nabla . \,\omega = \frac{d\text{X}}{dx} + \frac{d\text{Y}}{dy} + \frac{d\text{Z}}{dz}\]
\begin{flalign*}&\text{and}&& \nabla \times \omega = i \left( \frac{d\text{Z}}{dy} - \frac{d\text{Y}}{dz} \right) + j \left( \frac{d\text{X}}{dz} - \frac{d\text{Z}}{dx} \right) + k \left( \frac{d\text{Y}}{dx} - \frac{d\text{X}}{dy} \right), &&\end{flalign*}
which may also be regarded as defining $\nabla .\,\omega$ and $\nabla \times \omega.$

\Num{g2-3-n55}{55}{N}\Pg{g2-32}{32}\textit{Surface-integrals.}---The integral $\iint \omega . d\sigma,$ in which $d\sigma$ represents an element of some surface, is called the surface-integral of $\omega$ for that surface. It is understood here and elsewhere, when a vector is said to represent a plane surface (or an element of surface which may be regarded as plane), that the magnitude of the vector represents the area of the surface, and that the direction of the vector represents that of the normal drawn toward the positive side of the surface. When the surface is defined as the boundary of a certain space, the outside of the surface is regarded as positive.

The surface-integral of any given space (i.e., the surface-integral of the surface bounding that space) is evidently equal to the sum of the surface-integrals of all the parts into which the original space may be divided. For the integrals relating to the surfaces dividing the parts will evidently cancel in such a sum.

The surface-integral of $\omega$ for a closed surface bounding a space $dv$ infinitely small in all its dimensions is
\[\nabla . \, \omega\,dv.\]

This follows immediately from the definition of $\nabla \omega,$ when the space is a parallelopiped bounded by planes perpendicular to $i$, $j$, $k.$ In other cases, we may imagine the space---or rather a space nearly coincident with the given space and of the same volume $dv$---to be divided up into such parallelopipeds. The surface-integral for the space made up of the parallelopipeds will be the sum of the surface-integrals of all the parallelopipeds, and will therefore be expressed by $\nabla .\, \omega dv.$ The surface-integral of the original space will have sensibly the same value, and will therefore be represented by the same formula. It follows that the value of $\nabla .\, \omega$ does not depend upon the system of unit vectors employed in its definition.

It is possible to attribute such a physical signification to the quantities concerned in the above proposition, as shall make it evident almost without demonstration. Let us suppose $\omega$ to represent a flux of any substance. The rate of decrease of the density of that substance at any point will be obtained by dividing the surface-integral of the flux for any infinitely small closed surface about the point by the volume enclosed. This quotient must therefore be independent of the form of the surface. We may define $\nabla . \, \omega$ as representing that quotient, and then obtain equation (\Go{g2-e-3-n54-1}{1}) of No.~\Go{g2-3-n54}{54} by applying the general principle to the case of the rectangular parallelopiped.

\Num{g2-3-n56}{56}{N}\textit{Skew surface-integrals}.---The integral $\iint d\sigma \times \omega$ may be called the skew surface-integral of $\omega.$ It is evidently a vector. For a closed surface bounding a space $dv$ infinitely small in all dimensions this integral reduces to $\nabla \times \omega dv,$ as is easily shown by reasoning like that of No.~\Go{g2-3-n55}{55}.

\Num{g2-3-n57}{57}{N}\Pg{g2-33}{33}\textit{Integration.}---If $dv$ represents an element of any space, and $d\sigma$ an element of the bounding surface,
\[\iiint \nabla . \omega dv = \iint \omega . d\sigma.\]
For the first member of this equation represents the sum of the surface-integrals of all the elements of the given space. We may regard this principle as affording a means of integration, since we may use it to reduce a triple integral (of a certain form) to a double integral.

The principle may also be expressed as follows:

The surface-integral of any vector function of position in space for a closed surface is equal to the volume-integral of the divergence of that function for the space enclosed.

\Num{g2-3-n58}{58}{N}\textit{Line-integrals.}---The integral $\int \omega . d\rho,$ in which $d\rho$ denotes the element of a line, is called the \textit{line-integral} of $\omega$ for that line. It is implied that one of the directions of the line is distinguished as positive. When the line is regarded as bounding a surface, that side of the surface will always be regarded as positive, on which the surface appears to be circumscribed counter-clockwise.

\Num{g2-3-n59}{59}{N}\textit{Integration.}---From No.~\Go{g2-3-n51}{51} we obtain directly
\[\int \nabla u . d\rho = u'' - u',\]
where the single and double accents distinguish the values relating to the beginning and end of the line.

In other words,---The line-integral of the derivative of any (continuous and single-valued) scalar function of position in space is equal to the difference of the values of the function at the extremities of the line. For a closed line the integral vanishes.

\Num{g2-3-n60}{60}{N}\textit{Integration.}---The following principle may be used to reduce double integrals of a certain form to simple integrals.

If $d\sigma$ represents an element of any surface, and $d\rho$ an element of the bounding line,
\[\iint \nabla \times \omega . d\sigma = \int \omega . d\rho.\]
In other words,---The line-integral of any vector function of position in space for a closed line is equal to the surface-integral of the curl of that function for any surface bounded by the line.

To prove this principle, we will consider the variation of the line-integral which is due to a variation in the closed line for which the integral is taken. We have, in the first place,
\[\begin{array}{@{}LRL@{}} & \delta \int \omega . d\rho = & \int \delta \omega . d\rho + \int \omega . \delta d\rho. \\\noalign{\vskip 6pt} \quad \text{But} & \omega . \delta \, d\rho = & d(\omega . \delta \rho) - d\omega . \delta \rho.\end{array}\]
Therefore, since $\int d(\omega . \delta \rho) = 0$ for a closed line,
\[\delta \int \omega . d\rho = \int \delta \omega . d\rho - \int d\omega . \delta \rho.\]
\PgD{g2-34}{34}\[\begin{array}{@{}LRLL@{}}\quad \text{Now} & \delta\omega = & \textstyle \sum \displaystyle \left[ \frac{d\omega}{dx}\delta x \right] = & \textstyle \sum \displaystyle \left[ \frac{d\omega}{dx} (i . \delta \rho) \right], \\\noalign{\vskip 6pt} \quad \text{and} & d\omega = & \textstyle \sum \displaystyle \left[ \frac{d\omega}{dx}dx \right] = & \textstyle \sum \displaystyle \left[ \frac{d\omega}{dx} (i . d\rho) \right],\end{array}\]
where the summation relates to the coordinate axes and connected quantities. Substituting these values in the preceding equation,
\[\delta \int \omega . d\rho = \int \textstyle \sum \displaystyle \left( (i . \delta \rho) \left( \frac{d\omega}{dx} . d\rho \right) - (i . d\rho) \left( \frac{d\omega}{dx} . \delta \rho \right) \right),\]
or by No.~\Go{g2-3-n30}{30},
\[\delta \int \omega . d\rho = \int \textstyle \sum \displaystyle \left[ i \times \frac{d\omega}{dx} \right] . [\delta\rho \times d\rho] = \int \nabla \times \omega . [\delta\rho \times d\rho].\]
But $\delta\rho \times d\rho$ represents an element of the surface generated by the motion of the element $d\rho,$ and the last member of the equation is the surface-integral of $\nabla \times \omega$ for the infinitesimal surface generated by the motion of the whole line. Hence, if we conceive of a closed curve passing gradually from an infinitesimal loop to any finite form, the differential of the line-integral of $\omega$ for that curve will be equal to the differential of the surface integral of $\nabla \times \omega$ for the surface generated: therefore, since both integrals commence with the value zero, they must always be equal to each other. Such a mode of generation will evidently apply to any surface closing any loop.

\Num{g2-3-n61}{61}{N}The line-integral of $\omega$ for a closed line bounding a plane surface $d\sigma$ infinitely small in all its dimensions is therefore
\[\nabla \times \omega . d\sigma.\]

This principle affords a definition of $\nabla \times \omega$ which is independent of any reference to coordinate axes. If we imagine a circle described about a fixed point to vary its orientation while keeping the same size, there will be a certain position of the circle for which the line-integral of $\omega$ will be a maximum, unless the line-integral vanishes for all positions of the circle. The axis of the circle in this position, drawn toward the side on which a positive motion in the circle appears counter-clockwise, gives the direction of $\nabla \times \omega,$ and the quotient of the integral divided by the area of the circle gives the magnitude of $\nabla \times \omega.$

\SubsH{g2-3-s8}{\textit{$\nabla$, $\nabla.,$ and $\nabla \times$ applied to Functions of Functions of Position.}}

\Num{g2-3-n62}{62}{N}A constant scalar factor after $\nabla$, $\nabla.,$ or $\nabla \times$ may be placed before the symbol.

\Num{g2-3-n63}{63}{N}If $f(u)$ denotes any scalar function of $u$, and $f'(u)$ the derived function,
\[\nabla f(u) = f'(u) \nabla u.\]
\Num{g2-3-n64}{64}{N}\Pg{g2-35}{35}If $u$ or $\omega$ is a function of several scalar or vector variables which are themselves functions of the position of a single point, the value of $\nabla u$ or $\nabla . \omega$ or $\nabla \times \omega$ will be equal to the sum of the values obtained by making successively all but each one of these variables constant.

\Num{g2-3-n65}{65}{N}By the use of this principle we easily derive the following identical equations:
\[\nabla (t + u) = \nabla t + \nabla u. \tag*{\EqT{g2-e-3-n65-1}(1)}\]
\[\nabla . (\tau + \omega) = \nabla . \tau + \nabla . \omega.\quad \nabla \times [\tau + \omega] = \nabla \times \tau + \nabla \times \omega. \tag*{\EqT{g2-e-3-n65-2}(2)}\]
\[\nabla (tu) = u \nabla t + t \nabla u. \tag*{\EqT{g2-e-3-n65-3}(3)}\]
\[\nabla . (u\omega) = \omega . \nabla u + u \nabla . \omega. \tag*{\EqT{g2-e-3-n65-4}(4)}\]
\[\nabla \times [u\omega] = u \nabla \times \omega - \omega \times \nabla u. \tag*{\EqT{g2-e-3-n65-5}(5)}\]
\[\nabla . [\tau \times \omega] = \omega . \nabla \times \tau - \tau . \nabla \times \omega. \tag*{\EqT{g2-e-3-n65-6}(6)}\]

The student will observe an analogy between these equations and the formulæ of multiplication. (In the last four equations the analogy appears most distinctly when we regard all the factors but one as constant.) Some of the more curious features of this analogy are due to the fact that the $\nabla$ contains implicitly the vectors $i$, $j$ and $k,$ which are to be multiplied into the following quantities.

\SubsH{g2-3-s9}{\textit{Combinations of the Operators $\nabla$, $\nabla.,$ and $\nabla \times .$}}

\Num{g2-3-n66}{66}{N}If $u$ is any scalar function of position in space,
\[\nabla \times \nabla u = 0,\]
as may be derived directly from the definitions of these operators.

\Num{g2-3-n67}{67}{N}Conversely, if $\omega$ is such a vector function of position in space that
\[\nabla \times \omega = 0,\]
$\omega$ is the derivative of a scalar function of position in space. This will appear from the following considerations:

The line-integral $\int \omega . d\rho$ will vanish for any closed line, since it may be expressed as the surface-integral of $\nabla \times \omega.$ (No.~\Go{g2-3-n60}{60}.) The line-integral taken from one given point $P'$ to another given point $P''$ is independent of the line between the points for which the integral is taken. (For, if two lines joining the same points gave different values, by reversing one we should obtain a closed line for which the integral would not vanish.) If we set $u$ equal to this line-integral, supposing $P''$ to be variable and $P'$ to be constant in position, $u$ will be a scalar function of the position of the point $P'',$ satisfying the condition $du = \omega . d\rho,$ or, by No.~\Go{g2-3-n51}{51}, $\nabla u = \omega.$ There will evidently be an infinite number of functions satisfying this condition, which will differ from one another by constant quantities.

\Pg{g2-36}{36}If the region for which $\nabla \times \omega = 0$ is unlimited, these functions will be single-valued. If the region is limited, but acyclic,\footnote{If every closed line within a given region can contract to a single point without breaking its continuity, or passing out of the region, the region is called \textit{acyclic}, otherwise \textit{cyclic.}\par A cyclic region may be made acyclic by diaphragms, which must then be regarded as forming part of the surface bounding the region, each diaphragm contributing its own area twice to that surface. This process may be used to reduce many-valued functions of position in space, having single-valued derivatives, to single-valued functions.\par When functions are mentioned or implied in the notation, the reader will always understand single-valued functions, unless the contrary is distinctly intimated, or the case is one in which the distinction is obviously immaterial. Diaphragms may be applied to bring functions naturally many-valued under the application of some of the following theorems, as Nos.~\Go{g2-3-n74}{74} ff.} the functions will still be single-valued and satisfy the condition $\nabla u = \omega$ within the same region. If the region is cyclic, we may determine functions satisfying the condition $\nabla u = \omega$ within the region, but they will not necessarily be single-valued.
\Num{g2-3-n68}{68}{N}If $\omega$ is any vector function of position in space, $\nabla . \nabla \times \omega = 0.$ This may be deduced directly from the definitions of No.~\Go{g2-3-n54}{54}.

The converse of this proposition will be proved hereafter.

\Num{g2-3-n69}{69}{N}If $u$ is any scalar function of position in space, we have by Nos.~\Go{g2-3-n52}{52} and \Go{g2-3-n54}{54}
\[\nabla . \nabla u = \left( \frac{d^2}{dx^2} + \frac{d^2}{dy^2} + \frac{d^2}{dz^2} \right)u.\]

\Num{g2-3-n70}{70}{N}\textit{Def.}---If $\omega$ is any vector function of position in space, we may define $\nabla . \nabla \omega$ by the equation
\[\nabla . \nabla \omega = \left( \frac{d^2}{dx^2} + \frac{d^2}{dy^2} + \frac{d^2}{dz^2} \right) \omega,\]
the expression $\nabla . \nabla$ being regarded, for the present at least, as a single operator when applied to a vector. (It will be remembered that no meaning has been attributed to $\nabla$ before a vector.) It should be noticed that if
\[\begin{aligned} \omega & = i\text{X} + j\text{Y} + k\text{Z}, \\ \nabla . \nabla \omega & = i\nabla . \nabla \text{X} + j\nabla . \nabla \text{Y} + k\nabla . \nabla \text{Z},\end{aligned}\]
that is, the operator $\nabla . \nabla$ applied to a vector affects separately its scalar components.

\Num{g2-3-n71}{71}{N}From the above definition with those of Nos.~\Go{g2-3-n52}{52} and \Go{g2-3-n54}{54} we may easily obtain
\[\nabla . \nabla \omega = \nabla \nabla . \omega - \nabla \times \nabla \times \omega.\]
The effect of the operator $\nabla . \nabla$ is therefore independent of the directions of the axes used in its definition.

\Num{g2-3-n72}{72}{N}The expression $-\tfrac{1}{6}a^2 \nabla . \nabla u$, where $a$ is any infinitesimal scalar, evidently represents the excess of the value of the scalar function $u$
\Pg{g2-37}{37}at the point considered above the average of its values at six points at the following vector distances: $ai$, $-ai$, $aj$, $-aj$, $ak$, $-ak.$ Since the directions of $i$, $j,$ and $k$ are immaterial (provided that they are at right angles to each other), the excess of the value of $u$ at the central point above its average value in a spherical surface of radius $a$ constructed about that point as the center will be represented by the same expression, $-\tfrac{1}{6}a^2 \nabla . \nabla u.$

Precisely the same is true of a vector function, if it is understood that the additions and subtractions implied in the terms \textit{average} and \textit{excess} are geometrical additions and subtractions.

Maxwell has called $- \nabla . \nabla u$ the \textit{concentration} of $u,$ whether $u$ is scalar or vector. We may call $\nabla . \nabla u$ (or $\nabla . \nabla \omega$), which is proportioned to the excess of the average value of the function in an infinitesimal spherical surface above the value at the center, the \textit{dispersion} of $u$ (or $\omega$).

\SubsH{g2-3-s10}{\textit{Transformation of Definite Integrals.}}

\Num{g2-3-n73}{73}{N}From the equations of No.~\Go{g2-3-n65}{65}, with the principles of integration of Nos.~\Go{g2-3-n57}{57}, \Go{g2-3-n59}{59}, and \Go{g2-3-n60}{60}, we may deduce various transformations of definite integrals, which are entirely analogous to those known in the scalar calculus under the name of \textit{integration by parts}. The following formulæ (like those of Nos.~\Go{g2-3-n57}{57}, \Go{g2-3-n59}{59}, and \Go{g2-3-n60}{60}) are written for the case of continuous values of the quantities (scalar and vector) to which the signs $\nabla$, $\nabla.,$ and $\nabla \times$ are applied. It is left to the student to complete the formulæ for cases of discontinuity in these values. The manner in which this is to be done may in each case be inferred from the nature of the formula itself. The most important discontinuities of scalars are those which occur at surfaces: in the case of vectors discontinuities at surfaces, at lines, and at points, should be considered.

\Num{g2-3-n74}{74}{N}From equation (\Go{g2-e-3-n65-3}{3}) we obtain
\[\int \nabla (tu) . d\rho = t''u'' - t'u' = \int u \nabla t. d\rho + \int t \nabla u . d\rho,\]
where the accents distinguish the quantities relating to the limits of the line-integrals. We are thus able to reduce a line-integral of the form $\int u \nabla t . d\rho$ to the form $-\int t \nabla u . d\rho$ with quantities free from the sign of integration.

\Num{g2-3-n75}{75}{N}From equation (\Go{g2-e-3-n65-5}{5}) we obtain
\[\iint \nabla \times (u\omega) . d\sigma = \int u \omega . d\rho = \iint u \nabla \times \omega . d\sigma - \iint \omega \times \nabla u . d\sigma,\]
where, as elsewhere in these equations, the line-integral relates to the boundary of the surface-integral.

From this, by substitution of $\nabla t$ for $\omega,$ we may derive as a particular case
\[\iint \nabla u \times \nabla t . d\sigma = \int u \nabla t . d\rho = -\int t \nabla u . d\rho.\]

\Num{g2-3-n76}{76}{N}\Pg{g2-38}{38}From equation (\Go{g2-e-3-n65-4}{4}) we obtain
\[\iiint \nabla . [u\omega]dv = \iint u \omega . d\sigma = \iiint \omega . \nabla u dv + \iiint u\nabla . \omega dv,\]
where, as elsewhere in these equations, the surface-integral relates to the boundary of the volume-integrals.

From this, by substitution of $\nabla t$ for $\omega,$ we derive as a particular case
\[\iiint \nabla t . \nabla u dv = \iint u \nabla t . d\sigma - \iiint u \nabla . \nabla t dv = \iint t \nabla u . d\sigma - \iiint t \nabla . \nabla u dv,\]
which is Green's Theorem. The substitution of $s\nabla t$ for $\omega$ gives the more general form of this theorem which is due to Thomson, viz.,
\[\begin{aligned} \iiint s \nabla t . \nabla u dv & = \iint us \nabla t . d\sigma - \iiint u \nabla . [s \nabla t]dv \\ & = \iint ts \nabla u . d\sigma - \iiint t \nabla . [s \nabla u] dv. \end{aligned}\]

\Num{g2-3-n77}{77}{N}From equation (\Go{g2-e-3-n65-6}{6}) we obtain
\[\iiint \nabla . [\tau \times \omega] dv = \iint \tau \times \omega . d\sigma = \iiint \omega . \nabla \times \tau dv - \iiint \tau . \nabla \times \omega dv.\]

A particular case is
\[\iiint \nabla u . \nabla \times \omega dv = \iint \omega \times \nabla u . d\sigma.\]

\SubsH{g2-3-s11}{\textit{Integration of Differential Equations.}}

\Num{g2-3-n78}{78}{N}If throughout any continuous space (or in all space)
\[\nabla u = 0,\]
then throughout the same space
\[u = \text{constant.}\]

\Num{g2-3-n79}{79}{N}If throughout any continuous space (or in all space) \[\nabla . \nabla u = 0,\] and in any finite part of that space, or in any finite surface in or bounding it,
\[\nabla u = 0,\]
then throughout the whole space
\[\nabla u = 0,\quad\text{and}\quad u = \text{constant.}\]

This will appear from the following considerations:

If $\nabla u = 0$ in any finite part of the space, $u$ is constant in that part.
If $u$ is not constant throughout, let us imagine a sphere situated principally in the part in which $u$ is constant, but projecting slightly into a part in which $u$ has a greater value, or else into a part in which $u$ has a less. The surface-integral of $\nabla u$ for the part of the spherical surface in the region where $u$ is constant will have the value zero: for the other part of the surface, the integral will be either greater than zero, or less than zero. Therefore the whole surface-integral for the spherical surface will not have the value zero, which is required by the general condition, $\nabla . \nabla u = 0.$

Again, if $\nabla u = 0$ only in a surface in or bounding the space in
\Pg{g2-39}{39}which $\nabla . \nabla u = 0$, $u$ will be constant in this surface, and the surface will be contiguous to a region in which $\nabla . \nabla u = 0$ and $u$ has a greater value than in the surface, or else a less value than in the surface. Let us imagine a sphere lying principally on the other side of the surface, but projecting slightly into this region, and let us particularly consider the surface-integral of $\nabla u$ for the small segment cut off by the surface $\nabla u = 0.$ The integral for that part of the surface of the segment which consists of part of the surface $\nabla u = 0$ will have the value zero, the integral for the spherical part will have a value either greater than zero or else less than zero. Therefore the integral for the whole surface of the segment cannot have the value zero, which is demanded by the general condition, $\nabla . \nabla u = 0.$

\Num{g2-3-n80}{80}{N}If throughout a certain space (which need not be continuous, and which may extend to infinity)
\[\nabla . \nabla u = 0,\]
and in all the bounding surfaces
\[u = \text{constant} = a,\]
and (in case the space extends to infinity) if at infinite distances within the space $u = a,$---then throughout the space
\[\nabla u = 0,\quad\text{and}\quad u = a.\]

For, if anywhere in the interior of the space $\nabla u$ has a value different from zero, we may find a point $P$ where such is the case, and where $u$ has a value $b$ different from $a,$---to fix our ideas we will say \textit{less}. Imagine a surface enclosing all of the space in which $u < b.$ (This must be possible, since that part of the space does not reach to infinity.) The surface-integral of $\nabla u$ for this surface has the value zero in virtue of the general condition $\nabla . \nabla u = 0.$ But, from the manner in which the surface is defined, no part of the integral can be negative. Therefore no part of the integral can be positive, and the supposition made with respect to the point $P$ is untenable. That the supposition that $b > a$ is untenable may be shown in a similar manner. Therefore the value of $u$ is constant.

This proposition may be generalized by substituting the condition $\nabla . [t\nabla u] = 0$ for $\nabla . \nabla u = 0$, $t$ denoting any positive (or any negative) scalar function of position in space. The conclusion would be the same, and the demonstration similar.

\Num{g2-3-n81}{81}{N}If throughout a certain space (which need not be continuous, and which may extend to infinity)
\[\nabla . \nabla u = 0,\]
and in all the bounding surfaces the normal component of $\nabla u$ vanishes, and at infinite distances within the space (if such there are) $r^2 \frac{du}{dr} = 0,$
\Pg{g2-40}{40}where $r$ denotes the distance from a fixed origin, then throughout the space
\[\nabla u = 0,\]
and in each continuous portion of the same
\[u = \text{constant.}\]

For, if anywhere in the space in question $\nabla u$ has a value different from zero, let it have such a value at a point $P,$ and let $u$ be there equal to $b.$ Imagine a spherical surface about the above-mentioned origin as center, enclosing the point $P,$ and with a radius $r.$ Consider that portion of the space to which the theorem relates which is within the sphere and in which $u < b.$ The surface integral of $\nabla u$ for this space is equal to zero in virtue of the general condition $\nabla . \nabla u = 0.$ That part of the integral (if any) which relates to a portion of the spherical surface has a value numerically not greater than $4 \pi r^2 \left( \frac{du}{dr} \right)',$ where $\left( \frac{du}{dr} \right)'$ denotes the greatest numerical value of $\frac{du}{dr}$ in the portion of the spherical surface considered. Hence, the value of this part of the surface-integral may be made less (numerically) than any assignable quantity by giving to $r$ a sufficiently great value. Hence, the other part of the surface-integral (viz., that relating to the surface in which $u = b,$ and to the boundary of the space to which the theorem relates) may be given a value differing from zero by less than any assignable quantity. But no part of the integral relating to this surface can be negative. Therefore no part can be positive, and the supposition relative to the point $P$ is untenable.

This proposition also may be generalized by substituting $\nabla . [t\nabla u] = 0$ for $\nabla . \nabla u = 0,$ and $tr^2 \frac{du}{dr} = 0$ for $r^2 \frac{du}{dr} = 0.$

\Num{g2-3-n82}{82}{N}If throughout any continuous space (or in all space)
\[\nabla t = \nabla u,\]
then throughout the same space
\[t = u + \text{const.}\]
The truth of this and the three following theorems will be apparent if we consider the difference $t - u.$

\Num{g2-3-n83}{83}{N}If throughout any continuous space (or in all space)
\[\nabla . \nabla t = \nabla . \nabla u,\]
and in any finite part of that space, or in any finite surface in or bounding it,
\[\nabla t = \nabla u,\]
then throughout the whole space
\[\nabla t = \nabla u,\quad\text{and}\quad t = u + \text{const.}\]

\Num{g2-3-n84}{84}{N}\Pg{g2-41}{41}If throughout a certain space (which need not be continuous, and which may extend to infinity)
\[\nabla . \nabla t = \nabla . \nabla u,\]
and in all the bounding surfaces
\[t = u,\]
and at infinite distances within the space (if such there are)
\[t = u,\]
then throughout the space
\[t = u.\]

\Num{g2-3-n85}{85}{N}If throughout a certain space (which need not be continuous, and which may extend to infinity)
\[\nabla . \nabla t = \nabla . \nabla u,\]
and in all the bounding surfaces the normal components of $\nabla t$ and $\nabla u$ are equal, and at infinite distances within the space (if such there are) $r^2 \left( \frac{dt}{dr} - \frac{du}{dr} \right) = 0,$ where $r$ denotes the distance from some fixed origin,---then throughout the space
\[\nabla t = \nabla u,\]
and in each continuous part of which the space consists
\[t - u = \text{constant.}\]

\Num{g2-3-n86}{86}{N}If throughout any continuous space (or in all space)
\[\nabla \times \tau = \nabla \times \omega\quad\text{and}\quad \nabla . \tau = \nabla . \omega,\]
and in any finite part of that space, or in any finite surface in or bounding it,
\[\tau = \omega,\]
then throughout the whole space
\[\tau = \omega.\]

For, since $\nabla \times (\tau - \omega) = 0,$ we may set $\nabla u = \tau - \omega,$ making the space acyclic (if necessary) by diaphragms. Then in the whole space $u$ is single-valued and $\nabla . \nabla u = 0,$ and in a part of the space, or in a surface in or bounding it, $\nabla u = 0.$ Hence throughout the space $\nabla u = \tau - \omega = 0.$

\Num{g2-3-n87}{87}{N}If throughout an aperiphractic\footnote{If a space encloses within itself another space, it is called \textit{periphractic}, otherwise \textit{aperiphractic}.} space contained within finite boundaries but not necessarily continuous
\[\nabla \times \tau = \nabla \times \omega\quad\text{and}\quad \nabla . \tau = \nabla . \omega,\]
and in all the bounding surfaces the tangential components of $\tau$ and $\omega$ are equal, then throughout the space
\[\tau = \omega.\]

It is evidently sufficient to prove this proposition for a continuous space. Setting $\nabla u = \tau - \omega,$ we have $\nabla . \nabla u = 0$ for the whole space,
\Pg{g2-42}{42}and $u = \text{constant}$ for its boundary, which will be a single surface for a continuous aperiphractic space. Hence throughout the space
\[\nabla u = \tau - \omega = 0.\]

\Num{g2-3-n88}{88}{N}If throughout an acyclic space contained within finite boundaries but not necessarily continuous
\[\nabla \times \tau = \nabla \times \omega\quad\text{and}\quad \nabla . \tau = \nabla . \omega,\]
and in all the bounding surfaces the normal components of $\tau$ and $\omega$ are equal, then throughout the whole space
\[\tau = \omega.\]

Setting $\nabla u = \tau - \omega,$ we have $\nabla . \nabla u = 0$ throughout the space, and the normal component of $\nabla u$ at the boundary equal to zero. Hence throughout the whole space $\nabla u = \tau - \omega = 0.$

\Num{g2-3-n89}{89}{N}If throughout a certain space (which need not be continuous, and which may extend to infinity)
\[\nabla . \nabla \tau = \nabla . \nabla \omega\]
and in all the bounding surfaces
\[\tau = \omega,\]
and at infinite distances within the space (if such there are)
\[\tau = \omega,\]
then throughout the whole space
\[\tau = \omega.\]
This will be apparent if we consider separately each of the scalar components of $\tau$ and $\omega.$

\SubsH{g2-3-s12}{\textit{Minimum Values of the Volume-integral $\iiint u \omega . \omega dv.$}\\ (\textit{Thomson's Theorems.})}

\Num{g2-3-n90}{90}{N}Let it be required to determine for a certain space a vector function of position $\omega$ subject to certain conditions (to be specified hereafter), so that the volume-integral
\[\iiint u \omega . \omega dv\]
for that space shall have a minimum value, $u$ denoting a given positive scalar function of position.

$a$. In the first place, let the vector $\omega$ be subject to the conditions that $\nabla . \omega$ is given within the space, and that the normal component of $\omega$ is given for the bounding surface. (This component must of course be such that the surface-integral of $\omega$ shall be equal to the volume-integral $\int \nabla . \omega dv.$ If the space is not continuous, this must be true of each continuous portion of it. See No.~\Go{g2-3-n57}{57}.) The solution is that $\nabla \times (u \omega) = 0,$ or more generally, that the line-integral of $u\omega$ for any closed curve in the space shall vanish.

\Pg{g2-43}{43}The existence of the minimum requires that
\[\iiint u \omega . \delta \omega dv = 0,\]
while $\delta \omega$ is subject to the limitation that
\[\nabla . \delta \omega = 0,\]
and that the normal component of $\delta \omega$ at the bounding surface vanishes. To prove that the line-integral of $u \omega$ vanishes for any closed curve within the space, let us imagine the curve to be surrounded by an infinitely slender tube of normal section $dz,$ which may be either constant or variable. We may satisfy the equation $\nabla . \delta \omega = 0$ by making $\delta \omega = 0$ outside of the tube, and $\delta \omega\,dz = \delta a \frac{d\rho}{ds}$ within it, $\delta a$ denoting an arbitrary infinitesimal constant, $\rho$ the position-vector, and $ds$ an element of the length of the tube or closed curve. We have then
\[\iiint u \omega . \delta \omega \, dv = \int u \omega . \delta \omega \, dz \, ds = \int u \omega . d\rho \, \delta a = \delta a \int u \omega . d\rho = 0,\]
\begin{flalign*}&\text{whence}&& \int u \omega . d\rho = 0. &&\tag*{\EqT{g2-e-3-n90-qxexdx}\textsc{q.e.d.}}\end{flalign*}
We may express this result by saying that $u \omega$ is the derivative of a single-valued scalar function of position in space. (See No.~\Go{g2-3-n67}{67}.)

If for certain parts of the surface the normal component of $\omega$ is not given for each point, but only the surface-integral of $\omega$ for each such part, then the above reasoning will apply not only to closed curves, but also to curves commencing and ending in such a part of the surface. The primitive of $u \omega$ will then have a constant value in each such part.

If the space extends to infinity and there is no special condition respecting the value of $\omega$ at infinite distances, the primitive of $u \omega$ will have a constant value at infinite distances within the space or within each separate continuous part of it.

If we except those cases in which the problem has no definite meaning because the data are such that the integral $\int u \omega . \omega \, dv$ must be infinite, it is evident that a minimum must always exist, and (on account of the quadratic form of the integral) that it is unique. That the conditions just found are sufficient to insure this minimum, is evident from the consideration that any allowable values of $\delta \omega$ may be made up of such values as we have supposed. Therefore, there will be one and only one vector function of position in space which satisfies these conditions together with those enumerated at the beginning of this number.

$b$. In the second place, let the vector $\omega$ be subject to the conditions that $\nabla \times \omega$ is given throughout the space, and that the tangential component of $\omega$ is given at the bounding surface. The solution is that
\[\nabla . [u \omega] = 0,\]
\Pg{g2-44}{44}and, if the space is periphractic, that the surface-integral of $u \omega$ vanishes for each of the bounding surfaces.

The existence of the minimum requires that
\[\iiint u\omega . \delta \omega \, dv = 0,\]
while $\delta\omega$ is subject to the conditions that
\[\nabla \times \delta \omega = 0,\]
and that the tangential component of $\delta \omega$ in the bounding surface vanishes. In virtue of these conditions we may set
\[\delta \omega = \nabla \delta q,\]
where $\delta q$ is an arbitrary infinitesimal scalar function of position, subject only to the condition that it is constant in each of the bounding surfaces. (See No.~\Go{g2-3-n67}{67}.) By substitution of this value we obtain
\[\iiint u \omega . \nabla \, \delta q \, dv = 0,\]
or integrating by parts (No.~\Go{g2-3-n76}{76})
\[\iint u \omega . d\sigma \, \delta q - \iiint \nabla . [u \omega] \delta q \, dv = 0.\]
Since $\delta q$ is arbitrary in the volume-integral, we have throughout the whole space
\[\nabla . [u \omega] = 0;\]
and since $\delta q$ has an arbitrary constant value in each of the bounding surfaces (if the boundary of the space consists of separate parts), we have for each such part
\[\iint u \omega . d\sigma = 0.\]

\SubsH{g2-3-s13}{\textit{Potentials, Newtonians, Laplacians.}}

\Num{g2-3-n91}{91}{N}\textit{Def.}---If $u'$ is the scalar quantity of something situated at a certain point $\rho ',$ the \textit{potential} of $u'$ for any point $\rho$ is a scalar function of $\rho,$ defined by the equation
\[\text{pot } u' = \frac{u'}{[\rho ' - \rho]_{0}},\]
and the Newtonian of $u'$ for any point $\rho$ is a vector function of $\rho$ defined by the equation
\[\text{new } u' = \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} u'.\]

Again, if $\omega '$ is the vector representing the quantity and direction of something situated at the point $\rho ',$ the potential and the Laplacian of $\omega '$ for any point $\rho$ are vector functions of $\rho$ defined by the equations
\[\begin{aligned} \text{pot } \omega ' & = \frac{\omega '}{[\rho ' - \rho]_{0}}, \\ \text{lap } \omega ' & = \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} \times \omega '. \end{aligned}\]
\Num{g2-3-n92}{92}{N}\Pg{g2-45}{45}If $u$ or $\omega$ is a scalar or vector function of position in space, we may write $\text{Pot } u$, $\text{New } u$, $\text{Pot } \omega$, $\text{Lap } \omega$ for the volume-integrals of $\text{pot } u',$ etc., taken as functions of $\rho '$; i.e., we may set
\[\begin{array}{@{}RRL@{}}\text{Pot } u & = \iiint \text{pot } u' dv' & = \iiint \frac{u'}{[\rho ' - \rho]_{0}}dv', \\\noalign{\vskip 6pt} \text{New } u & = \iiint \text{new } u' dv' & = \iiint \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} u' \, dv', \\\noalign{\vskip 6pt} \text{Pot } \omega & = \iiint \text{pot } \omega ' dv' & = \iiint \frac{\omega '}{[\rho ' - \rho]_{0}}dv', \\\noalign{\vskip 6pt} \text{Lap } \omega & = \iiint \text{lap } \omega ' dv' & = \iiint \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} \times \omega ' \, dv',\end{array}\]
where the $\rho$ is to be regarded as constant in the integration. This extends over all space, or wherever the $u'$ or $\omega '$ have any values other than zero. These integrals may themselves be called (integral) potentials, Newtonians, and Laplacians.
\begin{flalign*}&\text{\NumT{g2-3-n93}{93}{N}}&& \frac{d \text{ Pot } u}{dx} = \text{Pot }\frac{du}{dx},\quad \frac{d\text{ Pot }\omega}{dx} = \text{Pot }\frac{d\omega}{dx}. &&\end{flalign*}
This will be evident with respect both to scalar and to vector functions, if we suppose that when we differentiate the potential with respect to $x$ (thus varying the position of the point for which the potential is taken) each element of volume $dv'$ in the implied integral remains fixed, \textit{not in absolute position}, but in position relative to the point for which the potential is taken. This supposition is evidently allowable whenever the integration indicated by the symbol $\text{Pot}$ tends to a definite limit when the limits of integration are indefinitely extended.

Since we may substitute $y$ and $z$ for $x$ in the preceding formula, and since a constant factor of any kind may be introduced under the sign of integration, we have
\[\begin{aligned} \nabla \text{ Pot } u & = \text{ Pot } \nabla u,\\ \nabla . \text{ Pot } \omega & = \text{ Pot } \nabla . \omega, \\ \nabla \times \text{ Pot } \omega & = \text{ Pot } \nabla \times \omega, \\ \nabla . \nabla \text{ Pot } u & = \text{ Pot } \nabla . \nabla u, \\ \nabla . \nabla \text{ Pot } \omega & = \text{ Pot } \nabla . \nabla \omega, \end{aligned}\]
i.e., the symbols $\nabla$, $\nabla .$, $\nabla \times$, $\nabla . \nabla$ may be applied indifferently before or after the sign $\text{Pot} .$

Yet a certain restriction is to be observed. When the operation of taking the (integral) potential does not give a definite finite value, the first members of these equations are to be regarded as entirely indeterminate, but the second members may have perfectly definite values. This would be the case, for example, if $u$ or $\omega$ had a constant value throughout all space. It might seem harmless to set an indefinite expression equal to a definite, but it would be dangerous, since
\Pg{g2-46}{46}we might with equal right set the indefinite expression equal to other definite expressions, and then be misled into supposing these definite expressions to be equal to one another. It will be safe to say that the above equations will hold, \textit{provided that the potential of $u$ or $\omega$ has a definite value}. It will be observed that whenever $\text{Pot } u$ or $\text{Pot } \omega$ has a definite value \textit{in general} (i.e., with the possible exception of certain points, lines, and surfaces),\footnote{Whenever it is said that a function of position in space has a definite value \textit{in general}, this phrase is to be understood as explained above. The term definite is intended to exclude both indeterminate and infinite values.} the first members of all these equations will have definite values in general, and therefore the second members of the equation, being necessarily equal to the first members, when these have definite values, will also have definite values in general.
\Num{g2-3-n94}{94}{N}Again, whenever $\text{Pot }u$ has a definite value we may write
\[\nabla \text{Pot } u = \nabla \iiint \frac{u'}{r} dv' = \iiint \nabla \frac{1}{r} u' \, dv',\]
where $r$ stands for $[\rho ' - \rho]_{0}.$ But
\[\nabla \frac{1}{r} = \frac{\rho ' - \rho}{r^3},\]
\begin{flalign*}&\text{whence}&& \nabla \text{Pot } u = \text{New } u. &&\end{flalign*}

Moreover, $\text{New } u$ will in general have a definite value, if $\text{Pot } u$ has.

\Num{g2-3-n95}{95}{N}In like manner, whenever $\text{Pot } \omega$ has a definite value,
\[\nabla \times \text{Pot } \omega = \nabla \times \iiint \frac{\omega '}{r} dv' = \iiint \nabla \times \frac{\omega '}{r} dv' = \iiint \nabla \frac{1}{r} \times \omega ' \, dv'.\]

Substituting the value of $\nabla \frac{1}{r}$ given above we have
\[\nabla \times \text{Pot } \omega = \text{Lap } \omega.\]

$\text{Lap } \omega$ will have a definite value in general whenever $\text{Pot } \omega$ has.

\Num{g2-3-n96}{96}{N}Hence, with the aid of No.~\Go{g2-3-n93}{93}, we obtain
\[\begin{aligned} \nabla \times \text{Lap } \omega & = \text{Lap } \nabla \times \omega, \\ \nabla . \text{Lap } \omega & = 0, \end{aligned}\]
whenever $\text{Pot } \omega$ has a definite value.

\Num{g2-3-n97}{97}{N}By the method of No.~\Go{g2-3-n93}{93} we obtain
\[\nabla . \text{New } u = \nabla . \iiint \frac{\rho ' - \rho}{r^3}u' \, dv' = \iiint \nabla u' . \frac{\rho ' - \rho}{r^3}dv'.\]
To find the value of this integral, we may regard the point $\rho,$ which is constant in the integration, as the center of polar coordinates. Then $r$ becomes the radius vector of the point $\rho ',$ and we may set
\[dv' = r^2 \, dq \, dr,\]
\Pg{g2-47}{47}where $r^2 dq$ is the element of a spherical surface having center at $\rho$ and radius $r.$ We may also set
\[\nabla u' . \frac{\rho ' - \rho}{r} = \frac{du'}{dr}.\]
We thus obtain
\[\nabla . \text{New } u = \iiint \frac{du'}{dr}dq \, dr = 4\pi \int \frac{d\bar u'}{dr} dr = 4\pi \bar u'_{r = \infty} - 4\pi \bar u'_{r= 0},\]
where $\bar u$ denotes the average value of $u$ in a spherical surface of radius $r$ about the point $\rho$ as center.

Now if $\text{Pot } u$ has in general a definite value, we must have $\bar u' = 0$ for $r = \infty .$ Also, $\nabla . \text{New } u$ will have in general a definite value. For $r = 0,$ the value of $\bar u'$ is evidently $u.$ We have, therefore,
\[\begin{array}{@{}RL@{}}\nabla . \text{New } u & = -4\pi u, \\\noalign{\vskip 2pt} \nabla . \nabla \text{Pot } u & = -4\pi u.\footnotemark\end{array}\footnotetext{Better thus: $\begin{aligned} \nabla . \nabla \text{Pot } u = \iiint \frac{1}{r}\nabla . \nabla u \, dv = \iiint \nabla . \left( \frac{1}{r} \nabla u \right)dv - \iiint \nabla . \left( u \nabla \frac{1}{r} \right)dv \\ + \iiint u\nabla . \nabla \frac{1}{r}dv = -\iint u \nabla \frac{1}{r} . d\sigma = -4\pi u. \end{aligned}$ [Note in Gibbs's hand.]}\]
\Num{g2-3-n98}{98}{N}If $\text{Pot } \omega$ has in general a definite value,
\[\begin{aligned} \nabla . \nabla \text{Pot } \omega & = \nabla . \nabla \text{Pot } [ui + vj + wk] \\ & = \nabla . \nabla \text{Pot } ui + \nabla . \nabla \text{Pot } vj + \nabla . \nabla \text{Pot } wk \\ & = -4\pi ui - 4\pi vj - 4\pi wk \\ & = -4\pi \omega. \end{aligned}\]
Hence, by No.~\Go{g2-3-n71}{71},
\[\nabla \times \nabla \times \text{Pot } \omega - \nabla \nabla . \text{Pot } \omega = 4\pi \omega.\]
\begin{flalign*}&\text{That is,}&& \text{Lap } \nabla \times \omega - \text{New } \nabla . \omega = 4\pi \omega. &&\end{flalign*}

If we set
\[\omega_{1} = \frac{1}{4\pi} \text{Lap } \nabla \times \omega,\quad \omega_{2} = \frac{-1}{4\pi} \text{New } \nabla . \omega,\]
\begin{flalign*}&\text{we have}&& \omega = \omega_{1} + \omega_{2}, &&\end{flalign*}
where $\omega_{1}$ and $\omega_{2}$ are such functions of position that $\nabla . \omega_{1} = 0,$ and $\nabla \times \omega_{2} = 0.$ This is expressed by saying that $\omega_{1}$ is \textit{solenoidal}, and $\omega_{2}$ \textit{irrotational}. $\text{Pot } \omega_{1}$ and $\text{Pot } \omega_{2},$ like $\text{Pot } \omega,$ will have in general definite values.

It is worth while to notice that there is only one way in which a vector function of position in space having a definite potential can be thus divided into solenoidal and irrotational parts having definite potentials. For if $\omega_{1} + \epsilon$, $\, \omega_{2} - \epsilon$ are two other such parts,
\[\nabla . \epsilon = 0\quad\text{and}\quad \nabla \times \epsilon = 0.\]
Moreover, $\text{Pot } \epsilon$ has in general a definite value, and therefore
\[\epsilon = \frac{1}{4\pi} \text{Lap } \nabla \times \epsilon - \frac{1}{4\pi} \text{New } \nabla . \epsilon = 0. \tag*{\EqT{g2-e-3-n98-qxexdx}\textsc{q.e.d.}}\]

\Num{g2-3-n99}{99}{N}\Pg{g2-48}{48}To assist the memory of the student, some of the principal results of Nos.~\Go{g2-3-n93}{93}--\Go{g2-3-n98}{98} may be expressed as follows:

Let $\omega_{1}$ be any solenoidal vector function of position in space, $\omega_{2}$ any irrotational vector function, and $u$ any scalar function, satisfying the conditions that their potentials have in general definite values.

With respect to the solenoidal function $\omega_{1}$, $\frac{1}{4\pi} \text{Lap}$ and $\nabla \times$ are inverse operators; i.e.,
\[\frac{1}{4\pi} \text{Lap } \nabla \times \omega_{1} = \nabla \times \frac{1}{4\pi} \text{Lap } \omega_{1} = \omega_{1}.\]
Applied to the irrotational function $\omega_{2},$ either of these operators gives zero; i.e.,
\[\text{Lap } \omega_{2} = 0,\quad \nabla \times \omega_{2} = 0.\]

With respect to the irrotational function $\omega_{2},$ or the scalar function $u$, $\frac{1}{4\pi} \text{New}$ and $- \nabla .$ are inverse operators; i.e.,
\[-\frac{1}{4\pi} \text{New } \nabla . \omega_{2} = \omega_{2},\quad -\nabla . \frac{1}{4\pi} \text{New } u = u.\]
Applied to the solenoidal function $\omega_{1},$ the operator $\nabla .$ gives zero; i.e.
\[\nabla . \omega_{1} = 0.\]

Since the most general form of a vector function having in general a definite potential may be written $\omega_{1} + \omega_{2},$ the effect of these operators on such a function needs no especial mention.

With respect to the solenoidal function $\omega_{1}$, $\frac{1}{4\pi} \text{Pot }$ and $\nabla \times \nabla \times$ are inverse operators; i.e.,
\[\frac{1}{4\pi} \text{Pot } \nabla \times \nabla \times \omega_{1} = \nabla \times \frac{1}{4\pi} \text{Pot } \nabla \times \omega_{1} = \nabla \times \nabla \times \frac{1}{4\pi} \text{Pot } \omega_{1} = \omega_{1}.\]

With respect to the irrotational function $\omega_{2}$, $\frac{1}{4\pi} \text{Pot }$ and $- \nabla \nabla .$ are inverse operators; i.e.,
\[- \frac{1}{4\pi} \text{Pot } \nabla \nabla . \omega_{2} = - \nabla \frac{1}{4\pi} \text{Pot } \nabla . \omega_{2} = - \nabla \nabla . \frac{1}{4\pi} \text{Pot } \omega_{2} = \omega_{2}.\]

With respect to any scalar or vector function having in general a definite potential $\frac{1}{4\pi} \text{Pot}$ and $- \nabla . \nabla$ are inverse operators; i.e.,
\[\begin{aligned} - \frac{1}{4\pi} \text{Pot } \nabla . \nabla u & = - \nabla . \frac{1}{4\pi} \text{Pot } \nabla u = - \nabla . \nabla \frac{1}{4\pi} \text{Pot } u = u, \\ - \frac{1}{4\pi} \text{Pot } \nabla . \nabla [\omega_{1} + \omega_{2}] & = - \nabla . \nabla \frac{1}{4\pi} \text{Pot } [\omega_{1} + \omega_{2}] = \omega_{1} + \omega_{2}.\end{aligned}\]

With respect to the solenoidal function $\omega_{1}$, $-\nabla . \nabla$ and $\nabla \times \nabla \times$ are equivalent; with respect to the irrotational function $\omega_{2}$ $\nabla . \nabla$ and $\nabla \nabla .$ are equivalent; i.e.,
\[- \nabla . \nabla \omega_{1} = \nabla \times \nabla \times \omega_{1},\quad \nabla . \nabla \omega_{2} = \nabla \nabla . \omega_{2}.\]

\Num{g2-3-n100}{100}{N}\Pg{g2-49}{49}\textit{On the interpretation of the preceding formulæ.}--- Infinite values of the quantity which occurs in a volume-integral as the coefficient of the element of volume will not necessarily make the value of the integral infinite, when they are confined to certain surfaces, lines, or points. Yet these surfaces, lines, or points may contribute a certain finite amount to the value of the volume-integral, which must be separately calculated, and in the case of surfaces or lines is naturally expressed as a surface- or line-integral. Such cases are easily treated by substituting for the surface, line, or point, a very thin shell, or filament, or a solid very small in all dimensions, within which the function may be supposed to have a very large value.

The only cases which we shall here consider in detail are those of surfaces at which the functions of position ($u$ or $\omega$) are discontinuous, and the values of $\nabla u$, $\nabla \times \omega$, $\nabla . \omega$ thus become infinite. Let the function $u$ have the value $u_{1}$ on the side of the surface which we regard as the negative, and the value $u_{2}$ on the positive side. Let $\Delta u = u_{2} - u_{1}.$ If we substitute for the surface a shell of very small thickness $a,$ within which the value of $u$ varies uniformly as we pass through the shell, we shall have $\nabla u = \nu \frac{\nabla u}{a}$ within the shell, $\nu$ denoting a unit normal on the positive side of the surface. The elements of volume which compose the shell may be expressed by $a[d\sigma]_{0},$ where $[d\sigma]_{0}$ is the magnitude of an element of the surface, $d\sigma$ being the vector element. Hence,
\[\nabla u dv = \nu \Delta u [d\sigma]_{0} = \Delta u \, d\sigma.\]

Hence, when there are surfaces at which the values of $u$ are discontinuous, the full value of $\text{Pot }\nabla u$ should always be understood as including the surface-integral
\[\iint \frac{\Delta u'}{[\rho ' - \rho]_{0}} d\sigma '\]
relating to such surfaces. ($\Delta u'$ and $d\sigma '$ are accented in the formula to indicate that they relate to the point $\rho '.$)

In the case of a vector function which is discontinuous at a surface, the expressions $\nabla . \omega \, dv$ and $\nabla \times \omega \, dv,$ relating to the element of the shell which we substitute for the surface of discontinuity, are easily transformed by the principle that these expressions are the direct and skew surface-integrals of $\omega$ for the element of the shell. (See Nos.~\Go{g2-3-n55}{55}, \Go{g2-3-n56}{56}.) The part of the surface-integrals relating to the edge of the element may evidently be neglected, and we shall have
\[\begin{aligned} \nabla . \omega \, dv & = \omega_{2} . d\sigma - \omega_{1} . d\sigma = \Delta \omega . d\sigma, \\ \nabla \times \omega \, dv & = d\sigma \times \omega_{2} - d\sigma \times \omega_{1} = d\sigma \times \Delta \omega. \end{aligned}\]

\Pg{g2-50}{50}Whenever, therefore, $\omega$ is discontinuous at surfaces, the expressions $\text{Pot }\nabla . \omega$ and $\text{New } \nabla . \omega$ must be regarded as implicitly including the surface-integrals
\[\iint \frac{1}{[\rho ' - \rho]_{0}} \Delta \omega ' . d\sigma '\quad\text{and}\quad \iint \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3}\Delta \omega ' . d\sigma '\]
respectively, relating to such surfaces, and the expressions $\text{Pot } \nabla \times \omega$ and $\text{Lap } \nabla \times \omega$ as including the surface-integrals
\[\iint \frac{1}{[\rho ' - \rho]_{0}} d\sigma ' \times \Delta \omega '\quad\text{and}\quad \iint \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} \times [d\sigma ' \times \Delta \omega ']\]
respectively, relating to such surfaces.

\Num{g2-3-n101}{101}{N}We have already seen that if $\omega$ is the curl of any vector function of position, $\nabla . \omega = 0.$ (No.~\Go{g2-3-n68}{68}.) The converse is evidently true, whenever the equation $\nabla . \omega = 0$ holds throughout all space, and $\omega$ has in general a definite potential; for then
\[\omega = \nabla \times \frac{1}{4\pi} \text{Lap }\omega.\]

Again, if $\nabla . \omega = 0$ within any aperiphractic space $\text{A},$ contained within finite boundaries, we may suppose that space to be enclosed by a shell $\text{B}$ having its inner surface coincident with the surface of $\text{A}.$ We may imagine a function of position $\omega ',$ such that $\omega ' = \omega$ in $\text{A}$, $\omega ' = 0$ outside of the shell $\text{B},$ and the integral $\iiint \omega ' . \omega ' dv$ for $\text{B}$ has the least value consistent with the conditions that the normal component of $\omega '$ at the outer surface is zero, and at the inner surface is equal to that of $\omega,$ and that in the shell $\nabla . \omega ' = 0$ (compare No.~\Go{g2-3-n90}{90}). Then $\nabla . \omega ' = 0$ throughout all space, and the potential of $\omega '$ will have in general a definite value. Hence,
\[\omega ' = \nabla \times \frac{1}{4\pi} \text{Lap } \omega ',\]
and $\omega$ will have the same value within the space $\text{A}.$\footnote{[Up to here printed in 1881, from here on in 1884.]}\Num{g2-3-n102}{102}{N}\textit{Def.}---If $\omega$ is a vector function of position in space, the \textit{Maxwellian}\footnote{The frequent occurrence of the integral in Maxwell's \textit{Treatise on Electricity and Magnetism} has suggested this name.} of $\omega$ is a scalar function of position defined by the equation
\[\text{Max } \omega = \iiint \frac{\rho ' - \rho}{[\rho ' - \rho]_{0}^3} . \omega ' \, dv'.\]
(Compare No.~\Go{g2-3-n92}{92}.) From this definition the following properties are easily derived. It is supposed that the functions $\omega$ and $u$ are such that their potentials have in general definite values.
\[\begin{aligned} \text{Max } \omega & = \nabla . \text{Pot } \omega = \text{Pot } \nabla . \omega, \\ \nabla \text{Max } \omega & = \nabla \nabla . \text{Pot } \omega = \text{New } \nabla . \omega, \\ \text{Max } \nabla u & = -4\pi u, \\ 4\pi \omega & = \nabla \times \text{Lap } \omega - \nabla \text{Max } \omega. \end{aligned}\]
\Pg{g2-51}{51}If the values of $\text{Lap Lap } \omega$, $\text{New Max } \omega,$ and $\text{Max New } u$ are in general definite, we may add
\[\begin{aligned} 4\pi \, \text{Pot } \omega & = \text{Lap Lap } \omega - \text{New Max } \omega, \\ 4\pi \, \text{Pot } u & = -\text{Max New } u. \end{aligned}\]

In other words: The Maxwellian is the divergence of the potential, $- \frac{\text{Max}}{4\pi}$ and $\nabla$ are inverse operators for scalars and irrotational vectors, for vectors in general $-\frac{1}{4\pi} \nabla \text{Max}$ is an operator which separates the irrotational from the solenoidal part. For scalars and irrotational vectors, $\frac{-1}{4\pi} \text{Max New}$ and $\frac{-1}{4\pi} \text{New Max}$ give the potential, for solenoidal vectors $\frac{1}{4\pi} \text{Lap Lap}$ gives the potential, for vectors in general $\frac{-1}{4\pi} \text{New Max}$ gives the potential of the irrotational part, and $\frac{1}{4\pi}\text{Lap Lap}$ the potential of the solenoidal part.

\Num{g2-3-n103}{103}{N}\textit{Def.}---The following double volume-integrals are of frequent occurrence in physical problems. They are all scalar quantities, and none of them functions of position in space, as are the single volume-integrals which we have been considering. The integrations extend over all space, or as far as the expression to be integrated has values other than zero.

The \textit{mutual potential}, or \textit{potential product}, of two scalar functions of position in space is defined by the equation
\[\text{Pot}(u, w) = \iiint \iiint \frac{uw'}{r}dv \, dv' = \iiint u \text{Pot } w \, dv = \iiint w \text{Pot } u \, dv.\]
In the double volume-integral, $r$ is the distance between the two elements of volume, and $u$ relates to $dv$ as $w'$ to $dv'.$

The \textit{mutual potential}, or \textit{potential product}, of two vector functions of position in space is defined by the equation
\[\text{Pot}(\phi, \omega) = \iiint \iiint \frac{\phi . \omega '}{r}dv \, dv' = \iiint \phi . \text{Pot } \omega \, dv = \iiint \omega . \text{Pot } \phi \, dv.\]

The \textit{mutual Laplacian}, or \textit{Laplacian product}, of two vector functions of position in space is defined by the equation
\[\text{Lap}(\phi, \omega) = \iiint \iiint \omega . \frac{\rho ' - \rho}{r^3} \times \phi ' dv \, dv' = \iiint \omega . \text{Lap }\phi \, dv = \iiint \phi . \text{Lap } \omega \, dv.\]

The \textit{Newtonian product} of a scalar and a vector function of position in space is defined by the equation
\[\text{New} (u, \omega) = \iiint \iiint \omega . \frac{\rho ' - \rho}{r^3} u' \, dv \, dv' = \iiint \omega . \text{New } u \, dv.\]

\Pg{g2-52}{52}The \textit{Maxwellian product} of a vector and a scalar function of position in space is defined by the equation
\[\text{Max }(\omega, u) = \iiint \iiint u \frac{\rho ' - \rho}{r^3} . \omega ' \, dv \, dv' = \iiint u \, \text{Max } \omega \, dv = -\text{New} (u, \omega).\]

It is of course supposed that $u$, $w$, $\phi$, $\omega$ are such functions of position that the above expressions have definite values.

\Num{g2-3-n104}{104}{N}By No.~\Go{g2-3-n97}{97},
\[4\pi u \text{Pot } w = -\nabla . \text{New } u \text{ Pot } w = -\nabla . [\text{New } u \text{ Pot } w] + \text{New } u . \text{ New } w.\]
The volume-integral of this equation gives
\[4\pi \text{Pot}(u, w) = \iiint \text{New } u . \text{New } w \, dv,\]
if the integral
\[\iint d\sigma . \text{New } u \text{Pot } w,\]
for a closed surface, vanishes when the space included by the surface is indefinitely extended in all directions. This will be the case when everywhere outside of certain assignable limits the values of $u$ and $w$ are zero.

Again, by No.~\Go{g2-3-n102}{102},
\[\begin{array}{@{}RL@{}}4\pi \omega . \text{Pot } \phi & = \nabla \times \text{Lap } \omega . \text{Pot } \phi - \nabla \text{Max } \omega . \text{Pot } \phi \\\noalign{\vskip 2pt} & = \nabla . [\text{Lap } \omega \times \text{Pot } \phi] + \text{Lap } \omega . \text{Lap } \phi \\\noalign{\vskip 2pt} & - \nabla . [\text{Max } \omega \text{ Pot } \phi] + \text{Max } \omega \text{ Max } \phi.\end{array}\]
The volume-integral of this equation gives
\[4\pi \text{ Pot}(\phi, \omega) = \iiint \text{Lap } \phi . \text{Lap }\omega \, dv + \iiint \text{Max } \phi \text{Max } \omega \, dv,\]
if the integrals
\[\iint d\sigma . \text{Lap } \omega \times \text{Pot } \phi,\quad \iint d\sigma . \text{Pot }\phi \text{ Max } \omega,\]
for a closed surface vanish when the space included by the surface is indefinitely extended in all directions. This will be the case if everywhere outside of certain assignable limits the values of $\phi$ and $\omega$ are zero.

\SecH{g2-3-s14}{CHAPTER III.\\[3pt] \HSc{concerning linear vector functions.}}

\Num{g2-3-n105}{105}{N}\textit{Def.}---A vector function of a vector is said to be \textit{linear}, when the function of the sum of any two vectors is equal to the sum of the functions of the vectors. That is, if
\[\text{func.} [\rho + \rho '] = \text{func.}[\rho] + \text{func.}[\rho ']\]
for all values of $\rho$ and $\rho ',$ the function is linear. In such cases it is easily shown that
\[\text{func.}[a\rho + b\rho ' + c\rho '' + \text{etc.}] = a \text{ func.}[\rho] + b\text{ func.}[\rho '] + c\text{ func.}[\rho ''] + \text{etc.}\]

\Num{g2-3-n106}{106}{N}\Pg{g2-53}{53}An expression of the form
\[\alpha \, \lambda . \rho + \beta \, \mu . \rho + \text{etc.}\]
evidently represents a linear function of $\rho,$ and may be conveniently written in the form
\[\{ \alpha \lambda + \beta \mu + \text{etc.} \} . \rho.\]
\begin{flalign*}&\text{The expression}&& \rho . \alpha \lambda + \rho . \beta \mu + \text{etc.,} &&\end{flalign*}
\begin{flalign*}&\text{or}&& \rho . \{ \alpha \lambda + \beta \mu + \text{etc.} \}, &&\end{flalign*}
also represents a linear function of $\rho,$ which is, in general, different from the preceding, and will be called its \textit{conjugate}.

\Num{g2-3-n107}{107}{N}\textit{Def.}---An expression of the form $\alpha \lambda$ or $\beta \mu$ will be called a \textit{dyad}. An expression consisting of any number of dyads united by the signs $+$ or $-$ will be called a \textit{dyadic binomial}, \textit{trinomial}, etc., as the case may be, or more briefly, a \textit{dyadic}. The latter term will be used so as to include the case of a single dyad. When we desire to express a dyadic by a single letter, the Greek capitals will be used, except such as are like the Roman, and also $\Delta$ and $\Sigma.$ The letter $\text{I}$ will also be used to represent a certain dyadic, to be mentioned hereafter.

Since any linear vector function may be expressed by means of a dyadic (as we shall see more particularly hereafter, see No.~\Go{g2-3-n110}{110}), the study of such functions, which is evidently of primary importance in the theory of vectors, may be reduced to that of dyadics.

\Num{g2-3-n108}{108}{N}\textit{Def.}---Any two dyadics $\Phi$ and $\Psi$ are equal,
\[\begin{array}{@{}LCL@{}}\text{when} & \Phi . \rho = \Psi . \rho & \text{for all values of}\ \rho, \\\noalign{\vskip 2pt} \text{or, when} & \rho . \Phi = \rho . \Psi & \text{for all values of}\ \rho, \\\noalign{\vskip 2pt} \text{or, when} & \sigma . \Phi . \rho = \sigma . \Psi . \rho & \text{for all values of}\ \sigma\ \text{and of}\ \rho.\end{array}\]
The third condition is easily shown to be equivalent both to the first and to the second. The three conditions are therefore equivalent.

It follows that $\Phi = \Psi,$ if $\Phi . \rho = \Psi . \rho,$ or $\rho . \Phi = \rho . \Psi,$ for three non-complanar values of $\rho.$

\Num{g2-3-n109}{109}{N}\textit{Def.}---We shall call the vector $\Phi . \rho$ the (direct) product of $\Phi$ and $\rho,$ the vector $\rho . \Phi$ the (direct) product of $\rho$ and $\Phi,$ and the scalar $\sigma . \Phi . \rho$ the (direct) product of $\sigma$, $\Phi,$ and $\rho.$

In the combination $\Phi . \rho,$ we shall say that $\Phi$ is used as a \textit{prefactor}, in the combination $\rho . \Phi,$ as a \textit{postfactor}.

\Num{g2-3-n110}{110}{N}If $\tau$ is any linear function of $\rho,$ and for $\rho = i$, $\rho = j$, $\rho = k,$ the values of $\tau$ are respectively $\alpha$, $\beta,$ and $\gamma,$ we may set
\[\tau = \{ \alpha i + \beta j + \gamma k \} . \rho,\]
and also
\[\tau = \rho . \{ i\alpha + j\beta + k\gamma \}.\]
Therefore, any linear function may be expressed by a dyadic as prefactor and also by a dyadic as postfactor.

\Num{g2-3-n111}{111}{N}\Pg{g2-54}{54}\textit{Def.}---We shall say that a dyadic is multiplied by a scalar, when one of the vectors of each of its component dyads is multiplied by that scalar. It is evidently immaterial to which vector of any dyad the scalar factor is applied. The product of the dyadic $\Phi$ and the scalar $a$ may be written either $a\Phi$ or $\Phi a.$ The minus sign before a dyadic reverses the signs of all its terms.

\Num{g2-3-n112}{112}{N}The sign $+$ in a dyadic, or connecting dyadics, may be regarded as expressing addition, since the combination of dyads and dyadics with this sign is subject to the laws of association and commutation.

\Num{g2-3-n113}{113}{N}The combination of vectors in a dyad is evidently distributive. That is,
\[[\alpha + \beta + \text{etc.}] [\lambda + \mu + \text{etc.}] = \alpha \lambda + \alpha \mu + \beta \lambda + \beta \mu + \text{etc.}\]
We may therefore regard the dyad as a kind of product of the two vectors of which it is formed. Since this kind of product is not commutative, we shall have occasion to distinguish the factors as \textit{antecedent} and \textit{consequent}.

\Num{g2-3-n114}{114}{N}Since any vector may be expressed as a sum of $i$, $j,$ and $k$ with scalar coefficients, every dyadic may be reduced to a sum of the nine dyads
\[ii, ij, ik, ji, jj, jk, ki, kj, kk,\]
with scalar coefficients. Two such sums cannot be equal according to the definitions of No.~\Go{g2-3-n108}{108}, unless their coefficients are equal each to each. Hence dyadics are equal only when their equality can be deduced from the principle that the operation of forming a dyad is a distributive one.

On this account, we may regard the dyad as the most general form of product of two vectors. We shall call it the indeterminate product. The complete determination of a single dyad involves five independent scalars, of a dyadic, nine.

\Num{g2-3-n115}{115}{N}It follows from the principles of the last paragraph that if
\[\textstyle \sum \displaystyle \alpha \beta = \textstyle \sum \displaystyle \kappa \lambda,\]
then
\[\textstyle \sum \displaystyle \alpha \times \beta = \textstyle \sum \displaystyle \kappa \times \lambda,\]
and
\[\textstyle \sum \displaystyle \alpha . \beta = \textstyle \sum \displaystyle \kappa . \lambda.\]

In other words, the vector and the scalar obtained from a dyadic by insertion of the sign of skew or direct multiplication in each dyad are both independent of the particular form in which the dyadic is expressed.

We shall write $\Phi_{\times}$ and $\Phi_{\text{S}}$ to indicate the vector and the scalar thus obtained.
\[\begin{aligned} \Phi_{\times} & = (j . \Phi . k - k . \Phi . j)i + (k . \Phi . i - i . \Phi . k)j + (i . \Phi . j - j . \Phi . i)k, \\ \Phi_{\text{S}} & = i . \Phi . i + j . \Phi . j + k . \Phi . k,\end{aligned}\]
\Pg{g2-55}{55}as is at once evident, if we suppose $\Phi$ to be expanded in terms of $ii$, $ij,$ etc.

\Num{g2-3-n116}{116}{N}\textit{Def.}---The (\textit{direct}) \textit{product} of two dyads (indicated by a dot) is the dyad formed of the first and last of the four factors, multiplied by the direct product of the second and third. That is,
\[\{ \alpha \beta \} . \{ \gamma \delta \} = \alpha \beta . \gamma \delta = \beta . \gamma \, \alpha \delta.\]
The (direct) product of two dyadics is the sum of all the products formed by prefixing a term of the first dyadic to a term of the second. Since the direct product of one dyadic with another is a dyadic, it may be multiplied in the same way by a third, and so on indefinitely. This kind of multiplication is evidently associative, as well as distributive. The same is true of the direct product of a series of factors of which the first and the last are either dyadics or vectors, and the other factors are dyadics. Thus the values of the expressions
\[\alpha . \Phi . \Theta . \Psi . \beta,\quad \alpha . \Phi . \Theta,\quad \Phi . \Theta . \Psi . \beta,\quad \Phi . \Theta . \Psi\]
will not be affected by any insertion of parentheses. But this kind of multiplication is not commutative, except in the case of the direct product of two vectors.

\Num{g2-3-n117}{117}{N}\textit{Def.}---The expressions $\Phi \times \rho$ and $\rho \times \Phi$ represent dyadics which we shall call the \textit{skew} products of $\Phi$ and $\rho.$ If
\[\Phi = \alpha \lambda + \beta \mu + \text{etc.,}\]
these skew products are defined by the equations
\[\begin{aligned} \Phi \times \rho & = \alpha \, \lambda \times \rho + \beta \, \mu \times \rho + \text{etc.,}\\ \rho \times \Phi & = \rho \times \alpha \, \lambda + \rho \times \beta \, \mu + \text{etc.} \end{aligned}\]

It is evident that
\[\begin{array}{@{}RLLRL@{}}\{ \rho \times \Phi \} . \Psi & = \rho \times \{ \Phi . \Psi \}, & \quad & \Psi . \{ \Phi \times \rho \} & = \{ \Psi . \Phi \} \times \rho, \\\noalign{\vskip 2pt} \{ \rho \times \Phi \} . \alpha & = \rho \times [\Phi . \alpha], & & \alpha . \{ \Phi \times \rho \} & = [\alpha . \Phi] \times \rho, \\\noalign{\vskip 2pt} \{ \rho \times \Phi \} \times \alpha & = \rho \times \{ \Phi \times \alpha \}. & & & \end{array}\]
We may therefore write without ambiguity
\[\rho \times \Phi . \Psi,\quad \Psi . \Phi \times \rho,\quad \rho \times \Phi . \alpha,\quad \alpha . \Phi \times \rho,\quad \rho \times \Phi . \alpha.\]
This may be expressed a little more generally by saying that the associative principle enunciated in No.~\Go{g2-3-n116}{116} may be extended to cases in which the initial or final vectors are connected with the other factors by the sign of skew multiplication.

Moreover,
\[\alpha . \rho \times \Phi = [\alpha \times \rho] . \Phi\quad\text{and}\quad \Phi \times \rho . \alpha = \Phi . [\rho \times \alpha].\]
These expressions evidently represent vectors. So
\[\Psi . \{ \rho \times \Phi \} = \{ \Psi \times \rho \} . \Phi.\]
These expressions represent dyadics. The braces cannot be omitted without ambiguity.

\Num{g2-3-n118}{118}{N}\Pg{g2-56}{56}Since all the antecedents or all the consequents in any dyadic may be expressed in parts of any three non-complanar vectors, and since the sum of any number of dyads having the same antecedent or the same consequent may be expressed by a single dyad, it follows that any dyadic may be expressed as the sum of three dyads, and so, that either the antecedents or the consequents shall be any desired non-complanar vectors, but only in one way when either the antecedents or the consequents are thus given.

In particular, the dyadic
\[\begin{aligned} aii & + bij + cik \\ + a'ji & + b'jj + c'jk \\ +a''ki & + b''kj + c''kk, \end{aligned}\]
which may for brevity be written
\[\left\{\begin{array}{@{}LLL@{}}a\quad & b\quad & c \\\noalign{\vskip 2pt} a' & b' & c' \\\noalign{\vskip 2pt} a'' & b'' & c''\end{array}\right\},\]
is equal to
\[\alpha i + \beta j + \gamma k,\]
where
\[\begin{aligned} \alpha & = ai + a'j + a''k, \\ \beta & = bi + b'j + b''k, \\ \gamma & = ci + c'j + c''k, \end{aligned}\]
and to
\[i\lambda + j\mu + k\nu,\]
where
\[\begin{aligned} \lambda & = ai + bj + ck \\ \mu & = a'i + b'j + c'k \\ \nu & = a''i + b''j + c''k. \end{aligned}\]

\Num{g2-3-n119}{119}{N}By a similar process, the sum of three dyads may be reduced to the sum of two dyads, whenever either the antecedents or the consequents are complanar, and only in such cases. To prove the latter point, let us suppose that in the dyadic
\[\alpha \lambda + \beta \mu + \gamma \nu\]
neither the antecedents nor the consequents are complanar. The vector
\[\{ \alpha \lambda + \beta \mu + \gamma \nu \} . \rho\]
is a linear function of $\rho$ which will be parallel to $\alpha$ when $\rho$ is perpendicular to $\mu$ and $\nu,$ which will be parallel to $\beta$ when $\rho$ is perpendicular to $\nu$ and $\lambda,$ and which will be parallel to $\gamma$ when $\rho$ is perpendicular to $\lambda$ and $\mu.$ Hence, the function may be given any value whatever by giving the proper value to $\rho.$ This would evidently not be the case with the sum of two dyads. Hence, by No.~\Go{g2-3-n108}{108}, this dyadic cannot be equal to the sum of two dyads.

\Num{g2-3-n120}{120}{N}\Pg{g2-57}{57}In like manner, the sum of two dyads may be reduced to a single dyad, if either the antecedents or the consequents are parallel, and only in such cases.

A sum of three dyads cannot be reduced to a single dyad, unless either their antecedents or consequents are parallel, or both antecedents and consequents are (separately) complanar. In the first case the reduction can always be made, in the second, occasionally.

\Num{g2-3-n121}{121}{N}\textit{Def.}---A dyadic which cannot be reduced to the sum of less than three dyads will be called \textit{complete}.

A dyadic which can be reduced to the sum of two dyads will be called \textit{planar}. When the plane of the antecedents coincides with that of the consequents, the dyadic will be called \textit{uniplanar}. These planes are invariable for a given dyadic, although the dyadic may be so expressed that either the two antecedents or the two consequents may have any desired values (which are not parallel) within their planes.

A dyadic which can be reduced to a single dyad will be called \textit{linear}. When the antecedent and consequent are parallel, it will be called \textit{unilinear}.

A dyadic is said to have the value zero when all its terms vanish.

\Num{g2-3-n122}{122}{N}If we set
\[\sigma = \Phi . \rho,\quad \tau = \rho . \Phi,\]
and give $\rho$ all possible values, $\sigma$ and $\tau$ will receive all possible values, if $\Phi$ is complete. The values of $\sigma$ and $\tau$ will be confined each to a plane if $\Phi$ is planar, which planes will coincide if $\Phi$ is uniplanar. The values of $\sigma$ and $\tau$ will be confined each to a line if $\Phi$ is linear, which lines will coincide if $\Phi$ is unilinear.

\Num{g2-3-n123}{123}{N}The products of complete dyadics are complete, of complete and planar dyadics are planar, of complete and linear dyadics are linear.

The products of planar dyadics are planar, except that when the plane of the consequents of the first dyadic is perpendicular to the plane of the antecedents of the second dyadic, the product reduces to a linear dyadic.

The products of linear dyadics are linear, except that when the consequent of the first is perpendicular to the antecedent of the second, the product reduces to zero.

The products of planar and linear dyadics are linear, except when, the planar preceding, the plane of its consequents is perpendicular to the antecedent of the linear, or, the linear preceding, its consequent is perpendicular to the plane of the antecedents of the planar. In these cases the product is zero.

All these cases are readily proved, if we set
\[\sigma = \Phi . \Psi . \rho,\]
\Pg{g2-58}{58}and consider the limits within which $\sigma$ varies, when we give $\rho$ all possible values.

The products $\Psi \times \rho$ and $\rho \times \Phi$ are evidently planar dyadics.

\Num{g2-3-n124}{124}{N}\textit{Def.}---A dyadic $\Phi$ is said to be an \textit{idemfactor}, when $\Phi . \rho = \rho$\quad{} for all values of $\rho,$ or when $\rho . \Phi = \rho$\quad{} for all values of $\rho.$ If either of these conditions holds true, $\Phi$ must be reducible to the form
\[ii + jj + kk.\]
Therefore, both conditions will hold, if either does. All such dyadics are equal, by No.~\Go{g2-3-n108}{108}. They will be represented by the letter $\text{I}.$

The direct product of an idemfactor with another dyadic is equal to that dyadic. That is,
\[\text{I} . \Phi = \Phi,\quad \Phi . \text{I} = \Phi,\]
where $\Phi$ is any dyadic.

A dyadic of the form
\[\alpha \alpha ' + \beta \beta ' + \gamma \gamma ',\]
in which $\alpha '$, $\beta '$, $\gamma '$ are the reciprocals of $\alpha$, $\beta$, $\gamma,$ is an idemfactor. (See No.~\Go{g2-3-n38}{38}.) A dyadic trinomial cannot be an idemfactor, unless its antecedents and consequents are reciprocals.

\Num{g2-3-n125}{125}{N}If one of the direct products of two dyadics is an idemfactor, the other is also. For, if $\Phi . \Psi = \text{I},$
\[\sigma . \Phi . \Psi = \sigma\]
for all values of $\sigma,$ and $\Phi$ is complete;
\[\sigma . \Phi . \Psi . \Phi = \sigma . \Phi\]
for all values of $\sigma,$ therefore for all values of $\sigma . \Phi,$ and therefore $\Psi . \Phi = \text{I}.$

\textit{Def.}---In this case, either dyadic is called the \textit{reciprocal} of the other.

It is evident that an incomplete dyadic cannot have any (finite) reciprocal.

Reciprocals of the same dyadic are equal. For if $\Phi$ and $\Psi$ are both reciprocals of $\Omega,$
\[\Phi = \Phi . \Omega . \Psi = \Psi.\]

If two dyadics are reciprocals, the operators formed by using these dyadics as prefactors are inverse, also the operators formed by using them as postfactors.

\Num{g2-3-n126}{126}{N}The reciprocal of any complete dyadic
\[\alpha \lambda + \beta \mu + \gamma \nu\]
is
\[\lambda ' \alpha ' + \mu ' \beta ' + \nu ' \gamma ',\]
where $\alpha '$, $\beta '$, $\gamma '$ are the reciprocals of $\alpha$, $\beta$, $\gamma,$ and $\lambda '$, $\mu '$, $\nu '$ are the reciprocals of $\lambda$, $\mu$, $\nu.$ (See No.~\Go{g2-3-n38}{38}.)

\Num{g2-3-n127}{127}{N}\Pg{g2-59}{59}\textit{Def.}---We shall write $\Phi^{-1}$ for the reciprocal of any (complete) dyadic $\Phi,$ also $\Phi^2$ for $\Phi . \Phi,$ etc., and $\Phi^{-2},$ for $\Phi^{-1} . \Phi^{-1},$ etc. It is evident that $\Phi^{-n}$ is the reciprocal of $\Phi^n$,

\Num{g2-3-n128}{128}{N}In the reduction of equations, if we have
\[\Phi . \Psi = \Phi . \Omega,\]
we may cancel the $\Phi$ (which is equivalent to multiplying by $\Phi^{-1}$) if $\Phi$ is a complete dyadic, but not otherwise. The case is the same with such equations as
\[\Phi . \sigma = \Phi . \rho,\quad \Psi . \Phi = \Omega . \Phi,\quad \rho . \Phi = \sigma . \Phi.\]
To cancel an incomplete dyadic in such cases would be analogous to cancelling a zero factor in algebra.

\Num{g2-3-n129}{129}{N}\textit{Def.}---If in any dyadic we transpose the factors in each term, the dyadic thus formed is said to be \textit{conjugate} to the first. Thus
\[\alpha \lambda + \beta \mu + \gamma \nu\quad\text{and}\quad \lambda \alpha + \mu \beta + \nu \gamma\]
are conjugate to each other. A dyadic of which the value is not altered by such transposition is said to be \textit{self-conjugate}. The conjugate of any dyadic $\Phi$ may be written $\Phi_{\text{C}}.$ It is evident that
\[\rho . \Phi = \Phi_{\text{C}} . \rho\quad\text{and}\quad \Phi . \rho = \rho . \Phi_{\text{C}}.\]
$\Phi_{\text{C}} . \rho$ and $\Phi . \rho$ are conjugate functions of $\rho.$ (See No.~\Go{g2-3-n106}{106}.) Since $\{ \Phi_{\text{C}} \}^2 = \{ \Phi^2 \}_{\text{C}},$ we may write $\Phi^2_{\text{C}},$ etc., without ambiguity.

\Num{g2-3-n130}{130}{N}The reciprocal of the product of any number of dyadics is equal to the product of their reciprocals taken in inverse order. Thus
\[\{ \Phi . \Psi . \Omega \}^{-1} = \Omega^{-1} . \Psi^{-1} . \Phi^{-1}.\]

The conjugate of the product of any number of dyadics is equal to the product of their conjugates taken in inverse order. Thus
\[\{ \Phi . \Psi . \Omega \}_{\text{C}} = \Omega_{\text{C}} . \Psi_{\text{C}} . \Phi_{\text{C}}.\]

Hence, since
\[\begin{aligned} \Phi_{\text{C}} . \{ \Phi^{-1} \}_{\text{C}} & = \{ \Phi^{-1} . \Phi \}_{\text{C}} = \text{I}, \\ \{ \Phi^{-1} \}_{\text{C}} & = \{ \Phi_{\text{C}} \}^{-1},\end{aligned}\]
and we may write $\Phi_{\text{C}}^{-1}$ without ambiguity.

\Num{g2-3-n131}{131}{N}It is sometimes convenient to be able to express by a dyadic taken in direct multiplication the same operation which would be effected by a given vector ($\alpha$) in skew multiplication. The dyadic $\text{I} \times \alpha$ will answer this purpose. For, by No.~\Go{g2-3-n117}{117},
\[\begin{array}{@{}LL@{}}\{ \text{I} \times \alpha \} . \rho = \alpha \times \rho,\quad & \rho . \{ \text{I} \times \alpha \} = \rho \times \alpha, \\\noalign{\vskip 2pt} \{ \text{I} \times \alpha \} . \Phi = \alpha \times \Phi, & \Phi . \{ \text{I} \times \alpha \} = \Phi \times \alpha.\end{array}\]
The same is true of the dyadic $\alpha \times \text{I},$ which is indeed identical with $\text{I} \times \alpha,$ as appears from the equation $\text{I} . \{ \alpha \times \text{I} \} = \{ \text{I} \times \alpha \} . \text{I}.$

\Pg{g2-60}{60}If $\alpha$ is a unit vector,
\[\begin{aligned} \{ \text{I } \times \alpha \}^2 & = - \{ \text{I} - \alpha \alpha \}, \\ \{ \text{I } \times \alpha \}^3 & = - \text{I } \times \alpha, \\ \{ \text{I } \times \alpha \}^4 & = \text{I} - \alpha \alpha, \\ \{ \text{I } \times \alpha \}^5 & = \text{I } \times \alpha, \\ \text{etc.} \end{aligned}\]

If $i$, $j$, $k$ are a normal system of unit vectors
\[\begin{aligned} \text{I } \times i & = i \times \text{ I} = kj - jk. \\ \text{I } \times j & = j \times \text{ I} = ik - ki, \\ \text{I } \times k & = k \times \text{ I} = ji - ij. \end{aligned}\]

If $\alpha$ and $\beta$ are any vectors,
\[[ \alpha \times \beta ] \times \text{ I} = \text{I } \times [\alpha \times \beta] = \beta \alpha - \alpha \beta.\]

That is, the vector $\alpha \times \beta$ as a pre- or post-factor in skew multiplication is equivalent to the dyadic $\{ \beta \alpha - \alpha \beta \}$ taken as pre- or post-factor in direct multiplication.
\[\begin{aligned} [\alpha \times \beta] \times \rho & = \{ \beta \alpha - \alpha \beta \} . \rho, \\ \rho \times [\alpha \times \beta] & = \rho . \{ \beta \alpha - \alpha \beta \}. \end{aligned}\]
This is essentially the theorem of No.~\Go{g2-3-n27}{27}, expressed in a form more symmetrical, and more easily remembered.

\Num{g2-3-n132}{132}{N}The equation
\[\alpha \, \beta \times \gamma + \beta \, \gamma \times \alpha + \gamma \, \alpha \times \beta = \alpha . \beta \times \gamma \, \text{I}\]
gives, on multiplication by any vector $\rho,$ the identical equation
\[\rho . \alpha \, \beta \times \gamma + \rho . \beta \, \gamma \times \alpha + \rho . \gamma \, \alpha \times \beta = \alpha . \beta \times \gamma \, \rho.\]
(See No.~\Go{g2-3-n37}{37}.) The former equation is therefore identically true. (See No.~\Go{g2-3-n108}{108}.) It is a little more general than the equation
\[\alpha \alpha ' + \beta \beta ' + \gamma \gamma ' = \text{I},\]
which we have already considered (No.~\Go{g2-3-n124}{124}), since, in the form here given, it is not necessary that $\alpha$, $\beta,$ and $\gamma$ should be non-complanar. We may also write
\[\beta \times \gamma \, \alpha + \gamma \times \alpha \, \beta + \alpha \times \beta \, \gamma = \alpha . \beta \times \gamma \, \text{I}.\]
Multiplying this equation by $\rho$ as prefactor (or the first equation by $\rho$ as postfactor), we obtain
\[\rho . \beta \times \gamma \, \alpha + \rho . \gamma \times \alpha \, \beta + \rho . \alpha \times \beta \, \gamma = \alpha . \beta \times \gamma \, \rho.\]
(Compare No.~\Go{g2-3-n37}{37}.) For three complanar vectors we have
\[\alpha \, \beta \times \gamma + \beta \, \gamma \times \alpha + \gamma \, \alpha \times \beta = 0.\]
Multiplying this by $\nu,$ a unit normal to the plane of $\alpha$, $\beta,$ and $\gamma$ we have
\[\alpha \, \beta \times \gamma . \nu + \beta \, \gamma \times \alpha . \nu + \gamma \, \alpha \times \beta . \nu = 0.\]
\Pg{g2-61}{61}This equation expresses the well-known theorem that if the geometrical sum of three vectors is zero, the magnitude of each vector is proportional to the sine of the angle between the other two. It also indicates the numerical coefficients by which one of three complanar vectors may be expressed in parts of the other two.

\Num{g2-3-n133}{133}{N}\textit{Def.}---If two dyadics $\Phi$ and $\Psi$ are such that
\[\Phi . \Psi = \Psi . \Phi,\]
they are said to be \textit{homologous}.

If any number of dyadics are homologous to one another, and any other dyadics are formed from them by the operations of taking multiples, sums, differences, powers, reciprocals, or products, such dyadics will be homologous to each other and to the original dyadics. This requires demonstration only in regard to reciprocals. Now if
\[\begin{aligned} \Phi . \Psi & = \Psi . \Phi, \\ \Psi . \Phi^{-1} = \Phi^{-1} . \Phi . \Psi . \Phi^{-1} & =\Phi^{-1} . \Psi . \Phi . \Phi^{-1} = \Phi^{-1} . \Psi. \end{aligned}\]
That is, $\Phi^{-1}$ is homologous to $\Psi,$ if $\Phi$ is.

\Num{g2-3-n134}{134}{N}If we call $\Psi . \Phi^{-1}$ or $\Phi^{-1} . \Psi$ the quotient of $\Psi$ and $\Phi,$ we may say that the rules of addition, subtraction, multiplication and division of homologous dyadics are identical with those of arithmetic or ordinary algebra, except that limitations analogous to those respecting zero in algebra must be observed with respect to all incomplete dyadics.

It follows that the algebraic and higher analysis of homologous dyadics is substantially identical with that of scalars.

\Num{g2-3-n135}{135}{N}It is always possible to express a dyadic in three terms, so that both the antecedents and the consequents shall be perpendicular among themselves.

To show this for any dyadic $\Phi,$ let us set
\[\rho ' = \Phi . \rho,\]
$\rho$ being a unit-vector, and consider the different values of $\rho '$ for all possible directions of $\rho.$ Let the direction of the unit vector $i$ be so determined that when $\rho$ coincides with $i,$ the value of $\rho '$ shall be at least as great as for any other direction of $\rho.$ And let the direction of the unit vector $j$ be so determined that when $\rho$ coincides with $j,$ the value of $\rho '$ shall be at least as great as for any other direction of $\rho$ which is perpendicular to $i.$ Let $k$ have its usual position with respect to $i$ and $j.$ It is evidently possible to express $\Phi$ in the form
\[\alpha i + \beta j + \gamma k.\]

We have therefore
\[\rho ' = \{ \alpha i + \beta j + \gamma k \} . \rho,\]
and
\[d\rho ' = \{ \alpha i + \beta j + \gamma k \} . d\rho.\]
\Pg{g2-62}{62}Now the supposed property of the direction of $i$ requires that when $\rho$ coincides with $i$ and $d\rho$ is perpendicular to $i$, $d\rho '$ shall be perpendicular to $\rho ',$ which will then be parallel to $\alpha.$ But if $d\rho$ is parallel to $j$ or $k,$ it will be perpendicular to $i,$ and $d\rho '$ will be parallel to $\beta$ or $\gamma,$ as the case may be. Therefore $\beta$ and $\gamma$ are perpendicular to $\alpha.$ In the same way it may be shown that the condition relative to $j$ requires that $\gamma$ shall be perpendicular to $\beta.$ We may therefore set
\[\Phi = ai'i + bj'j + ck'k,\]
where $i'$, $j'$, $k',$ like $i$, $j$, $k,$ constitute a normal system of unit vectors (see No.~\Go{g2-3-n11}{11}), and $a$, $b$, $c$ are scalars which may be either positive or negative.

It makes an important difference whether the number of these scalars which are negative is even or odd. If two are negative, say $a$ and $b,$ we may make them positive by reversing the directions of $i'$ and $j'.$ The vectors $i'$, $j'$, $k'$ will still constitute a normal system. But if we should reverse the directions of an odd number of these vectors, they would cease to constitute a normal system, and to be superposable upon the system $i$, $j$, $k.$ We may, however, always set either
\[\begin{array}{@{}LRL@{}} & \Phi & = ai'i + bj'j + ck'k, \\\noalign{\vskip 2pt} \quad \text{or} & \Phi & = - \{ ai'i + bj'j + ck'k \},\end{array}\]
with positive values of $a$, $b,$ and $c.$ At the limit between these cases are the planar dyadics, in which one of the three terms vanishes, and the dyadic reduces to the form
\[ai'i + bj'j,\]
in which $a$ and $b$ may always be made positive by giving the proper directions to $i'$ and $j'.$

If the numerical values of $a$, $b$, $c$ are all unequal, there will be only one way in which the value of $\Phi$ may be thus expressed. If they are not all unequal, there will be an infinite number of ways in which $\Phi$ may be thus expressed, in all of which the three scalar coefficients will have the same values with exception of the changes of signs mentioned above. If the three values are numerically identical, we may give to either system of normal vectors an arbitrary position.

\Num{g2-3-n136}{136}{N}It follows that any self-conjugate dyadic may be expressed in the form
\[aii + bjj + ckk,\]
where $i$, $j$, $k$ are a normal system of unit vectors, and $a$, $b$, $c$ are positive or negative scalars.

\Num{g2-3-n137}{137}{N}Any dyadic may be divided into two parts, of which one shall be self-conjugate, and the other of the form $\text{I} \times \alpha.$ These parts are found by taking half the sum and half the difference of the dyadic and its conjugate. It is evident that
\[\Phi = \tfrac{1}{2} \{ \Phi + \Phi_{\text{C}} \} + \tfrac{1}{2} \{ \Phi - \Phi_{\text{C}} \}.\]
\Pg{g2-63}{63}Now $\tfrac{1}{2} \{ \Phi + \Phi_{\text{C}} \}$ is self-conjugate, and
\[\tfrac{1}{2} \{ \Phi - \Phi_{\text{C}} \} = \text{I} \times [-\tfrac{1}{2} \Phi_{\times}].\]
(See No.~\Go{g2-3-n131}{131}.)

\SecH{g2-3-s15}{Rotations and Strains.}

\Num{g2-3-n138}{138}{N}To illustrate the use of dyadics as operators, let us suppose that a body receives such a displacement that
\[\rho ' = \Phi . \rho,\]
$\rho$ and $\rho '$ being the position-vectors of the same point of the body in its initial and subsequent positions. The same relation will hold of the vectors which unite any two points of the body in their initial and subsequent positions. For if $\rho_{1}$, $\rho_{2}$ are the original position-vectors of the points, and $\rho_{1}'$, $\rho_{2}'$ their final position-vectors, we have
\[\rho_{1}' = \Phi . \rho_{1},\quad \rho_{2}' = \Phi . \rho_{2},\]
whence
\[\rho_{2}' - \rho_{1}' = \Phi . [\rho_{2} - \rho_{1}].\]

In the most general case, the body is said to receive a \textit{homogeneous strain}. In special cases, the displacement reduces to a rotation. Lines in the body initially straight and parallel will be straight and parallel after the displacement, and surfaces initially plane and parallel will be plane and parallel after the displacement.

\Num{g2-3-n139}{139}{N}The vectors $(\sigma, \sigma ')$ which represent any plane surface in the body in its initial and final positions will be linear functions of each other. (This will appear, if we consider the four sides of a tetrahedron in the body.) To find the relation of the dyadics which express $\sigma '$ as a function of $\sigma,$ and $\rho '$ as a function of $\rho,$ let
\[\rho ' = \{ \alpha \lambda + \beta \mu + \gamma \nu \} . \rho.\]
Then, if we write $\lambda '$, $\mu '$, $\nu '$ for the reciprocals of $\lambda$, $\mu$, $\nu,$ the vectors $\lambda '$, $\mu '$, $\nu '$ become by the strain $\alpha$, $\beta$, $\gamma.$ Therefore the surfaces $\mu ' \times \nu '$, $\nu ' \times \lambda '$, $\lambda ' \times \mu '$ become $\beta \times \gamma$, $\gamma \times \alpha$, $\alpha \times \beta.$ But $\mu ' \times \nu '$, $\nu ' \times \lambda '$, $\lambda ' \times \mu '$ are the reciprocals of $\mu \times \nu$, $\nu \times \lambda$, $\lambda \times \mu.$ The relation sought is therefore
\[\sigma ' = \{ \beta \times \gamma \, \mu \times \nu + \gamma \times \alpha \, \nu \times \lambda + \alpha \times \beta \, \lambda \times \mu \} . \sigma.\]
\Num{g2-3-n140}{140}{N}The volume $\lambda ' . \mu ' \times \nu '$ becomes by the strain $\alpha . \beta \times \gamma.$ The unit of volume becomes therefore $(\alpha . \beta \times \gamma)(\lambda . \mu \times \nu).$

\textit{Def.}---It follows that the scalar product of the three antecedents multiplied by the scalar product of the three consequents of a dyadic expressed as a trinomial is independent of the particular form in which the dyadic is thus expressed. This quantity is the determinant of the coefficients of the nine terms of the form
\[aii + bij + \text{etc.,}\]
\Pg{g2-64}{64}into which the dyadic may be expanded. We shall call it the \textit{determinant} of the dyadic, and shall denote it by the notation
\[\left\vert \Phi \right\vert\]
when the dyadic is expressed by a single letter.

If a dyadic is incomplete, its determinant is zero, and conversely.

The determinant of the product of any number of dyadics is equal to the product of their determinants. The determinant of the reciprocal of a dyadic is the reciprocal of the determinant of that dyadic. The determinants of a dyadic and its conjugate are equal.

The relation of the surfaces $\sigma '$ and $\sigma$ may be expressed by the equation
\[\sigma ' = \left\vert \Phi \right\vert \Phi_{\text{C}}^{-1} . \sigma.\footnotemark\footnotetext{[When he had introduced double multiplication, Gibbs wrote $\Phi_{2}$ for $\left\vert \Phi \right\vert \Phi_{\text{C}}^{-1}$ and $\Phi_{3}$ for $\left\vert \Phi \right\vert$: vol.~II, pp.~\Go{g2-112}{112}, \Go{g2-160}{160}, \Go{g2-181}{181}. E.~B.~Wilson explains it at length in \textit{Vector Analysis} (New York, 1901), pp.~306--321 and 333.]}\]

\Num{g2-3-n141}{141}{N}Let us now consider the different cases of rotation and strain as determined by the nature of the dyadic $\Phi.$

If $\Phi$ is reducible to the form
\[i'i + j'j + k'k,\]
$i$, $j$, $k$, $i'$, $j'$, $k'$ being normal systems of unit vectors (see No.~\Go{g2-3-n11}{11}), the body will suffer no change of form. For if
\[\rho = xi + yj + zk,\]
we shall have
\[\rho ' = xi' + yj' + zk'.\]
Conversely, if the body suffers no change of form, the operating dyadic is reducible to the above form. In such cases, it appears from simple geometrical considerations that the displacement of the body may be produced by a rotation about a certain axis. A dyadic reducible to the form
\[i'i + j'j + k'k\]
may therefore be called a \textit{versor}.

\Num{g2-3-n142}{142}{N}The conjugate operator evidently produces the reverse rotation. A versor, therefore, is the reciprocal of its conjugate.

Conversely, if a dyadic is the reciprocal of its conjugate, it is either a versor, or a versor multiplied by $-1.$ For the dyadic may be expressed in the form
\[\alpha i + \beta j + \gamma k.\]
Its conjugate will be
\[i\alpha + j\beta + k\gamma.\]
If these are reciprocals, we have
\[\{ \alpha i + \beta j + \gamma k \} . \{ i \alpha + j \beta + k \gamma \} = \alpha \alpha + \beta \beta + \gamma \gamma = \text{I}.\]
But this relation cannot subsist unless $\alpha$, $\beta$, $\gamma$ are reciprocals to themselves, i.e., unless they are mutually perpendicular unit-vectors. Therefore, they either are a normal system of unit-vectors, or will become such if their directions are reversed. Therefore, one of the dyadics
\[\alpha i + \beta j + \gamma k\quad\text{and}\quad -\alpha i - \beta j - \gamma k\]
is a versor.

\Pg{g2-65}{65}The criterion of a versor may therefore be written
\[\Phi . \Phi_{\text{C}} = \text{I},\quad\text{and}\quad \left\vert \Phi \right\vert = 1.\]
For the last equation we may substitute
\[\left\vert \Phi \right\vert > 0,\quad\text{or}\quad \left\vert \Phi \right\vert \gtrless -1.\]

It is evident that the resultant of successive finite rotations is obtained by multiplication of the versors.

\Num{g2-3-n143}{143}{N}If we take the axis of the rotation for the direction of $i$, $i'$ will have the same direction, and the versor reduces to the form
\[ii + j'j + k'k,\]
in which $i$, $j$, $k$ and $i$, $j'$, $k'$ are normal systems of unit vectors.

We may set
\[\begin{aligned} j' & = \cos q \, j + \sin q \, k, \\ k' & = \cos q \, k - \sin q \, j, \end{aligned}\]
and the versor reduces to
\[ii + \cos q \, \{ jj + kk \} + \sin q \, \{ kj - jk \},\]
or
\[ii + \cos q \, \{ \text{I} - ii \} + \sin q \, \text{I} \times i,\]
where $q$ is the angle of rotation, measured from $j$ toward $k,$ if the versor is used as a prefactor.

\Num{g2-3-n144}{144}{N}When any versor $\Phi$ is used as a prefactor, the vector $-\Phi_{\times}$ will be parallel to the axis of rotation, and equal in magnitude to twice the sine of the angle of rotation measured counter-clockwise as seen from the direction in which the vector points. (This will appear if we suppose $\Phi$ to be represented in the form given in the last paragraph.) The scalar $\Phi_{\text{S}}$ will be equal to unity increased by twice the cosine of the same angle. Together, $-\Phi_{\times}$ and $\Phi_{\text{S}}$ determine the versor without ambiguity. If we set
\[\theta = \frac{-\Phi_{\times}}{1 + \Phi_{\text{S}}},\]
the magnitude of $\theta$ will be
\[\frac{2 \sin q}{2 + 2 \cos q}\quad\text{or}\quad \tan \tfrac{1}{2}q,\]
where $q$ is measured counter-clockwise as seen from the direction in which $\theta$ points. This vector $\theta,$ which we may call the \textit{vector semitangent of version}, determines the versor without ambiguity.

\Num{g2-3-n145}{145}{N}The versor $\Phi$ may be expressed in terms of $\theta$ in various ways. Since $\Phi$ (as prefactor) changes $\alpha - \theta \times \alpha$ into $\alpha + \theta \times \alpha$ ($\alpha$ being any vector), we have
\[\Phi = \{ \text{I} + \text{I} \times \theta \} . \{ \text{I} - \text{I} \times \theta \}^{-1}.\]
Again
\[\Phi = \frac{\theta \theta + \{ \text{I} + \text{I} \times \theta \}^2}{1 + \theta . \theta} = \frac{(1 - \theta . \theta)\text{I} + 2\theta \theta + 2\text{I} \times \theta}{1 + \theta. \theta},\]
\Pg{g2-66}{66}as will be evident on considering separately in the expression $\Phi . \rho$ the components perpendicular and parallel to $\theta,$ or on substituting in
\[ii + \cos q (jj + kk) + \sin q (kj - jk)\]
for $\cos q$ and $\sin q$ their values in terms of $\tan \tfrac{1}{2}q.$

If we set, in either of these equations,
\[\theta = ai + bj + ck,\]
we obtain, on reduction, the formula
\[\Phi = \frac{\begin{Bmatrix} (1 + a^2 - b^2 - c^2)ii + (2ab - 2c)ij + (2ac + 2b)ik \\\noalign{\vskip 3pt}+ (2ab + 2c)ji + (1 - a^2 + b^2 - c^2)jj + (2bc - 2a)jk \\\noalign{\vskip 3pt}+ (2ac - 2b)ki + (2bc + 2a)kj + (1 - a^2 - b^2 + c^2)kk \end{Bmatrix}}{1 + a^2 + b^2 + c^2},\]
in which the versor is expressed in terms of the rectangular components of the vector semitangent of version.

\Num{g2-3-n146}{146}{N}If $\alpha$, $\beta$, $\gamma$ are unit vectors, expressions of the form
\[2\alpha\alpha - \text{I},\quad 2\beta\beta - \text{I},\quad 2\gamma\gamma - \text{I},\]
are biquadrantal versors. A product like
\[\{ 2\beta \beta - \text{I} \} . \{ 2\alpha \alpha - \text{I} \}\]
is a versor of which the axis is perpendicular to $\alpha$ and $\beta,$ and the amount of rotation twice that which would carry $\alpha$ to $\beta.$ It is evident that any versor may be thus expressed, and that either $\alpha$ or $\beta$ may be given any direction perpendicular to the axis of rotation. If
\[\Phi = \{ 2\beta \beta - \text{I} \} . \{ 2\alpha \alpha - \text{I} \},\quad\text{and}\quad \Psi = \{ 2\gamma\gamma - \text{I} \} . \{ 2\beta \beta - \text{I} \},\]
we have for the resultant of the successive rotations
\[\Psi . \Phi = \{ 2\gamma \gamma - \text{I} \} . \{ 2\alpha \alpha - \text{I} \}.\]
This may be applied to the composition of any two successive rotations, $\beta$ being taken perpendicular to the two axes of rotation, and affords the means of determining the resultant rotation by construction on the surface of a sphere. It also furnishes a simple method of finding the relations of the vector semitangents of version for the versors $\Phi$, $\Psi,$ and $\Psi . \Phi.$ Let
\[\theta_{1} = \frac{-\Phi_{\times}}{1 + \Phi_{\text{S}}},\quad \theta_{2} = \frac{-\Psi_{\times}}{1 + \Psi_{\text{S}}},\quad \theta_{3} = \frac{-\{ \Psi . \Phi \}_{\times}}{1 + \{ \Psi . \Phi \}_{\text{S}}}.\]
Then, since
\[\begin{aligned} \Phi & = 4\alpha . \beta \beta \alpha - 2\alpha \alpha - 2\beta\beta + \text{I}, \\ \theta_{1} & = \frac{\alpha \times \beta}{\alpha . \beta}, \end{aligned}\]
which is moreover geometrically evident. In like manner,
\[\theta_{2} = \frac{\beta \times \gamma}{\beta . \gamma},\quad \theta_{3} = \frac{\alpha \times \gamma}{\alpha . \gamma}.\]
\Pg{g2-67}{67}Therefore,
\[\begin{aligned} \theta_{1} \times \theta_{2} & = \frac{[\alpha \times \beta] \times [\beta \times \gamma]}{\alpha . \beta \, \beta . \gamma} = \frac{\alpha \times \beta . \gamma \, \beta}{\alpha . \beta \, \beta . \gamma} \\ & = \frac{\beta . \alpha \, \beta \times \gamma + \beta . \beta \, \gamma \times \alpha + \beta . \gamma \, \alpha \times \beta}{\alpha . \beta \, \beta . \gamma}.\end{aligned}\]
(See No.~\Go{g2-3-n38}{38}.) That is,
\[\theta_{1} \times \theta_{2} = \theta_{2} - \frac{\alpha . \gamma}{\alpha . \beta \, \beta . \gamma} \theta_{3} + \theta_{1}.\]
Also,
\[\theta_{1} . \theta_{2} = \frac{\alpha \times \beta . \beta \times \gamma}{\alpha . \beta \, \beta . \gamma} = 1 - \frac{\alpha . \gamma}{\alpha . \beta \, \beta . \gamma}.\]
Hence,
\[\begin{aligned} \theta_{1} \times \theta_{2} & = \theta_{2} - (1 - \theta_{1} . \theta_{2}) \theta_{3} + \theta_{1}, \\ \theta_{3} & = \frac{\theta_{1} + \theta_{2} + \theta_{2} \times \theta_{1} }{1 - \theta_{1} . \theta_{2}}, \end{aligned}\]
which is the formula for the composition of successive finite rotations by means of their vector semitangents of version.

\Num{g2-3-n147}{147}{N}The versors just described constitute a particular class under the more general form
\[\alpha \alpha ' + \cos q \{ \beta \beta ' + \gamma \gamma ' \} + \sin q \{ \gamma \beta ' - \beta \gamma ' \},\]
in which $\alpha$, $\beta$, $\gamma$ are any non-complanar vectors, and $\alpha '$, $\beta '$, $\gamma '$ their reciprocals. A dyadic of this form as a prefactor does not affect any vector parallel to $\alpha.$ Its effect on a vector in the $\beta\text{-}\gamma$ plane will be best understood if we imagine an ellipse to be described of which $\beta$ and $\gamma$ are conjugate semi-diameters. If the vector to be operated on be a radius of this ellipse, we may evidently regard the ellipse with $\beta$, $\gamma,$ and the other vector, as the projections of a circle with two perpendicular radii and one other radius. A little consideration will show that if the third radius of the circle is advanced an angle $q,$ its projection in the ellipse will be advanced as required by the dyadic prefactor. The effect, therefore, of such a prefactor on a vector in the $\beta\text{-}\gamma$ plane may be obtained as follows: Describe an ellipse of which $\beta$ and $\gamma$ are conjugate semi-diameters. Then describe a similar and similarly placed ellipse of which the vector to be operated on is a radius. The effect of the operator is to advance the radius in this ellipse, in the angular direction from $\beta$ toward $\gamma,$ over a segment which is to the total area of the ellipse as $q$ is to $2\pi.$ When used as a postfactor, the properties of the dyadic are similar, but the axis of no motion and the planes of rotation are in general different.

\textit{Def.}---Such dyadics we shall call \textit{cyclic}.

The $N$th power ($N$ being any whole number) of such a dyadic is obtained by multiplying $q$ by $N$. If $q$ is of the form $2\pi N/M$ ($N$ and $M$ being any whole numbers) the $M$th power of the dyadic will be an idemfactor. A cyclic dyadic, therefore, may be regarded as a root of
\Pg{g2-68}{68}$\text{I}$, or at least capable of expression with any required degree of accuracy as a root of $\text{I}.$

It should be observed that the value of the above dyadic will not be altered by the substitution for $\alpha$ of any other parallel vector, or for $\beta$ and $\gamma$ of any other conjugate semi-diameters (which succeed one another in the same angular direction) of the same or any similar and similarly situated ellipse, with the changes which these substitutions require in the values of $\alpha '$, $\beta '$, $\gamma '.$ Or, to consider the same changes from another point of view, the value of the dyadic will not be altered by the substitution for $\alpha '$ of any other parallel vector or for $\beta '$ and $\gamma '$ of any other conjugate semi-diameters (which succeed one another in the same angular direction) of the same or any similar and similarly situated ellipse, with the changes which these substitutions require in the values of $\alpha$, $\beta,$ and $\gamma,$ defined as reciprocals of $\alpha '$, $\beta '$, $\gamma '.$

\Num{g2-3-n148}{148}{N}The strain represented by the equation
\[\rho ' = \{ aii + bjj + ckk \} . \rho\]
where $a$, $b$, $c$ are positive scalars, may be described as consisting of three elongations (or contractions) parallel to the axes $i$, $j$, $k,$ which are called the \textit{principal axes of the strain}, and which have the property that their directions are not affected by the strain. The scalars $a$, $b$, $c$ are called the \textit{principal ratios of elongation}. (When one of these is less than unity, it represents a contraction.) The order of the three elongations is immaterial, since the original dyadic is equal to the product of the three dyadics
\[aii + jj + kk,\quad ii + bjj + kk,\quad ii + jj + ckk\]
taken in any order.

\textit{Def.}---A dyadic which is reducible to this form we shall call a \textit{right tensor}. The displacement represented by a right tensor is called a \textit{pure strain}. A right tensor is evidently self-conjugate.

\Num{g2-3-n149}{149}{N}We have seen (No.~\Go{g2-3-n135}{135}) that every dyadic may be expressed in the form
\[\pm \{ ai'i + bj'j + ck'k \},\]
where $a$, $b$, $c$ are positive scalars. This is equivalent to
\[\pm \{ ai'i' + bj'j' + ck'k' \} . \{ i'i + j'j + k'k \}\]
and to
\[\pm \{ i'i + j'j + k'k \} . \{ aii + bjj + ckk \} .\]
Hence every dyadic may be expressed as the product of a versor and a right tensor with the scalar factor ± 1. The versor may precede or follow. It will be the same versor in either case, and the ratios of elongation will be the same; but the position of the principal axes of the tensor will differ in the two cases, either system being derived from the other by multiplication by the versor.

\Pg{g2-69}{69}\textit{Def.}---The displacement represented by the equation
\[\rho ' = -\rho\]
is called \textit{inversion}. The most general case of a homogeneous strain may therefore be produced by a pure strain and a rotation with or without inversion.

\Num{g2-3-n150}{150}{N}If
\[\begin{array}{@{}LRL@{}} & \Phi & = ai'i + bj'j + ck'k, \\\noalign{\vskip 2pt} & \Phi . \Phi_{\text{C}} & = a^2 i'i' + b^2 j'j' + c^2 k'k', \\\noalign{\vskip 2pt} \quad \text{and} & \Phi_{\text{C}} . \Phi & = a^2 ii + b^2 jj + c^2 kk.\end{array}\]
The general problem of the determination of the principal ratios and axes of strain for a given dyadic may thus be reduced to the case of a right tensor.

\Num{g2-3-n151}{151}{N}\textit{Def.}---The effect of a prefactor of the form
\[a \alpha \alpha ' + b \beta \beta ' + c \gamma \gamma ',\]
where $a$, $b$, $c$ are positive or negative scalars, $\alpha$, $\beta$, $\gamma$ non-complanar vectors, and $\alpha '$, $\beta '$, $\gamma '$ their reciprocals, is to change $\alpha$ into $a\alpha$, $\beta$ into $b\beta,$ and $\gamma$ into $c\gamma.$ As a postfactor, the same dyadic will change $\alpha '$ into $a\alpha '$, $\beta '$ into $b\beta ',$ and $\gamma '$ into $c\gamma '.$ Dyadics which can be reduced to this form we shall call \textit{tonic} (Gr. \textgreek{τείνω}). The right tensor already described constitutes a particular case, distinguished by perpendicular axes and positive values of the coefficients $a$, $b$, $c.$

The value of the dyadic is evidently not affected by substituting vectors of different lengths but the same or opposite directions for $\alpha$, $\beta$, $\gamma,$ with the necessary changes in the values of $\alpha '$, $\beta '$, $\gamma ',$ defined as reciprocals of $\alpha$, $\beta$, $\gamma.$ But, except this change, if $a$, $b$, $c$ are unequal, the dyadic can be expressed only in one way in the above form. If, however, two of these coefficients are equal, say $a$ and $b,$ any two non-collinear vectors in the $\alpha\text{-}\beta$ plane may be substituted for $\alpha$ and $\beta,$ or, if the three coefficients are equal, any three non-complanar vectors may be substituted for $\alpha$, $\beta$, $\gamma.$

\Num{g2-3-n152}{152}{N}Tonics having the same axes (determined by the directions of $\alpha$, $\beta$, $\gamma$) are homologous, and their multiplication is effected by multiplying their coefficients. Thus,
\[\begin{aligned} \{ a_{1}\alpha \alpha ' + b_{1} \beta \beta ' + c_{1} \gamma \gamma ' \} . \{ a_{2}\alpha \alpha ' + b_{2} \beta \beta ' + c_{2} \gamma & \gamma ' \} \\ & = \{ a_{1}a_{2}\alpha \alpha ' + b_{1}b_{2} \beta \beta ' + c_{1}c_{2} \gamma \gamma ' \}. \end{aligned}\]
Hence, division of such dyadics is effected by division of their coefficients. A tonic of which the three coefficients $a$, $b$, $c$ are unequal, is homologous only with such dyadics as can be obtained by varying the coefficients.

\Num{g2-3-n153}{153}{N}The effect of a prefactor of the form
\[a\alpha \alpha ' + b \{ \beta \beta ' + \gamma \gamma ' \} + c \{ \gamma \beta ' - \beta \gamma ' \},\]
or
\[a\alpha \alpha ' + p \, \cos q \{ \beta \beta ' + \gamma \gamma ' \} + p \, \sin q \{ \gamma \beta ' - \beta \gamma ' \},\]
\Pg{g2-70}{70}where $\alpha '$, $\beta '$, $\gamma '$ are the reciprocals of $\alpha$, $\beta$, $\gamma,$ and $a$, $b$, $c$, $p,$ and $q$ are scalars, of which $p$ is positive, will be most evident if we resolve it into the factors
\[\begin{array}{@{}L@{}}a\alpha \alpha ' + \beta \beta ' + \gamma \gamma ', \\\noalign{\vskip 5pt} \alpha \alpha ' + p\beta \beta ' + p\gamma \gamma ', \\\noalign{\vskip 5pt} \alpha \alpha ' + \cos q \{ \beta \beta ' + \gamma \gamma ' \} + \sin q \{ \gamma \beta ' - \beta \gamma ' \},\end{array}\]
of which the order is immaterial, and if we suppose the vector on which we operate to be resolved into two factors, one parallel to $\alpha,$ and the other in the $\beta\text{-}\gamma$ plane. The effect of the first factor is to multiply by $a$ the component parallel to $\alpha,$ without affecting the other. The effect of the second is to multiply by $p$ the component in the $\beta\text{-}\gamma$ plane without affecting the other. The effect of the third is to give the component in the $\beta\text{-}\gamma$ plane the kind of elliptic rotation described in No.~\Go{g2-3-n147}{147}.

The effect of the same dyadic as a postfactor is of the same nature.

The value of the dyadic is not affected by the substitution for $\alpha$ of another vector having the same direction, nor by the substitution for $\beta$ and $\gamma$ of two other conjugate semi-diameters of the same or a similar and similarly situated ellipse, and which follow one another in the same angular direction.

\textit{Def.}---Such dyadics we shall call \textit{cyclotonic}.

\Num{g2-3-n154}{154}{N}Cyclotonics which are reducible to the same form except with respect to the values of $a$, $p,$ and $q$ are homologous. They are multiplied by multiplying the values of $a,$ and also those of $p,$ and adding those of $q.$ Thus, the product of
\[a_{1}\alpha \alpha ' + p_{1} \, \cos q_{1} \{ \beta \beta ' + \gamma \gamma ' \} + p_{1} \, \sin q_{1} \{ \gamma \beta ' - \beta \gamma ' \}\]
and
\[a_{2}\alpha \alpha ' + p_{2} \, \cos q_{2} \{ \beta \beta ' + \gamma \gamma ' \} + p_{2} \, \sin q_{2} \{ \gamma \beta ' - \beta \gamma ' \}\]
is
\[\begin{aligned} a_{1}a_{2}\alpha \alpha ' + p_{1}p_{2} \cos (q_{1} & + q_{2}) \{ \beta \beta ' + \gamma \gamma ' \} \\ & + p_{1}p_{2} \sin (q_{1} + q_{2}) \{ \gamma \beta ' - \beta \gamma ' \}. \end{aligned}\]

A dyadic of this form, in which the value of $q$ is not zero, or the product of $\pi$ and a positive or negative integer, is homologous only with such dyadics as are obtained by varying the values of $a$, $p,$ and $q.$

\Num{g2-3-n155}{155}{N}In general, any dyadic may be reduced to the form either of a tonic or of a cyclotonic. (The exceptions are such as are made by the limiting cases.) We may show this, and also indicate how the reduction may be made, as follows. Let $\Phi$ be any dyadic. We have first to show that there is at least one direction of $\rho$ for which
\[\Phi . \rho = a \rho.\]
This equation is equivalent to
\[\Phi . \rho - a\rho = 0,\]
or,
\[\{ \Phi - a\text{I} \} . \rho = 0.\]
\Pg{g2-71}{71}That is, $\Phi - a \text{I}$ is a planar dyadic, which may be expressed by the equation
\[\left\vert \Phi - a \text{I} \right\vert = 0.\]
(See No.~\Go{g2-3-n140}{140}.) Let
\[\Phi = \lambda i + \mu j + \nu k;\]
the equation becomes
\[\left\vert [\lambda - ai]i + [\mu - aj]j + [\nu - ak]k \right\vert = 0,\]
or,
\[[\lambda - ai] \times [\mu - aj] . [\nu - ak] = 0,\]
or,
\[a^3 - (i . \lambda + j . \mu + k . \nu)a^2 + (i . \mu \times \nu + j . \nu \times \lambda + k . \lambda \times \mu)a - \lambda \times \mu . \nu = 0.\]
This may be written
\[a^3 - \Phi_{\text{S}}a^2 + \{ \Phi^{-1} \}_{\text{S}} \left\vert \Phi \right\vert a - \left\vert \Phi \right\vert = 0.\footnotemark\footnotetext{[See the note on p.~\Go{g2-64}{64} of vol.~II.]}\]
Now if the dyadic $\Phi$ is given in any form, the scalars
\[\Phi_{\text{S}},\quad \{ \Phi^{-1} \}_{\text{S}},\quad \left\vert \Phi \right\vert\]
are easily determined. We have therefore a cubic equation in $a,$ for which we can find at least one and perhaps three roots. That is, we can find at least one value of $a,$ and perhaps three, which will satisfy the equation
\[\left\vert \Phi - a \text{I} \right\vert = 0.\]
By substitution of such a value, $\Phi - a \text{I}$ becomes a planar dyadic, the planes of which may be easily determined.\footnote{In particular cases, $\Phi - a\text{I}$ may reduce to a linear dyadic, or to zero. These, however, will present no difficulties to the student.} Let $\alpha$ be a vector normal to the plane of the consequents. Then
\[\begin{aligned} \{ \Phi - a \text{I} \} . \alpha & = 0, \\ \Phi . \alpha & = a\alpha. \end{aligned}\]

If $\Phi$ is a tonic, we may obtain three equations of this kind, say
\[\Phi . \alpha = a\alpha,\quad \Phi . \beta = b\beta,\quad \Phi . \gamma = c\gamma,\]
in which $\alpha$, $\beta$, $\gamma$ are not complanar. Hence (by No.~\Go{g2-3-n108}{108}),
\[\Phi = a\alpha \alpha ' + b \beta \beta ' + c \gamma \gamma ',\]
where $\alpha '$, $\beta '$, $\gamma '$ are the reciprocals of $\alpha$, $\beta$, $\gamma.$

In any case, we may suppose $a$ to have the same sign as $\left\vert \Phi \right\vert,$ since the cubic equation must have such a root. Let $\alpha$ (as before) be normal to the plane of the consequents of the planar $\Phi - a\text{I},$ and $\alpha '$ normal to the plane of the antecedents, the lengths of $\alpha$ and $\alpha '$ being such that $\alpha . \alpha ' = 1.$\footnote{For the case in which the two planes are perpendicular to each other, see No.~\Go{g2-3-n157}{157}.} Let $\beta$ be any vector normal to $\alpha ',$ and such that $\Phi . \beta$ is not parallel to $\beta.$ (The case in which $\Phi . \beta$ is always parallel to $\beta,$ if $\beta$ is perpendicular to $\alpha ',$ is evidently that of a tonic, and needs no farther discussion.) $\{ \Phi - a\text{I} \} . \beta$ and therefore $\Phi . \beta$ will be perpendicular to $\alpha '.$ The same will be true of $\Phi^2 . \beta.$ Now (by No.~\Go{g2-3-n140}{140})
\[[\Phi . \alpha] . [\Phi^2 . \beta] \times [\Phi . \beta] = \left\vert \Phi \right\vert \, \alpha . [\Phi . \beta] \times \beta,\]
that is,
\[a\alpha . [\Phi^2 . \beta] \times [\Phi . \beta] = \left\vert \Phi \right\vert \, \alpha . [\Phi . \beta] \times \beta.\]
\Pg{g2-72}{72}Hence, since $[\Phi^2 . \beta] \times [\Phi . \beta]$ and $[\Phi . \beta] \times \beta$ are parallel,
\[a [\Phi^2 . \beta] \times [\Phi . \beta] = \left\vert \Phi \right\vert [\Phi . \beta] \times \beta.\]
Since $a^{-1}\left\vert \Phi \right\vert$ is positive, we may set
\[p^2 = a^{-1}\left\vert \Phi \right\vert.\]
If we also set
\[\begin{array}{@{}RLRLL@{}}\beta_{1} & = p^{-1}\Phi . \beta,\quad & \beta_{2} & = p^{-2}\Phi^2 . \beta,\quad & \text{etc.,} \\\noalign{\vskip 2pt} \beta_{-1} & = p\Phi^{-1} . \beta, & \beta_{-2} & = p^2 \Phi^{-2} . \beta, & \text{etc.,}\end{array}\]
the vectors $\beta$, $\beta_{1}$, $\beta_{2},$ etc., $\beta_{-1}$, $\beta_{-2},$ etc., will all lie in the plane perpendicular to $\alpha ',$ and we shall have
\[\begin{aligned} \beta_{2} \times \beta_{1} & = \beta_{1} \times \beta, \\ [\beta_{2} + \beta] \times \beta_{1} & = 0.\end{aligned}\]
We may therefore set
\[\beta_{2} + \beta = 2n\beta_{1}.\]
Multiplying by $p^{-1}\Phi,$ and by $p\Phi^{-1},$
\[\begin{array}{@{}RLLLL@{}}\beta_{3} + \beta_{1} & = 2n\beta_{2},\quad & \beta_{4} + \beta_{2} & = 2n\beta_{3},\quad & \text{etc.,} \\\noalign{\vskip 2pt} \beta_{1} + \beta_{-1} & = 2n\beta, & \beta + \beta_{-2} & = 2n\beta_{-1}, & \text{etc.}\end{array}\]

Now, if $n > 1,$ and we lay off from a common origin the vectors
\[\beta, \beta_{1}, \beta_{2},\ \quad \text{etc.,}\ \beta_{-1}, \beta_{-2},\ \quad \text{etc.,}\]
the broken line joining the termini of these vectors will be convex toward the origin. All these vectors must therefore lie between two limiting lines, which may be drawn from the origin, and which may be described as having the directions of $\beta_{\infty}$ and $\beta_{-\infty}.$\footnote{The termini of the vectors will in fact lie on a hyperbola.} A vector having either of these directions is unaffected in direction by multiplication by $\Phi.$ In this case, therefore, $\Phi$ is a tonic. If $n < -1$ we may obtain the same result by considering the vectors
\[\beta, -\beta_{1}, \beta_{2}, -\beta_{3}, \beta_{4},\ \quad \text{etc.,}\ -\beta_{-1}, \beta_{-2}, -\beta_{-3},\ \quad \text{etc.,}\]
except that a vector in the limiting directions will be reversed in direction by multiplication by $\Phi,$ which implies that the two corresponding coefficients of the tonic are negative.

If $1 > n > -1,$\footnote{For the limiting cases, in which $n = 1,$ or $n = -1,$ see No.~\Go{g2-3-n156}{156}.} we may set
\[n = \cos q.\]
Then
\[\beta_{-1} + \beta_{1} = 2\cos q \, \beta.\]
Let us now determine $\gamma$ by the equation
\[\beta_{1} = \cos q \, \beta + \sin q \, \gamma.\]
This gives
\[\beta_{-1} = \cos q \, \beta - \sin q \, \gamma.\]
Now $\alpha '$ is one of the reciprocals of $\alpha$, $\beta,$ and $\gamma.$ Let $\beta '$ and $\gamma '$ be the others. If we set
\[\Psi = \cos q \{ \beta \beta ' + \gamma \gamma ' \} + \sin q \{ \gamma \beta ' - \beta \gamma ' \},\]
we have
\[\Psi . \alpha = 0,\quad \Psi . \beta = \beta_{1},\quad \Psi . \beta_{-1} = \beta.\]
\Pg{g2-73}{73}Therefore, since
\[\begin{aligned} \{ a \alpha \alpha ' + p\Psi \} . \alpha & = a\alpha = \Phi . \alpha, \\ \{ a \alpha \alpha ' + p\Psi \} . \beta & = p\beta_{1} = \Phi . \beta, \\ \{ a \alpha \alpha ' + p\Psi \} . \beta_{-1} & = p\beta = \Phi . \beta_{-1},\end{aligned}\]
it follows (by No.~\Go{g2-3-n108}{108}) that
\[\Phi = a \alpha \alpha ' + p\Psi = a\alpha \alpha ' + p \, \cos q \{ \beta \beta ' + \gamma \gamma ' \} + p \, \sin q \{ \gamma \beta ' - \beta \gamma ' \}.\]

\Num{g2-3-n156}{156}{N}It will be sufficient to indicate (without demonstration) the forms of dyadics which belong to the particular cases which have been passed over in the preceding paragraph, so far as they present any notable peculiarities.

If $n = \pm 1$ (page~\Go{g2-72}{72}), the dyadic may be reduced to the form
\[a \alpha \alpha ' + b \{ \beta \beta ' + \gamma \gamma ' \} + bc \beta \gamma ',\]
where $\alpha$, $\beta$, $\gamma$ are three non-complanar vectors, $\alpha '$, $\beta '$, $\gamma '$ their reciprocals, and $a$, $b$, $c$ positive or negative scalars. The effect of this as an operator, will be evident if we resolve it into the three homologous factors
\[\begin{aligned} a\alpha \alpha ' & + \beta \beta ' + \gamma \gamma ', \\ \alpha \alpha ' & + b \{ \beta \beta ' + \gamma \gamma ' \}, \\ \alpha \alpha ' & + \beta \beta ' + \gamma \gamma ' + c \beta \gamma '. \end{aligned}\]
The displacement due to the last factor may be called a \textit{simple shear}. It consists (when the dyadic is used as prefactor) of a motion parallel to $\beta,$ and proportioned to the distance from the $\alpha\text{-}\beta$ plane. This factor may be called a \textit{shearer}.

This dyadic is homologous with such as are obtained by varying the values of $a$, $b$, $c,$ and only with such, when the values of $a$ and $b$ are different, and that of $c$ other than zero.

\Num{g2-3-n157}{157}{N}If the planar $\Phi - a\text{I}$ (page~\Go{g2-71}{71}) has perpendicular planes, there may be another value of $a,$ of the same sign as $\left\vert \Phi \right\vert,$ which will give a planar which has not perpendicular planes. When this is not the case, the dyadic may always be reduced to the form
\[a \{ \alpha \alpha ' + \beta \beta ' + \gamma \gamma ' \} + ab \{ \alpha \beta ' + \beta \gamma ' \} + ac \alpha \gamma ',\]
where $\alpha$, $\beta$, $\gamma$ are three non-complanar vectors, $\alpha '$, $\beta '$, $\gamma ',$ their reciprocals, and $a$, $b$, $c,$ positive or negative scalars. This may be resolved into the homologous factors
\[a\text{I}\quad\text{and}\quad \text{I} + b\{ \alpha \beta ' + \beta \gamma ' \} + c \alpha \gamma '.\]
The displacement due to the last factor may be called a \textit{complex shear}. It consists (when the dyadic is used as prefactor) of a motion parallel to $\alpha$ which is proportional to the distance from the $\alpha\text{-}\gamma$ plane, together with a motion parallel to $b\beta + c\alpha$ which is proportional to the distance from the $\alpha\text{-}\beta$ plane. This factor may be called a \textit{complex shearer}.

\Pg{g2-74}{74}This dyadic is homologous with such as are obtained by varying the values of $a$, $b$, $c,$ and only such, unless $b = 0.$

It is always possible to take three mutually perpendicular vectors for $\alpha$, $\beta,$ and $\gamma$; or, if it be preferred, to take such values for these vectors as shall make the term containing $c$ vanish.

\Num{g2-3-n158}{158}{N}The dyadics described in the two last paragraphs may be called \textit{shearing dyadics}.

The criterion of a shearer is
\[\{ \Phi - \text{I} \}^3 = 0,\quad \Phi - \text{I} \ne 0.\]

The criterion of a simple shearer is
\[\{ \Phi - \text{I} \}^2 = 0,\quad \Phi - \text{I} \ne 0.\]

The criterion of a complex shearer is
\[\{ \Phi - \text{I} \}^3 = 0,\quad \{ \Phi - \text{I} \}^2 \ne 0.\]

\textsc{Note}.---If a dyadic $\Phi$ is a linear function of a vector $\rho$ (the term \textit{linear} being used in the same sense as in No.~\Go{g2-3-n105}{105}), we may represent the relation by an equation of the form
\[\Phi = \alpha \beta \, \gamma . \rho + \epsilon\zeta \, \eta . \rho + \text{etc.,}\]
or
\[\Phi = \{ \alpha \beta \gamma + \epsilon\zeta \eta + \text{etc.} \} . \rho,\]
where the expression in the braces may be called a \textit{triadic polynomial}, and a single term $\alpha \beta \gamma$ a \textit{triad}, or the indeterminate product of the three vectors $\alpha$, $\beta$, $\gamma.$ We are thus led successively to the consideration of higher orders of indeterminate products of vectors, \textit{triads, tetrads}, etc., in general \textit{polyads}, and of polynomials consisting of such terms, \textit{triadics, tetradics}, etc., in general \textit{polyadics}. But the development of the subject in this direction lies beyond our present purpose.

It may sometimes be convenient to use notations like
\[\frac{\lambda, \mu, \nu}{\vert \alpha, \beta, \gamma}\quad\text{and}\quad \frac{\lambda, \mu, \nu}{\alpha, \beta, \gamma \vert}\]
to represent the conjugate dyadics which, the first as prefactor, and the second as postfactor, change $\alpha$, $\beta$, $\gamma$ into $\lambda$, $\mu$, $\nu,$ respectively. In the notations of the preceding chapter these would be written
\[\lambda \alpha ' + \mu \beta ' + \nu \gamma '\quad\text{and}\quad \alpha ' \lambda + \beta ' \mu + \gamma ' \nu\]
respectively, $\alpha '$, $\beta '$, $\gamma '$ denoting the reciprocals of $\alpha$, $\beta$, $\gamma.$ If $\tau$ is a linear function of $\rho,$ the dyadics which as prefactor and postfactor change $\rho$ into $\tau$ may be written respectively
\[\frac{\tau}{\vert \rho}\quad\text{and}\quad \frac{\tau}{\rho \vert}.\]
If $\tau$ is any function of $\rho,$ the dyadics which as prefactor and postfactor change $d\rho$ into $d\tau$ may be written respectively
\[\frac{d\tau}{\vert d\rho}\quad\text{and}\quad \frac{d\tau}{d\rho \vert}.\]
In the notation of the following chapter the second of these (when $\rho$ denotes a position-vector) would be written $\nabla \tau.$ The triadic which as prefactor changes $d\rho$ into $\frac{d\tau}{\vert d\rho}$ may be written $\frac{d^2\tau}{\vert d\rho^2},$ and that which as postfactor changes $d\rho$ into $\frac{d\tau}{d\rho \vert}$ may be written $\frac{d^2\tau}{d\rho^2 \vert}.$ The latter would be written $\nabla \nabla \tau$ in the notations of the following chapter.

\SecH{g2-3-s16}{\Pg{g2-75}{75}CHAPTER IV.\\[3pt] \HSc{(Supplementary to Chapter II.)}\\[3pt] \HSc{concerning the differential and integral calculus of vectors.}}

\Num{g2-3-n159}{159}{N}If $\omega$ is a vector having continuously varying values in space, and $\rho$ the vector determining the position of a point, we may set
\[\begin{aligned} \rho & = xi + yj + zk, \\ d\rho & = dx \, i + dy \, j + dz \, k, \end{aligned}\]
and regard $\omega$ as a function of $\rho,$ or of $x$, $y,$ and $z.$ Then,
\[d\omega = dx \frac{d\omega}{dx} + dy \frac{d\omega}{dy} + dz \frac{d\omega}{dz},\]
that is,
\[d\omega = d\rho . \left \lbrace i \frac{d\omega}{dx} + j \frac{d\omega}{dy} + k \frac{d\omega}{dz} \right \rbrace.\]
If we set
\[\begin{aligned} \nabla \omega & = i \frac{d\omega}{dx} + j \frac{d\omega}{dy} + k \frac{d\omega}{dz}, \\ d\omega & = d\rho . \nabla \omega.\end{aligned}\]
Here $\nabla$ stands for
\[i \frac{d}{dx} + j \frac{d}{dy} + k \frac{d}{dz},\]
exactly as in No.~\Go{g2-3-n52}{52}, except that it is here applied to a vector and produces a dyadic, while in the former case it was applied to a scalar and produced a vector. The dyadic $\nabla \omega$ represents the nine differential coefficients of the three components of $\omega$ with respect to $x$, $y,$ and $z,$ just as the vector $\nabla u$ (where $u$ is a scalar function of $\rho$) represents the three differential coefficients of the scalar $u$ with respect to $x$, $y,$ and $z.$

It is evident that the expressions $\nabla . \omega$ and $\nabla \times \omega$ already defined (No.~\Go{g2-3-n54}{54}) are equivalent to $\{ \nabla \omega \}_{\text{S}}$ and $\{ \nabla \omega \}_{\times}.$

\Num{g2-3-n160}{160}{N}An important case is that in which the vector operated on is of the form $\nabla u.$ We have then
\[d \nabla u = d\rho . \nabla \nabla u,\]
where
\[\nabla \nabla u = \begin{Bmatrix}\frac{d^2u}{dx^2}ii & + \frac{d^2u}{dx \, dy} ij & + \frac{d^2u}{dx \, dz} ik \\\noalign{\vskip 5pt}+ \frac{d^2u}{dy \, dx} ji & + \frac{d^2u}{dy^2} jj & + \frac{d^2u}{dy \, dz} jk \\\noalign{\vskip 5pt}+ \frac{d^2u}{dz \, dx} ki & + \frac{d^2u}{dz \, dy} kj & + \frac{d^2u}{dz^2} kk.\end{Bmatrix}\]
This dyadic, which is evidently self-conjugate, represents the six
\Pg{g2-76}{76}differential coefficients of the second order of $u$ with respect to $x$, $y,$ and $z.$\footnote{We might proceed to higher steps in differentiation by means of the triadics $\nabla \nabla \omega$, $\nabla \nabla \nabla u,$ the tetradics $\nabla \nabla \nabla \omega$, $\nabla \nabla \nabla \nabla u,$ etc. See note on page~\Go{g2-74}{74}. In like manner a dyadic function of position in space ($\Phi$) might be differentiated by means of the triadic $\nabla \Phi,$ the tetradic $\nabla \nabla \Phi,$ etc.}

\Num{g2-3-n161}{161}{N}The operators $\nabla \times$ and $\nabla .$ may be applied to dyadics in a manner entirely analogous to their use with scalars. Thus we may define $\nabla \times \Phi$ and $\nabla . \Phi$ by the equations
\[\begin{aligned} \nabla \times \Phi & = i \times \frac{d\Phi}{dx} + j \times \frac{d\Phi}{dy} + k \times \frac{d\Phi}{dz} \\ \nabla . \Phi & = i . \, \frac{d\Phi}{dx} + j . \, \frac{d\Phi}{dy} + k . \, \frac{d\Phi}{dz}. \end{aligned}\]
Then, if
\[\begin{aligned} \Phi & = \alpha i + \beta j + \gamma k, \\ \nabla \times \Phi & = \nabla \times \alpha i + \nabla \times \beta j + \nabla \times \gamma k. \\ \nabla . \Phi & = \nabla . \alpha i + \nabla . \beta j + \nabla . \gamma k. \end{aligned}\]
Or, if
\[\begin{aligned} \Phi & = i \alpha + j \beta + k \gamma, \\ \nabla \times \Phi & = i \left[ \frac{d\gamma}{dy} - \frac{d\beta}{dz} \right] + j \left[ \frac{d\alpha}{dz} - \frac{d\gamma}{dx} \right] + k \left[ \frac{d\beta}{dx} - \frac{d\alpha}{dy} \right], \\ \nabla . \Phi & = \frac{d\alpha}{dx} + \frac{d\beta}{dy} + \frac{d\gamma}{dz}.\end{aligned}\]

\Num{g2-3-n162}{162}{N}We may now regard $\nabla . \nabla$ in expressions like $\nabla . \nabla \omega$ as representing two successive operations, the result of which will be
\[\frac{d^2\omega}{dx^2} + \frac{d^2\omega}{dy^2} + \frac{d^2\omega}{dz^2}\]
in accordance with the definition of No.~\Go{g2-3-n70}{70}. We may also write $\nabla . \nabla \Phi$ for
\[\frac{d^2\Phi}{dx^2} + \frac{d^2\Phi}{dy^2} + \frac{d^2\Phi}{dz^2},\]
although in this case we cannot regard $\nabla . \nabla$ as representing two successive operations until we have defined $\nabla \Phi.$\footnote{See footnote to No.~\Go{g2-3-n160}{160}.}

That $\nabla . \nabla \Phi = \nabla \nabla . \Phi - \nabla \times \nabla \times \Phi$ will be evident if we suppose $\Phi$ to be expressed in the form $\alpha i + \beta j + \gamma k.$ (See No.~\Go{g2-3-n71}{71}.)

\Num{g2-3-n163}{163}{N}We have already seen that
\[u'' - u' = \int d\rho . \nabla u,\]
where $u'$ and $u''$ denote the values of $u$ at the beginning and the end of the line to which the integral relates. The same relation will hold for a vector; i.e.,
\[\omega '' - \omega ' = \int d\rho . \nabla \omega.\]

\Num{g2-3-n164}{164}{N}\Pg{g2-77}{77}The following equations between surface-integrals for a closed surface and volume-integrals for the space enclosed seem worthy of mention. One or two have already been given, and are here repeated for the sake of comparison.
\[\iint d\sigma \, u = \iiint dv \, \nabla u, \tag*{\EqT{g2-e-3-n164-1}(1)}\]
\[\iint d\sigma \, \omega = \iiint dv \, \nabla \omega, \tag*{\EqT{g2-e-3-n164-2}(2)}\]
\[\iint d\sigma . \omega = \iiint dv \, \nabla . \omega, \tag*{\EqT{g2-e-3-n164-3}(3)}\]
\[\iint d\sigma . \Phi = \iiint dv \, \nabla . \Phi, \tag*{\EqT{g2-e-3-n164-4}(4)}\]
\[\iint d\sigma \times \omega = \iiint dv \, \nabla \times \omega, \tag*{\EqT{g2-e-3-n164-5}(5)}\]
\[\iint d\sigma \times \Phi = \iiint dv \, \nabla \times \Phi. \tag*{\EqT{g2-e-3-n164-6}(6)}\]
It may aid the memory of the student to observe that the transformation may be effected in each case by substituting $\iiint dv \, \nabla$ for $\iint d\sigma.$

\Num{g2-3-n165}{165}{N}The following equations between line-integrals for a closed line and surface-integrals for any surface bounded by the line, may also be mentioned. (One of these has already been given. See No.~\Go{g2-3-n60}{60}.)
\[\int d\rho \, u = \iint d\sigma \times \nabla u, \tag*{\EqT{g2-e-3-n165-1}(1)}\]
\[\int d\rho \, \omega = \iint d\sigma \times \nabla \omega, \tag*{\EqT{g2-e-3-n165-2}(2)}\]
\[\int d\rho . \omega = \iint d\sigma . \nabla \times \omega, \tag*{\EqT{g2-e-3-n165-3}(3)}\]
\[\int d\rho . \Phi = \iint d\sigma . \nabla \times \Phi, \tag*{\EqT{g2-e-3-n165-4}(4)}\]
\[\int d\rho \times \omega = \iint \nabla \omega . d\sigma - \iint d\sigma \, \nabla . \omega. \tag*{\EqT{g2-e-3-n165-5}(5)}\]
These transformations may be effected by substituting $\iint [d\sigma \times \nabla]$ for $\int d\rho.$ The brackets are here introduced to indicate that the multiplication of $d\sigma$ with the $i$, $j$, $k$ implied in $\nabla$ is to be performed before any other multiplication which may be required by a subsequent sign. (This notation is not recommended for ordinary use, but only suggested as a mnemonic artifice.)

\Num{g2-3-n166}{166}{N}To the equations in No.~\Go{g2-3-n65}{65} may be added many others, as,
\[\nabla [u \omega] = \nabla u \omega + u \nabla \omega, \tag*{\EqT{g2-e-3-n166-1}(1)}\]
\[\nabla [\tau \times \omega] = \nabla \tau \times \omega - \nabla \omega \times \tau, \tag*{\EqT{g2-e-3-n166-2}(2)}\]
\[\nabla \times [\tau \times \omega] = \omega . \nabla \tau - \nabla . \tau \omega - \tau . \nabla \omega + \nabla . \omega \tau, \tag*{\EqT{g2-e-3-n166-3}(3)}\]
\[\nabla (\tau . \omega) = \nabla \tau . \omega + \nabla \omega . \tau, \tag*{\EqT{g2-e-3-n166-4}(4)}\]
\[\nabla . \{ \tau \omega \} = \nabla . \tau \omega + \tau . \nabla \omega, \tag*{\EqT{g2-e-3-n166-5}(5)}\]
\[\nabla \times \{\tau \omega \} = \nabla \times \tau \omega - \tau \times \nabla \omega, \tag*{\EqT{g2-e-3-n166-6}(6)}\]
\[\nabla . \{ u \Phi \} = \nabla u . \Phi + u \nabla . \Phi, \tag*{\EqT{g2-e-3-n166-7}(7)}\]
\[\text{etc.}\]
The principle in all these cases is that if we have one of the operators $\nabla$, $\nabla.$, $\nabla \times$ prefixed to a product of any kind, and we make any
\Pg{g2-78}{78}transformation of the expression which would be allowable if the $\nabla$ were a vector (viz., by changes in the order of the factors, in the signs of multiplication, in the parentheses written or implied, etc.), by which changes the $\nabla$ is brought into connection with one particular factor, the expression thus transformed will represent the part of the value of the original expression which results from the variation of that factor.

\Num{g2-3-n167}{167}{N}From the relations indicated in the last four paragraphs, may be obtained directly a great number of transformations of definite integrals similar to those given in Nos.~\Go{g2-3-n74}{74}--\Go{g2-3-n77}{77}, and corresponding to those known in the scalar calculus by the name of \textit{integration by parts}.

\Num{g2-3-n168}{168}{N}The student will now find no difficulty in generalizing the integrations of differential equations given in Nos.~\Go{g2-3-n78}{78}--\Go{g2-3-n89}{89} by applying to vectors those which relate to scalars, and to dyadics those which relate to vectors.

\Num{g2-3-n169}{169}{N}The propositions in No.~\Go{g2-3-n90}{90} relating to minimum values of the volume-integral $\iiint u\omega . \omega \, dv$ may be generalized by substituting $\omega . \Phi . \omega$ for $u\omega . \omega$, $\Phi$ being a given dyadic function of position in space.

\Num{g2-3-n170}{170}{N}The theory of the integrals which have been called potentials, Newtonians, etc. (see Nos.~\Go{g2-3-n91}{91}--\Go{g2-3-n102}{102}) may be extended to cases in which the operand is a vector instead of a scalar or a dyadic instead of a vector. So far as the demonstrations are concerned, the case of a vector may be reduced to that of a scalar by considering separately its three components, and the case of a dyadic may be reduced to that of a vector, by supposing the dyadic expressed in the form $\phi i + \chi j + \omega k$ and considering each of these terms separately.

\SecH{g2-3-s17}{CHAPTER V.\\[3pt] \HSc{concerning transcendental functions of dyadics.}}

\Num{g2-3-n171}{171}{N}\textit{Def.}---The \textit{exponential function}, the \textit{sine} and the \textit{cosine} of a dyadic may be defined by infinite series, exactly as the corresponding functions in scalar analysis, viz.,
\[\begin{aligned} e^{\Phi} & = \text{I} + \Phi + \tfrac{1}{2}\Phi^2 + \tfrac{1}{2.3} \Phi^3 + \text{etc.,} \\ \sin \Phi & = \Phi - \tfrac{1}{2.3} \Phi^3 + \tfrac{1}{2.3.4.5} \Phi^{5} - \text{etc.,} \\ \cos \Phi & = \text{I} - \tfrac{1}{2} \Phi^2 + \tfrac{1}{2.3.4} \Phi^4 - \text{etc.} \end{aligned}\]
These series are always convergent. For every value of $\Phi$ there is one and only one value of each of these functions. The exponential function may also be defined as the limit of the expression
\[\left( \text{I} + \frac{\Phi}{\text{N}} \right)^{\text{N}},\]
\Pg{g2-79}{79}when $\text{N},$ which is a whole number, is increased indefinitely. That this definition is equivalent to the preceding, will appear if the expression is expanded by the binomial theorem, which is evidently applicable in a case of this kind.

These functions of $\Phi$ are homologous with $\Phi.$

\Num{g2-3-n172}{172}{N}We may define the logarithm as the function which is the inverse of the exponential, so that the equations
\[\begin{aligned} e^{\Psi} & = \Phi, \\ \Psi & = \log \Phi, \end{aligned}\]
are equivalent, leaving it undetermined for the present whether every dyadic has a logarithm, and whether a dyadic can have more than one.

\Num{g2-3-n173}{173}{N}It follows at once from the second definition of the exponential function that, if $\Phi$ and $\Psi$ are homologous,
\[e^{\Phi} . e^{\Psi} = e^{\Phi + \Psi},\]
and that, if $\text{T}$ is a positive or negative whole number,
\[\{ e^{\Phi} \}^{\text{T}} = e^{\text{T}\Phi}.\]
\Num{g2-3-n174}{174}{N}If $\Xi$ and $\Phi$ are homologous dyadics, and such that
\[\Xi^{2} . \Phi = -\Phi,\]
the definitions of No.~\Go{g2-3-n171}{171} give immediately
\[\begin{aligned} e^{\Xi . \Phi} & = \cos \Phi + \Xi \, \sin \Phi, \\ e^{-\Xi . \Phi} & = \cos \Phi - \Xi \, \sin \Phi, \\ \end{aligned}\]
whence
\[\begin{aligned} \cos \Phi & = \tfrac{1}{2} \{ e^{\Xi \Phi} + e^{-\Xi \Phi} \}, \\ \sin \Phi & = -\tfrac{1}{2} \Xi \{ e^{\Xi \Phi} - e^{-\Xi \Phi} \}. \end{aligned}\]
\Num{g2-3-n175}{175}{N}If $\Phi . \Psi = \Psi . \Phi = 0,$
\[\{ \Phi + \Psi \}^2 = \Phi^2 + \Psi^2,\quad \{ \Phi + \Psi \}^3 = \Phi^3 + \Psi^3, \text{ \text{etc.}}\]
Therefore
\[\begin{aligned} e^{\Phi + \Psi} & = e^{\Phi} + e^{\Psi} - \text{I}, \\ \cos \{ \Phi + \Psi \} & = \cos \Phi + \cos \Psi - \text{I}, \\ \sin \{ \Phi + \Psi \} & = \sin \Phi + \sin \Psi. \end{aligned}\]
\Num{g2-3-n176}{176}{N}
\[\left\vert e^{\Phi} \right\vert = e^{\Phi_{\text{S}}}.\]
For the first member of this equation is the limit of
\[\left\vert \{ \text{I} + \text{N}^{-1} \Phi \}^{\text{N}} \right\vert,\ \quad \text{that is, of}\ \left\vert \text{I} + \text{N}^{-1} \Phi \right\vert^{\text{N}}.\]
If we set $\Phi = \alpha i + \beta j + \gamma k,$ the limit becomes that of
\[(1 + \text{N}^{-1} \alpha . i + \text{N}^{-1} \beta . j + \text{N}^{-1} \gamma . k)^{\text{N}},\quad\text{or}\quad (1 + \text{N}^{-1} \Phi_{\text{S}})^{\text{N}},\]
the limit of which is the second member of the equation to be proved.

\Num{g2-3-n177}{177}{N}By the definition of exponentials, the expression
\[e^{q \{ kj - jk \}}\]
represents the limit of
\[\{ \text{I} + q\text{N}^{-1} \{ kj - jk \} \}^{\text{N}}.\]
\Pg{g2-80}{80}Now $\text{I} + q\text{N}^{-1} \{ kj - jk \}$ evidently represents a versor having the axis $i$ and the infinitesimal angle of version $q\text{N}^{-1}.$ Hence the above exponential represents a versor having the same axis and the angle of version $q.$ If we set $qi = \omega,$ the exponential may be written
\[e^{\text{I} \times \omega}.\]
Such an expression therefore represents a versor. The axis and direction of rotation are determined by the direction of $\omega,$ and the angle of rotation is equal to the magnitude of $\omega.$ The value of the versor will not be affected by increasing or diminishing the magnitude of $\omega$ by $2\pi.$

\Num{g2-3-n178}{178}{N}If, as in No.~\Go{g2-3-n151}{151},
\[\Phi = a \alpha \alpha ' + b\beta \beta ' + c \gamma \gamma ',\]
the definitions of No.~\Go{g2-3-n171}{171} give
\[\begin{aligned} e^{\Phi} & = e^a \alpha \alpha ' + e^b \beta \beta ' + e^c \gamma \gamma ',\\ \cos \Phi & = \cos a \, \alpha \alpha ' + \cos b \, \beta \beta ' + \cos c \, \gamma \gamma ',\\ \sin \Phi & = \sin a \, \alpha \alpha ' + \sin b \, \beta \beta ' + \sin c \, \gamma \gamma '. \end{aligned}\]
If $a$, $b$, $c$ are positive and unequal, we may add, by No.~\Go{g2-3-n172}{172},
\[\log \Phi = \log a \alpha \alpha ' + \log b \beta \beta ' + \log c \gamma \gamma '.\]

\Num{g2-3-n179}{179}{N}If, as in No.~\Go{g2-3-n153}{153},
\[\Phi = a \alpha \alpha ' + b \{ \beta \beta ' + \gamma \gamma ' \} + c \{ \gamma \beta ' - \beta \gamma ' \} = a \alpha \alpha ' + p \, \cos q \{ \beta \beta ' + \gamma \gamma ' \} + p \, \sin \, q \{ \gamma \beta ' - \beta \gamma ' \},\]
we have by No.~\Go{g2-3-n173}{173}
\[e^{\Phi} = e^{a\alpha \alpha '} . e^{b \{ \beta \beta ' + \gamma \gamma ' \} } . e^{c \{ \gamma \beta ' - \beta \gamma ' \} }.\]
But
\[\begin{aligned} e^{a\alpha \alpha ' } & = e^a \alpha \alpha ' + \beta \beta ' + \gamma \gamma ',\\ e^{b \{ \beta \beta ' + \gamma \gamma ' \} } & = \alpha \alpha ' + e^b \{ \beta \beta ' + \gamma \gamma ' \},\\ e^{c \{ \gamma \beta ' - \beta \gamma ' \} } & = \alpha \alpha ' + \cos \, c \{ \beta \beta ' + \gamma \gamma ' \} + \sin \, c \{ \gamma \beta ' - \beta \gamma ' \}. \end{aligned}\]
Therefore,
\[e^{\Phi} = e^a \alpha \alpha ' + e^b \cos \, c \{ \beta \beta ' + \gamma \gamma ' \} + e^b \sin \, c \{ \gamma \beta ' - \beta \gamma ' \}.\]
Hence, if $a$ is positive,
\[\log \Phi = \log a \, \alpha \alpha ' + \log p \, \{ \beta \beta ' + \gamma \gamma ' \} + q \{ \gamma \beta ' - \beta \gamma ' \}.\]
Since the value of $\Phi$ is not affected by increasing or diminishing $q$ by $2\pi,$ the function $\log \Phi$ is many-valued.

To find the value of $\cos \Phi$ and $\sin \Phi,$ let us set
\[\begin{aligned} \Theta & = b \{ \beta \beta ' + \gamma \gamma ' \} + c \{ \gamma \beta ' - \beta \gamma ' \},\\ \Xi & = \gamma \beta ' - \beta \gamma '. \end{aligned}\]
Then, by No, 175,
\[\cos \Phi = \cos \{ a\alpha \alpha ' \} + \cos \Theta - \text{I}.\]
But
\[\cos \{ a \alpha \alpha ' \} - \text{I} = \cos a \alpha \alpha ' - \alpha \alpha '.\]
Therefore,
\[\cos \Phi = \cos a \alpha \alpha ' - \alpha \alpha ' + \cos \Theta.\]
\Pg{g2-81}{81}Now, by No.~\Go{g2-3-n174}{174},
\[\cos \Theta = \tfrac{1}{2} \{ e^{\Xi . \Theta} + e^{-\Xi . \Theta} \}.\]
Since
\[\begin{aligned} \Xi . \Theta & = -c \{ \beta \beta ' + \gamma \gamma ' \} + b \{ \gamma \beta ' - \beta \gamma ' \},\\ e^{\Xi . \Theta} & = \alpha \alpha ' + e^{-c} \cos b \{ \beta \beta ' + \gamma \gamma ' \} + e^{-c} \sin b \{ \gamma \beta ' - \beta \gamma ' \}, \\ e^{-\Xi . \Theta} & = \alpha \alpha ' + e^c \cos b \{ \beta \beta ' + \gamma \gamma ' \} - e^c \sin b \{ \gamma \beta ' - \beta \gamma ' \}. \end{aligned}\]
Therefore
\[\cos \Theta = \alpha \alpha ' + \tfrac{1}{2} (e^c + e^{-c}) \cos b \{ \beta \beta ' + \gamma \gamma ' \} - \tfrac{1}{2} (e^c - e^{-c}) \sin b \{ \gamma \beta ' - \beta \gamma ' \}.\]
and
\[\cos \Phi = \cos a \, \alpha \alpha ' + \tfrac{1}{2} (e^c + e^{-c}) \cos b \{ \beta \beta ' + \gamma \gamma ' \} - \tfrac{1}{2} (e^c - e^{-c}) \sin b \{ \gamma \beta ' - \beta \gamma ' \}.\]
In like manner we find
\[\sin \Phi = \sin a \, \alpha \alpha ' + \tfrac{1}{2} (e^c + e^{-c}) \sin b \{ \beta \beta ' + \gamma \gamma ' \} + \tfrac{1}{2} (e^c - e^{-c}) \cos b \{ \gamma \beta ' - \beta \gamma ' \}.\]

\Num{g2-3-n180}{180}{N}If $\alpha$, $\beta$, $\gamma$ and $\alpha '$, $\beta '$, $\gamma '$ are reciprocals, and
\[\Phi = a \, \alpha \alpha ' + b \{ \beta \beta ' + \gamma \gamma ' \} + c \, \beta \gamma ',\]
and $\text{N}$ is any whole number,
\[\Phi^{\text{N}} = a^{\text{N}} \, \alpha \alpha ' + b^{\text{N}} \{ \beta \beta ' + \gamma \gamma ' \} + \text{N} b^{\text{N} - 1} c \, \beta \gamma '.\]
Therefore,
\[\begin{aligned} e^{\Phi} & = e^a \alpha \alpha ' + e^b \{ \beta \beta ' + \gamma \gamma ' \} + e^b \, c \, \beta \gamma ',\\ \cos \Phi & = \cos a \, \alpha \alpha ' + \cos b \, \{ \beta \beta ' + \gamma \gamma ' \} - c \sin b \, \beta \gamma ',\\ \sin \Phi & = \sin a \, \alpha \alpha ' + \sin b \, \{ \beta \beta ' + \gamma \gamma ' \} + c \cos b \, \beta \gamma '. \end{aligned}\]
If $a$ and $b$ are unequal, and $c$ other than zero, we may add
\[\log \Phi = \log a \, \alpha \alpha ' + \log b \, \{ \beta \beta ' + \gamma \gamma ' \} + cb^{-1} \beta \gamma.\]

\Num{g2-3-n181}{181}{N}If $\alpha$, $\beta$, $\gamma,$ and $\alpha '$, $\beta '$, $\gamma '$ are reciprocals, and
\[\Phi = a \text{I} + b \{ \alpha \beta ' + \beta \gamma ' \} + c \, \alpha \gamma ',\]
and $\text{N}$ is a whole number,
\[\Phi^{\text{N}} = a^{\text{N}}\text{I} + \text{N}a^{\text{N} - 1} b \{ \alpha \beta ' + \beta \gamma ' \} + (\text{N}a^{\text{N} - 1}c + \tfrac{1}{2} \text{N} (\text{N} - 1) a^{\text{N} - 2}b^2)\alpha \gamma '.\]
Therefore
\[\begin{aligned} e^{\Phi} & = e^a \text{I} + e^a b \{ \alpha \beta ' + \beta \gamma ' \} + e^a (\tfrac{1}{2} b^2 + c) \alpha \gamma ',\\ \cos \Phi & = \cos a \, \text{I} - b \, \sin a \, \{ \alpha \beta ' + \beta \alpha ' \} - (\tfrac{1}{2} b^2 \cos a + c \sin a ) \alpha \gamma ',\\ \sin \Phi & = \sin a \, \text{I} + b \, \cos a \, \{ \alpha \beta ' + \beta \alpha ' \} - (\tfrac{1}{2} b^2 \sin a - c \cos a ) \alpha \gamma '. \end{aligned}\]
Unless $b = 0,$ we may add
\[\log \Phi = \log a \text{ I} + ba^{-1} \{ \alpha \beta ' + \beta \alpha ' \} + (ca^{-1} - \tfrac{1}{2}b^2 a^{-2})\alpha \gamma '.\]

\Num{g2-3-n182}{182}{N}If we suppose any dyadic $\Phi$ to vary, but with the limitation that all its values are homologous, we may obtain from the definitions of No.~\Go{g2-3-n171}{171}
\[d \{ e^{\Phi} \} = e^{\Phi} . d\Phi, \tag*{\EqT{g2-e-3-n182-1}(1)}\]
\[d \sin \Phi = \cos \Phi . d\Phi, \tag*{\EqT{g2-e-3-n182-2}(2)}\]
\[d \cos \Phi = -\sin \Phi . d\Phi, \tag*{\EqT{g2-e-3-n182-3}(3)}\]
\[d \log \Phi = \Phi^{-1} . d\Phi, \tag*{\EqT{g2-e-3-n182-4}(4)}\]
\Pg{g2-82}{82}as in the ordinary calculus, but we must not apply these equations to cases in which the values of $\Phi$ are not homologous.

\Num{g2-3-n183}{183}{N}If, however, $\Gamma$ is any constant dyadic, the variations of $t \Gamma$ will necessarily be homologous with $t \Gamma,$ and we may write without other limitation than that $\Gamma$ is constant,
\[\frac{d \{ e^{t \Gamma} \} }{dt} = \Gamma . e^{t \Gamma} \tag*{\EqT{g2-e-3-n183-1}(1)}\]
\[\frac{d \sin \{ t \Gamma \}}{dt} = \Gamma . \cos \{ t \Gamma \}, \tag*{\EqT{g2-e-3-n183-2}(2)}\]
\[\frac{d \cos \{ t \Gamma \}}{dt} = -\Gamma . \sin \{ t \Gamma \}, \tag*{\EqT{g2-e-3-n183-3}(3)}\]
\[\frac{d \log \{ t \Gamma \} }{dt} = \frac{\text{I}}{t}. \tag*{\EqT{g2-e-3-n183-4}(4)}\]

A second differentiation gives
\[\frac{d^2 \{ e^{t \Gamma} \} }{dt^2} = \Gamma^2 . e^{t \Gamma}, \tag*{\EqT{g2-e-3-n183-5}(5)}\]
\[\frac{d^2 \sin \{ t \Gamma \}}{dt^2} = - \Gamma^2 . \sin \{ t \Gamma \}, \tag*{\EqT{g2-e-3-n183-6}(6)}\]
\[\frac{d^2 \cos \{ t \Gamma \}}{dt^2} = -\Gamma^2 . \cos \{ t \Gamma \}. \tag*{\EqT{g2-e-3-n183-7}(7)}\]

\Num{g2-3-n184}{184}{N}It follows that if we have a differential equation of the form
\[\frac{d \rho}{dt} = \Gamma . \rho,\]
the integral equation will be of the form
\[\rho = e^{t \Gamma} . \rho ',\]
$\rho '$ representing the value of $\rho$ for $t = 0.$ For this gives
\[\frac{d \rho}{dt} = \Gamma . e^{t \Gamma} . \rho ' = \Gamma . \rho,\]
and the proper value of $\rho$ for $t = 0.$

\Num{g2-3-n185}{185}{N}\textit{Def.}---A flux which is a linear function of the position-vector is called a \textit{homogeneous-strain-flux} from the nature of the strain which it produces. Such a flux may evidently be represented by a dyadic.

In the equations of the last paragraph, we may suppose $\rho$ to represent a position-vector, $t$ the time, and $\Gamma$ a homogeneous-strain-flux. Then $e^{t \Gamma}$ will represent the strain produced by the flux $\Gamma$ in the time $t.$

In like manner, if $\Lambda$ represents a homogeneous strain, $\{ \log \Lambda \} / t$ will represent a homogeneous-strain-flux which would produce the strain $\Lambda$ in the time $t.$

\Num{g2-3-n186}{186}{N}\Pg{g2-83}{83}If we have
\[\frac{d^2 \rho}{dt^2} = \Gamma^2 . \rho,\]
where $\Gamma$ is complete, the integral equation will be of the form
\[\rho = e^{t \Gamma} . \alpha + e^{-t \Gamma} . \beta.\]
For this gives
\[\frac{d\rho}{dt} = \Gamma . e^{t \Gamma} . \alpha - \Gamma . e^{-t \Gamma} . \beta,\]
\[\frac{d^2 \rho}{dt^2} = \Gamma^2 . e^{t \Gamma} . \alpha + \Gamma^2 . e^{-t \Gamma} . \beta = \Gamma^2 . \rho,\]
and $\alpha$ and $\beta$ may be determined so as to satisfy the equations
\[\begin{aligned} \rho_{t = 0} & = \alpha + \beta,\\ \left[ \frac{d \rho}{dt} \right]_{t = 0} = \Gamma . \{ \alpha - \beta \}. \end{aligned}\]

\Num{g2-3-n187}{187}{N}The differential equation
\[\frac{d^2 \rho}{dt^2} = - \Gamma^2 . \rho\]
will be satisfied by
\[\rho = \cos \{ t \Gamma \} . \alpha + \sin \{ t \Gamma \} . \beta,\]
whence
\[\frac{d \rho}{dt} = -\Gamma . \sin \{ t \Gamma \} . \alpha + \Gamma . \cos \{ t \Gamma \} . \beta,\]
\[\frac{d^2 \rho}{dt^2} = -\Gamma^2 . \cos \{ t \Gamma \} . \alpha - \Gamma^2 . \sin \{ t \Gamma \} . \beta = - \Gamma^2 . \rho.\]
If $\Gamma$ is complete, the constants $\alpha$ and $\beta$ may be determined to satisfy the equations
\[\begin{aligned} \rho_{t = 0} & = \alpha,\\ \left[ \frac{d\rho}{dt} \right]_{t = 0} & = \Gamma . \beta. \end{aligned}\]
\begin{flalign*}&\text{\NumT{g2-3-n188}{188}{N} If}&& \frac{d^2 \rho}{dt^2} = \{ \Gamma^2 - \Lambda^2 \} . \rho, &&\end{flalign*}
where $\Gamma^2 - \Lambda^2$ is a complete dyadic, and
\[\Gamma . \Lambda = \Lambda . \Gamma = 0,\]
we may set
\[\rho = \{ \tfrac{1}{2} e^{t \Gamma} + \tfrac{1}{2} e^{-t \Gamma} + \cos \{ t \Lambda \} - \text{I} \} . \alpha + \{ \tfrac{1}{2} e^{t \Gamma} - \tfrac{1}{2} e^{-t \Gamma} + \sin \{ t \Lambda \} \} . \beta,\]
which gives
\[\begin{aligned} \frac{d \rho}{dt} & = \{ \tfrac{1}{2} \Gamma . e^{t \Gamma} - \tfrac{1}{2} \Gamma . e^{-t \Gamma} - \Lambda . \sin \{ t \Lambda \} \} . \alpha + \{ \tfrac{1}{2} \Gamma . e^{t \Gamma} + \tfrac{1}{2} \Gamma . e^{-t \Gamma} + \Lambda . \cos \{ t \Lambda \} \} . \beta,\\ \frac{d^2 \rho}{dt^2} & = \{ \tfrac{1}{2} \Gamma^2 . e^{t \Gamma} + \tfrac{1}{2} \Gamma^2 . e^{-t \Gamma} - \Lambda^2 . \cos \{ t \Lambda \} \} . \alpha + \{ \tfrac{1}{2} \Gamma^2 . e^{t \Gamma} - \tfrac{1}{2} \Gamma^2 . e^{-t \Gamma} - \Lambda^2 . \sin \{ t \Lambda \} \} . \beta\\ & = \{ \Gamma^2 - \Lambda^2 \} . \rho. \end{aligned}\]

\Pg{g2-84}{84}The constants $\alpha$ and $\beta$ are to be determined by
\[\begin{aligned} \rho_{t = 0} & = \alpha,\\ \left[ \frac{d \rho}{dt} \right]_{t = 0} & = \{ \Gamma + \Lambda \} . \beta. \end{aligned}\]

\Num{g2-3-n189}{189}{N}It will appear, on reference to Nos.~\Go{g2-3-n155}{155}--\Go{g2-3-n157}{157}, that every complete dyadic may be expressed in one of three forms, viz., as a square, as a square with the negative sign, or as a difference of squares of two dyadics of which both the direct products are equal to zero. It follows that every equation of the form
\[\frac{d^2 \rho}{dt^2} = \Theta . \rho,\]
where $\Theta$ is any constant and complete dyadic, may be integrated by the preceding formulæ.

\Orn{}

\SecH{g2-3-s18}{\HSc{note on bivector analysis.}\footnote{Thus far, in accordance with the purpose expressed in the footnote on page~\Go{g2-17}{17}, we have considered only real values of scalars and vectors. The object of this limitation has been to present the subject in the most elementary manner. The limitation is however often inconvenient, and does not allow the most symmetrical and complete development of the subject in many important directions. Thus in Chapter V, and the latter part of Chapter III, the exclusion of imaginary values has involved a considerable sacrifice of simplicity both in the enunciation of theorems and in their demonstration. The student will find an interesting and profitable exercise in working over this part of the subject with the aid of imaginary values, especially in the discussion of the imaginary roots of the cubic equation on page~\Go{g2-71}{71}, and in the use of the formula \[e^{\iota \Phi} = \cos \Phi + \iota \sin \Phi\] in developing the properties of the \textit{sines, cosines,} and \textit{exponentials} of dyadics.}}

\Num{g2-3-b1}{1}{N}A vector is determined by three algebraic quantities. It often occurs that the solution of the equations by which these are to be determined gives imaginary values, i.e., instead of scalars we obtain biscalars, or expressions of the form $a + \iota \, b,$ where $a$ and $b$ are scalars, and $\iota = \sqrt{-1}.$ It is most simple, and always allowable, to consider the vector as determined by its components parallel to a normal system of axes. In other words, a vector may be represented in the form
\[xi + yj + zk.\]
Now if the vector is required to satisfy certain conditions, the solution of the equations which determine the values of $x$, $y,$ and $z,$ in the most general case, will give results of the form
\[\begin{aligned} x & = x_{1} + \iota x_{2},\\ y & = y_{1} + \iota y_{2},\\ z & = z_{1} + \iota z_{2}, \end{aligned}\]
\Pg{g2-85}{85}where $x_{1}$, $x_{2}$, $y_{1}$, $y_{2}$, $z_{1}$, $z_{2}$ are scalars. Substituting these values in
\[xi + yj + zk,\]
we obtain
\[(x_{1} + \iota x_{2})i + (y_{1} + \iota y_{2})j + (z_{1} + \iota z_{2})k;\]
or, if we set
\[\begin{aligned} \rho_{1} & = x_{1}i + y_{1}j + z_{1}k,\\ \rho_{2} & = x_{2}i + y_{2}j + z_{2}k, \end{aligned}\]
we obtain
\[\rho_{1} + \iota \rho_{2}.\]
We shall call this a \textit{bivector}, a term which will include a vector as a particular case. When we wish to express a bivector by a single letter, we shall use the small German letters. Thus we may write
\[\mathfrak{r} = \rho_{1} + \iota \rho_{2}.\]
An important case is that in which $\rho_{1}$ and $\rho_{2}$ have the same direction. The bivector may then be expressed in the form $(a + \iota b)\rho,$ in which the vector factor, if we choose, may be a unit vector. In this case, we may say that the bivector has a \textit{real direction}. In fact, if we express the bivector in the form
\[(x_{1} + \iota x_{2})i + (y_{1} + \iota y_{2})j + (z_{1} + \iota z_{2})k\]
the ratios of the coefficients of $i$, $j,$ and $k,$ which determine the direction cosines of the vector, will in this case be real.

\Num{g2-3-b2}{2}{N}The consideration that operations upon bivectors may be regarded as operations upon their biscalar $x$-, $y$- and $z$-components is sufficient to show the possibility of a bivector analysis and to indicate what its rules must be. But this point of view does not afford the most simple conception of the operations which we have to perform upon bivectors. It is desirable that the definitions of the fundamental operations should be independent of such extraneous considerations as any system of axes.

The various signs of our analysis, when applied to bivectors, may therefore be defined as follows, viz.,

The bivector equation
\[\mu ' + \iota \nu ' = \mu '' + \iota \nu ''\]
implies the two vector equations
\[\mu ' = \mu '',\quad\text{and}\quad \nu ' = \nu ''.\]
\[\begin{array}{@{}RL@{}}-[ \mu + \iota \nu ] & = -\mu + \iota [- \nu]. \\\noalign{\vskip 2pt} [\mu ' + \iota \nu '] + [\mu '' + \iota \nu ''] & = [\mu ' + \mu ''] + \iota [\nu ' + \nu ''].\footnotemark \\\noalign{\vskip 2pt} [\mu ' + \iota \nu '] . [\mu '' + \iota \nu ''] & = [\mu ' . \mu '' - \nu ' . \nu ''] + \iota [\mu ' . \nu '' + \nu ' . \mu '']. \\\noalign{\vskip 2pt} [\mu ' + \iota \nu '] \times [\mu '' + \iota \nu ''] & = [\mu ' \times \mu '' - \nu ' \times \nu ''] + \iota [\mu ' \times \nu '' + \nu ' \times \mu ''].\end{array}\footnotetext{ \[\begin{array}{@{}RL@{}}(a + \iota b) [\mu + \iota \nu ] & = a \mu - b \nu + \iota [a \nu + b \mu ]. \\\noalign{\vskip 2pt} [\mu + \iota \nu ] (a + \iota b) & = \mu a - \nu b + \iota [\mu b + \nu a].\end{array}\] Therefore the position of the scalar factor is indifferent. [Note in Gibbs's hand.]}\]

\Pg{g2-86}{86}With these definitions, a great part of the laws of vector analysis may be applied at once to bivector expressions. But an equation which is impossible in vector analysis may be possible in bivector analysis, and in general the number of roots of an equation, or of the values of a function, will be different according as we recognize, or do not recognize, imaginary values.

\Num{g2-3-b3}{3}{N}\textit{Def.}---Two bivectors, or two biscalars, are said to be \textit{conjugate}, when their real parts are the same, and their imaginary parts differ in sign, and in sign only.

Hence, the product of the conjugates of any number of bivectors and biscalars is the conjugate of the product of the bivectors and biscalars. This is true of any kind of product.

The products of a vector and its conjugate are as follows:
\[\begin{array}{@{}RL@{}}[ \mu + \iota \nu ] . [ \mu - \iota \nu ] & = \mu . \mu + \nu . \nu \\\noalign{\vskip 2pt} [ \mu + \iota \nu ] \times [ \mu - \iota \nu ] & = 2 \iota \nu \times \mu \\\noalign{\vskip 2pt} [ \mu + \iota \nu ] [ \mu - \iota \nu ] & = \{ \mu \mu + \nu \nu \} + \iota \{ \nu \mu - \mu \nu \}.\end{array}\]

Hence, if $\mu$ and $\iota \nu$ represent the real and imaginary parts of a bivector, the values of
\[\mu . \mu + \nu . \nu,\quad \mu \times \nu,\quad \mu \mu + \nu \nu,\quad \nu \mu - \mu \nu,\]
are not affected by multiplying the bivector by a biscalar of the form $a + \iota b,$ in which $a^2 + b^2 = 1,$ say a \textit{cyclic scalar}. Thus, if we set
\[\mu ' + \iota \nu ' = (a + \iota b) [\mu + \iota \nu],\]
we shall have
\[\mu ' - \iota \nu ' = (a - \iota b) [\mu - \iota \nu ],\]
and
\[[\mu ' + \iota \nu '] . [\mu ' - \iota \nu '] = [\mu + \iota \nu ] . [\mu - \iota \nu ].\]
That is,
\[\mu ' . \mu ' + \nu ' . \nu ' = \mu . \mu + \nu . \nu;\]
and so in the other cases.

\Num{g2-3-b4}{4}{N}\textit{Def.}---In biscalar analysis, the product of a biscalar and its conjugate is a positive scalar. The positive square root of this scalar is called the modulus of the biscalar. In bivector analysis, the direct product of a bivector and its conjugate is, as seen above, a positive scalar. The positive square root of this scalar may be called the \textit{modulus} of the \textit{bivector}. When this modulus vanishes, the bivector vanishes, and only in this case. If the bivector is multiplied by a biscalar, its modulus is multiplied by the modulus of the biscalar. The conjugate of a (real) vector is the vector itself, and the modulus of the vector is the same as its magnitude.

\Num{g2-3-b5}{5}{N}\textit{Def.}---If between two vectors, $\alpha$ and $\beta,$ there subsists a relation of the form
\[\alpha = n \beta,\]
\Pg{g2-87}{87}where $n$ is a scalar, we say that the vectors are parallel. Analogy leads us to call two bivectors \textit{parallel,} when there subsists between them a relation of the form
\[\mathfrak{a} = m\mathfrak{b},\]
where $m$ (in the most general case) is a biscalar.

To aid us in comprehending the geometrical signification of this relation, we may regard the biscalar as consisting of two factors, one of which is a positive scalar (the modulus of the biscalar), and the other may be put in the form $\cos q + \iota \sin q.$ The effect of multiplying a bivector by a positive scalar is obvious. To understand the effect of a multiplier of the form $\cos q + \iota \sin q$ upon a bivector $\mu + \iota \nu,$ let us set
\[\mu ' + \iota \nu ' = (\cos q + \iota \sin q) [\mu + \iota \nu].\]
We have then
\[\begin{aligned} \mu ' & = \cos q \mu - \sin q \nu,\\ \nu ' & = \cos q \nu + \sin q \mu. \end{aligned}\]
Now if $\mu$ and $\nu$ are of the same magnitude and at right angles, the effect of the multiplication is evidently to rotate these vectors in their plane an angular distance $q,$ which is to be measured in the direction from $\nu$ to $\mu.$ In any case we may regard $\mu$ and $\nu$ as the projections (by parallel lines) of two perpendicular vectors of the same length. The two last equations show that $\mu '$ and $\nu '$ will be the projections of the vectors obtained by the rotation of these perpendicular vectors in their plane through the angle $q.$ Hence, if we construct an ellipse of which $\mu$ and $\nu$ are conjugate semi-diameters, $\mu '$ and $\nu '$ will be another pair of conjugate semi-diameters, and the sectors between $\mu$ and $\mu '$ and between $\nu$ and $\nu ',$ will each be to the whole area of the ellipse as $q$ to $2 \pi,$ the sector between $\nu$ and $\nu '$ lying on the same side of $\nu$ and $\mu,$ and that between $\mu$ and $\mu '$ lying on the same side of $\mu$ as $-\nu.$

It follows that any bivector $\mu + \iota \nu$ may be put in the form
\[(\cos q + \iota \sin q) [\alpha + \iota \beta],\]
in which $\alpha$ and $\beta$ are at right angles, being the semi-axes of the ellipse of which $\mu$ and $\nu$ are conjugate semi-diameters. This ellipse we may call the \textit{directional ellipse} of the bivector. In the case of a real vector, or of a vector having a real direction, it reduces to a straight line. In any other case, the angular direction from the imaginary to the real part of the bivector is to be regarded as positive in the ellipse, and the specification of the ellipse must be considered incomplete without the indication of this direction.

Parallelism of bivectors, then, signifies the similarity and similar position of their directional ellipses. Similar position includes identity of the angular directions mentioned above.

\Num{g2-3-b6}{6}{N}\Pg{g2-88}{88}To reduce a given bivector $\mathfrak{r}$ to the above form, we may set
\[\begin{aligned} \mathfrak{r} . \mathfrak{r} & = (\cos q + \iota \sin q)^2 [\alpha + \iota \beta] . [\alpha + \iota \beta] \\ & = (\cos 2q + \iota \sin 2q) (\alpha . \alpha - \beta . \beta) \\ & = a + \iota b, \end{aligned}\]
where $a$ and $b$ are scalars, which we may regard as known. The value of $q$ may be determined by the equation
\[\tan 2q = \frac{b}{a},\]
the quadrant to which $2q$ belongs being determined so as to give $\sin 2q$ and $\cos 2q$ the same signs as $b$ and $a.$ Then $\alpha$ and $\beta$ will be given by the equation
\[\alpha + \iota \beta = (\cos q - \iota \sin q) \mathfrak{r}.\]
The solution is indeterminate when the real and imaginary parts of the given bivector are perpendicular and equal in magnitude. In this case the directional ellipse is a circle, and the bivector may be called \textit{circular.} The criterion of a circular bivector is
\[\mathfrak{r} . \mathfrak{r} = 0.\]

It is especially to be noticed that from this equation we cannot conclude that
\[\mathfrak{r} = 0,\]
as in the analysis of real vectors. This may also be shown by expressing $\mathfrak{r}$ in the form $xi + yj + zk,$ in which $x$, $y$, $z$ are biscalars. The equation then becomes
\[x^2 + y^2 + z^2 = 0,\]
which evidently does not require $x$, $y,$ and $z$ to vanish, as would be the case if only real values are considered.

\Num{g2-3-b7}{7}{N}\textit{Def.}---We call two vectors $\rho$ and $\sigma$ perpendicular when $\rho . \sigma = 0.$ Following the same analogy, we shall call two bivectors $\mathfrak{r}$ and $\mathfrak{s}$ perpendicular, when
\[\mathfrak{r} . \mathfrak{s} = 0.\]
In considering the geometrical signification of this equation, we shall first suppose that the real and imaginary components of $\mathfrak{r}$ and $\mathfrak{s}$ lie in the same plane, and that both $\mathfrak{r}$ and $\mathfrak{s}$ have not real directions. It is then evidently possible to express them in the form
\[m [\alpha + \iota \beta],\quad m' [\alpha ' + \iota \beta '],\]
where $m$ and $m'$ are biscalar, $\alpha$ and $\beta$ are at right angles, and $\alpha'$ parallel with $\beta.$ Then the equation $\mathfrak{r} . \mathfrak{s} = 0$ requires that
\[\beta . \beta ' = 0,\quad\text{and}\quad \alpha . \beta ' + \beta . \alpha ' = 0.\]
This shows that the directional ellipses of the two bivectors are similar and the angular direction from the real to the imaginary
\Pg{g2-89}{89}component is the same in both, but the major axes of the ellipses are perpendicular. The case in which the directions of $\mathfrak{r}$ and $\mathfrak{s}$ are real, forms no exception to this rule.

It will be observed that every circular bivector is perpendicular to itself, and to every parallel bivector.

If two bivectors, $\mu + \iota \nu$, $\, \mu ' + \iota \nu ',$ which do not lie in the same plane are perpendicular, we may resolve $\mu$ and $\nu$ into components parallel and perpendicular to the plane of $\mu '$ and $\nu '.$ The components perpendicular to the plane evidently contribute nothing to the value of
\[[\mu + \iota \nu] . [\mu ' + \iota \nu '].\]
Therefore the components of $\mu$ and $\nu$ parallel to the plane of $\mu '$, $\nu ',$ form a bivector which is perpendicular to $\mu ' + \iota \nu '.$ That is, if two bivectors are perpendicular, the directional ellipse of either, projected upon the plane of the other and rotated through a quadrant in that plane, will be similar and similarly situated to the directional ellipse of the second.

\Num{g2-3-b8}{8}{N}A bivector may be divided in one and only one way into parts parallel and perpendicular to another, provided that the second is not circular. If $\mathfrak{a}$ and $\mathfrak{b}$ are the bivectors, the parts of $\mathfrak{a}$ will be
\[\frac{\mathfrak{b . a}}{\mathfrak{b . b}}\mathfrak{b}\quad\text{and}\quad \mathfrak{a} - \frac{\mathfrak{b . a}}{\mathfrak{b . b}}\mathfrak{b}.\]
If $\mathfrak{b}$ is circular, the resolution of $\mathfrak{a}$ is impossible, unless it is perpendicular to $\mathfrak{b}.$ In this case the resolution is indeterminate.

\Num{g2-3-b9}{9}{N}Since $\mathfrak{a} \times \mathfrak{b} . \mathfrak{a} = 0,$ and $\mathfrak{a} \times \mathfrak{b} . \mathfrak{b} = 0$, $\, \mathfrak{a} \times \mathfrak{b}$ is perpendicular to $\mathfrak{a}$ and $\mathfrak{b}.$ We may regard the plane of the product as determined by the condition that the directional ellipses of the factors projected upon it become similar and similarly situated. The directional ellipse of the product is similar to these projections, but its orientation is different by 90$^\circ$. It may easily be shown that $\mathfrak{a} \times \mathfrak{b}$ vanishes only with $\mathfrak{a}$ or $\mathfrak{b},$ or when $\mathfrak{a}$ and $\mathfrak{b}$ are parallel.

\Num{g2-3-b10}{10}{N}The bivector equation
\[(\mathfrak{a} \times \mathfrak{b} . \mathfrak{c}) \mathfrak{d} - (\mathfrak{b} . \mathfrak{c} \times \mathfrak{d}) \mathfrak{a} + (\mathfrak{c} . \mathfrak{d} \times \mathfrak{a}) \mathfrak{b} - (\mathfrak{d} . \mathfrak{a} \times \mathfrak{b}) \mathfrak{c} = 0\]
is identical, as may be verified by substituting expressions of the form $xi + yj + zk$ ($x$, $y$, $z$ being biscalars), for each of the bivectors. (Compare No.~\Go{g2-3-n37}{37}.) This equation shows that if the product $\mathfrak{a} \times \mathfrak{b}$ of any two bivectors vanishes, one of these will be equal to the other with a biscalar coefficient, that is, they will be parallel, according to the definition given above. If the product $\mathfrak{a} . \mathfrak{b} \times \mathfrak{c}$ of any three bivectors vanishes, the equation shows that one of these may be expressed as a sum of the other two with biscalar coefficients. In this case, we may say (from the analogy of the scalar analysis) that the three bivectors are complanar. (This does not imply that they
\Pg{g2-90}{90}lie in any same \textit{real} plane.) If $\mathfrak{a} . \mathfrak{b} \times \mathfrak{c}$ is not equal to zero, the equation shows that any fourth bivector may be expressed as a sum of $\mathfrak{a}$, $\mathfrak{b},$ and $\mathfrak{c}$ with biscalar coefficients, and indicates how these coefficients may be determined.

\Num{g2-3-b11}{11}{N}The equation
\[(\mathfrak{r} . \mathfrak{a}) \mathfrak{b} \times \mathfrak{c} + (\mathfrak{r} . \mathfrak{b}) \mathfrak{c} \times \mathfrak{a} + (\mathfrak{r} . \mathfrak{c}) \mathfrak{a} \times \mathfrak{b} = (\mathfrak{a} \times \mathfrak{b} . \mathfrak{c}) \mathfrak{r}\]
is also identical, as may easily be verified. If we set
\[\mathfrak{c} = \mathfrak{a} \times \mathfrak{b},\]
and suppose that
\[\mathfrak{r} . \mathfrak{a} = 0,\quad \mathfrak{r} . \mathfrak{b} = 0,\]
the equation becomes
\[(\mathfrak{r} . \mathfrak{a} \times \mathfrak{b}) \mathfrak{a} \times \mathfrak{b} = (\mathfrak{a} \times \mathfrak{b} . \mathfrak{a} \times \mathfrak{b}) \mathfrak{r}.\]
This shows that if a bivector $\mathfrak{r}$ is perpendicular to two bivectors $\mathfrak{a}$ and $\mathfrak{b},$ which are not parallel, $\mathfrak{r}$ will be parallel to $\mathfrak{a} \times \mathfrak{b}.$ Therefore all bivectors which are perpendicular to two given bivectors are parallel to each other, unless the given two are parallel.

\PaperH{g2-paper-4}{\Pg{g2-91}{91}IV.}{ON MULTIPLE ALGEBRA.}{\textsc{Address before the Section of Mathematics and Astronomy of the American Association for the Advancement of Science, by the Vice-President.}\\[2pt] First printed in the \textit{Proceedings of the American Association for the Advancement of Science}, vol.~35, pp.~37--66 (1886).}

\textsc{It} has been said that ``the human mind has never invented a labor-saving machine equal to algebra.''\footnote{\textit{The Nation,} vol.~xxxiii, p.~237.} If this be true, it is but natural and proper that an age like our own, characterized by the multiplication of labor-saving machinery, should be distinguished by an unexampled development of this most refined and most beautiful of machines. That such has been the case, none will question. The improvement has been in every part. Even to enumerate the principal lines of advance would be a task for any one; for me an impossibility. But if we should ask, in what direction the advance has been made which is to characterize the development of algebra in our day, we may, I think, point to that broadening of its field and methods which gives us \textit{multiple algebra}.

Of the importance of this change in the conception of the office of algebra, it is hardly necessary to speak: that it is really characteristic of our time will be most evident if we go back some two or three-score years, to the time when the seeds were sown which are now yielding so abundant a harvest. The failure of Möbius, Hamilton, Grassmann, Saint-Venant to make an immediate impression upon the course of mathematical thought in any way commensurate with the importance of their discoveries is the most conspicuous evidence that the times were not ripe for the methods which they sought to introduce. A satisfactory theory of the imaginary quantities of ordinary algebra, which is essentially a simple case of multiple algebra, with difficulty obtained recognition in the first third of this century. We must observe that this \textit{double algebra}, as it has been called, was not sought for or invented;---it forced itself, unbidden, upon the attention of mathematicians, and with its rules already formed.

\Pg{g2-92}{92}But the idea of double algebra, once received, although as it were unwillingly, must have suggested to many minds more or less distinctly the possibility of other multiple algebras, of higher orders, possessing interesting or useful properties.

The application of double algebra to the geometry of the plane suggested not unnaturally to Hamilton the idea of a triple algebra which should be capable of a similar application to the geometry of three dimensions. He was unable to find a satisfactory triple algebra, but discovered at length a quadruple algebra, \textit{quaternions}, which answered his purpose, thus satisfying, as he says in one of his letters, an intellectual want which had haunted him at least fifteen years. So confident was he of the value of this algebra, that the same hour he obtained permission to lay his discovery before the Royal Irish Academy, which he did on November 13, 1843.\footnote{\textit{Phil. Mag.} (3), vol.~xxv, p.~490; \textit{North British Review}, vol.~xlv (1866), p.~57.} This system of multiple algebra is far better known than any other, except the ordinary double algebra of imaginary quantities,---far too well known to require any especial notice at my hands. All that here requires our attention is the close historical connection between the imaginaries of ordinary algebra and Hamilton's system, a fact emphasized by Hamilton himself and most writers on quaternions. It was quite otherwise with Möbius and Grassmann.

The point of departure of the \textit{Barycentrischer Calcul} of Möbius, published in 1827,---a work of which Clebsch has said that it can never be admired enough,\footnote{See his eulogy on Plücker, p.~14, \textit{Gött. Abhandl.}, vol.~xvi.}---is the use of equations in which the terms consist of letters representing points with numerical coefficients, to express barycentric relations between the points. Thus, that the point $S$ is the centre of gravity of weights, $a$, $b$, $c$, $d,$ placed at the points $A$, $B$, $C$, $D,$ respectively, is expressed by the equation
\[(a + b + c + d)S = aA + bB + cC + dD.\]
An equation of the more general form
\[aA + bB + cC + \text{etc.} = pP + qQ + rR + \text{etc.}\]
signifies that the weights $a$, $b$, $c,$ etc., at the points $A$, $B$, $C,$ etc., have the same sum and the same centre of gravity as the weights $p$, $q$, $r,$ etc., at the points $P$, $Q$, $R,$ etc., or, in other words, that the former are barycentrically equivalent to the latter. Such equations, of which each represents four ordinary equations, may evidently be multiplied or divided by scalars,\footnote{I use this term in Hamilton's sense, to denote the ordinary positive and negative quantities of algebra. It may, however, be observed that in most cases in which I shall have occasion to use it, the proposition would hold without exclusion of imaginary quantities,---that this exclusion is generally for simplicity and not from necessity.} may be added or subtracted, and may have
\Pg{g2-93}{93}their terms arranged and transposed, exactly like the ordinary equations of algebra. It follows that the elimination of letters representing points from equations of this kind is performed by the rules of ordinary algebra. This is evidently the beginning of a quadruple algebra, and is identical, as far as it goes, with Grassmann's marvellous geometrical algebra.

In the same work we find also, for the first time so far as I am aware, the distinction of positive and negative consistently carried out on the designation of segments of lines, of triangles, and of tetrahedra, viz., that a change in place of two letters, in such expressions as $AB$, $ABC$, $ABCD,$ is equivalent to prefixing the negative sign. It is impossible to overestimate the importance of this step, which gives to designations of this kind the generality and precision of algebra.

Moreover, if $A$, $B$, $C$ are three points in the same straight line, and $D$ any point outside of that line, the author observes that we have
\[AB + BC + CA = 0,\]
and also, with $D$ prefixed,
\[DAB + DBC + DCA = 0.\]
Again, if $A$, $B$, $C$, $D$ are four points in the same plane, and $E$ any point outside of that plane, we have
\[ABC - BCD + CDA - DAB = 0,\]
and also, with $E$ prefixed,
\[EABC - EBCD + ECDA - EDAB = 0.\]

The similarity to multiplication in the derivation of these formulæ cannot have escaped the author's notice. Yet he does not seem to have been able to generalize these processes. It was reserved for the genius of Grassmann to see that $AB$ might be regarded as the product of $A$ and $B$, $\, DAB$ as the product of $D$ and $AB,$ and $EABC$ as the product of $E$ and $ABC.$ That Möbius could not make this step was evidently due to the fact that he had not the conception of the addition of other multiple quantities than such as may be represented by masses situated at points. Even the addition of vectors (i.e., the fact that the composition of directed lines could be treated as an addition) seems to have been unknown to him at this time, although he subsequently discovered it, and used it in his \textit{Mechanik des Himmels}, which was published in 1843. This addition of vectors, or \textit{geometrical addition}, seems to have occurred independently to many persons.

Seventeen years after the \textit{Barycentrischer Calcul}, in 1844, the year in which Hamilton's first papers on quaternions appeared in print, Grassmann published his \textit{Lineale Ausdehnungslehre}, in which he developed the idea and the properties of the \textit{external} or \textit{combinatorial}
\Pg{g2-94}{94}\textit{product}, a conception which is perhaps to be regarded as the greatest monument of the author's genius. This volume was to have been followed by another, of the nature of which some intimation was given in the preface and in the work itself. We are especially told that the \textit{internal product,}\footnote{See the preface.} which for vectors is identical except in sign with the scalar part of Hamilton's product (just as Grassmann's external product of two vectors is practically identical with the vector part of Hamilton's product), and the \textit{open product},\footnote{See §~172.} which in the language of to-day would be called a matrix, were to be treated in the second volume. But both the internal product of vectors and the open product are clearly defined, and their fundamental properties indicated, in this first volume.

This remarkable work remained unnoticed for more than twenty years, a fact which was doubtless due in part to the very abstract and philosophical manner in which the subject was presented. In consequence of this neglect the author changed his plan, and instead of a supplementary volume published in 1862 a single volume entitled \textit{Ausdehnungslehre}, in which were treated, in an entirely different style, the same topics as in the first volume, as well as those which he had reserved for the second.

Deferring for the moment the discussion of these topics in order to follow the course of events, we find in the year following the first \textit{Ausdehnungslehre} a remarkable memoir of Saint-Venant\footnote{\textit{Comptes Rendus,} vol.~xxi, p.~620.}, in which are clearly described the addition both of vectors and of oriented areas, the differentiation of these with respect to a scalar quantity, and a multiplication of two vectors and of a vector and an oriented area. These multiplications, called by the author \textit{geometrical}, are entirely identical with Grassmann's external multiplication of the same quantities.

It is a striking fact in the history of the subject, that the short period of less than two years was marked by the appearance of well-developed and valuable systems of multiple algebra by British, German, and French authors, working apparently entirely independently of one another. No system of multiple algebra had appeared before, so far as I know, except such as were confined to additive processes with multiplication by scalars, or related to the ordinary double algebra of imaginary quantities. But the appearance of a single one of these systems would have been sufficient to mark an epoch, perhaps the most important epoch in the history of the subject.

In 1853 and 1854, Cauchy published several memoirs on what he called \textit{clefs algébriques.}\footnote{\textit{Comptes Rendus,} vols.~xxxvi, ff.} These were units subject generally to
\Pg{g2-95}{95}combinatorial multiplication. His principal application was to the theory of elimination. In this application, as in the law of multiplication, he had been anticipated by Grassmann.

We come next to Cayley's celebrated \textit{Memoir on the Theory of Matrices}\footnote{\textit{Phil. Trans.,} vol.~cxlviii.} in 1858, of which Sylvester has said that it seems to him to have ushered in the reign of Algebra the Second.\footnote{\textit{Amer. Journ. Math.,} vol.~vi, p.~271.} I quote this dictum of a master as showing his opinion of the importance of the subject and of the memoir. But the foundations of the theory of matrices, regarded as multiple quantities, seem to me to have been already laid in the \textit{Ausdehnungslehre} of 1844. To Grassmann's treatment of this subject we shall recur later.

After the \textit{Ausdehnungslehre} of 1862, already mentioned, we come to Hankel's \textit{Vorlesungen über die complexen Zahlen}, 1867. Under this title the author treats of the imaginary quantities of ordinary algebra, of what he calls \textit{alternirende Zahlen}, and of quaternions. These alternate numbers, like Cauchy's \textit{clefs}, are quantities subject to Grassmann's law of combinatorial multiplication. This treatise, published twenty-three years after the first \textit{Ausdehnungslehre}, marks the first impression which we can discover of Grassmann's ideas upon the course of mathematical thought. The transcendent importance of these ideas was fully appreciated by the author, whose very able work seems to have had considerable influence in calling the attention of mathematicians to the subject.

In 1870, Professor Benjamin Peirce published his \textit{Linear Associative Algebra}, subsequently developed and enriched by his son, Professor C. S. Peirce. The fact that the edition was lithographed seems to indicate that even at this late date a work of this kind could only be regarded as addressed to a limited number of readers. But the increasing interest in such subjects is shown by the republication of this memoir in 1881,\footnote{\textit{Amer. Journ. Math.,} vol.~iv.} as by that of the first \textit{Ausdehnungslehre} in 1878.

The article on quaternions which has just appeared in the \textit{Encyclopædia Britannica} mentions twelve treatises, including second editions and translations, besides the original treatises of Hamilton. That all the twelve are later than 1861 and all but two later than 1872 shows the rapid increase of interest in this subject in the last years.

Finally, we arrive at the \textit{Lectures on the Principles of Universal Algebra} by the distinguished foreigner whose sojourn among us has given such an impulse to mathematical study in this country. The publication of these lectures, commenced in 1884 in the \textit{American Journal of Mathematics}, has not as yet been completed,---a want but imperfectly supplied by the author's somewhat desultory publication
\Pg{g2-96}{96}of many remarkable papers on the same subject (which might be more definitely expressed as the algebra of matrices) in various foreign journals.

It is not an accident that this century has seen the rise of multiple algebra. The course of the development of ideas in algebra and in geometry, although in the main independent of any aid from this source, has nevertheless to a very large extent been of a character which can only find its natural expression in multiple algebra.

Our Modern Higher Algebra is especially occupied with the theory of linear transformations. Now what are the first notions which we meet in this theory? We have a set of $n$ variables, say $x$, $y$, $z,$ and another set, say $x'$, $y'$, $z',$ which are homogeneous linear functions of the first, and therefore expressible in terms of them by means of a block of $n^2$ coefficients. Here the quantities occur by sets, and invite the notations of multiple algebra. It was in fact shown by Grassmann in his first \textit{Ausdehnungslehre} and by Cauchy nine years later, that the notations of multiple algebra afford a natural key to the subject of elimination.

Now I do not merely mean that we may save a little time or space by writing perhaps $\rho$ for $x$, $y$ and $z$; $\rho '$ for $x'$, $y'$ and $z'$; and $\Phi$ for a block of $n^2$ quantities. But I mean that the subject as usually treated under the title of determinants has a stunted and misdirected development on account of the limitations of single algebra. This will appear from a very simple illustration. After a little preliminary matter the student comes generally to a chapter entitled ``Multiplication of Determinants,'' in which he is taught that the product of the determinants of two matrices may be found by performing a somewhat lengthy operation on the two matrices, by which he obtains a third matrix, and then taking the determinant of this. But what significance, what value has this theorem? For aught that appears in the majority of treatises which I have seen, we have only a complicated and lengthy way of performing a simple operation. The real facts of the case may be stated as follows:

Suppose the set of $n$ quantities $\rho '$ to be derived from the set $\rho$ by the matrix $\Phi,$ which we may express by
\[\rho ' = \Phi . \rho;\]
and suppose the set $\rho ''$ to be derived from the set $\rho '$ by the matrix $\Psi,$ i.e.,
\[\rho '' = \Psi . \rho '.\]
and
\[\rho '' = \Psi . \Phi . \rho;\]
it is evident that $\rho ''$ can be derived from $\rho$ by the operation of a single matrix, say $\Theta,$ i.e.,
\[\rho '' = \Theta . \rho,\]
so that
\[\Theta = \Psi . \Phi.\]

\Pg{g2-97}{97}In the language of multiple algebra $\Theta$ is called the product of $\Psi$ and $\Phi.$ It is of course interesting to see how it is derived from the latter, and it is little more than a schoolboy's exercise to determine this. Now this matrix has the property that its determinant is equal to the products of the determinants of $\Psi$ and $\Phi.$ And this property is all that is generally stated in the books, and the fundamental property, which is all that gives the subject its interest, that $\Theta$ is itself the product of $\Psi$ and $\Phi$ in the language of multiple algebra, i.e., that operating by $\Theta$ is equivalent to operating successively by $\Phi$ and $\Psi,$ is generally omitted. The chapter on this subject, in most treatises which I have seen, reads very like the play of Hamlet with Hamlet's part left out.

And what is the cause of this omission? Certainly not ignorance of the property in question. The fact that it is occasionally given would be a sufficient bar to this answer. It is because the author fails to see that his real subject is matrices and not determinants. Of course, in a certain sense, the author has a right to choose his subject. But this does not mean that the choice is unimportant, or that it should be determined by chance or by caprice. The problem well put is half solved, as we all know. If one chooses the subject ill, it will develop itself in a cramped manner.

But the case is really much worse than I have stated it. Not only is the true significance of the formation of $\Theta$ from $\Psi$ and $\Phi$ not given, but the student is often not taught to form the matrix which is the product of $\Psi$ and $\Phi,$ but one which is the product of one of these matrices and the conjugate of the other. Thus the proposition which is proved loses all its simplicity and significance, and must be recast before the instructor can explain its true bearings to the student. This fault has been denounced by Sylvester, and if anyone thinks I make too much of the standpoint from which the subject is viewed, I will refer him to the opening paragraphs of the ``Lectures on Universal Algebra'' in the sixth volume of the \textit{American Journal of Mathematics,} where, with a wealth of illustration and an energy of diction which I cannot emulate, the most eloquent of mathematicians expresses his sense of the importance of the substitution of the idea of the matrix for that of the determinant. If then so important, why was the idea of the matrix let slip ? Of course the writers on this subject had it to commence with. One cannot even define a determinant without the idea of a matrix. The simple fact is that in general the writers on this subject have especially developed those ideas which are naturally expressed in simple algebra, and have postponed or slurred over or omitted altogether those ideas which find their natural expression in multiple algebra. But in this subject
\Pg{g2-98}{98}the latter happen to be the fundamental ideas, and those which ought to direct the whole course of thought.

I have taken a very simple illustration, perhaps the very first theorem which meets the student after those immediately connected with the introductory definitions, both because the simplest illustration is really the best, and because I am here most at home. But the principles of multiple algebra seem to me to shed a flood of light into every corner of the subjects usually treated under the title of determinants, the subject gaining as much in breadth from the new notions as in simplicity from the new notations; and in the more intricate subjects of invariants, covariants, etc., I believe that the principles of multiple algebra are ready to perform an equal service. Certainly they make many things seem very simple to me which I should otherwise find difficult of comprehension.

Let us turn to geometry.

If we were asked to characterize in a single word our modern geometry, we would perhaps say that it is a geometry of position. Now position is essentially a multiple quantity, or, if you prefer, is naturally represented in algebra by a multiple quantity. And the growth in this century of the so-called synthetic as opposed to analytical geometry seems due to the fact that by the ordinary analysis geometers could not easily express, except in a cumbersome and unnatural manner, the sort of relations in which they were particularly interested. With the introduction of the notations of multiple algebra, this difficulty falls away, and with it the opposition between synthetic and analytical geometry.

It is, however, interesting and very instructive to observe how the ingenuity of mathematicians has often triumphed over the limitations of ordinary algebra. A conspicuous example and one of the simplest is seen in the \textit{Mécanique Analytique}, where the author, by the use of what are sometimes called indeterminate equations, is able to write in one equation the equivalent of an indefinite number. Thus the equation
\[X \, dx + Y \, dy + Z \, dz = 0,\]
by the indeterminateness of the values of $dx$, $dy$, $dz,$ is made equivalent to the three equations
\[X = 0,\quad Y = 0,\quad Z = 0.\quad\]
It is instructive to compare this with
\[Xi + Yj + Zk = 0,\]
which is the form that Hamilton or Grassmann would have used. The use of this analytical artifice, if such it can be called, runs all through the work and is fairly characteristic of it.

Again, the introduction of the potential in the theory of gravity, or
\Pg{g2-99}{99}electricity, or magnetism, gives us a scalar quantity instead of a vector as the subject of study; and in mechanics generally the use of the force-function substitutes a simple quantity for a complex. This method is in reality not different from that just mentioned, since Lagrange's indeterminate equation expresses, at least in its origin, the variation of the force-function. It is indeed the real beauty of Lagrange's method that it is not so much an analytical artifice, as the natural development of the subject.

In modern analytical geometry we find methods in use which are exceedingly ingenious, and give forms curiously like those of multiple algebra, but which, at least if logically carried out very far, are excessively artificial, and that for the expression of the simplest things. The simplest conceptions of the geometry of three dimensions are points and planes, and the simplest relation between these is that a point lies in a plane. Let us see how these notions have been handled by means of ordinary algebra, and by multiple algebra. It will illustrate the characteristic difference of the methods, perhaps as well as the reading of an elaborate treatise.

In multiple algebra a point is designated by a single letter, just as it is in what is called synthetic geometry, and as it generally is by the ordinary analyst when he is not writing equations. But in his equations, instead of a single letter the analyst introduces several letters (coordinates) to represent the point.

A plane may be represented in multiple algebra as in synthetic geometry by a single letter; in the ordinary algebra it is sometimes represented by three coordinates, for which it is most convenient to take the reciprocals of the segments cut off by the plane on three axes. But the modern analyst has a more ingenious method of representing the plane. He observes that the equation of the plane may be written
\[\xi x + \eta y + \zeta z = 1, \tag*{\EqT{g2-e-4-1}(1)}\]
where $\xi$, $\eta$, $\zeta$ are the reciprocals of the segments, and $x$, $y$, $z$ are the coordinates of any point in the plane. Now if we set
\[p = \xi x + \eta y + \zeta z, \tag*{\EqT{g2-e-4-2}(2)}\]
this letter will represent an expression which represents the plane. In fact, we may say that $p$ implicitly contains $\xi$, $\eta,$ and $\zeta,$ which are the coordinates of the plane. We may therefore speak of the plane $p,$ and for many purposes can introduce the letter $p$ into our equations instead of $\xi$, $\eta$, $\zeta.$ For example, the equation
\[p''' = \frac{p' + p''}{2} \tag*{\EqT{g2-e-4-3}(3)}\]
is equivalent to the three equations
\[\xi ''' = \frac{\xi ' + \xi ''}{2},\quad \eta ''' = \frac{\eta ' + \eta ''}{2},\quad \zeta ''' = \frac{\zeta ' + \zeta ''}{2}. \tag*{\EqT{g2-e-4-4}(4)}\]

\Pg{g2-100}{100}It is to be noticed that on account of the indeterminateness of the $x$, $y,$ and $z,$ this method, regarded as an analytical artifice, is identical with that of Lagrange, also that in multiple algebra we should have an equation of precisely the same form as (\Go{g2-e-4-3}{3}) to express the same relation between the planes, but that the equation would be explained to the student in a totally different manner. This we shall see more particularly hereafter.

It is curious that we have thus a simpler notation for a plane than for a point. This however may be reversed. If we commence with the notion of the coordinates of a plane, $\xi$, $\eta$, $\zeta,$ the equation of a point (i.e., the equation between $\xi$, $\eta$, $\zeta$ which will hold for every plane passing through the point) will be
\[x \xi + y \eta + z \zeta = 1, \tag*{\EqT{g2-e-4-5}(5)}\]
where $x$, $y$, $z$ are the coordinates of the point. Now if we set
\[q = x \xi + y \eta + z \zeta, \tag*{\EqT{g2-e-4-6}(6)}\]
we may regard the single letter $q$ as representing the point, and use it, in many cases, instead of the coordinates $x$, $y$, $z,$ which indeed it implicitly contains. Thus we may write
\[q''' = \frac{q' + q''}{2} \tag*{\EqT{g2-e-4-7}(7)}\]
for the three equations
\[x''' = \frac{x' + x''}{2},\quad y''' = \frac{y' + y''}{2},\quad z''' = \frac{z' + z''}{2}. \tag*{\EqT{g2-e-4-8}(8)}\]

Here, by an analytical artifice, we come to equations identical in form and meaning with those used by Hamilton, Grassmann, and even by Möbius in 1827. But the explanations of the formulæ would differ widely. The methods of the founders of multiple algebra are characterized by a bold simplicity, that of the modern geometry by a somewhat bewildering ingenuity. That $p$ and $q$ represent the same expression (in one case $x$, $y$, $z,$ and in the other $\xi$, $\eta$, $\zeta$ being indeterminate) is a circumstance which may easily become perplexing. I am not quite certain that it would be convenient to use both of these abridged notations at the same time. In fact, if the geometer using these methods were asked to express by an equation in $p$ and $q$ that the point $q$ lies in the plane $p,$ he might find himself somewhat entangled in the meshes of his own ingenuity, and need some new artifice to extricate himself. I do not mean that his genius might not possibly be equal to the occasion, but I do mean very seriously that it is a vicious method which requires any ingenuity or any artifice to express so simple a relation.

If we use the methods of multiple algebra which are most comparable to those just described, a point is naturally represented by a vector $(\rho)$ drawn to it from the origin, a plane by a vector $(\sigma)$ drawn
\Pg{g2-101}{101}from the origin perpendicularly toward the plane and in length equal to the reciprocal of the distance of the plane from the origin. The equation
\[\sigma ''' = \frac{\sigma ' + \sigma ''}{2} \tag*{\EqT{g2-e-4-9}(9)}\]
will have precisely the same meaning as equation (\Go{g2-e-4-3}{3}), and
\[\rho ''' = \frac{\rho ' + \rho ''}{2} \tag*{\EqT{g2-e-4-10}(10)}\]
will have precisely the same meaning as equation (\Go{g2-e-4-7}{7}), viz., that the point $\rho '''$ is in the middle between $\rho '$ and $\rho ''.$ That the point $\rho$ lies in the plane $\sigma$ is expressed by equating to unity the product of $\rho$ and $\sigma$ called by Grassmann internal, or by Hamilton called the scalar part of the product taken negatively. By whatever name called, the quantity in question is the product of the lengths of the vectors and the cosine of the included angle. It is of course immaterial what particular sign we use to express this product, as whether we write
\[\rho . \sigma = 1,\quad\text{or}\quad S \rho \sigma = -1. \tag*{\EqT{g2-e-4-11}(11)}\]
I should myself prefer the simplest possible sign for so simple a relation. It may be observed that $\rho$ and $\sigma$ may be expressed as the geometrical sum of their components parallel to a set of perpendicular axes, viz.,
\[\rho = xi + yj + zk,\quad \sigma = \xi i + \eta j + \zeta k. \tag*{\EqT{g2-e-4-12}(12)}\]
By substitution of these values, equation (\Go{g2-e-4-11}{11}) becomes by the laws of this kind of multiplication
\[x \xi + y \eta + z \zeta = 1. \tag*{\EqT{g2-e-4-13}(13)}\]

My object in going over these elementary matters is to call attention to the very roundabout way in which the ordinary analysis makes out to represent a point or a plane by a single letter, as distinguished from the directness and simplicity of the notations of multiple algebra, and also to the fact that the representations of points and planes by single letters in the ordinary analysis are not, when obtained, as amenable to analytical treatment as are the notations of multiple algebra.

I have compared that form of the ordinary analysis which relates to Cartesian axes with a vector analysis. But the case is essentially the same if we compare the form of ordinary analysis which relates to a fundamental tetrahedron with Grassmann's geometrical analysis, founded on the point as the elementary quantity.

In the method of ordinary analysis a point is represented by four coordinates, of which each represents the distance of the point from a plane of the tetrahedron divided by the distance of the opposite vertex from the same plane. The equation of a plane may be put in the form
\[\xi x + \eta y + \zeta z + \omega w = 0, \tag*{\EqT{g2-e-4-14}(14)}\]
\Pg{g2-102}{102}where $\xi$, $\eta$, $\zeta$, $\omega$ are the distances of the plane from the four points, and $x$, $y$, $z$, $w$ are the coordinates of any point in the plane. Here we may set
\[p = \xi x + \eta y + \zeta z + \omega w, \tag*{\EqT{g2-e-4-15}(15)}\]
and say that $p$ represents the plane. To some extent we can introduce this letter into equations instead of $\xi$, $\eta$, $\zeta$, $\omega.$ Thus the equation
\[lp' + mp'' + np''' = 0 \tag*{\EqT{g2-e-4-16}(16)}\]
(which denotes that the planes $p'$, $p''$, $p''',$ meet in a common line, making angles of which the sines are proportional to $l$, $m,$ and $n$) is equivalent to the four equations
\[l \xi ' + m \xi '' + n \xi ''' = 0,\quad l \eta ' + m \eta '' + n \eta ''' = 0,\ \quad \text{etc.} \tag*{\EqT{g2-e-4-17}(17)}\]

Again, we may regard $\xi$, $\eta$, $\zeta$, $\omega$ as the coordinates of a plane. The equation of a point will then be
\[x \xi + y \eta + z \zeta + w \omega = 0. \tag*{\EqT{g2-e-4-18}(18)}\]
If we set
\[q = x \xi + y \eta + z \zeta + w \omega, \tag*{\EqT{g2-e-4-19}(19)}\]
we may say that $q$ represents the point. The equation
\[q''' = \frac{q' + q''}{2}, \tag*{\EqT{g2-e-4-20}(20)}\]
which indicates that the point $q'''$ bisects the line between $q'$ and $q'',$ is equivalent to the four equations
\[\xi ' = \frac{\xi '' + \xi '''}{2},\quad \eta ' = \frac{\eta '' + \eta '''}{2},\ \quad \text{etc.} \tag*{\EqT{g2-e-4-21}(21)}\]

To express that the point $q$ lies in the plane $p$ does not seem easy, without going back to the use of coordinates.

The form of multiple algebra which is to be compared to this is the geometrical algebra of Möbius and Grassmann, in which points without reference to any origin are represented by single letters, say by Italic capitals, and planes may also be represented by single letters, say by Greek capitals. An equation like
\[Q''' = \frac{Q' + Q''}{2}, \tag*{\EqT{g2-e-4-22}(22)}\]
has exactly the same meaning as equation (\Go{g2-e-4-20}{20}) of ordinary algebra. So
\[l \Pi ' + m \Pi '' + n \Pi ''' = 0 \tag*{\EqT{g2-e-4-23}(23)}\]
has precisely the same meaning as equation (\Go{g2-e-4-16}{16}) of ordinary algebra. That the point $Q$ lies in the plane $\Pi$ is expressed by equating to zero the product of $Q$ and $\Pi$ which is called by Grassmann external and which might be defined as the distance of the point from the plane. We may write this
\[Q \times \Pi = 0. \tag*{\EqT{g2-e-4-24}(24)}\]
\Pg{g2-103}{103}To show that so simple an expression is really amenable to analytical treatment, I observe that $Q$ may be expressed in terms of any four points (not in the same plane) on the barycentric principle explained above, viz.,
\[Q = xA + yB + zC + wD, \tag*{\EqT{g2-e-4-25}(25)}\]
and $\Pi$ may be expressed in terms of combinatorial products of $A$, $B$, $C,$ and $D,$ viz.,
\[\Pi = \xi B \times C \times D + \eta C \times A \times D + \zeta D \times A \times B + \omega A \times C \times B, \tag*{\EqT{g2-e-4-26}(26)}\]
and by these substitutions, by the laws of the combinatorial product to be mentioned hereafter, equation (\Go{g2-e-4-24}{24}) is transformed into
\[w \omega + x \xi + y \eta + z \zeta = 0, \tag*{\EqT{g2-e-4-27}(27)}\]
which is identical with the formula of ordinary analysis.\footnote{The letters $\xi$, $\eta$, $\zeta$, $\omega,$ here denote the distances of the plane $\Pi$ from the points $A$, $B$, $C$, $D,$ divided by six times the volume of the tetrahedron, $A$, $B$, $C$, $D.$ The letters $x$, $y$, $z$, $w,$ denote the tetrahedral coordinates as above.}

I have gone at length into this very simple point in order to illustrate the fact, which I think is a general one, that the modern geometry is not only tending to results which are appropriately expressed in multiple algebra, but that it is actually striving to clothe itself in forms which are remarkably similar to the notations of multiple algebra, only less simple and general and far less amenable to analytical treatment, and therefore, that a certain logical necessity calls for throwing off the yoke under which analytical geometry has so long labored. And lest this should seem to be the utterance of an uninformed enthusiasm, or the echoing of the possibly exaggerated claims of the devotees of a particular branch of mathematical study, I will quote a sentence from Clebsch and one from Clifford, relating to the past and to the future of multiple algebra. The former in his eulogy on Plücker,\footnote{\textit{Gött. Abhandl.}, vol.~xvi, p.~28.} in 1871, speaking of recent advances in geometry, says that ``in a certain sense the coordinates of a straight line, and in general a great part of the fundamental conceptions of the newer algebra, are contained in the \textit{Ausdehnungslehre} of 1844,'' and Clifford\footnote{\textit{Amer. Journ. Math.}, vol.~i, p.~350.} in the last year of his life, speaking of the \textit{Ausdehnungslehre}, with which he had but recently become acquainted, expresses ``his profound admiration of that extraordinary work, and his conviction that its principles will exercise a vast influence upon the future of mathematical science.''

Another subject in which we find a tendency toward the forms and methods of multiple algebra, is the calculus of operations. Our ordinary analysis introduces operators, and the successive operations $A$ and $B$ may be equivalent to the operation $C.$ To express this in an equation we may write
\[BA(x) = C(x),\]
\Pg{g2-104}{104}where $x$ is any quantity or function. We may also have occasion to write
\[A(x) + B(x) = D(x),\quad\text{or}\quad (A + B)(x) = D(x).\]
But it is almost impossible to resist the tendency to express these relations in the form
\[\begin{aligned} BA & = C,\\ A + B & = D, \end{aligned}\]
in which the operators appear in a sense as quantities, i.e., as subjects of functional operation. Now since these operators are often of such nature that they cannot be perfectly specified by a single numerical quantity, when we treat them as quantities they must be regarded as multiple quantities. In this way certain formulæ which essentially belong to multiple algebra get a precarious footing where they are only allowed because they are regarded as abridged notations for equations in ordinary algebra. Yet the logical development of such notations would lead a good way in multiple algebra, and doubtless many investigators have entered the field from this side.

One might also notice, to show how the ordinary algebra is becoming saturated with the notions and notations which seem destined to turn it into a multiple algebra, the notation so common in the higher algebra
\[(a, b, c)(x, y, z)\]
for $ax + by + cz.$ This is evidently the same as Grassmann's internal product of the multiple quantities $(a, b, c)$ and $(x, y, z),$ or, in the language of quaternions, the scalar part, taken negatively, of the product of the vectors of which $a$, $b$, $c$ and $x$, $y$, $z$ are the components. A similar correspondence with Grassmann's methods might, I think, be shown in such notations as, for example,
\[(a, b, c, d)(x, y)^3.\]
The free admission of such notations is doubtless due to the fact that they are regarded simply as abridged notations.

The author of the celebrated ``Memoir on the Theory of Matrices'' goes much farther than this in his use of the forms of multiple algebra. Thus he writes explicitly one equation to stand for several, without the use of any of the analytical artifices which have been mentioned. This work has indeed, as we have seen, been characterized as marking the commencement of multiple algebra,---a view to which we can only take exception as not doing justice to earlier writers.

But the significance of this memoir with regard to the point which I am now considering is that it shows that the chasm so marked in the second quarter of this century is destined to be closed up. Notions and notations for which a Cayley is sponsor will not be
\Pg{g2-105}{105}excluded from good society among mathematicians. And if we admit as suitable the notations used in this memoir (where it is noticeable that the author rather avoids multiple algebra, and only uses it very sparingly), we shall logically be brought to use a great deal more. For example, if it is a good thing to write in our equations a single letter to represent a matrix of $n^2$ numerical quantities, why not use a single letter to represent the $n$ quantities operated upon, as Grassmann and Hamilton have done? Logical consistency seems to demand it. And if we may use the sign $)($ to denote an operation by which two sets of quantities are combined to form a third set, as is the case in this memoir, why not use other signs to denote other functional operations of which the result is a multiple quantity? If it be conceded that this is the proper method to follow where simplicity of conception, or brevity of expression, or ease of transformation is served thereby, our algebra will become in large part a multiple algebra.

We have considered the subject a good while from the outside; we have glanced at the principal events in the history of multiple algebra; we have seen how the course of modern thought seems to demand its aid, how it is actually leaning toward it, and beginning to adopt its methods. It may be worth while to direct our attention more critically to multiple algebra itself, and inquire into its essential character and its most important principles.

I do not know that anything useful or interesting, which relates to multiple quantity, and can be symbolically expressed, falls outside of the domain of multiple algebra. But if it is asked, what notions are to be regarded as fundamental, we must answer, here as elsewhere, those which are most simple and fruitful. Unquestionably, no relations are more so than those which are known by the names of addition and multiplication.

Perhaps I should here notice the essentially different manner in which the multiplication of multiple quantities has been viewed by different writers. Some, as Hamilton, or De Morgan, or Peirce, speak of the product of two multiple quantities, as if only one product could exist, at least in the same algebra. Others, as Grassmann, speak of various kinds of products for the same multiple quantities. Thus Hamilton seems for many years to have agitated the question, what he should regard as the product of each pair of a set of triplets, or in the geometrical application of the subject, what he should regard as the product of each pair of a system of perpendicular directed lines.\footnote{\textit{Phil. Mag.} (3), vol.~xxv, p.~490; \textit{North British Review,} vol.~xlv, (1866), p.~57.} Grassmann asks, What products, i.e., what distributive functions of the multiple quantities, are most important?

\Pg{g2-106}{106}It may be that in some cases the fact that only one kind of product is known in ordinary algebra has led those to whom the problem presented itself in the form of finding a new algebra to adopt this characteristic derived from the old. Perhaps the reason lies deeper in a distinction like that in arithmetic between concrete and abstract numbers or quantities. The multiple quantities corresponding to concrete quantities such as ten apples or three miles are evidently such combinations as ten apples + seven oranges, three miles northward + five miles eastward, or six miles in a direction fifty degrees east of north. Such are the fundamental multiple quantities from Grassmann's point of view. But if we ask what it is in multiple algebra which corresponds to an abstract number like twelve, which is essentially an operator, which changes one mile into twelve miles, and \$1,000 into \$12,000, the most general answer would evidently be: an operator which will work such changes as, for example, that of ten apples + seven oranges into fifty apples + 100 oranges, or that of one vector into another.

Now an operator has, of course, one characteristic relation, viz., its relation to the operand. This needs no especial definition, since it is contained in the definition of the operator. If the operation is distributive, it may not inappropriately be called multiplication, and the result is \textit{par excellence} the product of the operator and operand. The sum of operators \textit{quâ} operators, is an operator which gives for the product the sum of the products given by the operators to be added. The product of two operators is an operator which is equivalent to the successive operations of the factors. This multiplication is necessarily associative, and its definition is not really different from that of the operators themselves. And here I may observe that Professor C. S. Peirce has shown that his father's associative algebras may be regarded as operational and matricular.\footnote{\textit{Amer. Journ. Math.}, vol.~iv, p.~221.}

Now the calculus of distributive operators is a subject of great extent and importance, but Grassmann's view is the more comprehensive, since it embraces the other with something besides. For every quantitative operator may be regarded as a quantity, i.e., as the subject of mathematical operation, but every quantity cannot be regarded as an operator; precisely as in grammar every verb may be taken as substantive, as in the infinitive, while every substantive does not give us a verb.

Grassmann's view seems also the most practical and convenient. For we often use many functions of the same pair of multiple quantities, which are distributive with respect to both, and we need some simple designation to indicate a property of such fundamental
\Pg{g2-107}{107}importance in the algebra of such functions, and no advantage appears in singling out a particular function to be alone called the product. Even in quaternions, where Hamilton speaks of only one product of two vectors (regarding it as a special case of the product of quaternions, i.e., of operators), he nevertheless comes to use the scalar part of this product and the vector part separately. Now the distributive law is satisfied by each of these, which therefore may conveniently be called products. In this sense we have three kinds of products of vectors in Hamilton's analysis.

Let us then adopt the more general view of multiplication, and call any function of two or more multiple quantities, which is distributive with respect to all, a product, with only this limitation, that when one of the factors is simply an ordinary algebraic quantity, its effect is to be taken in the ordinary sense.

It is to be observed that this definition of multiplication implies that we have an addition both of the kind of quantity to which the product belongs, and of the kinds to which the factors belong. Of course, these must be subject to the general formal laws of addition. I do not know that it is necessary for the purposes of a general discussion to stop to define these operations more particularly, either on their own account or to complete the definition of multiplication. Algebra, as a formal science, may rest on a purely formal foundation. To take our illustration again from mechanics, we may say that if a man is inventing a particular machine,---a sewing machine, a reaper,---nothing is more important than that he should have a precise idea of the operation which his machine is to perform, yet when he is treating the general principles of mechanics he may discuss the lever, or the form of the teeth of wheels which will transmit uniform motion, without inquiring the purpose to which the apparatus is to be applied; and in like manner that if we were forming a particular algebra,---a geometrical algebra, a mechanical algebra, an algebra for the theory of elimination and substitution, an algebra for the study of quantics,---we should commence by asking, What are the multiple quantities, or sets of quantities, which we have to consider? What are the additive relations between them? What are the multiplicative relations between them? etc., forming a perfectly defined and complete idea of these relations as we go along; but in the development of a general algebra no such definiteness of conception is requisite. Given only the purely formal law of the distributive character of multiplication,---this is sufficient for the foundation of a science. Nor will such a science be merely a pastime for an ingenious mind. It will serve a thousand purposes in the formation of particular algebras. Perhaps we shall find that in the most important
\Pg{g2-108}{108}cases the particular algebra is little more than an application or interpretation of the general.

Grassmann observes that any kind of multiplication of $n$-fold quantities is characterized by the relations which hold between the products of $n$ independent units. In certain kinds of multiplication these characteristic relations will hold true of the products of any of the quantities.

Thus if the value of a product is independent of the order of the factors when these belong to the system of units, it will always be independent of the order of the factors. The kind of multiplication characterized by this relation and no other between the products is called by Grassmann \textit{algebraic}, because its rules coincide with those of ordinary algebra. It is to be observed, however, that it gives rise to multiple quantities of higher orders. If $n$ independent units are required to express the original quantities, $n \frac{n + 1}{2}$ units will be required for the products of two factors, $n \frac{(n + 1)(n + 2)}{2 . 3}$ for the products of three factors, etc.

Again, if the value of a product of factors belonging to a system of units is multiplied by $-1$ when two factors change places, the same will be true of the product of any factors obtained by addition of the units. The kind of multiplication characterized by this relation and no other is called by Grassmann \textit{external} or \textit{combinatorial}. For our present purpose we may denote it by the sign $\times .$ It gives rise to multiple quantities of higher orders, $n \frac{n - 1}{2}$ units being required to express the products of two factors, $n \frac{(n - 1)(n - 2)}{2 . 3}$ units for products of three factors, etc. All products of more than $n$ factors are zero. The products of $n$ factors may be expressed by a single unit, viz., the product of the $n$ original units taken in a specified order, which is generally set equal to 1. The products of $n - 1$ factors are expressed in terms of $n$ units, those of $n - 2$ factors in terms of $n \frac{n - 1}{2}$ units, etc. This kind of multiplication is associative, like the algebraic.

Grassmann observes, with respect to binary products, that these two kinds of multiplication are the only kinds characterized by laws which are the same for any factors as for particular units, except indeed that characterized by no special laws, and that for which all products are zero.\footnote{Crelle's \textit{Journ. f. Math.}, vol.~xlix, p.~138.} The last we may evidently reject as nugatory. That for which there are no special laws, i.e., in which no equations
\Pg{g2-109}{109}subsist between the products of a system of independent units, is also rejected by Grassmann, as not appearing to afford important applications. I shall, however, have occasion to speak of it, and shall call it the indeterminate product. In this kind of multiplication, $n^2$ units are required to express the products of two factors, and $n^3$ units for products of three factors, etc. It evidently may be regarded as associative.

Another very important kind of multiplication is that called by Grassmann \textit{internal}. In the form in which I shall give it, which is less general than Grassmann's, it is in one respect the most simple of all, since its only result is a numerical quantity. It is essentially binary and characterized by laws of the form
\[\begin{array}{@{}LLLL@{}}i.i = 1,\quad & j.j = 1,\quad & k.k = 1,\quad & \text{etc.,} \\\noalign{\vskip 2pt} i.j = 0, & j.i = 0, & \text{etc.,} & \end{array}\]
where $i$, $j$, $k,$ etc., represent a system of independent units. I use the dot as significant of this kind of multiplication.

Grassmann derives this kind of multiplication from the combinatorial by the following process. He defines the complement (Ergänzung) of a unit as the combinatorial product of all the other units, taken with such a sign that the combinatorial product of the unit and its complement shall be positive. The combinatorial product of a unit and its complement is therefore unity, and that of a unit and the complement of any other unit is zero. The internal product of two units is the combinatorial product of the first and the complement of the second.

It is important to observe that any scalar product of two factors of the same kind of multiple quantities, which is positive when the factors are identical, may be regarded as an internal product, i.e., we may always find such a system of units, that the characteristic equations of the product will reduce to the above form. The nature of the subject may afford a definition of the product independent of any reference to a system of units. Such a definition will then have obvious advantages. An important case of this kind occurs in geometry in that product of two vectors which is obtained by multiplying the products of their lengths by the cosine of the angle which they include. This is an internal product in Grassmann's sense.

Let us now return to the indeterminate product, which I am inclined to regard as the most important of all, since we may derive from it the algebraic and the combinatorial. For this end we will prefix $\textstyle \sum$ to an indeterminate product to denote the sum of all the terms obtained by taking the factors in every possible order. Then,
\[\textstyle \sum \displaystyle \alpha \left\vert \beta \right\vert \gamma,\]
for instance, where the vertical line is used to denote the
\Pg{g2-110}{110}indeterminate product,\footnote{This notation must not be confounded with Grassmann's use of the vertical line.} is a distributive function of $\alpha$, $\beta,$ and $\gamma.$ It is evidently not affected by changing the order of the letters. It is, therefore, an algebraic product in the sense in which the term has been defined.

So, again, if we prefix $\textstyle \sum \displaystyle \pm$ to an indeterminate product to denote the sum of all terms obtained by giving the factors every possible order, those terms being taken negatively which are obtained by an odd number of simple permutations,
\[\textstyle \sum \displaystyle \pm \alpha \left\vert \beta \right\vert \gamma,\]
for instance, will be a distributive function of $\alpha$, $\beta$, $\gamma,$ which is multiplied by $-1$ when two of these letters change places. It will therefore be a combinatorial product.

It is a characteristic and very important property of an indeterminate product that every product of all its factors with any other quantities is also a product of the indeterminate product and the other quantities. We need not stop for a formal proof of this proposition, which indeed is an immediate consequence of the definitions of the terms.

These considerations bring us naturally to what Grassmann calls \textit{regressive multiplication}, which I will first illustrate by a very simple example. If $n,$ the degree of multiplicity of our original quantities, is 4, the combinatorial product of $\alpha \times \beta \times \gamma$ and $\delta \times \epsilon,$ viz.,
\[\alpha \times \beta \times \gamma \times \delta \times \epsilon,\]
is necessarily zero, since the number of factors exceeds four. But if for $\delta \times \epsilon$ we set its equivalent
\[\delta \left\vert \epsilon - \epsilon \right\vert \delta,\]
we may multiply the first factor in each of these indeterminate products combinatorially by $\alpha \times \beta \times \gamma,$ and prefix the result, which is a numerical quantity, as coefficient to the second factor. This will give
\[(\alpha \times \beta \times \gamma \times \delta )\epsilon - (\alpha \times \beta \times \gamma \times \epsilon )\delta.\]
Now, the first term of this expression is a product of $\alpha \times \beta \times \gamma$, $\delta,$ and $\epsilon,$ and therefore, by the principle just stated, a product of $\alpha \times \beta \times \gamma$ and $\delta \mid \epsilon.$ The second term is a similar product of $\alpha \times \beta \times \gamma$ and $\epsilon \mid \delta.$ Therefore the whole expression is a product of $\alpha \times \beta \times \gamma$ and $\delta \left\vert \epsilon - \epsilon \right\vert \delta,$ that is, of $\alpha \times \beta \times \gamma$ and $\delta \times \epsilon.$ That is, except in sign, what Grassmann calls the \textit{regressive product} of $\alpha \times \beta \times \gamma$ and $\delta \times \epsilon.$

To generalize this process, we first observe that an expression of the form
\[\textstyle \sum \displaystyle \pm \alpha \times \beta \mid \gamma \times \delta,\]
in which each term is an indeterminate product of two combinatorial products, and in which $\textstyle \sum \displaystyle \pm$ denotes the sum of all terms obtained by
\Pg{g2-111}{111}putting every different pair of the letters before the dividing line, the negative sign being used for any terms which may be obtained by an odd number of simple permutations of the letters,---in other words, the expression
\[\alpha \times \beta \mid \gamma \times \delta - \alpha \times \gamma \mid \beta \times \delta - \alpha \times \delta \mid \gamma \times \beta + \beta \times \gamma \mid \alpha \times \delta - \beta \times \delta \mid \alpha \times \gamma + \gamma \times \delta \mid \alpha \times \beta,\]
is a distributive function of $\alpha$, $\beta$, $\gamma,$ and $\delta,$ which is multiplied by $-1$ when two of these letters change places, and may, therefore, be regarded as equivalent to the combinatorial product $\alpha \times \beta \times \gamma \times \delta.$ Now, if $n = 5,$ the combinatorial product of
\[\rho \times \sigma \times \tau\quad\text{and}\quad \alpha \times \beta \times \gamma \times \delta\]
is zero. But if we multiply the first member of each of the above indeterminate products by $\rho \times \sigma \times \tau,$ and prefix the result as coefficient to the second member, we obtain
\[(\rho \times \sigma \times \tau \times \alpha \times \beta)\gamma \times \delta - (\rho \times \sigma \times \tau \times \alpha \times \gamma)\beta \times \delta + \text{etc.,}\]
which is what Grassmann calls the regressive product of $\rho \times \sigma \times \tau$ and $\alpha \times \beta \times \gamma \times \delta.$ It is easy to see that the principle may be extended so as to give a regressive product in any case in which the total number of factors of two combinatorial products is greater than $n.$ Also, that we might form a regressive product by treating the first of the given combinatorials as we have treated the second. It may easily be shown that this would give the same result, except in some cases with a difference of sign. To avoid this inconvenience, we may make the rule, that whenever in the substitution of a sum of indeterminate products for a combinatorial, both factors of the indeterminate products are of odd degree, we change the sign of the whole expression. With this understanding, the results which we obtain will be identical with Grassmann's regressive product. The propriety of the name consists in the fact that the product is of less degree than either of the factors. For the contrary reason, the ordinary external or combinatorial multiplication is sometimes called by Grassmann \textit{progressive}.

Regressive multiplication is associative and exhibits a very remarkable analogy with the progressive. This analogy I have not time here to develop, but will only remark that in this analogy lies in its most general form that celebrated \textit{principle of duality}, which appears in various forms in geometry and certain branches of analysis.

To fix our ideas, I may observe that in geometry the progressive multiplication of points gives successively lines, planes and volumes; the regressive multiplication of planes gives successively lines, points and scalar quantities.

The indeterminate product affords a natural key to the subject of matrices. In fact, a sum of indeterminate products of the second
\Pg{g2-112}{112}degree represents $n^2$ scalars, which constitute an ordinary or quadratic matrix; a sum of indeterminate products of the third degree represents $n^3$ scalars, which constitute a cubic matrix, etc. I shall confine myself to the simplest and most important case, that of quadratic matrices.

An expression of the form
\[\alpha (\lambda . \rho)\]
being a product of $\alpha$, $\lambda,$ and $\rho,$ may be regarded as a product of $\alpha \vert \lambda$ and $\rho,$ by a principle already stated. Now if $\Phi$ denotes a sum of indeterminate products, of second degree, say $\alpha \left\vert \lambda + \beta \right\vert \mu +$ etc., we may write
\[\Phi . \rho\]
\begin{flalign*}&\text{for}&& \alpha (\lambda . \rho) + \beta (\mu . \rho) + \text{etc.} &&\end{flalign*}
This is like $\rho,$ a quantity of the first degree, and it is a homogeneous linear function of $\rho.$ It is easy to see that the most general form of such a function may be expressed in this way. An equation like
\[\sigma = \Phi . \rho\]
represents $n$ equations in ordinary algebra, in which $n$ variables are expressed as linear functions of $n$ others by means of $n^2$ coefficients.

The internal product of two indeterminate products may be defined by the equation
\[(\alpha \vert \beta) . (\gamma \vert \delta) = (\beta . \gamma) \alpha \vert \delta.\]
This defines the internal product of matrices, as
\[\Psi . \Phi.\]
This product evidently gives a matrix, the operation of which is equivalent to the successive operations of $\Phi$ and $\Psi$; i.e.,
\[(\Psi . \Phi) . \rho = \Psi . (\Phi . \rho).\]
We may express this a little more generally by saying that internal multiplication is associative when performed on a series of matrices, or on such a series terminated by a quantity of the first degree.

Another kind of multiplication of binary indeterminate products is that in which the preceding factors are multiplied combinatorially, and also the following. It may be defined by the equation
\[(\alpha \vert \lambda )_\times^\times (\beta \vert \mu)_\times^\times (\gamma \vert \nu) = \alpha \times \beta \times \gamma \vert \lambda \times \mu \times \nu.\]
This defines a multiplication of matrices denoted by the same symbol, as
\[\Phi_\times^\times \Psi_\times^\times \Omega,\quad \Phi_\times^\times \Psi_\times^\times \Omega_\times^\times \Theta.\]
This multiplication, which is associative and commutative, is of great importance in the theory of determinants. In fact,
\[\frac{1}{\Fac{n}}\Phi_\times^\times \! ^n\]
\Pg{g2-113}{113}is the determinant of the matrix $\Phi.$ A lower power, as the $m^{\text{th}},$ with the divisor $n (n - 1) \dots (n - m + 1)$ would express as multiple quantity all the subdeterminants of order $m.$\footnote{Quadratic matrices may also be represented by a sum of indeterminate products of a quantity of the first degree with a combinatorial product of $(n - 1)$st degree, as, for example, when $n = 4,$ by a sum of products of the form \[\alpha \vert \beta \times \gamma \times \delta.\] The theory of such matrices is almost identical with that of those of the other form, except that the external multiplication takes the place of the internal, in the multiplication of the matrices with each other and with quantities of the first degree.}

It is evident that by the combination of the operations of indeterminate, algebraic, and combinatorial multiplication we obtain multiple quantities of a more complicated nature than by the use of only one of these kinds of multiplication. The indeterminate product of combinatorial products we have already mentioned. The combinatorial product of algebraic products, and the indeterminate product of algebraic products, are also of great importance, especially in the theory of quantics. These three multiplications, with the internal, especially in connection with the general property of the indeterminate product given above, and the derivation of the algebraic and combinatorial products from the indeterminate, which affords a generalization of that property, give rise to a great wealth of multiplicative relations between these multiple quantities. I say ``\textit{wealth} of multiplicative relations'' designedly, for there is hardly any kind of relations between things which are the objects of mathematical study, which add so much to the resources of the student as those which we call multiplicative, except perhaps the simpler class which we call additive, and which are presupposed in the multiplicative. This is a truth quite independent of our using any of the notations of multiple algebra, although a suitable notation for such relations will of course increase their value.

Perhaps, before closing, I ought to say a few words on the applications of multiple algebra.

First of all, geometry, and the geometrical sciences which treat of things having position in space, kinematics, mechanics, astronomy physics, crystallography, seem to demand a method of this kind, for position in space is essentially a multiple quantity and can only be represented by simple quantities in an arbitrary and cumbersome manner. For this reason, and because our spatial intuitions are more developed than those of any other class of mathematical relations, these subjects are especially adapted to introduce the student to the methods of multiple algebra. Here, Nature herself takes us by the hand and leads us along by easy steps, as a mother teaches her child to walk. In the contemplation of such subjects, Möbius, Hamilton,
\Pg{g2-114}{114}and Grassmann formed their algebras, although the philosophical mind of the last was not satisfied until he had produced a system unfettered by any spatial relations. It is probably in connection with some of these subjects that the notions of multiple algebra are most widely disseminated.

Maxwell's \textit{Treatise on Electricity and Magnetism} has done so much to familiarize students of physics with quaternion notations, that it seems impossible that this subject should ever again be entirely divorced from the methods of multiple algebra.

I wish that I could say as much of astronomy. It is, I think, to be regretted, that the oldest of the scientific applications of mathematics, the most dignified, the most conservative, should keep so far aloof from the youngest of mathematical methods; and standing as I do to-day, by some chance, among astronomers, although not of the guild, I cannot but endeavor to improve the opportunity by expressing my conviction of the advantages which astronomers might gain by employing some of the methods of multiple algebra. A very few of the fundamental notions of a vector analysis, the addition of vectors and what quaternionists would call the scalar part and the vector part of the product of two vectors (which may be defined without the notion of the quaternion),---these three notions with some four fundamental properties relating to them are sufficient to reduce enormously the labor of mastering such subjects as the elementary theory of orbits, the determination of an orbit from three observations, the differential equations which are used in determining the best orbit from an indefinite number of observations by the method of least squares, or those which give the perturbations when the elements are treated as variable. In all these subjects the analytical work is greatly simplified, and it is far easier to find the best form for numerical calculation than by the use of the ordinary analysis.

I may here remark that in its geometrical applications multiple algebra will naturally take one of two principal forms, according as vectors or points are taken as elementary quantities, i.e., according as something having magnitude and direction, or something having magnitude and position at a point, is the fundamental conception. These forms of multiple algebra may be distinguished as \textit{vector analysis} and \textit{point analysis}. The former we may call a triple, the latter a quadruple algebra, if we determine the degree of the algebra from the degree of multiplicity of the fundamental conception. The former is included in the latter, since the subtraction of points gives us vectors, and in this way Grassmann's vector analysis is included in his point analysis. Hamilton's system, in which the vector is the fundamental idea, is nevertheless made a quadruple algebra by the addition of ordinary numerical quantities. For practical purposes we
\Pg{g2-115}{115}may regard Hamilton's system as equivalent to Grassmann's algebra of vectors. Such practical equivalence is of course consistent with great differences of notation, and of the point of view from which the subject is regarded.

Perhaps I should add a word in regard to the nature of the problems which require a vector analysis, or the more general form of Grassmann's point analysis. The distinction of the problems is very marked, and corresponds precisely to the distinction familiar to all analysts between problems which are suitable for Cartesian coordinates, and those which are suitable for the use of tetrahedral, or, in plane geometry, triangular coordinates. Thus, in mechanics, kinematics, astronomy, physics, or crystallography, Grassmann's point analysis will rarely be wanted. One might teach these subjects for years by a vector analysis, and never perhaps feel the need of any of the notions or notations which are peculiar to the point analysis, precisely as in ordinary algebra one might use the Cartesian coordinates in teaching these subjects, without any occasion for the use of tetrahedral coordinates. I think of one exception, which, however, confirms the rule. The very important theory of forces acting on a rigid body is much better treated by point analysis than by vector analysis, exactly as in ordinary algebra it is much better treated by tetrahedral coordinates than by Cartesian,---I mean for the purpose of the elegant development of general propositions. A sufficient theory for the purposes of numerical calculations can easily enough be given by any method, and the most familiar to the student is for such practical purposes of course the best. On the other hand, the projective properties of bodies, the relations of collinearity, and similar subjects, seem to demand the point analysis for their adequate treatment.

If I have said that the algebra of vectors is contained in the algebra of points, it does not follow that in a certain sense the algebra of points is not deducible from the algebra of vectors. In mathematics, a part often contains the whole. If we represent points by vectors drawn from a common origin, and then develop those relations between such vectors representing points, which are independent of the position of the origin,---by this simple process we may obtain a large part, possibly all, of an algebra of points. In this way the vector analysis may be made to serve very conveniently for many of those subjects which I have mentioned as suitable for point analysis. The vector analysis, thus enlarged, is hardly to be distinguished from a point analysis, but the treatment of the subject in this way has somewhat of a makeshift character, as distinguished from the unity and simplicity of the subject when developed directly from the idea of something situated at a point.

Of those subjects which have no relations to space, the elementary
\Pg{g2-116}{116}theory of eliminations and substitutions, including the theory of matrices and determinants, seems to afford the most simple application of multiple algebra. I have already indicated what seems to me the appropriate foundation for the theory of matrices. The method is essentially that which Grassmann has sketched in his first \textit{Ausdehnungslehre} under the name of the \textit{open product} and has developed at length in the second.

In the theory of quantics Grassmann's algebraic product finds an application, the quantic appearing as a sum of algebraic products in Grassmann's sense of the term. As it has been stated that these products are subject to the same laws as the ordinary products of algebra, it may seem that we have here a distinction without an important difference. If the quantics were to be subject to no farther multiplications, except the algebraic in Grassmann's sense, such an objection would be valid. But quantics regarded as sums of algebraic products, in Grassmann's sense, are multiple quantities and subject to a great variety of other multiplications than the algebraic, by which they were formed. Of these the most important are doubtless the combinatorial, the internal, and the indeterminate. The combinatorial and the internal may be applied, not only to the quantic as a whole or to the algebraic products of which it consists, but also to the individual factors in each term, in accordance with the general principle which has been stated with respect to the indeterminate product and which will apply also to the algebraic, since the algebraic may be regarded as a sum of indeterminate products.

In the differential and integral calculus it is often advantageous to regard as multiple quantities various sets of variables, especially the independent variables, or those which may be taken as such. It is often convenient to represent in the form of a single differential coefficient, as
\[\frac{d\tau}{d\rho},\]
a block or matrix of ordinary differential coefficients. In this expression, $\rho$ may be a multiple quantity representing say $n$ independent variables, and $\tau$ another representing perhaps the same number of dependent variables. Then $d\rho$ represents the $n$ differentials of the former, and $d\tau$ the $n$ differentials of the latter. The whole expression represents an operator which turns $d\rho$ into $d\tau,$ so that we may write identically
\[d\tau = \frac{d\tau}{d\rho} d\rho.\]
Here we see a matrix of $n^2$ differential coefficients represented by a quotient. This conception is due to Grassmann, as well as the representation of the matrix by a sum of products, which we have
\Pg{g2-117}{117}already considered. It is to be observed that these multiple differential coefficients are subject to algebraic laws very similar to those which relate to ordinary differential coefficients when there is a single independent variable, e.g.,
\[\begin{aligned} \frac{d\sigma}{d\tau} \frac{d\tau}{d\rho} & = \frac{d\sigma}{d\rho},\\ \frac{d\rho}{d\tau} \frac{d\tau}{d\rho} & = 1. \end{aligned}\]

In the integral calculus, the transformation of multiple integrals by change of variables is made very simple and clear by the methods of multiple algebra.

In the geometrical applications of the calculus, there is a certain class of theorems, of which Green's and Poisson's are the most notable examples, which seem to have been first noticed in connection with certain physical theories, especially those of electricity and magnetism, and which have only recently begun to find their way into treatises on the calculus. These not only find simplicity of expression and demonstration in the infinitesimal calculus of multiple quantities, but also their natural position, which they hardly seem to find in the ordinary treatises.

But I do not so much desire to call your attention to the diversity of the applications of multiple algebra, as to the simplicity and unity of its principles. The student of multiple algebra suddenly finds himself freed from various restrictions to which he has been accustomed. To many, doubtless, this liberty seems like an invitation to license. Here is a boundless field in which caprice may riot. It is not strange if some look with distrust for the result of such an experiment. But the farther we advance, the more evident it becomes that this too is a realm subject to law. The more we study the subject, the more we find all that is most useful and beautiful attaching itself to a few central principles. We begin by studying \textit{multiple algebras;} we end, I think, by studying \textsc{multiple algebra.}
\PaperH{g2-paper-5}{\Pg{g2-118}{118}V.}{ON THE DETERMINATION OF ELLIPTIC ORBITS FROM THREE COMPLETE OBSERVATIONS.}{First printed in the \textit{Memoirs of the National Academy of Sciences}, vol.~4, part~2, pp.~79--104 (1889).}

\textsc{The} determination of an orbit from three complete observations by the solution of the equations which represent elliptic motion presents so great difficulties in the general case, that in the first solution of the problem we must generally limit ourselves to the case in which the intervals between the observations are not very long. In this case we substitute some comparatively simple relations between the unknown quantities of the problem, which have an approximate validity for short intervals, for the less manageable relations which rigorously subsist between these quantities. A comparison of the approximate solution thus obtained with the exact laws of elliptic motion will always afford the means of a closer approximation, and by a repetition of this process we may arrive at any required degree of accuracy.

It is therefore a problem not without interest---it is, in fact, the natural point of departure in the study of the determination of orbits---to express in a manner combining as far as possible simplicity and accuracy the relations between three positions in an orbit separated by small or moderate intervals. The problem is not entirely determinate, for we may lay the greater stress upon simplicity or upon accuracy; we may seek the most simple relations which are sufficiently accurate to give us any approximation to an orbit, or we may seek the most exact expression of the real relations, which shall not be too complex to be serviceable.

\SecH{g2-5-s1}{Derivation of the Fundamental Equation.}

The following very simple considerations afford a vector equation, not very complex and quite amenable to analytical transformation, which expresses the relations between three positions in an orbit separated by small or moderate intervals, with an accuracy far exceeding that of the approximate relations generally used in the determination of orbits.

\Pg{g2-119}{119}If we adopt such a unit of time that the acceleration due to the sun's action is unity at a unit's distance, and denote the vectors\footnote{Vectors, or \textit{directed quantities}, will be represented in this paper by German capitals. The following notations will be used in connection with them:\par The sign $=$ denotes identity in direction as well as length.\par The sign $+$ denotes geometrical addition, or what is called composition in mechanics.\par The sign $-$ denotes reversal of direction, or composition after reversal.\par The notation $\mathfrak{A} . \mathfrak{B}$ denotes the product of the lengths of the vectors and the cosine of the angle which they include. It will be called the \textit{direct product} of $\mathfrak{A}$ and $\mathfrak{B}.$ If $x$, $y$, $z$ are the rectangular components of $\mathfrak{A}$ and $x'$, $y'$, $z'$ those of $\mathfrak{B},$ \[\mathfrak{A} . \mathfrak{B} = xx' + yy' + zz'.\] $\mathfrak{A . A}$ may be written $\mathfrak{A}^2$ and called the square of $\mathfrak{A}.$\par The notation $\mathfrak{A}\times \mathfrak{B}$ will be used to denote a vector of which the length is the product of the lengths of $\mathfrak{A}$ and $\mathfrak{B}$ and the sine of the angle which they include. Its direction is perpendicular to $\mathfrak{A}$ and $\mathfrak{B},$ and on that side on which a rotation from $\mathfrak{A}$ to $\mathfrak{B}$ appears counter-clockwise. It will be called the \textit{skew product} of $\mathfrak{A}$ and $\mathfrak{B}.$ If the rectangular components of $\mathfrak{A}$ and $\mathfrak{B}$ are $x$, $y$, $z,$ and $x'$, $y'$, $z',$ those of $\mathfrak{A} \times \mathfrak{B}$ will be \[yz' -zy',\quad zx' - xz',\quad xy' - yx'.\] The notation $(\mathfrak{ABC})$ denotes the volume of the parallelopiped of which three edges are obtained by laying off the vectors $\mathfrak{A}$, $\mathfrak{B},$ and $\mathfrak{C}$ from any same point, which volume is to be taken positively or negatively, according as the vector $\mathfrak{C}$ falls on the side of the plane containing $\mathfrak{A}$ and $\mathfrak{B},$ on which a rotation from $\mathfrak{A}$ to $\mathfrak{B}$ appears counter-clockwise, or on the other side. If the rectangular components of $\mathfrak{A}$, $\mathfrak{B},$ and $\mathfrak{C}$ are $x$, $y$, $z; x'$, $y'$, $z'$; and $x''$, $y''$, $z'',$ \[(\mathfrak{ABC}) = \begin{vmatrix} x & y & z \\\noalign{\vskip 3pt}x' & y' & z' \\\noalign{\vskip 3pt}x'' & y'' & z'' \\\noalign{\vskip 3pt}\end{vmatrix}.\] It follows, from the above definitions, that for any vectors $\mathfrak{A}$, $\mathfrak{B},$ and $\mathfrak{C}$ \[\mathfrak{A} . \mathfrak{B} = \mathfrak{B} . \mathfrak{A},\quad \mathfrak{A} \times \mathfrak{B} = - \mathfrak{B} \times \mathfrak{A},\]
\[(\mathfrak{ABC}) = (\mathfrak{BCA}) = (\mathfrak{CAB}) = -(\mathfrak{ACB}) = - (\mathfrak{CBA}) = - (\mathfrak{BAC}),\] and \[(\mathfrak{ABC}) = \mathfrak{A} . (\mathfrak{B} \times \mathfrak{C}) = \mathfrak{B} . (\mathfrak{C} \times \mathfrak{A}) = \mathfrak{C} . (\mathfrak{A} \times \mathfrak{B});\] also that $\mathfrak{A} . \mathfrak{B}$, $\mathfrak{A} \times \mathfrak{B},$ are distributive functions of $\mathfrak{A}$ and $\mathfrak{B},$ and $(\mathfrak{ABC})$ a distributive function of $\mathfrak{A}$, $\mathfrak{B},$ and $\mathfrak{C},$ for example, that if $\mathfrak{A} = \mathfrak{L} + \mathfrak{M},$ \[\mathfrak{A} . \mathfrak{B} = \mathfrak{L} . \mathfrak{B} + \mathfrak{M} . \mathfrak{B},\quad \mathfrak{A} \times \mathfrak{B} = \mathfrak{L} \times \mathfrak{B} + \mathfrak{M} \times \mathfrak{B},\quad (\mathfrak{ABC}) = (\mathfrak{LBC}) + (\mathfrak{MBC}),\] and so for $\mathfrak{B}$ and $\mathfrak{C}.$\par The notation $(\mathfrak{ABC})$ is identical with that of Lagrange in the \textit{Mécanique Analytique}, except that there its use is limited to unit vectors. The signification of $\mathfrak{A} \times \mathfrak{B}$ is closely related to, but not identical with, that of the notation $[r_{1}r_{2}]$ commonly used to denote the double area of a triangle determined by two positions in an orbit.} drawn from the sun to the body in its three positions by $\mathfrak{R}_{1}$, $\mathfrak{R}_{2}$, $\mathfrak{R}_{3},$ and the lengths of these vectors (the heliocentric distances) by $r_{1}$, $r_{2}$, $r_{3},$ the accelerations corresponding to the three positions will be represented by $-\frac{\mathfrak{R}_{1}}{r_{1}^3}$, $-\frac{\mathfrak{R}_{2}}{r_{2}^3}$, $-\frac{\mathfrak{R}_{3}}{r_{3}^3}.$ Now the motion between the positions considered may be expressed with a high degree of accuracy by an equation of the form
\[\mathfrak{R} = \mathfrak{A} + t\mathfrak{B} + t^2\mathfrak{C} + t^3 \mathfrak{D} + t^4 \mathfrak{E},\]
having five vector constants. The actual motion rigorously satisfies six conditions, viz., if we write $\tau_{3}$ for the interval of time between the
\Pg{g2-120}{120}first and second positions, and $\tau_{1}$ for that between the second and third, and set $t = 0$ for the second position,

\noindent for $t = -\tau_{3},$
\[\mathfrak{R} = \mathfrak{R}_{1},\quad \frac{d^2 \mathfrak{R}}{dt^2} = -\frac{\mathfrak{R}_{1}}{r_{1}^3};\]
for $t = 0,$
\[\mathfrak{R} = \mathfrak{R}_{2},\quad \frac{d^2 \mathfrak{R}}{dt^2} = -\frac{\mathfrak{R}_{2}}{r_{2}^3};\]
for $t = \tau_{1},$
\[\mathfrak{R} = \mathfrak{R}_{3},\quad \frac{d^2 \mathfrak{R}}{dt^2} = -\frac{\mathfrak{R}_{3}}{r_{3}^3}.\]
We may therefore write with a high degree of approximation
\[\begin{aligned} \mathfrak{R}_{1} & = \mathfrak{A} - \tau_{3} \mathfrak{B} + \tau_{3}^2 \mathfrak{C} - \tau_{3}^3 \mathfrak{D} + \tau_{3}^4 \mathfrak{E}\\ \mathfrak{R}_{2} & = \mathfrak{A}\\ \mathfrak{R}_{3} & = \mathfrak{A} + \tau_{1} \mathfrak{B} + \tau_{1}^2 \mathfrak{C} + \tau_{1}^3 \mathfrak{D} - \tau_{1}^4 \mathfrak{E}\\ -\frac{\mathfrak{R}_{1}}{r_{1}^3} & = 2 \mathfrak{C} - 6\tau_{3} \mathfrak{D} + 12\tau_{3}^2 \mathfrak{E}\\ -\frac{\mathfrak{R}_{2}}{r_{2}^3} & = 2 \mathfrak{C}\\ -\frac{\mathfrak{R}_{3}}{r_{3}^3} & = 2 \mathfrak{C} + 6 \tau_{1} \mathfrak{D} + 12 \tau_{1}^2 \mathfrak{E} \end{aligned}\]

From these six equations the five constants $\mathfrak{A, B, C, D, E}$ may be eliminated, leaving a single equation of the form
\[A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) \mathfrak{R}_{1} - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) \mathfrak{R}_{2} + A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) \mathfrak{R}_{3} = 0, \tag*{\EqT{g2-e-5-1}(1)}\]
where
\[A_{1} = \frac{\tau_{1}}{\tau_{1} + \tau_{3}},\quad A_{3} = \frac{\tau_{3}}{\tau_{1} + \tau_{3}},\]
\[B_{1} = \tfrac{1}{12} (-\tau_{1}^2 + \tau_{1} \tau_{3} + \tau_{3}^2),\quad B_{2} = \tfrac{1}{12} (\tau_{1}^2 + 3 \tau_{1} \tau_{3} + \tau_{3}^2)\]
\[B_{3} = \tfrac{1}{12} (\tau_{1}^2 + \tau_{1} \tau_{3} - \tau_{3}^2).\]

This we shall call our fundamental equation. In order to discuss its geometrical signification, let us set
\[n_{1} = A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right),\quad n_{2} = \left( 1 - \frac{B_{2}}{r_{2}^3} \right),\quad n_{3} = A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right), \tag*{\EqT{g2-e-5-2}(2)}\]
so that the equation will read
\[n_{1} \mathfrak{R}_{1} - n_{2} \mathfrak{R}_{2} + n_{3} \mathfrak{R}_{3} = 0. \tag*{\EqT{g2-e-5-3}(3)}\]
This expresses that the vector $n_{2}\mathfrak{R}_{2}$ is the diagonal of a parallelogram of which $n_{1}\mathfrak{R}_{1}$ and $n_{3}\mathfrak{R}_{3}$ are sides. If we multiply by $\mathfrak{R}_{3}$ and by $\mathfrak{R}_{1},$ \textit{in skew multiplication,} we get
\[n_{1}\mathfrak{R}_{1} \times \mathfrak{R}_{3} - n_{2} \mathfrak{R}_{2} \times \mathfrak{R}_{3} = 0,\quad -n_{2} \mathfrak{R}_{1} \times \mathfrak{R}_{2} + n_{3} \mathfrak{R}_{1} \times \mathfrak{R}_{3} = 0, \tag*{\EqT{g2-e-5-4}(4)}\]
whence
\[\frac{\mathfrak{R}_{2} \times \mathfrak{R}_{3}}{n_{1}} = \frac{\mathfrak{R}_{1} \times \mathfrak{R}_{3}}{n_{2}} = \frac{\mathfrak{R}_{1} \times \mathfrak{R}_{2}}{n_{3}}. \tag*{\EqT{g2-e-5-5}(5)}\]
\Pg{g2-121}{121}Our equation may therefore be regarded as signifying that the three vectors $\mathfrak{R}_{1}$, $\mathfrak{R}_{2}$, $\mathfrak{R}_{3}$ lie in one plane, and that the three triangles determined each by a pair of these vectors, and usually denoted by $[r_{2}r_{3}]$, $[r_{1}r_{3}]$, $[r_{1}r_{2}],$ are proportional to
\[A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right),\quad \left( 1 - \frac{B_{2}}{r_{2}^3} \right),\quad A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right).\]

Since this vector equation is equivalent to three ordinary equations, it is evidently sufficient to determine the three positions of the body in connection with the conditions that these positions must lie upon the lines of sight of three observations. To give analytical expression to these conditions, we may write $\mathfrak{E}_{1}$, $\mathfrak{E}_{2}$, $\mathfrak{E}_{3}$ for the vectors drawn from the sun to the three positions of the earth (or, more exactly, of the observatories where the observations have been made), $\mathfrak{F}_{1}$, $\mathfrak{F}_{2}$, $\mathfrak{F}_{3}$ for unit vectors drawn in the directions of the body, as observed, and $\rho_{1}$, $\rho_{2}$, $\rho_{3}$ for the three distances of the body from the places of observation. We have then
\[\mathfrak{R}_{1} = \mathfrak{E}_{1} + \rho_{1} \mathfrak{F}_{1},\quad \mathfrak{R}_{2} = \mathfrak{E}_{2} + \rho_{2} \mathfrak{F}_{2},\quad \mathfrak{R}_{3} = \mathfrak{E}_{3} + \rho_{3} \mathfrak{F}_{3}. \tag*{\EqT{g2-e-5-6}(6)}\]
By substitution of these values our fundamental equation becomes
\[A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) (\mathfrak{E}_{1} + \rho_{1} \mathfrak{F}_{1}) - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) (\mathfrak{E}_{2} + \rho_{2} \mathfrak{F}_{2}) + A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) (\mathfrak{E}_{3} + \rho_{3} \mathfrak{F}_{3}) = 0, \tag*{\EqT{g2-e-5-7}(7)}\]
where $\rho_{1}$, $\rho_{2}$, $\rho_{3}$, $r_{1}$, $r_{2}$, $r_{3}$ (the geocentric and heliocentric distances) are the only unknown quantities. From equations (\Go{g2-e-5-6}{6}) we also get, by squaring both members in each,
\[\left.\begin{array}{@{}L@{}}r_{1}^2 = \mathfrak{E}_{1}^2 + 2 (\mathfrak{E}_{1} . \mathfrak{F}_{1}) \rho_{1} + \rho_{1}^2, \,\,\, r_{2}^2 = \mathfrak{E}_{2}^2 + 2 (\mathfrak{E}_{2} . \mathfrak{F}_{2}) \rho_{2} + \rho_{2}^2, \\\noalign{\vskip 2pt} r_{3}^2 = \mathfrak{E}_{3}^2 + 2 (\mathfrak{E}_{3} . \mathfrak{F}_{3}) \rho_{3} + \rho_{3}^2,\end{array}\right\} \tag*{\EqT{g2-e-5-8}(8)}\]
by which the values of $r_{1}$, $r_{2}$, $r_{3}$ may be derived from those of $\rho_{1}$, $\rho_{2}$, $\rho_{3},$ or \textit{vice versâ}. Equations (\Go{g2-e-5-7}{7}) and (\Go{g2-e-5-8}{8}), which are equivalent to six ordinary equations, are sufficient to determine the six quantities $r_{1}$, $r_{2}$, $r_{3}$, $\rho_{1}$, $\rho_{2}$, $\rho_{3}$; or, if we suppose the values of $r_{1}$, $r_{2}$, $r_{3}$ in terms of $\rho_{1}$, $\rho_{2}$, $\rho_{3},$ to be substituted in equation (\Go{g2-e-5-7}{7}), we have a single vector equation, from which we may determine the three geocentric distances $\rho_{1}$, $\rho_{2}$, $\rho_{3}.$

It remains to be shown, first, how the numerical solution of the equation may be performed, and secondly, how such an approximate solution of the actual problem may furnish the basis of a closer approximation.

\SecH{g2-5-s2}{Solution of the Fundamental Equation.}

The relations with which we have to do will be rendered a little more simple if instead of each geocentric distance we introduce the
\Pg{g2-122}{122}distance of the body from the foot of the perpendicular from the sun upon the line of sight. If we set
\[q_{1} = \rho_{1} + (\mathfrak{E}_{1} . \mathfrak{F}_{1}),\quad q_{2} = \rho_{2} + (\mathfrak{E}_{2} . \mathfrak{F}_{2}),\quad q_{3} = \rho_{3} + (\mathfrak{E}_{3} . \mathfrak{F}_{3}), \tag*{\EqT{g2-e-5-9}(9)}\]
\[p_{1}^2 = \mathfrak{E}_{1}^2 - (\mathfrak{E}_{1} . \mathfrak{F}_{1})^2 ,\quad p_{2}^2 = \mathfrak{E}_{2}^2 - (\mathfrak{E}_{2} . \mathfrak{F}_{2})^2 ,\quad p_{3} = \mathfrak{E}_{3}^2 - (\mathfrak{E}_{3} . \mathfrak{F}_{3})^2 , \tag*{\EqT{g2-e-5-10}(10)}\]
equations (\Go{g2-e-5-8}{8}) become
\[r_{1}^2 = q_{1}^2 + p_{1}^2 ,\quad r_{2}^2 = q_{2}^2 + p_{2}^2 ,\quad r_{3}^2 = q_{3}^2 + p_{3}^2 . \tag*{\EqT{g2-e-5-11}(11)}\]

Let us also set, for brevity,
\[\left.\begin{array}{@{}C@{}}\mathfrak{S}_{1} = A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) (\mathfrak{E}_{1} + \rho_{1} \mathfrak{F}_{1}),\quad \mathfrak{S}_{2} = - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) (\mathfrak{E}_{2} + \rho_{2} \mathfrak{F}_{2}), \\\noalign{\vskip 6pt} \mathfrak{S}_{3} = A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) (\mathfrak{E}_{3} + \rho_{3} \mathfrak{F}_{3}).\end{array}\right\} \tag*{\EqT{g2-e-5-12}(12)}\]
Then $\mathfrak{S}_{1}$, $\mathfrak{S}_{2}$, $\mathfrak{S}_{3}$ may be regarded as functions respectively of $\rho_{1}$, $\rho_{2}$, $\rho_{3},$ therefore of $q_{1}$, $q_{2}$, $q_{3},$ and if we set
\[\mathfrak{S}' = \frac{d \mathfrak{S}_{1}}{dq_{1}},\quad \mathfrak{S}'' = \frac{d\mathfrak{S}_{2}}{dq_{2}},\quad \mathfrak{S}''' = \frac{d\mathfrak{S}_{3}}{dq_{3}}, \tag*{\EqT{g2-e-5-13}(13)}\]
and
\[\mathfrak{S} = \mathfrak{S}_{1} + \mathfrak{S}_{2} + \mathfrak{S}_{3}, \tag*{\EqT{g2-e-5-14}(14)}\]
we shall have
\[d \mathfrak{S} = \mathfrak{S}' dq_{1} + \mathfrak{S}'' dq_{2} + \mathfrak{S}''' dq_{3}. \tag*{\EqT{g2-e-5-15}(15)}\]
To determine the value of $\mathfrak{S}',$ we get by differentiation
\[\mathfrak{S}' = A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) \mathfrak{F}_{1} - A_{1} \frac{3B_{1}}{r_{1}^4} \frac{dr_{1}}{dq_{1}} (\mathfrak{E}_{1} + \rho_{1} \mathfrak{F}_{1}). \tag*{\EqT{g2-e-5-16}(16)}\]
But by (\Go{g2-e-5-11}{11})
\[\frac{dr_{1}}{dq_{1}} = \frac{q_{1}}{r_{1}}. \tag*{\EqT{g2-e-5-17}(17)}\]
Therefore
\[\left.\begin{array}{@{}C@{}}\mathfrak{S}' = A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) \mathfrak{F}_{1} - \frac{3B_{1}q_{1}}{r_{1}^5 (1 + B_{1}r_{1}^{-3})} \mathfrak{S}_{1} \\\noalign{\vskip 6pt} \mathfrak{S}'' = - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) \mathfrak{F}_{2} + \frac{3B_{2}q_{2}}{r_{2}^5 (1 - B_{2}r_{2}^{-3})} \mathfrak{S}_{2} \\\noalign{\vskip 6pt} \mathfrak{S}''' = A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) \mathfrak{F}_{3} - \frac{3B_{3}q_{3}}{r_{3}^5 (1 + B_{3}r_{3}^{-3})} \mathfrak{S}_{3}\end{array}\right\} \tag*{\EqT{g2-e-5-18}(18)}\]

Now if any values of $q_{1}$, $q_{2}$, $q_{3}$ (either assumed or obtained by a previous approximation) give a certain residual $\mathfrak{S}$ (which would be zero if the values of $q_{1}$, $q_{2}$, $q_{3}$ satisfied the fundamental equation), and we wish to find the corrections $\Delta q_{1}$, $\Delta q_{2}$, $\Delta q_{3}$ which must be added to $q_{1}$, $q_{2}$, $q_{3}$ to reduce the residual to zero, we may apply equation (\Go{g2-e-5-15}{15}) to these finite differences, and will have approximately, when these differences are not very large,
\[- \mathfrak{S} = \mathfrak{S}' \Delta q_{1} + \mathfrak{S}'' \Delta q_{2} + \mathfrak{S}''' \Delta q_{3}. \tag*{\EqT{g2-e-5-19}(19)}\]
\Pg{g2-123}{123}This gives\footnote{These equations are obtained by taking the direct products of both members of the preceding equation with $\mathfrak{S}'' \times \mathfrak{S}''',$ $\mathfrak{S}''' \times \mathfrak{S}',$ and $\mathfrak{S}' \times \mathfrak{S}'',$ respectively. See footnote on page~\Go{g2-119}{119}.}
\[\Delta q_{1} = -\frac{(\mathfrak{S S}'' \mathfrak{S}''')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}\quad \Delta q_{2} = -\frac{(\mathfrak{S S}''' \mathfrak{S}')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}\quad \Delta q_{3} = -\frac{(\mathfrak{S} \mathfrak{S}' \mathfrak{S}'')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}. \tag*{\EqT{g2-e-5-20}(20)}\]
From the corrected values of $q_{1}$, $q_{2}$, $q_{3}$ we may calculate a new residual $\mathfrak{S},$ and from that determine another correction for each of the quantities $q_{1}$, $q_{2}$, $q_{3}.$

It will sometimes be worth while to use formulæ a little less simple for the sake of a more rapid approximation. Instead of equation (\Go{g2-e-5-19}{19}) we may write, with a higher degree of accuracy,
\[-\mathfrak{S} = \mathfrak{S}' \Delta q_{1} + \mathfrak{S}'' \Delta q_{2} + \mathfrak{S}''' \Delta q_{3} + \tfrac{1}{2} \mathfrak{T}' (\Delta q_{1})^2 + \tfrac{1}{2} \mathfrak{T}'' (\Delta q_{2})^2 + \tfrac{1}{2} \mathfrak{T}''' (\Delta q_{3})^2 , \tag*{\EqT{g2-e-5-21}(21)}\]
where
\[\left.\begin{array}{@{}LLRL@{}}\mathfrak{T}' = & \frac{d^2 \mathfrak{S}_{1}}{dq_{1}^2} = & 2A_{1}B_{1} \frac{d (r_{1}^{-3})}{dq_{1}}\mathfrak{F}_{1} + & \frac{B_{1}}{1 + B_{1}r_{1}^{-3}} \frac{d^2 (r_{1}^{-3})}{dq_{1}^2}\mathfrak{S}_{1} \\\noalign{\vskip 6pt} \mathfrak{T}'' = & \frac{d^2 \mathfrak{S}_{2}}{dq_{2}^2} = & 2B_{2} \frac{d (r_{2}^{-3})}{dq_{2}}\mathfrak{F}_{2} - & \frac{B_{2}}{1 - B_{2}r_{2}^{-3}} \frac{d^2 (r_{2}^{-3})}{dq_{2}^2}\mathfrak{S}_{2} \\\noalign{\vskip 6pt} \mathfrak{T}''' = & \frac{d^2 \mathfrak{S}_{3}}{dq_{3}^2} = & 2A_{3}B_{3} \frac{d (r_{3}^{-3})}{dq_{3}}\mathfrak{F}_{3} + & \frac{B_{3}}{1 + B_{3}r_{3}^{-3}} \frac{d^2 (r_{3}^{-3})}{dq_{3}^2}\mathfrak{S}_{3}\end{array}\right\} \tag*{\EqT{g2-e-5-22}(22)}\]
It is evident that $\mathfrak{T}''$ is generally many times greater than $\mathfrak{T}'$ or $\mathfrak{T}''',$ the factor $B_{2},$ in the case of equal intervals, being exactly ten times as great as $A_{1}B_{1}$ or $A_{3}B_{3}.$ This shows, in the first place, that the accurate determination of $\Delta q_{2}$ is of the most importance for the subsequent approximations. It also shows that we may attain nearly the same accuracy in writing
\[-\mathfrak{S} = \mathfrak{S}' \Delta q_{1} + \mathfrak{S}'' \Delta q_{2} + \mathfrak{S}''' \Delta q_{3} + \tfrac{1}{2} \mathfrak{T}'' \Delta q_{2}^2 . \tag*{\EqT{g2-e-5-23}(23)}\]

We may, however, often do a little better than this without using a more complicated equation. For $\mathfrak{T}' + \mathfrak{T}'''$ may be estimated very roughly as equal to $\tfrac{1}{5} \mathfrak{T}''.$ Whenever, therefore, $\Delta q_{1}$ and $\Delta q_{3}$ are about as large as $\Delta q_{2},$ as is often the case, it may be a little better to use the coefficient $\tfrac{6}{10}$ instead of $\tfrac{1}{2}$ in the last term.

For $\Delta q_{2},$ then, we have the equation
\[- (\mathfrak{S} \mathfrak{S}''' \mathfrak{S}') = (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') \Delta q_{2} + \tfrac{6}{10} (\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}') \Delta q_{2}^2 . \tag*{\EqT{g2-e-5-24}(24)}\]
$(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}')$ is easily computed from the formula
\[\left.\begin{array}{@{}L@{}}(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}') = \frac{1}{q_{2}}\left( 1 - 5 \frac{q_{2}^2}{r_{2}^2} \right) \left( (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') + (\mathfrak{F}_{2} \mathfrak{S}''' \mathfrak{S}') \right) \\\noalign{\vskip 6pt} - \frac{B_{2}}{q_{2}r_{2}^3} \left( 1 + \frac{q_{2}^2}{r_{2}^2} \right) (\mathfrak{F}_{2} \mathfrak{S}''' \mathfrak{S}'),\end{array}\right\} \tag*{\EqT{g2-e-5-25}(25)}\]
which may be derived from equations (\Go{g2-e-5-18}{18}) and (\Go{g2-e-5-22}{22}).

\Pg{g2-124}{124}The quadratic equation (\Go{g2-e-5-24}{24}) gives two values of the correction to be applied to the position of the body. When they are not too large, they will belong to two different solutions of the problem, generally to the two least removed from the values assumed. But a very large value of $\Delta q_{2}$ must not be regarded as affording any trustworthy indication of a solution of the problem. In the majority of cases we only care for one of the roots of the equation, which is distinguished by being very small, and which will be most easily calculated by a small correction to the value which we get by neglecting the quadratic term.\footnote{In the case of Swift's comet (V, 1880), the writer found by the quadratic equation --.247 and --.116 for corrections of the assumed geocentric distance .250. The first of these numbers gives an approximation to the position of the earth; the second to that of the comet, viz., the geocentric distance .134 instead of the true value .1333. The coefficient $\tfrac{6}{10}$ was used in the quadratic equation; with the coefficient $\tfrac{1}{2}$ the approximations would not be quite so good. The value of the correction obtained by neglecting the quadratic term was .079, which indicates that the approximations (in this very critical case) would be quite tedious without the use of the quadratic term.}

When a comet is somewhat near the earth we may make use of the fact that the earth's orbit is one solution of the problem, i.e., that $-\rho_{2}$ is one value of $\Delta q_{2},$ to save the trifling labor of computing the value of $(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}').$ For it is evident from the theory of equations that if $-\rho_{2}$ and $z$ are the two roots,
\[\rho_{2} - z = \frac{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}{\tfrac{3}{5}(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}')}\quad -\rho_{2}z = \frac{(\mathfrak{S} \mathfrak{S}''' \mathfrak{S}')}{\tfrac{3}{5}(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}')}.\]
Eliminating $(\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}'),$ we have
\[(\rho_{2} - z) (\mathfrak{S} \mathfrak{S}''' \mathfrak{S}') = -\rho_{2}z(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}'''),\]
whence
\[\frac{1}{z} = \frac{1}{\rho_{2}} - \frac{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}{(\mathfrak{S} \mathfrak{S}''' \mathfrak{S}')}.\]
Now $- \frac{(\mathfrak{S} \mathfrak{S}''' \mathfrak{S}')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}$ is the value of $\Delta q_{2},$ which we obtain if we neglect the quadratic term in equation (\Go{g2-e-5-24}{24}). If we call this value $[\Delta q_{2}],$ we have for the more exact value\footnote{In the case mentioned in the preceding footnote, from $[\Delta q_{2}] = -.079$ and $\rho_{2} = .25,$ we get $\Delta q_{2} = -.1155,$ which is sensibly the same value as that obtained by calculating the quadratic term.}
\[\Delta q_{2} = \frac{[\Delta q_{2}]}{1 + \frac{[\Delta q_{2}]}{\rho_{2}}}. \tag*{\EqT{g2-e-5-26}(26)}\]

The quantities $\Delta q_{1}$ and $\Delta q_{3}$ might be calculated by the equations
\[\left.\begin{array}{@{}LLL@{}}-(\mathfrak{S} \mathfrak{S}'' \mathfrak{S}''') = & (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') \Delta q_{1} + & \tfrac{6}{10} (\mathfrak{T}'' \mathfrak{S}'' \mathfrak{S}''')\Delta q_{2}^2 \\\noalign{\vskip 6pt} -(\mathfrak{S} \mathfrak{S}' \mathfrak{S}'') = & (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') \Delta q_{3} + & \tfrac{6}{10} (\mathfrak{T}'' \mathfrak{S}' \mathfrak{S}'')\Delta q_{2}^2\end{array}\right\} \tag*{\EqT{g2-e-5-27}(27)}\]
\Pg{g2-125}{125}But a little examination will show that the coefficients of $\Delta q_{2}{}^{2}$ in these equations will not generally have very different values from the coefficient of the same quantity in equation (\Go{g2-e-5-24}{24}). We may therefore write with sufficient accuracy
\[\Delta q_{1} = [\Delta q_{1}] + \Delta q_{2} - [\Delta q_{2}],\quad \Delta q_{3} = [\Delta q_{3}] + \Delta q_{2} - [\Delta q_{2}], \tag*{\EqT{g2-e-5-28}(28)}\]
where $[\Delta q_{1}]$, $[\Delta q_{2}]$, $[\Delta q_{3}]$ denote the values obtained from equations (\Go{g2-e-5-20}{20}).

In making successive corrections of the distances $q_{1}$, $q_{2}$, $q_{3},$ it will not be necessary to recalculate the values of $\mathfrak{S}'$, $\mathfrak{S}''$, $\mathfrak{S}''',$ when these have been calculated from fairly good values of $q_{1}$, $q_{2}$, $q_{3}.$ But when, as is generally the case, the first assumption is only a rude guess, the values of $\mathfrak{S}'$, $\mathfrak{S}''$, $\mathfrak{S}'''$ should be recalculated after one or two corrections of $q_{1}$, $q_{2}$, $q_{3}.$ To get the best results when we do not recalculate $\mathfrak{S}'$, $\mathfrak{S}''$, $\mathfrak{S}''',$ we may proceed as follows: Let $\mathfrak{S}'$, $\mathfrak{S}''$, $\mathfrak{S}'''$ denote the values which have been calculated; $Dq_{1}$, $Dq_{2}$, $Dq_{3},$ respectively, the sum of the corrections of each of the quantities $q_{1}$, $q_{2}$, $q_{3},$ which have been made since the calculation of $\mathfrak{S}'$, $\mathfrak{S}''$, $\mathfrak{S}'''; \, \mathfrak{S}$ the residual after all the corrections of $q_{1}$, $q_{2}$, $q_{3},$ which have been made; and $\Delta q_{1}$, $\Delta q_{2}$, $\Delta q_{3}$ the remaining corrections which we are seeking. We have, then, very nearly
\[\left.\begin{array}{@{}L@{}}-\mathfrak{S} = \{ \mathfrak{S}' + \mathfrak{T}' (Dq_{1} + \tfrac{1}{2}\Delta q_{1}) \} \Delta q_{1} + \{ \mathfrak{S}'' + \mathfrak{T}'' (Dq_{2} + \tfrac{1}{2} \Delta q_{2}) \} \Delta q_{2} \\\noalign{\vskip 6pt} + \{ \mathfrak{S}''' + \mathfrak{T}''' (Dq_{3} + \tfrac{1}{2}\Delta q_{3}) \} \Delta q_{3}.\end{array}\right\} \tag*{\EqT{g2-e-5-29}(29)}\]

The same considerations which we applied to equation (\Go{g2-e-5-21}{21}) enable us to simplify this equation also, and to write with a fair degree of accuracy
\[-(\mathfrak{S} \mathfrak{S}''' \mathfrak{S}') = \{ (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') + \tfrac{6}{5} (\mathfrak{T}'' \mathfrak{S}''' \mathfrak{S}') (Dq_{2} + \tfrac{1}{2} \Delta q_{2})\} \Delta q_{2}, \tag*{\EqT{g2-e-5-30}(30)}\]
\[\Delta q_{1} = [\Delta q_{1}] + \Delta q_{2} - [\Delta q_{2}],\quad \Delta q_{3} = [\Delta q_{3}] + \Delta q_{2} - [\Delta q_{2}], \tag*{\EqT{g2-e-5-31}(31)}\]
where
\[[\Delta q_{1}] = - \frac{(\mathfrak{S} \mathfrak{S}'' \mathfrak{S}''')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')},\quad [\Delta q_{2}] = - \frac{(\mathfrak{S} \mathfrak{S}''' \mathfrak{S}')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')},\quad [\Delta q_{3}] = - \frac{(\mathfrak{S} \mathfrak{S}' \mathfrak{S}'')}{(\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''')}. \tag*{\EqT{g2-e-5-32}(32)}\]

\SecH{g2-5-s3}{Correction of the Fundamental Equation.}

When we have thus determined, by the numerical solution of our fundamental equation, approximate values of the three positions of the body, it will always be possible to apply a small numerical correction to the equation, so as to make it agree exactly with the laws of elliptic motion in a fictitious case differing but little from the actual. After such a correction the equation will evidently apply to the actual case with a much higher degree of approximation.

There is room for great diversity in the application of this principle. The method which appears to the writer the most simple and direct is the following, in which the correction of the intervals for aberration
\Pg{g2-126}{126}is combined with the correction required by the approximate nature of the equation.\footnote{When an approximate orbit is known in advance, we may correct the fundamental equation at once. The formulæ will be given in the Summary, § xii.}

The solution of the fundamental equation gives us three points, which must necessarily lie in one plane with the sun, and in the lines of sight of the several observations. Through these points we may pass an ellipse, and calculate the intervals of time required by the exact laws of elliptic motion for the passage of the body between them. If these calculated intervals should be identical with the given intervals, corrected for aberration, we would evidently have the true solution of the problem. But suppose, to fix our ideas, that the calculated intervals are a little too long. It is evident that if we repeat our calculations, using in our fundamental equation intervals shortened in the same ratio as the calculated intervals have come out too long, the intervals calculated from the second solution of the fundamental equation must agree almost exactly with the desired values. If necessary, this process may be repeated, and thus any required degree of accuracy may be obtained, whenever the solution of the uncorrected equation gives an approximation to the true positions. For this it is necessary that the intervals should not be too great. It appears, however, from the results of the example of Ceres, given hereafter, in which the heliocentric motion exceeds 62$^\circ$ but the calculated values of the intervals of time differ from the given values by little more than one part in two thousand, that we have here not approached the limit of the application of our formula.

In the usual terminology of the subject, the fundamental equation with intervals uncorrected for aberration represents the \textit{first hypothesis;} the same equation with the intervals affected by certain numerical coefficients (differing little from unity) represents the \textit{second hypothesis;} the \textit{third hypothesis,} should such be necessary, is represented by a similar equation with corrected coefficients, etc.

In the process indicated there are certain economies of labor which should not be left unmentioned, and certain precautions to be observed in order that the neglected figures in our computations may not unduly influence the result.

It is evident, in the first place, that for the correction of our fundamental equation we need not trouble ourselves with the position of the orbit in the solar system. The intervals of time, which determine this correction, depend only on the three heliocentric distances $r_{1}$, $r_{2}$, $r_{3}$ and the two heliocentric angles, which will be represented by $v_{2} - v_{1}$ and $v_{3} - v_{2},$ if we write $v_{1}$, $v_{2}$, $v_{3}$ for the true anomalies. These angles ($v_{2} - v_{1}$ and $v_{3} - v_{2}$) may be determined from $r_{1}$, $r_{2}$, $r_{3}$ and $n_{1}$, $n_{2}$, $n_{3},$
\Pg{g2-127}{127}and therefore from $r_{1}$, $r_{2}$, $r_{3}$ and the given intervals. For our fundamental equation, which may be written
\[n_{1}\mathfrak{R}_{1} - n_{2}\mathfrak{R}_{2} + n_{3}\mathfrak{R}_{3} = 0, \tag*{\EqT{g2-e-5-33}(33)}\]
indicates that we may form a triangle in which the lengths of the sides shall be $n_{1}r_{1}$, $n_{2}r_{2},$ and $n_{3}r_{3}$ (let us say for brevity, $s_{1}$, $s_{2}$, $s_{3}$), and the directions of the sides parallel with the three heliocentric directions of the body. The angles opposite $s_{1}$ and $s_{3}$ will be respectively $v_{3} - v_{2}$ and $v_{2} - v_{1}.$ We have, therefore, by a well-known formula,
\[\left.\begin{array}{@{}LL@{}}\tan \frac{v_{3} - v_{2}}{2} = & \sqrt{\frac{(s_{1} - s_{2} + s_{3})(s_{1} + s_{2} - s_{3})}{(s_{1} + s_{2} + s_{3})(-s_{1} + s_{2} + s_{3})}} \\\noalign{\vskip 6pt} \tan \frac{v_{2} - v_{1}}{2} = & \sqrt{\frac{(-s_{1} + s_{2} + s_{3})(s_{1} - s_{2} - s_{3})}{(s_{1} + s_{2} + s_{3})(s_{1} + s_{2} - s_{3})}}\end{array}\right\}. \tag*{\EqT{g2-e-5-34}(34)}\]

As soon, therefore, as the solution of our fundamental equation has given a sufficient approximation to the values of $r_{1}$, $r_{2}$, $r_{3}$ (say five- or six-figure values, if our final result is to be as exact as seven-figure logarithms can make it), we calculate $n_{1}$, $n_{2}$, $n_{3}$ with seven-figure logarithms by equations (\Go{g2-e-5-2}{2}), and the heliocentric angles by equations (\Go{g2-e-5-34}{34}).

The semi-parameter corresponding to these values of the heliocentric distances and angles is given by the equation
\[p = \frac{n_{1}r_{1} - n_{2}r_{2} + n_{3}r_{3}}{n_{1} - n_{2} + n_{3}}. \tag*{\EqT{g2-e-5-35}(35)}\]

The expression $n_{1} - n_{2} + n_{3},$ which occurs in the value of the semi-parameter, and
the expression $n_{1}r_{1} - n_{2}r_{2} + n_{3}r_{3},$ or $s_{1} - s_{2} + s_{3},$ which occurs both in the value of the semi-parameter and in the formulæ for determining the heliocentric angles, represent small quantities of the second order (if we call the heliocentric angles small quantities of the first order), and cannot be very accurately determined from approximate numerical values of their separate terms. The first of these quantities may, however, be determined accurately by the formula
\[n_{1} - n_{2} + n_{3} = \frac{A_{1}B_{1}}{r_{1}^3} + \frac{B_{2}}{r_{2}^3} + \frac{A_{3}B_{3}}{r_{3}^3}. \tag*{\EqT{g2-e-5-36}(36)}\]
With respect to the quantity $s_{1} - s_{2} + s_{3},$ a little consideration will show that if we are careful to use the same value wherever the expression occurs, both in the formulæ for the heliocentric angles and for the semi-parameter, the inaccuracy of the determination of this value from the cause mentioned will be of no consequence in the process of correcting the fundamental equation. For although the logarithm of $s_{1} - s_{2} + s_{3}$ as calculated by seven-figure logarithms from $r_{1}$, $r_{2}$, $r_{3}$ may be accurate only to four or five figures, we may regard it as absolutely correct if we make a very small change in the value of one
\Pg{g2-128}{128}of the heliocentric distances (say $r_{2}$). We need not trouble ourselves farther about this change, for it will be of a magnitude which we neglect in computations with seven-figure tables. That the heliocentric angles thus determined may not agree as closely as they might with the positions on the lines of sight determined by the first solution of the fundamental equation is of no especial consequence in the correction of the fundamental equation, which only requires the exact fulfilment of two conditions, viz., that our values of the heliocentric distances and angles shall have the relations required by the fundamental equation to the given intervals of time, and that they shall have the relations required by the exact laws of elliptic motion to the calculated intervals of time. The third condition, that none of these values shall differ too widely from the actual values, is of a looser character.

After the determination of the heliocentric angles and the semi-parameter, the eccentricity and the true anomalies of the three positions may next be determined, and from these the intervals of time. These processes require no especial notice. The appropriate formulæ will be given in the Summary of Formulæ.

\SecH{g2-5-s4}{Determination of the Orbit from the Three Positions and the Intervals of Time.}

The values of the semi-parameter and the heliocentric angles as given in the preceding paragraphs depend upon the quantity $s_{1} - s_{2} + s_{3},$ the numerical determination of which from $s_{1}$, $s_{2},$ and $s_{3}$ is critical to the second degree when the heliocentric angles are small. This was of no consequence in the process which we have called the \textit{correction of the fundamental equation}. But for the actual determination of the orbit from the positions given by the corrected equation--- or by the uncorrected equation, when we judge that to be sufficient---a more accurate determination of this quantity will generally be necessary. This may be obtained in different ways, of which the following is perhaps the most simple. Let us set
\[\mathfrak{S}_{4} = \mathfrak{S}_{3} - \mathfrak{S}_{1}, \tag*{\EqT{g2-e-5-37}(37)}\]
and $s_{4}$ for the length of the vector $\mathfrak{S}_{4},$ obtained by taking the square root of the sum of the squares of the components of the vector. It is evident that $s_{2}$ is the longer and $s_{4}$ the shorter diagonal of a parallelogram of which the sides are $s_{1}$ and $s_{3}.$ The area of the triangle having the sides $s_{1}$, $s_{2}$, $s_{3}$ is therefore equal to that of the triangle having the sides $s_{1}$, $s_{3}$, $s_{4},$ each being one-half of the parallelogram. This gives
\[\begin{aligned} (s_{1} + s_{2} + s_{3})(-s_{1} + s_{2} + s_{3})(s_{1} - s_{2} + s_{3})(s_{1} + s_{2} - s_{3})\\ = (s_{1} + s_{4} + s_{3})(-s_{1} + s_{4} + s_{3})(s_{1} - s_{4} + s_{3})(s_{1} + s_{4} - s_{3}), \end{aligned} \tag*{\EqT{g2-e-5-38}(38)}\]
\Pg{g2-129}{129}and
\[s_{1} - s_{2} + s_{3} = \frac{(s_{1} + s_{4} + s_{3})(-s_{1} + s_{4} + s_{3})(s_{1} - s_{4} + s_{3})(s_{1} + s_{4} - s_{3})}{(s_{1} + s_{2} + s_{3})(-s_{1} + s_{2} + s_{3})(s_{1} + s_{2} - s_{3})}. \tag*{\EqT{g2-e-5-39}(39)}\]
The numerical determination of this value of $s_{1} - s_{2} + s_{3}$ is critical only to the first degree.

The eccentricity and the true anomalies may be determined in the same way as in the correction of the formula. The position of the orbit in space may be derived from the following considerations. The vector $-\mathfrak{S}_{2}$ is directed from the sun toward the second position of the body; the vector $\mathfrak{S}_{4}$ from the first to the third position. If we set
\[\mathfrak{S}_{5} = \mathfrak{S}_{4} - \frac{\mathfrak{S}_{4} . \mathfrak{S}_{2}}{s_{2}^2} \mathfrak{S}_{2}, \tag*{\EqT{g2-e-5-40}(40)}\]
the vector $\mathfrak{S}_{5}$ will be in the plane of the orbit, perpendicular to $-\mathfrak{S}_{2}$ and on the side toward which anomalies increase. If we write $s_{5}$ for the length of $\mathfrak{S}_{5},$
\[-\frac{\mathfrak{S}_{2}}{s_{2}}\quad\text{and}\quad \frac{\mathfrak{S}_{5}}{s_{5}}\]
will be unit vectors. Let $\mathfrak{J}$ and $\mathfrak{J}'$ be unit vectors determining the position of the orbit, $\mathfrak{J}$ being drawn from the sun toward the perihelion, and $\mathfrak{J}'$ at right angles to $\mathfrak{J},$ in the plane of the orbit, and on the side toward which anomalies increase. Then
\[\mathfrak{J} = - \cos v_{2} \frac{\mathfrak{S}_{2}}{s_{2}} - \sin v_{2} \frac{\mathfrak{S}_{5}}{s_{5}}, \tag*{\EqT{g2-e-5-41}(41)}\]
\[\mathfrak{J}' = - \sin v_{2} \frac{\mathfrak{S}_{2}}{s_{2}} + \cos v_{2} \frac{\mathfrak{S}_{5}}{s_{5}}. \tag*{\EqT{g2-e-5-42}(42)}\]

The time of perihelion passage ($T$) may be determined from any one of the observations by the equation
\[\frac{k}{a^{\frac{3}{2}}} (t - T) = E - e \sin E, \tag*{\EqT{g2-e-5-43}(43)}\]
the eccentric anomaly $E$ being calculated from the true anomaly $v.$ The interval $t - T$ in this equation is to be measured in days. A better value of $T$ may be found by averaging the three values given by the separate observations, with such weights as the circumstances may suggest. But any considerable differences in the three values of $T$ would indicate the necessity of a second correction of the formula, and furnish the basis for it.

For the calculation of an ephemeris we have
\[\mathfrak{R} = -ae \mathfrak{J} + \cos E \, a\mathfrak{J} + \sin E \, b\mathfrak{J}' \tag*{\EqT{g2-e-5-44}(44)}\]
in connection with the preceding equation.

Sometimes it may be worth while to make the calculations for the correction of the formula in the slightly longer form indicated for
\Pg{g2-130}{130}the determination of the orbit. This will be the case when we wish simultaneously to correct the formula for its theoretical imperfection, and to correct the observations by comparison with others not too remote. The rough approximation to the orbit given by the uncorrected formula may be sufficient for this purpose. In fact, for observations separated by very small intervals, the imperfection of the uncorrected formula will be likely to affect the orbit less than the errors of the observations.

The computer may prefer to determine the orbit from the first and third heliocentric positions with their times. This process, which has certain advantages, is perhaps a little longer than that here given, and does not lend itself quite so readily to successive improvements of the hypothesis. When it is desired to derive an improved hypothesis from an orbit thus determined, the formulæ in § \Go{g2-5-rXII}{XII} of the summary may be used.

\SecH{g2-5-s5}{SUMMARY OF FORMULÆ\\ WITH DIRECTIONS FOR USE.}

\Centre{(For the case in which an approximate orbit is known in advance, see \Go{g2-5-rXII}{XII}.)}

\SubsH{g2-5-rI}{I.\\[2pt]\textit{Preliminary computations relating to the intervals of time.}}

\Centre{$t_{1}, t_{2}, t_{3} =$ times of the observations in days. \\[3pt] $\log k = 8.2355814$ (after Gauss) \\[3pt] $\tau_{1} = k (t_{3} - t_{2})$ \quad{} $\tau_{3} = k(t_{2} - t_{1})$ \\[3pt] $\displaystyle A_{1} = \frac{t_{3} - t_{2}}{t_{3} - t_{1}}$\quad{}$\displaystyle A_{3} = \frac{t_{2} - t_{1}}{t_{3} - t_{1}}$ \\[3pt] $\displaystyle B_{1} = \frac{-\tau_{1}^2 + \tau_{1}\tau_{3} + \tau_{3}^2}{12}$\quad{}$\displaystyle B_{2} = \frac{\tau_{1}^2 + 3 \tau_{1}\tau_{3} + \tau_{3}^2}{12}$\quad{}$\displaystyle B_{3} = \frac{\tau_{1}^2 + \tau_{1}\tau_{3} - \tau_{3}^2}{12}$ \\[3pt] For control: $A_{1}B_{1} + B_{2} + A_{3}B_{3} = \tfrac{1}{2}\tau_{1} \tau_{3}.$}

\SubsH{g2-5-rII}{II.\\[2pt]\textit{Preliminary computations relating to the first observation.}}

\Centre{$X_{1}$, $Y_{1}$, $Z_{1}$ (components of $\mathfrak{E}_{1}$) $=$ the heliocentric coordinates of the earth, increased by the geocentric coordinates of the observatory. \\[3pt] $\xi_{1}, \eta_{1}, \zeta_{1}$ (components of $\mathfrak{F}_{1}$) $=$ the direction-cosines of the observed position, corrected for the aberration of the fixed stars. \\[3pt] $\mathfrak{E}_{1}^2 = X_{1}^2 + Y_{1}^2 + Z_{1}^2$\quad{}$(\mathfrak{E}_{1} . \mathfrak{F}_{1}) = X_{1}\xi_{1} + Y_{1}\eta_{1} + Z_{1} \zeta_{1}$\quad{}$p_{1}^2 = \mathfrak{E}_{1}^2 - (\mathfrak{E}_{1} . \mathfrak{F}_{1})^2$}

\SubsH{g2-5-s8}{\Pg{g2-131}{131}\textit{Preliminary computations relating to the second and third observations.}}

The formulæ are entirely analogous to those relating to the first observation, the quantities being distinguished by the proper suffixes.

\SubsH{g2-5-rIII}{III.\\[2pt]\textit{Equations of the first hypothesis.}}

When the preceding quantities have been computed, their numerical values (or their logarithms, when more convenient for computation,) are to be substituted in the following equations:
\[\left.\begin{array}{@{}LL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}_{1}} \\\noalign{\vskip 6pt} q_{1} = \rho_{1} + (\mathfrak{E}_{1} . \mathfrak{F}_{1})\quad & \alpha_{1} = A_{1}\xi_{1}(1 + R_{1}) \left( q_{1} + \frac{X_{1}}{\xi_{1}} - (\mathfrak{E}_{1} . \mathfrak{F}_{1}) \right) \\\noalign{\vskip 6pt} r_{1}^2 = q_{1}^2 + p_{1}^2 & \beta_{1} = A_{1}\eta_{1} (1 + R_{1}) \left( q_{1} + \frac{Y_{1}}{\eta_{1}} - (\mathfrak{E}_{1} . \mathfrak{F}_{1}) \right) \\\noalign{\vskip 6pt} R_{1} = \frac{B_{1}}{r_{1}^3} & \gamma_{1} = A_{1}\zeta_{1} (1 + R_{1}) \left( q_{1} + \frac{Z_{1}}{\zeta_{1}} - (\mathfrak{E}_{1} . \mathfrak{F}_{1}) \right)\end{array}\right\} \text{III}_{1}\]
\begin{flalign*}&\text{For control:}&& s_{1}^2 = \alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2 = A_{1}^2 (1 + R_{1})^2 r_{1}^2 &&\end{flalign*}
\[\left.\begin{array}{@{}CL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}'} \\\noalign{\vskip 6pt} P' = \frac{3R_{1}q_{1}}{(1 + R_{1})r_{1}^2}\quad & \alpha ' = A_{1}\xi_{1} + A_{1} \xi_{1} R_{1} - P' \alpha_{1} \\\noalign{\vskip 6pt} & \beta ' = A_{1}\eta_{1} + A_{1} \eta_{1} R_{1} - P' \beta_{1} \\\noalign{\vskip 6pt} & \gamma ' = A_{1}\zeta_{1} + A_{1} \zeta_{1} R_{1} - P' \gamma_{1}\end{array}\right\} \text{III}'\]
\[\left.\begin{array}{@{}LL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}_{2}} \\\noalign{\vskip 6pt} q_{2} = \rho_{2} + (\mathfrak{E}_{2} . \mathfrak{F}_{2})\quad & \alpha_{2} = -\xi_{2}(1 - R_{2}) \left( q_{2} + \frac{X_{2}}{\xi_{2}} - (\mathfrak{E}_{2} . \mathfrak{F}_{2}) \right) \\\noalign{\vskip 6pt} r_{2}^2 = q_{2}^2 + p_{2}^2 & \beta_{2} = -\eta_{2} (1 - R_{2}) \left( q_{2} + \frac{Y_{2}}{\eta_{2}} - (\mathfrak{E}_{2} . \mathfrak{F}_{2}) \right) \\\noalign{\vskip 6pt} R_{2} = \frac{B_{2}}{r_{2}^3} & \gamma_{2} = -\zeta_{2} (1 - R_{2}) \left( q_{2} + \frac{Z_{2}}{\zeta_{2}} - (\mathfrak{E}_{2} . \mathfrak{F}_{2}) \right)\end{array}\right\} \text{III}_{2}\]
\begin{flalign*}&\text{For control:}&& s_{2}^2 = \alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2 = (1 - R_{2})^2 r_{2}^2 &&\end{flalign*}
\[\left.\begin{array}{@{}CL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}''} \\\noalign{\vskip 6pt} P'' = \frac{3R_{2}q_{2}}{(1 - R_{2})r_{2}^2}\quad & \alpha '' = -\xi_{2} + \xi_{2} R_{2} + P'' \alpha_{2} \\\noalign{\vskip 6pt} & \beta '' = -\eta_{2} + \eta_{2} R_{2} + P'' \beta_{2} \\\noalign{\vskip 6pt} & \gamma '' = -\zeta_{2} + \zeta_{2} R_{2} + P'' \gamma_{2}\end{array}\right\} \text{III}''\]
\[\left.\begin{array}{@{}LL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}_{3}} \\\noalign{\vskip 6pt} q_{3} = \rho_{3} + (\mathfrak{E}_{3} . \mathfrak{F}_{3})\quad & \alpha_{3} = A_{3}\xi_{3}(1 + R_{3}) \left( q_{3} + \frac{X_{3}}{\xi_{3}} - (\mathfrak{E}_{3} . \mathfrak{F}_{3}) \right) \\\noalign{\vskip 6pt} r_{3}^2 = q_{3}^2 + p_{3}^2 & \beta_{3} = A_{3}\eta_{3} (1 + R_{3}) \left( q_{3} + \frac{Y_{3}}{\eta_{3}} - (\mathfrak{E}_{3} . \mathfrak{F}_{3}) \right) \\\noalign{\vskip 6pt} R_{3} = \frac{B_{3}}{r_{3}^3} & \gamma_{3} = A_{3}\zeta_{3} (1 + R_{3}) \left( q_{3} + \frac{Z_{3}}{\zeta_{3}} - (\mathfrak{E}_{3} . \mathfrak{F}_{3}) \right)\end{array}\right\} \text{III}_{3}\]
\PgD{g2-132}{132}\begin{flalign*}&\text{For control:}&& s_{3}^2 = \alpha_{3}^2 + \beta_{3}^2 + \gamma_{3}^2 = A_{3}^2 (1 + R_{3})^2 r_{3}^2 &&\end{flalign*}
\[\left.\begin{array}{@{}CL@{}}\multicolumn{2}{C}{\text{Components of}\ \mathfrak{S}'''} \\\noalign{\vskip 6pt} P''' = \frac{3R_{3}q_{3}}{(1 + R_{3})r_{3}^2}\quad & \alpha ''' = A_{3}\xi_{3} + A_{3}\xi_{3} R_{3} - P''' \alpha_{3} \\\noalign{\vskip 6pt} & \beta ''' = A_{3}\eta_{3} + A_{3} \eta_{3} R_{3} - P''' \beta_{3} \\\noalign{\vskip 6pt} & \gamma ''' = A_{3}\zeta_{3} + A_{3} \zeta_{3} R_{3} - P''' \gamma_{3}\end{array}\right\} \text{III}'''\]

The computer is now to assume any reasonable values either of the geocentric distances, $\rho_{1}$, $\rho_{2}$, $\rho_{3},$ or of the heliocentric distances, $r_{1}$, $r_{2}$, $r_{3}$ (the former in the case of a comet, the latter in the case of an asteroid), and from these assumed values to compute the rest of the following quantities:
\[\begin{array}{@{}LLL@{}}\text{By equations}\ \text{III}_{1}, \text{III}'.\quad & \text{By equations}\ \text{III}_{2}, \text{III}''.\quad & \text{By equations}\ \text{III}_{3}, \text{III}'''. \\\noalign{\vskip 2pt} q_{1} & q_{2} & q_{3} \\\noalign{\vskip 2pt} \log r_{1} & \log r_{2} & \log r_{3} \\\noalign{\vskip 2pt} \log R_{1} & \log R_{2} & \log R_{3} \\\noalign{\vskip 2pt} \log (1 + R_{1}) & \log (1 - R_{2}) & \log (1 + R_{3}) \\\noalign{\vskip 2pt} \log P' & \log P'' & \log P''' \\\noalign{\vskip 2pt} \alpha_{1} & \alpha_{2} & \alpha_{3} \\\noalign{\vskip 2pt} \beta_{1} & \beta_{2} & \beta_{3} \\\noalign{\vskip 2pt} \gamma_{1} & \gamma_{2} & \gamma_{3} \\\noalign{\vskip 2pt} \alpha ' & \alpha '' & \alpha ''' \\\noalign{\vskip 2pt} \beta ' & \beta '' & \beta ''' \\\noalign{\vskip 2pt} \gamma ' & \gamma '' & \gamma '''\end{array}\]

\SubsH{g2-5-rIV}{IV.\\[2pt]\textit{Calculations relating to differential coefficients.}}

\noindent \[\begin{array}{@{}LLL@{}}\text{Components of}\ \mathfrak{S}'' \times \mathfrak{S}'''\quad & \text{Components of}\ \mathfrak{S}''' \times \mathfrak{S}'\quad & \text{Components of}\ \mathfrak{S}' \times \mathfrak{S}'' \\\noalign{\vskip 2pt} a_{1} = \beta '' \gamma ''' - \gamma '' \beta ''' & a_{2}= \beta ''' \gamma ' - \gamma ''' \beta ' & a_{3} = \beta ' \gamma '' - \gamma ' \beta '' \\\noalign{\vskip 2pt} b_{1} = \gamma '' \alpha ''' - \alpha '' \gamma ''' & b_{2} = \gamma ''' \alpha ' - \alpha ''' \gamma ' & b_{3} = \gamma ' \alpha '' - \alpha ' \gamma '' \\\noalign{\vskip 2pt} c_{1} = \alpha '' \beta ''' - \beta '' \alpha ''' & c_{2} = \alpha ''' \beta ' - \beta ''' \alpha ' & c_{3} = \alpha ' \beta '' - \beta ' \alpha ''\end{array}\]
\[G = (\mathfrak{S}' \mathfrak{S}'' \mathfrak{S}''') = a_{1} \alpha' + b_{1} \beta' + c_{1} \gamma' = a_{2} \alpha'' + b_{2} \beta'' + c_{2} \gamma'' = a_{3} \alpha''' + b_{3} \beta''' + c_{3} \gamma'''.\]

These computations are controlled by the agreement of the three values of $G.$

The following are not necessary except when the corrections to be made are large:
\[\begin{aligned} H & = (\mathfrak{F}_{2} \mathfrak{S}''' \mathfrak{S}') = a_{2} \xi_{2} + b_{2} \eta_{2} + c_{2} \zeta_{2} \\ L & = \frac{1}{q_{2}} \left( 1 + \frac{H}{G} \right) \left( 1 - 5\frac{q_{2}^2}{r_{2}^2} \right) - \frac{R_{2}H}{q_{2}G} \left( 1 + \frac{q_{2}^2}{r_{2}^2} \right) \end{aligned}\]
\SubsH{g2-5-rV}{\Pg{g2-133}{133}V.\\[2pt]\textit{Corrections of the geocentric distances.}}

\noindent \[\begin{array}{@{}LL@{}}\text{Components of}\ \mathfrak{S}. & \\\noalign{\vskip 6pt} \alpha = \alpha_{1} + \alpha_{2} + \alpha_{3} & C_{1} = -\frac{a_{1}\alpha + b_{1}\beta + c_{1}\gamma}{G} \\\noalign{\vskip 6pt} \beta = \beta_{1} + \beta_{2} + \beta_{3} & C_{2} = -\frac{a_{2}\alpha + b_{2}\beta + c_{2}\gamma}{G} \\\noalign{\vskip 6pt} \gamma = \gamma_{1} + \gamma_{2} + \gamma_{3} & C_{3} = -\frac{a_{3}\alpha + b_{3}\beta + c_{3}\gamma}{G} \\\noalign{\vskip 6pt} \multicolumn{2}{L}{\Delta q_{2} = C_{2} - \tfrac{6}{10}L(\Delta q_{2})^2 .}\end{array}\]
(This equation will generally be most easily solved by repeated substitutions.)
\[\Delta q_{1} = C_{1} - \tfrac{6}{10} L(\Delta q_{2})^2\quad \Delta q_{3} = C_{3} - \tfrac{6}{10} L(\Delta q_{2})^2 .\]

\SubsH{g2-5-rVI}{VI.\\[2pt]\textit{Successive corrections.}}

$\Delta q_{1}$, $\Delta q_{2}$, $\Delta q_{3}$ are to be added as corrections to $q_{1}$, $q_{2}$, $q_{3}.$ With the new values thus obtained the computation by equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3}$ are to be recommenced. Two courses are now open:

($a$) The work may be carried on exactly as before to the determination of new corrections for $q_{1}$, $q_{2}$, $q_{3}.$

($b$) The computations by equations $\text{III}'$, $\text{III}''$, $\text{III}''',$ and $\text{IV}$ may be omitted, and the old values of $a_{1}$, $b_{1}$, $c_{1}$, $a_{2},$ etc., $G,$ and $L$ may be used with the new residuals $\alpha$, $\beta$, $\gamma$ to get new corrections for $q_{1}$, $q_{2}$, $q_{3}$ by the equations
\[\Delta q_{2} = \frac{C_{2}}{1 + \tfrac{6}{5}L (Dq_{2} + \tfrac{1}{2}C_{2})},\]
\[\Delta q_{1} = C_{1} + \Delta q_{2} - C_{2},\quad \Delta q_{3} = C_{3} + \Delta q_{2} - C_{2},\]
where $Dq_{2}$ denotes the former correction of $q_{2}.$ (More generally, at any stage of the work, $Dq_{2}$ will represent the sum of all the corrections of $q_{2}$ which have been made since the last computation of $a_{1}$, $b_{1},$ etc.)

So far as any general rule can be given, it is advised to recompute $a_{1}$, $b_{1},$ etc., and $G$ \textit{once}, perhaps after the second corrections of $q_{1}$, $q_{2}$, $q_{3},$ unless the assumed values represent a fair approximation. Whether $L$ is also to be recomputed, depends on its magnitude, and on that of the correction of $q_{2},$ which remains to be made. In the later stages of the work, when the corrections are small, the terms containing $L$ may be neglected altogether.

The corrections of $q_{1}$, $q_{2}$, $q_{3}$ should be repeated until the equations
\[\alpha = 0\quad \beta = 0\quad \gamma = 0\]
\Pg{g2-134}{134}are nearly satisfied. Approximate values of $r_{1}$, $r_{2}$, $r_{3}$ may suffice for the following computations, which, however, must be made with the greatest exactness.

\SubsH{g2-5-rVII}{VII.\\[2pt]\textit{Test of the first hypothesis.}}

$\log r_{1}$, $\log r_{2}$, $\log r_{3}$ (approximate values from the preceding computations).
\[\begin{aligned} & N = A_{1}B_{1}r_{1}^{-3} + B_{2}r_{2}^{-3} + A_{3}B_{3}r_{3}^{-3}\\ & s_{1} = A_{1}r_{1} + A_{1}B_{1}r_{1}^{-2}\\ & s_{2} = r_{2} - B_{2}r_{2}^{-2}\\ & s_{3} = A_{3}r_{3} + A_{3}B_{3}r_{3}^{-2}\\ & s = \tfrac{1}{2} (s_{1} + s_{2} + s_{3})\\ & s - s_{1},\ s - s_{2},\ s - s_{3}. \end{aligned}\]
The value of $s - s_{2}$ may be very small, and its logarithm in consequence ill determined. This will do no harm if the computer is careful to use the same value---computed, of course, as carefully as possible---wherever the expression occurs in the following formulæ:
\[\begin{array}{@{}RLRL@{}}\textsc{r} & = \sqrt{\frac{(s - s_{1}) (s - s_{2}) (s - s_{3})}{s}}\quad & \tan \tfrac{1}{2} (v_{2} - v_{1}) & =\frac{\textsc{r}}{s - s_{3}} \\\noalign{\vskip 6pt} p & = \frac{2(s - s_{2})}{N} & \tan \tfrac{1}{2} (v_{3} - v_{2}) & = \frac{\textsc{r}}{s - s_{1}} \\\noalign{\vskip 6pt} & & \tan \tfrac{1}{2}(v_{3} - v_{1}) & = \frac{s - s_{2}}{\textsc{r}}\end{array}\]
For adjustment of values: $\tfrac{1}{2}(v_{3} - v_{1}) = \tfrac{1}{2}(v_{2} - v_{1}) + \tfrac{1}{2} (v_{3} - v_{2})$
\[\begin{aligned} & e \sin \tfrac{1}{2} (v_{3} + v_{1}) = \frac{\frac{p}{r_{1}} - \frac{p}{r_{3}}}{2 \sin \tfrac{1}{2} (v_{3} - v_{1})}\\ & e \cos \tfrac{1}{2} (v_{3} + v_{1}) = \frac{\frac{p}{r_{1}} + \frac{p}{r_{3}} - 2}{2 \cos \tfrac{1}{2} (v_{3} - v_{1})}\\ & \tan \tfrac{1}{2} (v_{3} + v_{1}) \qquad\qquad e^2 \end{aligned}\]
\begin{flalign*}&\text{For control:}&& e \cos v_{2} = \frac{p}{r_{2}} - 1 &&\end{flalign*}
\[\epsilon = \sqrt{\frac{1 - e}{1 + e}}\quad a = \frac{p}{1 - e^2}\]
\[\tan \tfrac{1}{2} E_{1} = \epsilon \tan \tfrac{1}{2}v_{1}\quad \tan \tfrac{1}{2} E_{2} = \epsilon \tan \tfrac{1}{2}v_{2}\quad \tan \tfrac{1}{2} E_{3} = \epsilon \tan \tfrac{1}{2}v_{3}\]
\[\begin{aligned} \tau_{1 \text{ calc.}} & = a^{\frac{3}{2}} (E_{3} - E_{2}) + ea^{\frac{3}{2}} \sin E_{2} - ea^{\frac{3}{2}} \sin E_{3}\\ \tau_{3 \text{ calc.}} & = a^{\frac{3}{2}} (E_{2} - E_{1}) + ea^{\frac{3}{2}} \sin E_{1} - ea^{\frac{3}{2}} \sin E_{2} \end{aligned}\]
\SubsH{g2-5-rVIII}{\Pg{g2-135}{135}VIII.\\[2pt]\textit{For the second hypothesis.}}

\noindent \[\begin{array}{@{}RLL@{}}\delta \tau_{1} & = .0057613k (\rho_{2} - \rho_{3}) & \text{(aberration-constant after Struve.)} \\\noalign{\vskip 6pt} \delta \tau_{3} & = .0057613k (\rho_{1} - \rho_{2}) & \log (.0057613k) = 5.99610 \\\noalign{\vskip 6pt} \Delta \log \tau_{1} & = \log \tau_{1} - \log (\tau_{1 \text{ calc.}} - \delta \tau_{1}) & \\\noalign{\vskip 6pt} \Delta \log \tau_{3} & = \log \tau_{3} - \log (\tau_{3 \text{ calc.}} - \delta \tau_{3}) & \\\noalign{\vskip 6pt} \Delta \log (\tau_{1} \tau_{3}) & = \Delta \log \tau_{1} + \Delta \log \tau_{3} & \\\noalign{\vskip 6pt} \Delta \log \frac{\tau_{1}}{\tau_{3}} & = \Delta \log \tau_{1} - \Delta \log \tau_{3} & \\\noalign{\vskip 6pt} \Delta \log A_{1} & = -A_{3} \Delta \log \frac{\tau_{1}}{\tau_{3}} & \\\noalign{\vskip 6pt} \Delta \log A_{3} & = -A_{1} \Delta \log \frac{\tau_{1}}{\tau_{3}} & \\\noalign{\vskip 6pt} \Delta \log B_{1} & = \Delta \log (\tau_{1} \tau_{3}) - \frac{\tau_{1}^2 + \tau_{3}^2}{12B_{1}} \Delta \log \frac{\tau_{1}}{\tau_{3}} & \\\noalign{\vskip 6pt} \Delta \log B_{2} & = \Delta \log (\tau_{1} \tau_{3}) + \frac{\tau_{1}^2 - \tau_{3}^2}{12B_{2}} \Delta \log \frac{\tau_{1}}{\tau_{3}} & \\\noalign{\vskip 6pt} \Delta \log B_{3} & = \Delta \log (\tau_{1} \tau_{3}) + \frac{\tau_{1}^2 + \tau_{3}^2}{12B_{3}} \Delta \log \frac{\tau_{1}}{\tau_{3}} & \end{array}\]

These corrections are to be added to the logarithms of $A_{1}$, $A_{3}$, $B_{1}$, $B_{2}$, $B_{3},$ in equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3},$ and the corrected equations used to correct the values of $q_{1}$, $q_{2}$, $q_{3}$ until the residuals $\alpha$, $\beta$, $\gamma$ vanish. The new values of $A_{1}$, $A_{3}$ must satisfy the relation $A_{1} + A_{3} = 1,$ and the corrections $\Delta \log A_{1}$, $\Delta \log A_{3}$ must be adjusted, if necessary, for this end.

\SubsH{g2-5-s15}{\textit{Third hypothesis.}}

A second correction of equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3}$ may be obtained in the same manner as the first, but this will rarely be necessary.

\SubsH{g2-5-rIX}{IX.\\[2pt]\textit{Determination of the ellipse.}}

It is supposed that the values of
\[\begin{array}{@{}LLL@{}}\alpha_{1}, \beta_{1}, \gamma_{1},\quad & \alpha_{2}, \beta_{2}, \gamma_{2},\quad & \alpha_{3}, \beta_{3}, \gamma_{3}, \\\noalign{\vskip 2pt} r_{1}, r_{2}, r_{3}, & R_{1}, R_{2}, R_{3}, & s_{1}, s_{2}, s_{3},\end{array}\]
have been computed by equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3}$ with the greatest exactness, so as to make the residuals $\alpha$, $\beta$, $\gamma$ vanish, and that the two formulæ for each of the quantities $s_{1}$, $s_{2}$, $s_{3}$ give sensibly the same value.\Pg{g2-136}{136}
\[\begin{array}{@{}RLRL@{}}\multicolumn{2}{L}{\text{Components of}\ \mathfrak{S}_{4}\quad} & \multicolumn{2}{L}{\text{Components of}\ \mathfrak{S}_{5}} \\\noalign{\vskip 6pt} \alpha_{4} & = \alpha_{3} - \alpha_{1} & \alpha_{5} & = \alpha_{4} - \frac{\alpha_{4}\alpha_{2} + \beta_{4}\beta_{2} + \gamma_{4}\gamma_{2}}{s_{2}^2} \alpha_{2} \\\noalign{\vskip 6pt} \beta_{4} & = \beta_{3} - \beta_{1} & \beta_{5} & = \beta_{4} - \frac{\alpha_{4}\alpha_{2} + \beta_{4}\beta_{2} + \gamma_{4}\gamma_{2}}{s_{2}^2} \beta_{2} \\\noalign{\vskip 6pt} \gamma_{4} & = \gamma_{3} - \gamma_{1} & \gamma_{5} & = \gamma_{4} - \frac{\alpha_{4}\alpha_{2} + \beta_{4}\beta_{2} + \gamma_{4}\gamma_{2}}{s_{2}^2} \gamma_{2} \\\noalign{\vskip 6pt} s_{4}^2 & = \alpha_{4}^2 + \beta_{4}^2 + \gamma_{4}^2 & s_{5}^2 & = \alpha_{5}^2 + \beta_{5}^2 + \gamma_{5}^2 \\\noalign{\vskip 6pt} s & = \tfrac{1}{2} (s_{1} + s_{2} + s_{3})\quad & S & = \tfrac{1}{2} (s_{1} + s_{4} + s_{3})\end{array}\]
For control only:
\[s - s_{2} = \frac{S (S - s_{1}) (S - s_{4}) (S - s_{3})}{s (s - s_{1}) (s - s_{3})}\]
\[\begin{array}{@{}RLRL@{}}\textsc{r}^2 & = \frac{S (S - s_{1}) (S - s_{4}) (S - s_{3})}{s_{2}^2}\quad & \tan \tfrac{1}{2} (v_{2} - v_{1}) & = \frac{\textsc{r}}{s - s_{3}} \\\noalign{\vskip 6pt} N & = A_{1}R_{1} + R_{2} + A_{3}R_{3} & \tan \tfrac{1}{2} (v_{3} - v_{2}) & = \frac{\textsc{r}}{s - s_{1}} \\\noalign{\vskip 6pt} p & = \frac{2\textsc{r}^2s}{N(s - s_{1}) (s - s_{3})} & \tan \tfrac{1}{2} (v_{3} - v_{1}) & = \frac{\textsc{r}s}{(s - s_{1}) (s - s_{3})}\end{array}\]
The computer should be careful to use the corrected values of $A_{1}$, $A_{3}.$ (See VIII.) Trifling errors in the angles should be distributed.
\[\begin{aligned} & e \sin \tfrac{1}{2} (v_{3} + v_{1}) = \frac{\frac{p}{r_{1}} - \frac{p}{r_{3}}}{2 \sin \tfrac{1}{2} (v_{3} - v_{1})}\\ & e \cos \tfrac{1}{2} (v_{3} + v_{1}) = \frac{\frac{p}{r_{1}} + \frac{p}{r_{3}} - 2}{2 \cos \tfrac{1}{2} (v_{3} - v_{1})}\\ & \tan \tfrac{1}{2} (v_{3} + v_{1}) \qquad\qquad e^2 \end{aligned}\]
\begin{flalign*}&\text{For control:}&& e \cos v_{2} = \frac{p}{r_{2}} - 1 &&\end{flalign*}
\[\epsilon = \sqrt{\frac{1 - e}{1 + e}}\quad a = \frac{p}{1 - e^2}\quad b = \sqrt{(ap)}\]
\[\begin{array}{@{}RL@{}}\multicolumn{2}{L}{\text{Direction-cosines of semi-major axis.}} \\\noalign{\vskip 6pt} l & = - \frac{\cos v_{2}}{s_{2}} \alpha_{2} - \frac{\sin v_{2}}{s_{5}}\alpha_{5} \\\noalign{\vskip 6pt} m & = - \frac{\cos v_{2}}{s_{2}} \beta_{2} - \frac{\sin v_{2}}{s_{5}}\beta_{5} \\\noalign{\vskip 6pt} n & = - \frac{\cos v_{2}}{s_{2}} \gamma_{2} - \frac{\sin v_{2}}{s_{5}}\gamma_{5}\end{array}\]
\PgD{g2-137}{137}\[\begin{array}{@{}RL@{}}\multicolumn{2}{L}{\text{Direction-cosines of semi-minor axis.}} \\\noalign{\vskip 6pt} \lambda & = - \frac{\sin v_{2}}{s_{2}}\alpha_{2} + \frac{\cos v_{2}}{s_{5}}\alpha_{5} \\\noalign{\vskip 6pt} \mu & = - \frac{\sin v_{2}}{s_{2}}\beta_{2} + \frac{\cos v_{2}}{s_{5}}\beta_{5} \\\noalign{\vskip 6pt} \nu & = - \frac{\sin v_{2}}{s_{2}}\gamma_{2} + \frac{\cos v_{2}}{s_{5}}\gamma_{5}\end{array}\]
\[\begin{array}{@{}LLL@{}}\multicolumn{3}{L}{\text{Components of the semi-axes.}} \\\noalign{\vskip 2pt} a_{x} = al\quad & a_{y} = am\quad & a_{z} = an \\\noalign{\vskip 2pt} b_{x} = b\lambda & b_{y} = b\mu & b_{z} = b\nu\end{array}\]

\SubsH{g2-5-rX}{X.\\[2pt]\textit{Time of perihelion passage.}}

\noindent \[\begin{array}{@{}CL@{}} & \text{Corrections for aberration.} \\\noalign{\vskip 6pt} \tan \tfrac{1}{2}E_{1} = \epsilon \tan \tfrac{1}{2}v_{1}\quad & \delta t_{1} = -.0057613\rho_{1} \\\noalign{\vskip 6pt} \tan \tfrac{1}{2}E_{2} = \epsilon \tan \tfrac{1}{2}v_{2}\quad & \delta t_{2} = -.0057613\rho_{2} \\\noalign{\vskip 6pt} \tan \tfrac{1}{2}E_{3} = \epsilon \tan \tfrac{1}{2}v_{3}\quad & \delta t_{3} = -.0057613\rho_{3} \\\noalign{\vskip 6pt} \multicolumn{2}{C}{\log .0057613 = 7.76052} \\\noalign{\vskip 6pt} \multicolumn{2}{C}{t_{1} + \delta t_{1} - T = k^{-1}a^{\frac{3}{2}} (E_{1} - e \sin E_{1})} \\\noalign{\vskip 6pt} \multicolumn{2}{C}{t_{2} + \delta t_{2} - T = k^{-1}a^{\frac{3}{2}} (E_{2} - e \sin E_{2})} \\\noalign{\vskip 6pt} \multicolumn{2}{C}{t_{3} + \delta t_{3} - T = k^{-1}a^{\frac{3}{2}} (E_{3} - e \sin E_{3})}\end{array}\]

The threefold determination of $T$ affords a control of the exactness of the solution of the problem. If the discrepancies in the values of $T$ are such as to require another correction of the formulæ (a third hypothesis), this may be based on the equations
\[\Delta \log \tau_{1} = M \frac{T_{(3)} - T_{(2)}}{t_{3} - t_{2}}\quad \Delta \log \tau_{3} = M \frac{T_{(2)} - T_{(1)}}{t_{2} - t_{1}}\]
where $T_{(1)}$, $T_{(2)}$, $T_{(3)}$ denote respectively the values obtained from the first, second, and third observations, and $M$ the modulus of common logarithms.

\SubsH{g2-5-rXI}{XI.\\[2pt]\textit{For an ephemeris}.}

\noindent \[\begin{array}{@{}L@{}}\frac{k}{a^{\frac{3}{2}}} (t - T) = E - e \sin E \\\noalign{\vskip 6pt} \text{Heliocentric coordinates. (Components of}\ \mathfrak{R}.) \\\noalign{\vskip 6pt} x = -ea_{x} + a_{x} \cos E + b_{x} \sin E \\\noalign{\vskip 6pt} y = -ea_{y} + a_{y} \cos E + b_{y} \sin E \\\noalign{\vskip 6pt} z = -ea_{z} + a_{z} \cos E + b_{z} \sin E\end{array}\]

These equations are completely controlled by the agreement of the computed and observed positions and the following relations between the constants:
\[a_{x}b_{x} + a_{y}b_{y} + a_{z}b_{z} = 0\quad a_{x}^2 + a_{y}^2 + a_{z}^2 = a^2\quad b_{x}^2 + b_{y}^2 + b_{z}^2 = (1 - e^2) a^2\]
\SubsH{g2-5-rXII}{\Pg{g2-138}{138}XII.}

When an approximate orbit is known in advance, we may use it to improve our fundamental equation. The following appears to be the most simple method:

Find the excentric anomalies $E_{1}$, $E_{2}$, $E_{3},$ and the heliocentric distances $r_{1}$, $r_{2}$, $r_{3},$ which belong in the approximate orbit to the times of observation corrected for aberration.

Calculate $B_{1}$, $B_{3},$ as in § \Go{g2-5-rI}{I}, using these corrected times.

Determine $A_{1}$, $A_{3}$ by the equation
\[\frac{A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) }{\sin (E_{3} - E_{2}) - e \sin E_{3} + e \sin E_{2}} = \frac{A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) }{\sin (E_{2} - E_{1}) - e \sin E_{2} + e \sin E_{1}}\]
in connection with the relation $A_{1} + A_{3} = 1.$

Determine $B_{2}$ so as to make
\[\frac{A_{1} \frac{B_{1}}{r_{1}^3} + \frac{B_{2}}{r_{2}^3} + A_{3} \frac{B_{3}}{r_{3}^3}}{4 \sin \tfrac{1}{2} (E_{2} - E_{1}) \sin \tfrac{1}{2} (E_{3} - E_{2}) \sin \tfrac{1}{2} (E_{3} - E_{1})}\]
equal to either member of the last equation.

It is not necessary that the times for which $E_{1}$, $E_{2}$, $E_{3}$, $r_{1}$, $r_{2}$, $r_{3},$ are calculated should precisely agree with the times of observation corrected for aberration. Let the former be represented by $t_{1}'$, $t_{2}'$, $t_{3}',$ and the latter by $t_{1}''$, $t_{2}''$, $t_{3}''$; and let
\[\begin{aligned} \Delta \log \tau_{1} & = \log (t_{3}'' - t_{2}'') - \log (t_{3}' - t_{2}'),\\ \Delta \log \tau_{3} & = \log (t_{2}'' - t_{1}'') - \log (t_{2}' - t_{1}'). \end{aligned}\]
We may find $B_{1}$, $B_{3}$, $A_{1}$, $A_{3}$, $B_{2},$ as above, using $t_{1}'$, $t_{2}'$, $t_{3}',$ and then use $\Delta \log \tau_{1}$, $\Delta \log \tau_{3}$ to correct their values, as in § \Go{g2-5-rVIII}{VIII}.

\SecH{g2-5-s20}{Numerical Example.}

To illustrate the numerical computations we have chosen the following example, both on account of the large heliocentric motion, and because Gauss and Oppolzer have treated the same data by their different methods.

The data are taken from the \textit{Theoria Motus}, §~159, viz.,

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
\hline
Times, 1805, September & $5.51336$ & $139.42711$ & $265.39813$ \\
Longitudes of Ceres & $95^\circ\ 32'\ 18''\!.56$ & $99^\circ\ 49'\ \phantom{0}5''\!.87$ & $118^\circ\ \phantom{0}5'\ 28''\!.85$ \\
Latitudes of Ceres & $-0^\circ\ 59'\ 34''\!.06$ & $+7^\circ\ 16'\ 36''\!.80$ & $+7^\circ\ 38'\ 49''\!.39$ \\
Longitudes of the Earth & $342^\circ\ 54'\ 56''\!.00$ & $117^\circ\ 12'\ 43''\!.25$ & $241^\circ\ 58'\ 50''\!.71$ \\
Logs of the Sun's distance & $0.0031514$ & $9.9929861$ & $0.0056974$ \\
\hline
\end{tabular}}

The positions of Ceres have been freed from the effects of parallax and aberration.

\SubH{\Pg{g2-139}{139}I.}

From the given times we obtain the following values:

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|d{3.7}|d{1.7}}
\hline
 & \multicolumn{1}{c|}{Numbers.} & \multicolumn{1}{c}{Logarithms.} \\
\hline
 $t_2-t_1$ & 133.91375 & 2.1268252 \\
$t_3-t_2$ & 125.97102 & 2.1002706 \\
$t_3-t_1$ & 259.88477 & 2.4147809 \\
$A_1$ & .4847187 & 9.6854897 \\
$A_3$ & .5152812 & 9.7120443 \\
$\tau_1$ &  & .3358520 \\
$\tau_3$ &  & .3624066 \\
$B_1$ &  & 9.6692113 \\
$B_2$ &  & .3183722 \\
$B_3$ &  & 9.5623916 \\
\hline
\end{tabular}}

\noindent Control:
\[\begin{aligned} A_{1}B_{1} + B_{2} & + A_{3}B_{3} & = 2.4959086\\ & \tfrac{1}{2}\tau_{1} \tau_{3} & = 2.4959081 \end{aligned}\]

\SubH{II.}

From the given positions we get:

\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{c|c|c||c|c|c||c|c|c}
\hline
 $\log X_1$ & $9.9835515$ & $+$ & $\log X_2$ & $9.6531725$ & $-$ & $\log X_3$ & $9.6775810$ & $-$ \\
$\log Y_1$ & $9.4711748$ & $-$ & $\log Y_2$ & $9.9420444$ & $+$ & $\log Y_3$ & $9.9515547$ & $-$ \\
$Z_1$ & $0$ &  & $Z_2$ & $0$ &  & $Z_3$ & $0$ & \\
$\log\xi_1$ & $8.9845270$ & $-$ & $\log\xi_2$ & $9.2282738$ & $-$ & $\log\xi_3$ & $9.6690294$ & $-$ \\
$\log\eta_1$ & $9.9979027$ & $+$ & $\log\eta_2$ & $9.9900800$ & $+$ & $\log\eta_3$ & $9.9416855$ & $+$ \\
$\log\zeta_1$ & $8.2387150$ & $-$ & $\log\zeta_2$ & $9.1026549$ & $+$ & $\log\zeta_3$ & $9.1240813$ & $+$ \\
$\mathfrak{E}_1\,.\,\mathfrak{F}_1$ & $\phantom{0}.3874081$ & $-$ & $\mathfrak{E}_2\,.\,\mathfrak{F}_2$ & $\phantom{0}.9314223$ & $+$ & $\mathfrak{E}_3\,.\,\mathfrak{F}_3$ & $\phantom{0}.5599304$ & $-$ \\
$p_1{}^2$ & $\phantom{0}.8645336$ & $+$ & $p_2{}^2$ & $\phantom{0}.1006681$ & $+$ & $p_3{}^2$ & $\phantom{0}.7130624$ & $+$ \\
\hline
\end{tabular}}

\SubH{III.}

The preceding computations furnish the numerical values for the equations $\text{III}_{1}$, $\text{III}'$, $\text{III}_{2}$, $\text{III}''$, $\text{III}_{3}$, $\text{III}''',$ which follow. Brackets indicate that logarithms have been substituted for numbers.

We have now to assume some values for the heliocentric distances $r_{1}$, $r_{2}$, $r_{3}.$ A mean proportional between the mean distances of Mars and Jupiter from the Sun suggests itself as a reasonable assumption. In order, however, to test the convergence of the computations, when the assumptions are not happy, we will make the much less probable assumption (actually much farther from the truth) that the heliocentric distances are an arithmetical mean between the distances of Mars and Jupiter. This gives .526 for the logarithm of each of the distances $r_{1}$, $r_{2}$, $r_{3}.$ From these assumed values we compute the first column of numbers in the three following tables:\Pg{g2-140}{140}
\[\begin{array}{@{}LL@{}}\begin{array}{@{}RL@{}}q_{1} & = \rho_{1} - .3874081 \\\noalign{\vskip 2pt} r_{1}^2 & = q_{1}^2 + .8645336 \\\noalign{\vskip 2pt} R_{1} & = [9.6692113] r_{1}^{-3}\end{array} & \left.\begin{array}{@{}RL@{}}\alpha_{1} & = -[8.6700167] (q_{1} - 9.5901555)(1 + R_{1}) \\\noalign{\vskip 2pt} \beta_{1} & = \phantom{-}[9.6833924] (q_{1} + \phantom{0}.0900552)(1 + R_{1}) \\\noalign{\vskip 2pt} \gamma_{1} & = -[7.9242047] (q_{1} + \phantom{0}.3874081)(1 + R_{1})\end{array}\right\} \text{III}_{1} \\\noalign{\vskip 6pt} P' = \frac{[.47712]R_{1}q_{1}}{(1 + R_{1})r_{1}^2} & \left.\begin{array}{@{}RL@{}}\alpha ' & = -.046775 - [8.67002] R_{1} - P' \alpha_{1} \\\noalign{\vskip 2pt} \beta ' & = \phantom{-}.482383 + [9.68339]R_{1} - P' \beta_{1} \\\noalign{\vskip 2pt} \gamma ' & = -.008399 - [7.92420] R_{1} - P' \gamma_{1}\end{array}\right\} \text{III}'\end{array}\]

\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|c|d{1.6}|d{1.6}|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_1$ &  &  & -.66731 & -.04558 & -.0010434 & +.0000006 \\
$q_1$ & $+$ & 3.22606 & 2.55875 & 2.51317 & 2.5142134 & 2.5142140 \\
$\log r_1$ & $+$ & .52600 & .434960 & .4280791 & .4282376 & .4282377 \\
$\log R_1$ & $+$ & 8.09121 & 8.364331 & 8.3849740 & 8.3844985 & \\
$\log(1+R_1)$ & $+$ & .00533 & .009934 & .0104122 & .0104010 & \\
$\log P'$ & $+$ & 8.01967 & 8.369626 & 8.3957468 & 8.3951457 & \\
$\alpha_1$ & $+$ & .30136 & .336506 & .3390605 & .3390018 & \\
$\beta_1$ & $+$ & 1.61938 & 1.307304 & 1.286223 & 1.2867056 & \\
$\gamma_1$ & $-$ & .03072 & .025316 & .0249518 & .0249601 & \\
$\alpha'$ & $-$ & .050505 &  & .0563438 &  & \\
$\beta'$ & $+$ & .47139 &  & .4620942 &  & \\
$\gamma'$ & $-$ & .00818 &  & .0079821 &  & \\
\hline
\end{tabular}}

\noindent \[\begin{array}{@{}LL@{}}\begin{array}{@{}RL@{}}q_{2} & = \rho_{2} + .9314223 \\\noalign{\vskip 2pt} r_{2}^2 & = q_{2}^2 + .1006681 \\\noalign{\vskip 2pt} R_{2} & = [0.3183722] r_{2}^{-3}\end{array} & \left.\begin{array}{@{}RL@{}}\alpha_{2} & = +[9.2282738] (q_{2} + 1.7286820)(1 - R_{2}) \\\noalign{\vskip 2pt} \beta_{2} & = -[9.9900800] (q_{2} - \phantom{0}.0361309)(1 - R_{2}) \\\noalign{\vskip 2pt} \gamma_{2} & = -[9.1026549] (q_{2} - \phantom{0}.9314223)(1 - R_{2})\end{array}\right\} \text{III}_{2} \\\noalign{\vskip 6pt} P'' = \frac{[.47712]R_{2}q_{2}}{(1 - R_{2})r_{2}^2} & \left.\begin{array}{@{}RL@{}}\alpha '' & = \phantom{-}.169151 - [9.22827] R_{2} + P'' \alpha_{2} \\\noalign{\vskip 2pt} \beta '' & = -.977417 + [9.99008]R_{2} + P'' \beta_{2} \\\noalign{\vskip 2pt} \gamma '' & = -.126664 + [9.10265] R_{2} + P'' \gamma_{2}\end{array}\right\} \text{III}''\end{array}\]

\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|c|d{1.6}|d{1.6}|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_2$ &  &  & -.77826 & +.005042 & +.0013222 & +.0000021 \\
$q_2$ & $+$ & 3.34235 & 2.56409 & 2.569132 & 2.5704542 & 2.5704563 \\
$\log r_2$ & $+$ & .52600 & .412233 & .4130733 & .4132934 & .4132937 \\
$\log R_2$ & $+$ & 8.74037 & 9.081673 & 9.0791524 & 9.0784920 & \\
$\log(1-R_2)$ & $+$ & 9.97543 & 9.944142 & 9.9444866 & 9.9445766 & \\
$\log P''$ & $+$ & 8.71411 & 9.199120 & 9.1954270 & 9.1944598 & \\
$\alpha_2$ & $+$ & .81059 & .638489 & .6397466 & .6400760 & \\
$\beta_2$ & $-$ & 3.05379 & 2.172660 & 2.1787230 & 2.1803116 & \\
$\gamma_2$ & $-$ & .28858 & .181843 & .1825486 & .1827338 & \\
$\alpha''$ & $+$ & .20182 &  & .2491854 &  & \\
$\beta''$ & $-$ & 1.08177 &  & 1.2018221 &  & \\
$\gamma''$ & $-$ & .13464 &  & .1400944 &  & \\
\hline
\end{tabular}}

\noindent \[\begin{array}{@{}LL@{}}\begin{array}{@{}RL@{}}q_{3} & = \rho_{3} - .5599304 \\\noalign{\vskip 2pt} r_{3}^2 & = q_{3}^2 + .7130624 \\\noalign{\vskip 2pt} R_{3} & = [9.5623916] r_{3}^{-3}\end{array} & \left.\begin{array}{@{}RL@{}}\alpha_{3} & = -[9.3810737] (q_{3} + 1.5798163)(1 + R_{3}) \\\noalign{\vskip 2pt} \beta_{3} & = \phantom{-}[9.6537308] (q_{3} - \phantom{0}.4630521)(1 + R_{3}) \\\noalign{\vskip 2pt} \gamma_{3} & = \phantom{-}[8.8361256] (q_{3} + \phantom{0}.5599304)(1 + R_{3})\end{array}\right\} \text{III}_{3} \\\noalign{\vskip 6pt} P''' = \frac{[.47712]R_{3}q_{3}}{(1 + R_{3})r_{3}^2} & \left.\begin{array}{@{}RL@{}}\alpha ''' & = -.240477 - [9.38107] R_{3} - P''' \alpha_{3} \\\noalign{\vskip 2pt} \beta ''' & = +.450537 + [9.65373]R_{3} - P''' \beta_{3} \\\noalign{\vskip 2pt} \gamma ''' & = +.068569 + [8.83613] R_{3} - P''' \gamma_{3}\end{array}\right\} \text{III}'''\end{array}\]

\PgD{g2-141}{141}\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|c|d{1.6}|d{1.6}|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_3$ &  &  & -.80780 & -.04055 & +.0025316 & +.0000031 \\
$q_3$ & $+$ & 3.24945 & 2.44165 & 2.40110 & 2.4036316 & 2.4036347 \\
$\log r_3$ & $+$ & 0.52600 & .412217 & .4057319 & .4061394 & .4061399 \\
$\log R_3$ & $+$ & 7.98439 & 8.325742 & 8.3451948 & 8.3439733 & \\
$\log(1+R_3)$ & $+$ & .00417 & .009099 & .0095108 & .0094843 & \\
$\log P'''$ & $+$ & 7.91715 & 8.357016 & 8.3817516 & 8.3801993 & \\
$\alpha_3$ & $-$ & 1.17253 & .987590 & .9785152 & .9790776 & \\
$\beta_3$ & $+$ & 1.26749 & .910305 & .8924956 & .8936069 & \\
$\gamma_3$ & $+$ & .26373 & .210171 & .2075292 & .2076940 & \\
$\alpha'''$ & $-$ & .22847 &  & .2222335 &  & \\
$\beta'''$ & $+$ & .44441 &  & .4390163 &  & \\
$\gamma'''$ & $+$ & .06690 &  & .0650888 &  & \\
\hline
\end{tabular}}

\SubH{IV.}

The values of $\alpha '$, $\beta ',$ etc., furnish the basis for the computation of the following quantities:
\[\begin{array}{@{}LLL@{}}a_{1} = -.01254\quad & a_{2} = -.03517\quad & a_{3} = -.07232 \\\noalign{\vskip 2pt} b_{1} = + .01726 & b_{2} = -.00525 & b_{3} = -.00845 \\\noalign{\vskip 2pt} c_{1} = -.15746 & c_{2} = -.08526 & c_{3} = -.04050\end{array}\]
For $G$ we get three values sensibly identical. Adopting the mean, we set
\[G = .01006.\]
We also get
\[H = -.00998,\quad L = .02322.\footnotemark\footnotetext{It would have been better to omit altogether the calculation of $H$ and $L,$ if the small value of the latter could have been foreseen. In fact, it will be found that the terms containing $L$ hardly improve the convergence, being smaller than quantities which have been neglected. Nevertheless, the use of these terms in this example will illustrate a process which in other cases may be beneficial.}\]

\SubH{V.}

Taking the values of $\alpha_{1}$, $\alpha_{2},$ etc., from the columns under $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3},$ we form the residuals
\[\alpha = -.06058,\quad \beta = -.16692,\quad \gamma = -.05557.\]
From these, with the numbers last computed, we get
\[C_{1} = -.65888,\quad C_{2} = -.76983,\quad C_{3} = -.79939,\]
which might be used as corrections for our values of $q_{1}$, $q_{2}$, $q_{3}.$ To get more accurate values for these corrections we set
\[\Delta q_{2} = C_{2} - \tfrac{6}{10} L (\Delta q_{2})^2,\quad\text{or}\quad \Delta q_{2} = -.76983 - .01393 (\Delta q_{2})^2,\]
which gives
\[\Delta q_{2} = -.77826.\]

The quadratic term diminishes the value of $\Delta q_{2}$ by .00843. Subtracting the same quantity from $C_{1}$ and $C_{2}$ we get
\[\Delta q_{1} = -.66731,\quad \Delta q_{3} = -.80780.\]
\SubH{\Pg{g2-142}{142}VI.}

Applying these corrections to the values of $q_{1}$, $q_{2}$, $q_{3}$ we compute the second numerical columns under equations $\text{III}_{1}$, $\text{III}_{2},$ and $\text{III}_{3}.$ We do not go on to the computations by equations $\text{III}',$ etc., but content ourselves with the old values of $a_{1}$, $b_{1},$ etc., $G,$ and $L,$ which with the new residuals
\[\alpha = -.012595,\quad \beta = .044949,\quad \gamma = .003012,\]
give
\[C_{1} = -.04567,\quad C_{2} = .004952,\quad C_{3} = -.04064.\]
\[\Delta q_{2} = C_{2} - L(Dq_{2} + \tfrac{1}{2} C_{2}) \Delta q_{2} = .004952 - .02322 (-.77826 + .00247) \Delta q_{2}.\]

This gives
\[\Delta q_{2} = .005042.\]

As the term containing $L$ has increased the value of $\Delta q_{2}$ by .00009, we add this quantity to $C_{1}$ and $C_{3},$ and get
\[\Delta q_{1} = -.04558,\quad \Delta q_{3} = -.04055.\]

With these corrections we compute the third numerical columns under equations $\text{III}_{1},$ etc. This time we recompute the quantities $\alpha ',$ etc., with which we repeat the principal computations of IV, and get the new values
\[\begin{array}{@{}LLL@{}}a_{1} = -.0167215 & a_{2} = -.0335815 & a_{3} = -.0743299 \\\noalign{\vskip 2pt} b_{1} = + .0149145 & b_{2} = -.0054413 & b_{3} = -.0098825 \\\noalign{\vskip 2pt} c_{1} = -.1576886 & c_{2} = -.0779570 & c_{3} = -.0474318 \\\noalign{\vskip 2pt} & G = .0090929. & \end{array}\]

The quantities $H$ and $L$ we neglect as of no consequence at this stage of the approximation.

With these values the new residuals
\[\alpha = + .0002919,\quad \beta = -.0000044,\quad \gamma = + .0000288,\]
give
\[\begin{array}{@{}L@{}}\Delta q_{1} = C_{1} = +.0010434,\quad \Delta q_{2} = C_{2} = +.0013222, \\\noalign{\vskip 5pt} \Delta q_{3} = C_{3} = +.0025316.\end{array}\]
These corrections furnish the basis for the fourth columns of numbers under equations $\text{III}_{1},$ etc., which give the residuals
\[\alpha = +.0000002,\quad \beta = +.0000009,\quad \gamma = + .0000001,\]
and the new corrections
\[\Delta q_{1} = + .0000006,\quad \Delta q_{2} = + .0000021,\quad \Delta q_{3} = + .0000031.\]

The corrected values of $q_{1}$, $q_{2}$, $q_{3}$ give
\[\log r_{1} = 0.4282377,\quad \log r_{2} = 0.4132937,\quad \log r_{3} = 0.4061399.\]

We have carried the approximation farther than is necessary for the following \textit{correction of the formula}, in order to see exactly where the uncorrected formula would lead us, and for the control afforded by the fourth residuals.

\SubH{\Pg{g2-143}{143}VII.}

The computations for the test of the uncorrected formula (the first hypothesis) are as follows:

\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}[t]{r|c|r|d{1.7}}
\hline
 &  & \multicolumn{1}{c|}{Number or arc.} & \multicolumn{1}{c}{Logarithm.} \\
\hline
 $r_1$ &  &  & 0.4282377 \\
$r_2$ &  &  & 0.4132937 \\
$r_3$ &  &  & 0.4061399 \\
$A_1B_1r_1{}^{-3}$ & $+$ & $.01174865$ & 8.0699879 \\
$B_2r_2{}^{-3}$ & $+$ & $.11980944$ & 9.0784911 \\
$A_3B_3r_3{}^{-3}$ & $+$ & $.01137670$ & 8.0560162 \\
$N$ & $+$ & $.14293479$ & 9.1551380 \\
$s_1$ & $+$ & $1.3308476\phantom{0}$ & 0.1241283 \\
$s_2$ & $+$ & $2.2796616\phantom{0}$ & 0.3578704 \\
$s_3$ & $+$ & $1.3417404\phantom{0}$ & 0.1276685 \\
$s$ & $+$ & $2.4761248\phantom{0}$ & 0.3937725 \\
$s-s_1$ & $+$ & $1.1452772\phantom{0}$ & 0.0589106 \\
$s-s_2$ & $+$ & $0.1964632\phantom{0}$ & 9.2932812 \\
$s-s_3$ & $+$ & $1.1343844\phantom{0}$ & 0.0547602 \\
$\textsc{r}$ & $+$ &  & 9.5065898 \\
$p$ & $+$ &  & 0.4391732 \\
$\tan\tfrac12(v_2-v_1)$ & $+$ & $15^\circ\ 48'\ 10''\!.82$ & 9.4518296 \\
$\tan\tfrac12(v_3-v_2)$ & $+$ & $15^\circ\ 39'\ 36''\!.38$ & 9.4476792 \\
$\tan\tfrac12(v_3-v_1)$ & $+$ & $31^\circ\ 27'\ 47''\!.20$ & 9.7866915 \\
\hline
\end{tabular}\hskip 6mm\begin{tabular}[t]{r|c|r|d{1.7}}
\hline
 &  & \multicolumn{1}{c|}{Number or arc.} & \multicolumn{1}{c}{Logarithm.} \\
\hline
$e\sin\tfrac12(v_3+v_1)$ & $-$ &  & 8.7099387 \\
$e\cos\tfrac12(v_3+v_1)$ & $+$ &  & 8.7872701 \\
$\tan\tfrac12(v_3+v_1)$ & $-$ & $-39^\circ\ 55'\ 32''\!.31$ & 9.9226686 \\
$e$ & $+$ &  & 8.9025438 \\
$\epsilon$ & $+$ &  & 9.9652259 \\
$a$ & $+$ &  & 0.4419546 \\
$\tan\tfrac12 v_1$ & $-$ & $-35^\circ\ 41'\ 39''\!.75$ & 9.8563809 \\
$\tan\tfrac12 v_2$ & $-$ & $-19^\circ\ 53'\ 28''\!.93$ & 9.5584981 \\
$\tan\tfrac12 v_3$ & $-$ & $-\phantom{0}4^\circ\ 13'\ 52''\!.55$ & 8.8691380 \\
$\tan\tfrac12 E_1$ & $-$ & $-33^\circ\ 33'\ \phantom{0}0''\!.17$ & 9.8216068 \\
$\tan\tfrac12 E_2$ & $-$ & $-18^\circ\ 28'\ \phantom{0}6''\!.35$ & 9.5237240 \\
$\tan\tfrac12 E_3$ & $-$ & $-\phantom{0}3^\circ\ 54'\ 24''\!.21$ & 8.8343639 \\
$\sin E_1$ & $-$ & $-67^\circ\ \phantom{0}6'\ \phantom{0}0''\!.34$ & 9.9643473 \\
$\sin E_2$ & $-$ & $-36^\circ\ 56'\ 12''\!.70$ & 9.7788272 \\
$\sin E_3$ & $-$ & $-\phantom{0}7^\circ\ 48'\ 48''\!.42$ & 9.1333734 \\
$ea^{\frac32}\sin E_1$ & $-$ & $.3387061$ & 9.5298230 \\
$ea^{\frac32}\sin E_2$ & $-$ & $.2209545$ & 9.3443029 \\
$ea^{\frac32}\sin E_3$ & $-$ & $.0499861$ & 8.6988491 \\
$a^{\frac32}(E_2-E_1)$ & $+$ & $2.4226307$ & 0.3842872 \\
$a^{\frac32}(E_3-E_2)$ & $+$ & $2.3391145$ & 0.3690515 \\
$\tau_{3\text{ calc.}}$ & $+$ & $2.3048791$ & 0.3626482 \\
$\tau_{1\text{ calc.}}$ & $+$ & $2.1681461$ & 0.3360885 \\
\hline
\end{tabular}}

\SubH{\Pg{g2-144}{144}VIII.}

The logarithms of the calculated values of the intervals of time exceed those of the given values by .0002416 for the first interval ($\tau_{3}$) and .0002365 for the second ($\tau_{1}$). Therefore, since the corrections for aberration have been incorporated in the data, we set for the correction of the formula (for the second hypothesis)
\[\Delta \log \tau_{1} = -.0002365\quad \Delta \log \tau_{3} = -.0002416\]
This gives
\[\begin{array}{@{}L@{\qquad}L@{\qquad}L@{}}\Delta \log A_{1} = .0000026 & \Delta \log A_{3} = -.0000025 & \\\noalign{\vskip 5pt} \Delta \log B_{1} = -.0004872 & \Delta \log B_{2} = -.0004782 & \Delta \log B_{3} = -.0004665\end{array}\]
 The new values of the logarithms of $A_{1}$, $A_{3}$ are
\[\log A_{1} = 9.6854923\quad \log A_{3} = 9.7120418\]

Applying these corrections to equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3},$\footnote{The corrections may be made without rewriting the equations.} we get the following:
\[\left.\begin{array}{@{}LL@{}}r_{1}^2 & = q_{1}^2 + .8645336 \\\noalign{\vskip 2pt} & \quad \alpha_{1} = - [8.6700193] (q_{1} - 9.5901555)(1 + R_{1}) \\\noalign{\vskip 2pt} R_{1} & = [9.6687241] r_{1}^{-3} \\\noalign{\vskip 2pt} & \quad \beta_{1} = +[9.6833950] (q_{1} + .0900552)(1 + R_{1}) \\\noalign{\vskip 2pt} & \quad \gamma_{1} = - [7.9242073] (q_{1} + .3874081)(1 + R_{1})\end{array}\right\} \text{III}_{1} \text{ corrected.}\]

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|c|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_1$ &  &  & +.0002887 & -.0000217 \\
$q_1$ & $+$ & 2.5142140 & 2.5145027 & 2.5144810 \\
$\log r_1$ & $+$ & .4282377 & .4282816 & .4282782 \\
$\log R_1$ & $+$ & 8.3838110 & 8.3838793 & 8.3838894 \\
$\log(1+R_1)$ & $+$ & .0103847 & .0103863 & .0103865 \\
$\alpha_1$ & $+$ & .3389910 & .3389784 & .3389796 \\
$\beta_1$ & $+$ & 1.2866654 & 1.2868124 & 1.2868024 \\
$\gamma_1$ & $-$ & .0249593 & .0249619 & .0249617 \\
$\log s_1$ & $+$ &  &  & .1241571 \\
\hline
\end{tabular}}

\noindent \[\left.\begin{array}{@{}LL@{}}r_{2}^2 & = q_{2}^2 + .1006681 \\\noalign{\vskip 2pt} & \quad \alpha_{2} = + [9.2282738] (q_{2} + 1.7286820) (1 - R_{2}) \\\noalign{\vskip 2pt} R_{2} & = [0.3178940] r_{2}^{-3} \\\noalign{\vskip 2pt} & \quad \beta_{2} = - [9.9900800] (q_{2} - .0361309) (1 - R_{2}) \\\noalign{\vskip 2pt} & \quad \gamma_{2} = - [9.1026549] (q_{2} - .9314223) (1 - R_{2})\end{array}\right\} \text{III}_{2} \text{ corrected.}\]

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|c|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_2$ &  &  & -.0000955 & +.0000187 \\
$q_2$ & $+$ & 2.5704563 & 2.5703608 & 2.5703795 \\
$\log r_2$ & $+$ & 0.4132937 & .4132778 & .4132809 \\
$\log R_2$ & $+$ & 9.0780129 & 9.0780605 & 9.0780513 \\
$\log(1-R_2)$ & $+$ & 9.9446418 & 9.9446353 & 9.9446365 \\
$\alpha_2$ & $+$ & .6401725 & .6401487 & .6401532 \\
$\beta_2$ & $-$ & 2.1806412 & 2.1805261 & 2.1805482 \\
$\gamma_2$ & $-$ & .1827615 & .1827481 & .1827507 \\
$\log s_2$ & $+$ &  &  & .3579174 \\
\hline
\end{tabular}}

\PgD{g2-145}{145}
\[\left.\begin{array}{@{}LL@{}}r_{3}^2 & = q_{3}^2 + .7130624 \\\noalign{\vskip 2pt} & \quad \alpha_{3} = - [9.3810712] (q_{3} + 1.5798163) (1 + R_{3}) \\\noalign{\vskip 2pt} R_{3} & = [9.5619251] r_{3}^{-3} \\\noalign{\vskip 2pt} & \quad \beta_{3} = +[9.6537283] (q_{3} - .4630521)(1 + R_{3}) \\\noalign{\vskip 2pt} & \quad \gamma_{3} = + [8.8361231] (q_{3} + .5599304)(1 + R_{3})\end{array}\right\} \text{III}_{3} \text{ corrected.}\]

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|c|d{1.7}|d{1.7}|d{1.7}}
\hline
 $\Delta q_3$ &  &  & +.0003302 & +.0000424 \\
$q_3$ & $+$ & 2.4036347 & 2.4039649 & 2.4040073 \\
$\log r_3$ & $+$ & .4061399 & .4061929 & .4061998 \\
$\log R_3$ & $+$ & 8.3435055 & 8.3433463 & 8.3433257 \\
$\log(1+R_3)$ & $+$ & .0094742 & .0094708 & .0094704 \\
$\alpha_3$ & $-$ & .9790500 & .9791236 & .9791329 \\
$\beta_3$ & $+$ & .8935824 & .8937277 & .8937461 \\
$\gamma_3$ & $+$ & .2076882 & .2077097 & .2077124 \\
$\log s_3$ & $+$ &  &  & .1277120 \\
\hline
\end{tabular}}

With these corrected equations the last values of $q_{1}$, $q_{2}$, $q_{3}$ give the residuals
\[\alpha =.0001135\quad \beta = -.0003934\quad \gamma = -.0000326\]
These give the corrections
\[\Delta q_{1} = .0002887\quad \Delta q_{2} = -.0000955\quad \Delta q_{3} = .0003302\]
The next residuals are
\[\alpha = .0000035\quad \beta = .0000140\quad \gamma = -.0000003\]
which give the corrections
\[\Delta q_{1} = -.0000217\quad \Delta q_{2} = .0000187\quad \Delta q_{3} = .0000424\]
The next residuals are
\[\alpha = -.0000001\quad \beta = .0000003\quad \gamma = .0000000\]
which must be regarded as entirely insensible.

\SubH{IX, X.}

It remains to determine the ellipse which passes through the points to which the numbers relate in the last columns under the corrected equations $\text{III}_{1}$, $\text{III}_{2}$, $\text{III}_{3},$ and also the time of perihelion passage. The computations are as follows:

\PgD{g2-146}{146}\TableOf{}{\footnotesize\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{4pt}
\begin{tabular}[t]{r|c|r|d{1.7}}
\hline
 &  & \multicolumn{1}{c|}{Number or arc.} & \multicolumn{1}{c}{Logarithm.} \\
\hline
 $\alpha_4$ & $-$ & $1.3181125\phantom{0}\phantom{0}$ & 0.1199525 \\
$\beta_4$ & $-$ & $.3930563\phantom{0}\phantom{0}$ & 9.5944547 \\
$\gamma_4$ & $+$ & $.2326741\phantom{0}\phantom{0}$ & 9.3667481 \\
$s_4{}^2$ & $+$ & $1.9460513\phantom{0}\phantom{0}$ & 0.2891543 \\
$s_4$ & $+$ & $1.3950100\phantom{0}\phantom{0}$ & 0.1445772 \\
$s_1$ & $+$ & $1.3309358\phantom{0}\phantom{0}$ & \\
$s_3$ & $+$ & $1.3418749\phantom{0}\phantom{0}$ & \\
$s_2$ & $+$ & $2.2799084\phantom{0}\phantom{0}$ & 0.3579174 \\
$s$ & $+$ & $2.4763596\phantom{0}\phantom{0}$ & 0.3938137 \\
$s-s_1$ & $+$ & $1.1454238\phantom{0}\phantom{0}$ & 0.0589662 \\
$s-s_3$ & $+$ & $1.1344847\phantom{0}\phantom{0}$ & 0.0547986 \\
$S$ & $+$ & $2.0339104\phantom{0}\phantom{0}$ & 0.3083318 \\
$S-s_1$ & $+$ & $.7029746\phantom{0}\phantom{0}$ & 9.8469397 \\
$S-s_4$ & $+$ & $.6389004\phantom{0}\phantom{0}$ & 9.8054332 \\
$S-s_3$ & $+$ & $.6920355\phantom{0}\phantom{0}$ & 9.8401284 \\
$\mathfrak{S}_4\,.\,\mathfrak{S}_2$\footnotemark & $-$ & $.0292373\phantom{0}\phantom{0}$ & 8.4659373 \\
$\mathfrak{S}_4\,.\,\mathfrak{S}_2\,s_2{}^{-2}$ & $-$ &  & 7.7501025 \\
$\mathfrak{S}_4\,.\,\mathfrak{S}_2\,s_2{}^{-2}\alpha_2$ & $-$ & $.003600696$ & 7.5563864 \\
$\mathfrak{S}_4\,.\,\mathfrak{S}_2\,s_2{}^{-2}\beta_2$ & $+$ & $.012265017$ & 8.0886682 \\
$\mathfrak{S}_4\,.\,\mathfrak{S}_2\,s_2{}^{-2}\gamma_2$ & $+$ & $.001027926$ & 7.0119616 \\
$\alpha_5$ & $-$ & $1.3145118\phantom{0}\phantom{0}$ & 0.1187645 \\
$\beta_5$ & $-$ & $.4053213\phantom{0}\phantom{0}$ & 9.6077994 \\
$\gamma_5$ & $+$ & $.2316462\phantom{0}\phantom{0}$ & 9.3648252 \\
$s_5{}^2$ & $+$ & $1.9458866\phantom{0}\phantom{0}$ & 0.2891176 \\
$\textsc{r}^2$ & $+$ &  & 9.0132057 \\
$\textsc{r}$ & $+$ &  & 9.5066028 \\
$N$ & $+$ & $.14278017\phantom{0}$ & 9.1546679 \\
$p$ & $+$ & $2.7517987\phantom{0}\phantom{0}$ & 0.4396167 \\
$\tan\tfrac12(v_2-v_1)$ & $+$ & $15^\circ\ 48'\ \phantom{0}7''\!.67$ & 9.4518042 \\
$\tan\tfrac12(v_3-v_2)$ & $+$ & $15^\circ\ 39'\ 31''\!.14$ & 9.4476366 \\
$\tan\tfrac12(v_3-v_1)$ & $+$ & $31^\circ\ 27'\ 38''\!.81$ & 9.7866517 \\
$e\sin\tfrac12(v_3+v_1)$ & $-$ &  & 8.7099782 \\
$e\cos\tfrac12(v_3+v_1)$ & $+$ &  & 8.7951055 \\
$\tan\tfrac12(v_3+v_1)$ & $-$ & $39^\circ\ 25'\ 12''\!.94$ & 9.9148727 \\
\hline
\end{tabular}
\hskip 6mm\begin{tabular}[t]{r|c|r|d{1.7}}
\hline
 &  & \multicolumn{1}{c|}{Number or arc.} & \multicolumn{1}{c}{Logarithm.} \\
\hline
 $e$ & $+$ & $.08076104$ & 8.9072019 \\
$\tan\tfrac12 v_1$ & $-$ & $-35^\circ\ 26'\ 25''\!.87$ & 9.8523140 \\
$\tan\tfrac12 v_2$ & $-$ & $-19^\circ\ 38'\ 18''\!.20$ & 9.5524725 \\
$\tan\tfrac12 v_3$ & $-$ & $-\phantom{0}3^\circ\ 58'\ 47''\!.06$ & 8.8424313 \\
$\epsilon$ & $+$ &  & 9.9648493 \\
$a$ & $+$ &  & 0.4424586 \\
$b$ & $+$ &  & 0.4410376 \\
$l$ & $-$ & $.8139130\phantom{0}$ & 9.9105780 \\
$m$ & $+$ & $.5564152\phantom{0}$ & 9.7453990 \\
$n$ & $+$ & $.1671768\phantom{0}$ & 9.2231760 \\
$\lambda$ & $-$ & $.5517065\phantom{0}$ & 9.7417081 \\
$\mu$ & $-$ & $.8304016\phantom{0}$ & 9.9192881 \\
$\nu$ & $+$ & $.07780215$ & 8.8909916 \\
$a_x$ & $-$ &  & 0.3530366 \\
$a_y$ & $+$ &  & 0.1878576 \\
$a_z$ & $+$ &  & 9.6656346 \\
$b_x$ & $-$ &  & 0.1827457 \\
$b_y$ & $-$ &  & 0.3603257 \\
$b_z$ & $+$ &  & 9.3320292 \\
$\tan\tfrac12 E_1$ & $-$ & $-33^\circ\ 16'\ 50''\!.08$ & 9.8171633 \\
$\tan\tfrac12 E_2$ & $-$ & $-18^\circ\ 12'\ 58''\!.10$ & 9.5173218 \\
$\tan\tfrac12 E_3$ & $-$ & $-\phantom{0}3^\circ\ 40'\ 16''\!.33$ & 8.8072806 \\
$k^{-1}a^{\frac32}e\sin E_1$ & $-$ & $19.85671$ & 1.2979074 \\
$k^{-1}a^{\frac32}e\sin E_2$ & $-$ & $12.85291$ & 1.1090014 \\
$k^{-1}a^{\frac32}e\sin E_3$ & $-$ & $2.76589$ & .4418347 \\
$k^{-1}a^{\frac32}E_1$ & $-$ & $311.31839$ & 2.4932048 \\
$k^{-1}a^{\frac32}E_2$ & $-$ & $170.40027$ & 2.2314703 \\
$k^{-1}a^{\frac32}E_3$ & $-$ & $34.34174$ & 1.5358223 \\
$T_{(1)}$ & $+$ & $296.97504$ & \\
$T_{(2)}$ & $+$ & $296.97447$ & \\
$T_{(3)}$ & $+$ & $296.97398$ & \\
$T$ & $+$ & $296.97450$ & \\
\hline
\end{tabular}}\footnotetext{$\mathfrak{S}_4\,.\,\mathfrak{S}_2=\alpha_4\alpha_2+\beta_4\beta_2+\gamma_4\gamma_2$.}

\SubH{\Pg{g2-147}{147}XI.}

This gives the following equations for an ephemeris:
\[\begin{aligned} T & = 1806, \text{ June, } 23.97450, \text{ Paris mean time} \\ [2.8863186](t - T) & = E_{\text{in seconds}} - [4.2216270] \sin E\end{aligned}\]
\TableOf{Heliocentric coordinates relating to the ecliptic.}{\setlength{\tabcolsep}{6pt}\begin{tabular}{l}
$x = + .1820700 - [0.3530366] \cos E - [0.1827457] \sin E$ \\
$y = -.1244685 + [0.1878576] \cos E - [0.3603257] \sin E$ \\
$z = -.0373970 + [9.6656346] \cos E + [9.3320292] \sin E$ \\
\end{tabular}}

The differences of the values of $T_{(1)}$, $T_{(2)}$, $T_{(3)},$ from their mean $T,$ indicate the residual errors of this hypothesis. They indicate differences in the calculated and the observed geocentric positions which are represented by the geocentric angles subtended by the path described by the planet in the following fractions of a day: .00054, .00003, .00052. Since the heliocentric motion of the planet is about one-fourth of a degree per day, and the planet is considerably farther from the earth than from the sun at the times of the first and third observations, the errors will be less than half a second in arc.

If we desire all the accuracy possible with seven-figure logarithms, we may form a \textit{third hypothesis} based on the following corrections:
\[\begin{aligned} \Delta \log \tau_{1} & = M \frac{T_{(3)} - T_{(2)}}{t_{3} - t_{2}} & = -.0000017,\\ \Delta \log \tau_{3} & = M \frac{T_{(2)} - T_{(1)}}{t_{2} - t_{1}} & = -.0000018. \end{aligned}\]

The equations for an ephemeris will then be:
\[\begin{aligned} T & = 1806, \text{ June } 23.96378, \text{ Paris mean time} \\ [2.8863140](t - T) & = E_{\text{in seconds}} - [4.2216530] \sin E\end{aligned}\]
\TableOf{Heliocentric coordinates relating to the ecliptic.}{\setlength{\tabcolsep}{6pt}\begin{tabular}{l}
$x = + .1820765 - [0.3530261] \cos E - [0.1827783] \sin E$ \\
$y = -.1244853 + [0.1878904] \cos E - [0.3603153] \sin E$ \\
$z = -.0373987 + [9.6656285] \cos E + [9.3320758] \sin E$ \\
\end{tabular}}

The agreement of the calculated geocentric positions with the data is shown in the following table:

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|r|r|r}
\hline
Times, 1805, September & \multicolumn{1}{c|}{5.51336} & \multicolumn{1}{c|}{139.42711} & \multicolumn{1}{c}{265.39813} \\
\hline
Second hypothesis: &  &  & \\
\quad longitudes & $95^\circ\ 32'\ 18''\!.88$ & $99^\circ\ 49'\ \phantom{0}5''\!.87$ & $118^\circ\ \phantom{0}5'\ 28''\!.52$ \\
\quad errors & $0''\!.32$ & $0''\!.00$ & $-0''\!.33$ \\
\quad latitudes & $-0^\circ\ 59'\ 34''\!.01$ & $7^\circ\ 16'\ 36''\!.82$ & $7^\circ\ 38'\ 49''\!.34$ \\
\quad errors & $0''\!.05$ & $0''\!.02$ & $-0''\!.05$ \\
\hline
Third hypothesis: &  &  & \\
\quad longitudes & $95^\circ\ 32'\ 18''\!.65$ & $99^\circ\ 49'\ \phantom{0}5''\!.82$ & $118^\circ\ \phantom{0}5'\ 28''\!.79$ \\
\quad errors & $0''\!.09$ & $-0''\!.05$ & $-0''\!.06$ \\
\quad latitudes & $-0^\circ\ 59'\ 34''\!.04$ & $7^\circ\ 16'\ 36''\!.78$ & $7^\circ\ 38'\ 49''\!.38$ \\
\quad errors & $0''\!.02$ & $-0''\!.02$ & $-0''\!.01$ \\
\hline
\end{tabular}}

\Pg{g2-148}{148}The immediate result of each hypothesis is to give three positions of the planet, from which, with the times, the orbit may be calculated in various ways, and with different results, so far as the positions deviate from the truth on account of the approximate nature of the hypothesis. In some respects, therefore, the correctness of an hypothesis is best shown by the values of the geocentric or heliocentric distances which are derived directly from it. The logarithms of the heliocentric distances are brought together in the following table, and corresponding values from Gauss\footnote{\textit{Theoria motus,} §~159.} and Oppolzer\footnote{\textit{Lehrbuch zur Bahnbestimmung der Kometen und Planeten}, 2nd ed., vol.~i, p.~394.} are added for comparison. It is worthy of notice that the positions given by our second hypothesis are substantially correct, and if the orbit had been calculated from the first and third of these positions with the interval of time, it would have left little to be desired.

\TableOf{}{\small\setlength{\extrarowheight}{1.5pt}\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|d{1.7}|d{1.7}|d{1.7}}
\hline
 & \multicolumn{1}{c|}{$\log r_1$.} & \multicolumn{1}{c|}{$\log r_2$.} & \multicolumn{1}{c}{$\log r_3$.} \\
\hline
First hypothesis & .4282377 & .4132937 & .4061399 \\
Second hypothesis & .4282782 & .4132809 & .4061998 \\
Third hypothesis & .4282786 & .4132808 & .4062003 \\
\hline
Gauss: &  &  & \\
\quad First hypothesis & .4323934 & .4114726 & .4094712 \\
\quad Second hypothesis & .4291773 & .4129371 & .4071975 \\
\quad Third hypothesis & .4284841 & .4132107 & .4064697 \\
\quad Fourth hypothesis & .4282792 & .4132817 & .4062033 \\
\hline
Oppolzer: &  &  & \\
\quad First hypothesis & .4281340 & .413330 & .4061699 \\
\quad Second hypothesis & .4282794 & .4132801 & .4061976 \\
\quad Third hypothesis & .4282787 &  & .4062009 \\
\hline
\end{tabular}}

In comparing the different methods, it should be observed that the determination of the positions in any hypothesis by Gauss's method requires successive corrections of a single independent variable, a corresponding determination by Oppolzer's method requires the successive corrections of two independent variables, while the corresponding determination by the method of the present paper requires the successive corrections of three independent variables.
\PaperH{g2-paper-6}{\Pg{g2-149}{149}VI.}{ON THE USE OF THE VECTOR METHOD IN THE DETERMINATION OF ORBITS}{\textsc{Letter to Dr. Hugo Buchholz, Editor of Klinkerfues'} \textit{Theoretische Astronomie}.\footnote{[Buchholz's edition of this book has a translation of the paper printed here before the letter, and one of the paper by Beebe and Phillips.]}}

\Right{New Haven, \textit{October}, 1898.}

Dr. \textsc{Hugo Buchholz},

My dear Sir,---The opinion of Fabritius\footnote{[W.~Fabritius, ``Ueber eine leichte Methode der Bahnbestimmung mit Zugrundelegung des Princips von Gibbs'' and ``Weitere Anwendungen des Gibbs'schen Princips,'' \textit{Astronomische Nachrichten}, nos.~3061 and 3065 (1891)].} on the comparative convenience of different methods is entitled to far more weight than mine, for I am no astronomer, and have calculated very few orbits, none, indeed, except for the trial of my own formulæ. The object of my paper was to show to astronomers, who are rather conservative (and with right, for astronomy is the oldest of the exact sciences), the advantage in the use of vector notations, which I had learned in Physics from Maxwell. This object could be best obtained, not by showing, as I might have done, that much in the classic methods could be conveniently and perspicuously represented by vector notations, but rather by showing that these notations so simplify the subject, that it is easy to construct a method for the complete solution of the problem. That the method given is the best possible, I certainly do not claim, but only that it is much better than I could have found without the use of vector notations. Some of the more obvious crudities in my paper have been corrected in that of Beebe and Phillips.\footnote{[W.~Beebe and A.~W.~Phillips, ``The Orbit of Swift's Comet, 1880~V, Determined by Gibbs's Vector Method,'' \textit{Astronomical Journal}, vol.~9 (December 1889).]} Doubtless many more remain, even if the general method be preserved.

My first efforts, however, to solve the fundamental approximative equation were along the same lines which Fabritius has followed:---to set $r_{1} = r_{2}$ and $r_{3} = r_{2}$ in equation second of (2) of Fabritius, which will give $\rho_{2}$ and $r_{2}$, then to get $r_{1}$ from the first of (3) of Fabritius, and then $r_{3}$ either from equation second of (3) or from some other
\Pg{g2-150}{150}which would serve the purpose, and then to find better values of $\rho_{2}$, $r_{2}$ by setting in equation second of (2)
\[r_{1} = \left[ \frac{r_{1}}{r_{2}} \right] r_{2},\quad r_{3} = \left[ \frac{r_{3}}{r_{2}} \right] r_{2},\]
the expressions in brackets denoting numbers derived from the approximate values already found. This is similar to or identical with the method of Fabritius, except that he combines with it the principle of interpolation (for the first value in the third ``hypothesis''). As I found the approximation by this method sometimes slow or failing, notably in the case of Swift's comet, 1880 V, I tried the method published in my paper. Indeed, it may be said that the method of my paper was constructed to meet the exigencies of the case of the comet, 1880 V.

In ordinary cases I think that the method of Fabritius may very likely be better than that which I published. The equations are very simply and perspicuously represented in vector notations. I shall use the notations of my paper, writing $\bar{E}$, $\bar{F},$ etc., for German letters.\footnote{[Gibbs wrote $\bar{E}$, $\bar{F}$, $\bar{P}$ to the end of the letter. The edition of 1906 has German capitals for them, as in the paper.]} To eliminate $\rho_{1}$ and $\rho_{3}$ from equation (\Go{g2-e-5-7}{7}) in my paper, multiply \textit{directly} by $\mathfrak{F}_{1} \times \mathfrak{F}_{3}.$ This gives
\[\begin{aligned}[b]A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) (\mathfrak{E}_{1} \mathfrak{F}_{1} \mathfrak{F}_{3}) - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) [(\mathfrak{E}_{2} \mathfrak{F}_{1} \mathfrak{F}_{3}) + \rho_{2}(\mathfrak{F}_{2} \mathfrak{F}_{1} \mathfrak{F}_{3})] \qquad & \\ + A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) (\mathfrak{E}_{3} \mathfrak{F}_{1} \mathfrak{F}_{3}) & = 0.\end{aligned} \tag*{\EqT{g2-e-6-a}(a)}\]

To eliminate $\rho_{3}$ and $r_{3},$ multiply by $\mathfrak{E}_{3} \times \mathfrak{F}_{3}$ which gives
\[A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) [(\mathfrak{E}_{1} \mathfrak{E}_{3} \mathfrak{F}_{3}) + \rho_{1}(\mathfrak{F}_{1} \mathfrak{E}_{3} \mathfrak{F}_{3})] - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) [(\mathfrak{E}_{1} \mathfrak{E}_{3} \mathfrak{F}_{3}) + \rho_{2} (\mathfrak{F}_{2} \mathfrak{E}_{3} \mathfrak{F}_{3})] = 0. \tag*{\EqT{g2-e-6-b}(b)}\]

When we have found $\rho_{1}$, $r_{1}$, $\rho_{2}$, $r_{2}$ it is not necessary to eliminate any of them, and to save labor in forming the equation for $\rho_{3}$, $r_{3},$ I should be inclined to take the components in (\Go{g2-e-5-7}{7}) in the direction of one of the coordinate axes, choosing that one which is most nearly directed towards the third observed position. However, I will write
\[\begin{aligned}[b] & A_{1} \left( 1 + \frac{B_{1}}{r_{1}^3} \right) [(\mathfrak{E}_{1} . \mathfrak{P}) + \rho_{1} (\mathfrak{F}_{1} . \mathfrak{P})] - \left( 1 - \frac{B_{2}}{r_{2}^3} \right) [(\mathfrak{E}_{2} . \mathfrak{P}) + \rho_{2} (\mathfrak{F}_{2} . \mathfrak{P})] \\ & \qquad + A_{3} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) [(\mathfrak{E}_{3} . \mathfrak{P}) + \rho_{3} (\mathfrak{F}_{3} . \mathfrak{P})] = 0,\end{aligned} \tag*{\EqT{g2-e-6-c}(c)}\]
where $\mathfrak{P}$ may represent an axis of coordinates, or $(\mathfrak{E}_{1} \times \mathfrak{F}_{1})$ which would give Fabritius' equation. It might be directed towards the pole
\Pg{g2-151}{151}of the ecliptic, which would make $(\mathfrak{E}_{1} . \mathfrak{P})$, $(\mathfrak{E}_{2} . \mathfrak{P})$, $(\mathfrak{E}_{3} . \mathfrak{P})$ vanish, except for exceedingly minute quantities depending on the latitude of the sun and the geocentric coordinates of the observatories, if these are included in $\mathfrak{E}_{1}$, $\mathfrak{E}_{2}$, $\mathfrak{E}_{3}.$

The equations ($a$), ($b$), ($c$), which are together equivalent to (\Go{g2-e-5-7}{7}), I would solve as follows, almost in the same way as Fabritius, but relying a little more on \textit{interpolation}, and less on the convergence of which he speaks, which in special cases may more or less fail.

Setting $r_{1} = r_{2}$ and $r_{3} = r_{2}$ in ($a$), which thus modified I shall call ($a'$), and solving this ($a'$) by ``trial and error,'' using $\rho_{2}$ as the independent variable, as soon as I have a value of $\rho_{2}$ which I think will give a residual of ($a'$) of the same order of smallness as the effect of changing $\frac{1}{r_{1}^3}$ and $\frac{1}{r_{3}^3}$ into $\frac{1}{r_{2}^3},$ I determine from this value by ($b$) and ($c$), $r_{1}$ and $r_{3},$ and then find the residual of ($a$), using the values of $r_{1}$, $r_{2}$, $r_{3}$ derived all from the same assumed $\rho_{2}.$ Now using the last value of $\frac{\Delta \text{(residual)}}{\Delta \rho_{2}}$ in my previous calculations on ($a'$) which indeed applies only roughly to the ($a$), I would get a value $\rho_{2}$ which I would use for the second ``hypothesis'' in ($a$). This will give a second residual in ($a$), which will enable me to make a more satisfactory interpolation. As many more interpolations may be made as shall be found necessary.

Some such method, which should perhaps be called the method of Fabritius, would, I think, in most cases probably be the best for solution of equation (\Go{g2-e-5-7}{7}).

Of course I am quite aware that the merit of my paper, if any, lies principally in the fundamental approximation (\Go{g2-e-5-1}{1}). I will add a few words on this subject.

The equation may be written more symmetrically
\[\begin{aligned} \frac{\tau_{1}}{\tau_{2}} \left( 1 + \frac{\tau_{2}^2 + \tau_{3}^2 - 3\tau_{1}^2}{24r_{1}^3} \right) \mathfrak{R}_{1} & - \left( 1 + \frac{\tau_{3}^2 + \tau_{1}^2 - 3\tau_{2}^2}{24r_{2}^3} \right) \mathfrak{R}_{2}\\ & + \frac{\tau_{3}}{\tau_{2}} \left( 1 + \frac{\tau_{1}^2 + \tau_{2}^2 - 3\tau_{3}^2}{24r_{3}^3} \right) \mathfrak{R}_{3} = 0. \end{aligned} \tag*{\EqT{g2-e-6-I}I}\]
It might be made entirely symmetrical by writing $-\tau_{2}$ for $\tau_{2}.$

If an expression ending with $t^3$ had been used, we could still have satisfied two of the conditions relating to acceleration, and should have obtained
\[\frac{\tau_{1}}{\tau_{2}} \mathfrak{R}_{1} - \left( 1 + \frac{\tau_{1}^2 - \tau_{2}^2}{6r_{2}^3} \right) \mathfrak{R}_{2} + \frac{\tau_{3}}{\tau_{2}} \left( 1 + \frac{\tau_{1}^2 - \tau_{3}^2}{6r_{3}^3} \right) \mathfrak{R}_{3} = 0, \tag*{\EqT{g2-e-6-IIa}II$a$}\]
\begin{flalign*}&\text{or}&& \frac{\tau_{1}}{\tau_{2}} \left( 1 + \frac{\tau_{2}^2 - \tau_{1}^2}{6r_{1}^3} \right) \mathfrak{R}_{1} - \mathfrak{R}_{2} + \frac{\tau_{3}}{\tau_{2}} \left( 1 + \frac{\tau_{2}^2 - \tau_{3}^2}{6r_{3}^3} \right) \mathfrak{R}_{3} = 0, &&\tag*{\EqT{g2-e-6-IIb}II$b$}\end{flalign*}
\begin{flalign*}&\text{or}&& \frac{\tau_{1}}{\tau_{2}} \left( 1 + \frac{\tau_{3}^2 - \tau_{1}^2}{6r_{1}^3} \right) \mathfrak{R}_{1} - \left( 1 + \frac{\tau_{3}^2 - \tau_{2}^2}{6r_{2}^3} \right) \mathfrak{R}_{2} + \frac{\tau_{3}}{\tau_{2}} \mathfrak{R}_{3} = 0. &&\tag*{\EqT{g2-e-6-IIc}II$c$}\end{flalign*}

\Pg{g2-152}{152}Using an expansion ending with $t^2$ we can only satisfy one condition relating to acceleration, say the second. This will give
\[\frac{\tau_{1}}{\tau_{2}}\mathfrak{R}_{1} - \left( 1 - \frac{\tau_{1}\tau_{3}}{2r_{2}^3} \right) \mathfrak{R}_{2} + \frac{\tau_{3}}{\tau_{2}} \mathfrak{R}_{3} = 0. \tag*{\EqT{g2-e-6-III}III}\]

(Gauss uses virtually
\[\frac{\tau_{1}}{\tau_{2}} \mathfrak{R}_{1} - \frac{\mathfrak{R}_{2}}{1 + \frac{\tau_{1}\tau_{3}}{2r_{2}^3}} + \frac{\tau_{3}}{\tau_{2}} \mathfrak{R}_{3} = 0,\]
which is a little more convenient, but not, I think, generally quite so accurate.)

Writing an equation analogous to III for the earth and subtracting from (\Go{g2-e-5-7}{7}), \textit{Mem. Nat. Acad.}, we have
\[\frac{\tau_{1}}{\tau_{2}}\rho_{1} \mathfrak{F}_{1} - \left( 1 - \frac{\tau_{1}\tau_{3}}{2r_{2}^3} \right) \rho_{2}\mathfrak{F}_{2} + \frac{\tau_{3}}{\tau_{2}} \rho_{3} \mathfrak{F}_{3} = \frac{\tau_{1}\tau_{3}}{2} \left( \frac{1}{\mathfrak{E}_{2}^3} - \frac{1}{r_{2}^3} \right) \mathfrak{E}_{2},\]
which gives, on multiplication by $\mathfrak{F}_{1} \times \mathfrak{F}_{3}$ and $\mathfrak{F}_{2} \times \mathfrak{E}_{2},$ theorems of Olbers and Lambert.

It is evident that \textit{in general} the error in I is of the fifth order, in II$a$, II$b$, II$c$ of the fourth, and in III of the third. But for equal intervals, the error in I is of the sixth order, and in III of the fourth. And when $\tau_{2}^2 + \tau_{3}^2 - 3\tau_{1}^2 = 0,$ II$a$ becomes identical with I, and its error is of the fifth order.

The same is true of II$c$ in the corresponding case. It follows that when the intervals are nearly as 5:8 we should use II$a$ or II$b$ instead of I. This will evidently abbreviate the solution given above as only one of the quantities $r_{1}$, $r_{3}$ is to be used.

The formulæ II$a$, II$b$, II$c$ may also be obtained by the following method, which will show their relative accuracy.

The interpolation formula
\[\frac{\tau_{1}}{\tau_{2}} \frac{\mathfrak{R}_{1}}{r_{1}^3} - \frac{\mathfrak{R}_{2}}{r_{2}^3} + \frac{\tau_{3}}{\tau_{2}} \frac{\mathfrak{R}_{3}}{r_{3}^3} = 0\]
has an error evidently of the second order. If we multiply by $\frac{\tau_{2}^2 + \tau_{3}^2 - 3\tau_{1}^2}{24}$ and subtract from I, we get II$a$. So if we multiply by
\[\frac{\tau_{3}^2 + \tau_{1}^2 - 3\tau_{2}^2}{24}\quad\text{or}\quad \frac{\tau_{1}^2 + \tau_{2}^2 - 3\tau_{3}^2}{24}\]
we get II$b$ or II$c$. The errors due to using one of these equations instead of I are therefore proportional to these multipliers and very unequal.

Again, in case of equal intervals, II$a$ and II$c$ become identical with III. There is, therefore, no reason for using II$a$ or II$c$ when the intervals are nearly equal. II$b$ is in this case much less accurate than III.

\Pg{g2-153}{153}It will be observed that all the formulæ I, II$a$, II$b$, II$c$, III, may be expressed in the general form
\[\frac{\tau_{1}}{\tau_{2}}\left( 1 + \frac{B_{1}}{r_{1}^3} \right) \mathfrak{R}_{1} - \left( 1 + \frac{B_{2}}{r_{2}^3} \right) \mathfrak{R}_{2} + \frac{\tau_{3}}{\tau_{2}} \left( 1 + \frac{B_{3}}{r_{3}^3} \right) \mathfrak{R}_{3} = 0,\]
except that the letters $B_{1}$, $B_{2}$, $B_{3}$ have different values in the different cases, some vanishing in the more simple formulæ. Moreover, if the values of $B_{1}$, $B_{2}$, $B_{3}$ have been calculated for I, the values for II$a$, II$b$, or II$c$ are found simply by subtraction of one of the numbers from the three. It is evident that II$b$ will hardly be useful except in special cases, as in the determination of a parabolic orbit in the failing case of Olbers' method, and then it would be a question whether it would not be better to determine the orbit from $\rho_{2}$ and $\rho_{3},$ or $\rho_{2}$ and $\rho_{1},$ using II$a$ or II$c$.

Equations II$a$ and II$c$ are very appropriate for the determination of an elliptic orbit when the observed motion is nearly in the ecliptic, by means of four observations with intervals nearly in the ratio 5 : 8 : 5.

It is evident that the solution of (\Go{g2-e-5-7}{7}) given above may be varied, in ways too numerous to mention, by the use of the simpler forms II$a$, II$c$, or III for I in the earlier stages of the work. This only involves changing the values of $B_{1}$, $B_{2}$, $B_{3},$ in ($a$), ($b$) and ($c$).

It is not correct to say that in my expressions for the ratios of the triangles the error is of the fifth order in general, or for equal intervals, of the sixth. If we write $p_{1}$, $p_{2}$, $p_{3},$ for the coefficients of $\mathfrak{R}_{1}$, $\mathfrak{R}_{2}$, $\mathfrak{R}_{3}$ in I, and $\mathfrak{T}$ for the error of the equation, we have exactly
\[p_{1}\mathfrak{R}_{1} - p_{2}\mathfrak{R}_{2} + p_{3}\mathfrak{R}_{3} = \mathfrak{T},\]
which gives
\[p_{1}\mathfrak{R}_{1} \times \mathfrak{R}_{3} - p_{2}\mathfrak{R}_{2} \times \mathfrak{R}_{3} = \mathfrak{T} \times \mathfrak{R}_{3},\]
\[\frac{\mathfrak{R}_{2} \times \mathfrak{R}_{3}}{\mathfrak{R}_{1} \times \mathfrak{R}_{3}} = \frac{p_{1}}{p_{2}} - \frac{\mathfrak{T} \times \mathfrak{R}_{3}}{p_{2}\mathfrak{R}_{1} \times \mathfrak{R}_{3}}.\]

Now $\frac{p_{1}}{p_{2}}$ is my expression for the ratio of the triangles, and $\frac{\mathfrak{T} \times \mathfrak{R}_{3}}{p_{2}\mathfrak{R}_{1} \times \mathfrak{R}_{3}}$ is its error. This is of the fourth order in general (since the denominator is of the first), and for equal intervals, of the fifth. The same is true of the two other ratios. Thus we have
\[\frac{\mathfrak{R}_{1} \times \mathfrak{R}_{2}}{\mathfrak{R}_{1} \times \mathfrak{R}_{3}} = \frac{p_{3}}{p_{2}} - \frac{\mathfrak{R}_{1} \times \mathfrak{T}}{p_{2}\mathfrak{R}_{1} \times \mathfrak{R}_{3}}.\]
Adding these equations and subtracting 1 [on both sides] we have
\[\frac{\mathfrak{R}_{1} \times \mathfrak{R}_{2} + \mathfrak{R}_{2} \times \mathfrak{R}_{3} - \mathfrak{R}_{1} \times \mathfrak{R}_{3}}{\mathfrak{R}_{1} \times \mathfrak{R}_{3}} = \frac{p_{1} + p_{3} - p_{2}}{p_{2}} + \frac{(\mathfrak{R}_{3} - \mathfrak{R}_{1}) \times \mathfrak{T}}{p_{2}\mathfrak{R}_{1} \times \mathfrak{R}_{3}}.\]

Here the last term, which represents the error, is of the fifth order in general, or for equal intervals, of the sixth. But the
\Pg{g2-154}{154}quantity sought is of the second order, and the \textit{relative} error is of the third order in the general case, or the fourth for equal intervals. It is precisely this error which is most important in the case of elliptic orbits.

It will be observed that the accuracy of the expressions for the ratios $[r_{1}r_{2}] : [r_{2}r_{3}] : [r_{1}r_{3}]$ affords no measure of the accuracy of the formula for the determination of elliptic orbits.

I think that this hasty sketch will illustrate the convenience and perspicuity of vector notations in this subject, quite independently of any particular method which is chosen for the determination of the orbit. What is the best method? is hardly, I think, a question which admits of a definite reply. It certainly depends upon the ratio of the time intervals, their absolute value, and many other things.

\Centre{Yours very truly,}

\Right{\textsc{J. Willard Gibbs.}}

\textit{P.S.}---If we wish to use the \textit{curtate} distances, with reference to the ecliptic or the equator, let $\rho_{1}$ be defined as the distance multiplied by cosine (lat. or dec.), and $\mathfrak{F}_{1}$ as a vector of length secant (lat. or dec.). For the most part the formulæ will require no change, but the square of $\mathfrak{F}_{1}$ will be $\sec^2$(lat. or dec.) instead of unity, so that the last terms of (\Go{g2-e-5-8}{8}) will have this factor. ($\mathfrak{F}_{1}\mathfrak{F}_{2}\mathfrak{F}_{3}$) will then be Gauss' (0.1.2.), whereas in my paper ($\mathfrak{F}_{1}\mathfrak{F}_{2}\mathfrak{F}_{3}$) is Lagrange's ($C' C'' C'''$).

\Right{J. W. G.}

\PaperH{g2-paper-7}{\Pg{g2-155}{155}VII.}{ON THE RÔLE OF QUATERNIONS IN THE ALGEBRA OF VECTORS.}{First printed in \textit{Nature}, vol.~43, pp.~511--513 (April 2, 1891).}

\textsc{The} following passage, which has recently come to my notice, in the preface to the third edition of Prof. Tait's \textit{Quaternions} seems to call for some reply:

``Even Prof. Willard Gibbs must be ranked as one of the retarders of quaternion progress, in virtue of his pamphlet on \textit{Vector Analysis}, a sort of hermaphrodite monster, compounded of the notations of Hamilton and of Grassmann.''

The merits or demerits of a pamphlet printed for private distribution a good many years ago do not constitute a subject of any great importance, but the assumptions implied in the sentence quoted are suggestive of certain reflections and inquiries which are of broader interest, and seem not untimely at a period when the methods and results of the various forms of multiple algebra are attracting so much attention. It seems to be assumed that a departure from quaternionic usage in the treatment of vectors is an enormity. If this assumption is true, it is an important truth; if not, it would be unfortunate if it should remain unchallenged, especially when supported by so high an authority. The criticism relates particularly to notations, but I believe that there is a deeper question of notions underlying that of notations. Indeed, if my offence had been solely in the matter of notation, it would have been less accurate to describe my production as a monstrosity, than to characterize its dress as uncouth.

Now what are the fundamental notions which are germane to a vector analysis? (A vector analysis is of course an algebra for vectors, or something which shall be to vectors what ordinary algebra is to ordinary quantities.) If we pass over those notions which are so simple that they go without saying, geometrical addition (denoted by $+$) is, perhaps, first to be mentioned. Then comes the product of the lengths of two vectors and the cosine of the angle which they include. This, taken negatively, is denoted in quaternions by $\text{S}\alpha\beta$, where $\alpha$ and $\beta$ are the vectors. Equally important is a vector at right angles to $\alpha$ and $\beta$ (on a specified side of their plane), and
\Pg{g2-156}{156}representing in length the product of their lengths and the sine of the angle which they include. This is denoted by $\text{V}\alpha \beta$ in quaternions. How these notions are represented in my pamphlet is a question of very subordinate consequence, which need not be considered at present. The importance of these notions, and the importance of a suitable notation for them, is not, I suppose, a matter on which there is any difference of opinion. Another function of $\alpha$ and $\beta,$ called their product and written $\alpha \beta,$ is used in quaternions. In the general case, this is neither a vector, like $\text{V}\alpha \beta,$ nor a scalar (or ordinary algebraic quantity), like $\text{S}\alpha \beta,$ but a quaternion---that is, it is part vector and part scalar. It may be defined by the equation---
\[\alpha \beta = \text{V}\alpha \beta + \text{S}\alpha \beta.\]

The question arises, whether the quaternionic product can claim a prominent and fundamental place in a system of vector analysis. It certainly does not hold any such place among the fundamental geometrical conceptions as the geometrical sum, the scalar product, or the vector product. The geometrical sum $\alpha + \beta$ represents the third side of a triangle as determined by the sides $\alpha$ and $\beta.$ $\text{V}\alpha \beta$ represents in magnitude the area of the parallelogram determined by the sides $\alpha$ and $\beta,$ and in direction the normal to the plane of the parallelogram. $\text{S}\gamma \text{V}\alpha \beta$ represents the volume of the parallelopiped determined by the edges $\alpha$, $\beta,$ and $\gamma.$ These conceptions are the very foundations of geometry.

We may arrive at the same conclusion from a somewhat narrower but very practical point of view. It will hardly be denied that sines and cosines play the leading parts in trigonometry. Now the notations $\text{V}\alpha \beta$ and $\text{S}\alpha \beta$ represent the sine and the cosine of the angle included between $\alpha$ and $\beta,$ combined in each case with certain other simple notions. But the sine and cosine combined with these auxiliary notions are incomparably more amenable to analytical transformation than the simple sine and cosine of trigonometry, exactly as numerical quantities combined (as in algebra) with the notion of positive or negative quality are incomparably more amenable to analytical transformation than the simple numerical quantities of arithmetic.

I do not know of anything which can be urged in favor of the quaternionic product of two vectors as a \textit{fundamental} notion in vector analysis, which does not appear trivial or artificial in comparison with the above considerations. The same is true of the quaternionic quotient, and of the quaternion in general.

How much more deeply rooted in the nature of things are the functions $\text{S}\alpha \beta$ and $\text{V}\alpha \beta$ than any which depend on the definition of a quaternion, will appear in a strong light if we try to extend
\Pg{g2-157}{157}our formulæ to space of four or more dimensions. It will not be claimed that the notions of quaternions will apply to such a space, except indeed in such a limited and artificial manner as to rob them of their value as a system of geometrical algebra. But vectors exist in such a space, and there must be a vector analysis for such a space. The notions of geometrical addition and the scalar product are evidently applicable to such a space. As we cannot define the direction of a vector in space of four or more dimensions by the condition of perpendicularity to two given vectors, the definition of $\text{V}\alpha \beta$, as given above, will not apply \textit{totidem verbis} to space of four or more dimensions. But a little change in the definition, which would make no essential difference in three dimensions, would enable us to apply the idea at once to space of any number of dimensions.

These considerations are of a somewhat \textit{a priori} nature. It may be more convincing to consider the use actually made of the quaternion as an instrument for the expression of spatial relations. The principal use seems to be the derivation of the functions expressed by $\text{S}\alpha\beta$ and $\text{V}\alpha\beta.$ Each of these expressions is regarded by quaternionic writers as representing two distinct operations; first, the formation of the product $\alpha\beta,$ which is the quaternion, and then the taking out of this quaternion the scalar or the vector part, as the case may be, this second process being represented by the selective symbol, $\text{S}$ or $\text{V.}$ This is, I suppose, the natural development of the subject in a treatise on quaternions, where the chosen subject seems to require that we should commence with the idea of a quaternion, or get there as soon as possible, and then develop everything from that particular point of view. In a system of vector analysis, in which the principle of development is not thus predetermined, it seems to me contrary to good method that the more simple and elementary notions should be defined by means of those which are less so.

The quaternion affords a convenient notation for rotations. The notation $q ( \,\, ) q^{-1},$ where $q$ is a quaternion and the operand is to be written in the parenthesis, produces on all possible vectors just such changes as a (finite) rotation of a solid body. Rotations may also be represented, in a manner which seems to leave nothing to be desired, by linear vector functions. Doubtless each method has advantages in certain cases, or for certain purposes. But since nothing is more simple than the definition of a linear vector function, while the definition of a quaternion is far from simple, and since in any case linear vector functions must be treated in a system of vector analysis, capacity for representing rotations does not seem to me sufficient to entitle the quaternion to a place among the \textit{fundamental} and \textit{necessary} notions of a vector analysis.

Another use of the quaternionic idea is associated with the symbol $\nabla.$
\Pg{g2-158}{158}The quantities written $\text{S}\nabla \omega$ and $\text{V}\nabla \omega,$ where $\omega$ denotes a vector having values which vary in space, are of fundamental importance in physics. In quaternions these are derived from the quaternion $\nabla \omega$ by selecting respectively the scalar or the vector part. But the most simple and elementary definitions of $\text{S}\nabla \omega$ and $\text{V}\nabla \omega$ are quite independent of the conception of a quaternion, and the quaternion $\nabla \omega$ is scarcely used except in combination with the symbols $\text{S}$ and $\text{V},$ expressed or implied. There are a few formulæ in which there is a trifling gain in compactness in the use of the quaternion, but the gain is very trifling so far as I have observed, and generally, it seems to me, at the expense of perspicuity.

These considerations are sufficient, I think, to show that the position of the quaternionist is not the only one from which the subject of vector analysis may be viewed, and that a method which would be monstrous from one point of view, may be normal and inevitable from another.

Let us now pass to the subject of notations. I do not know wherein the notations of my pamphlet have any special resemblance to Grassmann's, although the point of view from which the pamphlet was written is certainly much nearer to his than to Hamilton's. But this a matter of minor consequence. It is more important to ask, What are the requisites of a good notation for the purposes of vector analysis? There is no difference of opinion about the representation of geometrical addition. When we come to functions having an analogy to multiplication, the products of the lengths of two vectors and the cosine of the angle which they include, from any point of view except that of the quaternionist, seems more simple than the same quantity taken negatively. Therefore we want a notation for what is expressed by $-\text{S}\alpha\beta,$ rather than $\text{S}\alpha\beta,$ in quaternions. Shall the symbol denoting this function be a letter or some other sign? and shall it precede the vectors or be placed between them? A little reflection will show, I think, that while we must often have recourse to letters to supplement the number of signs available for the expression of all kinds of operations, it is better that the symbols expressing the most fundamental and frequently recurring operations should not be letters, and that a sign between the vectors, and, as it were, uniting them, is better than a sign before them in a case having a formal analogy with multiplication. The case may be compared with that of addition, for which $\alpha + \beta$ is evidently more convenient than $\Sigma (\alpha, \beta)$ or $\Sigma \alpha\beta$ would be. Similar considerations will apply to the function written in quaternions $\text{V}\alpha\beta.$ It would seem that we obtain the \textit{ne plus ultra} of simplicity and convenience, if we express the two functions by uniting the vectors in each case with a sign suggestive of multiplication. The particular forms of the signs which
\Pg{g2-159}{159}we adopt is a matter of minor consequence. In order to keep within the resources of an ordinary printing office, I have used a dot and a cross, which are already associated with multiplication, but are not needed for ordinary multiplication, which is best denoted by the simple juxtaposition of the factors. I have no especial predilection for these particular signs. The use of the dot is indeed liable to the objection that it interferes with its use as a separatrix, or instead of a parenthesis.

If, then, I have written $\alpha . \beta$ and $\alpha \times \beta$ for what is expressed in quaternions by $-\text{S}\alpha \beta$ and $\text{V}\alpha \beta,$ and in like manner $\nabla . \omega$ and $\nabla \times \omega$ for $-\text{S}\nabla \omega$ and $\text{V}\nabla \omega$ in quaternions, it is because the natural development of a vector analysis seemed to lead logically to some such notations. But I think that I can show that these notations have some substantial advantages over the quaternionic in point of convenience.

Any linear vector function of a variable vector $\rho$ may be expressed in the form---
\[\alpha \lambda . \rho + \beta \mu . \rho + \gamma \nu . \rho = (\alpha \lambda + \beta \mu + \gamma \nu) . \rho = \Phi . \rho,\]
where
\[\Phi = \alpha \lambda + \beta \mu + \gamma \nu;\]
or in quaternions
\[-\alpha \text{S}\lambda \rho - \beta\text{S} \mu \rho - \gamma \text{S} \nu \rho = -(\alpha \text{S}\lambda + \beta\text{S} \mu + \gamma \text{S} \nu)\rho = -\phi \rho,\]
where
\[\phi = \alpha \text{S}\lambda + \beta\text{S} \mu + \gamma \text{S} \nu.\]

If we take the scalar product of the vector $\Phi . \rho,$ and another vector $\sigma,$ we obtain the scalar quantity
\[\sigma . \Phi . \rho = \sigma . (\alpha \lambda + \beta \mu + \gamma \nu) . \rho,\]
or in quaternions
\[\text{S}\sigma \phi \rho = \text{S}\sigma (\alpha \text{S}\lambda + \beta\text{S} \mu + \gamma \text{S} \nu) \rho.\]
This is a function of $\sigma$ and of $\rho,$ and it is exactly the same kind of function of $\sigma$ that it is of $\rho,$ a symmetry which is not so clearly exhibited in the quaternionic notation as in the other. Moreover, we can write $\sigma . \Phi$ for $\sigma . (\alpha \lambda + \beta \mu + \gamma \nu).$ This represents a vector which is a function of $\sigma,$ viz., the function conjugate to $\Phi . \sigma$; and $\sigma . \Phi . \rho$ may be regarded as the product of this vector and $\rho.$ This is not so clearly indicated in the quaternionic notation, where it would be straining things a little to call $\text{S}\sigma \phi$ a vector.

The combinations $\alpha\lambda$, $\beta\mu,$ etc., used above, are distributive with regard to each of the two vectors, and may be regarded as a kind of product. If we wish to express everything in terms of $i$, $j,$ and $k,$ $\Phi$ will appear as a sum of ${ii, ij, ik, ji, jj, jk, ki, kj, kk,}$ each with a numerical coefficient. These nine coefficients may be arranged in a square, and constitute a matrix; and the study of the properties of expressions like $\Phi$ is identical with the study of ternary matrices. This expression of the matrix as a sum of products (which may be
\Pg{g2-160}{160}extended to matrices of any order) affords a point of departure from which the properties of matrices may be deduced with the utmost facility. The ordinary matricular product is expressed by a dot, as $\Phi . \Psi.$ Other important kinds of multiplication may be defined by the equations---
\[(\alpha \lambda)_{\times}^{\times}(\beta \mu) = (\alpha \times \beta) (\lambda \times \mu),\quad (\alpha \lambda) : (\beta \mu) = (\alpha . \beta) (\lambda . \mu).\]
With these definitions $\tfrac{1}{6}\Phi _{\times}^{\times} \Phi : \Phi$ will be the determinant of $\Phi,$ and $\Phi _{\times}^{\times} \Phi$ will be the conjugate of the reciprocal of $\Phi$ multiplied by twice the determinant. If $\Phi$ represents the manner in which vectors are affected by a strain, $\tfrac{1}{2}\Phi _{\times}^{\times} \Phi$ will represent the manner in which surfaces are affected, and $\tfrac{1}{6}\Phi _{\times}^{\times} \Phi : \Phi$ the manner in which volumes are affected. Considerations of this kind do not attach themselves so naturally to the notation $\phi = \alpha \text{S} \lambda + \beta \text{S} \mu + \gamma \text{S} \nu,$ nor does the subject admit so free a development with this notation, principally because the symbol $\text{S}$ refers to a special use of the matrix, and is very much in the way when we want to apply the matrix to other uses, or to subject it to various operations.
\PaperH{g2-paper-8}{\Pg{g2-161}{161}VIII.}{QUATERNIONS AND THE \textit{AUSDEHNUNGSLEHRE}.}{First printed in \textit{Nature}, vol.~44, pp.~79--82 (May 28, 1891).}

\textsc{The} year 1844 is memorable in the annals of mathematics on account of the first appearance on the printed page of Hamilton's \textit{Quaternions} and Grassmann's \textit{Ausdehnungslehre}. The former appeared in the July, October, and supplementary numbers of the \textit{Philosophical Magazine}, after a previous communication to the Royal Irish Academy, November 13, 1843. This communication was indeed announced to the Council of the Academy four weeks earlier, on the very day of Hamilton's discovery of quaternions, as we learn from one of his letters. The author of the \textit{Ausdehnungslehre}, although not unconscious of the value of his ideas, seems to have been in no haste to place himself on record, and published nothing until he was able to give the world the most characteristic and fundamental part of his system with considerable development in a treatise of more than 300 pages, which appeared in August 1844.

The doctrine of quaternions has won a conspicuous place among the various branches of mathematics, but the nature and scope of the \textit{Ausdehnungslehre}, and its relation to quaternions, seem to be still the subject of serious misapprehension in quarters where we naturally look for accurate information. Historical justice, and the interests of mathematical science, seem to require that the allusions to the \textit{Ausdehnungslehre} in the article on ``Quaternions'' in the last edition of the \textit{Encyclopædia Britannica}, and in the third edition of Prof. Tait's \textit{Treatise on Quaternions}, should not be allowed to pass without protest.

It is principally as systems of geometrical algebra that quaternions and the \textit{Ausdehnungslehre} come into comparison. To appreciate the relations of the two systems, I do not see how we can proceed better than if we ask first what they have in common, then what either system possesses which is peculiar to itself. The relative extent and importance of the three fields, that which is common to the two systems, and those which are peculiar to each, will determine the relative rank of the geometrical algebras. Questions of priority can only relate to the field common to both, and will be much simplified by having the limits of that field clearly drawn.

\Pg{g2-162}{162}Geometrical addition in three dimensions is common to the two systems, and seems to have been discovered independently both by Hamilton and Grassmann, as well as by several other persons about the same time. It is not probable that any especial claim for priority with respect to this principle will be urged for either of the two with which we are now concerned.

The functions of two vectors which are represented in quaternions by $\text{S}\alpha \beta$ and $\text{V}\alpha \beta$ are common to both systems as published in 1844, but the quaternion is peculiar to Hamilton's. The linear vector function is common to both systems as ultimately developed, although mentioned only by Grassmann as early as 1844.

To those already acquainted with quaternions, the first question will naturally be: To what extent are the geometrical methods which are usually called quaternionic peculiar to Hamilton, and to what extent are they common to Grassmann? This is a question which anyone can easily decide for himself. It is only necessary to run one's eye over the equations used by quaternionic writers in the discussion of geometrical or physical subjects, and see how far they necessarily involve the idea of the quaternion, and how far they would be intelligible to one understanding the functions $\text{S}\alpha \beta$ and $\text{V}\alpha \beta,$ but having no conception of the quaternion $\alpha\beta,$ or at least could be made so by trifling changes of notation, as by writing $\text{S}$ or $\text{V}$ in places where they would not affect the value of the expressions. For such a test the examples and illustrations in treatises on quaternions would be manifestly inappropriate, so far as they are chosen to illustrate quaternionic principles, since the object may influence the form of presentation. But we may use any discussion of geometrical or physical subjects, where the writer is free to choose the form most suitable to the subject. I myself have used the chapters and sections in Prof. Tait's \textit{Quaternions} on the following subjects: Geometry of the straight line and plane, the sphere and cyclic cone, surfaces of the second degree, geometry of curves and surfaces, kinematics, statics and kinetics of a rigid system, special kinetic problems, geometrical and physical optics, electrodynamics, general expressions for the action between linear elements, application of $\nabla$ to certain physical analogies, pp.~\Go{g2-160}{160}--371, except the examples (not worked out) at the close of the chapters.

Such an examination will show that for the most part the methods of representing spatial relations used by quaternionic writers are common to the systems of Hamilton and Grassmann. To an extent comparatively limited, cases will be found in which the quaternionic idea forms an essential element in the signification of the equations.

The question will then arise with respect to the comparatively limited field which is the peculiar property of Hamilton, How important\Pg{g2-163}{163} are the advantages to be gained by the use of the quaternion? This question, unlike the preceding, is one into which a personal equation will necessarily enter. Everyone will naturally prefer the methods with which he is most familiar; but I think that it may be safely affirmed that in the majority of cases in this field the advantage derived from the use of the quaternion is either doubtful or very trifling. There remains a residuum of cases in which a substantial advantage is gained by the use of the quaternionic method. Such cases, however, so far as my own observation and experience extend, are very exceptional. If a more extended and careful inquiry should show that they are ten times as numerous as I have found them, they would still be exceptional.

We have now to inquire what we find in the \textit{Ausdehnungslehre} in the way of a geometrical algebra, that is wanting in quaternions. In addition to an algebra of vectors, the \textit{Ausdehnungslehre} affords a system of geometrical algebra in which the point is the fundamental element, and which for convenience I shall call Grassmann's algebra of points. In this algebra we have first the addition of points, or quantities located at points, which may be explained as follows. The equation
\[a\text{A} + b\text{B} + c\text{C} + \text{etc.} = e\text{E} + f\text{F} + \text{etc.,}\]
in which the capitals denote points, and the small letters scalars (or ordinary algebraic quantities), signifies that
\[a + b + c + \text{etc.} = e + f + \text{etc.,}\]
and also that the centre of gravity of the weights $a$, $b$, $c,$ etc., at the points $\text{A, B, C,}$ etc., is the same as that of the weights $e$, $f,$ etc., at the points $\text{E, F,}$ etc. (It will be understood that negative weights are allowed as well as positive.) The equation is thus equivalent to four equations of ordinary algebra. In this Grassmann was anticipated by Möbius (\textit{Barycentrischer Calcul}, 1827).

We have next the addition of finite straight lines, or quantities located in straight lines (\textit{Liniengrössen}). The meaning of the equation $\text{AB} + \text{CD} + \text{etc.} = \text{EF} + \text{GH} + \text{etc.}$ will perhaps be understood most readily, if we suppose that each member represents a system of forces acting on a rigid body. The equation then signifies that the two systems are equivalent. An equation of this form is therefore equivalent to six ordinary equations. It will be observed that the \textit{Liniengrössen} $\text{AB}$ and $\text{CD}$ are not simply vectors; they have not merely length and direction, but they are also located each in a given line, although their position within those lines is immaterial. In Clifford's terminology, $\text{AB}$ is a \textit{rotor}, $\text{AB} + \text{CD}$ a \textit{motor}. In the language of Prof. Ball's \textit{Theory of Screws}, $\text{AB} + \text{CD}$ represents either a \textit{twist} or a \textit{wrench}.

\Pg{g2-164}{164}We have next the addition of plane surfaces (\textit{Plangrössen}). The equation
\[\text{ABC} + \text{DEF} + \text{GHI} = \text{JKL}\]
signifies that the plane $\text{JKL}$ passes through the point common to the planes $\text{ABC, DEF,}$ and $\text{GHI,}$ and that the projection by parallel lines of the triangle $\text{JKL}$ on any plane is equal to the sum of the projections of $\text{ABC, DEF,}$ and $\text{GHI}$ on the same plane, the areas being taken positively or negatively according to the cyclic order of the projected points. This makes the equation equivalent to four ordinary equations.

Finally, we have the addition of volumes, as in the equation
\[\text{ABCD} + \text{EFGH} = \text{IJKL},\]
where there is nothing peculiar, except that each term represents the six-fold volume of the tetrahedron, and is to be taken positively or negatively according to the relative position of the points.

We have also multiplications as follows: The line (\textit{Liniengrösse}) $\text{AB}$ is regarded as the product of the points $\text{A}$ and $\text{B}.$ The \textit{Plangrösse} $\text{ABC,}$ which represents the double area of the triangle, is regarded as the product of the three points $\text{A, B,}$ and $\text{C},$ or as the product of the line $\text{AB}$ and the point $\text{C},$ or of $\text{BC}$ and $\text{A},$ or indeed of $\text{BA}$ and $\text{C}.$ The volume $\text{ABCD},$ which represents six times the tetrahedron, is regarded as the product of the points $\text{A, B, C,}$ and $\text{D},$ or as the product of the point $\text{A}$ and the \textit{Plangrösse} $\text{BCD},$ or as the product of the lines $\text{AB}$ and $\text{BC},$ etc., etc.

This does not exhaust the wealth of multiplicative relations which Grassmann has found in the very elements of geometry. The following products are called \textit{regressive}, as distinguished from the \textit{progressive}, which have been described. The product of the \textit{Plangrössen} $\text{ABC}$ and $\text{DEF}$ is a part of the line in which the planes $\text{ABC}$ and $\text{DEF}$ intersect, which is equal in numerical value to the product of the double areas of the triangles $\text{ABC}$ and $\text{DEF}$ multiplied by the sine of the angle made by the planes. The product of the \textit{Liniengrösse} $\text{AB}$ and the \textit{Plangrösse} $\text{CDE}$ is the point of intersection of the line and the plane with a numerical coefficient representing the product of the length of the line and the double area of the triangle multiplied by the sine of the angle made by the line and the plane. The product of three \textit{Plangrössen} is consequently the point common to the three planes with a certain numerical coefficient. In plane geometry we have a regressive product of two \textit{Liniengrössen}, which gives the point of intersection of the lines with a certain numerical coefficient.

The fundamental operations relating to the point, line, and plane are thus translated into analysis by multiplications. The immense flexibility and power of such an analysis will be appreciated by
\Pg{g2-165}{165}anyone who considers what generalized multiplication in connection with additive relations has done in other fields, as in quaternions, or in the theory of matrices, or in the algebra of logic. For a single example, if we multiply the equation
\[\text{AB} + \text{CD} + \text{etc.} = \text{EF} + \text{GH} + \text{etc.}\]
by $\text{PQ}$ ($\text{P}$ and $\text{Q}$ being any two points), we have
\[\text{ABPQ} + \text{CDPQ} + \text{etc.} = \text{EFPQ} + \text{GHPQ} + \text{etc.,}\]
which will be recognised as expressing an important theorem of statics.

The field in which Grassmann's algebra of points, as distinguished from his algebra of vectors, finds its especial application and utility is nearly coincident with that in which, when we use the methods of ordinary algebra, tetrahedral or anharmonic coordinates are more appropriate than rectilinear. In fact, Grassmann's algebra of points may be regarded as the application of the methods of multiple algebra to the notions connected with tetrahedral coordinates, just as his or Hamilton's algebra of vectors may be regarded as the application of the methods of multiple algebra to the notions connected with rectilinear coordinates. These methods, however, enrich the field to which they are applied with new notions. Thus the notion of the coordinates of a line in space, subsequently introduced by Plücker, was first given in the \textit{Ausdehnungslehre} of 1844. It should also be observed that the utility of a multiple algebra when it takes the place of an ordinary algebra of four coordinates, is very much greater than when it takes the place of three coordinates, for the same reason that a multiple algebra taking the place of three coordinates is very much more useful than one taking the place of two. Grassmann's algebra of points will always command the admiration of geometers and analysts, and furnishes an instrument of marvellous power to the former, and in its general form, as applicable to space of any number of dimensions, to the latter. To the physicist an algebra of points is by no means so indispensable an instrument as an algebra of vectors.

Grassmann's algebra of vectors, which we have described as coincident with a part of Hamilton's system, is not really anything separate from his algebra of points, but constitutes a part of it, the vector arising when one point is subtracted from another. Yet it constitutes a whole, complete in itself, and we may separate it from the larger system to facilitate comparison with the methods of Hamilton.

We have, then, as geometrical algebras published in 1844, an algebra of vectors common to Hamilton and Grassmann, augmented on Hamilton's side by the quaternion, and on Grassmann's by his algebra of points. This statement should be made with the
\Pg{g2-166}{166}reservation that the \textit{addition} both of vectors and of points had been given by earlier writers.

In both systems as finally developed we have the linear vector function, the theory of which is identical with that of strains and rotations. In Hamilton's system we have also the linear quaternion function, and in Grassmann's the linear function applied to the quantities of his algebra of points. This application gives those transformations in which projective properties are preserved, the doctrine of reciprocal figures or principle of duality, etc. (Grassmann's theory of the linear function is, indeed, broader than this, being coextensive with the theory of matrices; but we are here considering only the geometrical side of the theory.)

In his earliest writings on quaternions, Hamilton does not discuss the linear function. In his \textit{Lectures on Quaternions} (1853), he treats of the inversion of the linear vector function, as also of the linear quaternion function, and shows how to find the latent roots of the vector function, with the corresponding axes for the case of real and unequal roots. He also gives a remarkable equation, the \textit{symbolic cubic}, which the functional symbol must satisfy. This equation is a particular case of that which is given in Prof. Cayley's classical \textit{Memoir on the Theory of Matrices} (1858), and which is called by Prof. Sylvester the Hamilton-Cayley equation. In his \textit{Elements of Quaternions} (1866), Hamilton extends the symbolic equation to the quaternion function.

In Grassmann, although the linear function is mentioned in the first \textit{Ausdehnungslehre}, we do not find so full a discussion of the subject until the second \textit{Ausdehnungslehre} (1862), where he discusses the latent roots and axes, or what corresponds to axes in the general theory, the whole discussion relating to matrices of any order. The more difficult cases are included, as that of a strain in which all the roots are real, but there is only one axis or unchanged direction. On the formal side he shows how a linear function may be represented by a quotient or sum of quotients, and by a sum of products, \textit{Lückenausdruck}.

More important, perhaps, than the question when this or that theorem was first published is the question where we first find those notions and notations which give the key to the algebra of linear functions, or the algebra of matrices, as it is now generally called. In vol.~xxxi, p.~35, of \textit{Nature}, Prof. Sylvester speaks of Cayley's ``ever-memorable'' \textit{Memoir on Matrices} as constituting ``a second birth of Algebra, its avatar in a new and glorified form,'' and refers to a passage in his \textit{Lectures on Universal Algebra}, from which, I think, we are justified in inferring that this characterization of the memoir is largely due to the fact that it is there shown how matrices
\Pg{g2-167}{167}may be treated as extensive quantities, capable of addition as well as of multiplication. This idea, however, is older than the memoir of 1858. The \textit{Lückenausdruck}, by which the matrix is expressed as a sum of a kind of products (\textit{lückenhaltig}, or open), is described in a note at the end of the first \textit{Ausdehnungslehre}. There we have the matrix given not only as a sum, but as a sum of products, introducing a multiplicative relation entirely different from the ordinary multiplication of matrices, and hardly less fruitful, but not lying nearly so near the surface as the relations to which Prof. Sylvester refers. The key to the theory of matrices is certainly given in the first \textit{Ausdehnungslehre}, and if we call the birth of matricular analysis the second birth of algebra, we can give no later date to this event than the memorable year of 1844.

The immediate occasion of this communication is the following passage in the preface to the third edition of Prof. Tait's \textit{Quaternions}:

``Hamilton not only published his theory complete, the year before the first (and extremely imperfect) sketch of the \textit{Ausdehnungslehre} appeared; but had given ten years before, in his protracted study of Sets, the very processes of external and internal multiplication (corresponding to the Vector and Scalar parts of a product of two vectors) which have been put forward as specially the property of Grassmann.''

For additional information we are referred to art. ``Quaternions,'' \textit{Encyc. Brit.}, where we read respecting the first \textit{Ausdehnungslehre}:

``In particular two species of multiplication (`inner' and `outer') of directed lines in one plane were given. The results of these two kinds of multiplication correspond respectively to the numerical and the directed parts of Hamilton's quaternion product. But Grassmann distinctly states in his preface that he had not had leisure to extend his method to angles in space. . . . But his claims, however great they may be, can in no way conflict with those of Hamilton, whose mode of multiplying \textit{couples} (in which the `inner' and `outer' multiplication are essentially involved) was produced in 1833, and whose quaternion system was completed and published before Grassmann had elaborated for press even the rudimentary portions of his own system, in which the veritable difficulty of the whole subject, the application to angles in space, had not even been attacked.''

I shall leave the reader to judge of the accuracy of the general terms used in these passages in comparing the first \textit{Ausdehnungslehre} with Hamilton's system as published in 1843 or 1844. The specific statements respecting Hamilton and Grassmann require an answer.

It must be Hamilton's \textit{Theory of Conjugate Functions or Algebraic Couples} (read to the Royal Irish Academy, 1833 and 1835, and published in vol.~xvii of the \textit{Transactions}) to which reference is made in the statements concerning his ``protracted study of Sets'' and
\Pg{g2-168}{168}``mode of multiplying \textit{couples}.'' But I cannot find anything like Grassmann's external or internal multiplication in this memoir, which is concerned, as the title pretty clearly indicates, with the theory of the complex quantities of ordinary algebra.

It is difficult to understand the statements respecting the \textit{Ausdehnungslehre}, which seem to imply that Grassmann's two kinds of multiplication were subject to some kind of limitation to a plane. The external product is not limited in the first \textit{Ausdehnungslehre} even to three dimensions. The internal, which is a comparatively simple matter, is mentioned in the first \textit{Ausdehnungslehre} only in the preface, where it is defined, and placed beside the external product as relating to directed lines. There is not the least suggestion of any difference in the products in respect to the generality of their application to vectors.

The misunderstanding seems to have arisen from the following sentence in Grassmann's preface: ``And in general, in the consideration of angles in space, difficulties present themselves, for the complete (\textit{allseitig}) solution of which I have not yet had sufficient leisure.'' It is not surprising that Grassmann should have required more time for the development of some parts of his system, when we consider that Hamilton, on his discovery of quaternions, estimated the time which he should wish to devote to them at ten or fifteen years (see his letter to Prof. Tait in the \textit{North British Review} for September 1866), and actually took several years to prepare for the press as many pages as Grassmann had printed in 1844. But any speculation as to the questions which Grassmann may have had principally in mind in the sentence quoted, and the particular nature of the difficulties which he found in them, however interesting from other points of view, seems a very precarious foundation for a comparison of the systems of Hamilton and Grassmann as published in the years 1843--44. Such a comparison should be based on the positive evidence of doctrines and methods actually published.

Such a comparison I have endeavoured to make, or rather to indicate the basis on which it may be made, so far as systems of geometrical algebra are concerned. As a contribution to analysis in general, I suppose that there is no question that Grassmann's system is of indefinitely greater extension, having no limitation to any particular number of dimensions.
\PaperH{g2-paper-9}{\Pg{g2-169}{169}IX.}{QUATERNIONS AND THE ALGEBRA OF VECTORS.}{First printed in \textit{Nature}, vol.~47, pp.~463, 464 (March 16, 1893).}

\textsc{In} a recent number of \textit{Nature} [vol.~47, p.~151], Mr. McAulay puts certain questions to Mr. Heaviside and to me, relating to a subject of such importance as to justify an answer somewhat at length. I cannot of course speak for Mr. Heaviside, although I suppose that his views are not very different from mine on the most essential points, but even if he shall have already replied before this letter can appear, I shall be glad to add whatever of force may belong to independent testimony.

Mr. McAulay asks: ``What is the \textit{first} duty of the physical vector analyst \textit{quâ} physical vector analyst?'' The answer is not doubtful. It is to present the subject in such a form as to be most easily acquired, and most useful when acquired.

In regard to the slow progress of such methods towards recognition and use by physicists and others, which Mr. McAulay deplores, it does not seem possible to impute it to any want of uniformity of notation. I doubt whether there is any modern branch of mathematics which has been presented for so long a time with a greater uniformity of notation than quaternions.

What, then, is the cause of the fact which Mr. McAulay and all of us deplore? It is not far to seek. We need only a glance at the volumes in which Hamilton set forth his method. No wonder that physicists and others failed to perceive the possibilities of simplicity, perspicuity, and brevity which were contained in a system presented to them in ponderous volumes of 800 pages. Perhaps Hamilton may have intended these volumes as a sort of \textit{thesaurus}, and we should look to his shorter papers for a compact account of his method. But if we turn to his earlier papers on Quaternions in the \textit{Philosophical Magazine}, in which principally he introduced the subject to the notice of his contemporaries, we find them entitled ``On Quaternions; or on a New System of Imaginaries in Algebra,'' and in them we find a great deal about imaginaries, and very little of a vector analysis. To show how slowly the system of vector analysis developed itself in the quaternionic \textit{nidus}, we need only say that the symbols $\text{S}$, $\text{V},$ and $\nabla$ do not appear until two or three years after the discovery of quaternions. In short, it seems to have been
\Pg{g2-170}{170}only a secondary object with Hamilton to express the geometrical relations of vectors,---secondary in time, and also secondary in this, that it was never allowed to give shape to his work.

But this relates to the past. In regard to the present \textit{status}, I beg leave to quote what Mr. McAulay has said on another occasion (see \textit{Phil. Mag.}, June 1892):---``Quaternions differ in an important respect from other branches of mathematics that are studied by mathematicians after they have in the course of years of hard labour laid the foundation of all their future work. In nearly all cases these branches are very properly so called. They each grow out of a definite spot of the main tree of mathematics, and derive their sustenance from the sap of the trunk as a whole. But not so with quaternions. To let these grow in the brain of a mathematician, he must start from the seed as with the rest of his mathematics regarded as a whole. He cannot graft them on his already flourishing tree, for they will die there. They are independent plants that require separate sowing and the consequent careful tending.''

Can we wonder that mathematicians, physicists, astronomers, and geometers feel some doubt as to the value or necessity of something so separate from all other branches of learning? Can that be a natural treatment of the subject which has no relations to any other method, and, as one might suppose from reading some treatises, has only occurred to a single man? Or, at best, is it not discouraging to be told that in order to use the quaternionic method, one must give up the progress which he has already made in the pursuit of his favourite science, and go back to the beginning and start anew on a parallel course?

I believe, however, that if what I have quoted is true of vector methods, it is because there is something fundamentally wrong in the presentation of the subject. Of course, in some sense and to some extent it is and must be true. Whatever is special, accidental, and individual, will die, as it should; but that which is universal and essential should remain as an organic part of the whole intellectual acquisition. If that which is essential dies with the accidental, it must be because the accidental has been given the prominence which belongs to the essential. For myself, I should preach no such doctrine to those whom I wish to convert to the true faith.

In Italy, they say, all roads lead to Rome. In mechanics, kinematics, astronomy, physics, all study leads to the consideration of certain relations and operations. These are the capital notions; these should have the leading parts in any analysis suited to the subject.

If I wished to attract the student of any of these sciences to an algebra for vectors, I should tell him that the fundamental notions of this algebra were exactly those with which he was daily conversant\Pg{g2-171}{171}. I should tell him that a vector algebra is so far from being any one man's production that half a century ago several were already working toward an algebra which should be primarily geometrical and not arithmetical, and that there is a remarkable similarity in the results to which these efforts led (see \textit{Proc. A.A.A.S.} for 1886, pp.~37, ff.) [vol.~II, pp.~\Go{g2-91}{91} ff.]. I should call his attention to the fact that Lagrange and Gauss used the notation $(\alpha \beta \gamma)$ to denote precisely the same as Hamilton by his $\text{S}(\alpha \beta \gamma)$, except that Lagrange limited the expression to unit vectors, and Gauss to vectors of which the length is the secant of the latitude, and I should show him that we have only to give up these limitations, and the expression (in connection with the notion of geometrical addition) is endowed with an immense wealth of transformations. I should call his attention to the fact that the notation $[r_{1}r_{2}],$ universal in the theory of orbits, is identical with Hamilton's $\text{V}(\rho_{1}\rho_{2}),$ except that Hamilton takes the area as a vector, i.e., includes the notion of the direction of the normal to the plane of the triangle, and that with this simple modification (and with the notion of geometrical addition of surfaces as well as of lines) this expression becomes closely connected with the first-mentioned, and is not only endowed with a similar capability for transformation, but enriches the first with new capabilities. In fact, I should tell him that the notions which we use in vector analysis are those which he who reads between the lines will meet on every page of the great masters of analysis, or of those who have probed deepest the secrets of nature, the only difference being that the vector analyst, having regard to the weakness of the human intellect, does as the early painters who wrote beneath their pictures ``This is a tree,'' ``This is a horse.''

I cannot attach quite so much importance as Mr. McAulay to uniformity of notation. That very uniformity, if it existed among those who use a vector analysis, would rather obscure than reveal their connection with the general course of modern thought in mathematics and physics. There are two ways in which we may measure the progress of any reform. The one consists in counting those who have adopted the \textit{shibboleth} of the reformers; the other measure is the degree in which the community is imbued with the essential principles of the reform. I should apply the broader measure to the present case, and do not find it quite so bad as Mr. McAulay does.

Yet the question of notations, although not the vital question, is certainly important, and I assure Mr. McAulay that reluctance to make unnecessary innovations in notation has been a very powerful motive in restraining me from publication. Indeed my pamphlet on \textit{Vector Analysis}, which has excited the animadversion of quaternionists, was never formally published, although rather widely
\Pg{g2-172}{172}distributed, so long as I had copies to distribute, among those who I thought might be interested in the subject. I may say, however, since I am called upon to defend my position, that I have found the notations of that pamphlet more flexible than those generally used. Mr. McAulay, at least, will understand what I mean by this, if I say that some of the relations which he has thought of sufficient importance to express by means of special devices (see \textit{Proc. R.S.E.} for 1890--91), may be expressed at least as briefly in the notations which I have used, and without special devices. But I should not have been satisfied for the purposes of my pamphlet with any notation which should suggest even to the careless reader any connection with the notion of the quaternion. For I confess that one of my objects was to show that a system of vector analysis does not require any support from the notion of the quaternion, or, I may add, of the imaginary in algebra.

I should hardly dare to express myself with so much freedom, if I could not shelter myself behind an authority which will not be questioned.

I do not see that I have done anything very different from what the eminent mathematician upon whom Hamilton's mantle has fallen has been doing, it would seem, unconsciously. Contrast the system of quaternions, which he has described in his sketch of Hamilton's life and work in the \textit{North British Review} for September, 1866, with the system which he urges upon the attention of physicists in the \textit{Philosophical Magazine} in 1890. In 1866 we have a great deal about imaginaries, and nearly as much about the quaternion. In 1890 we have nothing about imaginaries, and little about the quaternion. Prof. Tait has spoken of the calculus of quaternions as throwing off in the course of years its early Cartesian trammels. I wonder that he does not see how well the progress in which he has led may be described as throwing off the yoke of the quaternion. A characteristic example is seen in the use of the symbol $\nabla.$ Hamilton applies this to a vector to form a quaternion, Tait to form a linear vector function. But while breathing a new life into the formulæ of quaternions, Prof. Tait stands stoutly by the letter.

Now I appreciate and admire the generous loyalty toward one whom he regards as his master, which has always led Prof. Tait to minimise the originality of his own work in regard to quaternions, and write as if everything was contained in the ideas which flashed into the mind of Hamilton at the classic Brougham Bridge. But not to speak of other claims of historical justice, we owe duties to our scholars as well as to our teachers, and the world is too large, and the current of modern thought is too broad, to be confined by the \textit{ipse dixit} even of a Hamilton.
\PaperH{g2-paper-10}{\Pg{g2-173}{173}X.}{QUATERNIONS AND VECTOR ANALYSIS.}{First printed in \textit{Nature}, vol.~48, pp.~364--367 (August 17, 1893).}

\textsc{In} a paper by Prof. C. G. Knott on ``Recent Innovations in Vector Theory,'' of which an abstract has been given in \textit{Nature} (vol.~xlvii, pp.~590--593; see also a minor abstract on p.~287), the doctrine that the quaternion affords the only sufficient and proper basis for vector analysis is maintained by arguments based so largely on the faults and deficiencies which the author has found in my pamphlet, \textit{Elements of Vector Analysis}, as to give to such faults an importance which they would not otherwise possess, and to make some reply from me necessary, if I would not discredit the cause of non-quaternionic vector analysis. Especially is this true in view of the warm commendation and endorsement of the paper, by Prof. Tait, which appeared in \textit{Nature} somewhat earlier (p.~225).

The charge which most requires a reply is expressed most distinctly in the minor abstract, viz., ``that in the development of his dyadic notation, Prof. Gibbs, being forced to bring the quaternion in, logically condemned his own position.'' This was incomprehensible to me until I received the original paper, where I found the charge specified as follows: ``Although Gibbs gets over a good deal of ground without the explicit recognition of the complete product, which is the difference of his `skew' and `direct' products, yet even he recognises in plain language the versorial character of a vector, brings in the quaternion whose vector is the difference of a linear vector function and its conjugate, and does not hesitate to use the accursed thing itself in certain line, surface, and volume integrals'' (\textit{Proc. R.S.E.}, Session 1892--3, p.~236). These three specifications I shall consider in their inverse order, premising, however, that the \textit{epitheta ornantia} are entirely my critic's.

The last charge is due entirely to an inadvertence. The integrals referred to are those given at the close of the major abstract in \textit{Nature} (p.~593). My critic, in his original paper, states quite correctly that, according to my definitions and notations, they should represent dyadics. He multiplies them into a vector, introducing the vector under the integral sign, as is perfectly proper, provided, of course, that the vector is constant. But failing to observe this restriction,
\Pg{g2-174}{174}evidently through inadvertence, and finding that the resulting equations (thus interpreted) would not be true, he concludes that I must have meant something else by the original equations. Now, these equations will hold if interpreted in the quaternionic sense, as is, indeed, a necessary consequence of their holding in the dyadic sense, although the converse would not be true. My critic was thus led, in consequence of the inadvertence mentioned, to suppose that I had departed from my ordinary usage and my express definitions, and had intended the products in these integrals to be taken in the quaternionic sense. This is the sole ground for the last charge.

The second charge evidently relates to the notations $\Phi_{\text{S}}$ and $\Phi_{\times}$ (see \textit{Nature}, vol.~xlvii, p.~592). It is perfectly true that I have used a scalar and a vector connected with the linear vector operator, which, if combined, would form a quaternion. I have not thus combined them. Perhaps Prof. Knott will say that since I use both of them it matters little whether I combine them or not. If so I heartily agree with him.

The first charge is a little vague. I certainly admit that vectors may be used in connection with and to represent rotations I have no objection to calling them in such cases \textit{versorial}. In that sense Lagrange and Poinsot, for example, used versorial vectors. But what has this to do with quaternions? Certainly Lagrange and Poinsot were not quaternionists.

The passage in the major abstract in \textit{Nature} which most distinctly charges me with the use of the quaternion is that in which a certain expression which I use is said to represent the quaternion operator $q( \, \, \, )q^{-1}$ (vol.~xlvii, p.~592). It would be more accurate to say that my expression and the quaternionic expression represent the same operator. Does it follow that I have used a quaternion? Not at all. A quaternionic expression may represent a number. Does everyone who uses any expression for that number use quaternions? A quaternionic expression may represent a vector. Does everyone who uses any expression for that vector use quaternions? A quaternionic expression may represent a linear vector operator. If I use an expression for that linear vector operator do I therefore use quaternions? My critic is so anxious to prove that I use quaternions that he uses arguments which would prove that quaternions were in common use before Hamilton was born.

So much for the alleged use of the quaternion in my pamphlet. Let us now consider the faults and deficiencies which have been found therein and attributed to the want of the quaternion. The most serious criticism in this respect relates to certain integrating operators, which Prof. Tait unites with Prof. Knott in ridiculing. As definitions are wearisome, I will illustrate the use of the terms and notations
\Pg{g2-175}{175}which I have used by quoting a sentence addressed to the British Association a few years ago. The speaker was Lord Kelvin.

``Helmholtz first solved the problem---Given the spin in any case of liquid motion, to find the motion. His solution consists in finding the potentials of three ideal distributions of gravitational matter having densities respectively equal to $1 / \pi$ of the rectangular components of the given spin; and, regarding for a moment these potentials as rectangular components of velocity in a case of liquid motion, taking the spin in this motion as the velocity in the required motion'' (\textit{Nature}, vol.~xxxviii, p.~569).

In the terms and notations of my pamphlet the problem and solution may be thus expressed:

Given the curl in any case of liquid motion---to find the motion.

The required velocity is $1 / 4\pi$ of the curl of the potential of the given curl.

Or, more briefly---The required velocity is $\frac{1}{4\pi}$ of the Laplacian of the given curl.

Or in purely analytical form---Required $\omega$ in terms of $\nabla \times \omega,$ when $\nabla . \omega = 0.$

Solution: \quad{} $\omega = 1 / 4 \pi \nabla \times \text{Pot } \nabla \times \omega = 1/4\pi \text{Lap } \nabla \times \omega.$

(The Laplacian expresses the result of an operation like that by which magnetic force is calculated from electric currents distributed in space. This corresponds to the second form in which Helmholtz expressed his result.)

To show the incredible rashness of my critics, I will remark that these equations are among those of which it is said in the original paper (\textit{Proc. R.S.E.}, Session 1892--93, p.~225), ``Gibbs gives a good many equations---theorems I suppose they ape at being.'' I may add that others of the equations thus characterized are associated with names not less distinguished than that of Helmholtz. But that to which I wish especially to call attention is that the terms and notations in question express exactly the notions which physicists want to use.

But we are told (\textit{Nature}, vol.~xlvii, p.~287) that these integrating operators ($\text{Pot, Lap}$) are best expressed as inverse functions of $\nabla.$ To see how utterly inadequate the Nabla would have been to express the idea, we have only to imagine the exclamation points which the members of the British Association would have looked at each other if the distinguished speaker had said:

Helmholtz first solved the problem---Given the Nabla of the velocity in any case of liquid motion, to find the velocity. His solution was that the velocity was the Nabla of the inverse square of Nabla of the Nabla of the velocity. Or, that the velocity was the inverse Nabla of the Nabla of the velocity.

\Pg{g2-176}{176}Or, if the problem and solution had been written thus: Required $\omega$ in terms of $\nabla \omega$ when $\text{S}\nabla \omega = 0.$

Solution: \quad{} $\omega = \nabla \nabla^{-2} \nabla \omega = \nabla^{-1}\nabla \omega.$

My critic has himself given more than one example of the unfitness of the inverse Nabla for the exact expression of thought. For example, when he says that I have taken ``eight distinct steps to prove two equations, which are special cases of
\[\nabla^{-2}\nabla^2 u = u,\text{''}\]
I do not quite know what he means. If he means that I have taken eight steps to prove Poisson's Equation (which certainly is not expressed by the equation cited, although it may perhaps be associated with it in some minds), I will only say that my proof is not very long, especially as I have aimed at greater rigor than is usually thought necessary. I cannot, however, compare my demonstration with that of quaternionic writers, as I have not been able (doubtless on account of insufficient search) to find any such.

To show how little foundation there is for the charge that the deficiencies of my system require to be pieced out by these integral operators, I need only say that if I wished to economise operators I might give up $\text{New, Lap,}$ and $\text{Max,}$ writing for them $\nabla \text{Pot, } \nabla \times \text{Pot, }$ and $\nabla . \text{Pot, }$ and if I wished further to economise in what costs so little, I could give up the potential also by using the notation $(\nabla . \nabla)^{-1}$ or $\nabla^{-2}.$ That is, I could have used this notation without greater sacrifice of precision than quaternionic writers seem to be willing to make. I much prefer, however, to avoid these inverse operators as essentially indefinite.

Nevertheless---although my critic has greatly obscured the subject by ridiculing operators, which I beg leave to maintain are not worthy of ridicule, and by thoughtlessly asserting that it was necessary for me to use them, whereas they are only necessary for me in the sense in which something of the kind is necessary for the quaternionist also, if he would use a notation irreproachable on the score of exactness---I desire to be perfectly candid. I do not wish to deny that the relations connected with these notations appear a little more simple in the quaternionic form. I had, indeed, this subject principally in mind when I said two years ago in \textit{Nature} (vol.~xliii, p.~512) [vol.~II, p.~\Go{g2-158}{158}]: ``There are a few formulæ in which there is a trifling gain in compactness in the use of the quaternion.'' Let us see exactly how much this advantage amounts to.

There is nothing which the most rigid quaternionist need object to in the notation for the potential, or indeed for the Newtonian. These represent respectively the operations by which the potential or the force of gravitation is calculated from the density of matter. A quaternionist would, however, apply the operator $New$ not only to a
\Pg{g2-177}{177}scalar, as I have done, but to a vector also. The vector part of $\text{New } \omega$ (construed in the quaternionic sense) would be exactly what I have represented by $\text{Lap } \omega,$ and the scalar part, taken negatively, would be exactly what I have represented by $\text{Max } \omega.$ The quaternionist has here a slight economy in notations, which is of less importance, since all the operators---$\text{New, Lap, Max,}$---may be expressed without ambiguity in terms of the potential, which is therefore the only one necessary for the exact expression of thought.

But what are the formulæ which it is necessary for one to remember who uses my notations? Evidently only those which contain the operator $Pot.$ For all the others are derived from these by the simple substitutions
\[\begin{aligned} \text{New} & = \nabla \text{Pot,}\\ \text{Lap} & = \nabla \times \text{Pot,}\\ \text{Max} & = \nabla . \text{Pot.} \end{aligned}\]
Whether one is quaternionist or not, one must remember Poisson's Equation, which I write
\[\nabla . \nabla \text{Pot } \omega = -4\pi \omega,\]
and in quaternionic might be written
\[\nabla^2 \text{Pot } \omega = 4\pi \omega.\]
If $\omega$ is a vector, in using my equations one has also to remember the general formulæ,
\[\nabla . \nabla \omega = \nabla \nabla . \omega - \nabla \times \nabla \times \omega\]
which as applied to the present case may be united with the preceding in the three-membered equation,
\[\nabla . \nabla \text{Pot } \omega = \nabla \nabla . \text{Pot } \omega - \nabla \times \nabla \times \text{Pot } \omega = -4\pi\omega.\]
This single equation is absolutely all that there is to burden the memory of the student, except that the symbols of differentiation ($\nabla$, $\nabla \times$, $\nabla.$) may be placed indifferently before or after the symbol for the potential, and that if we choose we may substitute as above $New$ for $\nabla \text{Pot,}$ etc. Of course this gives a good many equations, which on account of the importance of the subject (as they might almost be said to give the mathematics of the electro-magnetic field) I have written out more in detail than might seem necessary. I have also called the attention of the student to many things, which perhaps he might be left to himself to see. Prof. Knott says that the quaternionist obtains similar equations by the simplest transformations. He has failed to observe that the same is true in my \textit{Vector Analysis}, when once I have proved Poisson's Equation. Perhaps he takes his model of brevity from Prof. Tait, who simplifies the subject, I believe, in his treatise on Quaternions, by taking this theorem for granted.

Nevertheless, since I am forced so often to disagree with Prof. Knott, I am glad to agree with him when I can. He says in his
\Pg{g2-178}{178}original paper (p.~226), ``No finer argument in favour of the real quaternion vector analysis can be found than in the tangle and the jangle of sections 91 to 104 in the \textit{Elements of Vector Analysis}.'' Now I am quite ready to plead guilty to the tangle. The sections mentioned, as is sufficiently evident to the reader, were written at two different times, sections 102--104 being an addition after a couple of years. The matter of these latter sections is not found in its natural place, and the result is well enough characterised as a \textit{tangle}. It certainly does credit to the conscientious study which Prof. Knott has given to my pamphlet, that he has discovered that there is a violent dislocation of ideas just at this point. For such a fault of composition I have no sufficient excuse to offer, but I must protest against its being made the ground of any broad conclusions in regard to the fundamental importance of the quaternion.

Prof. Knott next proceeds to criticise---or at least to ridicule---my treatment of the linear vector function, with respect to which we read in the abstract:---``As developed in the pamphlet, the theory of the dyadic goes over much the same ground as is traversed in the last chapter of Kelland and Tait's \textit{Introduction to Quaternions}. With the exception of a few of those lexicon products, for which Prof. Gibbs has such an affection, there is nothing of real value added to our knowledge of the linear vector function.'' It would not, I think, be difficult to show some inaccuracy in my critic's characterisation of the real content of this part of my pamphlet. But as algebra is a formal science, and as the whole discussion is concerning the best form of representing certain kinds of relations, the important question would seem to be whether there is anything of \textit{formal} value in my treatment of the linear vector function.

Now Prof. Knott distinctly characterises in half a dozen words the difference in the spirit and method of my treatment of this subject from that which is traditional among quaternionists, when he says of what I have called dyadics---``these are not quantities, but operators'' (\textit{Nature}, vol.~xlvii, p.~592). I do not think that I applied the word quantity to the dyadics, but Prof. Knott recognised that I treated them as quantities---not, of course, as the quantities of arithmetic, or of ordinary algebra, but as quantities in the broader sense, in which, for example, quaternions are called quantities. The fact that they may be operators does not prevent this. Just as in grammar verbs may be taken as substantives, viz., in the infinitive mood, so in algebra operators---especially such as are capable of quantitative variation---may be regarded as quantities when they are made the subject of algebraic comparison or operation. Now I would not say that it is necessary to treat every kind of operator as quantity, but I certainly think that one so important as the linear vector operator, and one
\Pg{g2-179}{179}which lends itself so well to such broader treatment, is worthy of it. Of course, when vectors are treated by the methods of ordinary algebra, linear vector operators will naturally be treated by the same methods, but in an algebra formed for the sake of expressing the relations between vectors, and in which vectors are treated as multiple quantities, it would seem an incongruity not to apply the methods of multiple algebra also to the linear vector operator.

The dyadic is practically the linear vector operator regarded as quantity. More exactly it is the multiple quantity of the ninth order which affords various operators according to the way in which it is applied. I will not venture to say what ought to be included in a treatise on quaternions, in which, of course, a good many subjects would have claims prior to the linear vector operator; but for the purposes of my pamphlet, in which the linear vector operator is one of the most important topics, I cannot but regard a treatment like that in Hamilton's \textit{Lectures}, or \textit{Elements}, as wholly inadequate \textit{on the formal side}. To show what I mean, I have only to compare Hamilton's treatment of the quaternion and of the linear vector operator with respect to notations. Since quaternions have been identified with matrices, while the linear vector operator evidently belongs to that class of multiple quantities, it seems unreasonable to refuse to the one those notations which we grant to the other. Thus, if the quaternionist has $e^{q}$, $\log q$, $\sin q$, $\cos q,$ why should not the vector analyst have $e^{\Phi}$, $\log \Phi$, $\sin \Phi$, $\cos \Phi,$ where $\Phi$ represents a linear vector operator? I suppose the latter are at least as useful to the physicist. I mention these notations first, because here the analogy is most evident. But there are other cases far more important, because more elementary, in which the analogy is not so near the surface, and therefore the difference in Hamilton's treatment of the two kinds of multiple quantity not so evident. We have, for example, the tensor of the quaternion, which has the important property represented by the equation: $\text{T}(qr) = \text{T}q\text{T}r.$

There is a scalar quantity related to the linear vector operator, which I have represented by the notation $\left\vert \Phi \right\vert$ and called the \textit{determinant} of $\Phi.$ It is in fact the determinant of the matrix by which $\Phi$ may be represented, just as the square of the tensor of $q$ (sometimes called the \textit{norm} of $q$) is the determinant of the matrix by which $q$ may be represented. It may also be defined as the product of the latent roots of $\Phi,$ just as the square of the tensor of $q$ might be defined as the product of the latent roots of $q.$ Again, it has the property represented by the equation
\[\left\vert \Phi . \Psi \right\vert = \left\vert \Phi \right\vert \left\vert \Psi \right\vert\]
which corresponds exactly with the preceding equation with both sides squared.

\Pg{g2-180}{180}There is another scalar quantity connected with the quaternion and represented by the notation $\text{S}q.$ It has the important property expressed by the equation,
\[\text{S}(qrs) = \text{S}(rsq) = \text{S}(sqr),\]
and so for products of any number of quaternions, in which the cyclic order remains unchanged. In the theory of the linear vector operator there is an important quantity which I have represented by the notation $\Phi_{\text{S}},$ and which has the property represented by the equation
\[(\Phi . \Psi . \Omega)_{\text{S}} = (\Psi . \Omega . \Phi)_{\text{S}} = (\Omega . \Phi . \Psi)_{\text{S}},\]
where the number of the factors is as before immaterial. $\Phi_{\text{S}}$ may be defined as the sum of the latent roots of $\Phi,$ just as $2\text{S}q$ may be defined as the sum of the latent roots of $q.$

The analogy of these notations may be further illustrated by comparing the equations
\[\text{T}(e^{q}) = e^{\text{S}q}\]
and
\[\left\vert e^{\Phi} \right\vert = e^{\Phi_{\text{S}}}.\]

I do not see why it is not as reasonable for the vector analyst to have notations like $\left\vert \Phi \right\vert$ and $\Phi_{\text{S}},$ as for the quaternionist to have the notations $\text{T}q$ and $\text{S}q.$

This is of course an \textit{argumentum ad quaternionisten}. I do not pretend that it gives the reason why I used these notations, for the identification of the quaternion with a matrix was, I think, unknown to me when I wrote my pamphlet. The real justification of the notations $\left\vert \Phi \right\vert$ and $\Phi_{\text{S}}$ is that they express functions of the linear vector operator \textit{quâ} quantity, which physicists and others have continually occasion to use. And this justification applies to other notations which may not have their analogues in quaternions. Thus I have used $\Phi_{\times}$ to express a vector so important in the theory of the linear vector operator, that it can hardly be neglected in any treatment of the subject. It is described, for example, in treatises as different as Thomson and Tait's \textit{Natural Philosophy} and Kelland and Tait's \textit{Quaternions}. In the former treatise the components of the vector are, of course, given in terms of the elements of the linear vector operator, which is in accordance with the method of the treatise. In the latter treatise the vector is expressed by
\[\text{V}\alpha \alpha ' + \text{V}\beta \beta ' + \text{V}\gamma \gamma '.\]

As this supposes the linear vector operator to be given not by a single letter, but by several vectors, it must be regarded as entirely inadequate by any one who wishes to treat the subject in the spirit of multiple algebra, \textit{i.e.} to use a single letter to represent the linear vector operator.

But my critic does not like the notations $\left\vert \Phi \right\vert, \Phi_{\text{S}}, \Phi_{\times}.$ His ridicule,
\Pg{g2-181}{181}indeed reaches high-water mark in the paragraphs in which he mentions them. Concerning another notation, $\Phi^{\times}_{\times} \Phi$ (defined in \textit{Nature}, vol.~xliii, p.~513) [vol.~II, p.~\Go{g2-160}{160}], he exclaims, ``Thus burden after burden, in the form of new notation, is added apparently for the sole purpose of exercising the faculty of memory.'' He would vastly prefer, it would appear, to write with Hamilton $m\phi '^{-1},$ ``where $m$ represents what the unit volume becomes under the influence of the linear operator.'' But this notation is only apparently compact, since the $m$ requires explanation. Moreover, if a strain were given in what Hamilton calls the standard trinomial form, to write out the formula for the operator on surfaces in that standard form by the use of the expression $m\phi '^{-1}$ would require, it seems to me, ten (if not fifty) times the effort of memory and of ingenuity, which would be required for the same purpose with the use of $\tfrac{1}{2}\Phi^{\times}_{\times} \Phi.$

I may here remark that Prof. Tait's letter of endorsement of Prof. Knott's paper affords a striking illustration of the convenience and flexibility of a notation entirely analogous to $\Phi^{\times}_{\times} \Phi,$ viz., $\Phi : \Phi.$ He gives the form $\text{S}\nabla\nabla_{1} \, \text{S}\sigma \sigma_{1}$ to illustrate the advantage of quaternionic notations in point of brevity. If I understand his notation, this is what I should write $\nabla \sigma : \nabla \sigma.$ (I take for granted that the suffixes indicate that $\nabla$ applies as differential operator to $\sigma,$ and $\nabla_{1}$ to $\sigma_{1},$ $\sigma$ and $\sigma_{1}$ being really identical in meaning, as also $\nabla$ and $\nabla_{1}.$) It will be observed that in my notation one dot unites in multiplication the two $\nabla$'s, and the other the two $\sigma$'s, and that I am able to leave each $\nabla$ where it naturally belongs as differential operator. The quaternionist cannot do this, because the $\nabla$ and $\sigma$ cannot be left together without uniting to form a quaternion, which is not at all wanted. Moreover, I can write $\Phi$ for $\nabla \sigma,$ and $\Phi : \Phi$ for $\nabla \sigma : \nabla \sigma.$ The quaternionist also uses a $\phi,$ which is practically identical with my $\Phi$ (viz., the operator which expresses the relation between $d\sigma$ and $d\rho$), but I do not see how Prof. Knott, who I suppose dislikes $\Phi : \Phi$ as much as $\Phi^{\times}_{\times} \Phi,$ would express $\text{S}\nabla \nabla_{1} \, \text{S}\sigma \sigma_{1}$ in terms of this $\phi.$

It is characteristic of Prof. Knott's view of the subject, that in translating into quaternionic from a dyadic, or operator, as he calls it, he adds in each case an operand. In many cases it would be difficult to make the translation without this. But it is often a distinct advantage to be able to give the operator without the operand. For example, in translating into quaternionic my dyadic or operator $\Phi \times \rho,$ he adds an operand, and exclaims, ``The old thing!'' Certainly, when this expression is applied to an operand, there is no advantage (and no disadvantage) in my notation as compared with the quaternionic. But if the quaternionist wished to express what I would write in the form $(\Phi \times \rho)^{-1},$ or $\left\vert \Phi \times \rho \right\vert,$ or $(\Phi \times \rho)_{\text{S}},$ or $(\Phi \times \rho)_{\times},$ he would, I think, find the operand very much in the way.
\PaperH{g2-paper-11}{\Pg{g2-182}{182}XI.}{ON DOUBLE REFRACTION AND THE DISPERSION OF COLORS IN PERFECTLY TRANSPARENT MEDIA.}{First printed in the \textit{American Journal of Science}, third series, vol.~23, pp.~262--275 (April 1882).}

\Num{g2-11-n1}{1}{S}\textsc{In} calculating the velocity of a system of plane waves of homogeneous light, regarded as oscillating electrical fluxes, in transparent and sensibly homogeneous bodies, whether singly or doubly refracting, we may assume that such a body is a very fine-grained structure, so that it can be divided into parts having their dimensions very small in comparison with the wave-length, each of which may be regarded as entirely similar to every other, while in the interior of each there are wide differences in electrical as in other physical properties. Hence, the average electrical displacement in such parts of the body may be expressed as a function of the time and the coordinates of position by the ordinary equations of wave-motion, while the real displacement at any point will in general differ greatly from that represented by such equations.

It is the object of this paper to investigate the velocity of light in perfectly transparent media which have not the property of circular polarization in a manner which shall take account of this difference between the real displacements and those represented by the ordinary equations of wave-motion. We shall find that this difference will account for the dispersion of colors, without affecting the validity of the laws of Huyghens and Fresnel for double refraction with respect to light of any one color.

In this investigation, it is assumed that the electrical displacements are \textit{solenoidal}, or, in other words, that they are such as not to produce any change in electrical density. The disturbance in the medium is treated as consisting entirely of such electrical displacements and fluxes, and not complicated by any distinctively magnetic phenomena. It might therefore be more accurate to call the theory (as here developed) \textit{electrical} rather than \textit{electromagnetic}. The latter term is nevertheless retained in accordance with general usage, and with that of the author of the theory.

Since the velocity which we are seeking is equal to the wave-length divided by the period of oscillation, the problem reduces to finding the ratio of these quantities, and may be simplified in some respects
\Pg{g2-183}{183}by supposing that we have to do with a system of stationary waves. That the relation of the wave-length and the period is the same for stationary as for progressive waves is evident from the consideration that a system of stationary waves may be formed by two systems of progressive waves having opposite directions.

\Num{g2-11-n2}{2}{S}Let $x$, $y$, $z$ be the rectangular coordinates of any point in the medium, which with the system of waves we may regard as indefinitely extended, and let $\xi + \xi '$, $\eta + \eta '$, $\zeta + \zeta '$ be the components of electrical displacement at that point at the time $t$; $\xi$, $\eta$, $\zeta$ being the average values of the components of electrical displacement at that time in a wave-plane passing through the point. Then $\xi$, $\eta$, $\zeta$, $\xi '$, $\eta '$, $\zeta '$ are perfectly defined quantities, of which $\xi$, $\eta$, $\zeta$ are connected with $x$, $y$, $z,$ and $t$ by the ordinary equations of wave-motion, while each of the quantities $\xi '$, $\eta '$, $\zeta '$ has always zero for its average value in any wave-plane. We may call $\xi$, $\eta$, $\zeta$ the components of the \textit{regular} part of the displacement, and $\xi '$, $\eta '$, $\zeta '$ the components of the \textit{irregular} part of the displacement. In like manner, the differential coefficients of these quantities with respect to the time, $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$, $\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}',$ may be called respectively the components of the regular part of the flux, and the components of the irregular part of the flux.

Let the whole space be divided into elements of volume $\text{D}v,$ very small in all dimensions in comparison with a wave-length, but enclosing portions of the medium which may be treated as entirely similar to one another, and therefore not infinitely small. Thus a crystal may be divided into elementary parallelopipeds, all the vertices of which are similarly situated with respect to the internal structure of the crystal. Amorphous solids and liquids may not be capable of division into equally small portions of which physical similarity can be predicated with the same rigor. Yet we may suppose them capable of a division substantially satisfying the requirements.

From these definitions it follows that at any given instant the average value of each of the quantities $\xi '$, $\eta '$, $\zeta '$ in an element $\text{D}v$ is zero. For the average value in one such element must be sensibly the same as in any other situated on the same wave-plane. If this average were not zero, the average for the wave-plane would not be zero. Moreover, at any given instant, the values of $\xi$, $\eta$, $\zeta$ may be regarded as constant throughout any element $\text{D}v,$ and as representing the average values of the components of displacement in that element. The same will be true of the quantities $\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}'$ and $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}.$

\Num{g2-11-n3}{3}{S}Since we have excluded the case of media which have the property of circular polarization, we shall not impair the generality of our results if we suppose that we have to do with linearly polarized light, i.e., that the regular part of the displacement is everywhere parallel to the same fixed line, all cases not already excluded being
\Pg{g2-184}{184}reducible to this. Then, with the origin of coordinates and the zero of time suitably chosen, the regular part of the displacement may be represented by the equations
\[\left.\begin{array}{@{}RL@{}}\xi & = \alpha \cos 2\pi \frac{u}{l} \cos 2 \pi \frac{t}{p}, \\\noalign{\vskip 6pt} \eta & = \beta \cos 2\pi \frac{u}{l} \cos 2 \pi \frac{t}{p}, \\\noalign{\vskip 6pt} \zeta & = \gamma \cos 2\pi \frac{u}{l} \cos 2 \pi \frac{t}{p},\end{array}\right\} \tag*{\EqT{g2-e-11-1}(1)}\]
where $l$ denotes the wave-length, $p$ the period of vibration, $\alpha$, $\beta$, $\gamma$ the maximum amplitudes of the displacements $\xi$, $\eta$, $\zeta,$ and $u$ the distance of the point considered from the wave-plane which passes through the origin. Since $u$ is a linear function of $x$, $y,$ and $z,$ we may regard these equations as giving the values of $\xi$, $\eta$, $\zeta,$ for a given system of waves, in terms of $x$, $y$, $z,$ and $t.$

\Num{g2-11-n4}{4}{S}The components of the irregular displacement, $\xi '$, $\eta '$, $\zeta ',$ at any given point, will evidently be simple harmonic functions of the time, having the same period as the regular part of the displacement. That they will also have the same phase is not quite so evident, and would not be the case in a medium in which there were any absorption or dispersion of light. It will however appear from the following considerations that in perfectly transparent media the irregular oscillations are synchronous with the regular. For if they are not synchronous, we may resolve the irregular oscillations into two parts, of which one shall be synchronous with the regular oscillations, and the other shall have a difference of phase of one-fourth of a complete oscillation. Now if the medium is one in which there is no absorption or dispersion of light, we may assume that the same electrical configurations may also be passed through in the inverse order, which would be represented analytically by writing $-t$ for $t$ in the equations which give $\xi$, $\eta$, $\zeta$, $\xi '$, $\eta '$, $\zeta ',$ as functions of $x$, $y$, $z,$ and $t.$ But this change would not affect the regular oscillations, nor the synchronous part of the irregular oscillations, which depends on the cosine of the time, while the non-synchronous part of the irregular oscillations, which depends on the sine of the time, would simply have its direction reversed. Hence, by taking first one-half the sum, and secondly one-half the difference, of the original motion and that obtained by substitution of $-t$ for $t,$ we may separate the non-synchronous part of the irregular oscillations from the rest of the motion. Therefore, the supposed non-synchronous part of the irregular displacement, if capable of existence, is at least wholly independent of the wave-motion and need not be considered by us.

We may go farther in the determination of the quantities $\xi '$, $\eta '$, $\zeta '.$ For in view of the very fine-grained structure of the medium, it will
\Pg{g2-185}{185}easily appear that the manner in which the general or average flux in any element $\text{D}v$ (represented by $\xi$, $\eta$, $\zeta$) distributes itself among the molecules and intermolecular spaces must be entirely determined by the amount and direction of that flux and its period of oscillation. Hence, and on account of the superposable character of the motions which we are considering, we may conclude that the values of $\xi '$, $\eta '$, $\zeta '$ at any given point in the medium are capable of expression as linear functions of $\xi$, $\eta$, $\zeta$ in a manner which shall be independent of the time and of the orientation of the wave-planes and the distance of a nodal plane from the point considered, so long as the period of oscillation remains the same. But a change in the period may presumably affect the relation between $\xi '$, $\eta '$, $\zeta '$ and $\xi$, $\eta$, $\zeta$ to a certain extent. And the relation between $\xi '$, $\eta '$, $\zeta '$ and $\xi$, $\eta$, $\zeta$ will vary rapidly as we pass from one point to another within the element $\text{D}v.$

\Num{g2-11-n5}{5}{S}In the motion which we are considering there occur alternately instants of no velocity and instants of no displacement. The statical energy of the medium at an instant of no velocity must be equal to its kinetic energy at an instant of no displacement. Let us examine each of these quantities, and consider the equation which expresses their equality.

\Num{g2-11-n6}{6}{S}Since in every part of an element $\text{D}v$ the irregular as well as the regular part of the displacement is entirely determined (for light of a given period) by the values of $\xi$, $\eta$, $\zeta,$ the statical energy of the element must be a quadratic function of $\xi$, $\eta$, $\zeta,$ say
\[(\text{A}\xi^2 + \text{B}\eta^2 + \text{C}\zeta^2 + \text{E}\eta \zeta + \text{F}\zeta \xi + \text{G}\xi \eta)\text{D}v,\]
where $\text{A, B,}$ etc. depend only on the nature of the medium and the period of oscillation. At an instant of no velocity, when
\[\sin 2 \pi \frac{t}{p} = 0,\quad\text{and}\quad \cos^2 2\pi \frac{t}{p} = 1,\]
the above expression will reduce by equations (\Go{g2-e-11-1}{1}) to
\[(\text{A}\alpha^2 + \text{B}\beta^2 + \text{C}\gamma^2 + \text{E}\beta \gamma + \text{F}\gamma \alpha + \text{G}\alpha \beta)\cos^2 2\pi \frac{u}{l}\text{D}v.\]

Since the average value of $\cos^2 2\pi \frac{u}{l}$ in an indefinitely extended space is $\tfrac{1}{2},$ we have for the statical energy in a unit of volume
\[\text{S} = \tfrac{1}{2} (\text{A}\alpha^2 + \text{B}\beta^2 + \text{C}\gamma^2 + \text{E}\beta \gamma + \text{F}\gamma \alpha + \text{G}\alpha \beta). \tag*{\EqT{g2-e-11-2}(2)}\]

\Num{g2-11-n7}{7}{S}The kinetic energy of the whole medium is represented by the double volume-integral\footnote{The fluxes are supposed to be measured by the electromagnetic system of units. It is to be observed that the difference of opinion which has prevailed with respect to the estimation of the energy of electrical currents does not extend to such as are \textit{solenoidal}, which may be regarded as composed of closed circuits.}
\[\tfrac{1}{2}\textstyle \sum \displaystyle \iint \frac{(\dot{\xi} + \dot{\xi}')_{1}(\dot{\xi} + \dot{\xi}')_{2}}{r} dv_{1} dv_{2},\]
\Pg{g2-186}{186}where $dv_{1}$, $dv_{2}$ are two infinitesimal elements of volume, $(\dot{\xi} + \dot{\xi}')_{1}$, $(\dot{\xi} + \dot{\xi}')_{2}$ the corresponding components of flux, $r$ the distance between the elements, and $\textstyle \sum$ denotes a summation with respect to the coordinate axes. Separating the integrations, we may write for the same quantity
\[\tfrac{1}{2}\textstyle \sum \displaystyle \int (\dot{\xi} + \dot{\xi}')_{1} \left[ \int \frac{(\dot{\xi} + \dot{\xi}')_{2}}{r}dv_{2}\right] dv_{1}.\]
It is evident that the integral within the brackets is derived from $\dot{\xi} + \dot{\xi}'$ by the same process by which the potential of any mass is derived from its density. If we use the symbol $Pot$ to express this relation, we may write for the kinetic energy
\[\tfrac{1}{2}\textstyle \sum \displaystyle \int (\dot{\xi} + \dot{\xi}') \text{ Pot } (\dot{\xi} + \dot{\xi}') dv.\]
The operation denoted by this symbol is evidently distributive, so that $\text{Pot }(\dot{\xi} + \dot{\xi}') = \text{Pot } \dot{\xi} + \text{Pot } \dot{\xi}'.$ The expression for the kinetic energy may therefore be expanded into
\[\tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi} \text{ Pot } \dot{\xi} dv + \tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi} \text{ Pot } \dot{\xi}' dv + \tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi}' \text{ Pot } \dot{\xi} dv + \tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi}' \text{ Pot } \dot{\xi}' dv.\]
But $\dot{\xi}',$ and therefore $\text{Pot }\dot{\xi}',$ has in every wave-plane the average value zero. Also $\dot{\xi},$ and therefore $\text{Pot }\dot{\xi},$ has in every wave-plane a constant value. Therefore the second and third integrals in the above expression will vanish, leaving for the kinetic energy
\[\tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi} \text{ Pot } \dot{\xi} dv + \tfrac{1}{2}\textstyle \sum \displaystyle \int \dot{\xi}' \text{ Pot } \dot{\xi}' dv, \tag*{\EqT{g2-e-11-3}(3)}\]
which is to be calculated for a time of no displacement, when
\[\dot{\xi} = \pm \frac{2\pi \alpha}{p}\cos 2\pi \frac{u}{l},\quad \dot{\eta} = \pm \frac{2\pi \beta}{p}\cos 2\pi \frac{u}{l},\quad \dot{\zeta} = \pm \frac{2\pi \gamma}{p}\cos 2\pi \frac{u}{l}. \tag*{\EqT{g2-e-11-4}(4)}\]

The form of the expression (\Go{g2-e-11-3}{3}) indicates that the kinetic energy consists of two parts, one of which is determined by the regular part of the flux, and the other by the irregular part of the flux.

\Num{g2-11-n8}{8}{S}The value of $\text{Pot }\dot{\xi}$ may be easily found by integration, but perhaps more readily by Poisson's well-known theorem, that if $q$ is any function of position in space (as the density of a certain mass),
\[\frac{d^2 \text{ Pot }q}{dx^2} + \frac{d^2 \text{ Pot }q}{dy^2} + \frac{d^2 \text{ Pot }q}{dz^2} = -4\pi q, \tag*{\EqT{g2-e-11-5}(5)}\]
where the direction of the coordinate axes is immaterial, provided that they are rectangular. In applying this to $\text{Pot }\dot{\xi},$ we may place two of the axes in a wave-plane. This will give
\[\frac{d^2 \text{Pot }\dot{\xi}}{du^2} = -4\pi \dot{\xi}. \tag*{\EqT{g2-e-11-6}(6)}\]

In a nodal plane, $\text{Pot }\dot{\xi} = 0,$ since $\dot{\xi}$ has equal positive and negative values in elements of volume symmetrically distributed with respect
\Pg{g2-187}{187}to any point in such a plane. In a wave-crest (or plane in which $\dot{\xi}$ has a maximum value), $\text{Pot }\dot{\xi}$ will also have a maximum value, which we may call $\text{K}.$ For intermediate points we may determine its value from the consideration that the total disturbance may be resolved into two systems of waves, one having a wave-crest, and the other a nodal plane passing through the point for which the potential is sought. The maximum amplitudes of these component systems will be to the maximum amplitude of the original system as $\cos 2 \pi \frac{u}{l}$ and $\sin 2 \pi \frac{u}{l}$ to unity. But the second of the component systems will contribute nothing to the value of the potential. We thus obtain
\[\begin{aligned} \text{Pot }\dot{\xi} & = \text{K}\cos 2\pi \frac{u}{l}, \\ \frac{d^2 \text{Pot }\dot{\xi}}{du^2} & = -\frac{4\pi^2}{l^2} \text{K}\cos 2\pi \frac{u}{l} = -\frac{4\pi^2}{l^2} \text{Pot }\dot{\xi}.\end{aligned}\]

Comparing this with equation (\Go{g2-e-11-6}{6}), we have
\[\begin{aligned} -\frac{4\pi^2}{l^2} \text{ Pot } \dot{\xi} & = -4\pi \dot{\xi},\\ \text{Pot }\dot{\xi} & = \frac{l^2}{\pi}\dot{\xi}. \end{aligned} \tag*{\EqT{g2-e-11-7}(7)}\]
Hence, and by equations (\Go{g2-e-11-4}{4}),
\[\tfrac{1}{2} \textstyle \sum \displaystyle \int \dot{\xi} \text{ Pot } \dot{\xi} dv = \frac{l^2}{2\pi} \textstyle \sum \displaystyle \int \dot{\xi}^2 dv = \frac{2\pi l^2}{p^2} (\alpha^2 + \beta^2 + \gamma^2) \int \cos^2 2\pi \frac{u}{l} dv.\]

The kinetic energy of the regular part of the flux is therefore, for each unit of volume,
\[\text{T} = \frac{\pi l^2}{p^2} (\alpha^2 + \beta^2 + \gamma^2). \tag*{\EqT{g2-e-11-8}(8)}\]

\Num{g2-11-n9}{9}{S}With respect to the kinetic energy of the irregular part of the flux, it is to be observed that, since $\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}'$ have their average values zero in spaces which are very small in comparison with a wave-length, the integrations implied in the notations $\text{Pot }\dot{\xi}'$, $\text{Pot }\dot{\eta}'$, $\text{Pot }\dot{\zeta}'$ may be confined to a sphere of a radius which is small in comparison with a wave-length. Since within such a sphere $\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}'$ are sensibly determined by the values of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ at the center of the sphere, which is the point for which the value of the potentials are sought, $\text{Pot }\dot{\xi}'$, $\text{Pot }\dot{\eta}'$, $\text{Pot }\dot{\zeta}'$ must be functions---evidently linear functions---of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$; and $\dot{\xi}'\text{ Pot }\dot{\xi}'$, $\dot{\eta}'\text{ Pot }\dot{\eta}'$, $\dot{\zeta}'\text{ Pot }\dot{\zeta}'$ must be quadratic functions of the same quantities. But these functions will vary with the position of the point considered with reference to the adjacent molecules.

Now the expression for the kinetic energy of the irregular part of the flux,
\[\tfrac{1}{2} \textstyle \sum \displaystyle \int \dot{\xi}' \text{ Pot } \dot{\xi}' dv,\]
\Pg{g2-188}{188}indicates that we may regard the infinitesimal element $dv$ as having the energy (due to this part of the flux)
\[\tfrac{1}{2}\textstyle \sum \displaystyle \dot{\xi}' \text{ Pot } \dot{\xi}' dv.\]
Let us consider the energy due to the irregular flux which will belong to the above defined element $\text{D}v,$ which is not infinitely small, but which has the advantage of being one of physically similar elements which make up the whole medium. The energy of this element is found by adding the energies of all the infinitesimal elements of which it is composed. Since these are quadratic functions of the quantities $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta},$ which are sensibly constant throughout the element $\text{D}v,$ the sum will be a quadratic function of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta},$ say
\[(\text{A}' \dot{\xi}^2 + \text{B}' \dot{\eta}^2 + \text{C}' \dot{\zeta}^2 + \text{E}' \dot{\eta}\dot{\zeta} + \text{F}'\dot{\zeta}\dot{\xi} + \text{G}' \dot{\xi} \dot{\eta})\text{D}v,\]
which will therefore represent the energy of the element $\text{D}v$ due to the irregular flux. The coefficients $\text{A}'$, $\text{B}',$ etc., are determined by the nature of the medium and the period of oscillation. They will be constant throughout the medium, since one element $\text{D}v$ does not differ from another.

This expression reduces by equations (\Go{g2-e-11-4}{4}) to
\[\frac{4\pi^2}{p^2}(\text{A}' \alpha^2 + \text{B}' \beta^2 + \text{C}' \gamma^2 + \text{E}' \beta \gamma + \text{F}'\gamma \alpha + \text{G}' \alpha \beta) \cos^2 2\pi \frac{u}{l}\text{D}v.\]
The kinetic energy of the irregular flux in a unit of volume is therefore
\[\text{T}' = \frac{2\pi^2}{p^2} (\text{A}' \alpha^2 + \text{B}' \beta^2 + \text{C}' \gamma^2 + \text{E}' \beta \gamma + \text{F}'\gamma \alpha + \text{G}' \alpha \beta). \tag*{\EqT{g2-e-11-9}(9)}\]

\Num{g2-11-n10}{10}{S}Equating the statical and kinetic energies, we have
\[\begin{gathered}\tfrac{1}{2} (\text{A} \alpha^2 + \text{B} \beta^2 + \text{C} \gamma^2 + \text{E} \beta \gamma + \text{F}\gamma \alpha + \text{G} \alpha \beta) \\ = \frac{\pi l^2}{p^2}(\alpha^2 + \beta^2 + \gamma^2) + \frac{2\pi^2}{p^2}(\text{A}' \alpha^2 + \text{B}' \beta^2 + \text{C}' \gamma^2 + \text{E}' \beta \gamma + \text{F}'\gamma \alpha + \text{G}' \alpha \beta).\end{gathered} \tag*{\EqT{g2-e-11-10}(10)}\]
The velocity ($\text{V}$) of the corresponding system of progressive waves is given by the equation
\[\begin{aligned} \text{V}^2 = \frac{l^2}{p^2} & = \frac{1}{2\pi} \frac{\text{A} \alpha^2 + \text{B} \beta^2 + \text{C} \gamma^2 + \text{E} \beta \gamma + \text{F}\gamma \alpha + \text{G} \alpha \beta}{\alpha^2 + \beta^2 + \gamma^2} \\ & - \frac{2\pi}{p^2} \frac{\text{A}' \alpha^2 + \text{B}' \beta^2 + \text{C}' \gamma^2 + \text{E}' \beta \gamma + \text{F}'\gamma \alpha + \text{G}' \alpha \beta}{\alpha^2 + \beta^2 + \gamma^2}.\end{aligned} \tag*{\EqT{g2-e-11-11}(11)}\]
If we set
\[a = \frac{1}{2\pi}\text{A} - \frac{2\pi}{p^2}\text{A}',\quad b = \frac{1}{2\pi}\text{B} - \frac{2\pi}{p^2} \text{B}',\ \quad \text{etc.,} \tag*{\EqT{g2-e-11-12}(12)}\]
and
\begin{flalign*}&\text{$\rho^2 = \alpha^2 + \beta^2 + \gamma^2,$}&& &&\end{flalign*}
the equation reduces to
\[\text{V}^2 = \frac{a \alpha^2 + b \beta^2 + c \gamma^2 + e \beta \gamma + f \gamma \alpha + g \alpha \beta}{\rho^2}. \tag*{\EqT{g2-e-11-13}(13)}\]
\Pg{g2-189}{189}For a given medium and light of a given period, the coefficients $a$, $b,$ etc., are constant.

This relation between the velocity of the waves and the direction of oscillation is capable of a very simple geometrical expression. Let $r$ be the radius vector of the ellipsoid
\[ax^2 + by^2 + cz^2 + eyz + fzx + gxy = 1. \tag*{\EqT{g2-e-11-14}(14)}\]
Then
\[\frac{1}{r^2} = \frac{ax^2 + by^2 + cz^2 + eyz + fzx + gxy}{r^2}.\]
If this radius is drawn parallel to the electrical oscillations, we shall have
\[\frac{x}{r} = \frac{\alpha}{\rho},\quad \frac{y}{r} = \frac{\beta}{\rho},\quad \frac{z}{r} = \frac{\gamma}{\rho},\]
and
\[\text{V}^2 = \frac{1}{r^2}. \tag*{\EqT{g2-e-11-15}(15)}\]
That is, the wave-velocity for any particular direction of oscillation is represented in the ellipsoid by the reciprocal of the radius vector which is parallel to that direction.

\Num{g2-11-n11}{11}{S}This relation between the wave-length, the period, and the direction of vibration, must hold true not only of such vibrations as actually occur, but also of such as we may imagine to occur under the influence of constraints determining the direction of vibration in the wave-plane. The directions of the natural or unconstrained vibrations in any wave-plane may be determined by the general mechanical principle that if the type of a natural vibration is infinitesimally altered by the application of a constraint, the value of the period will be stationary.\footnote{See Rayleigh's \textit{Theory of Sound}, vol.~i, p.~84.} Hence, in a system of stationary waves such as we have been considering, if the direction of an unconstrained vibration is infinitesimally varied in its wave-plane by a constraint while the wave-length remains constant, the period will be stationary. Therefore, if the direction of the unconstrained vibration is infinitesimally varied by constraint, and the period remains rigorously constant, the wave-length will be stationary. Hence, if we make a central section of the above described ellipsoid parallel to any wave-plane, the directions of natural vibration for that wave-plane will be parallel to the radii vectores of stationary value in that section, viz., to the axes of the ellipse, when the section is elliptical, or to all radii, when the section is circular.

\Num{g2-11-n12}{12}{S}For light of a single period, our hypothesis has led to a perfectly definite result, our equations expressing the fundamental laws of double refraction as enunciated by Fresnel. But if we ask how the velocity of light varies with the period, that is, if we seek
\Pg{g2-190}{190}to derive from the same equations the laws of the dispersion of colors, we shall not be able to obtain an equally definite result, since the quantities $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc., are unknown functions of the period. If, however, we make the assumption, which is hardly likely to be strictly accurate, but which may quite conceivably be not far removed from the truth, that the manner in which the general or average flux in any small part of the medium distributes itself among the molecules and intermolecular spaces is independent of the period, the quantities $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc., will be constant, and we obtain a very simple relation between $\text{V}$ and $p$, which appears to agree tolerably well with the results of experiment.

If we set
\[\text{H} = \frac{\text{A}\alpha^2 + \text{B}\beta^2 + \text{C}\gamma^2 + \text{E}\beta \gamma + \text{F}\gamma \alpha + \text{G}\alpha \beta}{\rho^2}, \tag*{\EqT{g2-e-11-16}(16)}\]
and
\[\text{H}' = \frac{\text{A}'\alpha^2 + \text{B}'\beta^2 + \text{C}'\gamma^2 + \text{E}'\beta \gamma + \text{F}'\gamma \alpha + \text{G}'\alpha \beta}{\rho^2}, \tag*{\EqT{g2-e-11-17}(17)}\]
our general equation (\Go{g2-e-11-11}{11}) becomes
\[\text{V}^2 = \frac{\text{H}}{2\pi} - \frac{2\pi \text{H}'}{p^2}, \tag*{\EqT{g2-e-11-18}(18)}\]
where $\text{H}$ and $\text{H}'$ will be constant for any given direction of oscillation, when $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc., are constant. If we wish to introduce into the equation the absolute index of refraction ($n$) and the wave-length in vacuo ($\lambda$) in place of $\text{V}$ and $p,$ we may divide both sides of the equation by the square of the constant ($k$) representing the velocity of light in vacuo. Then, since
\[\frac{\text{V}}{k} = \frac{1}{n},\quad\text{and}\quad kp = \lambda,\]
our equation reduces to
\[\frac{1}{n^2} = \frac{\text{H}}{2 \pi k^2} - \frac{2\pi \text{H}'}{\lambda^2}. \tag*{\EqT{g2-e-11-19}(19)}\]
It is well known that the relation between $n$ and $\lambda$ may be tolerably well but by no means perfectly represented by an equation of this form.

\Num{g2-11-n13}{13}{S}If we now give up the presumably inaccurate supposition that $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc., are constant, equation (\Go{g2-e-11-19}{19}) will still subsist, but $\text{H}$ and $\text{H}'$ will not be constant for a given direction of oscillation, but will be functions of $p,$ or, what amounts to the same, of $\lambda.$ Although we cannot therefore use the equation to derive \textit{a priori} the relation between $n$ and $\lambda,$ we may use it to derive the values of $\text{H}$ and $\text{H}'$ from the empirically determined relation between $n$ and $\lambda.$ To do this, we must make use again of the general principle that an
\Pg{g2-191}{191}infinitesimal variation in the type of a vibration, due to a constraint, will not affect the period. If we first consider a certain system of stationary waves, then a system in which the wave-length is greater by an infinitesimal $dl$ (the direction of oscillation remaining the same), the period will be increased by an infinitesimal $dp,$ and the manner in which the flux distributes itself among the molecules and intermolecular spaces will presumably be infinitesimally changed. But if we suppose that in the second system of waves there is applied a constraint compelling the flux to distribute itself in the same way among the molecules and intermolecular spaces as in the first system (so that $\xi '$, $\eta '$, $\zeta '$ shall be the same functions as before of $\xi$, $\eta$, $\zeta,$---a supposition perfectly compatible with the fact that the values of $\xi$, $\eta$, $\zeta$ are changed), this constraint, according to the principle cited, will not affect the period of oscillation. Our equations will apply to such a constrained type of oscillation, and $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc., and therefore $\text{H}$ and $\text{H}',$ will have the same values in the last described system of waves as in the first system, although the wave-length and the period have been varied. Therefore, in differentiating equation (\Go{g2-e-11-18}{18}), which is essentially an equation between $l$ and $p,$ or its equivalent (\Go{g2-e-11-19}{19}), we may treat $\text{H}$ and $\text{H}'$ as constant. This gives
\[-\frac{2}{n^3} \frac{dn}{d\lambda} = \frac{4\pi \text{H}'}{\lambda^3}.\]
We thus obtain the values of $\text{H}$ and $\text{H}'$
\[\text{H}' = -\frac{\lambda^3}{2\pi n^3}\frac{dn}{d\lambda},\quad \text{H} = \frac{2\pi k^2}{n^2} - \frac{2\pi k^3 \lambda}{n^3} \frac{dn}{d\lambda}. \tag*{\EqT{g2-e-11-20}(20)}\]
By determining the values of $\text{H}$ and $\text{H}'$ for different directions of oscillation, we may determine the values of $\text{A, B,}$ etc., and $\text{A}'$, $\text{B}',$ etc.

By means of these equations, the ratios of the statical energy ($\text{S}$), the kinetic energy due to the regular part of the flux ($\text{T}$), and the kinetic energy due to the irregular part of the flux ($\text{T}'$), are easily obtained in a form which admits of experimental determination. Equations (\Go{g2-e-11-8}{8}) and (\Go{g2-e-11-9}{9}) give
\[\text{T} = \frac{\pi \rho^2 l^2}{p^2},\quad \text{T}' = \frac{2 \pi^2 \text{H}' \rho^2}{p^2}.\]
Therefore, by (\Go{g2-e-11-20}{20}),
\[\frac{\text{T}'}{\text{T}} = \frac{2 \pi \text{H}'}{l^2} = \frac{2\pi \text{H}' n^2}{\lambda^2} = -\frac{\lambda}{n} \frac{dn}{d\lambda} = -\frac{d \log n}{d \log \lambda}. \tag*{\EqT{g2-e-11-21}(21)}\]
\[\frac{\text{S}}{\text{T}} = \frac{\text{T} + \text{T}'}{\text{T}} = 1 + \frac{\text{T}'}{\text{T}} = \frac{d \log \lambda - d \log n}{d \log \lambda} = \frac{d \log l}{d \log \lambda}. \tag*{\EqT{g2-e-11-22}(22)}\]
\[\frac{\text{T}'}{\text{S}} = -\frac{d \log n}{d \log l}. \tag*{\EqT{g2-e-11-23}(23)}\]
\Pg{g2-192}{192}Since $\text{S, T,}$ and $\text{T}'$ are essentially positive quantities, their ratios must be positive. Equation (\Go{g2-e-11-21}{21}) therefore requires that the index of refraction shall increase as the period or wave-length in vacuo diminishes. Experiment has shown no exceptions to this rule, except such as are manifestly attributable to the absorption of light.

\Num{g2-11-n14}{14}{S}It remains to consider the relations between the optical properties of a medium and the planes or axes of symmetry which it may possess. If we consider the statical energy per unit of volume ($\text{S}$) and the period as constant, we may regard equation (\Go{g2-e-11-2}{2}) as the equation of an ellipsoid, the radii vectores of which represent in direction and magnitude the amplitudes of systems of waves having the same statical energy. In like manner, if we consider the kinetic energy of the irregular part of the flux per unit of volume ($\text{T}'$) and the period as constant, we may regard equation (\Go{g2-e-11-9}{9}) as the equation of an ellipsoid, the radii vectores of which represent in direction and magnitude the amplitudes of systems of waves having the same kinetic energy due to the irregular part of the flux. These ellipsoids, which we may distinguish as the ellipsoids ($\text{A, B,}$ etc.) and ($\text{A}'$, $\text{B}',$ etc.), as well as the ellipsoid before described, which we may call the ellipsoid ($a$, $b,$ etc.), must be independent in their form and their orientation of the directions of the axes of coordinates, being determined entirely by the nature of the medium and the period of oscillation. They must therefore possess the same kind of symmetry as the internal structure of the medium.

If the medium is symmetrical about a certain axis, each ellipsoid must have an axis parallel to that. If the medium is symmetrical with respect to a certain plane, each ellipsoid must have an axis at right angles to that plane. If the medium after a revolution of less than 180$^\circ$ about a certain axis is then equivalent to the medium in its first position, or symmetrical with it with respect to a plane at right angles to that axis, each ellipsoid must have an axis of revolution parallel to that axis. These relations must be the same for light of all colors, and also for all temperatures of the medium.

\Num{g2-11-n15}{15}{S}From these principles we may infer the optical characteristics of the different crystallographic systems.

In crystals of the isometric system, as in amorphous bodies, the three ellipsoids reduce to spheres. Such media are optically isotropic at least so far as any properties are concerned which come within the scope of this paper.

In crystals of the tetragonal or hexagonal systems, the three ellipsoids will have axes of rotation parallel to the principal crystallographic axis. Since the ellipsoid ($a$, $b,$ etc.) has but one circular section, there will be but one optic axis, which will have a fixed direction.

\Pg{g2-193}{193}In crystals of the orthorhombic system, the three ellipsoids will have their axes parallel to the rectangular crystallographic axes. If we take these directions for the axes of coordinates, $\text{E, F, G,} \text{E}'$, $\text{F}'$, $\text{G}'$, $e$, $f$, $g$ will vanish and equation (\Go{g2-e-11-13}{13}) will reduce to
\[\text{V}^2 = \frac{a\alpha^2 + b\beta^2 + c\gamma^2}{\rho^2}.\]
If the coordinate axes are so placed that
\[a > b > c,\]
the optic axes will lie in the $X$-$Z$ plane, making equal angles $\phi$ with the axis of $Z$, which may be determined by the equation
\[\tan^2 \phi = \frac{a - b}{b - c} = \frac{p^2 (\text{A} - \text{B}) - 4\pi^2 (\text{A}' - \text{B}')}{p^2 (\text{B} - \text{C}) - 4\pi^2 (\text{B}' - \text{C}')}.\]
To get a rough idea of the manner in which $\phi$ varies with the period, we may regard $\text{A, B, C,} \text{A}'$, $\text{B}'$, $\text{C}'$ as constant in this equation.

But since the lengths of the axes of the ellipsoid ($a$, $b,$ etc.) vary with the period, it may easily happen that the order of the axes with respect to magnitude is not the same for all colors. In that case, the optic axes for certain colors will lie in one of the principal planes, and for other colors in another. For the color at which the change takes place, the two optic axes will coincide. The differential coefficient $\frac{d\phi}{dp}$ becomes infinitely great as the optic axes approach coincidence.

In crystals of the monoclinic system, each of the three ellipsoids will have an axis perpendicular to the plane of symmetry. We may choose this direction for the axis of $X$. Then $\text{F, G,} \text{F}'$, $\text{G}'$, $f$, $g$ will vanish and equation (\Go{g2-e-11-13}{13}) will reduce to
\[\text{V}^2 = \frac{a\alpha^2 + b\beta^2 + c\gamma^2 + e\beta \gamma}{\rho^2}.\]
The angle $\theta$ made by one of the axes of the ellipsoid ($a$, $b,$ etc.) in the plane of symmetry with the axis of $Y$ and measured toward the axis of $Z$, is determined by the equation
\[\tan 2\theta = \frac{e}{c - b} = \frac{p^2 \text{E} - 4\pi^2 \text{E}'}{p^2 (\text{C} - \text{B}) - 4\pi^2 (\text{C}' - \text{B}')}.\]
To get a rough idea of the \textit{dispersion} of the axes of the ellipsoid ($a$, $b,$ etc.) in the plane of symmetry, we may regard $\text{B, C, E, } \text{B}'$, $\text{C}'$, $\text{E}',$ as constant in this equation, and suppose the axis of $Y$ so placed as to make $\text{E}$ vanish.

It is evident that in this system the plane of the optic axes will be fixed, or will rotate about one of the lines which bisect the angles made by the optic axes, according as the mean axis of the ellipsoid
\Pg{g2-194}{194}($a$, $b,$ etc.) is perpendicular to the plane of symmetry or lies in that plane. In the first case the \textit{dispersion} of the two optic axes will be unequal. The same crystal, however, with light of different colors, or at different temperatures, may afford an example of each case.

In crystals of the triclinic system, since the ellipsoids ($\text{A, B,}$ etc.) and ($\text{A}'$, $\text{B}',$ etc.) are determined by considerations of a different nature, and there are no relations of symmetry to cause a coincidence in the directions of their axes, there will not in general be any such coincidence. Therefore the three axes of the ellipsoid ($a$, $b,$ etc.), that is, the two lines which bisect the angles of the optic axes and their common normal, will vary in position with the color of the light.

\Num{g2-11-n16}{16}{S}It appears from this foregoing discussion that by the electromagnetic theory of light we may not only account for the dispersion of colors (including the dispersion of the lines which bisect the angles of the optic axes in doubly refracting media), but may also obtain Fresnel's laws of double refraction for every kind of homogeneous light \textit{without neglect of the quantities which determine the dispersion of colors.}

But a closer approximation than that of this paper will be necessary to explain the phenomena of circularly polarizing media, which depend on very minute differences of wave-velocity, represented perhaps by a few units in the sixth significant figure of the index of refraction. That the degree of approximation which will give the laws of circular and elliptic polarization will not add any terms to the equations of this paper, except such as vanish for media which do not exhibit this phenomenon, will be shown in another number of this Journal.
\PaperH{g2-paper-12}{\Pg{g2-195}{195}XII.}{ON DOUBLE REFRACTION IN PERFECTLY TRANSPARENT MEDIA WHICH EXHIBIT THE PHENOMENA OF CIRCULAR POLARIZATION.}{First printed in the \textit{American Journal of Science}, third series, vol.~23, pp.~460--476 (June 1882).}

\Num{g2-12-n1}{1}{S}\textsc{In} the April number of this Journal,\footnote{See page~\Go{g2-182}{182} of this volume.} the velocity of propagation of a system of plane waves of light, regarded as oscillating electrical fluxes, was discussed with such a degree of approximation as would account for the dispersion of colors and give Fresnel's laws of double refraction. It is the object of this paper to supplement that discussion by carrying the approximation so much further as is necessary in order to embrace the phenomena of circularly polarizing media.

\Num{g2-12-n2}{2}{S}If we imagine all the velocities in any progressive system of plane waves to be reversed at a given instant without affecting the displacements, and the system of wave-motion thus obtained to be superposed upon the original system, we obtain a system of stationary waves having the same wave-length and period of oscillation as the original progressive system. If we then reduce the magnitude of the displacements in the uniform ratio of two to one, they will be identical, at an instant of maximum displacement, with those of the original system at the same instant.

Following the same method as in the paper cited, let us especially consider the system of stationary waves, and divide the whole displacement into the \textit{regular} part, represented by $\xi$, $\eta$, $\zeta$, and the \textit{irregular} part, represented by $\xi '$, $\eta '$, $\zeta '$, in accordance with the definitions of §\Go{g2-11-n2}{2} of that paper.

\Num{g2-12-n3}{3}{S}The \textit{regular} part of the displacement is subject to the equations of wave-motion, which may be written (in the most general case of plane stationary waves)
\[\left.\begin{array}{@{}L@{}}\xi = \left( \alpha_{1} \cos{2\pi\,\frac{u}{l}} + \alpha_{2} \sin{2\pi\,\frac{u}{l}} \right) \cos{2\pi\,\frac{t}{p}}, \\\noalign{\vskip 6pt} \eta = \left( \beta_{1} \cos{2\pi\,\frac{u}{l}} + \beta_{2} \sin{2\pi\,\frac{u}{l}} \right) \cos{2\pi\,\frac{t}{p}}, \\\noalign{\vskip 6pt} \zeta = \left( \gamma_{1} \cos{2\pi\,\frac{u}{l}} + \gamma_{2} \sin{2\pi\,\frac{u}{l}} \right) \cos{2\pi\,\frac{t}{p}},\end{array}\right\} \tag*{\EqT{g2-e-12-1}(1)}\]
\Pg{g2-196}{196}where $l$ denotes the wave-length, $p$ the period of oscillation, $u$ the distance of the point considered from the wave-plane passing through the origin, $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ the amplitudes of the displacements $\xi$, $\eta$, $\zeta$ in the wave-plane passing through the origin, and $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ the amplitudes in a wave-plane one-quarter of a wave-length distant and on the side toward which $u$ increases. If we also write $\text{L, M, N}$ for the direction-cosines of the wave-normal drawn in the direction in which $u$ increases, we shall have the following necessary relations:
\[\text{L}^2 + \text{M}^2 + \text{N}^2 = 1, \tag*{\EqT{g2-e-12-2}(2)}\]
\[u = \text{L}x + \text{M}y + \text{N}z, \tag*{\EqT{g2-e-12-3}(3)}\]
\[\text{L}\alpha_{1} + \text{M}\beta_{1} + \text{N}\gamma_{1} = 0,\quad \text{L}\alpha_{2} + \text{M}\beta_{2} + \text{N}\gamma_{2} = 0. \tag*{\EqT{g2-e-12-4}(4)}\]

\Num{g2-12-n4}{4}{S}That the \textit{irregular} part of the displacement $(\xi ', \eta ', \zeta ')$ at any given point is a simple harmonic function of the time, having the same period and phase as the regular part of the displacement $(\xi, \eta, \zeta),$ may be proved by the single principle of superposition of motions, and is therefore to be regarded as exact in a discussion of this kind. But the further conclusion of the preceding paper (§~\Go{g2-11-n4}{4}), ``that the values of $\xi '$, $\eta '$, $\zeta '$ at any given point in the medium are capable of expression as linear functions of $\xi$, $\eta$, $\zeta$ in a manner which shall be independent of the time and of the orientation of the wave-planes and the distance of a nodal plane from the point considered, so long as the period of oscillation remains the same,'' is evidently only approximative, although a very close approximation. A very much closer approximation may be obtained, if we regard $\xi '$, $\eta '$, $\zeta ',$ at any given point of the medium and for light of a given period, as linear functions of $\xi$, $\eta$, $\zeta$ and the nine differential coefficients
\[\frac{d\xi}{dx}, \,\, \frac{d\eta}{dx}, \,\, \frac{d\zeta}{dx}, \,\, \frac{d\xi}{dy}, \,\, \text{etc.}\]
We shall write $\xi$, $\eta$, $\zeta$ \textit{and diff. coeff.} to denote these twelve quantities.

From this it follows immediately that with the same degree of approximation $\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}'$ may be regarded, for a given point of the medium and light of a given period, as linear functions of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ and the differential coefficients of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ with respect to the coordinates. For these twelve quantities we shall write $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ \textit{and diff. coeff.}

\Num{g2-12-n5}{5}{S}Let us now proceed to equate the statical energy of the medium at an instant of no velocity with its kinetic energy at an instant of no displacement. It will be convenient to estimate each of these quantities for a unit of volume.

\Num{g2-12-n6}{6}{S}The statical energy of an infinitesimal element of volume may be represented by $\sigma dv,$ where $\sigma$ is a quadratic function of the components of displacement ${\xi + \xi ', \eta + \eta ', \zeta + \zeta '}.$ Since for that element of volume $\xi '$, $\eta '$, $\zeta '$ may be regarded as linear functions of $\xi$, $\eta$, $\zeta,$ \textit{and diff. coeff.,}
\Pg{g2-197}{197}we may regard $\sigma$ as a quadratic function of $\xi$, $\eta$, $\zeta$ \textit{and diff. coeff.}, or as a linear function of the seventy-eight squares and products of these quantities. But the seventy-eight coefficients by which this function is expressed will vary with the position of the element of volume with respect to the surrounding molecules.

In estimating the statical energy for any considerable space by the integral
\[\int \sigma dv,\]
it will be allowable to substitute for the seventy-eight coefficients contained implicitly in $\sigma$ their average values throughout the medium. That is, if we write $s$ for a quadratic function of $\xi$, $\eta$, $\zeta,$ \textit{and diff. coeff.} in which the seventy-eight coefficients are the space-averages of those in $\sigma,$ the statical energy of any considerable space may be estimated by the integral
\[\int s dv.\]
(This will appear most distinctly if we suppose the integration to be first effected for a thin slice of the medium bounded by two wave-planes.) The seventy-eight coefficients of this function $s$ are determined solely by the nature of the medium and the period of oscillation.

We may divide $s$ into three parts, of which the first ($s_{'}$) contains the squares and products of $\xi$, $\eta$, $\zeta,$ the second ($s_{''}$) contains the products of $\xi$, $\eta$, $\zeta$ with the differential coefficients, and the third ($s_{'''}$) contains the squares and products of the differential coefficients. It is evident that the average statical energy of the whole medium per unit of volume is the space-average of $s,$ and that it will consist of three parts, which are the space-averages of $s_{'}$, $s_{''},$ and $s_{'''},$ respectively. These parts we may call $\text{S}_{'}$, $\text{S}_{''},$ and $\text{S}_{'''}.$ Only the first of these was considered in the preceding paper.

Now the considerations which justify us in neglecting, for an approximate estimate, the terms of $s$ which contain the differential coefficients of $\xi$, $\eta$, $\zeta$ with respect to the coordinates, will apply with especial force to the terms which contain the squares and products of these differential coefficients. Therefore, to carry the approximation one step beyond that of the preceding paper, it will only be necessary to take account of $s_{'}$ and $s_{''}$ and of $\text{S}_{'}$ and $\text{S}_{''}.$

\Num{g2-12-n7}{7}{S}We may set
\[s_{'} = \text{A}\xi^2 + \text{B}\eta^2 + \text{C}\zeta^2 + \text{E}\eta \zeta + \text{F}\zeta \xi + \text{G}\xi \eta, \tag*{\EqT{g2-e-12-5}(5)}\]
where, for a given medium and light of a given period, $\text{A, B, C, E, F, G}$ are constant.

Since the average values of
\[\sin^2 2\pi \frac{u}{l}, \, \cos^2 2\pi \frac{u}{l}, \, \, \sin 2\pi \frac{u}{l} \cos 2 \pi \frac{u}{l}\]
\Pg{g2-198}{198}are respectively $\tfrac{1}{2}$, $\tfrac{1}{2},$ and 0, and since at the time to be considered
\[\cos^2 2\pi \frac{t}{p} = 1,\]
it will appear from inspection of equations (\Go{g2-e-12-1}{1}) that
\[\begin{aligned} \text{S}_{'} & = \tfrac{1}{2} (\text{A}\alpha_{1}^2 + \text{B}\beta_{1}^2 + \text{C}\gamma_{1}^2 + \text{E}\beta_{1} \gamma_{1} + \text{F}\gamma_{1} \alpha_{1} + \text{G}\alpha_{1} \beta_{1})\\ & + \tfrac{1}{2} (\text{A}\alpha_{2}^2 + \text{B}\beta_{2}^2 + \text{C}\gamma_{2}^2 + \text{E}\beta_{2} \gamma_{2} + \text{F}\gamma_{2} \alpha_{2} + \text{G}\alpha_{2} \beta_{2}). \end{aligned} \tag*{\EqT{g2-e-12-6}(6)}\]
This is the first part of the statical energy of the whole medium per unit of volume.

\Num{g2-12-n8}{8}{S}The second part of the statical energy of the whole medium per unit of volume ($\text{S}_{''}$) is the space-average of $s_{''},$ which is a linear function of the twenty-seven products of $\xi$, $\eta$, $\zeta$ with their differential coefficients with respect to the coordinates. Now since
\[\xi \frac{d\xi}{dx} = \tfrac{1}{2} \frac{d(\xi^2)}{dx},\quad \eta \frac{d\eta}{dx} = \tfrac{1}{2} \frac{d(\eta^2)}{dx},\ \quad \text{etc.,}\]
the space-average of such products will be zero, and they will contribute nothing to the value of $\text{S}_{''}.$ There will be nine of these products, in which the same component of displacement appears twice. The remaining eighteen products may be divided into pairs according to the letters which they contain, as
\[\eta \frac{d\zeta}{dx}\quad\text{and}\quad \zeta \frac{d\eta}{dx}.\]
A linear function of the eighteen products may also be regarded as a linear function of the sums and differences of the products in such pairs. But since
\[\eta \frac{d\zeta}{dx} + \zeta \frac{d\eta}{dx} = \frac{d (\eta \zeta)}{dx},\]
the terms of $s_{''}$ containing such sums will contribute nothing to the value of $\text{S}_{''}.$ We have left a linear function of the nine differences
\[\eta \frac{d\zeta}{dx} - \zeta \frac{d\eta}{dx},\quad \zeta \frac{d\xi}{dx} - \xi \frac{d\zeta}{dx},\quad \xi \frac{d\eta}{dx} - \eta \frac{d\xi}{dx},\ \quad \text{etc.}\]
(the unwritten expressions being obtained by substituting in the denominators $dy$ and $dz$ for $dx$), which constitutes the part of $s_{''}$ that we have to consider. $\text{S}_{''}$ is therefore a linear function of the space-averages of these nine quantities. But by (\Go{g2-e-12-3}{3})
\[\eta \frac{d\zeta}{dx} - \zeta \frac{d\eta}{dx} = \text{L} \left( \eta \frac{d\zeta}{du} - \zeta \frac{d\eta}{du} \right),\]
and the space-average of this, at a moment of maximum displacement, is by (\Go{g2-e-12-1}{1})
\[\frac{2\pi \text{L}}{l} (\beta_{1} \gamma_{2} - \gamma_{1} \beta_{2}).\]
\Pg{g2-199}{199}By such reductions it appears that $l\text{S}_{''}$ is a linear function of the nine products of $\text{L, M, N}$ with
\[\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2},\quad \gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2},\quad \alpha_{1}\beta_{2} - \beta_{1}\alpha_{2}.\]
Now if we set
\[\Theta = \text{L}(\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2}) + \text{M}(\gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2}), \tag*{\EqT{g2-e-12-7}(7)}\]
we have by (\Go{g2-e-12-4}{4}) and (\Go{g2-e-12-2}{2})
\[\text{L}\Theta = \beta_{1}\gamma_{2} - \gamma_{1}\beta_{2},\quad \text{M}\Theta = \gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2},\quad \text{N}\Theta = \alpha_{1}\beta_{2} - \beta_{1}\alpha_{2}. \tag*{\EqT{g2-e-12-8}(8)}\]
Therefore $l\text{S}_{''}$ is a linear function of the nine products of $\text{L, M, N}$ with $\text{L}\Theta$, $\text{M}\Theta$, $\text{N}\Theta.$ That is, $l\text{S}_{''}$ is the product of $\Theta$ and a quadratic function of $\text{L, M}$ and $\text{N.}$ We may therefore write
\[\text{S}_{''} = \frac{\Phi}{l}\Theta = \frac{\Phi}{l}[\text{L}(\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2}) + \text{M}(\gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2})], \tag*{\EqT{g2-e-12-9}(9)}\]
where $\Phi$ is a quadratic function of $\text{L, M}$ and $\text{N,}$ dependent, however, on the nature of the medium and the period of oscillation.

\Num{g2-12-n9}{9}{S}It will be useful to consider more closely the geometrical significance of the quantity $\Theta.$ For this purpose it will be convenient to have a definite understanding with respect to the relative position of the coordinate axes.

We shall suppose that the axes of $X$, $Y$, and $Z$ are related in the same way as lines drawn to the right, forward and upward, so that a rotation from $X$ to $Y$ appears clockwise to one looking in the direction of $Z$.

Now if from any same point, as the origin of coordinates, we lay off lines representing in direction and magnitude the displacements in all the different wave-planes, we obtain an ellipse, which we may call the \textit{displacement-ellipse}.\footnote{This ellipse, which represents the simultaneous displacements in different parts of the field, will also represent the successive displacements at any same point in the corresponding system of progressive waves.} Of this, one radius vector ($\rho_{1}$) will have the components $\alpha_{1}$, $\beta_{1}$, $\gamma_{1},$ and another ($\rho_{2}$) the components $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}.$ These will belong to conjugate diameters, each being parallel to the tangent at the extremity of the other. The area of the ellipse will therefore be equal to the parallelogram of which $\rho_{1}$ and $\rho_{2}$ are two sides, multiplied by $\pi.$ Now it is evident that $\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2}$, $\, \gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2}$, $\, \alpha_{1}\beta_{2} - \alpha_{1}\beta_{2}$ are numerically equal to the projections of this parallelogram on the planes of the coordinate axes, and are each positive or negative according as a revolution from $\rho_{1}$ to $\rho_{2}$ appears clockwise or counter-clockwise to one looking in the direction of the proper coordinate axis. Hence, $\Theta$ will be numerically equal to the parallelogram, that is, to the area of the displacement-ellipse divided by $\pi,$ and will be positive or negative
\Pg{g2-200}{200}according as a revolution from $\rho_{1}$ to $\rho_{2}$ appears clockwise or counter-clockwise to one looking in the direction of the wave-normal. Since $\rho_{1}$ and $\rho_{2}$ are determined by displacements in planes one-quarter of a wave-length distant from each other, and the plane to which the latter relates lies on the side toward which the wave-normal is drawn, it follows that $\Theta$ is positive or negative according as the combination of displacements has the character of a right-handed or a left-handed screw.

\Num{g2-12-n10}{10}{S}The kinetic energy of the medium, which is to be estimated for an instant of no displacement, may be shown as in §~\Go{g2-11-n7}{7} of the former paper (page~\Go{g2-185}{185} of this volume) to consist of two parts, of which one relates to the regular flux ($\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$), and the other to the irregular flux ($\dot{\xi}'$, $\dot{\eta}'$, $\dot{\zeta}'$). The first, in the notation of that paper, is represented by
\[\tfrac{1}{2} \int (\dot{\xi} \text{ Pot } \dot{\xi} + \dot{\eta} \text{ Pot } \dot{\eta} + \dot{\zeta} \text{ Pot } \dot{\zeta}) dv,\]
which reduces to
\[\frac{l^2}{2\pi} \int (\dot{\xi}^2 + \dot{\eta}^2 + \dot{\zeta}^2)dv.\]
By substitution of the values given by equations (\Go{g2-e-12-1}{1}), we obtain for the kinetic energy due to the regular flux in a unit of volume
\[\text{T} = \frac{\pi l^2}{p^2} (\alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2 + \alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2). \tag*{\EqT{g2-e-12-10}(10)}\]

\Num{g2-12-n11}{11}{S}The kinetic energy of the irregular part of the flux is represented by the volume-integral
\[\int \tfrac{1}{2} (\dot{\xi}' \text{ Pot } \dot{\xi}' + \dot{\eta}' \text{ Pot } \dot{\eta}' + \dot{\zeta}' \text{ Pot } \dot{\zeta}') dv.\]
Now, since $\dot{\xi}' \dot{\eta}'$, $\dot{\zeta}'$ are everywhere linear functions of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ \textit{and diff. coeff.} (see §~\Go{g2-12-n4}{4}), and since the integrations implied in the notation $Pot$ may be confined to a sphere of which the radius is small in comparison with a wave length,\footnote{See §~\Go{g2-11-n9}{9} of the former paper, on page~\Go{g2-187}{187} of this volume.} and since within such a sphere $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ \textit{and diff. coeff.} are sufficiently determined (in a linear form), by the values of the same twelve quantities at the center of the sphere, it follows that $\text{Pot } \dot{\xi}'$, $\text{Pot } \dot{\eta}'$, $\text{Pot }\dot{\zeta}'$ must be linear functions of the values of $\dot{\xi}$, $\eta$, $\dot{\zeta}$ \textit{and diff. coeff.} at the point for which the potential is sought. Hence,
\[\tfrac{1}{2} (\dot{\xi}' \text{ Pot } \dot{\xi}' + \dot{\eta}' \text{ Pot } \dot{\eta}' + \dot{\zeta}' \text{ Pot } \dot{\zeta}')\]
will be a quadratic function of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ \textit{and diff. coeff.} But the seventy-eight coefficients by which this function is expressed will vary with the position of the point considered with respect to the surrounding molecules.

\Pg{g2-201}{201}Yet, as in the case of the statical energy, we may substitute the average values of these coefficients for the coefficients themselves in the integral by which we obtain the energy of any considerable space. The kinetic energy due to the irregular part of the flux is thus reduced to a quadratic function of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ \textit{and diff. coeff.} which has constant coefficients for a given medium and light of a given period.

The function may be divided into three parts, of which the first contains the squares and products of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta},$ the second the products of $\dot{\xi}$, $\dot{\eta}$, $\dot{\zeta}$ with their differential coefficients, and the third, which may be neglected, the squares and products of the differential coefficients.

We may proceed with the reduction precisely as in the case of the statical energy, except that the differentiations with respect to the time will introduce the constant factor $\frac{4\pi^2}{p^2}.$ This will give for the first part of the kinetic energy of the irregular flux per unit of volume
\[\begin{gathered}\text{T}_{'}' = \frac{2\pi^2}{p^2}(\text{A}' \alpha_{1}^2 + \text{B}' \beta_{1}^2 + \text{C}' \gamma_{1}^2 + \text{E}' \beta_{1} \gamma_{1} + \text{F}' \gamma_{1} \alpha_{1} + \text{G}' \alpha_{1}\beta_{1}) \\ + \frac{2\pi^2}{p^2}(\text{A}' \alpha_{2}^2 + \text{B}' \beta_{2}^2 + \text{C}' \gamma_{2}^2 + \text{E}' \beta_{2} \gamma_{2} + \text{F}' \gamma_{2} \alpha_{2} + \text{G}' \alpha_{2}\beta_{2}),\end{gathered} \tag*{\EqT{g2-e-12-11}(11)}\]
and for the second part of the same
\[\begin{aligned} \text{T}_{''}' & = \frac{4\pi^2 \Phi '}{p^2 l} \Theta \\ & = \frac{4\pi^2 \Phi '}{p^2 l}[\text{L} (\beta_{1} \gamma_{2} - \gamma_{1}\beta_{2}) + \text{M} (\gamma_{1}\alpha_{2} - \alpha_{1} \gamma_{2}) + \text{N} (\alpha_{1} \beta_{2} - \beta_{1} \alpha_{2})], \end{aligned} \tag*{\EqT{g2-e-12-12}(12)}\]
where $\text{A}'$, $\text{B}'$, $\text{C}'$, $\text{E}'$, $\text{F}'$, $\text{G}'$ are constant, and $\Phi '$ a quadratic function of $\text{L, M,}$ and $\text{N},$ for a given medium and light of a given period.

\Num{g2-12-n12}{12}{S}Equating the statical and kinetic energies, we have
\[\text{S}_{'} + \text{S}_{''} = \text{T} + \text{T}_{'}' + \text{T}_{''}',\]
that is, by equations (\Go{g2-e-12-6}{6}), (\Go{g2-e-12-9}{9}), (\Go{g2-e-12-10}{10}), (\Go{g2-e-12-11}{11}), and (\Go{g2-e-12-12}{12}),
\[\begin{aligned} & \tfrac{1}{2} (\text{A} \alpha_{1}^2 + \text{B} \beta_{1}^2 + \text{C} \gamma_{1}^2 + \text{E} \beta_{1} \gamma_{1} + \text{F} \gamma_{1} \alpha_{1} + \text{G} \alpha_{1}\beta_{1})\\ + & \tfrac{1}{2} (\text{A} \alpha_{2}^2 + \text{B} \beta_{2}^2 + \text{C} \gamma_{2}^2 + \text{E} \beta_{2} \gamma_{2} + \text{F} \gamma_{2} \alpha_{2} + \text{G} \alpha_{2}\beta_{2})\\ + & \frac{\Phi}{l} [\text{L} (\beta_{1} \gamma_{2} - \gamma_{1}\beta_{2}) + \text{M} (\gamma_{1}\alpha_{2} - \alpha_{1} \gamma_{2}) + \text{N} (\alpha_{1} \beta_{2} - \beta_{1} \alpha_{2})]\\ = & \frac{\pi l^2}{p^2} (\alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2 + \alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2)\\ + & \frac{2 \pi^2}{p^2} (\text{A}' \alpha_{1}^2 + \text{B}' \beta_{1}^2 + \text{C}' \gamma_{1}^2 + \text{E}' \beta_{1} \gamma_{1} + \text{F}' \gamma_{1} \alpha_{1} + \text{G}' \alpha_{1}\beta_{1}) \\ + & \frac{2 \pi^2}{p^2} (\text{A}' \alpha_{2}^2 + \text{B}' \beta_{2}^2 + \text{C}' \gamma_{2}^2 + \text{E}' \beta_{2} \gamma_{2} + \text{F}' \gamma_{2} \alpha_{2} + \text{G}' \alpha_{2}\beta_{2}) \\ + & \frac{4\pi^2 \Phi '}{p^2 l}[\text{L} (\beta_{1} \gamma_{2} - \gamma_{1}\beta_{2}) + \text{M} (\gamma_{1}\alpha_{2} - \alpha_{1} \gamma_{2}) + \text{N} (\alpha_{1} \beta_{2} - \beta_{1} \alpha_{2})]. \end{aligned} \tag*{\EqT{g2-e-12-13}(13)}\]
\Pg{g2-202}{202}If we set
\[a = \frac{\text{A}}{2\pi} - \frac{2 \pi \text{A}'}{p^2},\quad b = \frac{\text{B}}{2\pi} - \frac{2 \pi \text{B}'}{p^2},\ \quad \text{etc.,} \tag*{\EqT{g2-e-12-14}(14)}\]
and
\[\phi = \frac{\Phi}{2\pi p} - \frac{2 \pi \Phi '}{p^3}, \tag*{\EqT{g2-e-12-15}(15)}\]
the equation reduces to
\[\begin{aligned} & a \alpha_{1}^2 + b \beta_{1}^2 + c \gamma_{1}^2 + e \beta_{1} \gamma_{1} + f \gamma_{1} \alpha_{1} + g \alpha_{1} \beta_{1}\\ + & a \alpha_{2}^2 + b \beta_{2}^2 + c \gamma_{2}^2 + e \beta_{2} \gamma_{2} + f \gamma_{2} \alpha_{2} + g \alpha_{2} \beta_{2}\\ + & \frac{2p \phi}{l} [\text{L}(\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2}) + \text{M}(\gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2})]\\ = & \frac{l^2}{p^2} (\alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2 + \alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2), \end{aligned} \tag*{\EqT{g2-e-12-16}(16)}\]
where ${a, b, c, e, f, g}$ are constant, and $\phi$ a quadratic function of $\text{L, M, N,}$ for a given medium and light of a given period.

\Num{g2-12-n13}{13}{S}Now this equation, which expresses a relation between the constants of the equations of wave-motion (\Go{g2-e-12-1}{1}), will apply, with those equations, not only to such vibrations as actually take place, but also to such as we may imagine to take place under the influence of constraints determining the type of vibration. The free or unconstrained vibrations, with which alone we are concerned, are characterized by this, that infinitesimal variations (by constraint) of the type of vibration, that is, of the ratios of the quantities ${\alpha_{1}, \beta_{1}, \gamma_{1}, \alpha_{2}, \beta_{2}, \gamma_{2},}$ will not affect the period by any quantity of the same order of magnitude.\footnote{Compare §~\Go{g2-11-n11}{11} of the former paper, page~\Go{g2-189}{189} of this volume.} These variations must however be consistent with equations (\Go{g2-e-12-4}{4}), which require that
\[\text{L }d\alpha_{1} + \text{M }d\beta_{1} + \text{N }d\gamma_{1} = 0,\quad \text{L }d\alpha_{2} + \text{M }d\beta_{2} + \text{N }d\gamma_{2} = 0. \tag*{\EqT{g2-e-12-17}(17)}\]
Hence, to obtain the conditions which characterize free vibration, we may differentiate equation (\Go{g2-e-12-16}{16}) with respect to ${\alpha_{1}, \beta_{1}, \gamma_{1}, \alpha_{2}, \beta_{2}, \gamma_{2},}$ regarding all other letters as constant, and give to ${d\alpha_{1}, d\beta_{1}, d\gamma_{1}, d\alpha_{2}, d\beta_{2}, d\gamma_{2},}$ such values as are consistent with equations (\Go{g2-e-12-17}{17}). Now ${d\alpha_{1}, d\beta_{1}, d\gamma_{1},}$ are independent of ${d\alpha_{2}, d\beta_{2}, d\gamma_{2},}$ and for either three variations, values proportional either to ${\alpha_{1}, \beta_{1}, \gamma_{1},}$ or to ${\alpha_{2}, \beta_{2}, \gamma_{2},}$ are possible. If, then, we differentiate equation (\Go{g2-e-12-16}{16}) with respect to ${\alpha_{1}, \beta_{1}, \gamma_{1},}$ and substitute first ${\alpha_{1}, \beta_{1}, \gamma_{1},}$ and then ${\alpha_{2}, \beta_{2}, \gamma_{2},}$ for ${d\alpha_{1}, d\beta_{1}, d\gamma_{1},}$ and also differentiate with respect to ${\alpha_{2}, \beta_{2}, \gamma_{2},}$ with similar substitutions, we shall obtain all the independent equations which this principle will yield.

If we differentiate with respect to ${\alpha_{1}, \beta_{1}, \gamma_{1},}$ and write ${\alpha_{1}, \beta_{1}, \gamma_{1},}$ for ${d\alpha_{1}, d\beta_{1}, d\gamma_{1},}$ we obtain
\[\begin{aligned} & a \alpha_{1}^2 + b \beta_{1}^2 + c \gamma_{1}^2 + e \beta_{1} \gamma_{1} + f \gamma_{1} \alpha_{1} + g \alpha_{1} \beta_{1}\\ + & \frac{p \phi}{l} [\text{L}(\beta_{1}\gamma_{2} - \gamma_{1}\beta_{2}) + \text{M}(\gamma_{1}\alpha_{2} - \alpha_{1}\gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2})]\\ = & \frac{l^2}{p^2} (\alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2). \end{aligned} \tag*{\EqT{g2-e-12-18}(18)}\]
\Pg{g2-203}{203}If we differentiate with respect to $\alpha_{1}$, $\beta_{1}$, $\gamma_{1},$ and write $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ for $d\alpha_{1}$, $d\beta_{1}$, $d\gamma_{1},$ we obtain
\[\begin{aligned} 2a \alpha_{1} \alpha_{2} + 2b\beta_{1} \beta_{2} & + 2c\gamma_{1} \gamma_{2} + e(\beta_{1}\gamma_{2} + \gamma_{1}\beta_{2}) + f(\gamma_{1}\alpha_{2} + \alpha_{1}\gamma_{2})\\ & + g(\alpha_{1} \beta_{2} + \beta_{1} \alpha_{2}) = \frac{2l^2}{p^2} (\alpha_{1} \alpha_{2} + \beta_{1} \beta_{2} + \gamma_{1} \gamma_{2}). \end{aligned} \tag*{\EqT{g2-e-12-19}(19)}\]
If we differentiate with respect to $\alpha_{2}$, $\beta_{2}$, $\gamma_{2},$ and write $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ for $d\alpha_{2}$, $d\beta_{2}$, $d\gamma_{2},$ we obtain
\[\begin{aligned} & a \alpha_{2}^2 + b\beta_{2}^2 + c\gamma_{2}^2 + e\beta_{2}\gamma_{2} + f\gamma_{2}\alpha_{2} + g\alpha_{2}\beta_{2}\\ + & \frac{p \phi}{l} [\text{L} (\beta_{1} \gamma_{2} - \gamma_{1}\beta_{2}) + \text{M} (\gamma_{1} \alpha_{2} - \alpha_{1} \gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2})]\\ = & \frac{l^2}{p^2} (\alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2). \end{aligned} \tag*{\EqT{g2-e-12-20}(20)}\]
The equation derived by differentiating with respect to $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ and writing $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ for $d\alpha_{2}$, $d\beta_{2}$, $d\gamma_{2},$ is identical with (\Go{g2-e-12-19}{19}). We should also observe that equations (\Go{g2-e-12-18}{18}) and (\Go{g2-e-12-20}{20}) by addition give equation (\Go{g2-e-12-16}{16}), which therefore will not need to be considered in addition to the last three equations.

\Num{g2-12-n14}{14}{S}The geometrical signification of our equations may now be simplified by a suitable choice of the position of the origin of coordinates, which is as yet wholly arbitrary.

We shall hereafter suppose that the origin is placed in a plane of maximum or minimum displacement,\footnote{The reader will perceive that an earlier limitation of the position of the origin by a supposition of this nature, involving a limitation of the values of $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$, $\alpha_{2}$, $\beta_{2}$, $\gamma_{2},$ would have been embarrassing in the operations of the last paragraph.} if such there are. In the case of circular polarization, in which the displacements are everywhere equal, its position is immaterial. The lines $\rho_{1}$ and $\rho_{2},$ of which $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ and $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ are respectively the components, will now be the semi-axes of the displacement-ellipse, and therefore at right angles. (See §~\Go{g2-12-n9}{9}.) The case of circular polarization will not constitute any exception. Hence,
\[\alpha_{1}\alpha_{2} + \beta_{1}\beta_{2} + \gamma_{1}\gamma_{2} = 0, \tag*{\EqT{g2-e-12-21}(21)}\]
and by §~\Go{g2-12-n9}{9},
\[\Theta = \text{L} (\beta_{1} \gamma_{2} - \gamma_{1}\beta_{2}) + \text{M} (\gamma_{1} \alpha_{2} - \alpha_{1} \gamma_{2}) + \text{N}(\alpha_{1}\beta_{2} - \beta_{1}\alpha_{2}) = \pm \rho_{1}\rho_{2}, \tag*{\EqT{g2-e-12-22}(22)}\]
where we are to read $+$ or $-$ in the last member according as the system of displacements has the character of a right-handed or a left-handed screw.

\Num{g2-12-n15}{15}{S}Equation (\Go{g2-e-12-19}{19}) is now reduced to the form
\[\begin{aligned} 2a \alpha_{1} \alpha_{2} + 2b\beta_{1} \beta_{2} + 2c\gamma_{1} \gamma_{2} & + e(\beta_{1}\gamma_{2} + \gamma_{1}\beta_{2})\\ & + f(\gamma_{1}\alpha_{2} + \alpha_{1}\gamma_{2}) + g(\alpha_{1} \beta_{2} + \beta_{1} \alpha_{2}) = 0, \end{aligned} \tag*{\EqT{g2-e-12-23}(23)}\]
\Pg{g2-204}{204}which has a very simple geometrical signification. If we consider the ellipsoid
\[ax^2 + by^2 + cz^2 + eyz + fzx + gxy, \tag*{\EqT{g2-e-12-24}(24)}\]
and especially its central section by a plane parallel to the planes of the wave-system which we are considering, it will easily appear that the equation
\[\begin{aligned} 2ax_{1}x_{2} + 2by_{1}y_{2} + 2cz_{1}z_{2} & + e(y_{1}z_{2} + z_{1}y_{2})\\ & + f(z_{1}x_{2} + x_{1}z_{2}) + g(x_{1}y_{2} + y_{1}x_{2}) = 0 \end{aligned}\]
will hold of any two points $x_{1}$, $y_{1}$, $z_{1}$ and $x_{2}$, $y_{2}$, $z_{2}$ which belong to conjugate diameters of this central section. Therefore equation (\Go{g2-e-12-23}{23}) expresses that the displacements $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ and $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ are parallel to conjugate diameters of the central section of the ellipsoid (\Go{g2-e-12-24}{24}) by a wave-plane. But since the displacements $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ and $\alpha_{2}$, $\beta_{2}$, $\gamma_{2}$ are also at right angles to each other, it follows that they are parallel to the axes of the central section of the ellipsoid (\Go{g2-e-12-24}{24}) by a wave-plane. That is:---The axes of the displacement-ellipse coincide in direction with those of a central section of the ellipsoid (\Go{g2-e-12-24}{24}) by a wave-plane.

\Num{g2-12-n16}{16}{S}If we write $\text{U}_{1}$, $\text{U}_{2}$ for the reciprocals of the semi-axes of the central section of the ellipsoid (\Go{g2-e-12-24}{24}) by a wave-plane, $\text{U}_{1}$ being the reciprocal of the one to which the displacement $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}$ is parallel, we have
\[a\alpha_{1}^2 + b\beta_{1}^2 + c\gamma_{1}^2 + e\beta_{1}\gamma_{1} + f\gamma_{1}\alpha_{1} + g\alpha_{1}\beta_{1} = \text{U}_{1}^2 (\alpha_{1}^2 + \beta_{1}^2 + \gamma_{1}^2), \tag*{\EqT{g2-e-12-25}(25)}\]
as is at once evident if we substitute the coordinates of an extremity of the axis for the proportional quantities $\alpha_{1}$, $\beta_{1}$, $\gamma_{1}.$ So also
\[a\alpha_{2}^2 + b\beta_{2}^2 + c\gamma_{2}^2 + e\beta_{2}\gamma_{2} + f\gamma_{2}\alpha_{2} + g\alpha_{2}\beta_{2} = \text{U}_{2}^2 (\alpha_{2}^2 + \beta_{2}^2 + \gamma_{2}^2). \tag*{\EqT{g2-e-12-26}(26)}\]

If we write $\text{V}$ for the velocity of propagation of the system of progressive waves corresponding to the system of stationary waves which we have been considering, we shall have
\[\text{V} = \frac{l}{p}. \tag*{\EqT{g2-e-12-27}(27)}\]

By equations (\Go{g2-e-12-22}{22}), (\Go{g2-e-12-25}{25}), and (\Go{g2-e-12-26}{26}), equations (\Go{g2-e-12-18}{18}) and (\Go{g2-e-12-20}{20}) are reduced to the form
\[\text{U}_{1}^2 \rho_{1}^2 \pm \frac{\phi}{\text{V}} \rho_{1}\rho_{2} = \text{V}^2 \rho_{1}^2,\quad \text{U}_{2}^2 \rho_{2}^2 \pm \frac{\phi}{\text{V}} \rho_{1}\rho_{2} = \text{V}^2 \rho_{2}^2, \tag*{\EqT{g2-e-12-28}(28)}\]
where we are to read $+$ or $-$ according as the disturbance has the character of a right-handed or a left-handed screw. In a progressive system of waves, when the combination of displacements has the character of a right-handed screw, the rotations will be such as appear clockwise to the observer, who looks in the direction opposite to that of the propagation of light. We shall call such a ray \textit{right-handed}.

We may here observe that in case $\phi = 0$ the solution of these
\Pg{g2-205}{205}equations is very simple. We have necessarily either $\rho_{2} = 0$ and $\text{V}^2 = \text{U}_{1}^2,$ or $\rho_{1} = 0$ and $\text{V}^2 = \text{U}_{2}^2.$ In this case, the light is linearly polarized, and the directions of oscillation and the velocities of propagation are given by Fresnel's law. Experiment has shown that this is the usual case. We wish, however, to investigate the case in which $\phi$ does not vanish. Since the term containing $\phi$ arises from the consideration of those quantities which it was allowable to neglect in the first approximation, we may assume that $\phi$ is always very small in comparison with $\text{V}^3$, $\text{U}_{1}^3,$ or $\text{U}_{2}^3.$

\Num{g2-12-n17}{17}{S}Equations (\Go{g2-e-12-28}{28}) may be written
\[\text{V}^2 - \text{U}_{1}^2 = \pm \frac{\phi}{\text{V}} \frac{\rho_{2}}{\rho_{1}},\quad \text{V}^2 - \text{U}_{2}^2 = \pm \frac{\phi}{\text{V}} \frac{\rho_{1}}{\rho_{2}}. \tag*{\EqT{g2-e-12-29}(29)}\]

By multiplication we obtain
\[\text{V}^2 (\text{V}^2 - \text{U}_{1}^2)(\text{V}^2 - \text{U}_{2}^2) = \phi^2 . \tag*{\EqT{g2-e-12-30}(30)}\]
Since $\phi$ is a very small quantity, it is evident from inspection of this equation that it will admit three values of $\text{V}^2,$ of which one will be a very little greater than the greater of the two quantities $\text{U}_{1}^2$ and $\text{U}_{2}^2,$ another will be a very little less than the less of the same two quantities, and the third will be a very small quantity. It is evident that the values of $\text{V}^2$ with which we have to do are those which differ but little from $\text{U}_{1}^2$ and $\text{U}_{2}^2.$\footnote{We should not attribute any physical significance to the third value of $\text{V}^2.$ For this value would imply a wave-length very small in comparison with the length of ordinary waves of light, and with respect to which our fundamental assumption that the wave-length is very great in comparison with the distances of contiguous molecules would be entirely false. Our analysis, therefore, furnishes no reason for supposing that any such velocities are possible for the propagation of electrical disturbances.}

For the numerical computation of $\text{V},$ when $\text{U}_{1}$, $\text{U}_{2},$ and $\phi$ are known numerically, we may divide the equation by $\text{V}^2,$ and then solve it as if the second member were known. This will give
\[\text{V}^2 = \frac{\text{U}_{1}^2 + \text{U}_{2}^2}{2} \pm \sqrt{\frac{\phi^2}{\text{V}^2} + \frac{(\text{U}_{1}^2 - \text{U}_{2}^2)^2}{4}}. \tag*{\EqT{g2-e-12-31}(31)}\]
By substituting $\text{U}_{1}\text{U}_{2}$ for $\text{V}^2$ in the second member, we may obtain a close approximation to the two values of $\text{V}^2.$ Each of the values obtained may be improved by substitution of that value for $\text{V}^2$ in the second member of the equation.

For either value of $\text{V}^2,$ we may easily find the ratio of $\rho_{1}$ to $\rho_{2},$ that is, the ratio of the axes of the displacement-ellipse, from one of equaticns (\Go{g2-e-12-29}{29}), or from the equation
\[\frac{\rho_{2}^2}{\rho_{1}^2} = \frac{\text{V}^2 - \text{U}_{1}^2}{\text{V}^2 - \text{U}_{2}^2} \tag*{\EqT{g2-e-12-32}(32)}\]
obtained by combining the two.

\Pg{g2-206}{206}In equations (\Go{g2-e-12-29}{29}), we are to read $+$ or $-$ in the second members, according as the ray is right-handed or left-handed. (See §~\Go{g2-12-n16}{16}.) It follows that if the value of $\phi$ is positive, the greater velocity will belong to a right-handed ray, and the smaller to a left-handed, but if the value of $\phi$ is negative, the opposite is the case. Except when $\phi = 0,$ and the polarization is linear, there will be one right-handed and one left-handed ray for any given wave-normal and period.

\Num{g2-12-n18}{18}{S}When $\text{U}_{1} = \text{U}_{2},$ equations (\Go{g2-e-12-29}{29}) give
\[\rho_{1} = \rho_{2},\quad \text{V}^2 = \text{U}^2 \pm \frac{\phi}{\text{V}},\]
where $\text{U}$ represents the common value of $\text{U}_{1}$ and $\text{U}_{2}.$ The polarization is therefore circular. The converse is also evident from equations (\Go{g2-e-12-29}{29}), viz., that a ray can be circularly polarized only when the direction of its wave-normal is such that $\text{U}_{1} = \text{U}_{2}.$ Such a direction, which is determined by a circular section of the ellipsoid (\Go{g2-e-12-24}{24}) precisely as an optic axis of a crystal which conforms to Fresnel's law of double refraction, may be called an optic axis, although its physical properties are not the same as in the more ordinary case.\footnote{Our experimental knowledge of circularly or elliptically polarizing media is confined to such as are optically either isotropic or uniaxial. The general theory of such media, embracing the case of two optic axes, has however been discussed by Professor von Lang (``Theorie der Circularpolarization,'' \textit{Sitz.-Ber. Wiener Akad.}, vol.~lxxv, p.~719). The general results of the present paper, although derived from physical hypotheses of an entirely different nature, are quite similar to those of the memoir cited. They would become identical, the writer believes, by the substitution of a constant for $\frac{p \phi}{l}$ or $\frac{\phi}{\text{V}}$ in the equations of this paper. (See especially equations (\Go{g2-e-12-18}{18}), (\Go{g2-e-12-20}{20}), (\Go{g2-e-12-28}{28}).)\par That a complete discussion of the subject on any theory must include the case of biaxial media having the property of circular or elliptical polarization, is evident from the consideration that it must at least be possible to produce examples of such media artificially. An isotropic or uniaxial crystal may be made biaxial by pressure. If it has the property of circular and elliptic polarization, that property cannot be wholly destroyed by the application of small pressures.} If we write $\text{V}_{\text{R}}$ and $\text{V}_{\text{L}},$ respectively, for the wave-velocities of the right-handed and left-handed rays, we have
\[\text{V}_{\text{R}}^2 = \text{U}^2 + \frac{\phi}{\text{V}_{\text{R}}},\quad \text{V}_{\text{L}}^2 = \text{U}^2 - \frac{\phi}{\text{V}_{\text{L}}}; \tag*{\EqT{g2-e-12-33}(33)}\]
whence
\[\text{V}_{\text{R}}^2 - \text{V}_{\text{L}}^2 = \phi \left( \frac{1}{\text{V}_{\text{R}}} + \frac{1}{\text{V}_{\text{L}}} \right) = \phi \frac{\text{V}_{\text{R}} + \text{V}_{\text{L}}}{\text{V}_{\text{R}} \text{V}_{\text{L}}},\]
and
\[\text{V}_{\text{R}} - \text{V}_{\text{L}} = \frac{\phi}{\text{V}_{\text{R}} \text{V}_{\text{L}}}. \tag*{\EqT{g2-e-12-34}(34)}\]

The phenomenon best observed with respect to an optic axis is the rotation of the plane of linearly polarized light. If we denote by $\theta$ the amount of this rotation per unit of the distance traversed by the wave-plane, regarding it as positive when it appears clockwise to the
\Pg{g2-207}{207}observer, who looks in the direction opposite to that of the propagation of the light,\footnote{When the rotation of the plane of polarization appears clockwise to the observer, it has the character of a \textit{left-handed} screw. But the circularly polarized ray to which $\text{V}_{\text{R}}$ relates, the rotation of which also appears clockwise to the observer, has the character of a \textit{right-handed} screw.} we have
\[\theta = \frac{\pi}{p}\left( \frac{1}{\text{V}_{\text{L}}} - \frac{1}{\text{V}_{\text{R}}} \right). \tag*{\EqT{g2-e-12-35}(35)}\]

By the preceding equation, this reduces to
\[\theta = \frac{\pi \phi }{p \text{V}_{\text{R}}^2 \text{V}_{\text{L}}^2}. \tag*{\EqT{g2-e-12-36}(36)}\]
Without any appreciable error, we may substitute $\text{U}^4$ for $\text{V}_{\text{R}}^2 \text{V}_{\text{L}}^2,$ which will give\footnote{The degree of accuracy of this substitution may be shown as follows. By (\Go{g2-e-12-33}{33}) \[\text{V}_{\text{R}} (\text{V}_{\text{R}}^2 - \text{U}^2) = \text{V}_{\text{L}} (\text{U}^2 - \text{V}_{\text{L}}^2),\] whence
\[\begin{aligned} \text{V}_{\text{R}}^3 + \text{V}_{\text{L}}^3 & = (\text{V}_{\text{R}} + \text{V}_{\text{L}}) \text{U}^2, \\ \text{V}_{\text{R}}^2 - \text{V}_{\text{R}} \text{V}_{\text{L}} + \text{V}_{\text{L}}^2 & = \text{U}^2, \\ \text{V}_{\text{R}} \text{V}_{\text{L}} & = \text{U}^2 - (\text{V}_{\text{R}} - \text{V}_{\text{L}})^2.\end{aligned}\]
}
\[\theta = \frac{\pi \phi}{p \text{U}^4}. \tag*{\EqT{g2-e-12-37}(37)}\]

\Num{g2-12-n19}{19}{S}Since these equations involve unknown functions of the period they will not serve for an exact determination of the relation between $\theta$ and the period. For a rough approximation, however, we may assume that the manner in which the general displacement in any small part of the medium distributes itself among the molecules and intermolecular spaces is independent of the period, being determined entirely by the values of $\xi$, $\eta$, $\zeta,$ and their differential coefficients with respect to the coordinates.\footnote{Compare §~\Go{g2-11-n12}{12} of the former paper, on page~\Go{g2-189}{189} of this volume.} For a fixed direction of the wave-normal, $\Phi$ and $\Phi '$ will then be constant. Now equations (\Go{g2-e-12-15}{15}) and (\Go{g2-e-12-36}{36}) give
\[\theta = \frac{\Phi}{2p^2 \text{V}_{\text{R}}^2 \text{V}_{\text{L}}^2} - \frac{2\pi^2 \Phi '}{p^4 \text{V}_{\text{R}}^2 \text{V}_{\text{L}}^2}. \tag*{\EqT{g2-e-12-38}(38)}\]
To express this result in terms of the quantities directly observed, we may use the equations
\[p = \frac{\lambda}{k},\quad \text{V}_{\text{R}} = \frac{k}{n_{\text{R}}},\quad \text{V}_{\text{L}} = \frac{k}{n_{\text{L}}},\quad \text{U} = \frac{k}{n},\]
where $k$ denotes the velocity of light \textit{in vacuo}, $\lambda$ the wave-length \textit{in vacuo} of the light employed, $n_{\text{R}}$, $n_{\text{L}}$ the absolute indices of refraction of the two rays, and $n$ the index for the optic axis as derived from the ellipsoid (\Go{g2-e-12-24}{24}) by Fresnel's law. We thus obtain
\[\theta = \frac{\Phi n_{\text{R}}^2 n_{\text{L}}^2}{2k^2 \lambda^2} - \frac{2\pi^2 \Phi ' n_{\text{R}}^2 n_{\text{L}}^2}{\lambda^4}. \tag*{\EqT{g2-e-12-39}(39)}\]
\Pg{g2-208}{208}In the case of uniaxial crystals, the direction of the optic axis is fixed. We may therefore write
\[\theta = n_{\text{R}}^2 n_{\text{L}}^2 \left( \frac{\text{K}}{\lambda^2} + \frac{\text{K}'}{\lambda^4} \right), \tag*{\EqT{g2-e-12-40}(40)}\]
regarding $\text{K}$ and $\text{K}'$ as constants. If we had used equation (\Go{g2-e-12-37}{37}), we should have had the factor $n^4$ instead of $n_{\text{R}}^2 n_{\text{L}}^2 .$ Since this factor varies but slowly with $\lambda,$ it may be neglected, if its omission is compensated in the values of $\text{K}$ and $\text{K}'.$ The formula being only approximative, such a simplification will not necessarily render it less accurate.

\Num{g2-12-n20}{20}{S}But without any such assumption as that contained in the last paragraph, we may easily obtain formulæ for the experimental determination of $\Phi$ and $\Phi '$ for the optic axis of a uniaxial crystal. Considerations analogous to those of §~\Go{g2-11-n13}{13} of the former paper (page~\Go{g2-190}{190} of this volume), show that in differentiating equation (\Go{g2-e-12-39}{39}) we may regard $\Phi$ and $\Phi '$ as constant, although they may actually vary with $\lambda.$ This equation may be written
\[\frac{\theta \lambda^2}{n^4} = \frac{\Phi}{2k^2} - \frac{2\pi^2 \Phi '}{\lambda^2}. \tag*{\EqT{g2-e-12-41}(41)}\]
Therefore,
\[\frac{d\left( \frac{\theta \lambda^2}{n^4} \right)}{d \left( \frac{1}{\lambda^2} \right)} = -2\pi^2 \Phi '. \tag*{\EqT{g2-e-12-42}(42)}\]
When $\Phi '$ has been determined by this equation, $\Phi$ may be found from the preceding.

\Num{g2-12-n21}{21}{S}If we wish to represent $\phi$ geometrically, like $\text{U}_{1}$ and $\text{U}_{2},$ we may construct the surfaces
\[\scriptstyle \text{A} \displaystyle x^2 + \scriptstyle \text{B} \displaystyle y^2 + \scriptstyle \text{C} \displaystyle z^2 + \scriptstyle \text{E} \displaystyle yz + \scriptstyle \text{F} \displaystyle zx + \scriptstyle \text{G} \displaystyle xy = \pm 1, \tag*{\EqT{g2-e-12-43}(43)}\]
the coefficients $\scriptstyle \text{A, B,}$ etc., being the same by which $\phi$ is expressed in terms of $\text{L}^2$, $\text{M}^2,$ etc. The numerical value of $\phi,$ for any direction of the wave-normal, will thus be represented by the square of the reciprocal of the radius vector of the surface drawn in the same direction. The positive or negative character of $\phi$ must be separately indicated. There are here two cases to be distinguished. If the sign of $\phi$ is the same in all directions, the surface will be an ellipsoid, and we have only to know whether all the values of $\phi$ are to be taken positively or all negatively. But if $\phi$ is positive for some directions and negative for others, the surface will consist of two conjugate hyperboloids, to one of which the positive, and to the other the negative values belong.

\Num{g2-12-n22}{22}{S}\Pg{g2-209}{209}The manner in which the ellipsoid (\Go{g2-e-12-24}{24}) may be partially determined by the relations of symmetry which the medium may possess, has been sufficiently discussed in the former paper.

With respect to the quantity $\phi,$ and the surfaces which determine it, the following principle is of fundamental importance. If one body is identical in its internal structure with the image by reflection of another, the values of $\phi$ in corresponding lines in the two bodies will be numerically equal but have opposite signs.\footnote{The necessity of the opposite signs will perhaps appear most readily from the consideration that the direction of rotation of the plane of polarization must be opposite in the two bodies.}

It follows that if a body is identical in internal structure with its own image by reflection, the value of $\phi$ (if not zero for all directions) must be positive for some directions and negative for others. Moreover, the above described surface by which $\phi$ is represented must consist of two conjugate hyperboloids, of which one is identical in form with the image by reflection of the other. This requires that the hyperboloids shall be right cylinders with conjugate rectangular hyperbolas for bases. A crystal characterized by such properties will belong to the tetragonal system. Since $\phi = 0$ for the optic axis, it would be difficult to distinguish a case of this kind from an ordinary uniaxial crystal, unless the ellipsoid (\Go{g2-e-12-24}{24}) should approach very closely to a sphere.\footnote{There is no difficulty in conceiving of the constitution of a body which would have the properties described above. Thus, we may imagine a body with molecules of a spiral form, of which one-half are right-handed and one-half left-handed, and we may suppose that the motion of electricity is opposed by a less resistance within them than without. If the axes of the right-handed molecules are parallel to the axis of $X$, and those of the left-handed molecules to the axis of $Y$, their effects would counterbalance one another when the wave-normal is parallel to the axis of $Z$. But when the wave-normal (of a beam of linearly polarized light) is parallel to the axis of $X$, the left-handed molecules would produce a left-handed (negative) rotation of the plane of polarization, the right-handed molecules having no effect; and when the wave-normal is parallel to the axis of $Y$, the reverse would be the case.}

It is only in the very limited case described in the last paragraph that a medium which is identical in its internal structure with its image by reflection can have the property of circular or elliptic polarization. To media which are unlike their images by reflection, and have the property of circular polarization, we may apply the following general principles.

If the medium has any axis of symmetry, the ellipsoid or hyperboloids which represent the values of $\phi$ will have an axis in the same direction. If the medium after a revolution of less than 180$^\circ$ about any axis is equivalent to the medium in its first position, the ellipsoid or hyperboloids will have an axis of revolution in that direction.

\Num{g2-12-n23}{23}{S}The laws of the propagation of light in plane waves, which
\Pg{g2-210}{210}have thus been derived from the single hypothesis that the disturbance by which light is transmitted consists of solenoidal electrical fluxes, and which apply to light of different colors and to the most general case of perfectly transparent and sensibly homogeneous media not subject to magnetic action,\footnote{The rotation of the plane of polarization which is produced by magnetic action has been discussed by Maxwell (\textit{Treatise on Electricity and Magnetism}, vol.~ii, chap.~xxi), and by Rowland (\textit{Amer. Journ. Math.}, vol.~iii, p.~107).} are essentially those which are generally received as embodying the results of experiment. In no particular, so far as the writer is aware, do they conflict with the results of experiment, or require the aid of auxiliary and forced hypotheses to bring them into harmony therewith.

In this respect, the electromagnetic theory of light stands in marked contrast with that theory in which the properties of an elastic solid are attributed to the ether,---a contrast which was very distinct in Maxwell's derivation of Fresnel's laws from electrical principles, but becomes more striking as we follow the subject farther into its details, and take account of the want of absolute homogeneity in the medium, so as to embrace the phenomena of the dispersion of colors and circular and elliptical polarization.
\PaperH{g2-paper-13}{\Pg{g2-211}{211}XIII.}{ON THE GENERAL EQUATIONS OF MONOCHROMATIC LIGHT IN MEDIA OF EVERY DEGREE OF TRANSPARENCY.}{First printed in the \textit{American Journal of Science}, third series, vol.~25, pp.~107--118 (February 1883).}

\Num{g2-13-n1}{1}{S}\textsc{The} last April and June numbers of this Journal\footnote{See pages~\Go{g2-182}{182}--\Go{g2-194}{194} and \Go{g2-195}{195}--\Go{g2-210}{210} of this volume.} contain an investigation of the velocity of plane waves of light, in which they are regarded as consisting of solenoidal electrical fluxes in an indefinitely extended medium of uniform and very fine-grained structure. It was also supposed that the medium was perfectly transparent, although without discussion of the physical properties on which transparency depends, and that the electrical motions were not complicated by any distinctively magnetic phenomena.

In the present paper\footnote{This paper contains, with some additional developments, the substance of a communication to the National Academy of Sciences in November, 1882.} the subject will be treated with more generality, so as to obtain the general equations of monochromatic light for media of every degree of transparency, whether sensibly homogeneous or otherwise, which have a very fine-grained molecular structure as measured by a wave-length of light. There will be no restriction with respect to magnetic influence, except that an oscillating magnetization of the medium will be excluded.\footnote{Where a body capable of magnetization is subjected to the influence of light (as when light is reflected from the surface of iron), there are two simple hypotheses which present themselves with respect to the magnetic state of the body. One is that the magnetic forces due to the light are not of sufficient duration to allow the molecular changes which constitute magnetization to take place to any sensible extent. The other is that the magnetization has a constant ratio to the magnetic force without regard to its duration. We might easily make a more general hypothesis which would embrace both of those mentioned as extreme cases, and which would be irreproachable from a theoretical stand-point; but it would complicate our equations to a degree which would not be compensated by their greater generality, since no phenomena depending on such magnetization have been observed, so far as the writer is aware, or are likely to be, except in a very limited class of cases.\par For the purposes of this paper, therefore, it has seemed better to exclude media capable of magnetization, except so far as the first mentioned hypothesis may be applicable. But it does not appear that this requires us to exclude cases in which the medium is subject to the influence of a permanent magnetic force, such as produces the phenomenon of the magnetic rotation of the plane of polarization.}

In order to conform as much as possible to the ordinary view of
\Pg{g2-212}{212}electrical phenomena,\footnote{It has, perhaps, retarded the acceptance of the electromagnetic theory of light that it was presented in connection with a theory of electrical action, which is probably more difficult to prove or disprove, and certainly presents more difficulties of comprehension, than the connection of optical and electrical phenomena, and which, as resting largely on \textit{a priori} considerations, must naturally appear very differently to different minds. Moreover, the mathematical method by which the subject was treated, while it will remain a striking monument of its author's originality of thought, and profoundly modify the development of mathematical physics, must nevertheless, by its wide departure from ordinary methods, have tended to repel such as might not make it a matter of serious study.} we shall not introduce at first the hypothesis of Maxwell that electrical fluxes are solenoidal.\footnote{A flux is said to be \textit{solenoidal} when it satisfies the conditions which characterize the motion of an incompressible fluid,---in other words, if $u$, $v$, $w$ are the rectangular components of the flux, when \[\frac{du}{dx} + \frac{dv}{dy} + \frac{dw}{dz} = 0,\] and the normal component of the flux is the same on both sides of any surfaces of discontinuity which may exist.} Our results, however, will be such as to require us to admit the substantial truth of this hypothesis, if we regard the processes involved in the transmission of light as electrical.

With regard to the undetermined questions of electrodynamic induction, we shall adopt provisionally that hypothesis which appears the most simple, yet proceed in such a manner that it will be evident exactly how our results must be altered, if we prefer any other hypothesis.

Electrical quantities will be treated as measured in electromagnetic units.

\Num{g2-13-n2}{2}{S}We must distinguish, as before, between the \textit{actual} electrical displacements, which are too complicated to follow in detail with analysis, and which in their minutiæ elude experimental demonstration, and the displacements as \textit{averaged} for spaces which are large enough to smooth out their minor irregularities, but not so large as to obliterate to any sensible extent those more regular features of the electrical motion, which form the subject of optical experiment. These spaces must therefore be large as measured by the least distances between molecules, but small as measured by a wave-length of light. We shall also have occasion to consider similar averages for other quantities, as electromotive force, the electrostatic potential, etc. It will be convenient to suppose that the space for which the average is taken is the same in all parts of the field,\footnote{This is rather to fix our ideas, than on account of any mathematical necessity. For the space for which the average is taken may in general be considerably varied without sensibly affecting the value of the average.} say a sphere of uniform radius having its center at the point considered.

Whatever may be the quantities considered, such averages will be represented by the notation
\[[\,\,\,\,]_{\text{Ave}}.\]

\Pg{g2-213}{213}If, then, $\xi$, $\eta$, $\zeta$ denote the components of the actual displacement at the point considered,
\[[\xi]_{\text{Ave}},\quad [\eta]_{\text{Ave}},\quad [\zeta]_{\text{Ave}}\]
will represent the average values of these components in the small sphere about that point. These average values we shall treat as functions of the coordinates of the center of the sphere and of the time, and may call them, for brevity, the \textit{average values} of $\xi$, $\eta$, $\zeta.$ But however they may be designated, it is essential to remember that it is a space-average for a certain very small space, and never a time-average, that is intended.

The object of this paper will be accomplished when we have expressed (explicitly or implicitly) the relations which subsist between the values of $[\xi]_{\text{Ave}}$, $[\eta]_{\text{Ave}}$, $[\zeta]_{\text{Ave}}$ at different times and in different parts of the field,---in other words, when we have found the conditions which these quantities must satisfy as functions of the time and the coordinates.

\Num{g2-13-n3}{3}{S}Let us suppose that luminous vibrations of any one period\footnote{There is no real loss of generality in making the light monochromatic, since in every case it may be divided into parts, which are separately propagated, and each of which is monochromatic to any required degree of approximation.} are somewhere excited, and that the disturbance is propagated through the medium. The motions which are excited in any part of the medium, and the forces by which they are kept up, will be expressed by harmonic functions of the time, having the same period,\footnote{It is of course possible that the expressions for the forces and displacements should have constant terms. But these will disappear, if the displacements are measured from the state of equilibrium about which the system vibrates, and we leave out of account in measuring the forces (and the electrostatic potential) that which would belong to the system in the state of equilibrium. To prevent misapprehension, it should be added that the term \textit{electrical displacement} is \textit{not} used in the restricted sense of \textit{dielectric displacement} or \textit{polarization}. The variation of the electrical displacement, as the term is used in this paper, constitutes what Maxwell calls the total motion of electricity or true current, and what he divides into two parts, which he distinguishes as the current of conduction and the variation of the electrical displacement. Such a division of the total motion of electricity is not necessary for the purposes of this paper, and the term displacement is used with reference to the total motion of electricity in a manner entirely analogous to that in which the term is ordinarily used in the theory of wave-motion.} as may be proved by the single principle of the superposition of motions quite independently of any theory of the constitution of the medium, or of the nature of the motions, as electrical or otherwise. This is equally true of the actual motions, and of the averages which we are to consider. We may therefore set
\[\left.\begin{array}{@{}L@{}}[\xi]_{\text{Ave}} = \alpha_{1} \cos \frac{2\pi}{p}t + \alpha_{2} \sin \frac{2\pi}{p}t, \\\noalign{\vskip 6pt} \text{etc.,}\end{array}\right\} \tag*{\EqT{g2-e-13-1}(1)}\]
\Pg{g2-214}{214}where $t$ denotes the time, $p$ the period, and $\alpha_{1}$, $\alpha_{2},$ functions of the coordinates. It follows that
\[\left.\begin{array}{@{}L@{}}[\ddot{\xi}]_{\text{Ave}} = -\frac{4\pi^2}{p^2} [\xi]_{\text{Ave}}, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g2-e-13-2}(2)}\]

\Num{g2-13-n4}{4}{S}Now, on the electrical theory, these motions are excited by electrical forces, which are of two kinds, distinguished as electrostatic and electrodynamic. The electrostatic force is determined by the electrostatic potential. If we write $q$ for the actual value of the potential, and $[q]_{\text{Ave}}$ for its value as averaged in the manner specified above, the components of the actual electrostatic force will be
\[-\frac{dq}{dx},\quad -\frac{dq}{dy},\quad -\frac{dq}{dz};\]
and for the average values of these components in the small spaces described above we may write
\[-\frac{d[q]_{\text{Ave}}}{dx},\quad -\frac{d[q]_{\text{Ave}}}{dy},\quad -\frac{d[q]_{\text{Ave}}}{dz},\]
for it will make no difference whether we take the average before or after differentiation.

\Num{g2-13-n5}{5}{S}The electrodynamic force is determined by the acceleration of electrical flux in all parts of the field, but physicists are not entirely agreed in regard to the laws by which it is determined. This difference of opinion is however of less importance, since it will not affect the result if electrical fluxes are always solenoidal. According to the most simple law, the components of the force are given by the volume-integrals
\[-\iiint \frac{\ddot{\xi}}{r}dv,\quad -\iiint \frac{\ddot{\eta}}{r}dv,\quad -\iiint \frac{\ddot{\zeta}}{r}dv,\]
where $dv$ represents an element of volume, and $r$ the distance of this element from the point for which the value of the electromotive force is to be determined. In other words, the components of the force at any point are determined from the components of acceleration in all parts of the field by the same process by which (in the theories of gravitation, etc.) the value of the potential at any point is determined from the density of matter in all parts of space, except that the sign is to be reversed. Adopting this law, provisionally at least, we may express it by saying that the components of electrodynamic force are equal to the potentials taken negatively of the components of acceleration of electrical flux. And we may write, for brevity,
\[-\text{Pot }\ddot{\xi},\quad -\text{Pot }\ddot{\eta},\quad -\text{Pot }\ddot{\zeta},\]
for the components of force, using the symbol $Pot$ to denote the operation by which the potential of a mass is derived from its
\Pg{g2-215}{215}density. For the average values of these components in the small spaces defined above, we may write
\[-\text{Pot }[\ddot{\xi}]_{\text{Ave}},\quad -\text{Pot }[\ddot{\eta}]_{\text{Ave}},\quad -\text{Pot }[\ddot{\zeta}]_{\text{Ave}},\]
since it will make no difference whether we take the average before or after the operation of taking the potential.

\Num{g2-13-n6}{6}{S}If we write $\text{X, Y, Z}$ for the components of the total electromotive force (electrostatic and electrodynamic), we have
\[\left.\begin{array}{@{}L@{}}[\text{X}]_{\text{Ave}} = -\text{Pot } [\ddot{\xi}]_{\text{Ave}} - \frac{d[q]_{\text{Ave}}}{dx}, \\\noalign{\vskip 6pt} \text{etc.,}\end{array}\right\} \tag*{\EqT{g2-e-13-3}(3)}\]
or by (\Go{g2-e-13-2}{2})
\[\left.\begin{array}{@{}L@{}}[\text{X}]_{\text{Ave}} = \frac{4\pi^2}{p^2} \text{Pot } [{\xi}]_{\text{Ave}} - \frac{d[q]_{\text{Ave}}}{dx}, \\\noalign{\vskip 6pt} \text{etc.}\end{array}\right\} \tag*{\EqT{g2-e-13-4}(4)}\]

It will be convenient to represent these relations by a vector notation. If we represent the displacement by $\mathsf{U},$ and the electromotive force by $\mathsf{E},$ the three equations of (\Go{g2-e-13-3}{3}) will be represented by the single vector equation
\[[\mathsf{E}]_{\text{Ave}} = -\text{Pot } [\ddot{\mathsf{U}}]_{\text{Ave}} - \nabla [q]_{\text{Ave}}, \tag*{\EqT{g2-e-13-5}(5)}\]
and the three equations of (\Go{g2-e-13-4}{4}) by the single vector equation
\[[\mathsf{E}]_{\text{Ave}} = \frac{4\pi^2}{p^2} \text{Pot } [\mathsf{U}]_{\text{Ave}} - \nabla [q]_{\text{Ave}}, \tag*{\EqT{g2-e-13-6}(6)}\]
where, in accordance with quaternionic usage, $\nabla [q]_{\text{Ave}}$ represents the vector which has for components the derivatives of $[q]_{\text{Ave}}$ with respect to rectangular coordinates. The symbol $Pot$ in such a vector equation signifies that the operation which is denoted by this symbol in a scalar equation is to be performed upon each of the components of the vector.

\Num{g2-13-n7}{7}{S}We may here observe that if we are not satisfied with the law adopted for the determination of electrodynamic force we have only to substitute for $- Pot$ in these vector equations, and in those which follow, the symbol for the operation, whatever it may be, by which we calculate the electrodynamic force from the acceleration.\footnote{The same would not be true of the corresponding scalar equations, (\Go{g2-e-13-3}{3}) and (\Go{g2-e-13-4}{4}). For one component of the force might depend upon all the components of acceleration. Such is in fact the case with the law of electromotive force proposed by Weber.} For the operation must be of such a character that if the acceleration consist of any number of parts, the force due to the whole acceleration will be the resultant of the forces due to the separate parts. It will evidently make no difference whether we take an average before or after such an operation.

\Num{g2-13-n8}{8}{S}\Pg{g2-216}{216}Let us now examine the relation which subsists between the values of $[\mathsf{E}]_{\text{Ave}}$ and $[\mathsf{U}]_{\text{Ave}}$ for the same point, that is, between the average electromotive force and the average displacement in a small sphere with its center at the point considered. We have already seen that the forces and the displacements are harmonic functions of the time having a common period.

A little consideration will show that if the average electromotive force in the sphere is given as a function of the time, the displacements in the sphere, both average and actual, must be entirely determined. Especially will this be evident, if we consider that since we have made the radius of the sphere very small in comparison with a wave-length, the average force must have sensibly the same value throughout the sphere (that is, if we vary the position of the center of the sphere for which the average is taken by a distance not greater than the radius, the value of the average will not be sensibly affected), and that the difference of the actual and average force at any point is entirely determined by the motions in the immediate vicinity of that point. If, then, certain oscillatory motions may be kept up in the sphere under the influence of electrostatic and electrodynamic forces due to the motion in the whole field, and if we suppose the motions in and very near that sphere to be unchanged, but the motions in the remoter parts of the field to be altered, only not so as to affect the average resultant of electromotive force in the sphere, the actual resultant of electromotive force will also be unchanged throughout the sphere, and therefore the motions in the sphere will still be such as correspond to the forces.

Now the average displacement is a harmonic function of the time having a period which we suppose given. It is therefore entirely determined for the whole time the vibrations continue by the values of the six quantities
\[[\xi]_{\text{Ave}},\quad [\eta]_{\text{Ave}},\quad [\zeta]_{\text{Ave}},\quad [\dot{\xi}]_{\text{Ave}},\quad [\dot{\eta}]_{\text{Ave}},\quad [\dot{\zeta}]_{\text{Ave}}\]
at any one instant. For the same reason the average electromotive force is entirely determined for the whole time by the values of the six quantities
\[[\text{X}]_{\text{Ave}},\quad [\text{Y}]_{\text{Ave}},\quad [\text{Z}]_{\text{Ave}},\quad [\dot{\text{X}}]_{\text{Ave}},\quad [\dot{\text{Y}}]_{\text{Ave}},\quad [\dot{\text{Z}}]_{\text{Ave}}\]
for the same instant. The first six quantities will therefore be functions of the second, and the principle of the superposition of motions requires that they shall be homogeneous functions of the first degree. And the second six quantities will be homogeneous functions of the first degree of the first six. The coefficients by which these functions are expressed will depend upon the nature of the medium in the vicinity of the point considered. They will also
\Pg{g2-217}{217}depend upon the period of vibration, that is, upon the color of the light.\footnote{The relations between the displacements in one of the small spaces considered and the average electromotive force is mathematically analogous to the relation between the displacements in a system of a high degree of complexity and certain forces exerted from without, which are harmonic functions of the time and under the influence of which the system vibrates. The ratio of the displacements to the forces will in general vary with the period, and may vary very rapidly.\par An example in which these functions vary very rapidly with the period is afforded by the phenomena of selective absorption and abnormal dispersion.}

We may therefore write in vector notation
\[[\mathsf{E}]_{\text{Ave}} = \Phi [\mathsf{U}]_{\text{Ave}} + \Psi [\dot{\mathsf{U}}]_{\text{Ave}} \tag*{\EqT{g2-e-13-7}(7)}\]
where $\Phi$ and $\Psi$ denote linear functions.\footnote{A vector is said to be a linear function of another, when the three components of the first are homogeneous functions of the first degree of the three components of the second.}

The optical properties of media are determined by the form of these functions. But all forms of linear functions would not be consistent with the principle of the conservation of energy.

In media which are more or less opaque, and which therefore absorb energy, $\Psi$ must be of such a form that the function always makes an acute angle (or none) with the independent variable. In perfectly transparent media, $\Psi$ must vanish, unless the function is at right angles to the independent variable. So far as is known, the last occurs only when the medium is subject to magnetic influence. In perfectly transparent media, the principle of the conservation of energy requires that $\Phi$ should be self-conjugate, i.e., that for three directions at right angles to one another, the function and independent variable should coincide in direction.

In all isotropic media not subject to magnetic influence, it is probable that $\Phi$ and $\Psi$ reduce to numerical coefficients, as is certainly the case with $\Phi$ for transparent isotropic media.

\Num{g2-13-n9}{9}{S}Comparing the two values of $[\mathsf{E}]_{\text{Ave}},$ we have
\[\frac{4\pi^2}{p^2} \text{Pot }[\mathsf{U}]_{\text{Ave}} - \nabla [q]_{\text{Ave}} = \Phi [\mathsf{U}]_{\text{Ave}} + \Psi [\dot{\mathsf{U}}]_{\text{Ave}}. \tag*{\EqT{g2-e-13-8}(8)}\]

This equation, in connection with that by which we express the solenoidal character of the displacements, if we regard them as necessarily solenoidal, or in connection with that which expresses the relation between the electrostatic potential and the displacements, if we reject the solenoidal hypothesis, may be regarded as the general equation of the vibrations of monochromatic light, considered as oscillating electrical fluxes. For the symbol \textit{Pot}, however, we must substitute the symbol representing the operation by which electromotive force is calculated from acceleration of flux, with the negative sign, if we are not satisfied with the law provisionally adopted.

\Pg{g2-218}{218}It is important to observe that the existence of molecular vibrations of ponderable matter, due to the passage of light through the medium, will not affect the reasoning by which this equation has been established, provided that the nature and intensity of these vibrations in any small part of the medium (as measured by a wave-length) are entirely determined by the electrical forces and motions in that part of the medium. But the equation would not hold in case of molecular vibrations due to magnetic force. Such vibrations would constitute an oscillating magnetization of the medium, which has already been excluded from the discussion.

The supposition which has sometimes been made,\footnote{See Weber, \textit{Abhandl. d. K. Sächs. Gesellsch. d. Wiss.}, vol.~vi, pp.~593--597; Lorberg, \textit{Crelle's Journal}, vol.~lxi, p.~55.} that electricity possesses a certain mass or inertia, would not at all affect the validity of the equation.

\Num{g2-13-n10}{10}{S}The equation may be reduced to a form in some respects more simple by the use of the so-called imaginary quantities. We shall write $\iota$ for $\sqrt{(-1)}.$ If we differentiate with respect to the time, and substitute $-\frac{4\pi^2}{p^2}[\mathsf{U}]_{\text{Ave}}$ for $[\ddot{\mathsf{U}}]_{\text{Ave}},$ we obtain
\[\frac{4\pi^2}{p^2}\text{Pot }[\dot{\mathsf{U}}]_{\text{Ave}} - \nabla [\dot{q}]_{\text{Ave}} = \Phi[\dot{\mathsf{U}}]_{\text{Ave}} - \frac{4\pi^2}{p^2} \Psi [\mathsf{U}]_{\text{Ave}}.\]
If we multiply this equation by $\iota,$ either alone or in connection with any real factor, and add it to the preceding, we shall obtain an equation which will be equivalent to the two of which it is formed. Multiplying by $-\frac{p \iota}{2\pi}$ and adding, we have
\[\begin{aligned} & \frac{4\pi^2}{p^2}\text{Pot } \left( [\mathsf{U}]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{\mathsf{U}}]_{\text{Ave}} \right) - \nabla \left( [q]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{q}]_{\text{Ave}} \right) \\ & \qquad\qquad = \left( \Phi + \iota \frac{2\pi}{p} \Psi \right) \left( [\mathsf{U}]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{\mathsf{U}}]_{\text{Ave}} \right).\end{aligned}\]
If we set
\[\mathsf{W} = [\mathsf{U}]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{\mathsf{U}}]_{\text{Ave}}, \tag*{\EqT{g2-e-13-9}(9)}\]
\[\text{Q} = [q]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{q}]_{\text{Ave}}, \tag*{\EqT{g2-e-13-10}(10)}\]
\[\Theta = \Phi + \iota \frac{2\pi}{p} \Psi, \tag*{\EqT{g2-e-13-11}(11)}\]
our equation reduces to
\[\frac{4\pi^2}{p^2} \text{Pot } \mathsf{W} - \nabla \text{Q} = \Theta \mathsf{W}. \tag*{\EqT{g2-e-13-12}(12)}\]

In this equation $\Theta$ denotes a complex linear vector function, i.e., a vector function of which the X-, Y-, and Z-components are expressed in terms of the X-, Y-, and Z-components of the independent variable by means of coefficients of the form $a + \iota b.$ $\mathsf{W}$ is a bivector of which
\Pg{g2-219}{219}the real part represents the averaged displacement $[\mathsf{U}]_{\text{Ave}},$ and the coefficient of $\iota$ the rate of increase of the same multiplied by a constant factor. This bivector therefore represents the average state of a small part of the field both with respect to position and velocity. We may also say that the coefficient of $\iota$ in $\mathsf{W}$ represents the value of the averaged displacement $[\mathsf{U}]_{\text{Ave}}$ at a time one-quarter of a vibration earlier than the time principally considered.

\Num{g2-13-n11}{11}{S}It may serve to fix our ideas to see how $\mathsf{W}$ is expressed as a function of the time. We may evidently set
\[[\mathsf{U}]_{\text{Ave}} = \mathsf{A}_{1} \cos \frac{2\pi}{p} t + \mathsf{A}_{2} \sin \frac{2\pi}{p}t\]
where $\mathsf{A}_{1}$ and $\mathsf{A}_{2}$ are vectors representing the amplitudes of the two parts into which the vibration is resolved. Then
\[\frac{p}{2\pi} [\dot{\mathsf{U}}]_{\text{Ave}} = - \mathsf{A}_{1} \sin \frac{2\pi}{p} t + \mathsf{A}_{2} \cos \frac{2\pi}{p}t,\]
and
\[[\mathsf{U}]_{\text{Ave}} - \iota \frac{p}{2\pi} [\dot{\mathsf{U}}]_{\text{Ave}} = (\mathsf{A}_{1} - \iota \mathsf{A}_{2}) \left( \cos \frac{2\pi}{p}t + \iota \sin \frac{2\pi}{p}t \right);\]
that is, if we set $\mathsf{A} = \mathsf{A}_{1} - \iota \mathsf{A}_{2},$
\[\mathsf{W} = \mathsf{A}e^{\frac{2\pi \iota t}{p}}. \tag*{\EqT{g2-e-13-13}(13)}\]
In like manner we may obtain
\[\text{Q} = ge^{\frac{2\pi \iota t}{p}}, \tag*{\EqT{g2-e-13-14}(14)}\]
where $g$ is a biscalar, or complex quantity of ordinary algebra. Substituting these values in (\Go{g2-e-13-12}{12}), and cancelling the common factor containing the time, we have
\[\frac{4 \pi^2}{p^2} \text{Pot } \mathsf{A} - \nabla g = \Theta \mathsf{A}. \tag*{\EqT{g2-e-13-15}(15)}\]
Our equation is thus reduced to one between $\mathsf{A}$ and $g,$ and may easily be reduced to one in $\mathsf{A}$ alone.\footnote{The terms $\nabla \text{Q}$, $\nabla q$ are allowed to remain in these equations, because the best manner of eliminating them will depend somewhat upon our admission or rejection of the solenoidal hypothesis.} Now $\mathsf{A}$ represents six numerical quantities (viz., the three components of $\mathsf{A}_{1},$ and the three of $\mathsf{A}_{2}$), which may be called the six components of amplitude. The equation, therefore, substantially represents the relations between the six components of amplitude in different parts of the field.\footnote{The representation of the six components of amplitude by a single letter should not be regarded as an analytical artifice. It only leaves undivided in our notation that which is undivided in the nature of things. The separation of the six components of amplitude is artificial, in that it introduces arbitrary elements into the discussion, viz. the directions of the axes of the coordinates, and the zero of time.} The equation is, however, not really different from (\Go{g2-e-13-12}{12}), since $\mathsf{A}$ and $g$ are only particular values of $\mathsf{W}$ and $\text{Q}.$

\Num{g2-13-n12}{12}{S}\Pg{g2-220}{220}From the general equation given above (8, 12, or 15), in connection with the solenoidal hypothesis, we may easily derive the laws of the propagation of plane waves in the interior of a sensibly homogeneous medium, and the laws of reflection and refraction at surfaces between such media. This has been done by Maxwell,\footnote{\textit{Phil. Trans.}, vol.~clv (1865), p.~459, or \textit{Treatise on Electricity and Magnetism}, chap.~xx.} Lorentz,\footnote{Schlömilch's \textit{Zeitschrift}, vol.~xxii, pp.~1--30 and 205--219; xxiii, pp.~197--210.} and others,\footnote{See Fitzgerald, \textit{Phil. Trans.}, vol.~clxxi, p.~691; J. J. Thomson, \textit{Phil. Mag.}, (5), vol.~ix, p.~284; Rayleigh, \textit{Phil. Mag.}, (5), vol.~xii, p.~81.\par That the electromagnetic theory of light gives the conditions relative to the boundary of different media, which are required by the phenomena of reflection and refraction, was first shown by Helmholtz. See \textit{Crelle's Journal}, vol.~lxxii (1870), p.~57.} with fundamental equations more or less similar.

The method, however, by which the fundamental equation has been established in this paper seems free from certain objections which have been brought against the ordinary form of the theory. As ordinarily treated, the phenomena are made to depend entirely on the inductive capacity and the conductivity of the medium, in a manner which may be expressed by the equation
\[[\mathsf{U}]_{\text{Ave}} = \left( \frac{\text{K}}{4\pi} - \frac{p^2\text{C}}{4\pi^2} \frac{d}{dt} \right) \left( \frac{4\pi^2}{p^2} \text{Pot } [\mathsf{U}]_{\text{Ave}} - \nabla [q]_{\text{Ave}} \right), \tag*{\EqT{g2-e-13-16}(16)}\]
which will be equivalent to (\Go{g2-e-13-12}{12}), if
\[\mathsf{W} = \left( \frac{\text{K}}{4\pi} - \iota \frac{p\text{C}}{2\pi} \right) \left( \frac{4\pi^2}{p^2} \text{Pot } \mathsf{W} - \nabla \text{Q} \right), \tag*{\EqT{g2-e-13-17}(17)}\]
where $\text{K}$ and $\text{C}$ denote in the most general case the linear vector functions, but in isotropic bodies the numerical coefficients, which represent inductive capacity and conductivity. By a simple transformation \{see (\Go{g2-e-13-9}{9}) and (\Go{g2-e-13-10}{10})\}, this equation becomes
\[\Theta^{-1} = \frac{\text{K}}{4\pi} - \iota \frac{p\text{C}}{2\pi}, \tag*{\EqT{g2-e-13-18}(18)}\]
where $\Theta^{-1}$ represents the function inverse to $\Theta.$

Now, while experiment appears to verify the existence of such a law as is expressed by equation (\Go{g2-e-13-12}{12}), it does not show that $\Theta$ has the precise form indicated by equation (\Go{g2-e-13-16}{16}). In other words, experiment does not satisfactorily verify the relations expressed by (\Go{g2-e-13-16}{16}) and (\Go{g2-e-13-17}{17}), if $\text{K}$ and $\text{C}$ are understood to be the operators (or, in isotropic bodies, the numbers) which represent inductive capacity and conductivity in the ordinary sense of the terms.

The discrepancy is most easily shown in the most simple case, when the medium is isotropic and perfectly transparent, and $\Theta$ reduces to a numerical quantity. The square of the velocity of plane waves is then equal to $\frac{\Theta}{4\pi},$ and equation (\Go{g2-e-13-18}{18}) would make it independent of the
\Pg{g2-221}{221}period; that is, would give no dispersion of colors. The case is essentially the same in transparent bodies which are not isotropic.\footnote{See note to the first paper of Lorentz, cited above, Schlömilch, vol.~xxii, p.~23.}

The case is worse with metals, which are characterized electrically by great conductivity, and optically by great opacity. In their papers cited above, Lorentz and Rayleigh have observed that the experiments of Jamin on the reflection of light from metallic surfaces would often require, as ordinarily interpreted on the electromagnetic theory, a negative value for the inductive capacity of the metal. This would imply that the electrical equilibrium in the metal is unstable. The objection, therefore, is essentially the same as that which Lord Rayleigh had previously made to Cauchy's theory of metallic reflection, viz., that the apparent mechanical explanation of the phenomena is illusory, since the numerical values given by experiment as interpreted on Cauchy's theory would involve an unstable equilibrium of the ether in the metal.\footnote{See \textit{Phil. Mag.} (4), vol.~xliii (1872), p.~321.}

\Num{g2-13-n13}{13}{S}All this points to the same conclusion---that the ordinary view of the phenomena is inadequate. The object of this paper will be accomplished, if it has been made clear how a point of view more in accordance with what we know of the molecular constitution of bodies will give that part of the ordinary theory which is verified by experiment, without including that part which is in opposition to observed facts.\footnote{The consideration of the processes which we may suppose to take place in the smallest parts of a body through which light is transmitted, farther than is necessary to establish the general equation given above, is foreign to the design of this paper. Yet a word may be added with respect to the difficulties signalized in the ordinary form of the theory. The comparatively simple case of a perfectly transparent body has been examined more in detail in one of the papers already cited, where there is given an explanation of the dispersion of colors from the point of view of this paper. It is there shown that the effect of the non-homogeneity of the body in its smallest parts is to add a term to the expression for the kinetic energy of electrical waves, which for an isotropic body may be roughly described as similar to that which would be required if the electricity had a certain mass or inertia. (See especially §§~\Go{g2-12-n7}{7}, \Go{g2-12-n9}{9} and \Go{g2-12-n12}{12}, [vol.~II, pp.~\Go{g2-185}{185} ff.]) The same must be true of media of any degree of opacity. Now the difficulty with the optical properties of the metals is that the real part of $\Theta$ (or $\Theta^{-1}$) is in some cases negative. This implies that at a moment of greatest displacement the electromotive force is in the direction opposite to the displacement, instead of having the same direction, as in transparent isotropic bodies. Now a certain part of the electromotive force must be required to oppose the apparent inertia, and another part to oppose the electrical elasticity of the medium. These parts of the force must have opposite directions. In transparent bodies the latter part is by far the greater. But it need not surprise us that the former should be the greater in some metals.\par It has been remarked by Lorentz that the difficulty with respect to metals would be in a measure relieved if we should suppose electricity to have the property of inertia. (See §~11 of his third paper, Schlömilch's \textit{Zeitschrift}, vol.~xxiii, p.~208.) But a supposition of this kind, taken literally, would involve a dispersion of colors in vacuo, and still be inadequate, as Lorentz remarks, to explain the phenomena observed in metals.}

\Pg{g2-222}{222}While the writer has aimed at a greater degree of rigor than is usual in the establishment of the fundamental equation of monochromatic light, it is not claimed that this equation is absolutely exact. The contrary is evident from the fact that the equation does not embrace the phenomena which characterize such circularly polarizing bodies as quartz. This, however, only implies the neglect of extremely small quantities---very small, for example, as compared with those which determine the dispersion of colors. In one of the papers already cited,\footnote{See page~\Go{g2-195}{195} of this volume.} the case of a perfectly transparent body is treated with a higher degree of approximation, so as to embrace the phenomena in question.
\PaperH{g2-paper-14}{\Pg{g2-223}{223}XIV.}{A COMPARISON OF THE ELASTIC AND THE ELECTRICAL THEORIES OF LIGHT WITH RESPECT TO THE LAW OF DOUBLE REFRACTION AND THE DISPERSION OF COLORS.}{First printed in the \textit{American Journal of Science}, third series, vol.~35, pp.~467--475 (June 1888).}

\textsc{It} is claimed for the electrical\footnote{The term \textit{electrical} seems the most simple and appropriate to describe that theory of light which makes it consist in electrical motions. The cases in which any distinctively magnetic action is involved in the phenomena of light are so exceptional, that it is difficult to see any sufficient reason why the general theory should be called \textit{electromagnetic}, unless we are to call all phenomena electromagnetic which depend on the motions of electricity.} theory of light that it is free from serious difficulties, which beset the explanation of the phenomena of light by the dynamics of elastic solids. Just what these difficulties are, and why they do not occur in the explanation of the same phenomena by the dynamics of electricity, has not perhaps been shown with all the simplicity and generality which might be desired. Such a treatment of the subject is however the more necessary on account of the ever-increasing bulk of the literature on either side, and the confusing multiplicity of the elastic theories. It is the object of this paper to supply this want, so far as respects the propagation of plane waves in transparent and sensibly homogeneous media. The simplicity of this part of the subject renders it appropriate for the first test of any optical theory, while the precision of which the experimental determinations are capable, renders the test extremely rigorous.

It is moreover, as the writer believes, an appropriate time for the discussion proposed, since on one hand the experimental verification of Fresnel's Law has recently been carried to a degree of precision far exceeding anything which we have had before,\footnote{In the recent experiments of Professor Hastings relating to the index of refraction of the extraordinary ray in Iceland spar for the spectral line $\text{D}_{2}$ and a wave-normal inclined at about 31$^\circ$ to the optic axis, the difference between the observed and the calculated values was only two or three units in the sixth decimal place (in the seventh significant figure), which was about the probable error of the determinations. See \textit{Am. Jour. Sci.} ser.~3, vol.~\textsc{xxxv}, p.~60.} and on the other, the
\Pg{g2-224}{224}discovery of a remarkable theorem relating to the vibrations of a strained solid\footnote{Sir Wm. Thomson has shown that if an elastic incompressible solid in which the potential energy of any homogeneous strain is proportional to the sum of the squares of the reciprocals of the principal elongations \textit{minus} three is subjected to any homogeneous strain by forces applied to its surface, the transmission of plane waves of distortion, superposed on this homogeneous strain, will follow exactly Fresnel's law (including the direction of displacement), the three principal velocities being proportional to the reciprocals of the principal elongations. It must be a surprise to mathematicians and physicists to learn that a theorem of such simplicity and beauty has been waiting to be discovered in a field which has been so carefully gleaned. See page~116 of the current volume (xxv) of the \textit{Philosophical Magazine}.} has given a new impulse to the study of the elastic theory of light.

Let us first consider the facts to which a correct theory must conform.

It is generally admitted that the phenomena of light consist in motions (of the type which we call wave-motions) of something which exists both in space void of ponderable matter, and in the spaces between the molecules of bodies, perhaps also in the molecules themselves. The kinematics of these motions is pretty well understood; the question at issue is whether it agrees with the dynamics of elastic solids or with the dynamics of electricity.

In the case of a simple harmonic wave-motion, which alone we need consider, the wave-velocity ($\text{V}$) is the quotient of the wave-length ($l$) by the period of vibration ($p$). These quantities can be determined with extreme accuracy. In media which are sensibly homogeneous but not isotropic the wave-velocity $\text{V},$ for any constant value of the period, is a quadratic function of the direction cosines of a certain line, viz., the normal to the so-called ``plane of polarization.'' The physical characteristics of this line have been a matter of dispute. Fresnel considered it to be the direction of displacement. Others have maintained that it is the common perpendicular to the wave-normal and the displacement. Others again would define it as that component of the displacement which is perpendicular to the wave-normal. This of course would differ from Fresnel's view only in case the displacements are not perpendicular to the wave-normal, and would in that case be a necessary modification of his view. Although this dispute has been one of the most celebrated in physics, it seems to be at length substantially settled, most directly by experiments upon the scattering of light by small particles, which seems to show decisively that in isotropic media at least the displacements are normal to the ``plane of polarization,'' and also, with hardly less cogency, by the difficulty of accounting for the intensities of reflected and refracted light on any other
\Pg{g2-225}{225}supposition.\footnote{``At the same time, if the above reasoning be valid, the question as to the direction of the vibrations in polarized light is decided in accordance with the view of Fresnel. . . . I confess I cannot see any room for doubt as to the result it leads to. . . . I only mean that if light, as is generally supposed, consists of transversal vibrations similar to those which take place in an elastic solid, the vibration must be normal to the plane of polarization.'' Lord Rayleigh ``On the Light from the Sky, its Polarization and Color;'' \textit{Phil. Mag.} (4), xli (1871), p.~\Go{g2-109}{109}.\par ``Green's dynamics of polarization by reflexion, and Stokes' dynamics of the diffraction of polarized light, and Stokes' and Rayleigh's dynamics of the blue sky, all agree in, as it seems to me, irrefragably, demonstrating Fresnel's original conclusion, that in plane polarized light the line of vibration is perpendicular to the plane of polarization.'' Sir Wm. Thomson, \textit{loc. citat.}} It should be added that all diversity of opinion on this subject has been confined to those whose theories are based on the dynamics of elastic bodies. Defenders of the electrical theory have always placed the electrical displacement at right angles to the ``plane of polarization.'' It will, however, be better to assume this direction of the displacement as probable rather than as absolutely certain, not so much because many are likely to entertain serious doubts on the subject, as in order not to exclude views which have at least a historical interest.

The wave-velocity, then, for any constant period, is a quadratic function of the cosines of a certain direction, which is probably that of the displacement, but in any case determined by the displacement and the wave-normal. The coefficients of this quadratic function are functions of the period of vibration. It is important to notice that these coefficients vary separately, and often quite differently, with the period, and that the case does not at all resemble that of a quadratic function of the direction-cosines multiplied by a quantity depending on the period.

In discussing the dynamics of the subject we may gain something in simplicity by considering a system of stationary waves, such as results from two similar systems of progressive waves moving in opposite directions. In such a system the energy is alternately entirely kinetic and entirely potential. Since the total energy is constant, we may set the average kinetic energy per unit of volume at the moment when there is no potential energy, equal to the average potential energy per unit of volume when there is no kinetic energy.\footnote{The terms \textit{kinetic energy} and \textit{potential energy} will be used in this paper to denote these average values.} We may call this the equation of energies. It will contain the quantities $l$ and $p,$ and thus furnish an expression for the velocity of either system of progressive waves. We have to see whether the elastic or the electric theory gives the expression most conformed to the facts.

Let us first apply the elastic theory to the case of the so-called
\Pg{g2-226}{226}vacuum. If we write $h$ for the amplitude measured in the middle between two nodal planes, the velocities of displacement will be as $\frac{h}{p},$ and the kinetic energy will be represented by $\text{A}\frac{h^2}{p^2},$ where $\text{A}$ is a constant depending on the density of the medium. The potential energy, which consists in distortion of the medium, may be represented by $\text{B}\frac{h^2}{l^2},$ where $\text{B}$ is a constant depending on the rigidity of the medium. The equation of energies, on the elastic theory, is therefore
\[\text{A}\frac{h^2}{p^2} = \text{B}\frac{h^2}{l^2} \tag*{\EqT{g2-e-14-1}(1)}\]
which gives
\[\text{V}^2 = \frac{l^2}{p^2} = \frac{\text{B}}{\text{A}}. \tag*{\EqT{g2-e-14-2}(2)}\]

In the electrical theory, the kinetic energy is not determined by the simple formula of ordinary dynamics from the square of the velocity of each element, but is found by integrating the product of the velocities of each pair of elements divided by the distance between them. Very elementary considerations suffice to show that a quantity thus determined when estimated per unit of volume will vary as the square of the wave-length. We may therefore set $\text{F}l^2\frac{h^2}{p^2}$ for the kinetic energy, $\text{F}$ being a constant. The potential energy does not consist in distortion of the medium, but depends upon an elastic resistance to the separation of the electricities, which constitutes the electrical displacement, and is proportioned to the square of this displacement. The average value of the potential energy per unit of volume will therefore be represented in the electrical theory by $\text{G}h^2,$ where $\text{G}$ is a constant, and the equation of energies will be
\[\text{F}l^2\frac{h^2}{p^2} =  \text{G}h^2 \tag*{\EqT{g2-e-14-3}(3)}\]
which gives
\[\text{V}^2 = \frac{l^2}{p^2} = \frac{\text{G}}{\text{F}}. \tag*{\EqT{g2-e-14-4}(4)}\]

Both theories give a constant velocity, as is required. But it is instructive to notice the profound difference in the equations of energy from which this result is derived. In the elastic theory the square of the wave-length appears in the potential energy as a divisor; in the electrical theory it appears in the kinetic energy as a factor.

Let us now consider how these equations will be modified by the presence of ponderable matter, in the most general case of transparent and sensibly homogeneous bodies. This subject is rendered much more simple by the fact that the distances between the ponderable molecules are very small compared with a wave-length. Or, what
\Pg{g2-227}{227}amounts to the same thing, but may present a more distinct picture to the imagination, the wave-length may be regarded as enormously great in comparison with the distances between neighboring molecules. Whatever view we take of the motions which constitute light, we can hardly suppose them (disturbed as they are by the presence of the ponderable molecules) to be in strictness represented by the equations of wave-motion. Yet in a certain sense a wave-motion may and does exist. If, namely, instead of the actual displacement at any point, we consider the average displacement in a space large enough to contain an immense number of molecules, and yet small as measured by a wave-length, such average displacements may be represented by the equations of wave-motion; and it is only in this sense that any theory of wave-motion can apply to the phenomena of light in transparent bodies. When we speak of displacements, amplitudes, velocities (of displacement), etc., it must therefore be understood in this way.

The actual kinetic energy, on either theory, will evidently be greater than that due to the motion thus averaged or smoothed, and to a degree presumably depending on the direction of the displacement. But since displacement in any direction may be regarded as compounded of displacements in three fixed directions, the additional energy will be a quadratic function of the components of velocity of displacement, or, in other words, a quadratic function of the direction-cosines of the displacement multiplied by the square of the amplitude and divided by the square of the period.\footnote{For proof \textit{in extenso} of this proposition, when the motions are supposed electrical, the reader is referred to page~\Go{g2-187}{187} of this volume.} This additional energy may be understood as including any part of the kinetic energy of the wave-motion which may belong to the ponderable particles. The term to be added to the kinetic energy on the electric theory may therefore be written $f_{\text{D}}\frac{h^2}{p^2},$ where $f_{\text{D}}$ is a quadratic function of the direction-cosines of the displacement. The elastic theory requires a term of precisely the same character, but since the term to which it is to be added is of the same general form, the two may be incorporated in a single term of the form $\text{A}_{\text{D}}\frac{h^2}{p^2},$ where $\text{A}_{\text{D}}$ is a quadratic function of the direction-cosines of the displacement. We must, however, notice that both $\text{A}_{\text{D}}$ and $f_{\text{D}}$ are not entirely independent of the period. For the manner in which the flux of the luminiferous medium is distributed among the ponderable molecules will naturally depend somewhat upon the period. The same is true of the degree to which the molecules may be thrown into vibration. But $\text{A}_{\text{D}}$ and $f_{\text{D}}$ will be independent of the wave-length (except so far as this is
\Pg{g2-228}{228}connected with the period), because the wave-length is enormously great compared with the size of the molecules and the distances between them.

The potential energy on the elastic theory must be increased by a term of the form $b_{\text{D}}h^2,$ where $b_{\text{D}}$ is a quadratic function of the direction-cosines of the displacement. For the ponderable particles must oppose a certain elastic resistance to the displacement of the ether, which in æolotropic bodies will presumably be different in different directions. The potential energy on the electric theory will be represented by a single term of the same form, say $\text{G}_{\text{D}}h^2,$ where a quadratic function of the direction-cosines of the displacement, $\text{G}_{\text{D}},$ takes the place of the constant $\text{G},$ which was sufficient when the ponderable particles were absent. Both $\text{G}_{\text{D}}$ and $b_{\text{D}}$ will vary to some extent with the period, like $\text{A}_{\text{D}}$ and $f_{\text{D}},$ and for the same reason.

In regard to that potential energy, which on the elastic theory is independent of the direct action of the ponderable molecules, it has been supposed that in æolotropic bodies the effect of the molecules is such as to produce an æolotropic state in the ether, so that the energy of a distortion varies with its orientation. This part of the potential energy will then be represented by $\text{B}_{\text{ND}}\frac{h^2}{l^2},$ where $\text{B}_{\text{ND}}$ is a function of the directions of the wave-normal and the displacement. It may easily be shown that it is a quadratic function both of the direction-cosines of the wave-normal and of those of the displacement. Also, that if the ether in the body when undisturbed is not in a state of stress due to forces at the surface of the body, or if its stress is uniform in all directions, like a hydrostatic pressure, the function $\text{B}_{\text{ND}}$ must be symmetrical with respect to the two sets of direction-cosines.

The equation of energies for the elastic theory is therefore
\[\text{A}_{\text{D}}\frac{h^2}{p^2} =  \text{B}_{\text{ND}} \frac{h^2}{l^2} + b_{\text{D}}h^2, \tag*{\EqT{g2-e-14-5}(5)}\]
which gives
\[\text{V}^2 = \frac{l^2}{p^2} = \frac{\text{B}_{\text{ND}}}{\text{A}_{\text{D}} - b_{\text{D}}p^2}. \tag*{\EqT{g2-e-14-6}(6)}\]
The equation of energies for the electrical theory is
\[\text{F}l^2 \frac{h^2}{p^2} + f_{\text{D}}\frac{h^2}{p^2} = \text{G}_{\text{D}}h^2, \tag*{\EqT{g2-e-14-7}(7)}\]
which gives
\[\text{V}^2 = \frac{l^2}{p^2} = \frac{\text{G}_{\text{D}}}{\text{F}} - \frac{f_{\text{D}}}{\text{F}p^2}. \tag*{\EqT{g2-e-14-8}(8)}\]

It is evident at once that the electrical theory gives exactly the form that we want. For any constant period the square of the wave-velocity is a quadratic function of the direction-cosines of the displacement. When the period varies, this function varies,
\Pg{g2-229}{229}the different coefficients in the function varying separately, because $\text{G}_{\text{D}}$ and $f_{\text{D}}$ will not in general be similar functions.\footnote{But $\text{G}_{\text{D}}$, $f_{\text{D}},$ and $\text{V}^2,$ considered as functions of the direction of displacement, are all subject to any law of symmetry which may belong to the structure of the body considered. The resulting optical characteristics of the different crystallographic systems are given on pages~\Go{g2-192}{192}--\Go{g2-194}{194}.} If we consider a constant direction of displacement while the period varies, $\text{G}_{\text{D}}$ and $f_{\text{D}}$ will only vary so far as the type of the motion varies, i.e., so far as the manner in which the flux distributes itself among the ponderable molecules and intermolecular spaces, and the extent to which the molecules take part in the motion are changed. There are cases in which these vary rapidly with the period, viz., cases of selective absorption and abnormal dispersion. But we may fairly expect that there will be many cases in which the character of the motion in these respects will not vary much with the period. $\frac{\text{G}_{\text{D}}}{\text{F}}$ and $\frac{f_{\text{D}}}{\text{F}}$ will then be sensibly constant and we have an approximate expression for the general law of dispersion, which agrees remarkably well with experiment.\footnote{This will appear most distinctly if we consider that $\text{V}$ divided by the velocity of light \textit{in vacuo} gives the reciprocal of the index of refraction, and $p$ multiplied by the same quantity gives the wave-length \textit{in vacuo}.}

If we now return to the equation of energies obtained from the elastic theory, we see at once that it does not suggest any such relation as experiment has indicated, either between the wave-velocity and the direction of displacement, or between the wave-velocity and the period. It remains to be seen whether it can be brought to agree with experiment by any hypothesis not too violent.

In order that $\text{V}^2$ may be a quadratic function of any set of direction-cosines, it is necessary that $\text{A}_{\text{D}}$ and $b_{\text{D}}$ shall be independent of the direction of the displacement, in other words, in the case of a crystal like Iceland spar, that the direct action of the ponderable molecules upon the ether, shall affect both the kinetic and the potential energy in the same way, whether the displacement take place in the direction of the optic axis or at right angles to it. This is contrary to everything which we should expect. If, nevertheless, we make this supposition, it remains to consider $\text{B}_{\text{ND}}.$ This must be a quadratic function of a certain direction, which is almost certainly that of the displacement. If the medium is free from external stress (other than hydrostatic), $\text{B}_{\text{ND}},$ as we have seen, is symmetrical with respect to the wave-normal and the direction of displacement, and a quadratic function of the direction-cosines of each. The only single direction of which it can be a function is the common perpendicular to these two directions. If the wave-normal and the displacement are perpendicular, the direction-cosines
\Pg{g2-230}{230}of the common perpendicular to both will be linear functions of the direction-cosines of each, and a quadratic function of the direction-cosines of the common perpendicular will be a quadratic function of the direction-cosines of each. We may thus reconcile the theory with the law of double refraction, in a certain sense, by supposing that $\text{A}_{\text{D}}$ and $b_{\text{D}}$ are independent of the direction of displacement, and that $\text{B}_{\text{ND}}$ and therefore $\text{V}^2$ is a quadratic function of the direction-cosines of the common perpendicular to the wave-normal and the displacement. But this supposition, besides its intrinsic improbability so far as $\text{A}_{\text{D}}$ and $b_{\text{D}}$ are concerned, involves a direction of the displacement which is certainly or almost certainly wrong.

We are thus driven to suppose that the undisturbed medium is in a state of stress, which, moreover, is not a simple hydraulic stress. In this case, by attributing certain definite physical properties to the medium, we may make the function $\text{B}_{\text{ND}}$ become independent of the direction of the wave-normal, and reduce to a quadratic function of the direction-cosines of the displacement.\footnote{See note on page~\Go{g2-224}{224}.} This entirely satisfies Fresnel's Law, including the direction of displacement, if we can suppose $\text{A}_{\text{D}}$ and $b_{\text{D}}$ independent of the direction of displacement. But this supposition, in any case difficult for aeolotropic bodies, seems quite irreconcilable with that of a permanent (not hydrostatic) stress.

For this stress can only be kept up by the action of the ponderable molecules, and by a sort of action which hinders the passage of the ether past the molecules. Now the phenomena of reflection and refraction would be very different from what they are, if the optical homogeneity of a crystal did not extend up very close to the surface. This implies that the stress is produced by the ponderable particles in a very thin lamina at the surface of the crystal, much less in thickness, it would seem probable, than a wave-length of yellow light. And this again implies that the power of the ponderable particles to pin down the ether, as it were, to a particular position is very great, and that the term in the energy relating to the motion of the ether relative to the ponderable particles is very important. This is the term containing the factor $b_{\text{D}},$ which it is difficult to suppose independent of the direction of displacement because the dimensions and arrangement of the particles are different in different directions. But our present hypothesis has brought in a new reason for supposing $b_{\text{D}}$ to depend on the direction of displacement, viz., on account of the stress of the medium. A general displacement of the medium midway between two nodal planes, when it is restrained at innumerable points by the ponderable particles, will
\Pg{g2-231}{231}produce special distortions due to these particles. The nature of these distortions is wholly determined by the direction of displacement, and it is hard to conceive of any reason why the energy of these distortions should not vary with the direction of displacement, like the energy of the general distortion of the wave-motion, which is partly determined by the displacement and partly by the wave-normal.\footnote{The reader may perhaps ask how the above reasoning is to be reconciled with the fact that the law of double refraction has been so often deduced from the elastic theory. The troublesome terms are $b_{\text{D}}$ and the variable part of $\text{A}_{\text{D}},$ which express the direct action of the ponderable molecules on the ether. So far as the (quite limited) reading and recollection of the present writer extend, those who have sought to derive the law of double refraction from the theory of elastic solids have generally either neglected this direct action---a neglect to which Professor Stokes calls attention more than once in his celebrated ``Report on Double Refraction'' (\textit{Brit. Assoc.}, 1862, pp.~\Go{g2-264}{264}, \Go{g2-268}{268})---or taking account of this action they have made shipwreck upon a law different from Fresnel's and contradicted by experiment.}

But the difficulties of the elastic theory do not end with the law of double refraction, although they are there more conspicuous on account of the definite and simple law by which they can be judged. It does not easily appear how the equation of energies can be made to give anything like the proper law of the dispersion of colors. Since for given directions of the wave-normal and displacement, or in an isotropic body, $\text{B}_{\text{ND}}$ is constant, and also $\text{A}_{\text{D}}$ and $b_{\text{D}},$ except so far as the type of the vibration varies, the formula requires that the square of the index of refraction (which is inversely as $\text{V}^2$) should be equal to a constant diminished by a term proportional to the square of the period, except so far as this law is modified by a variation of the type of vibration. But experiment shows nothing like this law. Now the variation in the type of vibration is sometimes very important,---it plays the leading rôle in the phenomena of selective absorption and abnormal dispersion,---but this is certainly not always the case. It seems hardly possible to suppose that the type of vibration is always so variable as entirely to mask the law which is indicated by the formula when $\text{A}_{\text{D}}$ and $b_{\text{D}}$ (with $\text{B}_{\text{ND}}$) are regarded as constant. This is especially evident when we consider that the effect on the wave-velocity of a small variation in the type of vibration will be a small quantity of the second order.\footnote{See pages~\Go{g2-190}{190}, \Go{g2-191}{191} of this volume, or Lord Rayleigh's \textit{Theory of Sound}, vol.~i, p.~84.}

The phenomena of dispersion, therefore, corroborate the conclusion which seemed to follow inevitably from the law of double refraction alone.

\PaperH{g2-paper-15}{\Pg{g2-232}{232}XV.}{A COMPARISON OF THE ELECTRIC THEORY OF LIGHT AND SIR WILLIAM THOMSON'S THEORY OF A QUASI-LABILE ETHER.}{First printed in the \textit{American Journal of Science}, third series, vol.~37, pp.~139--144 (February 1889).}

\textsc{A remarkable} paper by Sir William Thomson, in the November number of the \textit{Philosophical Magazine}, has opened a new vista in the possibilities of the theory of an elastic ether. Since the general theory of elasticity gives three waves characterized by different directions of displacement for a single wave-plane, while the phenomena of optics show but two, the first point in accommodating any theory to observation, is to get rid (absolutely or sensibly) of the third wave. For this end, it has been common to make the ether incompressible, or, as it is sometimes expressed, to make the velocity of the third wave infinite. The velocity of the wave of compression becomes in fact infinite as the compressibility vanishes. Of course it has not escaped the notice of physicists that we may also get rid of the third wave by making its velocity zero, as may be done by giving certain values to the constants which express the elastic properties of the medium, but such values have appeared impossible, as involving an unstable state of the medium. The condition of incompressibility, absolute or approximate, has therefore appeared necessary.\footnote{It was under this impression that the paper entitled ``A Comparison of the Elastic and the Electric Theories of Light with respect to the Law of Double Refraction and the Dispersion of Colors,'' [vol.~II, pp.~\Go{g2-223}{223}--\Go{g2-231}{231}], was written. The conclusions of that paper, except so far as respects the dispersion of colors, will not apply to the new theory.} This question of instability has now, however, been subjected to a more searching examination, with the result that the instability does not really exist ``\textit{provided we either suppose the medium to extend all through boundless space, or give it a fixed containing vessel as its boundary}.'' This renders possible a very simple theory of light, which has been shown to give Fresnel's laws for the intensities of reflected and refracted light and for double refraction, so far as concerns the phenomena which can be directly observed. The displacement in an aeolotropic medium is in the same plane passing through the wave-normal as was supposed by Fresnel,
\Pg{g2-233}{233}but its position in that plane is different, being perpendicular to the ray instead of to the wave-normal.\footnote{Sir William Thomson, \textit{loc. citat.} R. T. Glazebrook, \textit{Phil. Mag.}, December, 1888.}

It is the object of this paper to compare this new theory with the electric theory of light. In the limiting cases, that is, when we regard the velocity of the missing wave in the elastic theory as zero, and in the electric theory as infinite, we shall find a remarkable correspondence between the two theories, the motions of monochromatic light within isotropic or aeolotropic media of any degree of transparency or opacity, and at the boundary between two such media, being represented by equations absolutely identical, except that the symbols which denote displacement in one theory denote force in the other, and \textit{vice versâ}.\footnote{In giving us a new interpretation of the equations of the electric theory, the author of the new theory has in fact enriched the mathematical theory of physics with something which may be compared to the celebrated \textit{principle of duality} in geometry.} In order to exhibit this correspondence completely and clearly, it is necessary that the fundamental principles of the two theories should be treated with the same generality, and, so far as possible, by the same method. The immediate consequences of the new theory will therefore be deduced with the same generality and essentially by the same method which has been used with reference to the electric theory in a former volume of this Journal [vol.~II, p.~\Go{g2-211}{211}].

The elastic properties of the ether, according to the new theory, \textit{in its limiting case}, may be very simply expressed by means of a vector operator, for which we shall use Maxwell's designation. The \textit{curl} of a vector is defined to be another vector so derived from the first that if $u$, $v$, $w$ be the rectangular components of the first, and $u'$, $v'$, $w',$ those of its curl,
\[u' = \frac{dw}{dy} - \frac{dv}{dz},\quad v' = \frac{du}{dz} - \frac{dw}{dx},\quad w' = \frac{dv}{dx} - \frac{du}{dy}, \tag*{\EqT{g2-e-15-1}(1)}\]
where $x$, $y$, $z$ are rectangular coordinates. With this understanding, if the displacement of the ether is represented by the vector $\mathfrak{E},$ the force exerted upon any element by the surrounding ether will be
\[- \text{B curl curl } \mathfrak{E} \, dx \, dy \, dz, \tag*{\EqT{g2-e-15-2}(2)}\]
where $\text{B}$ is a scalar (the so-called \textit{rigidity} of the ether) having the same constant value throughout all space, whether ponderable matter is present or not.

Where there is no ponderable matter, this force must be equated to the reaction of the inertia of the ether. This gives, with omission of the common factor $dx \, dy \, dz,$
\[\text{A}\ddot{\mathfrak{E}} = - \text{B curl curl } \mathfrak{E}, \tag*{\EqT{g2-e-15-3}(3)}\]
where $\text{A}$ denotes the density of the ether.

\Pg{g2-234}{234}The presence of ponderable matter disturbs the motions of the ether, and renders them too complicated for us to follow in detail. Nor is this necessary, for the quantities which occur in the equations of optics represent average values, taken over spaces large enough to smooth out the irregularities due to the ponderable particles, although very small as measured by a wave-length.\footnote{This is in no respect different from what is always tacitly understood in the theory of sound, where the displacements, velocities, densities considered are always such average values. But in the theory of light, it is desirable to have the fact clearly in mind on account of the two interpenetrating media (imponderable and ponderable), the laws of light not being in all respects the same as they would be for a single homogeneous medium.} Now the general principles of harmonic motion\footnote{See Lord Rayleigh's \textit{Theory of Sound}, vol.~i, chapters iv, v.} show that to maintain in any element of volume the motion represented by
\[\mathfrak{E} = \mathfrak{A}e^{2\pi \iota \frac{t}{p}}, \tag*{\EqT{g2-e-15-4}(4)}\]
$\mathfrak{A}$ being a complex vector constant, will require a force from outside represented by a complex linear vector function of $\mathfrak{E},$ that is, the three components of the force will be complex linear functions of the three components of $\mathfrak{E}.$ We shall represent this force by
\[\text{B}\Psi \ddot{\mathfrak{E}} \, dx \, dy \, dz, \tag*{\EqT{g2-e-15-5}(5)}\]
where $\Psi$ represents a complex linear vector function.\footnote{It amounts essentially to the same thing, whether we regard the force as a linear vector function of $\mathfrak{E}$ or of $\ddot{\mathfrak{E}},$ since these differ only by the constant factor $-\frac{4\pi^2}{p^2}.$ But there are some advantages in expressing the force as a function of $\ddot{\mathfrak{E}},$ because the greater part of the force, in the most important cases, is required to overcome the inertia of the ether, and is thus more immediately connected with $\ddot{\mathfrak{E}}.$}

If we now equate the force required to maintain the motion in any element to that exerted upon the element by the surrounding ether, we have the equation
\[\Psi \ddot{\mathfrak{E}} = - \text{curl curl } \mathfrak{E}, \tag*{\EqT{g2-e-15-6}(6)}\]
which expresses the general law for the motion of monochromatic light within any sensibly homogeneous medium, and may be regarded as implicitly including the conditions relating to the boundary of two such media, which are necessary for determining the intensities of reflected and refracted light.
\[\begin{array}{@{}LLCCL@{}}\text{For let} & u, v, w & \text{be the} & \quad \text{components of} & \mathfrak{E}, \\\noalign{\vskip 2pt} & u', v', w' & \text{''} & \text{''} & \text{curl } \mathfrak{E}, \\\noalign{\vskip 2pt} & u'', v'', w'' & \text{''} & \text{''} & \text{curl curl} \mathfrak{E},\end{array}\]
so that
\[\begin{array}{@{}RLRLRL@{}}u' & = \frac{dw}{dy} - \frac{dv}{dz},\quad & v' & = \frac{du}{dz} - \frac{dw}{dx},\quad & w' & = \frac{dv}{dx} - \frac{du}{dy}, \\\noalign{\vskip 6pt} u'' & = \frac{dw'}{dy} - \frac{dv'}{dz},\quad & v'' & = \frac{du'}{dz} - \frac{dw'}{dx},\quad & w'' & = \frac{dv'}{dx} - \frac{du'}{dy},\end{array}\]
and let the interface be perpendicular to the axis of Z. It is evident
\Pg{g2-235}{235}that if $u'$ or $v'$ is discontinuous at the interface, the value of $u''$ or $v''$ becomes in a sense infinite, i.e., $\text{curl curl }\mathfrak{E},$ and therefore by (\Go{g2-e-15-6}{6}) $\Psi \ddot{\mathfrak{E}},$ will be infinite. Now both $\mathfrak{E}$ and $\Psi$ are discontinuous at the interface, but infinite values for $\Psi \ddot{\mathfrak{E}}$ are not admissible. Therefore $u'$ and $v'$ are continuous. Again, if $u$ or $v$ is discontinuous, $u'$ or $v'$ will become infinite, and therefore $u''$ or $v''.$ Therefore $u$ and $v$ are continuous. These conditions may be expressed in the most general manner by saying that the components of $\mathfrak{E}$ and $\text{curl }\mathfrak{E}$ parallel to the interface are continuous. This gives four complex scalar conditions, or in all eight scalar conditions, for the motion at the interface, which are sufficient to determine the amplitude and phase of the two reflected and the two refracted rays in the most general case. It is easy, however, to deduce from these four complex conditions, two others, which are interesting and sometimes convenient. It is evident from the definitions of $w'$ and $w''$ that if $u$, $v$, $u',$ and $v'$ are continuous at the interface $w'$ and $w''$ will also be continuous. Now $-w''$ is equal to the component of $\Psi\ddot{\mathfrak{E}}$ normal to the interface. The following quantities are therefore continuous at the interface:
\[\left.\begin{array}{@{}LL@{}}\text{the components parallel to the interface of} & \mathfrak{E}, \\\noalign{\vskip 2pt} \text{the component normal to the interface of} & \Psi\mathfrak{E}, \\\noalign{\vskip 2pt} \text{all components of} & \text{curl }\mathfrak{E}.\end{array}\right\} \tag*{\EqT{g2-e-15-7}(7)}\]

To compare these results with those derived from the electrical theory, we may take the general equation of monochromatic light on the electrical hypothesis from a paper in a former volume of this Journal. This equation, which with an unessential difference of notation may be written\footnote{See page~\Go{g2-218}{218} of this volume, equation (\Go{g2-e-15-12}{12}).}
\[-\text{Pot } \ddot{\mathfrak{F}} - \nabla \text{Q} = 4\pi \Phi \mathfrak{F}, \tag*{\EqT{g2-e-15-8}(8)}\]
was established by a method and considerations similar to those which have been used to establish equation (\Go{g2-e-15-6}{6}), except that the ordinary law of electrodynamic induction had the place of the new law of elasticity. $\mathfrak{F}$ is a complex vector representing the electrical displacement as a harmonic function of the time; $\Phi$ is a complex linear vector operator, such that $4\pi \Phi \mathfrak{F}$ represents the electromotive force necessary to keep up the vibration $\mathfrak{F}. \, \text{Q}$ is a complex scalar representing the electrostatic potential, $\nabla \text{Q}$ the vector of which the three components are
\[\frac{d\text{Q}}{dx},\quad \frac{d\text{Q}}{dy},\quad \frac{d\text{Q}}{dz}.\]
\textit{Pot} denotes the operation by which in the theory of gravitation the potential is calculated from the density of matter.\footnote{The symbol $-\text{Pot}$ is therefore equivalent to $4\pi \nabla^{-2},$ as used by Sir William Thomson (with a happy economy of symbols) at the last meeting of British Association to express the same law of electrodynamic induction, except that the symbol is here used as a vector operator. See \textit{Nature}, vol.~xxxviii, p.~571, \textit{sub init.}} When it is
\Pg{g2-236}{236}applied as here to a vector, the three components of the result are to be calculated separately from the three components of the operand. $-\nabla \text{Q}$ is therefore the electrostatic force, and $-\text{Pot }\ddot{\mathfrak{F}}$ the electrodynamic force. In establishing the equation, it was not assumed that the electrical motions are \textit{solenoidal}, or such as to satisfy the so-called ``equation of continuity.'' We may now, however, make this assumption, since it is the extreme case of the electric theory which we are to compare with the extreme case of the elastic.

It results from the definitions of \textit{curl} and $\nabla$ that $\text{curl }\nabla \text{Q} = 0.$ We may therefore eliminate $\text{Q}$ from equation (\Go{g2-e-15-8}{8}) by taking the curl. This gives
\[-\text{curl Pot } \ddot{\mathfrak{F}} = 4\pi \, \text{curl } \Phi \mathfrak{F}. \tag*{\EqT{g2-e-15-9}(9)}\]
Since $\text{curl curl}$ and $\frac{1}{4\pi}\text{Pot}$ are inverse operators for solenoidal vectors, we may get rid of the symbol $\text{Pot}$ by taking the curl again. We thus get
\[-\ddot{\mathfrak{F}} = \text{curl curl } \Phi\mathfrak{F}. \tag*{\EqT{g2-e-15-10}(10)}\]

The conditions for the motion at the boundary between different media are easily obtained from the following considerations. $\text{Pot } \ddot{\mathfrak{F}}$ and $\text{Q}$ are evidently continuous at the interface. Therefore the components parallel to the interface of $\nabla \text{Q},$ and by (\Go{g2-e-15-8}{8}) of $\Phi\mathfrak{F},$ will be continuous. Again, $\text{curl Pot }\ddot{\mathfrak{F}}$ is continuous at the interface, as appears from the consideration that $\text{curl Pot }\dot{\mathfrak{F}}$ is the magnetic force due to the electrical motions $\dot{\mathfrak{F}}.$ Therefore, by (\Go{g2-e-15-9}{9}), $\text{curl } \Phi \mathfrak{F}$ is continuous. The solenoidal condition requires that the component of $\mathfrak{F}$ normal to the interface shall be continuous.

The following quantities are therefore continuous at the interface:
\[\left.\begin{array}{@{}LL@{}}\text{the components parallel to the interface of} & \Phi\mathfrak{F}, \\\noalign{\vskip 2pt} \text{the component normal to the interface of} & \mathfrak{F}, \\\noalign{\vskip 2pt} \text{all components of} & \text{curl }\Phi\mathfrak{F}.\end{array}\right\} \tag*{\EqT{g2-e-15-11}(11)}\]
Of these conditions, the two relating to the normal components of $\mathfrak{F}$ and $\text{curl }\Phi\mathfrak{F}$ are easily shown to result from the other four conditions, as in the analogous case in the elastic theory.

If we now compare in the two theories the differential equations of the motion of monochromatic light for the interior of a sensibly homogeneous medium, (\Go{g2-e-15-6}{6}) and (\Go{g2-e-15-10}{10}), and the special conditions for the boundary between two such media as represented by the continuity of the quantities (\Go{g2-e-15-7}{7}) and (\Go{g2-e-15-11}{11}), we find that these equations and conditions become identical, if
\[\mathfrak{F} = \Psi\mathfrak{E}, \tag*{\EqT{g2-e-15-12}(12)}\]
\[\mathfrak{E} = \Phi\mathfrak{F}, \tag*{\EqT{g2-e-15-13}(13)}\]
\[\Psi = \Phi^{-1}. \tag*{\EqT{g2-e-15-14}(14)}\]
\Pg{g2-237}{237}In other words, the displacements in either theory are subject to the same general and surface conditions as the forces required to maintain the vibrations in an element of volume in the other theory.

To fix our ideas in regard to the signification of $\Psi$ and $\Phi,$ we may consider the case of isotropic media, in which these operators reduce to ordinary algebraic quantities, simple or complex. Now the \textit{curl} of any vector necessarily satisfies the solenoidal condition (the so-called ``equation of continuity''), therefore by (\Go{g2-e-15-6}{6}) $\Psi \mathfrak{E}$ and $\mathfrak{E}$ will be solenoidal. So also will $\mathfrak{F}$ and $\Phi \mathfrak{F}$ in the electrical theory. Now for solenoidal vectors
\[- \text{curl curl } = \frac{d^2}{dx^2} + \frac{d^2}{dy^2} + \frac{d^2}{dz^2}, \tag*{\EqT{g2-e-15-15}(15)}\]
so that the equations (\Go{g2-e-15-6}{6}) and (\Go{g2-e-15-10}{10}) reduce to
\[\Psi \ddot{\mathfrak{E}} = \left( \frac{d^2}{dx^2} + \frac{d^2}{dy^2} + \frac{d^2}{dz^2} \right) \mathfrak{E}, \tag*{\EqT{g2-e-15-16}(16)}\]
\[\ddot{\mathfrak{F}} = \left( \frac{d^2}{dx^2} + \frac{d^2}{dy^2} + \frac{d^2}{dz^2} \right) \Phi \mathfrak{F}. \tag*{\EqT{g2-e-15-17}(17)}\]
For a simple train of waves, the displacement, in either theory, may be represented by a constant multiplied by
\[e^{\iota(gt + ax + by + cz)} \tag*{\EqT{g2-e-15-18}(18)}\]
Our equations then reduce again to
\[g^2 \Psi \mathfrak{E} = (a^2 + b^2 + c^2) \mathfrak{E}, \tag*{\EqT{g2-e-15-19}(19)}\]
\[g^2 \mathfrak{F} = (a^2 + b^2 + c^2) \Phi \mathfrak{F}. \tag*{\EqT{g2-e-15-20}(20)}\]
Hence
\[\Psi^{-1} = \Phi = \frac{g^2}{a^2 + b^2 + c^2}. \tag*{\EqT{g2-e-15-21}(21)}\]
The last member of this equation, when real, evidently expresses the square of the velocity of light. If we set
\[n^2 = k^2 \frac{a^2 + b^2 + c^2}{g^2}, \tag*{\EqT{g2-e-15-22}(22)}\]
$k$ denoting the velocity of light \textit{in vacuo}, we have
\[n^2 = k^2 \Psi = k^2 \Phi^{-1}. \tag*{\EqT{g2-e-15-23}(23)}\]

When $n^2$ is positive, which is the case of perfectly transparent bodies, the positive root of $n^2$ is called the index of refraction of the medium. In the most general case, it would be appropriate to call $n$---or perhaps that root of $n^2$ of which the real part is positive---the (complex) index of refraction, although the terminology is hardly settled in this respect. A negative value of $n^2$ would represent a body from which light would be totally reflected at all angles of incidence. No such cases have been observed. Values of $n^2$ in which the coefficient of $\iota$ is negative, indicate media in which light is
\Pg{g2-238}{238}absorbed. Values in which the coefficient of $\iota$ is positive would represent media in which the opposite phenomenon took place.\footnote{But $\iota$ might have been introduced into the equations in such a way that a positive coefficient in the value of $n^2$ would indicate absorption, and a negative coefficient the impossible case.}

It is no part of the object of this paper to go into the details by which we may derive, so far as observable phenomena are concerned, Fresnel's law of double refraction for transparent bodies, as well as the more general law of the same character which relates to aeolotropic bodies of more or less opacity, and which differs from Fresnel's only in that certain quantities become complex, or Fresnel's laws for the intensities of reflected and refracted light at the boundary of transparent isotropic media, with the more general laws for the case of bodies aeolotropic or opaque or both. The principal cases have already been discussed on the new elastic theory in the \textit{Philosophical Magazine}\footnote{Sir William Thomson, \textit{loc. citat.} R. T. Glazebrook, \textit{loc. citat.}} and a further discussion is promised. For the electrical theory, the case of double refraction in perfectly transparent media has been discussed quite in detail in this Journal,\footnote{This vol. p.~\Go{g2-182}{182}.} and the intensities of reflected and refracted light have been abundantly deduced from the above conditions by various authors.\footnote{Lorentz, Schlömilch's \textit{Zeitschrift}, vol.~xxii, pp.~1--30 and 205--219; vol.~xxiii, pp.~197--210; Fitzgerald, \textit{Phil. Trans.}, vol.~clxxi, p.~691; J. J. Thomson, \textit{Phil. Mag.} (5), vol.~ix, p.~284; Rayleigh, \textit{Phil. Mag.} (5), vol.~xii, p.~81. Glazebrook, \textit{Proc. Cambr. Phil. Soc.}, vol.~iv, p.~155.} So far as all these laws are concerned, the object of this paper will be attained if if it has been made clear that the two theories, in their extreme cases, give identical results. The greater or less degree of elegance, or completeness, or perspicuity, with which these laws may be developed by different authors, should weigh nothing in favor of either theory.

The non-magnetic rotation of the plane of polarization, with the allied phenomena in aeolotropic bodies, lie in a certain sense outside of the above laws, as depending on minute quantities which have been neglected in this discussion. The manner in which these minute quantities affect the equations of motion on the electrical theory has been shown in a former paper,\footnote{This vol. p.~\Go{g2-195}{195}.} where these phenomena in transparent bodies are treated quite at length. For the new theory, a discussion of this subject is promised by Mr. Glazebrook.

But the magnetic rotation of the plane of polarization, with the allied phenomena when an aeolotropic body is subjected to magnetic influence, fall entirely within the scope of the above equations and surface-conditions. The characteristic of this case is that $\Psi$ and $\Phi$ are not self-conjugate.\footnote{See this vol. p.~\Go{g2-217}{217}.} This is what we might expect on the electric
\Pg{g2-239}{239}theory from the experiments of Dr. Hall, which show that the operators expressing the relation between electromotive force and current are not in general self-conjugate in this case.

In the preceding comparison, we have considered only the limiting cases of the two theories. With respect to the sense in which the limiting case is admissible, the two theories do not stand on quite the same footing. In the electric theory, or in any in which the velocity of the missing wave is very great, if we are satisfied that the compressibility is so small as to produce no appreciable results, we may set it equal to zero in our mathematical theory, even if we do not regard this as expressing the actual facts with absolute accuracy. But the case is not so simple with an elastic theory in which the forces resisting certain kinds of motion vanish, so far at least as they are proportional to the strains. The first requisite for any sort of optical theory is that the forces shall be proportional to the displacements. This is easily obtained in general by supposing the displacements very small. But if the resistance to one kind of distortion vanishes, there will be a tendency for this kind of distortion to appear at some places in an exaggerated form, and even to an infinite degree, however small the displacements may be in other parts of the field. In the case before us, if we suppose the velocity of the missing wave to be absolutely zero, there will be infinite condensations and rarefactions at a surface where ordinary waves are reflected. That is, a certain volume of ether will be condensed to a surface, and \textit{vice versâ}. This prevents any treatment of the extreme case, which is at once simple and satisfactory. The difficulty has been noticed by Sir William Thomson, who observes that it may be avoided if we suppose the displacements infinitely small in comparison with the wave-length of the wave of compression. This implies a finite velocity for that wave. A similar difficulty would probably be found to exist (in the extreme case) with regard to the deformation of the ether by the molecules of ponderable matter, as the ether oscillates among them. If the statical resistance to irrotational motions is zero, it is not at all evident that the statical forces evoked by the disturbance caused by the molecules would be proportional to the motions. But this difficulty would be obviated by the same hypothesis as the first.

These circumstances render the elastic theory somewhat less convenient as a working hypothesis than the electric. They do not necessarily involve any complication of the equations of optics. For it may still be possible that this velocity of the missing wave is so small that the quantities on which it depends may be set equal to zero in the equations which represent the phenomena of optics.
\Pg{g2-240}{240}But the mental processes by which we satisfy ourselves of the validity of our results (if we do not work out the whole problem in the general case of no assumption in regard to the velocity of the missing wave) certainly involve conceptions of a higher degree of difficulty on account of the circumstances mentioned. Perhaps this ought not to affect our judgment with respect to the question of the truth of the hypothesis.

Although the two theories give laws of exactly the same form for monochromatic light in the limiting case, their deviations from this limit are in opposite directions, so that if the phenomena of optics differed in any marked degree from what we would have in the limiting case, it would be easy to find an \textit{experimentum crucis} to decide between the two theories. A little consideration will make it evident, that when the principal indices of refraction of a crystal are given, the intermediate values for oblique wave-planes will be less if the velocity of the missing wave is small but finite, than if it is infinitesimal, and will be greater if the velocity of the missing wave is very great than if it is infinite.\footnote{This may be more clear if we consider the stationary waves formed by two trains of waves moving in opposite directions. The case then comes under the following theorem:\par ``If the system undergo such a change that the potential energy of a given configuration is diminished, while the kinetic energy of a given motion is unaltered, the periods of the free vibrations are all increased, and conversely.'' See Lord Rayleigh's \textit{Theory of Sound}, vol.~i, p.~85.} Hence, if the velocity of the missing wave is small but finite, the intermediate values of the indices of refraction will be less than are given by Fresnel's law, but if the velocity of the missing wave is very great but finite, the intermediate values of the indices of refraction will be greater than are given by Fresnel's law. But the recent experiments of Professor Hastings on the law of double refraction in Iceland spar do not encourage us to look in this direction for the decision of the question.\footnote{\textit{Am. Jour. Sci.}, ser 3, vol.~xxxv, p.~60.}

In a simple train of waves in a transparent medium, the potential energy, on the elastic theory, may be divided into two parts, of which one is due to that general deformation of the ether which is represented by the equations of wave-motion, and the other to those deformations which are caused by the interference of the ponderable particles with the wave-motion, and to such displacements of the ponderable matter as may be caused, in some cases at least, by the motion of the ether. If we write $h$ for the amplitude, $l$ for the wave-length, and $p$ for the period, these two parts of the statical energy (estimated per unit of volume for a space including many wave-lengths) may be represented respectively by
\[\frac{\pi^2 \text{B} h^2}{l^2}\quad\text{and}\quad \frac{bh^2}{4}.\]
\Pg{g2-241}{241}The sum of these may be equated to the kinetic energy, giving an equation of the form
\[\frac{\pi^2 \text{B} h^2}{l^2} + \frac{bh^2}{4} = \frac{\pi^2 \text{A}' h^2}{p^2}. \tag*{\EqT{g2-e-15-24}(24)}\]
$\text{B}$ is an absolute constant (the rigidity of the ether, previously represented by the same letter), $\text{A}'$ and $b$ will be constant (for the same medium and the same direction of the wave-normal) except so far as the type of the motion changes, i.e., except so far as the manner in which the motion of the ether distributes itself between the ponderable molecules, and the degree in which these take part in the motion, may undergo a change. When the period of vibration varies, the type of motion will vary more or less, and $\text{A}'$ and $b$ will vary more or less.

In a manner entirely analogous,\footnote{See page~\Go{g2-182}{182} of this volume.} the \textit{kinetic} energy, on the electrical theory, may be divided into two parts, of which one is due to those general fluxes which are represented by the equations of wave-motions, and the other to those irregularities in the fluxes which are caused by the presence of the ponderable molecules, as well as to such motions of the ponderable particles themselves as may sometimes occur. These parts of the kinetic energy may be represented respectively by
\[\frac{\pi \text{F} l^2 h^2}{p^2}\quad\text{and}\quad \frac{\pi^2 fh^2}{p^2}.\]
Their sum equated to the potential energy gives
\[\frac{\pi \text{F} l^2 h^2}{p^2} + \frac{\pi^2 f h^2}{p^2} = \frac{\text{G}h^2}{4}. \tag*{\EqT{g2-e-15-25}(25)}\]
Here $\text{F}$ is the constant of electrodynamic induction, which is unity if we use the electromagnetic system of units, $f$ and $\text{G}$ (like $\text{A}'$ and $b$) vary only so far as the type of motion varies.

We have the means of forming a very exact numerical estimate of the ratio of the two parts into which the statical energy is thus divided on the elastic theory, or the kinetic energy on the electric theory. The means for this estimate is afforded by the principle that the period of a natural vibration is stationary when its type is infinitesimally altered by any constraint.\footnote{See Lord Rayleigh's \textit{Theory of Sound}, vol.~i, p.~84. The application of the principle is most simple in the case of stationary waves.} Let us consider a case of simple wave-motion, and suppose the period to be infinitesimally varied: the wave-length will also vary, and presumably to some extent the type of vibration. But, by the principle just stated, if the ether or the electricity could be constrained to vibrate in the original type, the variations of $l$ and $p$ would be the same as in the actual
\Pg{g2-242}{242}case. Therefore, in finding the differential equation between $l$ and $p,$ we may treat $b$ and $\text{A}'$ in (\Go{g2-e-15-24}{24}) and $f$ and $\text{G}$ in (\Go{g2-e-15-25}{25}) as constant, as well as $\text{B}$ and $\text{F}.$ These equations may be written
\[\begin{aligned} 4 \pi^2 \text{B} \frac{p^2}{l^2} + bp^2 & = 4\pi^2 \text{A}', \\ \pi \text{F} \frac{l^2}{p^2} + \frac{\pi^2 f}{p^2} & = \tfrac{1}{4} \text{G}. \end{aligned}\]
Differentiating, we get
\[\begin{aligned} 4\pi^2 \text{B}d \frac{p^2}{l^2} & = -bd (p^2), \\ \pi \text{F} d \frac{l^2}{p^2} & = - \pi^2 fd (p^{-2}); \end{aligned}\]
or
\[\begin{aligned} 4\pi^2 \text{B} \frac{p^2}{l^2} d \log \frac{p^2}{l^2} & = -b p^2 d \log p^2, \\ \pi \text{F} \frac{l^2}{p^2} d \log \frac{l^2}{p^2} & = - \frac{\pi^2 f}{p^2} d \log p^{-2}. \end{aligned}\]
Hence, if we write $\text{V}$ for the wave-velocity $(l/p)$, $n$ for the index of refraction, and $\lambda$ for the wave-length \textit{in vacuo}, we have for the ratio of the two parts into which we have divided the potential energy on the elastic theory,
\[\frac{bh^2}{4} \div \frac{\pi^2 \text{B}h^2}{l^2} = \frac{d \, \log \text{V}}{d \, \log p} = - \frac{d \, \log n}{d \, \log \lambda}, \tag*{\EqT{g2-e-15-26}(26)}\]
and for the ratio of the two parts into which we have divided the kinetic energy on the electrical theory,
\[\pi^2 \frac{fh^2}{p^2} \div \frac{\pi \text{F} l^2 h^2}{p^2} = \frac{d \, \log \text{V}}{d \, \log p} = - \frac{d \, \log n}{d \, \log \lambda}. \tag*{\EqT{g2-e-15-27}(27)}\]
It is interesting to see that these ratios have the same value. This value may be expressed in another form, which is suggestive of some important relations. If we write $\text{U}$ for what Lord Rayleigh has called the velocity of a group of waves,\footnote{See his ``Note on Progressive Waves,'' \textit{Proc. Lond. Math. Soc.}, vol.~ix, No.~125, reprinted in his \textit{Theory of Sound}, vol.~ii, p.~297.}
\[\frac{\text{U}}{\text{V}} = 1 - \frac{d \, \log \text{V}}{d \, \log l},\]
\[\frac{d \, \log \text{V}}{d \, \log l} = \frac{\text{V} - \text{U}}{\text{V}},\]
\[\frac{d \, \log \text{V}}{d \, \log p} = \frac{\text{V} - \text{U}}{\text{U}}. \tag*{\EqT{g2-e-15-28}(28)}\]
It appears, therefore, that in the elastic theory that part of the potential energy which depends on the deformation expressed
\Pg{g2-243}{243}by the equations of wave-motion, bears to the whole potential energy the same ratio which the velocity of a group of waves bears to the wave-velocity. In the electrical theory, that part of the kinetic energy which depends on the motions expressed by the equations of wave-motion bears to the whole kinetic energy the same ratio.

Returning to the consideration of equations (\Go{g2-e-15-26}{26}) and (\Go{g2-e-15-27}{27}), we observe that in transparent bodies the last member of these equations represents a quantity which is small compared with unity, at least in the visible spectrum, and diminishes rapidly as the wave-length increases. This is just what we should expect of the first member of equation (\Go{g2-e-15-27}{27}). But when we pass to equation (\Go{g2-e-15-26}{26}), which relates to the elastic theory, the case is entirely different. The fact that the kinetic energy is affected by the presence of the ponderable matter and affected differently in different directions, shows that the motion of the ether is considerably modified. This implies a distortion superposed upon the distortion represented by the equations of wave-motion, and very much greater, since the body is very fine-grained as measured by a wave-length. With any other law of elasticity, we should suppose that the energy of this superposed distortion would enormously exceed that of the regular distortion represented by the equations of wave-motion. But it is the peculiarity of this new law of elasticity that there is one kind of distortion, of which the energy is very small, and which is therefore peculiarly likely to occur. Now if we can suppose the distortion caused by the ponderable molecules to be almost entirely of this kind, we may be able to account for the smallness of its energy. We should still expect the first member of (\Go{g2-e-15-26}{26}) to increase with the wave-length, on account of the factor $l^2 ,$ instead of diminishing, as the last member of the equation shows that it does. We are obliged to suppose that $b,$ and therefore the type of the vibrations, varies very rapidly with the wave-length, even in those cases which appear farthest removed from anything like selective absorption.

The electrical theory furnishes a relation between the refractive power of a body and its specific dielectric capacity, which is commonly expressed by saying that the latter is equal to the square of the index of refraction for waves of infinite length. No objection can be made to this statement, but the great uncertainty in determining the index for waves of infinite length by extrapolation prevents it from furnishing any very rigorous test of the theory. Yet, as the results of extrapolation in some cases agree strikingly with the specific dielectric capacity, although in other cases they are quite different, the correspondence is generally regarded as corroborative, in some degree, of the theory. But the relation between refractive power
\Pg{g2-244}{244}and dielectric capacity may be expressed in a form which will furnish a more rigorous test, as not involving extrapolation.

We have seen on page~\Go{g2-242}{242} how we may determine numerically the ratio of the two first terms of equation (\Go{g2-e-15-25}{25}). We thus easily get the ratio of the first and last term, which gives
\[\frac{\text{G}h^2}{4} = \frac{d\log l}{d\log \lambda} \frac{\pi \text{F}l^2 h^2}{p^2}. \tag*{\EqT{g2-e-15-29}(29)}\]
In the corresponding equation for a train of waves of the same amplitude and period \textit{in vacuo}, $l$ becomes $\lambda,$ $\text{F}$ remains the same, and for $\text{G}$ we may write $\text{G}'.$ This gives
\[\frac{\text{G}' h^2}{4} = \frac{\pi \text{F}\lambda^2 h^2}{p^2}. \tag*{\EqT{g2-e-15-30}(30)}\]
Dividing, we get
\[\frac{\text{G}}{\text{G}'} = \frac{d\log l}{d\log \lambda} \frac{l^2}{\lambda^2} = \frac{d(l^2)}{d(\lambda^2)}. \tag*{\EqT{g2-e-15-31}(31)}\]

Now $\text{G}'$ is the dielectric elasticity of pure ether. If $\text{K}$ is the specific dielectric capacity of the body which we are considering, $\text{G}' / \text{K}$ is the dielectric elasticity of the body and $\text{G}' / 2\text{K}$ is the potential energy of the body (per unit of volume), due to a unit of ordinary electrostatic displacement. But $\text{G}h^2 / 4$ is the potential energy in a train of waves of amplitude $h.$ Since the average square of the displacement is $h^2 / 2,$ the potential energy of a unit displacement such as occurs in a train of waves is $\text{G} / 2.$ Now in the electrostatic experiment the displacement distributes itself among the molecules so as to make the energy a minimum. But in the case of light the distribution of the displacement is not determined entirely by statical considerations. Hence
\[\frac{\text{G}}{2} \geqq \frac{\text{G}'}{2\text{K}}, \tag*{\EqT{g2-e-15-32}(32)}\]
\[\text{K} \geqq \frac{\text{G}'}{\text{G}},\]
and
\[\text{K} \geqq \frac{d(\lambda^2)}{d(l^2)}. \tag*{\EqT{g2-e-15-33}(33)}\]
It is to be observed that if we should assume for a dispersion-formula
\[n^{-2} = a - b\lambda^{-2}, \tag*{\EqT{g2-e-15-34}(34)}\]
$1 / a,$ which is the square of the index of refraction for an infinite wave-length, would be identical with the second member of (\Go{g2-e-15-33}{33}).

Another similarity between the electrical and optical properties of bodies consists in the relation between conductivity and opacity. Bodies in which electrical fluxes are attended with absorption of energy absorb likewise the energy of the motions which constitute
\Pg{g2-245}{245}light. This is strikingly true of the metals. But the analogy does not stop here. To fix our ideas, let us consider the case of an isotropic body and circularly polarized light, which is geometrically the simplest case although its analytical expression is not so simple as that of plane-polarized light. The displacement at any point may be symbolized by the rotation of a point in a circle. The external force necessary to maintain the displacement $\mathfrak{F}$ is represented by $n^{-2} \mathfrak{F}.$ In transparent bodies, for which $n^{-2}$ is a positive number, the force is radial and in the direction of the displacement, being principally employed in counterbalancing the dielectric elasticity, which tends to diminish the displacement. In a conductor $n^{-2}$ becomes complex, which indicates a component of the force in the direction of $\dot{\mathfrak{F}},$ that is, tangential to the circle. This is only the analytical expression of the fact above mentioned. But there is another optical peculiarity of metals, which has caused much remark, viz., that the real part of $n^2$ (and therefore of $n^{-2}$) is negative, i.e., the radial component of the force is directed towards the center. This inwardly directed force, which evidently opposes the electrodynamic induction of the irregular part of the motion, is small compared with the outward force which is found in transparent bodies, but increases rapidly as the period diminishes. We may say, therefore, that metals exhibit a second optical peculiarity,---that the dielectric elasticity is not prominent as in transparent bodies. This is like the electrical behavior of the metals, in which we do not observe any elastic resistance to the motion of electricity. We see, therefore, that the complex indices of metals, both in the real and the imaginary part of their inverse squares, exhibit properties corresponding to the electrical behavior of the metals.

The case is quite different in the elastic theory. Here the force from outside necessary to maintain in any element of volume the displacement $\mathfrak{E}$ is represented by $n^2 \ddot{\mathfrak{E}}.$ In transparent bodies, therefore, it is directed toward the center. In metals, there is a component in the direction of the motion $\dot{\mathfrak{E}},$ while the radial part of the force changes its direction and is often many times greater than the opposite force in transparent bodies. This indicates that in metals the displacement of the ether is resisted by a strong elastic force, quite enormous compared to anything of the kind in transparent bodies, where it indeed exists, but is so small that it has been neglected by most writers except when treating of dispersion. We can make these suppositions, but they do not correspond to anything which we know independently of optical experiment.

It is evident that the electrical theory of light has a serious rival, in a sense in which, perhaps, one did not exist before the publication
\Pg{g2-246}{246}of Sir William Thomson's paper in November last.\footnote{``Since the first publication of Cauchy's work on the subject in 1830, and of Green's in 1837, many attempts have been made by many workers to find a dynamical foundation by Fresnel's laws of reflexion and refraction of light, but all hitherto ineffectually.'' Sir William Thomson, \textit{loc. citat.}\par ``So far as I am aware, the electric theory of Maxwell is the only one satisfying these conditions (of explaining at once Fresnel's laws of double refraction in crystals and those governing the intensity of reflexion when light passes from one isotropic medium to another).'' Lord Rayleigh, \textit{Phil. Mag.}, September, 1888.} Nevertheless, neither surprise at the results which have been achieved, nor admiration for that happy audacity of genius, which, seeking the solution of the problem precisely where no one else would have ventured to look for it, has turned half a century of defeat into victory, should blind us to the actual state of the question.

It may still be said for the electrical theory, that it is not obliged to invent hypotheses,\footnote{Electrical motions in air, since the recent experiments of Professor Hertz, seem to be no longer a matter of hypothesis. We can hardly suppose that the case is essentially different with the so-called vacuum. The theorem that the electrical motions of light are solenoidal, although it is convenient to assume it as a hypothesis and show that the results agree with experiment, need not occupy any such fundamental position in the theory. It is in fact only another way of saying that two of the constants of electrical science have a certain ratio (infinity). It would be easy to commence without assuming this value, and to show in the course of the development of the subject that experiment requires it, not of course as an abstract proposition, but in the sense in which experiment can be said to require any values of any constants, that is, to a certain degree of approximation.} but only to apply the laws furnished by the science of electricity, and that it is difficult to account for the coincidences between the electrical and optical properties of media, unless we regard the motions of light as electrical. But if the electrical character of light is conceded, the optical problem is very different from anything which existed in the time of Fresnel, Cauchy, and Green. The third wave, for example, is no longer something to be gotten rid of \textit{quocunque modo}, but something which we must dispose of in accordance with the laws of electricity. This would seem to rule out the possibility of a relatively small velocity for the third wave.
\PaperH{g2-paper-16}{\Pg{g2-247}{247}XVI.}{REVIEWS OF NEWCOMB AND MICHELSON'S ``VELOCITY OF LIGHT IN AIR AND REFRACTING MEDIA'' AND OF KETTELER'S ``THEORETISCHE OPTIK.''}{First printed in the \textit{American Journal of Science}, third series, vol.~31, pp.~62--67 (January 1886).\\[2pt] \textbf{Velocity of Light in Air and Refracting Media.}\\[2pt] \textit{Astrononomical Papers prepared for the use of the American Ephemeris and Nautical Almanac}, vol. \textsc{ii}. parts 3 and 4,\footnote{[Part~3 is by S.~Newcomb, ``Measures of the Velocity of Light''; part~4 by A.~A.~Michelson, ``Supplementary Measures of the Velocities of White and Colored Light in Air, Water, and Carbon Disulphide.'']} Washington, 1885.}

\textsc{Professor Newcomb} obtains as the final result of his experiments at Washington 299,860 ± 30 kilometers per second for the velocity of light \textit{in vacuo}. Professor Michelson's entirely independent experiments at Cleveland give substantially the same result (299,853 ± 60) His former experiments at the Naval Academy, after correction of two small errors which he now reports, give 299,910 ± 50. All these experiments were made with the revolving mirror, but the arrangements of the two experimenters were in other respects radically different. The first of these values of the velocity of light with Nyrén's value of the constant of aberration (20''.492) gives 149.60 for the distance of the sun in millions of kilometers. On acount of the recent announcement by Messrs. Young and Forbes of a difference of about two per cent. in the velocities of red and blue light, especial attention was paid to this point by both experimenters, without finding the least indication of any difference. In Professor Newcomb's experiments, a difference of only one thousandth in these velocities would have produced a well-marked iridescence on the edges of the return image of the slit formed by reflection from the revolving mirror. No trace of such iridescence could ever be seen. Professor Michelson made an experiment, in which a red glass covered one-half the slit. The two halves of the image---the upper white, the lower red---were exactly in line.

Since Maxwell's electromagnetic theory of light makes the velocity of light in air equal to the ratio of the electromagnetic and
\Pg{g2-248}{248}electrostatic units of electricity, it will be interesting to compare some recent determinations of this ratio. These we give in the following table. Since the determinations are affected by any error in the standard of resistance, we have corrected the results, first, on the supposition that the B. A. ohm = .987 true ohms (Lord Rayleigh's result), and secondly, on the supposition that the B. A. ohm = .989 true ohms, which is essentially assuming that the legal ohm represents the true value.

\TableOf{\textit{Ratio of Electromagnetic and Electrostatic units of Electricity in millions of meters and seconds.}}{\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{lrD{.}{.}{-1}D{.}{.}{-1}D{.}{.}{-1}}
 & \multicolumn{1}{c}{Date. \quad{}} & \multicolumn{1}{c}{As published. \quad{}} & \multicolumn{1}{c}{B. A. ohm = .987. \quad{}} & \multicolumn{1}{c}{B. A. ohm = .989.} \\
Ayrton \& Perry,\footnote{\textit{Phil. Mag.}, (5), vol.~vii, p.~277.} & 1878 & 298.0 & 296.1 & 296.4 \\
Hockin,\footnote{\textit{Report Brit. Assoc.}, 1879, p.~285.} & 1879 & 298.8 & 296.9 & 297.2 \\
Shida,\footnote{\textit{Phil. Mag.}, (5), vol.~x, p.~431.} & 1880 & 299.5 & 295.6 & 296.2 \\
Exner,\footnote{\textit{Sitzungsberichte Wien. Akad.,} vol.~lxxxvi, p.~106.} & 1882 & \multicolumn{1}{c}{301.1 (?)} & \multicolumn{1}{c}{291.7 (?)} & \multicolumn{1}{c}{292.3 (?)} \\
J. J. Thomson,\footnote{\textit{Phil. Trans.}, vol.~clxxiv, p.~707.} & 1883 & 296.3 & 296.3 & 296.9 \\
Klemenčič,\footnote{\textit{Sitzungsberichte Wien. Akad.,} vol.~lxxxix, p.~298.} & 1884 & \multicolumn{1}{c}{301.88 (?)} & \multicolumn{1}{c}{301.88 (?)} & \multicolumn{1}{c}{302.48 (?)} \\
\end{tabular}}
These numbers are to be compared with the velocity of light in air, in millions of meters per second, for which Professor Newcomb gives 299.778. Of the electrical determinations, that of J. J. Thomson appears by far the most worthy of confidence. That of Klemenčič---the only one as great as the velocity of light---was obtained by the use of a condenser with glass,---a method which would presumably give too great a ratio. Exner's value is obtained from the mean of three determinations, one of which differed from the others by about three per cent. If we reject this discordant determination, the mean of the other two would give when corrected for resistance 294.4 and 295.0. If we set aside the determinations of Exner and Klemenčič, the remaining four, which represent three different methods, are very accordant, the mean being nearly identical with the result of J. J. Thomson, and about one per cent. less than the velocity of light.

Professor Michelson's experiments on the velocity of light in carbon disulphide afford an interesting illustration of the difference between the velocity of waves and the velocity of groups of waves---a subject which is treated at length in an appendix to the second volume of Lord Rayleigh's \textit{Theory of Sound}. If we write $\text{V}$ for the velocity of waves, $\text{U}$ for that of a group of waves, $\text{L}$ for the wave-length, and $\text{T}$ for the period of vibration,
\[\text{V} = \frac{\text{L}}{\text{T}},\quad \text{U} = \frac{d(\text{T}^{-1})}{d(\text{L}^{-1})}.\]
For purposes of numerical calculation, it will be convenient to transform these formulæ by the use of $\lambda$ for the wave-length \textit{in}
\Pg{g2-249}{249}\textit{vacuo}, $n$ for the index of refraction of the medium considered, and $k$ for the velocity of light \textit{in vacuo}, which we shall regard as constant, in accordance with general usage. By substitution of these letters we easily obtain
\[\frac{k}{\text{V}} = n,\quad \frac{k}{\text{U}} = \frac{d(n\lambda^{-1})}{d(\lambda^{-1})}.\]
The data for the calculation of these quantities for carbon disulphide are given by Verdet (\textit{Annales de Chimie et de Physique}, (3), vol.~lxix, p.~470). They give
\[\begin{array}{@{}L@{}}\text{for the line D, } k/\text{V} = 1.624, \quad k/\text{U} = 1.722, \\\noalign{\vskip 5pt} \text{for the line E, } k/\text{V} = 1.637, \quad k/\text{U} = 1.767.\end{array}\]
 The quotient of the velocity \textit{in vacuo} divided by the velocity in carbon disulphide, according to Professor Michelson's experiments with the light of an arc lamp, is 1.76 ± .02, which agrees very well with $k / \text{U}.$ Another theory, which would make the velocity observed in such experiments $\text{V}^2 / \text{U}$ (\textit{Nature}, vol.~\textsc{xxv}, p.~52), receives no countenance from these experiments. The value of $k\text{U} / \text{V}^2$ would be about 1.53. Some may think that the experiments on water point in a different direction. Taking our data from Beer's \textit{Einleitung in die höhere Optik}, 1853, p.~411, we get 
\[\begin{array}{@{}L@{}}\text{for D, } k/\text{V} = 1.334, \quad k/\text{U} = 1.352, \quad k\text{U}/\text{V}^2 = 1.316, \\\noalign{\vskip 5pt} \text{for E, } k/\text{V} = 1.336, \quad k/\text{U} = 1.359, \quad k\text{U}/\text{V}^2 = 1.313.\end{array}\]
 The number obtained by experiment was 1,330, which agrees better with $k / \text{V},$ or even with $k\text{U} / \text{V}^2,$ than with $k / \text{U},$ but the differences are here too small to have much significance.

\SecH{g2-16-s1}{Theoretische Optik, gegründet auf das Bessel-Sellmeier'sche Princip, zugleich mit den experimentellen Belegen.}

\Centre{Von Dr. \textsc{E. Ketteler}, Professor an der Universität in Bonn. Viewig und Sohn. Braunschweig, 1885.}

The principle of Sellmeier, here referred to, relates to vibrations of ponderable particles excited by the etherial vibrations of light, and to the reaction of the former upon the latter. The name of Bessel is added on account of his previous solution of a somewhat analogous problem relating to the pendulum. The object of this work is ``to treat theoretical optics in a complete and uniform manner on the new foundation of the simultaneous vibration of etherial and ponderable particles, and to substitute a consistent and systematic new structure for the present conglomerate of more or less disconnected principles.'' Such a work demands a critical examination, which should not be
\Pg{g2-250}{250}undertaken from any narrow point of view. Any faults of detail will be readily forgiven, if the author shall give the theory of optics the \textgreek{ποῦ στῶ} which it has sought so long in vain. We may add that if this effort shall not be judged successful by the scientific world, the author will at least have the satisfaction of being associated in his failure with many of the most distinguished names in mathematical physics.

We have sought to test the proposed theory with respect to that law of optics which seems most conspicuous in its definite mathematical form, and in the rigor of the experimental verifications to which it has been subjected, as well as in the magnificent developments to which it has given rise : the law of double refraction due to Huyghens and Fresnel, and geometrically illustrated by the wave-surface of the latter. We cannot find that the law of Fresnel is proved at all in this treatise. We find on the contrary, that a law is deduced which is different from Fresnel's, and inconsistent with it. We do not refer to anything relating to the direction of vibration of the rays in a crystal, which is a point not touched by the experimental verifications to which we have alluded. We shall confine our comparison to those equations from which the direction of vibration has been eliminated, and which therefore represent relations subject to experimental control. For this purpose equation (13) on page~299 is suitable. It reads
\[\frac{u^2}{n^2_{x} - n^2} + \frac{v^2}{n_{y}^2 - n^2} + \frac{w^2}{n_{z}^2 - n^2} = 0,\]
$n_{x}$, $n_{y}$, $n_{z}$ being the principal indices of refraction. This the author calls the equation of the wave-surface or surface of ray-velocities. It has the form of the equation of Fresnel's wave-surface, expressed in terms of the direction-cosines and reciprocal of the radius vector, and if $u$, $v$, $w$ are the direction-cosines of the \textit{ray}, and $n$ the velocity of light \textit{in vacuo} divided by the so-called \textit{ray-velocity} in the crystal the equation will express Fresnel's law. But it is impossible to give these meanings to $u$, $v$, $w$ and $n.$ They are introduced into the discussion in the expression for the vibrations (p.~295), viz.,
\[\rho = \mathfrak{A} \cos 2\pi \left( \frac{t}{\text{T}} - \frac{n(ux + vy + wz)}{\lambda} \right).\]
The form of this equation shows that $u$, $v$, $w$ are proportional to the direction-cosines of the \textit{wave-normal}, and as the relation $u^2 + v^2 + w^2 = 1$ is afterwards used, they must be the direction-cosines of the wave-normal. \textit{They cannot possibly denote the direction-cosines of the ray}, except in the particular case in which the ray and wave-normal coincide. Again, from the form of this equation, $\lambda / n$ must be the wave-length in the crystal, and if $\lambda$ here as elsewhere in the book
\Pg{g2-251}{251}(see p.~25) denotes the wave-length \textit{in vacuo} of light of the period considered, which we doubt not is the intention of the author, $n$ must be the wave-length \textit{in vacuo} divided by the wave-length in the crystal, i.e., the velocity of light \textit{in vacuo} divided by the \textit{wave-velocity} in the crystal. With these definitions of $u$, $v$, $w,$ and $n,$ equation (13) expresses a law which is different from Fresnel's. Applied to the simple case of a uniaxial crystal, it makes the relation between the wave-velocity of the extraordinary ray and the angle of the wave-normal with the principal axis the same as that of the radius vector and the angle in an ellipse. The law of Huyghens and Fresnel makes the \textit{reciprocal} of the wave-velocity stand in this relation.

The law which our author has deduced has come up again and again in the history of theoretical optics. Professor Stokes (\textit{Report of the British Assoc.}, 1862, part i, p.~269) and Lord Rayleigh (\textit{Phil. Mag.}, (4), vol.~xli, p.~525) have both raised the question whether Huyghens and Fresnel might not have been wrong, and it might not be the wave-velocity and not its reciprocal which is represented by the radius vector in an ellipse. The difference is not very great, for if we lay off on the radii vectores of an ellipse distances inversely proportional to their lengths, the resultant figure will have an oval form approaching that of an ellipse when the eccentricity of the original ellipse is small. Rankine appears to have thought that the difference might be neglected (see \textit{Phil. Mag.}, (4), vol.~i, pp.~444, 445) at least he claims that his theory leads to Fresnel's law, while really it would give the same law which our author has found. (Concerning Rankine's ``splendid failure,'' and the whole history of the subject, see Sir Wm. Thomson's \textit{Lectures on Molecular Dynamics at the Johns Hopkins University}, chap.~xx.) Professor Stokes undertook experiments to decide the question. His result, corroborated by Glazebrook (\textit{Pro. Roy. Soc.}, vol.~xx, p.~443; \textit{Phil. Trans.}, vol.~clxxi, p.~421), was that Huyghens and Fresnel were right and that the other law was wrong.

To return to our author, we have no doubt from the context that he regards $u$, $v$, $w,$ and $n$ as relating to the ray and not to the wave-normal. We suppose that that is the meaning of his remark that the expression for the vibrations (quoted above) is to be referred to the direction of the ray. It seems rather hard not to allow a writer the privilege of defining his own terms. Yet the reader will admit that when the vibrations have been expressed in the above form an inexorable necessity fixes the significance of the direction determined by $u$, $v$, $w,$ and leaves nothing in that respect to the choice of the author.

The historical sketches of the development of ideas in the theory of optics, enriched by very numerous references, will be useful to
\Pg{g2-252}{252}the student. An exception, however, must be made with respect to the statements concerning the electromagnetic theory of light. We are told (p.~450) that the English theory, founded by Maxwell and represented by Glazebrook and Fitzgerald, makes the plane of polarization coincide with the plane of vibration, while Lorentz, on the basis of Helmholtz's equations comes to the conclusion that these planes are at right angles. Since all these writers make the electrical displacement perpendicular to the plane of polarization, we can only attribute this statement to some confusion between the electrical displacement and the magnetic force or ``displacement'' at right angles to it. We are also told that Glazebrook's ``surface-conditions'' which determine the intensity of reflected and refracted light are different from those of Lorentz,---a singular error in view of the fact that Mr. Glazebrook (\textit{Proc. Camb. Phil. Soc.}, vol.~iv, p.~166) expressly states that his results are the same as those of Lorentz, Fitzgerald, and J. J. Thomson. We have spent much fruitless labor in trying to discover where and how the expressions were obtained which are attributed to Glazebrook, but in which the notation has been altered. They ought to come from Glazebrook's equations (24)--(27) (\textit{loc. cit.}), but these appear identical with Lorentz's equations (58)--(61) (\textit{Zeitschrift f. Math. u. Phys.}, vol.~xxii, p.~27). They might be obtained by interchanging the expressions for vibrations in the plane of incidence and at right angles to it, with two changes of sign.

The reader must be especially cautioned concerning the statements and implications of what has not been done in the electromagnetic theory. These are such as to suggest the question whether the author has taken the trouble to read the titles of the papers which have been published. We refer especially to what is said on pages~248, 249 concerning absorption, dispersion, and the magnetic rotation of the plane of polarization.

In the Experimental Part, with which the treatise closes, we have a comparison of formulæ with the results of experiments by the author and others. The author has been particularly successful in the formula for dispersion. In the case of quartz (p.~545), the formula (with four constants) represents the results of experiment in a manner entirely satisfactory through the entire range of wave-length from 2.14 to 0.214. Those who may not agree with the author's theoretical views will nevertheless be glad to see the results of experiment brought together, and, so far as may be, represented by formulæ.
\PaperH{g2-paper-17}{\Pg{g2-253}{253}XVII.}{ON THE VELOCITY OF LIGHT AS DETERMINED BY FOUCAULT'S REVOLVING MIRROR.}{First printed in \textit{Nature}, vol.~33, p.~582 (April 22, 1886).}

\textsc{It} has been shown by Lord Rayleigh and others that the velocity ($U$) with which a group of waves is propagated in any medium may be calculated by the formula
\[U = V\left( 1 - \frac{d\log V}{d\log \lambda} \right),\]
where $V$ is the wave-velocity, and $\lambda$ the wave-length. It has also been observed by Lord Rayleigh that the fronts of the waves reflected by the revolving mirror in Foucault's experiment are inclined one to another, and in consequence must rotate with an angular velocity
\[\frac{dV}{d\lambda}\alpha,\]
where $\alpha$ is the angle between two successive wave-planes of similar phase. When $dV / d\lambda$ is positive (the usual case), the direction of rotation is such that the following wave-plane rotates towards the position of the preceding (see \textit{Nature}, vol.~\textsc{xxv}. p.~52).

But I am not aware that attention has been called to the important fact, that while the individual wave rotates the wave-normal of the group remains unchanged, or, in other words, that if we fix our attention on a point moving with the group, therefore with the velocity $U$, the successive wave-planes, as they pass through that point, have all the same orientation. This follows immediately from the two formulæ quoted above. For the interval of time between the arrival of two successive wave-planes of similar phase at the moving point is evidently $\lambda / (V - U)$, which reduces by the first formula to $d\lambda / dV$. In this time the second of the wave-planes, having the angular velocity $\alpha dV / d\lambda$, will rotate through an angle $\alpha$ towards the position of the first wave-plane. But $\alpha$ is the angle between the two planes. The second plane, therefore, in passing the moving point, will have exactly the same orientation which the first had. To get a picture of the phenomenon, we may imagine that we are able to see a few inches of the top of a moving carriage-wheel. The individual spokes rotate, while the group maintains a vertical direction.

\Pg{g2-254}{254}This consideration greatly simplifies the theory of Foucault's experiment, and makes it evident, I think, that the results of all such experiments depend upon the value of $U,$ and not upon that of $V.$

The discussion of the experiment by following a single wave, and taking account of its rotation, is a complicated process, and one in which it is very easy to leave out of account some of the elements of the problem. The principal objection to it, however, is its unreality. If the dispersion is considerable, no wave which leaves the revolving mirror will return to it. The individual disappears, only the group has permanence. Prof. Schuster, in his communication of March 11 (p.~439), has nevertheless obtained by this method, as the quantity determined by ``the experiments hitherto performed,'' $V^2 / (2V - U),$ which, as he observes, is nearly equal to $U.$ He would, I think, have obtained $U$ precisely, if for the angle between two successive wave-planes of similar phase, instead of $2w \lambda / V,$ he had used the more exact value $2w \lambda / U.$

By the kindness of Prof. Michelson, I am informed with respect to his recent experiments on the velocity of light in bisulphide of carbon that he would be inclined to place the maximum brilliancy of the light between the spectral lines $\text{D}$ and $\text{E},$ but nearer to $\text{D}.$ If we take the mean between $\text{D}$ and $\text{E},$ we have
\[\frac{K}{U} = 1.745,\quad \frac{K(2V - U)}{V^2} = 1.737,\]
$K$ denoting the velocity \textit{in vacuo} (see p.~\Go{g2-249}{249} of this volume). The number observed was 1.76, ``with an uncertainty of two units in the second place of decimals.'' This agrees best with the first formula. The same would be true if we used values nearer to the line $\text{D}.$

\Right{\textsc{J. Willard Gibbs.}}

New Haven, Connecticut, April 1. [1886.]
\PaperH{g2-paper-18}{\Pg{g2-255}{255}XVIII.}{VELOCITY OF PROPAGATION OF ELECTROSTATIC FORCE.}{First printed in \textit{Nature}, vol.~53, p.~509 (April 2, 1896).}

\textsc{As} we may have to wait some time for the experimental solution of Lord Kelvin's very instructive and suggestive problem concerning two pairs of spheres charged with electricity (see \textit{Nature} of February 6, p.~316), it may be interesting to see what the solution would be from the standpoint of existing electrical theories.

In applying Maxwell's theory to the problem it will be convenient to suppose the dimensions of both pairs of spheres very small in comparison with the unit of length, and the distance between the two pairs very great in comparison with the same unit. These conditions, which greatly simplify the equations which represent the phenomena, will hardly be regarded as affecting the essential nature of the question proposed.

Let us first consider what would happen on the discharge of ($\text{A, B}$), if the system ($c$, $d$) were absent.

Let $m_{0}$ be the initial value of the \textit{moment} of the charge of the system ($\text{A, B}$), (this term being used in a sense analogous to that in which we speak of the \textit{moment} of a magnet), and $m$ the value of the moment at any instant. If we set
\[m = \text{F}(t), \tag*{\EqT{g2-e-18-1}(1)}\]
and suppose the discharge to commence when $t = 0$, and to be completed when $t = h$, we shall have
\[\text{F}(t) = m_{0}\quad\text{when}\quad t < 0, \tag*{\EqT{g2-e-18-2}(2)}\]
\begin{flalign*}&\text{and}&& \text{F}(t) = 0\quad\text{when}\quad t > h, &&\tag*{\EqT{g2-e-18-3}(3)}\end{flalign*}

Let us set the origin of coordinates at the centre of the system ($\text{A, B}$), and the axis of $x$ in the direction of the centre of the positively charged sphere. A unit vector in this direction we shall call $i$, and the vector from the origin to the point considered $\rho$. At any point outside of a sphere of unit radius about the origin, the electrical displacement ($\mathfrak{D}$) is given by the vector equation
\[\begin{aligned} 4\pi\mathfrak{D} &= [3r^{-5}\text{F} (t - cr) + 3cr^{-4}\text{F}' (t - cr) + c^2r^{-3}\text{F}'' (t - cr)]x\rho\\ &- [r^{-3} \text{F}(t - cr) + cr^{-2}\text{F}' (t - cr) + c^2r^{-1} \text{F}'' (t - cr)]i, \end{aligned} \tag*{\EqT{g2-e-18-4}(4)}\]
where $\text{F}$ denotes the function determined by equation (\Go{g2-e-18-1}{1}), $\text{F}'$ and $\text{F}''$ its derivatives, and $c$ the ratio of electrostatic and electromagnetic
\Pg{g2-256}{256}units of electricity, or the reciprocal of the velocity of light. For this satisfies the general equation
\[-\nabla^2 \mathfrak{D} = c^2d^2 \mathfrak{D}/ dt^2, \tag*{\EqT{g2-e-18-5}(5)}\]
as well as the so-called ``equation of continuity,'' and also satisfies the special conditions that when $t < 0$
\[4\pi\mathfrak{D} = m_{0} (3r^{-5} x\rho - r^{-3}i)\]
outside of the unit sphere, and that at any time at the surface of this sphere
\[4\pi \mathfrak{D} = m(3x\rho - i),\]
if we consider the terms containing the factor $c$ as negligible, when not compensated by large values of $r.$ That equation (\Go{g2-e-18-4}{4}) satisfies the general conditions is easily verified, if we set
\[u = r^{-1}\text{F}(t - cr), \tag*{\EqT{g2-e-18-6}(6)}\]
and observe that
\[-\nabla^2 u = c^2 d^2 u/ dt^2, \tag*{\EqT{g2-e-18-7}(7)}\]
and that the three components of $\mathfrak{D}$ are given by the equations
\[\left.\begin{array}{@{}RL@{}}4\pi f & = -d^2 u / dy^2 - d^2u / dz^2 \\\noalign{\vskip 2pt} 4\pi g & = d^2u / dxdy \\\noalign{\vskip 2pt} 4\pi h & = d^2u / dxdz\end{array}\right\} \tag*{\EqT{g2-e-18-8}(8)}\]

Equation (\Go{g2-e-18-4}{4}) shows that the changes of the electrical displacement are represented by three systems of spherical waves, of forms determined by the rapidity of the discharge of the system (A, B), which expand with the velocity of light with amplitudes diminishing as $r^{-3}$, $r^{-2},$ and $r^{-1},$ respectively. Outside of these waves, the electrical displacement is unchanged, inside of them it is zero.

If we write (with Maxwell) $-d\mathfrak{A} / dt$ for the force of electrodynamic induction at any point, and suppose its rectangular components calculated from those of $-d^2\mathfrak{D} / dt^2$ by the formula used in calculating the potential of a mass from its density, we shall have by Poisson's theorem
\[\nabla^2 (d\mathfrak{A} / dt) = 4\pi d^2 \mathfrak{D} / dt^2,\]
or by (\Go{g2-e-18-5}{5}),
\[\nabla^2 (d\mathfrak{A} / dt) = -4\pi c^{-2} \nabla^2 \mathfrak{D},\]
whence
\[d\mathfrak{A} / dt = -4\pi c^{-2} \mathfrak{D}. \tag*{\EqT{g2-e-18-9}(9)}\]

From this, with (\Go{g2-e-18-4}{4}), and the general equation
\[d\mathfrak{A} / dt + 4\pi c^{-2} \mathfrak{D} + \nabla \text{V} = 0,\]
we see that during the discharge of the system (A, B) the electrostatic force $-\nabla \text{V}$ vanishes throughout all space, while its place is taken by a precisely equal electrodynamic force $-d\mathfrak{A} / dt.$

This electrodynamic force remains unchanged at every point until the passage of the waves, after which the electrostatic force, the electrodynamic force, and the displacement, have the permanent value zero.

\Pg{g2-257}{257}If we write \textit{Curl} for the differentiating vector operator which Maxwell calls by that name, equations (\Go{g2-e-18-8}{8}) may be put in the form
\[4\pi \mathfrak{D} = \text{Curl Curl } (iu),\]
whence
\[d\mathfrak{D} / dt = (4\pi)^{-1} \text{ Curl Curl } (i du / dt ).\]

From $d\mathfrak{D} / dt$ we may calculate the magnetic induction $\mathfrak{B}$ by an operation which is the inverse of $(4\pi)^{-1} \text{ Curl.}$ We have therefore
\[\mathfrak{B} = \text{Curl }(i \, du / dt),\]
or
\[\mathfrak{B} = [r^{-3} \text{F}' (t - cr) + cr^{-2} \text{F}'' (t - cr)] (yk - zj).\]
The magnetic induction is therefore zero except in the waves.

Equations (\Go{g2-e-18-4}{4}) and (\Go{g2-e-18-9}{9}) give the value of $d\mathfrak{A} / dt$ as function of $t$ and $r.$ By integration, we may find the value of $\mathfrak{A},$ Maxwell's ``vector potential.'' This will be of the form of the second member of (\Go{g2-e-18-4}{4}) multiplied by $-c^{-2},$ if we should give each $\text{F}$ one accent less, and for an unaccented $\text{F}$ should write $\text{F}_{1},$ to denote the primitive of $\text{F}$ which vanishes for the argument $\infty.$

That which seems most worthy of notice is that although simultaneously with the discharge of the system (A, B) the values of what we call the electric potential, the electrodynamic force of induction, and the ``vector potential,'' are changed throughout all space, this does not appear connected with any physical change outside of the waves, which advance with the velocity of light.

If we now suppose that there is a second pair of charged spheres ($c$, $d$), as in the original problem, the discharge of this pair will evidently occur when the relaxation of electrical displacement reaches it. The time between the discharges is, therefore, by Maxwell's theory, the time required for light to pass from one pair to the other.

It may also be interesting to observe that in the axis of $x,$ on both sides of the origin, $x\rho = r^2i,$ and equation (\Go{g2-e-18-4}{4}) reduces to
\[4\pi\mathfrak{D} = [2r^{-3} \text{F}(t - cr) + 2cr^{-2} \text{F}'(t - cr)]i.\]
Here, therefore, the oscillations are normal to the wave-surfaces. This might seem to imply that plane waves of normal oscillations may be propagated, since we are accustomed to regard a part of an infinite sphere as equivalent to a part of an infinite plane. Of course, such a result would be contrary to Maxwell's theory. The paradox is explained if we consider that the parts of the wave-motion, expressed by $\text{F}$ and $\text{F}',$ diminish more rapidly than those expressed by $\text{F}'',$ so that it is unsafe to take the displacements in the axis of $x$ as approximately representing those at a moderate distance from it. In fact, if we consider the displacements not merely in the axis of $x,$ but within a cylinder about that axis, and follow the waves to an infinite distance from the origin, we find no approximation to what is usually meant by plane waves with normal oscillations.

\Right{\textsc{J. Willard Gibbs.}}

New Haven, Conn., March 12 [1896].
\PaperH{g2-paper-19}{\Pg{g2-258}{258}XIX.}{FOURIER'S SERIES.}{First printed in \textit{Nature}, vol.~59, p.~200 (December 29, 1898).}

\textsc{I should} like to add a few words concerning the subject of Prof. Michelson's letter in \textit{Nature} of October 6. In the only reply which I have seen (\textit{Nature}, October 13), the point of view of Prof. Michelson is hardly considered.

Let us write $f_{n}(x)$ for the sum of the first $n$ terms of the series
\[\sin x - \tfrac{1}{2} \sin{2x} + \tfrac{1}{3} \sin{3x} - \tfrac{1}{4} \sin{4x} + \text{etc.}\]
I suppose that there is no question concerning the form of the curve defined by any equation of the form
\[y = 2f_{n}(x).\]

Let us call such a curve $\text{C}_{n}.$ As $n$ increases without limit, the curve approaches a limiting form, which may be thus described. Let a point move from the origin in a straight line at an angle of 45$^\circ$ with the axis of $\text{X}$ to the point ($\pi$, $\pi$), thence vertically in a straight line to the point ($\pi$, $-\pi$), thence obliquely in a straight line to the point ($3\pi$, $\pi$), etc. The broken line thus described (continued indefinitely forwards and backwards) is the limiting form of the curve as the number of terms increases indefinitely. That is, if any small distance $d$ be first specified, a number $n'$ may be then specified, such that for every value of $n$ greater than $n',$ the distance of any point in $\text{C}_{n}$ from the broken line, and of any point in the broken line from $\text{C}_{n}$, will be less than the specified distance $d$.

But this limiting line is not the same as that expressed by the equation
\[y = \text{limit}_{n = \infty} 2f_{n}(x).\]

The vertical portions of the broken line described above are wanting in the locus expressed by this equation, except the points in which they intersect the axis of $\text{X}$. The process indicated in the last equation is virtually to consider the intersections of $\text{C}_{n}$ with fixed vertical transversals, and seek the limiting positions when $n$ is increased without limit. It is not surprising that this process does not give the vertical portions of the limiting curve. If we should consider the intersections of $\text{C}_{n}$ with horizontal transversals, and
\Pg{g2-259}{259}seek the limits which they approach when $n$ is increased indefinitely we should obtain the vertical portions of the limiting curve as well as the oblique portions.

It should be observed that if we take the equation
\[y = 2f_{n}(x),\]
and proceed to the limit for $n = \infty,$ we do not necessarily get $y = 0$ for $x = \pi.$ We may get that ratio by first setting $x = \pi,$ and then passing to the limit. We may also get $y = 1$, $x = \pi,$ by first setting $y = 1,$ and then passing to the limit. Now the limit represented by the equation of the broken line described above is not a special or partial limit relating solely to some special method of passing to the limit, but it is the complete limit embracing all sets of values of $x$ and $y$ which can be obtained by any process of passing to the limit.

\Right{\textsc{J. Willard Gibbs.}}

New Haven, Conn., November 29 [1898].

\Centre{First printed in \textit{Nature}, vol.~59, p.~606 (April 27, 1899).}

I should like to correct a careless error which I made (\textit{Nature}, December 29, 1898) in describing the limiting form of the family of curves represented by the equation
\[y = 2\left( \sin x - \frac{1}{2} \sin 2x \ldots \pm \frac{1}{n}\sin nx \right) \tag*{\EqT{g2-e-19-1}(1)}\]
as a zigzag line consisting of alternate inclined and vertical portions. The inclined portions were correctly given, but the vertical portions, which are bisected by the axis of $\text{X,}$ extend beyond the points where they meet the inclined portions, their total lengths being expressed by four times the definite integral
\[\int_{0}^{\pi} \frac{\sin u}{u}du.\]

If we call this combination of inclined and vertical lines $\text{C,}$ and the graph of equation (\Go{g2-e-19-1}{1}) $\text{C}_{n},$ and if any finite distance $d$ be specified, and we take for $n$ any number greater than $100 / d^2,$ the distance of every point in $\text{C}_{n}$ from $\text{C}$ is less than $d,$ and the distance of every point in $\text{C}$ from $\text{C}_{n}$ is also less than $d.$ We may therefore call $\text{C}$ the limit (or limiting form) of the sequence of curves of which $\text{C}_{n}$ is the general designation.

But this limiting form of the graphs of the functions expressed by the sum (\Go{g2-e-19-1}{1}) is different from the graph of the function expressed by the limit of that sum. In the latter the vertical portions are wanting, except their middle points.

\Pg{g2-260}{260}I think this distinction important, for (with exception of what relates to my unfortunate blunder described above) whatever differences of opinion have been expressed on this subject seem due, for the most part, to the fact that some writers have had in mind the \textit{limit of the graphs}, and others the \textit{graph of the limit} of the sum. A misunderstanding on this point is a natural consequence of the usage which allows us to omit the word \textit{limit} in certain connections, as when we speak of the sum of an infinite series. In terms thus abbreviated, either of the things which I have sought to distinguish may be called the graph of the sum of the infinite series.

\Right{\textsc{J. Willard Gibbs}.}

New Haven, April 12 [1899].
\PaperH{g2-paper-20}{\Pg{g2-261}{261}XX.}{RUDOLF JULIUS EMANUEL CLAUSIUS.}{First printed in the \textit{Proceedings of the American Academy of Arts and Sciences}, new series, vol.~16, pp.~458--465 (1889).}

\textsc{Rudolf Julius Emanuel Clausius} was born at Cöslin in Pomerania, January 2, 1822. His studies, after 1840, were pursued at Berlin, where he became Privat-docent in the University, and Instructor in Physics in the School of Artillery. He was Professor of Physics at Zürich in the Polytechnicum (1855--67) and in the University (1857--67), at Würzburg (1867--69), and finally at Bonn (1869--88), where he died on the 24th of August, 1888.

His literary activity commenced in 1847, with the publication of a memoir in \textit{Crelle's Journal}, ``Ueber die Lichtzerstreuung in der Atmosphäre, und über die Intensität des durch die Atmosphäre reflectirten Sonnenlichts.''\footnote{Vol. xxxiv, p.~\Go{g2-122}{122}, and vol.~xxxvi, p.~185.} This was immediately followed by other writings relating to the same subject, two of which were subsequently translated from \textit{Poggendorff's Annalen}\footnote{Vol. lxxvi, pp.~\Go{g2-161}{161} and \Go{g2-188}{188}.} for Taylor's \textit{Scientific Memoirs}. A treatise entitled ``Die Lichterscheinungen der Atmosphäre'' formed part of Grunert's ``Beiträge zur meteorologischen Optik.''

An entirely different subject, the elasticity of solids, was discussed in his paper (1849), ``Ueber die Veränderungen, welche in den bisher gebräuchlichen Formeln für das Gleichgewicht und die Bewegung fester Körper durch neuere Beobachtungen nothwendig geworden sind.''\footnote{\textit{Pogg. Ann.}, vol.~lxxvi, p.~46 (1849).}

But it was with questions of quite another order of magnitude that his name was destined to be associated. The fundamental questions concerning the relation of heat to mechanical effect, which had been raised by Rumford, Carnot, and others, to meet with little response, were now everywhere pressing to the front.

``For more than twelve years,'' said Regnault in 1853, ``I have been engaged in collecting the materials for the solution of this question:---Given a certain quantity of heat, what is, theoretically, the amount of mechanical effect which can be obtained by applying the heat to evaporation, or the expansion of elastic fluids, in the various circumstances which can be realised in practice?''\footnote{\textit{Comptes Rendus}, vol.~xxxvi, p.~676.} The twenty-first
\Pg{g2-262}{262}volume of the Memoirs of the Academy of Paris, describing the first part of the magnificent series of researches which the liberality of the French government enabled him to carry out for the solution of this question, was published in 1847. In the same year appeared Helmholtz's celebrated memoir, ``Ueber die Erhaltung der Kraft.'' For some years Joule had been making those experiments which were to associate his name with one of the fundamental laws of thermodynamics and one of the principal constants of nature. In 1849 he made that determination of the mechanical equivalent of heat by the stirring of water which for nearly thirty years remained the unquestioned standard. In 1848 and 1849 Sir William Thomson was engaged in developing the consequences of Carnot's theory of the motive power of heat, while Professor James Thomson in demonstrating the effect of pressure on the freezing point of water by a Carnot's cycle, showed the flexibility and the fruitfulness of a mode of demonstration which was to become canonical in thermodynamics. Meantime Rankine was attacking the problem in his own way, with one of those marvellous creations of the imagination of which it is so difficult to estimate the precise value.

Such was the state of the question when Clausius published his first memoir on thermodynamics: ``Ueber die bewegende Kraft der Wärme, und die Gesetze, welche sich daraus für die Wärmelehre selbst ableiten lassen.''\footnote{Read in the Berlin Academy, February 18, 1850, and published in the March and April numbers of \textit{Poggendorff's Annalen}.}

This memoir marks an epoch in the history of physics. If we say, in the words used by Maxwell some years ago, that thermodynamics is ``a science with secure foundations, clear definitions, and distinct boundaries,''\footnote{\textit{Nature}, vol.~xvii, p.~257.} and ask when those foundations were laid, those definitions fixed, and those boundaries traced, there can be but one answer. Certainly not before the publication of that memoir. The materials indeed existed for such a science, as Clausius showed by constructing it from such materials, substantially, as had for years been the common property of physicists. But truth and error were in a confusing state of mixture. Neither in France, nor in Germany, nor in Great Britain, can we find the answer to the question quoted from Regnault. The case was worse than this, for wrong answers were confidently urged by the highest authorities. That question was completely answered, on its theoretical side, in the memoir of Clausius, and the science of thermodynamics came into existence. And as Maxwell said in 1878, so it might have been said at any time since the publication of that memoir, that the foundations of the science were secure, its definitions clear, and its boundaries distinct.

\Pg{g2-263}{263}The constructive power thus exhibited, this ability to bring order out of confusion, this breadth of view which could apprehend one truth without losing sight of another, this nice discrimination to separate truth from error,---these are qualities which place the possessor in the first rank of scientific men.

In the development of the various consequences of the fundamental propositions of thermodynamics, as applied to all kinds of physical phenomena, Clausius was rivalled, perhaps surpassed, in activity and versatility by Sir William Thomson. His attention, indeed, seems to have been less directed toward the development of the subject in extension, than toward the nature of the molecular phenomena of which the laws of thermodynamics are the sensible expression. He seems to have very early felt the conviction, that behind the second law of thermodynamics, which relates to the heat absorbed or given out by a body, and therefore capable of direct measurement, there was another law of similar form but relating to the quantities of heat (i.e., molecular \textit{vis viva}) absorbed in the performance of work, external or internal.

This may be made more definite, if we express the second law in a mathematical form, as may be done by saying that in any reversible cyclic process which a body may undergo
\[\int \frac{dQ}{t} = 0,\]
where $dQ$ is an elementary portion of the heat imparted to the body, and $t$ the absolute temperature of the body, or the portion of it which receives the heat. Or, without limitation to cyclic processes, we may say that for any reversible infinitesimal change,
\[dQ = t\,dS,\]
where $S$ denotes a certain function of the state of the body, called by Clausius the \textit{entropy}. The element of heat may evidently be divided into two parts, of which one represents the increase of molecular \textit{vis viva} in the body, and the other the work done against forces, either external or internal. If we call these parts $dH$ and $dQ_{w},$ we have
\[dQ = dH + dQ_{w}.\]

Now the proposition of which Clausius felt so strong a conviction was that for reversible cyclic processes
\[\int \frac{dQ_{w}}{dt} = 0,\]
and that for any reversible infinitesimal change
\[dQ_{w} = t \, dZ,\]
where $Z$ is another function of the state of the body, which he
\Pg{g2-264}{264}called the \textit{disgregation}, and regarded as determined by the positions of the elementary parts of the body without reference to their velocities. In this respect it differed from the entropy. An immediate consequence of these relations is that for any reversible cyclic process
\[\int \frac{dH}{t} = 0,\]
and therefore that $H,$ the molecular \textit{vis viva} of the body, must be a function of the temperature alone. This important result was expressed by Clausius in the following words: ``Die Menge der in einem Körper wirklich vorhandenen Wärme ist nur von seiner Temperatur und nicht von der Anordnung seiner Bestandtheile abhängig.''

To return to the equation
\[dQ_{w} = t \, dZ.\]
This expresses that heat tends to increase the disgregation, and that the intensity of this tendency is proportional to the absolute temperature. In the words of Clausius: ``Die mechanische Arbeit, welche die Wärme bei irgend einer Anordnungsänderung eines Körpers thun kann, ist proportional der absoluten Temperatur, bei welcher die Aenderung geschieht.''

Such in brief and in part were the views advanced by Clausius in 1862, in his memoir, ``Ueber die Anwendung des Satzes von der Aequivalenz der Verwandlungen auf die innere Arbeit.''\footnote{\textit{Pogg. Ann.}, vol.~cxvi, p.~73. See also vol.~cxxvii, p.~477 (1866).} Although they were advanced rather as a hypothesis than as anything for which he could give a formal proof, he seems to have little doubt of their correctness, and his confidence seems to have increased with the course of time.

The substantial correctness of these views cannot now be called in question. The researches especially of Maxwell and Boltzmann have shown that the molecular \textit{vis viva} is proportional to the absolute temperature, and Boltzmann has even been able to determine the precise nature of the functions which Clausius called entropy and disgregation.\footnote{\textit{Sitzungsberichte Wien. Akad.}, vol.~lxiii, p.~728 (1871).} But the anticipation, to a certain extent, at so early a period in the history of the subject, of the ultimate form which the theory was to take, shows a remarkable insight, which is by no means to be lightly esteemed on account of the acknowledged want of a rigorous demonstration. The propositions, indeed, as relating to quantities which escape direct measurement, belong to molecular science, and seem to require for their complete and satisfactory demonstration a considerable development of that science. This
\Pg{g2-265}{265}development naturally commenced with the simplest case involving the characteristic problems of the subject,---the case, namely, of gases.

The origin of the kinetic theory of gases is lost in remote antiquity, and its completion the most sanguine cannot hope to see. But a single generation has seen it advance from the stage of vague surmises to an extensive and well established body of doctrine. This is mainly the work of three men, Clausius, Maxwell, and Boltzmann, of whom Clausius was the earliest in the field, and has been called by Maxwell the principal founder of the science.\footnote{\textit{Nature,} vol.~xvii, p.~278.} We may regard his paper (1857), ``Ueber die Art der Bewegung, welche wir Wärme nennen,''\footnote{\textit{Pogg. Ann.}, vol.~c, p.~353 (1857).} as marking his definite entrance into this field, although many points were incidentally discussed in earlier papers.

This was soon followed by his papers, ``Ueber die mittlere Länge der Wege, welche bei der Molecularbewegung gasförmiger Körper von den einzelnen Molecülen zurückgelegt werden,''\footnote{\textit{Ibid.}, vol.~cv, p.~239 (1858). See also \textit{Wied. Ann.}, vol.~x, p.~92.} and ``Ueber die Wärmeleitung gasförmiger Körper.''\footnote{\textit{Ibid.}, vol.~cxv, p.~1 (1862).}

A very valuable contribution to molecular science is the conception of the \textit{virial}, defined in his paper (1870), ``Ueber einen auf die Wärme anwendbaren Satz,''\footnote{\textit{Ibid.}, vol.~cxli, p.~124. See also \textit{Jubelband}, p.~411.} where he shows that in any case of stationary motion the mean \textit{vis viva} of the system is equal to its virial.

In the mean time, Maxwell and Boltzmann had entered the field. Maxwell's first paper, ``On the Motions and Collisions of perfectly elastic Spheres,''\footnote{\textit{Phil. Mag.}, vol.~xix, p.~19 (1860).} was characterized by a new manner of proposing the problems of molecular science. Clausius was concerned with the mean values of various quantities which vary enormously in the smallest time or space which we can appreciate. Maxwell occupied himself with the relative frequency of the various values which these quantities have. In this he was followed by Boltzmann. In reading Clausius, we seem to be reading mechanics; in reading Maxwell, and in much of Boltzmann's most valuable work, we seem rather to be reading in the theory of probabilities. There is no doubt that the larger manner in which Maxwell and Boltzmann proposed the problems of molecular science enabled them in some cases to get a more satisfactory and complete answer, even for those questions which do not at first sight seem to require so broad a treatment.

Boltzmann's first work, however (1866), ``Ueber die mechanische Bedeutung des zweiten Hauptsatzes der Wärmetheorie,''\footnote{\textit{Sitzungsberichte Wien. Akad.} vol.~liii, p.~195.} was in a line in which no one had preceded him, although he was followed by
\Pg{g2-266}{266}some of the most distinguished names among his contemporaries. Somewhat later (1870) Clausius, whose attention had not been called to Boltzmann's work, wrote his paper, ``Ueber die Zurückführung des zweiten Hauptsatzes der mechanischen Wärmetheorie auf allgemeine mechanische Principien.''\footnote{\textit{Pogg. Ann.}, vol.~cxlii, p.~433.}

The point of departure of these investigations, and others to which they gave rise, is the consideration of the mean values of the force-function and of the \textit{vis viva} of a system in which the motions are periodic, and of the variations of these mean values when the external influences are changed. The theorems developed belong to the same general category as the principle of least action, and the principle or principles known as Hamilton's, which have to do, explicitly or implicitly, with the variations of these mean values.

Among other papers of Clausius on this subject, we may mention the two following: ``Ueber einen neuen mechanischen Satz in Bezug auf stationäre Bewegung''\footnote{\textit{Ibid.}, vol.~cl, p.~106.} (1873), and ``Ueber den Satz vom mittleren Ergal und seine Anwendung auf die Molecularbewegungen der Gase''\footnote{\textit{Ibid., Ergänzungsband} vii, p.~215.} (1874).

The first problem of molecular science is to derive from the observed properties of bodies as accurate a notion as possible of their molecular constitution. The knowledge we may gain of their molecular constitution may then be utilized in the search for formulas to represent their observable properties. A most notable achievement in this direction is that of van der Waals, in his celebrated memoir, ``On the Continuity of the Gaseous and Liquid States.'' To this part of the subject belong the following papers of Clausius: ``Ueber das Verhalten der Kohlensäure in Bezug auf Druck, Volumen und Temperatur,''\footnote{\textit{Wied. Ann.}, vol.~ix, p.~337 (1880).} and ``Ueber die theoretische Bestimmung des Dampfdruckes und der Volumina des Dampfes und der Flüssigkeit'' (two papers).\footnote{\textit{Ibid.}, vol.~xiv, p.~279 and p.~692 (1881).}

Another matter in which Clausius showed his originality and power was the vexed subject of electrodynamics, as treated in his memoir, ``Ueber die Ableitung eines neuen electrodynamischen Grundgesetzes.''\footnote{\textit{Crelle's Journal}, vol.~lxxxii, p.~85 (1877).} Various points in the theory of electricity in which the principles of thermodynamics or of molecular science were involved, had previously been treated in different papers, of which the earliest appeared in 1852,\footnote{``Ueber das mechanische Aequivalent einer electrischen Entladung und die dabei stattfindende Erwärmung des Leitungsdrahtes.'' \textit{Pogg. Ann.}, vol.~lxxxvi, p.~337. ``Ueber die bei einem stationären electrischen Strome in dem Leiter gethane Arbeit und erzeugte Wärme.'' \textit{Pogg. Ann.}, vol.~lxxxvii, p.~415 (1852). ``Ueber die Anwendung der mechanischen Wärmetheorie auf die thermoelectrischen Erscheinungen.'' \textit{Pogg. Ann.}, vol.~xc, p.~513 (1853). ``Ueber die Electricitätsleitung in Electrolyten.'' \textit{Pogg. Ann.}, vol.~ci, p.~338 (1857).} while the doctrine of the
\Pg{g2-267}{267}potential (electrical and gravitational) was treated in a separate book, which appeared in 1859, with the title, ``Die Potentialfunction und das Potential, ein Beitrag zur mathematischen Physik.'' This subsequently went through several editions, in which it was revised and enlarged. All these subjects, with others, were brought together in a single volume, ``Die mechanische Behandlung der Electricität,'' which appeared in 1879, forming the second volume of his ``Mechanische Wärmetheorie.''\footnote{The first volume of this work appeared in 1876, and contained the general theory with the more immediate consequences of the two fundamental laws. The third volume has not yet appeared, but it is expected very soon, edited by Professor Planck and Dr. Pulfrich. In a certain sense this work may be regarded as a second edition of an earlier one (1864 and 1867), which consisted of a reprint of papers and had the title ``Abhandlungen über die mechanische Wärmetheorie.''} Later papers on electricity related to the principles of electrodynamics,\footnote{\textit{Wied. Ann.}, vol.~x, p.~608; vol.~xi, p.~604.} electrical and magnetic units,\footnote{\textit{Ibid.}, vol.~xvi, p.~529; vol.~xvii, p.~713.} and dynamo-electric machines.\footnote{\textit{Ibid.}, vol.~xx, p.~353; vol.~xxi, p.~385.}

The Royal Society's catalogue of scientific papers, and the excellent indices to the \textit{Annalen der Physik und Chemie}, in which Clausius's work usually appeared, render it unnecessary to enumerate in detail his scientific papers. The list, indeed, would be a long one. The Royal Society's catalogue gives seventy-seven titles for the years 1847--1873. Subsequently twenty-five papers have appeared in the \textit{Annalen} alone, and about half as many others elsewhere.

But such work as that of Clausius is not measured by counting titles or pages. His true monument lies not on the shelves of libraries, but in the thoughts of men, and in the history of more than one science.
\PaperH{g2-paper-21}{\Pg{g2-268}{268}XXI.}{HUBERT ANSON NEWTON.}{First printed in the \textit{American Journal of Science}, fourth series, vol.~3, pp.~359--376 (May 1897).\\[2pt] (Read before the National Academy of Sciences, in April, 1897.)}

\textsc{Hubert Anson Newton} was born on March 19th, 1830, at Sherburne, N.Y., and died at New Haven, Conn., on the 12th day of August, 1896. He was the fifth son of a family of seven sons and four daughters, children of William and Lois (Butler) Newton. The parents traced their ancestory back to the first settlers of Massachusetts and Connecticut,\footnote{Richard Butler, the great-grandfather of Lois Butler, came over from England before 1633, and was one of those who removed from Cambridge to Hartford. An ancestor of William Newton came directly from England to the New Haven colony about the middle of the same century.} and had migrated from the latter to Sherburne, when many parts of central New York were still a wilderness. They both belonged to families remarkable for longevity, and lived themselves to the ages of ninety-three and ninety-four years. Of the children, all the sons and two daughters were living as recently as the year 1889, the youngest being then fifty-three years of age. William Newton was a man of considerable enterprise, and undertook the construction of the Buffalo section of the Erie canal, as well as other work in canal and railroad construction in New York and Pennsylvania. In these constructions he is said to have relied on his native abilities to think out for himself the solution of problems which are generally a matter of technical training. His wife was remarkable for great strength of character united with a quiet temperament and well-balanced mind, and was noted among her neighbors for her mathematical powers.

Young Newton, whose mental endowments were thus evidently inherited, and whose controlling tastes were manifested at a very early age, fitted for college at the schools of Sherburne, and at the age of sixteen entered Yale College in the class graduating in 1850. After graduation he pursued his mathematical studies at New Haven and at home, and became tutor at Yale in January, 1853, when on account of the sickness and death of Professor Stanley the whole charge of the mathematical department devolved on him from the first.

\Pg{g2-269}{269}In 1855, he was appointed professor of mathematics at the early age of twenty-five. This appointment testifies to the confidence which was felt in his abilities, and is almost the only instance in which the Yale Corporation has conferred the dignity of a full professorship on so young a man.

This appointment being accompanied with a leave of absence for a year, in order to give him the opportunity to study in Europe, it was but natural that he should be attracted to Paris, where Chasles was expounding at the Sorbonne that modern higher geometry of which he was to so large an extent the creator, and which appeals so strongly to the sense of the beautiful. And it was inevitable that the student should be profoundly impressed by the genius of his teacher and by the fruitfulness and elegance of the methods which he was introducing. The effect of this year's study under the inspiring influence of such a master is seen in several contributions to the \textit{Mathematical Monthly} during its brief existence in the years 1858-61. One of these was a problem which attracted at once the attention of Cayley, who sent a solution. Another was a discussion of the problem ``to draw a circle tangent to three given circles,'' remarkable for his use of the principle of inversion. A third was a very elaborate memoir on the construction of curves by the straight edge and compasses, and by the straight edge alone. These early essays in geometry show a mind thoroughly imbued with the spirit of modern geometry, skilful in the use of its methods, and eager to extend the bounds of our knowledge.

Nevertheless, although for many years the higher geometry was with him a favorite subject of instruction for his more advanced students, either his own preferences, or perhaps rather the influence of his environment, was destined to lead him into a very different field of research. In the attention which has been paid to astronomy in this country we may recognize the history of the world repeating itself in a new country in respect to the order of the development of the sciences, or it may be enough to say that the questions which nature forces on us are likely to get more attention in a new country and a bustling age, than those which a reflective mind puts to itself, and that the love of abstract truth which prompts to the construction of a system of doctrine, and the refined taste which is a critic of methods of demonstration, are matters of slow growth. At all events, when Professor Newton was entering upon his professorship, the study of the higher geometry was less consonant with the spirit of the age in this country than the pursuit of astronomical knowledge, and the latter sphere of activity soon engrossed his best efforts.

Yet it was not in any of the beaten paths of astronomers that Professor Newton was to move. It was rather in the wilds of a
\Pg{g2-270}{270}\textit{terra incognita}, which astronomers had hardly troubled themselves to claim as belonging to their domain, that he first labored to establish law and order. It was doubtless not by chance that he turned his attention to the subject of shooting stars. The interest awakened in this country by the stupendous spectacle of 1833, which was not seen in Europe, had not died out. This was especially true at New Haven, where Mr. Edward C. Herrick was distinguished for his indefatigable industry both in personal observation and in the search for records of former showers. A rich accumulation of material was thus awaiting development. In 1861, the Connecticut Academy of Arts and Sciences appointed a committee ``to communicate with observers in various localities for combined and systematic observations upon the August and November meteors.'' In this committee Professor Newton was preeminently active. He entered zealously upon the work of collecting material by personal observation and correspondence and by organizing corps of observers of students and others, and at the same time set himself to utilize the material thus obtained by the most careful study. The value of the observations collected was greatly increased by a map of the heavens for plotting meteor-paths, which was prepared by Professor Newton and printed at the expense of the Connecticut Academy for distribution among observers.

By these organized efforts, in a great number of cases observations were obtained on the same meteor as seen from different places, and the actual path in the atmosphere was computed by Professor Newton. In a paper published in 1865\footnote{\textit{Amer. Jour. Sci.}, ser.~2, vol.~xl, p.~250.} the vertical height of the beginning and the end of the visible part of the path is given for more than one hundred meteors observed on the nights of August 10th and November 13th, 1863. It was shown that the average height of the November meteors is fifteen or twenty miles higher than that of the August meteors, the former beginning in the mean at a height of ninety-six miles and ending at sixty-one, the latter beginning at seventy and ending at fifty-six.

We mention this paper first, because it seems to represent the culmination of a line of activity into which Professor Newton had entered much earlier. We must go back to consider other papers which he had published in the meantime.

His first papers on this subject, 1860--62,\footnote{\textit{Amer. Jour. Sci.}, ser.~2, vol.~xxx, p.~186; xxxii, p.~448; and xxxiii, p.~338.} were principally devoted to the determination of the paths and velocities of certain brilliant meteors or fireballs, which had attracted the attention of observers in different localities. Three of these appeared to have velocities much greater than is possible for permanent members of the solar system.
To another a particular interest attached as belonging to the August
\Pg{g2-271}{271}shower, although exceptional in size. For this he calculated the elements of the orbit which would give the observed path and velocity. But the determination of the velocity in such cases, which depends upon the estimation by the observers of the time of flight, is necessarily very uncertain, and at best affords only a lower limit for the value of the original velocity of the body before it encountered the resistance of the earth's atmosphere. This would seem to constitute an insuperable difficulty in the determination of the orbits of meteoroids, to use the term which Professor Newton applied to these bodies, before they enter the earth's atmosphere to appear for a moment as luminous meteors. Yet it has been completely overcome in the case of the November meteors, or Leonids as they are called from the constellation from which they appear to radiate. This achievement constitutes one of the most interesting chapters in the history of meteoric science, and gives the subject an honorable place among the exact sciences.

In the first place, by a careful study of the records, Professor Newton showed that the connection of early showers with those of 1799 and 1833 had been masked by a progressive change in the time of the year in which the shower occurs. This change had amounted to a full month between A.D. 902, when the shower occurred on October 13, and 1833, when it occurred on November 13. It is in part due to the precession of the equinoxes, and in part to the motion of the node where the earth's orbit meets that of the meteoroids. This motion must be attributed to the perturbations of the orbits of the meteoroids which are produced by the attractions of the planets, and being in the direction opposite to that of the equinoxes, Professor Newton inferred that the motion of the meteoroids must be retrograde.

The showers do not, however, occur whenever the earth passes the node, but only when the passage occurs within a year or two before or after the termination of a cycle of 32.25 years. This number is obtained by dividing the interval between the showers of 902 and 1833 by 28, the number of cycles between these dates, and must therefore be a very close approximation. For if these showers did not mark the precise end of cycles the resultant error would be divided by 28. Professor Newton showed that this value of the cycle requires that the number of revolutions performed by the meteoroids in one year should be either $2 \pm \tfrac{1}{33.25}$ or $1 \pm \tfrac{1}{33.25}$ or $\tfrac{1}{33.25}.$ In other words, the periodic time of the meteoroids must be either 180.0 or 185.4 or 354.6 or 376.6 days, or 33.25 years. Now the velocity of any body in the solar system has a simple relation to its periodic time and its distance from the sun. Assuming, therefore, any one of these five values of the periodic time, we have the velocities of the Leonids at the node very sharply determined. From this velocity, with the
\Pg{g2-272}{272}position of the apparent radiant, which gives the direction of the relative motion, and with the knowledge that the heliocentric motion is retrograde, we may easily determine the orbit.

We have, therefore, five orbits from which to choose. The calculation of the secular motion of the node due to the disturbing action of the planets, would enable us to decide between these orbits.

Such are the most important conclusions which Professor Newton derived from the study of these remarkable showers, interesting not only from the magnificence of the spectacle occasionally exhibited, but in a much higher degree from the peculiarity in the periodic character of their occurrence, which affords the means of the determination of the orbit of the meteoroids with a precision which would at first sight appear impossible.

Professor Newton anticipated a notable return of the shower in 1866, with some precursors in the years immediately preceding, a prediction which was amply verified. In the meantime he turned his attention to the properties which belong to shooting stars in general, and especially to those average values which relate to large numbers of these bodies not belonging to any particular swarm.

This kind of investigation Maxwell has called \textit{statistical}, and has in more than one passage signalized its difficulties. The writer recollects a passage of Maxwell which was pointed out to him by Professor Newton, in which the author says that serious errors have been made in such inquiries by men whose competency in other branches of mathematics was unquestioned. Doubtless Professor Newton was very conscious of the necessity of caution in these inquiries, as is indeed abundantly evident from the manner in which he expressed his conclusions; but the writer is not aware of any passage in which he has afforded an illustration of Maxwell's remark.

The results of these investigations appeared in an elaborate memoir ``On Shooting Stars,'' which was read to the National Academy in 1864, and appeared two years later in the \textit{Memoirs of the Academy.}\footnote{Vol. i, 3d memoir.} An abstract was given in the \textit{American Journal of Science} in 1865.\footnote{Series 2, vol.~xxxix, p.~193.} The following are some of the subjects treated, with some of the more interesting results:

The distribution of the apparent paths of shooting stars in azimuth and altitude.

The vertical distribution of the luminous part of the real paths.
The value found for the mean height of the middle point of the luminous path was a trifle less than sixty miles.

The mean length of apparent paths.

The mean distance of paths from the observer.

\Pg{g2-273}{273}The mean foreshortening of paths.

The mean length of the visible part of the real paths.

The mean time of flight as estimated by observers.

The distribution of the orbits of meteoroids in the solar system.

The daily number of shooting stars, and the density of the meteoroides in the space which the earth traverses.

The average number of shooting stars which enter the atmosphere daily, and which are large enough to be visible to the naked eye, if the sun, moon and clouds would permit it, is more than seven and a half millions. Certain observations with instruments seem to indicate that this number should be increased to more than four hundred millions, to include telescopic shooting stars, and there is no reason to doubt that an increase of optical power beyond that employed in these observations would reveal still larger numbers of these small bodies. In each volume of the size of the earth, of the space which the earth is traversing in its orbit about the sun, there are as many as thirteen thousand small bodies, each of which is such as would furnish a shooting star visible under favorable circumstances to the naked eye.

These conclusions are certainly of a startling character, but not of greater interest than those relating to the velocity of meteoroids. There are two velocities to be considered, which are evidently connected, the velocity relative to the earth, and the velocity of the meteoroids in the solar system. To the latter, great interest attaches from the fact that it determines the nature of the orbit of the meteoroid. A velocity equal to that of the earth, indicates an orbit like that of the earth; a velocity $\sqrt{2}$ times as great, a parabolic orbit like that of most comets, while a velocity greater than this indicates a hyperbolic orbit.

Professor Newton sought to form an estimate of this critical quantity in more than one way. That on which he placed most reliance was based on a comparison of the numbers of shooting stars seen in the different hours of the night. It is evident that in the morning, when we are in front of the earth in its motion about the sun, we should see more shooting stars than in the evening, when we are behind the earth; but the greater the velocity of the meteoroids compared with that of the earth, the less the difference would be in the numbers of evening and morning stars.\footnote{It may not be out of place to notice here an erratum which occurs both in the \textit{Memoirs of the National Academy} and in the abstract in the \textit{American Journal of Science}, and which the writer finds marked in a private copy of Professor Newton's. In the table on p.~20 of the memoir and 206 of the abstract, the column of numbers under the head ``hour of the night'' should be inverted. There is another displacement in the table in the memoir, which is, however, corrected in the abstract.}

\Pg{g2-274}{274}After a careful discussion of the evidence Professor Newton reached the conclusion that ``we must regard as almost certain (on the hypothesis of an equable distribution of the directions of absolute motions), that the mean velocity of the meteoroids exceeds considerably that of the earth; that the orbits are not approximately circular, but resemble more the orbits of comets.''

This last sentence, which is taken from the abstract published in the \textit{American Journal of Science} in 1865, and is a little more definitely and positively expressed than the corresponding passage in the original memoir, indicating apparently that the author's conviction had been growing more positive in the interval, or at least that the importance of the conclusion had been growing upon him, embodies what is perhaps the most important result of the memoir, and derives a curious significance from the discoveries which were to astonish astronomers in the immediate future.

The return of the November or Leonid shower in 1865, and especially in 1866, when the display was very brilliant in Europe, gave an immense stimulus to meteoric study, and an especial prominence to this group of meteoroids. ``Not since the year 1759,'' says Schiaparelli, ``when the predicted return of a comet first took place, had the verified prediction of a periodic phenomenon made a greater impression than the magnificent spectacle of November, 1866. The study of cosmic meteors thereby gained the dignity of a science, and took finally an honorable place among the other branches of astronomy.''\footnote{Schiaparelli, \textit{Entwurf einer astronomischen Theorie der Sternschnuppen,} p.~\Go{g2-55}{55}} Professor J. C. Adams, of Cambridge, England, then took up the calculation of the perturbations determining the motion of the node. We have seen that Professor Newton had shown that the periodic time was limited to five sharply determined values, each of which with the other data would give an orbit, and that the true orbit could be distinguished from the other four by the calculation of the secular motion of the node.

Professor Adams first calculated the motion of the node due to the attractions of Jupiter, Venus, and the Earth for the orbit having a period of 354.6 days. This amounted to a little less than 12' in 33.25 years. As Professor Newton had shown that the dates of the showers require a motion of 29' in 33.25 years, the period of 354.6 days must be rejected. The case would be nearly the same with a period of 376.6 days, while a period of 180 or 185.4 days would give a still smaller motion of the node. Hence, of the five possible periods indicated by Professor Newton, four were shown to be entirely incompatible with the motion of the node, and it only remained to
\Pg{g2-275}{275}examine whether the fifth period, viz. that of 33.25 years, would give a motion of the node in accordance with the observed value. As this period gives a very long ellipse for the orbit, extending a little beyond the orbit of Uranus, it was necessary to take account of the perturbations due to that planet and to Saturn. Professor Adams found 28' for the motion of the node. As this value must be regarded as sensibly identical with Professor Newton's 29' of observed motion, no doubt was left in regard to the period of revolution or the orbit of the meteoroids.\footnote{\textit{Monthly Notices Roy. Ast. Soc.}, vol.~xxvii, p.~247.}

About this time, M. Schiaparelli was led by a course of reasoning similar to Professor Newton's to the same conclusion,---that the mean velocity of the meteoroids is not very different from that due to parabolic orbits. In the course of his speculations in regard to the manner in which such bodies might enter the solar system, the questions suggested themselves: whether meteoroids and comets may not have a similar origin; whether, in case a swarm of meteoroids should include a body of sufficient size, this would not appear as a comet; and whether some of the known comets may not belong to streams of meteoroids. Calculating the orbit of the Perseids, or August meteoroids, from the radiant point, with the assumption of a nearly parabolic velocity, he found an orbit very similar to that of the great comet of 1862, which may therefore be considered as one of the Perseids,---probably the largest of them all.\footnote{\textit{Entwurf}, etc., pp.~49--54.}

At that time no known cometic orbit agreed with that of the Leonids, but a few months later, as soon as the definitive elements of the orbit of the first comet of 1866 were published, their resemblance to those of the Leonids, as calculated for the period of 33.25 years, which had been proved to be the correct value, was strikingly manifested, attracting at once the notice of several astronomers.

Other relations of the same kind have been discovered later, of which that of Biela's comet and the Andromeds is the most interesting, as we have seen the comet breaking up under the influence of the sun; but in no case is the coincidence so striking as in that of the Leonids, since in no other case is the orbit of the meteoroids completely known, independently of that of the comet, and without any arbitrary assumption in regard to their periodic time.

The first comet of 1866 is probably not the only one belonging to the Leonid stream of meteoroids. Professor Newton has remarked that the Chinese annals mention two comets which passed rapidly in succession across the sky in 1366, a few days after the passage of the earth through the node of the Leonid stream, which was marked in Europe by one of the most remarkable star-showers on record. The
\Pg{g2-276}{276}course of these comets, as described by the annalists, was in the line of the Leonid stream.\footnote{\textit{Amer. Jour. Sci.}, ser.~2, vol.~xliii, p.~298, and vol.~xlv, p.~91, or \textit{Encycl. Britann.}, article Meteor.}

This identification of comets with meteors or shooting-stars marks an epoch in the study of the latter. Henceforth, they must be studied in connection with comets. It was presumably this discovery which led Professor Newton to those statistical investigations respecting comets, which we shall presently consider. At this point, however, at the close as it were of the first chapter in the history of meteoric science, it seems not unfitting to quote the words of an eminent foreign astronomer, written about this time, in regard to Professor Newton's contributions to this subject. In an elaborate memoir in the \textit{Comptes Rendus}, M. Faye says, with reference to our knowledge of shooting-stars and their orbits, ``we may find in the works of M. Newton, of the United States, the most advanced expression of the state of science on this subject, and even the germ, I think, of the very remarkable ideas brought forward in these last days by M. Schiaparelli and M. Le Verrier.''\footnote{\textit{Comptes Rendus}, t. lxiv, p.~551.}

The first fruit of Professor Newton's statistical studies on comets appeared in 1878 in a paper ``On the Origin of Comets.'' In this paper he considers the distribution in the solar system of the known cometic orbits, and compares it with what we might expect on either of two hypotheses: that of Kant, that the comets were formed in the evolution of the solar system from the more distant portion of the solar nebula; and that of Laplace, that the comets have come from the stellar spaces and in their origin had no relation to the solar system.

In regard to the distribution of the aphelia, he shows that, except so far as modified by the perturbations due to the planets, the theory of internal origin would require all the aphelia to be in the vicinity of the ecliptic; the theory of external origin would make all directions of the aphelia equally probable, i.e., the distribution in latitude of the aphelia should be that in which the frequency is as the cosine of the latitude. The actual distribution comes very near to this, but as the effect of perturbations would tend to equalize the distribution of aphelia in all directions, Professor Newton does not regard this argument as entirely decisive. He remarks, however, that if Kant's hypothesis be true, the comets must have been revolving in their orbits a very long time, and the process of the disintegration of comets must be very slow.

In regard to the distribution of the orbits in inclination, the author shows that the theory of internal origin would make all inclinations equally probable; the theory of external origin would make all
\Pg{g2-277}{277}directions of the normal to the plane of the orbit equally probable. On the first hypothesis, therefore, we should expect a uniform distribution in inclination; on the second, a frequency proportioned to the sine of the inclination. It was shown by a diagram in which the actual and the two theoretical distributions are represented graphically, that the actual distribution agrees pretty well with the theory of external origin and not at all with that of internal origin. It was also shown that the curve of actual distribution cannot be made to agree with Kant's hypothesis by any simple and reasonable allowances for perturbations. On the other hand, if we assume the external origin of comets, and ask how the curve of sines must be modified in order to take account of perturbations, it is shown that the principal effect will be to increase somewhat the number of inclinations between 90$^\circ$ and 135$^\circ$ at the expense of those between 45$^\circ$ and 90$^\circ$. It is apparent at once from the diagram that such a change would make a very good agreement between the actual and theoretical curves, the only important difference remaining being due to comets of short periods, which mostly have small inclinations with direct motion. These should not weigh very much, the author observes, in the general question of the distribution of inclinations, because they return so frequently and are so easily detected that their number in a list of observed comets is out of all proportion to their number among existing comets. But this group of comets of short periods can easily be explained on the theory of an external origin. For such comets must have lost a large part of their velocity by the influence of a planet. This is only likely to happen when a comet overtakes the planet and passes in front of it. This implies that its original motion was direct and in an orbit of small inclination to that of the planets, and although it may lose a large part of its velocity, its motion will generally remain direct and in a plane of small inclination. This very interesting case of the comets of short periods and small inclinations, which was treated rather briefly in this paper, was discussed more fully by Professor Newton at the meeting of the British Association in the following year.\footnote{\textit{Rep't Brit. Assoc. Adv. Sci.} for 1879, p.~272.}

Many years later, Professor Newton returned to the same general subject in a very interesting memoir ``On the Capture of Comets by Planets; especially their Capture by Jupiter,'' which was read before the National Academy in 1891, and appeared in the \textit{Memoirs of the Academy} two years later.\footnote{\textit{Mem. Nat. Acad.}, vol.~vi, 1st memoir.} It also appeared in the \textit{American Journal of Science} in the year in which it was read.\footnote{\textit{Amer. Jour. Sci.}, ser.~3, vol.~xlii, pp.~183 and 482.} This contains
\Pg{g2-278}{278}the results of careful statistical calculations on the effect of perturbations on orbits of comets originally parabolic. It corroborates the more general statements of the paper ``On the Origin of Comets,'' giving them a precise quantitative form. One or two quotations will give some idea of the nature of this very elaborate and curious memoir, in which, however, the results are largely presented in the form of diagrams.

On a certain hypothesis regarding an original equable distribution of comets in parabolic orbits about the sun, it is shown that ``if in a given period of time a thousand million comets come in parabolic orbits nearer to the sun than Jupiter, 126 of them will have their orbits changed'' by the action of that planet ``into ellipses with periodic times less than one-half that of Jupiter; 839 of them will have their orbits changed into ellipses with periodic times less than that of Jupiter; 1701 of them will have their orbits changed into ellipses with periodic times less than once and a half that of Jupiter, and 2670 of them will have their orbits changed into ellipses with periodic times less than twice that of Jupiter.'' A little later, Professor Newton considers the question, which he characterizes as perhaps more important, of the direct or retrograde motion of the comets after such perturbations. It is shown that of the 839 comets which have periodic times less than Jupiter, 203 will have retrograde motions, and 636 will have direct motions. Of the 203 with retrograde motion, and of the 636 with direct motion, 51 and 257, respectively, will have orbits inclined less than 30$^\circ$ to that of Jupiter.

We have seen that the earliest of Professor Newton's more important studies on meteors related to the Leonids, which at that time far surpassed all other meteoric streams in interest. One of his later studies related to another stream which in the mean time had acquired great importance. The identification of the orbit of the Andromed meteors with that of Biela's comet, which we have already mentioned, gave these bodies a unique interest, as the comet had been seen to break up under the influence of the sun. Here the evolution of meteoroids was taking place before our eyes; and this interest was heightened by the showers of 1872 and 1885, which in Europe seem to have been unsurpassed in brilliancy by any which have occurred in this century.

The phenomena of each of these showers were carefully discussed by Professor Newton. Among the principal results of his paper on the latter shower are the following:\footnote{\textit{Amer. Jour. Sci.}, ser.~3, vol.~xxxi, p.~409.}

The time of the maximum frequency of meteors was Nov. 27, 1885 6 h. 15 m. Gr. m. t. The estimated number per hour visible at one
\Pg{g2-279}{279}place was then 75,000. This gives a density of the meteoroids in space represented by one to a cube of twenty miles edge. Three hours later the frequency had fallen to one-tenth of the maximum value. The really dense portion of the stream through which we passed was less than 100,000 miles in thickness, and nearly all would be included in a thickness of 200,000 miles.

A formula is given to express the effect of the earth's attraction on the approaching meteoroids in altering the position of the radiant. This is technically known as the zenithal attraction, and is quite important in the case of these meteors on account of their small relative velocity. The significance of the formula may be roughly expressed by saying that the earth's attraction changes the radiant of the Biela meteors, toward the vertical of the observer, one-tenth of the observed zenith distance of the radiant, or more briefly, that the zenithal attraction for these meteors is one-tenth of the observed zenith distance. The radiant even after the correction for zenithal attraction, and another for the rotation of the earth on its axis, is not a point but an area of several degrees diameter. The same has been observed in regard to other showers, but the result comes out more distinctly in the present case because the meteors were so numerous and the shower so carefully observed.

This implies a want of parallelism in the paths of the meteors, and it is a very important question whether it exists before the meteoroids enter our atmosphere, or whether it is due to the action of the atmosphere.

Professor Newton shows that it is difficult to account for so large a difference in the original motions of the meteoroids, and thinks it reasonable to attribute a large part of the want of parallelism to the action of the atmosphere on bodies of an irregular form, such as we have every reason to believe that the meteoroids have, when they enter our atmosphere. The effect of the heat generated will be to round off the edges and prominent parts, and to reduce the meteor to a form more and more spherical. It is, therefore, quite natural that the greater portion of the curvature of the paths should be in the invisible portion and thus escape our notice. It is only in exceptional cases that the visible path is notably curved.

But the great interest of the paper centers in his discussion of the relation of this shower to preceding showers, and to the orbit of Biela's comet. The changes in the date of the shower (from Dec. 6 to Nov. 27) and in the position of the radiant are shown to be related to the great perturbations of Biela's comet in 1794, 1831, and 1841--2. The showers observed by Brandes, Dec. 6th, 1798, by Herrick, Dec. 7th, 1838, and by Heis, Dec. 8th and 10th, 1847, are related to the orbit of Biela's comet as it was in 1772; while the great showers of 1872
\Pg{g2-280}{280}and 1885, as well as a trifling display in 1867, are related to the orbit of 1852.\footnote{It is a curious coincidence that the original discoverer of the December shower as a periodic phenomenon, Mr. Edward C. Herrick, should have been (with a companion, Mr. Francis Bradley,) the first to observe that breaking up of the parent body which was destined to reinforce the meteoric stream in so remarkable a manner. See \textit{Amer. Jour. Sci.}, ser.~3, vol.~xxxi, pp.~85 and 88.}

Assuming, then, that the meteoroids which we met on the 27th of November, 1872, did not leave the immediate neighborhood of the Biela comet before 1841--2, we seem to have the data for a very precise determination of their orbit between those dates. The same is true of those which we met in 1885. The computation of these orbits, the author remarks, may possibly give evidence for or against the existence of a resisting medium in the solar system.

In his last public utterance on the subject of meteors, which was on the occasion of the recent sesquicentennial celebration of the American Philosophical Society, Professor Newton returns to the Biela meteoroids, and finds in the scattering which they show in the plane of their orbit the proof of a disturbing force in that plane, and therefore not due to the planets. The force exerted by the sun appears to be modified somewhat as we see it in the comet's tails, where indeed the attraction is changed into a repulsion. Something of the same sort on a smaller scale relatively to the mass of the bodies appears to modify the sun's action on the meteoroids.

In 1888 Professor Newton read a paper before the National Academy ``Upon the relation which the former Orbits of those Meteorites that are in our collections, and that were seen to fall, had to the Earth's Orbit.'' This was based upon a very careful study of more than 116 cases for which we have statements indicating more or less definitely the direction of the path through the air, as well as 94 cases in which we only know the time of the fall. The results are expressed in the following three propositions:

1. The meteorites which we have in our cabinets and which were seen to fall were originally (as a class, and with a very small number of exceptions) moving about the sun in orbits that had inclinations less than 90$^\circ$; that is, their motions were direct, not retrograde.

2. The reason why we have only this class of stones in our collections is not one wholly or even mainly dependent on the habits of men; nor on the times when men are out of doors; nor on the places where men live; nor on any other principle of selection acting at or after the arrival of the stones at the ground. Either the stones which are moving in the solar system across the earth's orbit move in general in direct orbits; or else for some reason the stones which
\Pg{g2-281}{281}move in retrograde orbits do not in general come through the air to the ground in solid form.

3. The perihelion distances of nearly all the orbits in which these stones moved were not less than 0.5 nor more than 1.0, the earth's radius vector being unity.

Professor Newton adds, that it seems a natural and proper corollary to these propositions (unless it shall appear that stones meeting the earth are destroyed in the air) that the larger meteorites moving in our solar system are allied much more closely with the group of comets of short period than with comets whose orbits are nearly parabolic. All the known comets of shorter periods than 33 years move about the sun in direct orbits that have moderate inclinations to the ecliptic. On the contrary, of the nearly parabolic orbits that are known only a small proportion of the whole number have small inclinations with direct motion.

We have briefly mentioned those papers which seem to constitute the most important contributions to the science of meteors and comets. To fully appreciate Professor Newton's activity in this field, it would be necessary to take account of his minor contributions.\footnote{These were detailed in a bibliography annexed to this paper in \textit{Amer. Jour. Sci.}, ser.~4, vol.~iii.}

Most interesting and instructive to the general reader are his utterances on occasions when he has given a résumé of our knowledge on these subjects or some branch of them, as in the address ``On the Meteorites, the Meteors, and the Shooting Stars,'' which he delivered in 1886 as retiring president of the American Association for the Advancement of Science, or in certain lectures in the public courses of the Sheffield Scientific School of Yale University, entitled ``The story of Biela's Comet'' (1874), ``The relation of Meteorites to Comets'' (1876), ``The Worship of Meteorites'' (1889), or in the articles on Meteors in the \textit{Encyclopædia Britannica} and \textit{Johnson's Cyclopædia}.

If we ask what traits of mind and character are indicated by these papers, the answer is not difficult. Professor Klein has divided mathematical minds into three leading classes: the logicians, whose pleasure and power lies in subtility of definition and dialectic skill; the geometers, whose power lies in the use of the space-intuitions; and the formalists, who seek to find an algorithm for every operation.\footnote{\textit{Lectures on Mathematics} (Evanston), p.~2.} Professor Newton evidently belonged to the second of these classes, and his natural tastes seem to have found an equal gratification in the development of a system of abstract geometric truths, or
\Pg{g2-282}{282}in the investigation of the concrete phenomena of nature as they exist in space and time.

But these papers show more than the type of mind of the author; they give no uncertain testimony concerning the character of the man. In all these papers we see a love of honest work, an aversion to shams, a distrust of rash generalizations and speculations based on uncertain premises. He was never anxious to add one more guess on doubtful matters in the hope of hitting the truth, or what might pass as such for a time, but was always willing to take infinite pains in the most careful test of every theory. To these qualities was joined a modesty which forbade the pushing of his own claims, and desired no reputation except the unsought tribute of competent judges. At the close of his article on meteors in the \textit{Encyclopædia Britannica}, which has not the least reference to himself as a contributor to the science, he remarks that ``meteoric science is a structure built stone by stone by many builders.'' We may add that no one has done more than himself to establish the foundations of the science, and that the stones which he has laid are not likely to need relaying.

The value of Professor Newton's work has been recognized by learned societies and institutions both at home and abroad. He received the honorary degree of Doctor of Laws from the University of Michigan in 1868. He was president of the section of Mathematics and Astronomy in the American Association for the Advancement in Science in 1875, and president of the Association in 1885. On the first occasion he delivered an address entitled ``A plea for the study of pure Mathematics''; on the second the address on Meteorites, etc., which we have already mentioned. Of the American Mathematical Society he was vice-president at the time of his death. In 1888 the J. Lawrence Smith gold medal was awarded to him by the National Academy for his investigations on the orbits of meteoroids. We may quote a sentence or two from his reply to the address of presentation, so characteristic are they of the man that uttered them: ``To discover some new truth in nature,'' he said, ``even though it concerns the small things in the world, gives one of the purest pleasures in human experience. It gives joy to tell others of the treasure found.''

Besides the various learned societies in our own country of which he was a member, including the American Academy of Arts and Sciences from 1862, the National Academy of Sciences from its foundation in 1863, the American Philosophical Society from 1867, he was elected in 1872 Associate of the Royal Astronomical Society of London, in 1886 Foreign Fellow of the Royal Society of Edinburgh, and in 1892 Foreign Member of the Royal Society of London.

\Pg{g2-283}{283}But the studies which have won for their author an honorable reputation among men of science of all countries, form only one side of the life of the man whom we are considering. Another side, probably the most important, is that in which he was identified with the organic life of the College and University with which he had been connected from a very early age. In fact, we might almost call the studies which we have been considering, the recreations of a busy life of one whose serious occupation has been that of an instructor. If from all those who have come under his instruction we should seek to learn their personal recollections of Professor Newton, we should probably find that the most universal impression made on his students was his enthusiastic love of the subject which he was teaching.

A department of the University in which he took an especial interest was the Observatory. This was placed under his direction at its organization, and although he subsequently resigned the nominal directorship, the institution remained virtually under his charge, and may be said to owe its existence in large measure to his untiring efforts and personal sacrifice in its behalf.

One sphere of activity in the Observatory was suggested by a happy accident which Professor Newton has described in the \textit{American Journal of Science}, September, 1893. An amateur astronomer in a neighboring town, Mr. John Lewis, accidentally obtained on a stellar photograph the track of a large meteor. He announced in the newspapers that he had secured such a photograph, and requested observations from those who had seen its flight. The photographic plate and the letters received from various observers were placed in Professor Newton's hands, and were discussed in the paper mentioned. The advantages of photographic observations were so conspicuous that Professor Newton was anxious that the Observatory should employ this method of securing the tracks of meteors. With the aid of an appropriation granted by the National Academy from the income of the J. Lawrence Smith fund, a battery of cameras was mounted on an equatorial axis. By this means, a number of meteor-tracks have been obtained of the August meteors, and in one case, through a simultaneous observation by Mr. Lewis in Ansonia, Professor Newton was able to calculate the course of the meteor in the atmosphere with a probable error which he estimated at less than a mile.
The results which may be expected at the now near return of the Leonids, will be of especial interest, but it will be for others to utilize them.

Professor Newton was much interested in the collection of meteorites, and the fine collection of stones and irons in the Peabody Museum of Yale University owes much to his efforts in this direction.

\Pg{g2-284}{284}Professor Newton was a member of the American Metrological Society from the first, and was conspicuously active in the agitation which resulted in the enactment of the law of 1866, legalizing the use of the metric system. He prepared the table of the metric equivalents of the customary units of weights and measures which was incorporated in the act, and by which the relations of the fundamental units were defined. But he did not stop here. Appreciating the weakness of legislative enactment compared with popular sentiment, and feeling that the real battle was to be won in familiarizing the people with the metric system, he took pains to interest the makers of scales and rulers and other devices for measurement in adopting the units and graduations of the metric system, and to have the proper tables introduced into school arithmetics.

He was also an active member of the Connecticut Academy of Arts and Sciences, serving several years both as secretary and president,---also as member of the council. He was associate editor of the \textit{American Journal of Science} from 1864, having especial charge of the department of astronomy. His notes on observations of meteors and on the progress of meteoric science, often very brief, sometimes more extended, but always well considered, were especially valuable.

In spite of his studious tastes and love of a quiet life, he did not shirk the duties of citizenship, serving a term as alderman in the city council, being elected, we may observe, in a ward of politics strongly opposed to his own.

Professor Newton married, April 14th, 1859, Anna C., daughter of the Rev. Joseph C. Stiles, D.D., of Georgia, at one time pastor of the Mercer Street Presbyterian Church in New York City, and subsequently of the South Church in New Haven. She survived her husband but three months, leaving two daughters.

In all these relations of life, the subject of this sketch exhibited the same traits of character which are seen in his published papers, the same modesty, the same conscientiousness, the same devotion to high ideals. His life was the quiet life of the scholar, ennobled by the unselfish aims of the Christian gentleman; his memory will be cherished by many friends; and so long as astronomers, while they watch the return of the Leonids marking off the passage of the centuries, shall care to turn the earlier pages of this branch of astronomy, his name will have an honorable place in the history of the science.

\clearpage\pagestyle{guide}
\Drop{notation}{0}{Notation}
\Banner{APPENDIX\quad /\quad 1}{Notation}
\noindent The papers were written between 1873 and 1903, and Gibbs chooses his signs anew for each subject. This list gives the main ones, with the page of the print on which each is introduced, and beside them the signs of today where they differ.\par
\Subhead{Thermodynamics}\Rule\vskip 3pt
\SRow{$v$, $p$, $t$, $\epsilon$, $\eta$}{Volume, pressure, absolute temperature, energy and entropy of a body (vol.~I, p.~\Go{g1-2}{2}). Today $V$, $P$, $T$, $U$, $S$.}
\SRow{$W$, $H$}{The work done and the heat received by a body in passing from one state to another (vol.~I, p.~\Go{g1-2}{2}).}
\SRow{$\psi=\epsilon-t\eta$}{Today the free energy $F$ or $A$, named after Helmholtz (vol.~I, p.~\Go{g1-87}{87}).}
\SRow{$\chi=\epsilon+pv$}{Today the enthalpy $H$ (vol.~I, p.~\Go{g1-87}{87}).}
\SRow{$\zeta=\epsilon-t\eta+pv$}{Today the free enthalpy or Gibbs energy $G$ (vol.~I, p.~\Go{g1-87}{87}).}
\SRow{$m_1$, $m_2$, \ldots\quad $\mu_1$, $\mu_2$, \ldots}{The quantities of the component substances, measured by weight, and their potentials, today the chemical potentials (vol.~I, pp.~\Go{g1-63}{63}, \Go{g1-65}{65}).}
\SRow{$\mathfrak{S}_a$, $\mathfrak{S}_b$}{The units of the substances in an equation that expresses a chemical relation (vol.~I, p.~\Go{g1-69}{69}).}
\SRow{$\left(\dfrac{dp}{dv}\right)_{\eta}$}{A letter below the bracket names the quantity that stays constant in the differentiation (vol.~I, p.~\Go{g1-12}{12}). Gibbs writes $d$ for every derivative, also where the function has several variables.}
\SRow{$\delta$, $\Delta$, $D$}{With $\delta$ infinitesimals of higher order are neglected, with $\Delta$ they are not (vol.~I, p.~\Go{g1-57}{57}). $D$ marks an infinitesimal part of a body: $Dm$, $D\epsilon$ (vol.~I, p.~\Go{g1-64}{64}).}
\SRow{$\mathfrak{d}\epsilon$}{The smallest value of $\delta\epsilon$ that is consistent with given values of the other variations (vol.~I, p.~\Go{g1-222}{222}).}
\SRow{$a$, $c$, $E$, $H$}{Constants of an ideal gas: $pv=at$ and $\epsilon=ct+E$ for a unit of the gas, and $H$ in the expression for its entropy (vol.~I, p.~\Go{g1-150}{150}).}
\SRow{$\sum_1$}{The sum of all terms that arise when the numeral 1 below the letters is changed into those of the other gases (vol.~I, p.~\Go{g1-155}{155}).}
\SRow{$\Upsilon$}{The potential of the force of gravity (vol.~I, p.~\Go{g1-148}{148}).}
\SRow{$x'$, $y'$, $z'$;\quad $\epsilon_{V'}$, $\eta_{V'}$, $\Gamma'$}{In a strained solid the accent refers to the state of reference: the coordinates of a point in that state, and energy, entropy and density for its unit of volume (vol.~I, p.~\Go{g1-185}{185}).}
\SRow{$X_{X'}$, $X_{Y'}$, \ldots\ $Z_{Z'}$}{The derivatives of $\epsilon_{V'}$ with respect to $\frac{dx}{dx'}$, \ldots\ $\frac{dz}{dz'}$: the components of the stress, for the unit of surface in the state of reference (vol.~I, p.~\Go{g1-186}{186}).}
\SRow{$\epsilon^S$, $\eta^S$, $m_1^S$}{Energy, entropy and quantity of a component that belong to a surface of discontinuity. The $S$ is a mark and no exponent (vol.~I, p.~\Go{g1-224}{224}).}
\SRow{$\epsilon_S$, $\eta_S$, $\Gamma_1$, $\Gamma_2$}{The same for the unit of surface (vol.~I, p.~\Go{g1-230}{230}).}
\SRow{$\sigma$, $\varsigma$}{The tension of a surface between fluids (vol.~I, p.~\Go{g1-229}{229}), and the corresponding quantity for a surface between a solid and a fluid (vol.~I, p.~\Go{g1-328}{328}).}
\SRow{$\alpha_{\text{a}}$, $\alpha_{\text{g}}$}{The weight of an ion that goes with a unit of electricity (vol.~I, p.~\Go{g1-331}{331}).}
\Subhead{Vector analysis}\Rule\vskip 3pt
\SRow{$\alpha$, $\beta$, $\rho$;\quad $a$, $b$, $x$;\quad $\Phi$, $\Psi$}{Small Greek letters are vectors, small English letters are scalars (vol.~II, p.~\Go{g2-17}{17}), Greek capitals are dyadics (vol.~II, p.~\Go{g2-53}{53}). $i$, $j$, $k$ are unit vectors at right angles.}
\SRow{$\alpha_0$}{The length of $\alpha$ (vol.~II, p.~\Go{g2-18}{18}). Today $|\alpha|$.}
\SRow{$\alpha.\beta$}{The direct product, today the scalar or dot product $\alpha\cdot\beta$ (vol.~II, p.~\Go{g2-20}{20}). The dot stands on the line.}
\SRow{$\alpha\times\beta$}{The skew product, today the vector or cross product (vol.~II, p.~\Go{g2-20}{20}).}
\SRow{$\nabla u$, $\nabla.\omega$, $\nabla\times\omega$}{Gradient, divergence and curl (vol.~II, p.~\Go{g2-31}{31}).}
\SRow{Pot, New, Lap}{Potential, Newtonian and Laplacian, integrals over all space of a quantity divided by the distance $r$, or multiplied by the vector of the distance divided by $r^3$ (vol.~II, p.~\Go{g2-44}{44}). $\text{New}\,u=\nabla\,\text{Pot}\,u$ and $\text{Lap}\,\omega=\nabla\times\text{Pot}\,\omega$.}
\SRow{Max}{The Maxwellian of a vector function, $\text{Max}\,\omega=\nabla.\,\text{Pot}\,\omega$ (vol.~II, p.~\Go{g2-50}{50}).}
\SRow{$\alpha\lambda$}{A dyad, two vectors side by side: the indeterminate product. A sum of dyads is a dyadic (vol.~II, pp.~\Go{g2-53}{53}, \Go{g2-54}{54}). Today a tensor of the second order, $\alpha\otimes\lambda$.}
\SRow{$\Phi.\rho$, $\rho.\Phi$}{The dyadic applied to a vector that follows or precedes, today a matrix times a column or a row (vol.~II, p.~\Go{g2-53}{53}).}
\SRow{$\Phi_{\text{S}}$, $\Phi_\times$}{The scalar and the vector of a dyadic, found by putting a dot or a cross between the vectors of each dyad (vol.~II, p.~\Go{g2-54}{54}). $\Phi_{\text{S}}$ is the trace.}
\SRow{$\text{I}$, $\Phi^{-1}$, $\Phi_{\text{C}}$}{The idemfactor, today the identity, and the reciprocal (vol.~II, p.~\Go{g2-58}{58}); the conjugate, today the transpose (vol.~II, p.~\Go{g2-59}{59}).}
\SRow{$|\Phi|$}{The determinant (vol.~II, p.~\Go{g2-64}{64}).}
\SRow{$\iota$;\quad $\mathfrak{r}=\rho_1+\iota\rho_2$}{The square root of $-1$ (vol.~II, p.~\Go{g2-84}{84}), and a bivector, a vector with complex components, in small German letters (vol.~II, p.~\Go{g2-85}{85}).}
\Subhead{Orbits and optics}\Rule\vskip 3pt
\SRow{$\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{R}$}{In the papers on orbits German capitals are vectors (vol.~II, p.~\Go{g2-119}{119}).}
\SRow{$\mathfrak{A}.\mathfrak{B}$, $\mathfrak{A}\times\mathfrak{B}$, $(\mathfrak{A}\mathfrak{B}\mathfrak{C})$}{The direct product, the skew product, and the volume of the parallelopiped with these three edges (vol.~II, p.~\Go{g2-119}{119}).}
\SRow{$[n]$}{In the numerical equations of the example a number in brackets is a logarithm (vol.~II, p.~\Go{g2-139}{139}).}
\SRow{$l$, $p$, $\text{V}$, $k$, $n$}{Wave-length, period and velocity of waves, the velocity of light in a vacuum, and the index of refraction (vol.~II, pp.~\Go{g2-184}{184}, \Go{g2-188}{188}, \Go{g2-190}{190}). $\text{U}$ is the velocity of a group of waves (vol.~II, p.~\Go{g2-242}{242}).}
\SRow{$[\ ]_{\text{Ave}}$}{The average over a small space (vol.~II, p.~\Go{g2-212}{212}).}
\Subhead{General}\Rule\vskip 3pt
\SRow{$\log$, $\log_{\text{N}}$}{Natural logarithms. In the paper on vapor-densities these are marked $\log_{\text{N}}$, and $\log$ is the common logarithm (vol.~I, p.~\Go{g1-374}{374}), as it is in the example of an orbit.}
\SRow{$\gamma\backsim 1\div t$}{$\gamma$ varies as $1/t$ (vol.~I, p.~\Go{g1-17}{17}).}
\SRow{$\Fac{n}$}{The product $1\cdot 2\cdot 3\cdots n$, today $n!$ (vol.~II, p.~\Go{g2-112}{112}).}
\SRow{[Text in brackets]}{Words in square brackets are ours: the page of these volumes that is meant, and short explanations. In a formula the brackets are Gibbs's own.}
\clearpage
\Drop{misprints}{0}{Misprints of the edition of 1906}
\Banner{APPENDIX\quad /\quad 2}{Misprints of the edition of 1906}
\noindent The text follows the print of 1906, its errors included. The edition has no list of errata of its own. The places below were found when the text was compared with the print, the formulas were followed, and the numerical example of the paper on orbits and the tables of vapor-densities were calculated again. The \href{https://github.com/KokunoYumeto/gibbs-scientific-papers}{edition on GitHub} has a longer list, with the places where a factor, a number or a statement needs a change. The list makes no claim to be complete, and wrong or missing stops and commas are left out. The pages are those of the print, and the numbers in brackets are equations.\par\medskip
\newcommand{\MHead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hbox to 14mm{Page\hfil}\hbox to 43mm{Place\hfil}\hbox to 49mm{Print\hfil}Should be\hfil}\par\vskip 4pt\Rule\vskip 1pt}
\Subhead{Volume I}
\MHead
{\small
\MRow{\AtKey{g1-mis-xxiv}\Go{g1-xxiv}{xxiv}}{biographical sketch}{the familar formulæ}{the familiar formulæ}
\MRow{\AtKey{g1-mis-47}\Go{g1-47}{47}}{velocity of propagation}{$\displaystyle \frac{d^2\epsilon}{d^2v}$}{$\displaystyle \frac{d^2\epsilon}{dv^2}$}
\MRow{\AtKey{g1-mis-80}\Go{g1-80}{80}}{(59), last term}{$\displaystyle \mu'\,\delta m'_x$}{$\displaystyle \mu_x'\,\delta m'_x$}
\MRow{\AtKey{g1-mis-87}\Go{g1-87}{87}}{after (87)}{comparision}{comparison}
\MRow{\AtKey{g1-mis-89}\Go{g1-89}{89}}{after (102)}{the quanties}{the quantities}
\MRow{\AtKey{g1-mis-108}\Go{g1-108}{108}}{(152)}{$\displaystyle +\,\mu_n'm_n''-\psi'$}{$\displaystyle -\,\mu_n'm_n''-\psi'$}
\MRow{\AtKey{g1-mis-111}\Go{g1-111}{111}}{(170), last product}{$\displaystyle \ldots(\mu_n''-\mu_n')(m_n''-m_n')$}{$\displaystyle \ldots+(\mu_n''-\mu_n')(m_n''-m_n')$}
\MRow{\Go{g1-111}{111}}{(172), second line, last term}{$\displaystyle \frac{d\mu_n}{dm_n}\,dm_n$}{$\displaystyle \frac{d\mu_1}{dm_n}\,dm_n$}
\MRow{\AtKey{g1-mis-118}\Go{g1-118}{118}}{the $m$-$\zeta$ surface}{may be designated us}{may be designated as}
\MRow{\AtKey{g1-mis-133}\Go{g1-133}{133}}{(207), second derivative}{$\displaystyle \frac{dU}{dm^2}$}{$\displaystyle \frac{dU}{dm_2}$}
\MRow{\AtKey{g1-mis-148}\Go{g1-148}{148}}{(242), last term}{$\displaystyle M_n\,\delta Dm_n$}{$\displaystyle M_n\,\Delta Dm_n$}
\MRow{\AtKey{g1-mis-193}\Go{g1-193}{193}}{(383)}{$\displaystyle -\,pv_{V'}$}{$\displaystyle +\,pv_{V'}$}
\MRow{\Go{g1-193}{193}}{(384)}{$\displaystyle +\,p_{V'}$}{$\displaystyle +\,pv_{V'}$}
\MRow{\AtKey{g1-mis-217}\Go{g1-217}{217}}{before (470)}{with respect to thc variables}{with respect to the variables}
\MRow{\AtKey{g1-mis-218}\Go{g1-218}{218}}{(472), second formula, right side}{$\displaystyle \frac{d\Gamma_a}{d\frac{dx}{dx'}}$}{$\displaystyle \frac{d\Gamma_a'}{d\frac{dx}{dx'}}$}
\MRow{\AtKey{g1-mis-225}\Go{g1-225}{225}}{before (493)}{in its curvatures- and}{in its curvatures and}
\MRow{\AtKey{g1-mis-251}\Go{g1-251}{251}}{after (547)}{$\displaystyle \frac{d^2s}{dv'}$}{$\displaystyle \frac{d^2s}{dv'^2}$}
\MRow{\Go{g1-251}{251}}{equation for a surface of discontinuity}{$\displaystyle \mu_2^S\,\Delta m_2$}{$\displaystyle \mu_2\,\Delta m_2^S$}
\MRow{\AtKey{g1-mis-282}\Go{g1-282}{282}}{the potentials}{we may substitute---$\displaystyle gz$}{we may substitute $\displaystyle -gz$}
\MRow{\AtKey{g1-mis-316}\Go{g1-316}{316}}{entropy and matter in the film}{representd}{represented}
\MRow{\AtKey{g1-mis-329}\Go{g1-329}{329}}{(678)}{$\displaystyle =\text{etc.}$ at the end}{$\displaystyle -\,\text{etc.}$}
\MRow{\AtKey{g1-mis-333}\Go{g1-333}{333}}{before the condition of equilibrium}{$\displaystyle \alpha_{\text{a}}\,\delta\epsilon$}{$\displaystyle \alpha_{\text{a}}\,\delta e$}
\MRow{\AtKey{g1-mis-345}\Go{g1-345}{345}}{note on the total heat}{$\displaystyle -\,\Delta e+\Delta W_{\text{P}}$}{$\displaystyle -\,\Delta\epsilon+\Delta W_{\text{P}}$}
\MRow{\AtKey{g1-mis-358}\Go{g1-358}{358}}{(13)}{$\displaystyle =0$ at the end}{nothing: the sum is $\displaystyle dp$}
\MRow{\AtKey{g1-mis-378}\Go{g1-378}{378}}{(10), under the logarithm}{$\displaystyle 15.89\,(\text{D}-1.589)$}{$\displaystyle 1.589\,(\text{D}-1.589)$. The table is calculated with this number.}
\MRow{\AtKey{g1-mis-380}\Go{g1-380}{380}}{French quotation}{C'est ce qui résult des}{C'est ce qui résulte des}
\MRow{\AtKey{g1-mis-401}\Go{g1-401}{401}}{formula for $\delta$}{$\displaystyle \frac{7.2}{\pi}\text{P}_3$}{$\displaystyle \frac{7.2}{\pi}\text{P}_2$}
\MRow{\AtKey{g1-mis-421}\Go{g1-421}{421}}{next equation, for the solid}{$\displaystyle m_1\,d\mu_{\text{S}}$}{$\displaystyle m_{\text{S}}\,d\mu_{\text{S}}$}
\MRow{\AtKey{g1-mis-432}\Go{g1-432}{432}}{first formula after ``easily integrated''}{$\displaystyle \frac{\phi_0}{Xk}$}{$\displaystyle \frac{\phi_0}{Xk_0}$}
}
\Subhead{Volume II}
\MHead
{\small
\MRow{\AtKey{g2-mis-6}\Go{g2-6}{6}}{(9)}{$\displaystyle [(\text{X}-m\Delta\dot x)\ldots\delta\Delta\dot z)]$}{$\displaystyle \textstyle\sum[(\text{X}-m\Delta\dot x)\ldots\delta\Delta\dot z]$}
\MRow{\AtKey{g2-mis-7}\Go{g2-7}{7}}{quotation from Bertrand}{l'example; troisème}{l'exemple; troisième}
\MRow{\AtKey{g2-mis-12}\Go{g2-12}{12}}{sum of the differentials}{$\displaystyle Y(\ddot y+\ddot y')$}{$\displaystyle Y'(\ddot y+\ddot y')$}
\MRow{\AtKey{g2-mis-14}\Go{g2-14}{14}}{(26)}{$\displaystyle \geqq 0$}{$\displaystyle \leqq 0$, as in (12)}
\MRow{\AtKey{g2-mis-79}\Go{g2-79}{79}}{No. 174}{$\displaystyle \Xi\sin\Phi$, $\displaystyle e^{\Xi\Phi}$, $\displaystyle e^{-\Xi\Phi}$, $\displaystyle -\frac12\Xi\{\ldots\}$}{$\displaystyle \Xi.\sin\Phi$, $\displaystyle e^{\Xi.\Phi}$, $\displaystyle e^{-\Xi.\Phi}$, $\displaystyle -\frac12\Xi.\{\ldots\}$, with the point of the direct product}
\MRow{\AtKey{g2-mis-81}\Go{g2-81}{81}}{No. 180, $\log\Phi$, last term}{$\displaystyle cb^{-1}\beta\gamma$}{$\displaystyle cb^{-1}\beta\gamma'$}
\MRow{\Go{g2-81}{81}}{No. 181, $\cos\Phi$, $\sin\Phi$ and $\log\Phi$}{$\displaystyle \{\alpha\beta'+\beta\alpha'\}$}{$\displaystyle \{\alpha\beta'+\beta\gamma'\}$}
\MRow{\AtKey{g2-mis-120}\Go{g2-120}{120}}{$\mathfrak{R}_3$, last term}{$\displaystyle -\,\tau_1^4\mathfrak{E}$}{$\displaystyle +\,\tau_1^4\mathfrak{E}$}
\MRow{\AtKey{g2-mis-122}\Go{g2-122}{122}}{(10), third formula}{$\displaystyle p_3=$}{$\displaystyle p_3^2=$}
\MRow{\AtKey{g2-mis-127}\Go{g2-127}{127}}{(34), second formula, numerator}{$\displaystyle (s_1-s_2-s_3)$}{$\displaystyle (s_1-s_2+s_3)$}
\MRow{\AtKey{g2-mis-135}\Go{g2-135}{135}}{$\Delta\log A_1$}{$\displaystyle -A_3\,\Delta\log\frac{\tau_1}{\tau_3}$}{$\displaystyle +A_3\,\Delta\log\frac{\tau_1}{\tau_3}$, as in the example, p.~\Go{g2-144}{144}}
\MRow{\AtKey{g2-mis-136}\Go{g2-136}{136}}{$\textsc{r}^2$, below the line}{$\displaystyle s_2^2$}{$\displaystyle s^2$. The example, p.~\Go{g2-146}{146}, is calculated with this.}
\MRow{\AtKey{g2-mis-140}\Go{g2-140}{140}}{$\Delta q_1$, fourth column}{$\displaystyle -.0010434$}{$\displaystyle +.0010434$}
\MRow{\AtKey{g2-mis-150}\Go{g2-150}{150}}{(b), second bracket}{$\displaystyle (\mathfrak{E}_1\mathfrak{E}_3\mathfrak{F}_3)$}{$\displaystyle (\mathfrak{E}_2\mathfrak{E}_3\mathfrak{F}_3)$}
\MRow{\AtKey{g2-mis-152}\Go{g2-152}{152}}{intervals nearly as 5 : 8}{II$\displaystyle a$ or II$\displaystyle b$}{II$\displaystyle a$ or II$\displaystyle c$; only these two leave out one of the distances $\displaystyle r_1$, $\displaystyle r_3$}
\MRow{\AtKey{g2-mis-191}\Go{g2-191}{191}}{(20), last term of $\text{H}$}{$\displaystyle 2\pi k^3\lambda$}{$\displaystyle 2\pi k^2\lambda$}
\MRow{\AtKey{g2-mis-199}\Go{g2-199}{199}}{projections of the parallelogram}{$\displaystyle \alpha_1\beta_2-\alpha_1\beta_2$}{$\displaystyle \alpha_1\beta_2-\beta_1\alpha_2$}
\MRow{\AtKey{g2-mis-200}\Go{g2-200}{200}}{linear functions, second place}{$\displaystyle \dot\xi$, $\displaystyle \eta$, $\displaystyle \dot\zeta$}{$\displaystyle \dot\xi$, $\displaystyle \dot\eta$, $\displaystyle \dot\zeta$}
\MRow{\AtKey{g2-mis-205}\Go{g2-205}{205}}{before (32)}{one of equaticns (29)}{one of equations (29)}
\MRow{\AtKey{g2-mis-238}\Go{g2-238}{238}}{end of the paper}{will be attained if if}{will be attained if}
\MRow{\AtKey{g2-mis-247}\Go{g2-247}{247}}{title of Newcomb's work}{Astrononomical}{Astronomical}
\MRow{\Go{g2-247}{247}}{end of the page}{On acount of}{On account of}
\MRow{\AtKey{g2-mis-249}\Go{g2-249}{249}}{index of refraction}{1,330}{1.330}
\MRow{\Go{g2-249}{249}}{publisher of Ketteler's book}{Viewig}{Vieweg}
\MRow{\AtKey{g2-mis-263}\Go{g2-263}{263}}{proposition of Clausius}{$\displaystyle \int\frac{dQ_w}{dt}=0$}{$\displaystyle \int\frac{dQ_w}{t}=0$}
\MRow{\AtKey{g2-mis-268}\Go{g2-268}{268}}{parents of Newton}{their ancestory}{their ancestry}
\MRow{\AtKey{g2-mis-273}\Go{g2-273}{273}}{list of subjects}{meteoroides}{meteoroids}
}
\clearpage
\Drop{edition}{0}{Text, sources and credits}
\Banner{APPENDIX\quad /\quad 3}{Text, sources and credits}
\Subhead{The print}
\noindent \emph{The Scientific Papers of J.~Willard Gibbs}, two volumes, London, New York and Bombay: Longmans, Green, and Co., 1906. The edition was prepared by Henry Andrews Bumstead and Ralph Gibbs Van~Name; the \Go{g1-biography}{biographical sketch} is by Bumstead. The page images are those of the Internet Archive, made from the copy in the University of Toronto. The portrait was printed in Leipzig by Meisenbach Riffarth \& Co.\ for Wilhelm Engelmann; it names no photographer.\par
\Subhead{What is left out}
\noindent This copy has all the papers of Gibbs and the sketch of his life. It leaves out the preface to the first volume and the prefatory note to the second, which Bumstead and Van~Name signed together, and the notes that they put into the text in square brackets. A \Go{g1-preface}{short note} stands in place of the preface, and the words that now stand in square brackets are ours. In the biographical sketch three paragraphs by Percey F.~Smith on the theory of dyadics are left out (p.~\Go{g1-xx}{xx}). The edition on \href{https://github.com/KokunoYumeto/gibbs-scientific-papers}{GitHub} has all of these.\par
\Subhead{The typed text}
\noindent Volunteers of Wikisource typed both volumes and proofread almost every page: \href{https://en.wikisource.org/wiki/Index:Scientific_Papers_of_Josiah_Willard_Gibbs.djvu}{Volume~I}, \href{https://en.wikisource.org/wiki/Index:Scientific_Papers_of_Josiah_Willard_Gibbs_-_Volume_2.djvu}{Volume~II}. This edition is built on their work. The pages of Volume~I name Xaviersc, CES1596, Footlessmouse and Fimus equinus; those of Volume~II name Xaviersc, Billinghurst, William Maury Morris~II and Footlessmouse. The history of each page at Wikisource gives everyone who worked on it.\par
\Subhead{How this edition was made}
\noindent This edition was made by AI. Claude Opus 5.6 (Anthropic, effort max) turned the typed text into \LaTeX. Claude Sonnet 5.6 (Anthropic, effort medium) then read every page of both volumes beside the image of the printed page. Its readings led to more than 1,300 corrections, most of them in formulas and tables; Claude Opus 5.6 entered them and looked at the print wherever the case was not plain. To test the reading, errors had been planted in the text beforehand, and more than 99 in a hundred of them were found. When 48 pages taken at random were read again after the corrections, only trifles of type came to light, and these are corrected too.\par
\noindent Claude Opus 5.6 also read the formulas for what they say, those on lines of their own twice: it followed the argument and looked up in the print whatever seemed doubtful. It calculated the tables of vapor-densities in Volume~I and the example of an orbit in Volume~II again from Gibbs's formulas, as a check on their figures. The diagrams and the portrait are taken from the page images. The links, the words in square brackets, the notation list and the list of misprints are its work as well, and the book is set in pdf\LaTeX.\par
\Subhead{What differs from the print}
\noindent The paragraphs, headings, equation numbers and footnotes are those of the print. Its running heads and signatures are left out. The lists of contents give the pages of this book. A few wide formulas and tables are divided otherwise than in the print, and the large tables of the paper on vapor-densities may stand a little before or after their place. Letters that name points, lines and axes, and a few others, are upright in the print and mostly italic here.\par
\Needspace{10\baselineskip}\Subhead{Rights}
\noindent The papers of Gibbs, who died in 1903, and the sketch of his life by Bumstead, who died in 1920, are in the public domain in the European Union and in the United States. A faithful copy of a free text creates no new rights, so the text typed at Wikisource is as free as the print. Where we hold rights, in the AI-produced corrections, links, notes in square brackets, lists and typesetting, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. You may copy, change and use the whole book for any purpose. If you hold rights in something printed here and object to its publication, please open an issue on \href{https://github.com/KokunoYumeto/gibbs-scientific-papers}{GitHub}, and it will be taken down. Corrections are welcome there too.\par

\end{document}